\documentclass[11pt,reqno,twoside]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsfonts,amssymb,amsmath,amsthm,mathtools,mathrsfs}
\usepackage{geometry,indentfirst,enumitem,microtype,needspace}
\usepackage{booktabs,array}
\usepackage[hidelinks,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Absolutely Continuous Spectrum for the Anderson--Bernoulli Model at Large Disorder and Quantum Percolation in High Dimensions},pdfauthor={}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  {\z@}{.5\baselineskip plus .05\baselineskip minus .1\baselineskip}%
  {-.5em}{\normalfont\itshape}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AddToHook{cmd/section/before}{\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{7\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace{9\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{7\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{7\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{6\baselineskip}}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ct}{\mathrm C}
\newcommand{\Jc}{\mathcal I}
\DeclareMathOperator{\off}{off}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\spec}{spec}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ac}{\mathrm{ac}}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\adj}{\mathrm{adj}}
\newcommand{\fr}{\mathrm{fr}}
\newcommand{\trp}{\mathsf{T}}

\begin{document}

\title[Anderson--Bernoulli and Quantum Percolation in High Dimensions]
  {Absolutely Continuous Spectrum for the\\
   Anderson--Bernoulli Model at Large Disorder\\
   and Quantum Percolation in High Dimensions}
	\author[Liu]{Shihe Liu}
	\address[S. Liu] {School of Mathematical Sciences,
		Peking University,
		Beijing 100871,
		China}
	\email{2301110021@stu.pku.edu.cn}
	\author[Shi]{Yunfeng Shi}
	\address[Y. Shi] {School of Mathematics,
		Sichuan University,
		Chengdu 610064,
		China}
	\email{yunfengshi@scu.edu.cn}
	
	\author[Zhang]{Zhifei Zhang}
	\address[Z. Zhang] {School of Mathematical Sciences,
		Peking University,
		Beijing 100871,
		China}
	\email{zfzhang@math.pku.edu.cn}

\begin{abstract}
We study the Anderson-Bernoulli model, which is the discrete Laplacian on \(\Z^d\) perturbed
by a potential whose values at the sites are independent and equal
to \(0\) or \(\lambda\) with probability \(1/2\) each.
We prove that there exist absolute constants \(d_0\), \(a_*>0\) and a nondegenerate compact
interval \(I\subset(-\infty,0)\), such that for every \(d\ge d_0\)
and each fixed finite \(\lambda\ge 2\sqrt{2d}\,a_*\), in the energy window \(2d+\sqrt{2d}\,I\) the spectrum has absolute continuous component. Such absolutely continuous carrier occupying at least
half of this window in Lebesgue measure uniformly in \(\lambda\), and won't shrink as $\lambda$ goes to infinity. 
From the pespective of quantum percolation, as a corollary, we prove that for Bernoulli site percolation on
\(\Z^d\) at density \(1/2\) in sufficiently high dimensions, the
adjacency operator on the unique infinite cluster almost surely
has a nonzero absolutely continuous component. 
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Consider the random Schr\"odinger operator
\begin{equation}\label{overview:H}
 H_{\lambda,\omega}
   = 2d\Id-A_{\adj}+\lambda\diag(\omega_x)
 \quad\text{on }\ell^2(\Z^d),\qquad
 (A_{\adj}f)(x)=\sum_{\|y-x\|_1=1}f(y).
\end{equation}
The variables \(\omega_x\), \(x\in\Z^d\), are independent with
\(\PP(\omega_x=0)=\PP(\omega_x=1)=1/2\).
We study the spectral type of \(H_{\lambda,\omega}\) at large disorder, i.e. when $\lambda$ is very large.

Even for \(\lambda/\sqrt{2d}\) arbitrarily large, a site has on
average \(d\) neighbors at the same potential. We consider energies
within order \(\sqrt{2d}\) of the lower diagonal value \(2d\).

If we retain only the sites at which the potential vanishes, the
hopping term acts on a random subgraph of \(\Z^d\). This is the
quantum site percolation model at density \(1/2\). We also study
whether the infinite cluster of this graph supports absolutely
continuous spectrum.

For a bounded self-adjoint operator \(H\) let \(P_{\ac}(H)\) be the
orthogonal projection onto the subspace of vectors with absolutely
continuous spectral measure. For a Borel set \(B\subset\R\) let
\(P_{\ac}(H;B)=\ind_B(H)P_{\ac}(H)\).
Throughout the paper absolute continuity on $\R$ refers to
Lebesgue measure, denoted by \(|\cdot|\).

\subsection{Main results}

\begin{theorem}\label{overview:main}
There exist an integer \(d_0\), a constant \(a_*>0\) and a nondegenerate
compact interval \(I\subset(-\infty,0)\) such that for every integer
\(d\ge d_0\) and each fixed finite real \(\lambda\ge 2\sqrt{2d}\,a_*\),
\[
 \PP\big(P_{\ac}(H_{\lambda,\omega};\,2d+\sqrt{2d}\,I)\ne0\big)=1 .
\]
\end{theorem}

For a more precise statement we specify a carrier of the absolutely
continuous spectrum. For \(H\) on \(\ell^2(\Z^d)\) let
\(\nu_i(B)=\langle e_i,\ind_B(H)e_i\rangle\) and denote the absolutely
continuous part of a measure \(\nu\) by \(\nu_{\ac}\).
Given any positive weights \(\alpha_i\) with \(\sum_i\alpha_i=1\), define
\begin{equation}\label{overview:carrier}
 \nu_{\max}=\sum_i\alpha_i\nu_i,\qquad
 S_{\ac}(H)=\left\{E:\frac{\dd\nu_{\max,\ac}}{\dd E}(E)>0\right\}.
\end{equation}
The measure \(\nu_{\max}\) represents the maximal spectral type of
\(H\), since \(\nu_{\max}(B)=\sum_i\alpha_i\|\ind_B(H)e_i\|^2\)
vanishes exactly when \(\ind_B(H)=0\). The singular parts of all the
\(\nu_i\) are supported on a common Lebesgue null set. Consequently
\(\nu_{\max,\ac}=\sum_i\alpha_i\nu_{i,\ac}\), so \(S_{\ac}(H)\)
is independent of the weights modulo null sets.

\begin{corollary}[A uniform lower bound on the measure of the carrier]
\label{overview:support}
With \(d_0,a_*,I\) as in Theorem~\ref{overview:main}, there exist
numbers \(0\le\varepsilon_d\le |I|/2\) tending to zero as \(d\to\infty\)
such that for every \(d\ge d_0\) and each fixed finite
\(\lambda\ge2\sqrt{2d}\,a_*\), almost surely
\begin{equation}\label{overview:length}
 \big|S_{\ac}(H_{\lambda,\omega})\cap(2d+\sqrt{2d}\,I)\big|
 \ \ge\ \sqrt{2d}\,(|I|-\varepsilon_d)
 \ \ge\ \tfrac12\sqrt{2d}\,|I| .
\end{equation}
More precisely, there is a deterministic Borel set
\(I'=I'(d,\lambda)\subset I\) with \(|I\setminus I'|\le\varepsilon_d\)
such that almost surely
\[
 \big|(2d+\sqrt{2d}\,I')\setminus S_{\ac}(H_{\lambda,\omega})\big|=0 .
\]
\end{corollary}

\begin{remark}\label{overview:scope}
At fixed \(d\) the positive lower bound in \eqref{overview:length}
is independent of \(\lambda\). This means the Lebesgue measure of absolute continues part will not shrink as $\lambda\longrightarrow \infty$. This is inconsistent with existing result in two dimension \cite{Li22}. In \cite{Li22}, Li established Anderson localization for the two-dimensional Anderson-Bernoulli model at large disorder outside an exceptional set of energies of Lebesgue measure \(O(\lambda^{-1/4})\). Therefore in the two-dimensional case the absolute continuous spectrum can only happens in some intervals with Lebesgue measure shrinks to zero when $\lambda\longrightarrow \infty$.
\end{remark}

For quantum site percolation let
\(\mathcal O=\{x\in\Z^d:\omega_x=0\}\) be the set of open sites,
with edges between open nearest neighbors. Denote the coordinate
projection onto these sites by \(P_{\mathrm o}\). On
\(\ell^2(\mathcal O)\) the Hamiltonian is
\[
 L=-\frac{1}{\sqrt{2d}}\,
       P_{\mathrm o}A_{\adj}P_{\mathrm o}\big|_{\ell^2(\mathcal O)} .
\]
The normalization is independent of the degrees in the induced
graph. We use \eqref{overview:carrier} on a cluster with weights
on its vertices. For each \(i\in\Z^d\), let \(\nu_i^{\mathrm o}\)
be the spectral measure of \(P_{\mathrm o}e_i\) for \(L\), so that
\(\nu_i^{\mathrm o}=0\) at closed sites. We denote the density of
its absolutely continuous part by \(f_i\).

\begin{corollary}[Quantum site percolation]\label{qsite:result}
After increasing \(d_0\) if necessary, let \(d\ge d_0\) and take
\(I,\varepsilon_d\) as in Corollary~\ref{overview:support}.
Almost surely there is a unique infinite open cluster
\(\mathcal C_\infty\). For the restriction \(L_\infty\) of \(L\)
to \(\ell^2(\mathcal C_\infty)\), there is a deterministic Borel set
\(I_\infty\subset I\) with \(|I\setminus I_\infty|\le\varepsilon_d\)
such that almost surely
\[
 \big|(I_\infty\cup(-I_\infty))\setminus S_{\ac}(L_\infty)\big|=0 .
\]
In particular, \(P_{\ac}(L_\infty;I)\ne0\) almost surely.
Moreover, there are an absolute constant \(\gamma>0\) and numbers
\(\xi_d\to0\) such that for Lebesgue almost every \(E\in I_\infty\),
\[
 \PP\!\left(f_0(E)\ge\frac{\gamma}{1+d}\,\middle|\,0\in\mathcal O\right)
 \ge 1-\xi_d .
\]
\end{corollary}

Here \(f_i\) may be any jointly measurable version of the density.
The uniform bound \eqref{overview:length} on the measure of the
carrier at finite disorder alone gives no control of the spectral type
after deleting the closed sites. The proof in
Appendix~\ref{app:qsite} uses the finite-volume estimates underlying
Corollary~\ref{overview:support} to compare directly with the
resolvent on the open sites. The disorder strength in this comparison
may depend on both the energy and the imaginary part of the spectral
parameter.

\Needspace{10\baselineskip}

\subsection{Background and motivation}

\subsubsection{The Anderson--Bernoulli model}
Since Anderson's seminal work \cite{Anderson}, understanding the
interplay between disorder and spectral type has been a central
problem in mathematical physics. A fundamental feature of the
classical Anderson model
\[
    H_{\lambda,\omega}=-\Delta+\lambda V_\omega
    \quad\text{on }\ell^2(\mathbb Z^d)
\]
is the emergence of Anderson localization at large disorder.

For i.i.d.\ random potentials with sufficiently regular single-site
distributions,it is well known that
Anderson localization holds throughout the entire spectrum
at sufficiently large disorder in every dimension, provided
that the single-site distribution satisfies a suitable
quantitative anti-concentration condition
\cite{FS83,FMSS85,CKM87,vDK89,CGK09}.
Such kind of results were usually established through the multiscale analysis (MSA) initiated
by Fr\"ohlich and Spencer \cite{FS83,FMSS85}, and alternatively the fractional moment method (FMM)
developed by Aizenman and Molchanov \cite{AM}.

More precisely, let $\mu$ denote the common distribution of
the i.i.d.\ random variables and let
\[
    S_\mu(\varepsilon)
    := \sup_{a\in\mathbb R}
    \mu([a,a+\varepsilon])
\]
be its L\'evy concentration function.
Carmona, Klein and Martinelli \cite{CKM87} established
full-spectrum Anderson localization at large disorder
for H\"older continuous distributions, namely those satisfying
\[
    S_\mu(\varepsilon)\leq C\varepsilon^\alpha
\]
for some $\alpha>0$.
In particular, this result accommodates singular continuous
distributions.
The regularity assumption can be further relaxed to
a log-H\"older condition of the form
\[
    S_\mu(\varepsilon)
    \leq C|\log\varepsilon|^{-A},
\]
for sufficiently large $A$ depending on the dimension,
as follows from the multiscale analysis of
von Dreifus and Klein \cite{vDK89} combined with the
general Wegner estimate of Combes, Germinet and Klein
\cite{CGK09}.
Under these assumptions, for every $d\geq 1$ and all
sufficiently large $\lambda$, the Anderson Hamiltonian
almost surely has pure point spectrum with exponentially
decaying eigenfunctions throughout its entire spectrum.

A similar phenomenon occurs for quasi-periodic Schr\"odinger
operators. For analytic quasi-periodic potentials, Bourgain
\cite{Bou07} established Anderson localization throughout the
spectrum at sufficiently large coupling in arbitrary dimension
for most frequencies. This result was subsequently extended
by Jitomirskaya, Liu and Shi \cite{JLS20} to general
multi-frequency quasi-periodic operators with arbitrary numbers
of frequencies and spatial dimensions.
Thus, full-spectrum localization at large coupling is a common
feature of both random and quasi-periodic Schr\"odinger operators.

The situation becomes considerably more delicate when the
single-site distribution is singular. A particularly important
example is the Anderson--Bernoulli model (ABM), where the
potential takes only two values independently at each lattice
site. Despite its apparent simplicity, the absence of regularity
of the single-site distribution presents a fundamental obstacle
to the classical methods of localization.

In one dimension, Carmona, Klein and Martinelli \cite{CKM87}
proved Anderson localization throughout the spectrum for
Bernoulli potentials at arbitrary positive disorder.
In higher dimensions, Bourgain \cite{Bou04} made an important
advance by establishing localization near the spectral edge
for a lattice alloy-type model involving Bernoulli variables.
Bourgain and Kenig \cite{BK05} subsequently proved localization
near the bottom of the spectrum for the continuum
Anderson--Bernoulli model by developing a quantitative unique
continuation principle.

For the standard lattice ABM, the lack of a suitable discrete
unique continuation principle posed a major additional difficulty.
A breakthrough was achieved by Ding and Smart \cite{DS},
who established localization near the spectral edge on
$\mathbb Z^2$. Li and Zhang \cite{LZ22} extended this result
to $\mathbb Z^3$. More recently, Li, Liu and Zhang \cite{LLZ26}
established spectral-edge localization in arbitrary dimension
by developing a probabilistic discrete unique continuation
principle.

Concerning large disorder, Li \cite{Li22} proved that for the ABM on $\mathbb Z^2$, Anderson localization holds
throughout the spectrum outside a finite union of intervals
whose total length tends to zero as the disorder strength
tends to infinity. We also mention the work of Imbrie
\cite{Imb21}, who established localization at large disorder
in arbitrary dimension for a discrete single-site distribution
taking sufficiently many equally spaced values.

These developments illustrate the increasing difficulty of
establishing localization as the spatial dimension increases
and the regularity of the single-site distribution deteriorates.
On the other hand, higher dimensions also favor delocalization.
The celebrated Anderson conjecture concerning the existence of extended
states at weak disorder in dimensions $d\geq 3$ was formulated
by Simon \cite{Simon00}. A recent preprint by OpenAI
\cite{OAI26} presents a proof of the existence of a nonempty
interval of purely absolutely continuous spectrum for the
Anderson model with uniformly distributed single-site
potentials at sufficiently weak disorder in every dimension
$d\geq 3$.

This raises a natural question. Can the singularity of the
single-site distribution fundamentally alter the spectral
behavior of the Anderson model at large disorder? In particular,
can absolutely continuous spectrum persist at arbitrarily
large disorder?

The present paper gives an affirmative answer to this question.
We prove that, in every sufficiently high dimension, the
symmetric Anderson--Bernoulli model exhibits nontrivial
absolutely continuous spectrum at arbitrarily large disorder.
Moreover, the Lebesgue measure of the absolutely continuous
carrier admits a positive lower bound independent of the
disorder strength. In particular, even the conclusion of
large-disorder localization outside a set of energies of
vanishing Lebesgue measure, as obtained in dimension two
by Li \cite{Li22}, fails in sufficiently high dimensions.

Our result demonstrates that the regularity of the single-site
distribution plays a fundamental role in the spectral theory
of random Schr\"odinger operators. In sufficiently high
dimensions, increasing the disorder strength alone does not
necessarily lead to full-spectrum Anderson localization.

\subsubsection{Quantum site percolation}
The existence of extended states in quantum percolation
has been a longstanding open problem in mathematical
physics.
Below the classical percolation threshold all clusters are finite
almost surely, so the Hamiltonian is a direct sum of finite matrices
and has pure point spectral type. In their 1959 work on binary solid
solutions, de Gennes, Lafore and Millot \cite{qsite:dGLM59,qsite:dGLM59b}
suggested that a continuous spectral component should appear above
the threshold. As Veseli\'c \cite[Section~1]{qsite:V05} observed,
a proof of this prediction would give an example of Anderson
delocalization.

Even on the infinite cluster, quantum interference can confine a
state to finitely many sites. Kirkpatrick and Eggarter
\cite{qsite:KE72} exhibited such states
in a tight-binding model of a binary alloy. Chayes et al.\
\cite{qsite:CCFST86} showed that their energies are dense in the
spectral band. For nearest-neighbor site percolation on \(\Z^d\),
Veseli\'c \cite{qsite:V05} identified the
energies of finitely supported eigenfunctions on the infinite cluster
with the eigenvalues of finite induced subgraphs, in the adjacency
normalization. The dependence of localization on energy and site
density has also been studied numerically in dimension three by
Ujfalusi and Varga \cite{qsite:UV14}.

For bond percolation on a regular tree of degree at least three,
Bordenave \cite{qsite:B15} proved that the adjacency operator on the
root cluster has nontrivial absolutely continuous spectrum with
positive probability when the retention probability is close to one.
For bond percolation on \(\Z^2\), Bordenave, Sen and Vir\'ag
\cite{qsite:BSV17} proved that the expected spectral
measure has a nonzero continuous part precisely in the supercritical
regime. The averaged spectral measure alone does not determine
the almost sure spectral type of the random operator. In the same paper
\cite{qsite:BSV17}, the authors identified the existence
of Anderson delocalization as the main open problem in quantum
percolation on Euclidean lattices.

Corollary~\ref{qsite:result} confirms the prediction of de Gennes,
Lafore and Millot for Bernoulli site percolation on \(\Z^d\) at
density \(1/2\) in sufficiently high dimensions. We prove the
existence of extended states in the sense that the adjacency
operator on the infinite cluster almost surely has a nonzero
absolutely continuous spectral component. Almost surely, the adjacency operator on the
infinite cluster has a nonzero absolutely continuous component
coexisting with the dense set of eigenvalues described above.
The corollary also gives a quantitative lower bound on the local
spectral density that holds with high probability conditional on
the site being open.

\subsection{Main ideas and new ingredients of the proof}

We use the normalization
\begin{equation}\label{overview:norm}
 \begin{aligned}
 X_i&=2\omega_i-1,& a&=\frac{\lambda}{2\sqrt{2d}},&
 K&=-\frac{A_{\adj}}{\sqrt{2d}},\\
 D_i&=a(1+X_i),& H&=K+\diag D,&
 H_{\lambda,\omega}&=2d\Id+\sqrt{2d}\,H .
 \end{aligned}
\end{equation}
Thus a real energy \(E\) for \(H\) corresponds to
\(2d+\sqrt{2d}\,E\) in \eqref{overview:H}. We describe the construction
at fixed \(E\) on a finite periodic lattice of volume \(V_{\vol}\).

\paragraph{A lower bound that survives a change of diagonal.}
Consider a complex diagonal \(y\) with \(h_i=-\Im y_i\ge ct\),
where \(c>0\) is fixed and \(t>0\) is small. Suppose
\(G=(K-E+\diag y)^{-1}\) satisfies \(\Im G_{ii}\ge c\) on
a set \(J\) and \(y_i=D_i+O(t)\) outside \(r\) exceptional sites.
Projecting off the exceptional coordinate vectors and their images
under \(\diag(\sqrt h)\,G\) gives
\[
 \sum_i\min\big\{1,\Im[(H-E-\ii t)^{-1}]_{ii}\big\}
       \ \ge\ c_1(|J|-\ct_1 r/t).
\]
The loss \(r/t\) dictates the precision of the construction.
We seek \(\E|J|\gtrsim V_{\vol}\) and \(\E r=o(tV_{\vol})\)
as \(t\downarrow0\), taking the volume limit first. Only the
law of \(H\) enters this limit, so the auxiliary choices may be
made separately at each energy. Truncation at one then allows us
to pass to boundary values under the integral in energy, where the
singular part of each spectral measure contributes zero.

\paragraph{Observation and coherence.}
Take a decreasing geometric sequence of variances \(T_0,\ldots,T_m=t\)
and let \(b=a/\sqrt{1-t}\). Write \(J\) for the set of sites
at which we solve the diagonal equations, called active sites.
At each such site we use a real number \(\mu_i=\pm\sqrt{1-t_i}\),
called the report at variance \(t_i\), and a cavity variable
\(\kappa_i\) in a fixed compact subset of the open lower half-plane.
The equations are
\[
 y_i=\frac{b(1+\mu_i)\kappa_i}{\kappa_i+b(1-\mu_i)},\qquad
 \frac1{G_{ii}}-y_i=\kappa_i .
\]
We call the second equation coherence. Its left side is independent
of \(y_i\) by the Schur complement. Together the two equations give
\[
 G_{ii}=\frac{1-\mu_i}{2\kappa_i}+\frac{1+\mu_i}{2(\kappa_i+2b)} .
\]
For each fixed finite \(a\) the imaginary parts of both reciprocals
are bounded below by a positive constant. At the final report
\(\mu_i=X_i\sqrt{1-t}\) one also has \(y_i=D_i+O_a(t)\).

To realize the reports, we start with independent fair signs \(\sigma_i\)
and independently sample a sparse set of marks, each specifying a site
and a time. A mark reverses the sign at its site. Conditional on the
entire set of marks the resulting \(X_i\) are still independent fair
signs. An exclusion rule keeps distinct reversals apart.
At a site still active when its turn comes in a layer of
variance \(T\), we change \(\sigma_i\sqrt{1-T}\) to
\(\pm\sigma_i\sqrt{1-qT}\), with \(q=3/4\) and the minus sign
on observing a mark in that layer. For exact centering the minus
sign would have probability
\(\frac12(1-\sqrt{1-T}/\sqrt{1-qT})\).
The law of the remaining marks gives this probability up to
\(O(T^{3/2})\) even after the preceding observations.

\paragraph{Two kernels.}
To see the effect of a change in the report, let
\[
 k_i=\kappa_i+b(1-\mu_i),\qquad p_i=b/k_i,\qquad
 \sqrt{A_i}=\frac{\sqrt{\kappa_i}\sqrt{\kappa_i+2b}}{k_i},\qquad
 B=b\sqrt A\,G_{JJ}\sqrt A ,
\]
where the roots in the numerator are principal and \(\sqrt A\)
acts by diagonal multiplication. Coherence means \(B_{ii}=p_i\).
Let \(W\) be \(B\) with its diagonal set to zero. Starting from
coherence, change the report at \(z\) by \(\Delta\) with all
other reports and all cavities fixed. In terms of the column
\(W_{:z}\) and the row \(W_{z:}\), the new matrices satisfy
\[
 B'-\diag p'=W-\Delta W_{:z}W_{z:}.
\]
The change is exactly linear in \(\Delta\), even for a reversal
of sign. A difficulty in exploiting this cancellation is that an
observed reversal also reveals the signs at certain neighbors.
We must decide which groups of revealed sites can be assigned their
final values by a geometric test involving both the proposed sites
and those already assigned such values. We call this assignment
installation. We test vectors supported on the entire proposed
union against the real equation at \(E\). This controls the inverse
even at sites with final variance \(t\ll T\). To separate the linear
term from the selection,
we first restore coherence on the old active set after a batch
of provisional report changes. We then install the accepted groups
and keep the provisional values on the rejected groups. Both
leave the active set. A second correction restores coherence on
the remaining sites.

The derivative of the equations in suitable diagonal coordinates is
similar to \(\Id-\mathcal P\), where
\[
 \mathcal P_{ij}=\sqrt{t_it_j}\,W_{ij}^{\,2},\qquad
 P_{ij}=\sqrt{t_it_j}\,|W_{ij}|^2 .
\]
We keep the largest eigenvalue of \(\Re\mathcal P\) bounded
away from one, which allows us to invert the derivative. The
Ward identity gives \(Pv\le v\) for a strictly positive vector
\(v\), the deficit coming from edges to the exterior of \(J\).
Since \(P\) is symmetric with nonnegative entries, it is a
contraction. To control fluctuations when \(t_i\asymp T\) we propagate
the bound \(T^{1/2}\sum_j|W_{ij}|^4\lesssim1\). This requires
an estimate on paths of length three returning to \(i\),
\[
 T^{3/2}\sum_{j,z\in J}|W_{ij}|^2|W_{jz}|^2|W_{zi}|^2
                            \le\ct T^{1/64}.
\]
Indeed the left side is comparable to \(T^{-3/2}(P^3)_{ii}\).
Using just the row bound and contraction gives
\((P^3)_{ii}\le\|Pe_i\|_2^2\lesssim T^{3/2}\), which loses
the factor \(T^{1/64}\).

\paragraph{The initial state.}
At \(T_0=d^{-10^{14}}\) even an error involving a small negative
power of \(T_0\) can exhaust the gain of a large dimension.
We first hold the cavity fixed at a common value and expand functions of
the independent signs in the Walsh basis. Multiplication by a sign
adds its site to the index set or deletes it. Counting the sites in this index set other than the current
site defines a level. We pair the ascending and descending
parts of an excursion by transposition.
On a typical excursion the outward steps use new coordinate
directions, and a cancellation survives summation over the unused
axes. A fixed number of iterations gives local moment estimates
at the two auxiliary variances \(d^{-120}T_0\) and \(d^{-.31}T_0\).

To retain these estimates after selecting the sites where we
solve the equations, we bound the change of each test under a
single sign flip and reveal signs where the conditional probability
of failure is too large. The powers of \(d\) in the bounds on
the sums of flip differences are independent of the precision
requested for the probabilities. A negative answer to a test for two marks
across a large matrix entry excludes that pair for all subsequent
observations. The larger auxiliary height
provides the gap for the complex square, while the smaller height
gives the accuracy required for the diagonal equations. A comparison
at the solution itself supplies the fourth moments. At this point
the dimension can remain fixed for an arbitrarily long iteration.

\paragraph{Spreading and returns.}
We estimate a return before each new observation by comparing the
positive kernel with an earlier one. For a common variance ratio
\(0<r\le1\) the comparison uses the geometric average
\[
 rP(\Id-(1-r)P)^{-1}=\sum_{j\ge1}r(1-r)^{j-1}P^j.
\]
The initial variance of the comparison is of order \(T^{49/50}\),
capped at \(T_0\). A Nash inequality at that earlier state bounds
the spectral projection close to one. Away from one the small ratio
of variances gives a direct gain. The Nash inequality uses directed
paths in coordinate blocks and a bound on the mass that can return
to sites removed at earlier stages. Local tests keep the comparison
valid on the sites that survive. Their probability estimates concern
simultaneous failures in prescribed separated regions and are uniform
in the period.

\paragraph{Sites awaiting installation.}
When a site is frozen its numerical diagonal is retained and its
remaining information continues to be updated. A bound on the
number of sites ever frozen would be insufficient because of the
factor \(t^{-1}\). At sparse times we attempt to replace entire
components of frozen sites. Additional observations first reduce the
coupling of a component to the active sites. We measure that coupling
relative to a regularized Gram matrix containing \emph{all} the
exterior rows, so that the positive damping at sites already installed
enters the conservation law. We test different components against the same diagonal while
updating the conditional law after each answer. An inverse bound after simultaneous installation of the accepted
components permits us to combine the separate changes. Tracing a large component back in
time produces separated failures at a common scale. Their joint
probability gives the required \(o(tV_{\vol})\) estimate.

\subsection{Outline of this paper}
Section~\ref{sec:terminal} gives the spectral criterion.
Sections~\ref{sec:algebra} and~\ref{sec:marks} develop the coordinates and
the observation law. Sections~\ref{sec:seed}--\ref{sec:early} construct the
initial state. We study admissible supports and conductances in
Sections~\ref{sec:admit} and~\ref{sec:cut}, then prove the estimates for
ordinary observations and their iteration in
Sections~\ref{sec:update}--\ref{sec:stop}. Sections~\ref{sec:ridge}
and~\ref{sec:pending} treat the replacement and counting of frozen
sites. Section~\ref{sec:assembly} proves the main results.

\subsection{Some notation in the paper}

On \(\Lambda=(\Z/N\Z)^d\) we write \(V_{\vol}=|\Lambda|=N^d\)
and use the same symbols as on \(\Z^d\) for the operators in
\eqref{overview:norm}. The periodic graph and maximum coordinate
distances are denoted by \(d_1,d_\infty\) or
\(\dist_1,\dist_\infty\), with closed balls \(B_s(x),Q_s(x)\),
respectively. A ball about a set is the union of its balls.
We write \(N(x)\) for the set of nearest neighbors of \(x\)
and use a fixed order of the standard representatives to resolve
ties.

We take inner products linear in the second argument and use
the Euclidean norm and its induced operator norm unless otherwise
specified. The symbols \(L^{\trp}\), \(L^*\),
\(\Re L=(L+L^*)/2\) and \(\Im L=(L-L^*)/(2\ii)\) denote transpose,
adjoint and Hermitian real and imaginary parts. For complex symmetric
matrices these last two operations agree with taking entrywise real
and imaginary parts. We write \(\preceq\) for the order of Hermitian
forms. Absolute values of entries, entrywise products and entrywise
squares are denoted by \(|L|\), \(L\circ B\) and \(L^{\circ2}\)
in matrix formulas. We use \(\|L\|_{\max}=\max_{i,j}|L_{ij}|\)
and \(\|L\|_{\HS}^2=\Tr L^*L\). In products, a function on sites
may stand for its diagonal multiplier. The identity is denoted by
\(\Id\) or \(I\) in matrix formulas. We write \(\off L\) for \(L\)
with its diagonal set to zero. We take a supremum or maximum of
nonnegative quantities over an empty index set to be zero. An
equation on an empty set of sites imposes no condition.

Positive constants \(c,\ct\) may change within a calculation.
We write \(f\lesssim g\) for \(|f|\le \ct g\) and \(f\asymp g\)
for two-sided comparability of nonnegative quantities.
A subscript records a dependence when it is not fixed by the
hypotheses of the section. In estimates used to choose the dimension,
\(o_d(1)\) denotes a bound tending to zero uniformly in the subsequent
time horizon, admissible periods, energies in the specified set and
finite \(a\ge a_*\), unless a dependence is indicated. In the spectral
limit we fix \(d,a\) and write \(o_m(1)\) for a quantity tending
to zero as \(m\to\infty\).

\section*{Statement on the AI assistance}

The results of this paper were obtained primarily through
the author's intensive and sustained interactions with a
large language model (LLM from OpenAI). Throughout this process, the
author learned from these interactions, continually adjusted
the direction of the research, and guided the LLM in its
exploration of possible proofs.

\begin{enumerate}

\item
Initially, although the author was aware that both the
singularity of the potential and the increase in dimension
would substantially increase the difficulty of proving
localization, the author nevertheless believed that the
difficulties arising from the singularity of the potential
could eventually be overcome by suitable techniques.
This belief was motivated by the numerous existing results
on full-spectrum localization at large disorder, in both
the random and the quasi-periodic settings, as well as by
the author's recent joint work with Li and Zhang \cite{LLZ26} establishing
localization near the bottom of the spectrum at arbitrary
disorder.
The original objective was therefore to establish
full-spectrum localization at large disorder, or at least
localization throughout the spectrum outside a small
exceptional set of energies, as in Li's \cite{Li22} two-dimensional
result.

\item
The author was well aware of a fundamental obstacle to
proving localization for the symmetric Anderson--Bernoulli
model in dimensions three and higher.
Namely, for $d\geq 3$, the critical probability for site
percolation on $\mathbb Z^d$ satisfies
\[
    p_c(\mathbb Z^d)<1/2.
\]
Consequently, infinite connected clusters of resonant
sites arise in the high-dimensional symmetric
Anderson--Bernoulli model.
Such a phenomenon is particularly difficult to accommodate
within the framework of conventional multiscale analysis,
where resonant regions are typically relatively isolated
and can be separated from one another by suitable
nonresonant annuli.

The author's initial efforts were devoted to guiding the
LLM in exploring techniques capable of handling this
phenomenon, with the aim of proving localization results.
For instance, one possible objective was to establish
localization outside exceptional energy regions that
shrink as the coupling constant $\lambda$ tends to
infinity, in the spirit of \cite{Li22}.

\item
Despite a considerable period of sustained effort, these
attempts yielded little progress, even with the assistance
of the LLM.

The turning point came with OpenAI's resolution of the
Anderson conjecture \cite{OAI26}.
For the first time, there appeared to be a mechanism
capable of revealing the absolutely continuous spectrum
of the Anderson model in high dimensions.
This development gave the author the confidence to
question, for the first time, whether the localization
objectives pursued above were in fact correct. Indeed, with 
the help of \cite{OAI26}, the LLM can easily generate the corresponding
\textbf{absolute continuous spectrum result with weak disorder to Bernoulli potential}, and we did this thing in \textbf{October, 2026}. Since the Bernoulli potential tends to delocalization, we think this result is somehow trivial, and made it public in 

\medskip
{\small
\url{https://github.com/ShiheLiu/ABM/blob/main/anderson_bernoulli_weak_ac.pdf}
}
\medskip

With the assistance of the LLM, the author subsequently
carried out extensive numerical experiments.
The numerical evidence suggested that the
high-dimensional Anderson--Bernoulli model continued to
exhibit a tendency towards extended states even at very
large disorder.

The author therefore changed the direction of the
research and began to investigate the following question.
Could the absolutely continuous spectrum of the
high-dimensional Anderson--Bernoulli model persist
at arbitrarily large disorder?

\item
With this conjecture as the new objective, the author
continually refined the direction of the proof and
provided the LLM with a range of relevant papers to
guide its exploration. In the course of collaborating with a large language model (LLM), the author became familiar with the theory of quantum percolation and recognized a deep connection between the original problem and questions in this field. This insight subsequently led to the result on the existence of absolutely continuous spectrum for quantum percolation in high dimensions.
Through numerous rounds of interaction with the LLM,
guided by the considerations described above, the
results presented in this paper were eventually obtained.

\end{enumerate}

After obtaining these results, the author gained a partial
understanding of the main ideas underlying the proof
through further discussions with the LLM.
The proof has undergone multiple rounds of review by
the LLM.

In view of the importance of the problem, the author
has decided to make publicly available the present
version on the Hexagon website, which was generated by the LLM and has
undergone preliminary revisions by the author.
The author intends to prepare a more accessible and
readable exposition of the proof on the arXiv website and to develop a
deeper understanding of the arguments involved.

\section{A finite-volume criterion}\label{sec:terminal}

At a fixed energy we compare the true resolvent with an inverse
whose diagonal has been modified. We allow exceptional diagonal
entries of arbitrary magnitude. Subject to a lower bound on the
damping, these entries enter the comparison only through their
number.

\begin{lemma}\label{terminal:projection}
On a finite set \(\Lambda\) let \(K\) be real symmetric and \(D\)
real diagonal, with entries \(D_i\). For \(E\in\R\), \(0<t<1\)
and \(y\in\C^\Lambda\), write
\[
 R_t=(K+D-E-\ii t)^{-1},\qquad
 G=(K+\diag y-E)^{-1},\qquad h=\diag(-\Im y_i).
\]
Suppose there are sets \(B_{\fr},J\subset\Lambda\) and constants
\(c,\ct>0\) such that
\[
 h\succeq ct\Id,\qquad
 |y_i-D_i|\le\ct t\quad(i\notin B_{\fr}),\qquad
 \Im G_{ii}\ge c\quad(i\in J).
\]
If \(r=|B_{\fr}|\), there are \(c_1,\ct_1>0\) depending only on
\(c,\ct\) such that
\begin{equation}\label{terminal:fraction}
 \sum_i\min\{1,\Im(R_t)_{ii}\}\ \ge\
                       c_1\big(|J|-\ct_1r/t\big).
\end{equation}
The sets \(J,B_{\fr}\) and the diagonal \(y\) may depend on \(D,E\).
\end{lemma}

\begin{proof}
Since \(\Im(K+\diag y-E)=-h\prec0\), \(G\) exists. For
\(A_h=\sqrt h\,G\) the resolvent identity and the spectral theorem give
\begin{align*}
 A_h^*A_h&=G^*hG=(G-G^*)/(2\ii)=\Im G,\\
 \|\sqrt h\,G\sqrt h\|
   &=\big\|\big(h^{-1/2}(K+\diag(\Re y)-E)h^{-1/2}
                                     -\ii\Id\big)^{-1}\big\|\le1,\\
 \|A_h\|&\le \|\sqrt h\,G\sqrt h\|\|h^{-1/2}\|
                                                \le(ct)^{-1/2}.
\end{align*}
With \(\Delta=\diag y-D\) the resolvent identity takes the form
\[
  A_h=\sqrt h\,R_t-A_h(\Delta+\ii t)R_t .
\]
Let \(Q\) project onto the coordinates in \(B_{\fr}^c\). The ranges of
\(\sqrt h\,(\Id-Q)\) and \(A_h(\Id-Q)\) lie in the span of
\(e_j,A_he_j\), \(j\in B_{\fr}\). The orthogonal projection \(\Pi\)
onto this span has rank at most \(2r\), whence
\begin{align*}
 \sum_i\|\Pi A_he_i\|^2
   &=\|\Pi A_h\|_{\HS}^2
     \le \rank(\Pi)\|A_h\|^2\le\frac{2r}{ct},\\
 \big|\{i:\|\Pi A_he_i\|^2>c/2\}\big|
   &\le \frac2c\sum_i\|\Pi A_he_i\|^2\le\frac{4r}{c^2t}.
\end{align*}
For every \(i\in J\) outside the set in the last line,
\[
 \|(\Id-\Pi)A_he_i\|^2
      =\Im G_{ii}-\|\Pi A_he_i\|^2\ge c/2.
\]
Applying \(\Id-\Pi\) to the resolvent identity gives
\begin{align*}
 \sqrt{c/2}
 &\le\|(\Id-\Pi)
       \big(\sqrt h\,Q R_te_i-A_h Q(\Delta+\ii t)R_te_i\big)\|\\
 &\le \left(\sqrt{\ct t}+(ct)^{-1/2}(\ct+1)t\right)\|R_te_i\|.
\end{align*}
Here \(h_j\le\ct t\) on \(B_{\fr}^c\), since \(D\) is real.
As \(t\|R_te_i\|^2=\Im(R_t)_{ii}\), we obtain
\eqref{terminal:fraction} with \(\ct_1=4/c^2\) and
\(c_1=\min\{1,c/[2(\sqrt{\ct}+(\ct+1)/\sqrt c)^2]\}\).
\end{proof}

The left side of \eqref{terminal:fraction} depends only on the true
potential. Thus we may construct the auxiliary diagonal separately
at each energy and select the exceptional sites after observing the
sample.

\begin{proposition}\label{terminal:criterion}
Fix \(d\) and \(0<a<\infty\) in \eqref{overview:norm}. Let \(I\)
be a bounded interval, \(I'\subset I\) a deterministic Lebesgue
measurable set of positive measure and \(t_m\downarrow0\). For each large \(m\)
and each fixed \(E\in I'\), suppose that for an unbounded sequence
of periods \(N\) one can sample \(D\) with the Bernoulli product
law of \eqref{overview:norm} on the torus \(\Lambda\). Suppose
also that, except on an event of failure, one can jointly sample
\(y,J,B_{\fr}\) satisfying the hypotheses of
Lemma~\ref{terminal:projection} at \(t=t_m\), with \(c,\ct\)
independent of \(m,N,E\). On failure we count
\(J=B_{\fr}=\varnothing\) and retain \(D\).
Assume, at each such \(E\),
\begin{align}
 \liminf_{m\to\infty}\liminf_{N\to\infty}
             \E\frac{|J|}{V_{\vol}} &\ge c_2>0,\label{terminal:live}\\
 \lim_{m\to\infty}\limsup_{N\to\infty}
             \E\frac{|B_{\fr}|}{t_mV_{\vol}}&=0,\label{terminal:pending}
\end{align}
where \(c_2\) is independent of \(E\). Both period limits are along
the same sequence at each \(m,E\). Then almost surely
\[
 P_{\ac}(H;I)\ne0,\qquad |I'\setminus S_{\ac}(H)|=0
 \quad\text{on the infinite lattice}.
\]
\end{proposition}

\begin{proof}
We may take a Borel subset of \(I'\) of full measure in \(I'\).
For \(s\in\R\) let \(\chi(s)=\min\{1,\max\{s,0\}\}\). Translation
invariance of the law of \(D\) and \eqref{terminal:fraction} give
\[
 \E\chi(\Im(R_{t_m})_{00})=
 \frac{1}{V_{\vol}}\E\sum_i \chi(\Im(R_{t_m})_{ii})
 \ge c_1\left(\E\frac{|J|}{V_{\vol}}
          -\ct_1\E\frac{|B_{\fr}|}{t_m V_{\vol}}\right).
\]
On failure the corresponding pointwise inequality holds by
nonnegativity, so the expectation on the left includes all samples.
The choice of \(J\) can break translation invariance.

In both finite and infinite volume, \(\|K\|\le\sqrt{2d}\) and
\(\|D\|\le2a\), so the spectrum of \(K+D\) lies in \([-L,L]\)
with \(L=\sqrt{2d}+2a+1\). For fixed \(t>0\) the functions
\(s\mapsto t/((s-E)^2+t^2)\), \(E\in\overline I\), form a compact family in
\(C([-L,L])\). Given \(\epsilon>0\), polynomial approximation on a
finite net gives a degree bound \(k=k(t,\epsilon,L,I)\) such that
every member admits a real polynomial approximation of degree at most
\(k\) with error at most \(\epsilon\). The diagonal entry at the
origin of a polynomial of \(H\) of this degree uses only the signs
within \(k\) steps. Its law for \(N>2k+2\) agrees with that on
\(\Z^d\). For the infinite operator let
\[
 L_{i,m}(\omega,E)=\chi\big(\Im\langle e_i,
                        (H-E-\ii t_m)^{-1}e_i\rangle\big).
\]
Polynomial approximation at each energy gives measurability in
\(\omega\), hence joint measurability by continuity in \(E\). The
spectral theorem and the Lipschitz constant one of \(\chi\) give,
for \(N>2k(t_m,\epsilon,L,I)+2\),
\[
 \sup_{E\in I}\left|\E\chi(\Im(R_{t_m})_{00})
                       -\E L_{0,m}(\cdot,E)\right|\le2\epsilon .
\]
Taking the period limit at fixed \(m\) and then using
\eqref{terminal:live}--\eqref{terminal:pending} yields
\begin{equation}\label{terminal:im}
      \liminf_{m\to\infty}\E L_{0,m}(\cdot,E)\ge c_1c_2
                    \qquad(E\in I').
\end{equation}
No joint measurability in \(E\) of the auxiliary variables enters
this argument.

\paragraph{Removal of the singular part.}
For an individual sample write
\(\nu_i=f_i\,\dd E+\nu_{i,\mathrm s}\) and let
\(p_t(x)=t/(x^2+t^2)\). By the spectral theorem and the approximate identity property,
\begin{equation}\label{terminal:clip}
 L_{i,m}=\chi(p_{t_m}*\nu_i)\longrightarrow \chi(\pi f_i)
                            \quad\text{in }L^1(I,\dd E).
\end{equation}
To verify the convergence including the singular part, fix
\(\epsilon>0\) and choose
a compact null set \(F\) with \(\nu_{i,\mathrm s}(F^c)<\epsilon\)
and an open \(O\supset F\) with \(|O|<\epsilon\). Since \(\chi\) is
subadditive on \([0,\infty)\) and \(\int p_t=\pi\),
\begin{align*}
 0&\le\int_I\left[\chi(p_t*\nu_i)-\chi(p_t*f_i)\right]\,\dd E\\
  &\le |O|+\frac{|I|t\,\nu_{i,\mathrm s}(F)}{\dist(F,O^c)^2}
                            +\pi\nu_{i,\mathrm s}(F^c).
\end{align*}
The middle term is zero if \(F\) is empty. Letting \(t\downarrow0\)
and then \(\epsilon\downarrow0\) shows that the integral tends to
zero. For the density and any \(\delta>0\),
\begin{align*}
 \|p_t*f_i-\pi f_i\|_1
 &\le\int_{\R}p_t(x)\|f_i(\cdot-x)-f_i\|_1\,\dd x\\
 &\le\pi\sup_{|x|\le\delta}\|f_i(\cdot-x)-f_i\|_1
                +4\|f_i\|_1 t/\delta .
\end{align*}
Translation continuity in \(L^1(\R)\) and the Lipschitz bound for
\(\chi\) prove \eqref{terminal:clip} on taking \(t\downarrow0\)
and then \(\delta\downarrow0\).

To prove the assertion about the spectral projection, let
\(Y_i=\limsup_m\int_I L_{i,m}\,\dd E\).
The reverse Fatou lemma for random variables bounded by \(|I|\),
Fubini's theorem and Fatou's lemma in energy give
\[
 \E Y_0\ge\limsup_m\int_I\E L_{0,m}\,\dd E
     \ge\int_{I'}\liminf_m\E L_{0,m}\,\dd E\ge c_1c_2|I'|.
\]
For each sample, \eqref{terminal:clip} gives
\[
 Y_i=\int_I \chi(\pi f_i(E))\,\dd E\le\pi\nu_{i,\ac}(I),
 \qquad
 Y_i>0\ \Longleftrightarrow\ \nu_{i,\ac}(I)>0 .
\]
For each sample let \(S\) be a Borel null set carrying the
singular part of \(\nu_{\max}\) in \eqref{overview:carrier}.
Every vector spectral measure is absolutely continuous with
respect to \(\nu_{\max}\), so the spectral subspaces of \(S^c\)
and \(S\) are respectively absolutely continuous and singular.
It follows that
\[
 \|P_{\ac}(H;I)e_i\|^2=\|\ind_{I\setminus S}(H)e_i\|^2=\nu_{i,\ac}(I).
\]
Thus \(\{P_{\ac}(H;I)\ne0\}=\{\sup_iY_i>0\}\), a
translation-invariant event of positive probability.
For any invariant event \(A\) and cylinder \(B\) with
\(\PP(A\mathbin{\triangle}B)<\epsilon\), a translate \(B'\)
based on disjoint coordinates satisfies
\[
 |\PP(A)-\PP(A)^2|
 \le|\PP(A)-\PP(B\cap B')|+|\PP(B)^2-\PP(A)^2|\le4\epsilon.
\]
By cylinder approximation \(\epsilon\) is arbitrary, giving the
zero-one law and the first assertion.

\paragraph{The absolutely continuous carrier.}
For each sample the \(L^1(I)\) distance between \(L_{0,m}\)
and \(L_{0,l}\) tends to zero as \(\min(m,l)\to\infty\) by
\eqref{terminal:clip}. As the distance is measurable and bounded by \(|I|\), dominated
convergence makes \((L_{0,m})_m\) Cauchy in
\(L^1(\PP\times\dd E|_I)\). We may therefore choose a deterministic
subsequence \((m_k)\) with
\[
 \sum_k\E\int_I |L_{i,m_{k+1}}-L_{i,m_k}|\,\dd E<\infty
                    \qquad(i\in\Z^d),
\]
using translation invariance for the same choice at every site.
The pointwise functions \(L_i=\limsup_k L_{i,m_k}\) are jointly
measurable and covariant under translations. By Fubini the limits
exist at all sites for almost every pair \((\omega,E)\). In
particular, for almost every sample, \eqref{terminal:clip} identifies
\(L_i=\chi(\pi f_i)\) almost everywhere for all \(i\).

For almost every fixed \(E\in I'\), bounded convergence and
\eqref{terminal:im} give \(\E L_0(\cdot,E)\ge c_1c_2\).
The invariant event \(\{\sup_i L_i(\cdot,E)>0\}\) thus has
probability one. Fubini in the other order and
\eqref{overview:carrier} give \(|I'\setminus S_{\ac}(H)|=0\)
for almost every sample.
\end{proof}

\section{Coherence and changes of coordinates}\label{sec:algebra}

Fix \(E\in\R\) and a real symmetric matrix \(K\) on a finite
set \(\Lambda\). We prescribe the diagonal Green function at each
active site by a mixture of its two possible responses. The
proportions in this mixture are numerical coordinates and need
only approximate the conditional probabilities.

\subsection{The diagonal equations}
Let \(b\ge1\) and fix a compact subset \(\mathcal K\) of
\(\C_-=\{z\in\C:\Im z<0\}\). At each site \(i\) of an active
set \(J\subset\Lambda\) assign a real report \(-1<\mu_i<1\)
and a cavity variable \(\kappa_i\in\mathcal K\). Define the
variance \(t_i\) and the remaining coordinates by
\begin{equation}\label{algebra:coords}
\begin{aligned}
 t_i&=1-\mu_i^2,&
 k_i&=\kappa_i+b(1-\mu_i),&
 R_i&=\kappa_i(\kappa_i+2b),\\
 p_i&=b/k_i,&
 A_i&=1+2\mu_i p_i-t_i p_i^2=R_i/k_i^2,&
 \sqrt{A_i}&=\sqrt{R_i}/k_i,\\
 y_i&=b(1+\mu_i-t_i p_i)
       =b(1+\mu_i)\kappa_i/k_i,&
 h_i&=-\Im y_i=b t_i\Im p_i,&
 \varrho_i&=\Im p_i/|A_i|.
\end{aligned}
\end{equation}
We take \(\sqrt{R_i}=\sqrt{\kappa_i}\sqrt{\kappa_i+2b}\), with
the argument of each radicand in \((-\pi,0)\). This makes
\(\sqrt{A_i}\) analytic in \(\kappa_i\) and rational in \(\mu_i\).
For scalar arguments write \(y(\kappa,v)=b(1+v)\kappa/(\kappa+b(1-v))\),
so \(y_i(\kappa,\mu)=y(\kappa_i,\mu_i)\) for vector arguments.
Complete \(y\) on \(J^c\) by any values with \(h_i=-\Im y_i\ge0\)
for which \(K-E+\diag y\) is invertible. Define
\begin{equation}\label{algebra:B}
 \begin{aligned}
 G&=(K-E+\diag y)^{-1},&
 B&=b\sqrt A\,G_{JJ}\sqrt A,\qquad W=\off B,\\
 \mathcal R_\kappa(\mu)&=\diag p-B,&
 e_i^{\mathrm{def}}&=p_i-B_{ii}.
 \end{aligned}
\end{equation}
Changing the signs of all \(\sqrt{A_i}\) together leaves \(B\)
unchanged. The superscript on the scalar defect distinguishes it from the
coordinate vector \(e_i\). The state is \emph{coherent} on \(J\)
if \(e_i^{\mathrm{def}}=0\) there. For constant cavity \(c\) on
the full lattice we also write \(Q=\mathcal R_c(\mu)\).

The coordinate estimates below are uniform in \(b\), the dimension
and the size of the matrix, with constants depending on \(\mathcal K\).
With \(\mathfrak l_i=1-\mu_i+b^{-1}\) we have
\begin{equation}\label{algebra:compact}
\begin{aligned}
 &|k_i|\asymp b\mathfrak l_i,\quad |R_i|\asymp b,\quad
 |p_i|\asymp\mathfrak l_i^{-1},\quad
 \Im p_i\asymp |A_i|\asymp 1/(b\mathfrak l_i^2),\\
 &\varrho_i=\frac{b(-\Im\kappa_i)}{|R_i|}\asymp1,\qquad
 t_i|p_i|+t_i|A_i|+|A_i/p_i|\le \ct,\\
 & h_i\asymp t_i(1+|y_i|^2)\asymp t_i/\mathfrak l_i^2,\qquad
 c_*t_i\le h_i\le \ct/t_i .
\end{aligned}
\end{equation}
Indeed \(-\Im\kappa_i\) is bounded away from zero, so
\(|\kappa_i+x|\asymp1+x\) for \(x\ge0\). Substitution of
\(x=b(1-\mu_i),2b\) gives the first line, since
\(\Im p_i=b(-\Im\kappa_i)/|k_i|^2\). The remaining bounds use
\[
 t_i\le2\mathfrak l_i,\qquad b\mathfrak l_i\ge1,\qquad
 1+|y_i|\asymp 1+\frac{1+\mu_i}{\mathfrak l_i}
               =\frac{2+b^{-1}}{\mathfrak l_i}.
\]

The identity \(\kappa_i+y_i=R_i/k_i=b A_i/p_i\) gives the equivalence
\begin{equation}\label{algebra:cavity}
  B_{ii}=p_i\quad\Longleftrightarrow\quad
  G_{ii}\ne0\ \text{ and }\ F_i:=1/G_{ii}-y_i=\kappa_i.
\end{equation}
If \(G_{ii}\ne0\), the complementary principal block \(L_i\)
of \(K-E+\diag y\) is invertible by the cofactor formula. Writing
\(\bar i\) for the complementary index set gives the Schur complement
\[
 F_i=K_{ii}-E-K_{i\bar i}L_i^{-1}K_{\bar i i},
\]
which is independent of \(y_i\) with the rest of the matrix fixed.
If all \(h_j>0\), invertibility of \(L_i\) and hence \(G_{ii}\ne0\)
hold automatically. At a positive report \(G_{ii}\) can be small
even near coherence. Nevertheless \(|p_i|\gtrsim1\) uniformly,
so for \(|e_i^{\mathrm{def}}|\) small we may write
\begin{equation}\label{algebra:physicalerror}
 F_i-\kappa_i
 =bA_i\left(\frac{1}{p_i-e_i^{\mathrm{def}}}-\frac1{p_i}\right)
 =\frac{R_i}{b}\frac{e_i^{\mathrm{def}}}{1-e_i^{\mathrm{def}}/p_i}.
\end{equation}

\begin{lemma}[Terminal reports]\label{terminal:values}
Let \(a\ge1\), \(0<t\le 1/2\) and \(b=a/\sqrt{1-t}\). At a site
with \(\mu_i=X_i\sqrt{1-t}\), \(X_i\in\{-1,1\}\), one has
\[
 |y_i-a(1+X_i)|\le\ct_{\mathcal K,a}t,\qquad
 \Im G_{ii}\ge c_{\mathcal K,a}>0\quad\text{if the site is coherent}.
\]
At any site using \eqref{algebra:coords} with \(t_i\ge t\), irrespective
of its sign or coherence,
\begin{equation}\label{terminal:height}
                 h_i\ge c_{\mathcal K}t .
\end{equation}
\end{lemma}

\begin{proof}
The height bound \eqref{terminal:height} follows from
\eqref{algebra:compact}. Since
\(b\mu_i=aX_i\), \(|b-a|\le2at\) and \(|k_i|\ge|\Im\kappa_i|\),
\[
 |y_i-a(1+X_i)|=\left|b-a-\frac{b^2t}{k_i}\right|
                   \le 2at+\frac{2a^2t}{|\Im\kappa_i|}.
\]
At a coherent site
\begin{equation}\label{algebra:mixture}
 G_{ii}=\frac{k_i}{R_i}
      =\frac{1-\mu_i}{2\kappa_i}
                     +\frac{1+\mu_i}{2(\kappa_i+2b)}.
\end{equation}
As \(b\le\sqrt2\,a\), the convex combination in
\eqref{algebra:mixture} gives
\[
 \Im G_{ii}\ge
 \frac{\min_{\kappa\in\mathcal K}(-\Im\kappa)}
 {(\max_{\kappa\in\mathcal K}|\kappa|+2\sqrt2\,a)^2}>0 .
\]
Only positivity at each fixed finite \(a\) is needed. The same
conclusions hold for \(0<a<1\) with an \(a\)-dependent height
constant as well, since
\[
 h_i=\frac{b^2t_i(-\Im\kappa_i)}{|\kappa_i+b(1-\mu_i)|^2}
 \ge \frac{a^2t_i\min_{\mathcal K}(-\Im\kappa)}
           {(\max_{\mathcal K}|\kappa|+2\sqrt2\,a)^2}. \qedhere
\]
\end{proof}

\subsection{The Ward identity and conductances}

\begin{lemma}\label{algebra:ward}
Write \(h=\diag(-\Im y)\) on all of \(\Lambda\). Then
\[
 \Im G=G^*hG=GhG^*,\qquad
 \|\sqrt h\,G\sqrt h\|\le1,\qquad I+2\ii\sqrt h\,G\sqrt h
        \ \text{is unitary}.
\]
In particular, for the principal block in \eqref{algebra:B},
\begin{equation}\label{algebra:optical}
 \|\sqrt t\,\mathcal R_\kappa(\mu)\sqrt t\|
 +\|\sqrt t\,B\sqrt t\|\le \ct,\qquad
 \sum_{j\in J} t_j \varrho_j |(\mathcal R_\kappa(\mu))_{ij}|^2
                  \le \varrho_i+\ct |e_i^{\mathrm{def}}| .
\end{equation}
\end{lemma}

\begin{proof}
The two factorizations of \(G-G^*\) using
\((G^{-1})^*-G^{-1}=2\ii h\) give the Ward identity. For
\(Z=\sqrt h\,G\sqrt h\) it implies
\[
 (\Id+2\ii Z)^*(\Id+2\ii Z)=\Id-4\Im Z+4Z^*Z=\Id,
 \qquad 2\|Z\|\le\|\Id+2\ii Z\|+1=2 .
\]
This argument allows zero damping on \(J^c\). Since
\(h_i=bt_i|A_i|\varrho_i\) for \(i\in J\),
\[
 \|\sqrt t\,B\sqrt t\|
 \le \max_{i\in J}\frac{bt_i|A_i|}{h_i}\|Z\|
 \le \max_{i\in J}\varrho_i^{-1},
 \qquad \|\sqrt t\,(\diag p)\sqrt t\|\le\max_{i\in J}t_i|p_i|.
\]
Equation \eqref{algebra:compact} bounds both maxima.
Using only the \(i\)-th diagonal of \(\Im G\) yields
\[
              \sum_{j\in J} t_j\varrho_j |B_{ij}|^2
                \le |A_i|\Im(B_{ii}/A_i),
\]
with equality for \(J=\Lambda\). Replacing \(B_{ii}\) by
\(p_i-e_i^{\mathrm{def}}\) and correcting the diagonal on the left gives
the upper bound
\[
  \varrho_i-|A_i|\Im(e_i^{\mathrm{def}}/A_i)
                  +2t_i\varrho_i\Re(\bar p_i e_i^{\mathrm{def}}).
\]
Here \(\Im(p_i\bar A_i)=(1+t_i|p_i|^2)\Im p_i\) by
\eqref{algebra:coords}. As \(t_i\varrho_i|p_i|\lesssim1\), the row
bound in \eqref{algebra:optical} follows.
\end{proof}

Suppose \(t_i\asymp T\) on \(J\). The conductances \(C_{ij}\)
on the full set of sites and their row sums \(M_i\) will be used
together with two symmetric kernels on \(J\),
\begin{equation}\label{algebra:kernels}
 \begin{aligned}
 C_{ij}&=\ind_{\{i\ne j\}}h_i h_j|G_{ij}|^2/T,&M_i&=\sum_{j\in\Lambda}C_{ij},\\
 P_{ij}&=\sqrt{t_i t_j}|W_{ij}|^2,&
 \mathcal P_{ij}&=\sqrt{t_i t_j}W_{ij}^2 .
 \end{aligned}
\end{equation}
The kernel \(P\) has nonnegative entries and \(\mathcal P\)
retains the phases. Let \(M_J=\diag(M_i)_{i\in J}\) and
\(v_i=\sqrt{M_i}\) for \(i\in J\). At coherence,
\begin{equation}\label{algebra:masses}
 M_i=\frac{t_i}T \varrho_i^2\asymp1\quad(i\in J),\qquad
 P=M_J^{-1/2} C_{JJ} M_J^{-1/2},\qquad Pv\le v.
\end{equation}
In fact for \(i\in J\),
\begin{align*}
 T M_i
  &=h_i\Im G_{ii}-h_i^2 |G_{ii}|^2\\
  &=t_i \varrho_i |A_i|\Im(B_{ii}/A_i)-t_i^2\varrho_i^2 |B_{ii}|^2\\
  &=t_i\big(\varrho_i^2+O(|e_i^{\mathrm{def}}|+t_i|e_i^{\mathrm{def}}|^2)\big).
\end{align*}
The last equality uses \(\Im(p_i\bar A_i)=(1+t_i|p_i|^2)\Im p_i\)
and \(t_i|p_i|\lesssim1\). Substituting \(h_i=bt_i|A_i|\varrho_i\) into
\(C_{ij}\) gives the second identity in \eqref{algebra:masses},
whence \((Pv)_i=M_i^{-1/2}\sum_{j\in J}C_{ij}\le v_i\).
By Cauchy--Schwarz, for \(f\in\C^J\),
\[
 \|\mathcal P f\|_2^2\le\|P|f|\|_2^2
 \le\sum_i v_i\sum_jP_{ij}|f_j|^2/v_j\le\|f\|_2^2 .
\]
Both kernels are contractions. Extending \(f\) by zero on \(J^c\)
gives the identity
\begin{equation}\label{algebra:dirichlet}
 \mathscr E(f)=\tfrac12\sum_{i,j\in\Lambda}C_{ij}|f_i-f_j|^2
       =\langle\sqrt{M_J}f,(I-P)\sqrt{M_J}f\rangle .
\end{equation}
Thus edges from \(J\) to \(J^c\) contribute to the Dirichlet form.

\subsection{Changes of reports and cavities}

\begin{lemma}\label{algebra:move}
Keep the cavity variables and exterior fixed and change the real
reports on \(J\) from \(\mu\) to \(\mu+\Delta\).
Suppose both inverses exist and the reports stay in \((-1,1)\).
Put \(S=I-\diag(p)\Delta\), with \(\Delta\) used as a diagonal matrix.
Writing primes for the new state and \(\mathcal R=\mathcal R_\kappa(\mu)\),
we have
\begin{equation}\label{algebra:mobius}
 \begin{gathered}
 p'=p/S,\qquad
 \sqrt{A'}=\sqrt A/S,\qquad y'-y=bA\Delta/S,\\
 \mathcal R'=(I-\mathcal R\Delta)^{-1}\mathcal R
             =\mathcal R(I-\Delta\mathcal R)^{-1}.
 \end{gathered}
\end{equation}
In products of diagonal factors the quotients are entrywise.
\end{lemma}

\begin{proof}
Since \(k'_i=k_i-b\Delta_i=k_i S_i\) and
\(\Im k_i'=\Im\kappa_i<0\), the diagonal \(S\) is invertible.
The fixed branch in \eqref{algebra:coords} gives the formula
for \(\sqrt{A'}\), and
\[
 y'_i-y_i=b\kappa_i\Delta_i
             \frac{k_i+b(1+\mu_i)}{k_i k'_i}
           =b A_i\Delta_i/S_i .
\]
By the resolvent identity on \(J\),
\[
 B'=S^{-1}(I+B\Delta S^{-1})^{-1}B S^{-1}
       =(I-\mathcal R\Delta)^{-1}B S^{-1}.
\]
Indeed \((I+B\Delta S^{-1})S=I-\mathcal R\Delta\). By
\(\det(I+UV)=\det(I+VU)\) we have
\[
 \det(I+B\Delta S^{-1})=\det(I+G\,\diag(y'-y))
                         =\frac{\det G}{\det G'}\ne0.
\]
Treating \(p\) as a diagonal matrix gives
\[
 (I-\mathcal R\Delta)(p'-B')
   =(p-\mathcal R\Delta p-B)S^{-1}
   =\mathcal R S S^{-1}=\mathcal R ,
\]
which proves \eqref{algebra:mobius} by symmetry.
\end{proof}

For a change of size \(\Delta_z\) at a single site \(z\),
Lemma~\ref{algebra:move} gives
\begin{equation}\label{algebra:single}
 \mathcal R'_{ij}-\mathcal R_{ij}
     =\frac{\Delta_z}{1-\Delta_z\mathcal R_{zz}}\,
                          \mathcal R_{iz}\mathcal R_{zj}.
\end{equation}
In particular \((1-\Delta_z\mathcal R_{zz})^{-1}
 =1+\Delta_z\mathcal R'_{zz}\).
If the starting state is coherent, \(\mathcal R=-W\), so that
\begin{equation}\label{algebra:singlecoh}
   e_i^{\mathrm{def}\,\prime}=\Delta_z W_{iz}^2,\qquad
   W'_{ij}=W_{ij}-\Delta_z W_{iz}W_{zj}\quad (i\ne j).
\end{equation}
All off-diagonal entries in row \(z\) remain unchanged.

The next identity describes the correction of the diagonal defect.
We keep the subscript \(x\) on its diagonal factors to distinguish
them from the signs and the physical potentials.

\begin{lemma}\label{algebra:reset}
Keep the reports and the exterior diagonal fixed. For \(x\in\C^J\)
of sufficiently small maximum norm, define the new cavities on \(J\)
by \(p_i'=p_i+A_i x_i\). With
\[
 U=I-tp x,\qquad D_x=\sqrt{A'}/\sqrt A,\qquad X_x=t x U^{-1}
\]
one has
\begin{align}
 \kappa_i'-\kappa_i
  &=-\frac{R_i}{b}\frac{x_i}{1+(A_i/p_i)x_i},
    &y'_i-y_i&=-bt_i A_i x_i, \label{algebra:kreset}\\
 \mathcal R'&=x U^{-1}
      +D_x U^{-1}\mathcal R(I+X_x\mathcal R)^{-1}U^{-1}D_x .
                                                     \label{algebra:rreset}
\end{align}
Here \(x\) also denotes its diagonal matrix. The domain of \(x\)
can be chosen uniformly for the given compact set. At \(x=0\),
the derivative of the new defect satisfies
\begin{equation}\label{algebra:jacobian}
 \partial_{x_j}e_i^{{\mathrm{def}}\,\prime}
   =
 \begin{cases}
     1+2\mu_i e_i^{\mathrm{def}}-t_i(e_i^{\mathrm{def}})^2,& i=j,\\
     -t_j W_{ij}^2,&i\ne j.
 \end{cases}
\end{equation}
Thus at a coherent state multiplication by \(\sqrt t\) on the left
and by \(1/\sqrt t\) on the right gives \(I-\mathcal P\).
\end{lemma}

\begin{proof}
As \(\kappa_i'-\kappa_i=b(1/p_i'-1/p_i)\) and
\(b A_i/p_i^2=R_i/b\), \eqref{algebra:coords} gives
\eqref{algebra:kreset}. The new cavities remain in a slightly
larger compact set by \(|R_i|/b+|A_i/p_i|\le\ct\).
Expanding \(A'=1+2\mu p'-t(p')^2\) gives
\begin{equation}\label{algebra:Dx}
 D_x^2=I+2(\mu-tp)x-t A x^2,\qquad
 D_x^2p U^{-1}-p'=-xU^{-1}.
\end{equation}
Since \(|y'_i-y_i|\le \ct h_i|x_i|\), the physical resolvent exists for
small \(x\) by Lemma~\ref{algebra:ward} and a Neumann series.
The restricted resolvent identity gives
\[
 \begin{split}
 B'&=D_x B(I-t x B)^{-1}D_x\\
   &=D_x\left[p U^{-1}
       - U^{-1}\mathcal R(I+X_x\mathcal R)^{-1}U^{-1}\right]D_x .
 \end{split}
\]
For the second line factor \(I-t x B=U(I+X_x\mathcal R)\)
and use \(I+pX_x=U^{-1}\). The inverse exists also by
\eqref{algebra:optical}, since
\[
 \|t^{-1/2}X_x\mathcal R\,t^{1/2}\|
 \le\|X_x/t\|\|\sqrt t\,\mathcal R\sqrt t\|
 \lesssim\|x\|_\infty .
\]
Subtracting \(B'\) from \(p'\) and applying \eqref{algebra:Dx}
proves \eqref{algebra:rreset}. Differentiation at zero gives
\[
 \partial_{x_j}(p'_i-B'_{ii})
   =\ind_{\{i=j\}}\big[A_i-2(\mu_i-t_i p_i)B_{ii}\big]
                              -t_j B_{ij}B_{ji}.
\]
Since \(B^{\trp}=B\) and \(A_i-2(\mu_i-t_i p_i)p_i-t_i p_i^2=1\),
substitution of \(B_{ii}=p_i-e_i^{\mathrm{def}}\) yields
\eqref{algebra:jacobian}.
\end{proof}

A related derivative uses \(\kappa\) itself. When \(G_{ii}\ne0\),
\(\partial_{\kappa_i}F_i=0\) and for \(i\ne j\)
\begin{equation}\label{algebra:cavder}
  \partial_{\kappa_j}F_i
       =\frac{t_j W_{ij}^2}{G_{ii}^2 A_i R_j},
 \qquad
  \sum_{j\in J}|\partial_{\kappa_j} F_i|\,(-\Im\kappa_j)
                  \le-\Im F_i .
\end{equation}
Indeed \(\partial_{\kappa_j}y_j=b^2t_j/k_j^2=b^2t_j A_j/R_j\)
and \(\partial_{\kappa_j}G_{ii}=-G_{ij}^2\partial_{\kappa_j}y_j\).
This gives the first formula by \eqref{algebra:B}. Moreover,
\(|\partial_{\kappa_j}y_j|(-\Im\kappa_j)=h_j\), so
\[
 \sum_j|\partial_{\kappa_j}F_i|(-\Im\kappa_j)
 =\frac{\sum_{j\in J\setminus\{i\}} h_j |G_{ij}|^2}{|G_{ii}|^2}
 \le\frac{\Im G_{ii}-h_i|G_{ii}|^2}{|G_{ii}|^2}=-\Im F_i
\]
by Lemma~\ref{algebra:ward}.

\begin{lemma}[Uniform perturbation bounds]\label{algebra:analytic}
Suppose \(t_i\asymp T\le1\) on \(J\) and
\(\|\mathcal R\|_{\max}\le \ct_0\), where
\(\mathcal R=\mathcal R_\kappa(\mu)\). For a sufficiently small fixed
ball in the maximum norm the change in Lemma~\ref{algebra:reset}
is analytic and satisfies
\begin{equation}\label{algebra:pert}
 \begin{aligned}
  &\|\mathcal R'-\mathcal R\|_{\max}
       +\sqrt T\sup_i\|(\mathcal R'-\mathcal R)_{i,:}\|_2
       +T\|\mathcal R'-\mathcal R\|\le\ct\|x\|_\infty,\\
  &\|G'-G\|\le\ct\|G\|\,\|x\|_\infty.
 \end{aligned}
\end{equation}
The same estimates hold with \(\|z\|_\infty\) on the right for
\(z=\kappa'-\kappa\). The first two derivatives of the defect vector in either variable
are uniformly bounded in the maximum norm on a smaller ball. When
the initial defect is sufficiently small in maximum norm, this is
also true of the vector \(F\) in \eqref{algebra:cavity}.
\end{lemma}

\begin{proof}
The two variables are analytically equivalent on fixed balls by
\eqref{algebra:kreset}, since \(|R_i|/b\asymp1\) and
\(|A_i/p_i|\lesssim1\). Write \(F_x=D_xU^{-1}\) and
\(Z=X_x(I+\mathcal R X_x)^{-1}\). Equations
\eqref{algebra:optical}, \eqref{algebra:rreset} and \eqref{algebra:Dx}
give
\[
 \mathcal R'=x U^{-1}+F_x(\mathcal R-\mathcal R Z\mathcal R)F_x,
 \qquad
 \|F_x-I\|\lesssim\|x\|_\infty,\qquad \|Z\|\lesssim T\|x\|_\infty .
\]
For the middle product, symmetry and \eqref{algebra:optical} give
\begin{align*}
 |(\mathcal R Z\mathcal R)_{ij}|
 &\le\|\mathcal R_{i,:}\|_2\,\|Z\|\,\|\mathcal R_{j,:}\|_2
                  \lesssim T^{-1}\|Z\|,\\
 \|(\mathcal R Z\mathcal R)_{i,:}\|_2
 &\le\|\mathcal R_{i,:}\|_2\,\|Z\|\,\|\mathcal R\|
                  \lesssim T^{-3/2}\|Z\|,\\
 \|\mathcal R Z\mathcal R\|&\lesssim T^{-2}\|Z\|.
\end{align*}
Together with \(\|\mathcal R\|_{\max}\le\ct_0\) and the bound
on \(F_x-I\), this proves the first line of \eqref{algebra:pert}.
For the second write \(y'-y=\sqrt h\,D_0\sqrt h\) with \(D_0=0\)
on the exterior. By \eqref{algebra:kreset} and
\eqref{algebra:compact}, \(\|D_0\|\lesssim\|x\|_\infty\), whereas
\(\|G\sqrt h\|^2=\|\sqrt h\,G\|^2=\|\Im G\|\le\|G\|\).
Consequently
\[
 \|G'-G\|=\|G\sqrt h\,D_0(I+\sqrt h\,G\sqrt h\,D_0)^{-1}\sqrt h\,G\|
       \le\|G\|\frac{\|D_0\|}{1-\|D_0\|}.
\]
For small initial defect \eqref{algebra:physicalerror} bounds \(F\)
on a fixed ball. Cauchy's estimates on complex lines in unit
directions and polarization of the quadratic derivative give the
last assertions, with constants independent of \(|J|\).
\end{proof}

\subsection{Composition and compression of variance changes}

When reports are updated at different times their variances change
by different factors. For a positive diagonal \(w\le I\) and a
symmetric matrix \(B\) satisfying \(\|I-w\|\|B\|<1\) define
\begin{equation}\label{algebra:gamma}
 \Gamma_w(B)=\sqrt w\,B(I-(I-w)B)^{-1}\sqrt w
            =\sqrt w\,(I-B(I-w))^{-1}B\sqrt w .
\end{equation}
Here the diagonal entries of \(w\) are ratios of variances. For a
common ratio \(r\) we write \(\Gamma_r=\Gamma_{rI}\). We retain
the diagonal of the transformed matrix. The two expressions in
\eqref{algebra:gamma} agree term by term in the Neumann series.

\begin{lemma}\label{algebra:composition}
Suppose that \(P\) is real symmetric with nonnegative entries
and \(Pv\le v\) for \(v>0\). If \(B\) is complex symmetric and
\(|B_{ij}|\le P_{ij}\), then
\[
 |\Gamma_w(B)_{ij}|\le\Gamma_w(P)_{ij},\qquad
 \Gamma_w(P)\sqrt w\,v\le\sqrt w\,v,\qquad
 \|\Gamma_w(B)\|\le1.
\]
Writing \(w_0=w|_{J'}\) for restriction to a coordinate set \(J'\),
one has
\(\Gamma_{w_0}(P_{J'J'})\le[\Gamma_w(P)]_{J'J'}\) entrywise.
For \(0\le h\le1\), \(\Re B\preceq hI\) implies
\(\Re\Gamma_w(B)\preceq hI\).
\end{lemma}

\begin{proof}
The weighted Schur test gives \(\|B\|\le\|P\|\le1\).
In the series for \(P(I-(I-w)P)^{-1}\) all terms have nonnegative
entries. Restricting the intermediate indices gives the compression
inequality and taking absolute values gives the domination.
As \((I-(I-w)P)v\ge wv\), the nonnegative inverse gives
\[
 \Gamma_w(P)\sqrt w\,v=\sqrt w\,P(I-(I-w)P)^{-1}wv
             \le\sqrt w\,Pv\le\sqrt w\,v .
\]
Thus the Schur test applies again with weight \(\sqrt w\,v\).

For \(D=I-w>0\),
\[
 \Gamma_w(B)=\sqrt{w/D}\,
           \big[(I-\sqrt D B\sqrt D)^{-1}-I\big]\sqrt{w/D}.
\]
If \(A=\Re H>0\), factor \(H=\sqrt A(I+\ii C)\sqrt A\) with \(C\)
Hermitian. Then
\(\Re H^{-1}=A^{-1/2}(I+C^2)^{-1}A^{-1/2}\preceq A^{-1}\).
For \(H=I-\sqrt D B\sqrt D\) this gives
\[
 \Re\Gamma_w(B)\preceq\Gamma_w(hI)
     =hw(I-hD)^{-1}\preceq hI
\]
since \(I-hD\succeq w\). Continuity includes \(D\ge0\).
\end{proof}

\begin{lemma}[Order and composition]\label{windows:order}
For real symmetric \(B\) under the norm condition of
\eqref{algebra:gamma},
\begin{equation}\label{windows:compress}
 \sqrt w\,B\sqrt w\preceq\Gamma_w(B),\qquad
 \Gamma_{w_0}(B_{J'J'})\preceq[\Gamma_w(B)]_{J'J'} .
\end{equation}
For any symmetric contraction \(P\), real or complex, let
\(0<w\le Q\le I\) be diagonal, \(w'=w Q^{-1}\) and \(\Pi=\Gamma_Q(P)\).
Then
\begin{align}
 \Gamma_{w'}(\Pi)&=\Gamma_w(P),\label{windows:compose}\\
 \sqrt{w'}(I-\Pi(I-w'))^{-1}
 &=L U,\quad
 L=\sqrt w\,(I-P(I-w))^{-1},\quad
 U=(I-P(I-Q))Q^{-1/2} . \label{windows:LU}
\end{align}
If \(w\ge rI\) with \(r>0\), then \(\|L\|\le\sqrt{2/r}\).
\end{lemma}

\begin{proof}
With \(D=I-w\), the difference in the first inequality of
\eqref{windows:compress}, after removal of the outer factors
\(\sqrt w\), is
\[
 B\sqrt D\,(I-\sqrt D B\sqrt D)^{-1}\sqrt D B\succeq0 .
\]
If \(D>0\), use the expression for \(\Gamma_w(B)\) in the previous
proof. For \(H=I-\sqrt D B\sqrt D>0\) and \(f\) supported on \(J'\),
completion of the square gives
\[
 \langle f,H^{-1}f\rangle
 =\sup_z(2\Re\langle f,z\rangle-\langle z,Hz\rangle)
 \ge\langle f_{J'},H_{J'J'}^{-1}f_{J'}\rangle
\]
by restricting \(z\) to \(J'\). This proves the second inequality,
including \(D\ge0\) by continuity.

For \(w\ge rI\), \(r>0\), and any contraction \(P\), the vector
\(u=(I-PD)^{-1}f\) satisfies
\(\|u\|\le r^{-1}\|f\|\) and
\[
 \|\sqrt w\,u\|^2\le\|u\|^2-\|Du\|^2
 \le\|u\|^2-\|u-f\|^2\le 2\|u\|\|f\|.
\]
This gives \(\|L\|\le\sqrt{2/r}\). Moreover, if
\(y=P(\sqrt w f+Dy)\), then
\(y=(I-PD)^{-1}P\sqrt w f\) and
\[
 \|y\|^2\le\|\sqrt w f+Dy\|^2\le\|f\|^2+\|\sqrt D y\|^2.
\]
The last inequality holds coordinatewise by Cauchy--Schwarz with
\(w_i+D_i=1\). Hence \(\|\Gamma_w(P)f\|=\|\sqrt w\,y\|\le\|f\|\).
In particular \(\Pi\) is a contraction, so all inverses in
\eqref{windows:compose}--\eqref{windows:LU} exist.
For invertible \(P\) the composition rule can also be read off
from
\[
 \Gamma_w(P)^{-1}=I+w^{-1/2}(P^{-1}-I)w^{-1/2}.
\]
For general \(P\), writing \(D_Q=I-P(I-Q)\) gives
\[
 I-\Pi(I-w')
   =\sqrt Q\,D_Q^{-1}\big(D_Q-P(Q-w)\big)Q^{-1/2}
   =\sqrt Q\,D_Q^{-1}\big(I-P(I-w)\big)Q^{-1/2}.
\]
Inverting and multiplying on the left by \(\sqrt{w'}\) yields
\eqref{windows:LU}. Multiplying further on the right by
\(\Pi\sqrt{w'}\) yields \eqref{windows:compose}.
\end{proof}

\section{Random observations at decreasing variances}\label{sec:marks}

\subsection{The underlying probability space}

Fix a real energy \(E\), a torus \(\Lambda\), a finite \(a\ge1\)
and a terminal index \(m\ge1\). The variance at the beginning of
layer \(n\) and the magnitude of its report are given by
\begin{equation}\label{marks:grid}
 A=10^{14},\qquad q=3/4,\qquad T_n=d^{-A}q^n,\qquad
 \mathfrak v_n=\sqrt{1-T_n},\qquad b=a/\mathfrak v_m .
\end{equation}
The exponent \(A\) is fixed throughout the construction. The estimates
of this section hold for any fixed \(1/2<q<1\). We use the value
in \eqref{marks:grid} in all subsequent sections. The
sequence \(T_n\) is defined for all \(n\ge0\), although the
observations stop at \(m\). We take \(d\) sufficiently large,
in particular \(T_0\le1/8\). The weights \(\mathfrak w_l\)
of marks at times \(0\le l<m\) are chosen so that the remaining
weight at a site at time \(0\le n\le m\) is
\(z_n=\sum_{n\le l<m}\mathfrak w_l=(\mathfrak v_m-\mathfrak v_n)/(\mathfrak v_m+\mathfrak v_n)\).
Thus
\begin{equation}\label{marks:weights}
 \begin{aligned}
 z_n&=\frac{T_n-T_m}{(\mathfrak v_m+\mathfrak v_n)^2}\le\ct T_n,\qquad z_m=0,\\
 \mathfrak w_n&=z_n-z_{n+1}
   =\frac{2\mathfrak v_m(\mathfrak v_{n+1}-\mathfrak v_n)}{(\mathfrak v_m+\mathfrak v_n)(\mathfrak v_m+\mathfrak v_{n+1})}
   \asymp T_n-T_{n+1}.
 \end{aligned}
\end{equation}
All sums of label weights are restricted to \(0\le l<m\).
We impose exclusions between marks at nearby sites using the
neighborhoods
\begin{equation}\label{marks:geometry}
 \beta=d^{-100},\quad
 R_n^{\mathrm{mark}}=\left\lfloor\frac{T_n^{-\beta/d}-1}{2}\right\rfloor,
 \qquad \mathcal N_n(i)=B_{40}(i)\cup Q_{R_n^{\mathrm{mark}}}(i).
\end{equation}
These neighborhoods are symmetric, increasing in \(n\), and satisfy
\[
 |\mathcal N_n(i)|\le\sum_{k=0}^{40}(2d)^k+
                    (2R_n^{\mathrm{mark}}+1)^d
              \le\ct d^{40}+T_n^{-\beta}.
\]
Here the fixed ball uses graph distance and the variable cube
uses maximum coordinate distance.

On \(\Lambda\times\{0,\ldots,m-1\}\) join distinct labels
\((i,n),(j,l)\) when \(j\in\mathcal N_{\min(n,l)}(i)\).
Let \(\mathfrak D\) be an independent set of this graph sampled with law
\[
 \PP(\mathfrak D=D')=
 \frac{\prod_{(i,n)\in D'}\mathfrak w_n}
 {\sum_{D''\ \mathrm{independent}}\prod_{(j,l)\in D''}\mathfrak w_l}
 \qquad (D'\text{ independent}).
\]
The empty product is one. At most one time can occur at each site.
Independently of \(\mathfrak D\), sample a field \(\sigma\) of
independent fair signs and a separate family of independent uniform
permutations for ordering observations. We call a label occupied if
it lies in \(\mathfrak D\). Define the target signs by
\begin{equation}\label{marks:true}
 X_i=\sigma_i(-1)^{\ind_{\{\exists\, n:(i,n)\in\mathfrak D\}}}.
\end{equation}
For every possible mark configuration \(D'\), flipping the prescribed
coordinates permutes the sign cube, so
\[
 \PP(X=x\mid\mathfrak D=D')=2^{-V_{\vol}}
                         \qquad(x\in\{-1,1\}^{\Lambda}).
\]
Thus \(X\) has the product law in \eqref{overview:norm} and is
independent of \(\mathfrak D\).

We observe \(\sigma\) at the outset. The history \(\mathcal H\)
before a query is the \(\sigma\)-field generated by these signs,
the auxiliary choices disclosed so far and all earlier queries
and answers at this energy. Numerical operations and decisions
measurable with respect to \(\mathcal H\) impose no further
conditioning. For instance, after revealing an initial segment of
a permutation, its uninspected tail is still uniformly ordered
conditionally on this history.

\begin{lemma}\label{marks:graph}
Reveal all the initial signs. Allow adaptive sequences of the following
queries, using only previous observations and independent auxiliary
randomness to choose each query.
\begin{enumerate}[label=\textnormal{(\roman*)},itemsep=2pt]
\item Test the presence of a particular label.
\item Reveal a full site, meaning its occupied label if any, or the
      absence of all its labels.
\item For two distinct sites test whether both have a remaining
      occupied label. On a positive answer reveal both labels.
\end{enumerate}
After each such operation the conditional law of the remaining
unknown labels is the independent-set law with the original weights
on the residual graph. An absent label is deleted. An occupied label is recorded and
deleted along with its neighbors. A negative pair answer inserts
all edges between the two sets of remaining labels. For any list
\(L\) of distinct remaining labels fixed by the history,
\begin{equation}\label{marks:deletion}
          \PP(L\subseteq\mathfrak D\mid\mathcal H)
                         \le \prod_{(i,n)\in L}\mathfrak w_n .
\end{equation}
\end{lemma}

\begin{proof}
Include in the history any auxiliary choices used to select the
next query. Its identity is now fixed on each atom. Specifying
a set \(F\) of occupied labels excludes all their neighbors,
leaving each compatible completion \(D'\) with weight
\[
  \prod_{(i,n)\in F}\mathfrak w_n\prod_{(j,l)\in D'}\mathfrak w_l .
\]
The first factor cancels upon normalization. A negative pair
answer requires at least one of the two lists to be empty of
marks, exactly the constraint imposed by the inserted edges.
These facts prove the conditional law by induction. Deleting \(L\)
from any independent set containing it is an injection into the
allowed configurations, with weight ratio as in
\eqref{marks:deletion}. An incompatible list has zero probability.
\end{proof}

If both lists start no earlier than \(n\), the conditional probability
of a positive pair answer is at most
\((\sum_{l\ge n}\mathfrak w_l)^2=z_n^2\). Denote by \(H_0\) the
graph on sites recording negative pair tests. The edge remains in
the record when one endpoint leaves the residual graph. We call
these the additional edges and \(H_0(i)\) the additional neighbors
of \(i\). We use the bounds
\begin{equation}\label{marks:table}
  \max_i |H_0(i)|\le d^{400},\qquad
  \max_{j\in H_0(i)}\dist_\infty(i,j)\le T_0^{-3}.
\end{equation}
These are restrictions on the tests performed. Inserting an edge
on the strength of an observed numerical correlation without making
the pair test would change the conditional law.

\subsection{Accuracy of the conditional mean}

A site is fully read once its occupied label, or the absence of
all its labels, is known. We call a site still awaiting this
information undecided.

\begin{lemma}\label{marks:prob}
Fix a history as in Lemma~\ref{marks:graph} with the additional
degree bound above. Suppose no remaining label anywhere has time
less than \(n\). At a site \(i\) with no known occupied label,
suppose the available times form a subset of \(\{j_i,\ldots,m-1\}\)
with \(n\le j_i\le m\). This includes the empty suffix when \(j_i=m\).
Denote the missing weight by
\(a_i=z_{j_i}-\sum_{l\ \mathrm{available}}\mathfrak w_l\).
For a subset \(L\) of the available times fixed by \(\mathcal H\) write
\(w(L)=\sum_{l\in L}\mathfrak w_l\). Given \(\mathcal H\) and
the remaining labels at every \emph{other} site, let \(p_L\) be
the conditional probability of a mark in \(L\). With \(\E_*\)
denoting expectation given \(\mathcal H\) alone,
\begin{equation}\label{marks:probability}
 0\le p_L\le w(L),\qquad
 \E_*\left|p_L-\frac{w(L)}{1+z_{j_i}}\right|
    \le \ct w(L)\big(d^{400}T_n+T_n^{1-\beta}+a_i\big).
\end{equation}
For the entire available list the conditional \(L^1\) error
relative to \(z_{j_i}/(1+z_{j_i})\) is at most
\(a_i+\ct z_{j_i}(d^{400}T_n+T_n^{1-\beta})\).
\end{lemma}

\begin{proof}
A mark at another site may block a given time \(l\) at \(i\)
through an additional edge or an exclusion in \eqref{marks:geometry}.
Conditionally on \(\mathcal H\) alone, the probability of such
a conflict is at most
\begin{align*}
 d^{400}z_n+\sum_{r=n}^{m-1}
       \big(\ct d^{40}+T_{\min(l,r)}^{-\beta}\big)\mathfrak w_r
 &\le\ct d^{400}T_n+\ct\int_0^{T_n}x^{-\beta}\,\dd x\\
 &\le\ct(d^{400}T_n+T_n^{1-\beta})=:\epsilon_n,
\end{align*}
by \eqref{marks:deletion}, since \(T_{\min(l,r)}^{-\beta}
\le T_r^{-\beta}\) and \(\mathfrak w_r\lesssim T_r-T_{r+1}\).
Write \(s\) and \(s_L\) for the unblocked weight in the whole
available list and in \(L\), respectively. The empty choice has
weight one, so
\[
 p_L=\frac{s_L}{1+s},\qquad
 0\le\E_*(w(L)-s_L)\le w(L)\epsilon_n,\qquad
 0\le\E_*(z_{j_i}-s)\le a_i+z_{j_i}\epsilon_n .
\]
Consequently
\[
 \E_*\left|\frac{s_L}{1+s}-\frac{w(L)}{1+z_{j_i}}\right|
 \le \E_*(w(L)-s_L)+ w(L)\E_*(z_{j_i}-s)
 \le w(L)(2\epsilon_n+a_i),
\]
which proves \eqref{marks:probability}. For the whole list use
\(0\le z_{j_i}/(1+z_{j_i})-s/(1+s)\le z_{j_i}-s\).
\end{proof}

At initialization we use only full site queries and pair tests.
For \(T=T_0\) and \(T_m\le\rho\le T\) we approximate
the true auxiliary report \(\Xi_i=\sqrt{1-\rho}\,X_i\) by the
history-measurable quantity
\begin{equation}\label{marks:initialreport}
 \mu_i^{(\rho)}=
 \begin{cases}
  \sigma_i \mathfrak v_0\sqrt{1-\rho}/\mathfrak v_m,&\text{if the site is undecided},\\
  \Xi_i,&\text{if the site has been read in full}.
 \end{cases}
\end{equation}
On finding an occupied label at \(i\) we also read every undecided
site in \(B_{40}(i)\cup H_0(i)\), where all remaining labels
are forced absent. At any other site a label of time \(l\) can
be deleted by this observation only if \(T_l<T^2\). Indeed
\(T_l\ge T^2\) implies
\[
 2R_l^{\mathrm{mark}}+1\le T^{-2\beta/d}
                  =d^{2A/d^{101}}<3,\qquad R_l^{\mathrm{mark}}=0 .
\]
As pair tests with negative answers delete no labels, the total
missing weight at every undecided site, with \(j_i=0\), satisfies
\(a_i\le\sum_{l:T_l<T^2}\mathfrak w_l\le\ct T^2\) throughout
initialization.

Let \(\bar\mu_i,V_i\) be the conditional mean and variance of
\(\Xi_i\) given also all labels at the other sites. If \(p\)
denotes the resulting conditional probability of a reversal then
\(p\le z_0\) at an undecided site. For such a site
\((1-z_0)/(1+z_0)=\mathfrak v_0/\mathfrak v_m\), and Lemma~\ref{marks:prob} gives
\begin{equation}\label{marks:init}
 \begin{aligned}
  V_i&\le\ct T,\qquad |\bar\mu_i-\mu_i^{(\rho)}|\le\ct T,\\
  \E_*|\bar\mu_i-\mu_i^{(\rho)}|
  &\le 2a_i+\ct z_0(d^{400}T+T^{1-\beta})\le\ct T^{7/4}.
 \end{aligned}
\end{equation}
Indeed at an undecided site,
\[
 V_i=4(1-\rho)p(1-p),\qquad
 |\bar\mu_i-\mu_i^{(\rho)}|
    =2\sqrt{1-\rho}\left|p-\frac{z_0}{1+z_0}\right|.
\]
The last inequality in \eqref{marks:init} uses
\(d^{400}T^{1/4}\le1\) and \(\beta\le1/4\).
At a fully read site the variance and both errors vanish, and
we take \(a_i=0\) in \eqref{marks:init}.

More generally, suppose all remaining times are at least \(n\).
Changing just the choice at \(i\ne j\) can alter the conditional
law at \(j\), given all other sites, by at most
\begin{equation}\label{marks:influence}
 c_{ji}=\ct\left(z_n\ind_{\{i\in H_0(j)\}}
       +\sum_{l\ge n}\mathfrak w_l\ind_{\{i\in\mathcal N_l(j)\}}\right)
\end{equation}
in total variation. Indeed only the indicated labels can change
availability. Normalizing two nonnegative vectors of masses
at least one increases their \(\ell^1\) distance by at most a
factor of two. With \(c_{jj}=0\), symmetry and the neighborhood
bound give
\[
 \sup_j\sum_i c_{ji}\le\ct\left(d^{400}T_n+
          \sum_{l\ge n}\mathfrak w_l T_l^{-\beta}\right)
 \le\ct(d^{400}T_n+T_n^{1-\beta})\le\ct T_n^{7/8}.
\]
The assertion remains true after arbitrary deletions from the lists.
For \(s\ge\max(40,T_0^{-3})\),
\[
 \sum_{i:\dist_\infty(i,j)>s}c_{ji}
 \le\ct\sum_{T_l\le(1+2s)^{-d/\beta}}\mathfrak w_l T_l^{-\beta}
 \le\ct(1+2s)^{-d(1-\beta)/\beta}.
\]
The first bound uses the integer radius in \eqref{marks:geometry},
the second the same integral as in Lemma~\ref{marks:prob}.

\subsection{Information and numerical values}

After initialization the current partition
\(\Lambda=J\sqcup U\sqcup B_{\fr}\) has the following meaning.
\begin{itemize}
\item On \(J\) the active sites satisfy
\eqref{algebra:cavity} at each completed update.
\item On \(U\) the sites are permanently installed at
\(\mu_i=X_i \mathfrak v_m\), with the cavity used at installation. Their
numerical diagonal never changes.
\item On \(B_{\fr}\) the sites are frozen pending installation.
They keep an earlier numerical diagonal even when more is learned
about the true sign. A frozen site may be fully read or undecided.
\end{itemize}
No site returns to \(J\) after leaving it. During the passage
from \(T_n\) to \(T_{n+1}\), called an ordinary layer, each
undecided site receives one opportunity, called its slot, to test
the single label \(n\). An already deleted label counts as a
negative answer. The slot of a fully read site is skipped. If a
site is frozen during the layer, any outstanding information slot
is retained and a slot already used is never repeated. The times
of the slots use only the current history and the auxiliary choices.

We require that at the start of each ordinary layer every active
site have all labels from \(n\) to \(m-1\) still on the residual
graph. An available label in this sense may be blocked by a mark
yet to be observed. For a newly discovered mark \((i,l)\) define
the affected set
\begin{equation}\label{marks:recipients}
             F_l(i)=\mathcal N_l(i)\cup H_0(i).
\end{equation}
Every label deleted at another site by this observation belongs
to a site in \(F_l(i)\). We use the following rules.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that an ordinary slot has a positive answer, which
we call a hit. Then \(l=n\), so every remaining label of every
site in \(F_n(i)\setminus\{i\}\) is incompatible. All forced answers
are recorded. The affected active sites leave \(J\), including the
source if it is active. Each previously undecided neighbor has
true sign \(\sigma_j\). Previously resolved sites keep their known
answers.
\item A hit at a pending site leaves its own numerical diagonal
unchanged. Its affected active sites enter \(B_{\fr}\), fully read,
keeping the values after any common temporary correction in that
batch of slots. A hit at an active site first changes the report
to \(-\sigma_i \mathfrak v_{n+1}\), just as a miss changes it to
\(\sigma_i \mathfrak v_{n+1}\). After the temporary correction, the affected
active group is either installed or frozen at its temporary values.
\item At a layer boundary we can also attempt to install a group of
pending sites, an operation called protection. A full query at that
time can disclose \(l>n\). It forces all unresolved additional
neighbors and all unresolved sites of
\(\mathcal N_n(i)\setminus\{i\}\) to be empty. A more distant site
in \(F_l(i)\) might still have a mark at an earlier time. All
affected active sites are therefore added to the list for full
observation, in an order determined by the history, and the list
is enlarged on each new occupied answer. Approval installs the
pending group and all the active sites read in the trial. If the
trial fails or admission is refused, every active site read and
every outstanding active nominee is frozen at its pretrial diagonal.
The history keeps every observed answer and deletion. The affected
pending sites can remain undecided and keep their information slots.
\end{enumerate}
A numerical test may also remove an active site with no change
of its diagonal. At the end of initialization sites affected by a
deletion of very late labels are included among the removals if
they have yet to be processed. Thus, outside the internal steps
of an installation or a batch, the active sites have a full suffix
starting at their first unprocessed time \(j_i\in\{n,n+1\}\).
Indeed a negative answer at the site advances \(j_i\) by one,
and any other deletion caused by an occupied answer removes the
affected site from \(J\). At each arrival at \(T_n\), no undecided
site, including a frozen one, has a label of time less than \(n\).
At \(T_m\) every surviving active site has \(X_i=\sigma_i\).

\begin{lemma}\label{marks:clock}
Let \(T=T_n\) and condition on the history just before an
active site's ordinary slot. Define
\[
 \mu_i=\sigma_i \mathfrak v_n,\qquad
 \mu_i'=\sigma_i \mathfrak v_{n+1}(1-2\ind_{\{(i,n)\in\mathfrak D\}}),
 \qquad\Delta_i=\mu_i'-\mu_i .
\]
The hit probability is at most \(\mathfrak w_n\), and
\begin{equation}\label{marks:moments}
 |\E_*\Delta_i|+|\E_*\Delta_i^2-(1-q)T|\le\ct T^{15/8},
     \qquad \E_*|\Delta_i|^k\le\ct_k T\quad(k\ge1).
\end{equation}
For a full query at a site with no known occupied label and
intact suffix starting at \(n\le j_i\le m\), suppose every remaining time on the graph is at
least \(n\). Then \eqref{marks:moments} holds with
\(\mu_i=\sigma_i \mathfrak v_{j_i},\ \mu_i'=X_i \mathfrak v_m\) and \(T_{j_i}-T_m\)
in place of \((1-q)T\). Even for a shortened suffix the reversal
probability is at most \(z_{j_i}\) and the absolute moment bound
still holds.
\end{lemma}

\begin{proof}
For an ordinary slot the comparison probability and its difference
from the centering probability are
\begin{align*}
 \frac{\mathfrak w_n}{1+z_n}
   &=\frac{\mathfrak v_{n+1}-\mathfrak v_n}{\mathfrak v_m+\mathfrak v_{n+1}},\\
 \frac{\mathfrak v_{n+1}-\mathfrak v_n}{2\mathfrak v_{n+1}}-\frac{\mathfrak w_n}{1+z_n}
   &=\frac{(\mathfrak v_{n+1}-\mathfrak v_n)(\mathfrak v_m-\mathfrak v_{n+1})}
           {2\mathfrak v_{n+1}(\mathfrak v_m+\mathfrak v_{n+1})}=O(T^2).
\end{align*}
For a full query the comparison probability
\(z_{j_i}/(1+z_{j_i})=(\mathfrak v_m-\mathfrak v_{j_i})/(2\mathfrak v_m)\) centers the
increment exactly. With \(a_i=0\), the error from
\eqref{marks:probability} is at most
\[
 \ct T(d^{400}T+T^{1-\beta})\le\ct T^{15/8},
\]
since \(T^{-1/8}\ge d^{A/8}\) and \(\beta\le1/8\).
The squares of the new reports are deterministic, whence
\(\E_*\Delta_i^2=(\mu_i')^2-\mu_i^2-2\mu_i\E_*\Delta_i\).
An empty answer costs \(O(T)\), while the change has modulus at
most two on the complementary event of probability at most
\(z_{j_i}\) by \eqref{marks:deletion}. This gives the absolute
moments also for any subset of the suffix.
\end{proof}

For an ordinary slot one can first reveal the choices and the
individual answers in other parts of the same batch of slots,
provided the choices are independent across the parts conditionally
on the earlier history and no other selected center is in \(F_n(i)\).
A hit at another center has time \(n\) and hence deletes no label
at \(i\). A miss deletes only its own label. Lemma~\ref{marks:clock}
therefore applies on the reduced graph, before any conditioning on
subsequent decisions about installation.

\subsection{Numbers and distances of affected sites}

\begin{lemma}\label{pending:offspring}
Between protection attempts, a pending site can create new pending
sites through its information slots only once. Those sites are fully
read and create no further sites by this rule. Through layer \(n\)
the family, including its origin, has size at most
\begin{equation}\label{marks:children}
 1+2d^{400}+T_n^{-\beta}\le T_n^{-.00024}
\end{equation}
and displacement at most \(\max(40,T_0^{-3},T_n^{-\beta/d})\).
The expected number of sites affected by all ordinary hits in
layer \(n\), with multiplicity, conditional on the history at the
start of the layer, is at most
\begin{equation}\label{marks:loss}
        \ct V_{\vol}T_n(d^{400}+T_n^{-\beta}).
\end{equation}
\end{lemma}

\begin{proof}
On the first hit at \(i\) all remaining labels there and at
\(F_n(i)\setminus\{i\}\) are resolved by rule (i), including at a
neighbor which has already crossed its slot. Only newly frozen
neighbors are counted as children. By \eqref{marks:geometry} and \eqref{marks:table},
\[
  |F_l(i)|\le d^{400}+\ct d^{40}+T_n^{-\beta}
                 \qquad(l\le n),
\]
which gives \eqref{marks:children} since \(A\cdot .00024>400\)
and \(\beta<.00024\). The same definitions give the displacement
bound. There is at most one slot per site. Applying the conditional
upper bound \(\mathfrak w_n\lesssim T_n\) just before each answer
and summing over at most \(V_{\vol}\) slots proves \eqref{marks:loss}.
\end{proof}

In a full trial at time \(n\), an occupied label \(l\) with
\(T_l\ge T_n^{d^{40}}\) affects at most
\[
           \ct d^{400}+T_n^{-1/d^{60}}\le T_n^{-.00024}
\]
sites. All such sets, for a given source, lie in the union of its
additional neighbors, \(B_{40}\) about the source and the maximum
coordinate ball of radius \(\lfloor(T_n^{-1/d^{61}}-1)/2\rfloor\).
This common upper envelope is symmetric, so its reverse multiplicity
has the same bound. Ordinary slots never involve a later time.
At initialization, \(R_l^{\mathrm{mark}}=0\) in this range for all sufficiently
large \(d\), since \(d^{A/d^{61}}\to1\).

\begin{lemma}\label{marks:late}
Let \(u_i=\log(1/T_i)\). If a full query at index \(n\) finds a mark
of time \(l\) with \(T_l<T_n^{d^{40}}\), assign it the index
\begin{equation}\label{marks:lateindex}
             t(l)=\max\{t:u_t\le u_l/d^{39}\}.
\end{equation}
Then \(t(l)\ge n\) and \(R_l^{\mathrm{mark}}\le T_{t(l)}^{-2/d^{61}}\).
For any \(k\) distinct prescribed sites, the probability that each
has a mark with the same specified \(t(l)=t\) is at most
\(T_t^{k d^{38}}\), including all possible discovery times at once.
\end{lemma}

\begin{proof}
The hypothesis implies \(u_l>d^{40}u_n\), so the maximum exists,
is at least \(n\), and satisfies
\(d^{39}u_t\le u_l<d^{39}(u_t+\log(1/q))\le 2d^{39}u_t\).
By \eqref{marks:geometry},
\(2R_l^{\mathrm{mark}}+1\le e^{u_l/d^{101}}\le
 T_t^{-2/d^{62}}\le T_t^{-2/d^{61}}\).
On the original graph, before the choice of any additional edges,
\eqref{marks:deletion} gives the simultaneous upper bound
\[
 \sum_{\substack{l_1,\ldots,l_k\\t(l_1)=\cdots=t(l_k)=t}}
       \prod_{j=1}^k\mathfrak w_{l_j}
 =\left(\sum_{l:t(l)=t}\mathfrak w_l\right)^k
 \le(\ct T_t^{d^{39}})^k\le T_t^{k d^{38}},
\]
where we sum only over times for which \eqref{marks:lateindex}
is defined. The single-site sum telescopes from a height at most
\(T_t^{d^{39}}\).
\end{proof}

Upon this exceptional answer one may stop the trial without
querying the distant nominees. The numerical calculation can
use the observed sign, but all deletions use the actual
\(F_l(i)\). In at most \(L\) queries the conditional probability
of such a stop at index \(n\) is at most
\(\ct L T_n^{d^{40}}\), by summing the remaining weights at each
query. Lemma~\ref{marks:late} accounts separately for the
spatial extent of the affected set.

\section{The independent sign field in high dimension}\label{sec:seed}

We return to \(K=-A_{\adj}/\sqrt{2d}\) and work on \(\Z^d\)
or on a torus \(\Lambda\). We use the unconditional product law
of \(X\) and denote multiplication by this field by
\(\mathsf X=\diag(X_i)\). For a fixed exponent \(a_0\ge2\) take
\[
 \rho=d^{-a_0},\qquad v=\sqrt{1-\rho},\qquad \mu=v\mathsf X.
\]
In particular we may take \(a_0=A+120\) or \(a_0=A+.31\),
with \(A\) as in \eqref{marks:grid}. We choose \(e_*>0\) small,
then \(0<e_1<e_*\) and finally \(b_{\mathrm{ref}}\) sufficiently large. We work on
the window \(e_1\le|E|\le e_*\). The estimates of this section
are uniform even for \(|E|\le e_*\), \(b_{\mathrm{ref}}\le b<\infty\) and
all sufficiently large \(d\).
The threshold on \(d\) may depend on any prescribed moment
orders and precision exponents.
We write \(|x|\) for graph distance to zero, \(\delta_x\) for
the unit vector at \(x\) and \(P_F\) for coordinate projection on
a set \(F\).

\subsection{The scalar reference equation}\label{seed:reference}
For \(\Im w>0\) let \(g_d(w)\) denote the common diagonal entry
of \((K-w)^{-1}\) on the infinite lattice. We choose the scalar
parameters on both lattices by the same equation,
\begin{equation}
 g=g_d(E-\Sigma)
     =\frac12\left(\frac1\Sigma+\frac1{\Sigma-2b}\right),
 \qquad c=g^{-1}-\Sigma,\qquad w=E-\Sigma .                      \label{seed:cpa}
\end{equation}
In a scalar equation we interpret the value at \(1/b=0\) by
continuous extension.

Under Fourier transformation the multiplier of \(K\) is
\(-2\sum_{j=1}^d\cos u_j/\sqrt{2d}\). Write \(\nu_d\) for its law
under independent uniform angles.  This law is symmetric, with no
atom at zero.  At \(E=1/b=0\) the solution we take is
\(\Sigma=-\ii\beta_d\), with \(\beta_d>0\) uniquely determined by
\[
 \int \frac{\beta_d^2}{x^2+\beta_d^2}\,\dd\nu_d(x)=\frac12 .
\]
The integral increases strictly from zero to one as \(\beta_d\)
runs from zero to infinity. Let \(\beta_\infty\) be the corresponding
root for a standard normal variable. Expansion at one angle and
symmetry give, for fixed \(t\),
\[
 \int e^{-\ii t x}\,\dd\nu_d(x)
   =\left(1-\frac{t^2}{2d}+O_t(d^{-2})\right)^d
   \longrightarrow e^{-t^2/2}.
\]
We have
\[
 g_d(w)=\ii\int_0^\infty e^{\ii t w}
               \int e^{-\ii t x}\,\dd\nu_d(x)\,\dd t .
\]
On every half-plane \(\Im w\ge h_0>0\), dominated convergence
therefore gives uniform convergence of \(g_d\) and each of its
derivatives to their Gaussian counterparts. For fixed \(h>0\)
the integral in the root equation with \(\beta_d\) replaced by \(h\)
is \(h\Im g_d(\ii h)\). Taking \(h\) on either side of
\(\beta_\infty\) shows that \(\beta_d\to\beta_\infty\).

Substitute \(\Sigma=E-w\) and let \(F\) be \(g_d(w)\) minus the
rational function in \eqref{seed:cpa}. At \(E=1/b=0\),
\(w=\ii\beta_d\), its derivative with respect to \(w\) is
\begin{align*}
 D_0=g_d'(\ii\beta_d)+\frac1{2\beta_d^2}
 &=\int\frac{x^2-\beta_d^2}{(x^2+\beta_d^2)^2}\,\dd\nu_d(x)
      +\frac1{2\beta_d^2}\\
 &=\frac{2}{\beta_d^2}\int f_d(x)(1-f_d(x))\,\dd\nu_d(x),
 \qquad f_d(x)=\frac{\beta_d^2}{x^2+\beta_d^2}.
\end{align*}
The limit is positive since \(f_d\) converges uniformly to
\(f_\infty(x)=\beta_\infty^2/(x^2+\beta_\infty^2)\) and
\(0<f_\infty<1\) almost everywhere for the normal law. The second derivatives are uniformly
bounded in a fixed neighborhood on writing
\((\Sigma-2b)^{-1}=-(2b)^{-1}/(1-\Sigma/(2b))\). In a fixed small
closed disk \(|w-\ii\beta_d|\le r_0\), choose the parameter
neighborhood small enough that
\[
 \sup_w |1-\partial_wF/D_0|\le 1/2,\qquad
 |F(\ii\beta_d)/D_0|\le r_0/2 .
\]
Iteration of \(w\mapsto w-F/D_0\) gives the reference branch.
Its first two derivatives are uniformly bounded by implicit
differentiation. At the base point \(c=\Sigma=-\ii\beta_d\)
and \(g=\ii/(2\beta_d)\). In particular \(\Im w=-\Im\Sigma\asymp1\),
\(-\Im c\asymp1\), and \(|\Sigma|+|c|+|g|+|g|^{-1}\le\ct\).

We take this \(c\) as the constant cavity in
\eqref{algebra:coords}--\eqref{algebra:B} on the full lattice,
\begin{equation}\label{seed:def}
 Q=\mathcal R_c(\mu)=\diag p-b\sqrt A\,G\sqrt A,\quad
 G=(K-E+\diag y)^{-1},\quad y_i=bc(1+\mu_i)/k_i .
\end{equation}
For each fixed \(d,b\) these are bounded operators, including in
infinite volume, by \(h_i\gtrsim\rho\) and the same imaginary
part bound for the adjoint. The constant cavity is an approximation,
so the diagonal \(Q_{ii}\) need not vanish.

\begin{theorem}[Diagonal and row estimates]\label{seed:moments}
On the infinite lattice and on each torus of period \(N\ge d^{a_0+2}\),
for fixed \(2\le p<\infty\), integer \(s\ge1\) and \(\xi>0\),
\begin{align}
 \|Q_{ii}\|_{L^p}&\le d^{-1/2+\xi},\qquad
 \|Q_{ij}\|_{L^p}\le d^{-l/2+\xi}
                  &&(1\le l=|i-j|\le s), \label{seed:entries}\\
 \left\|\sum_{|j-i|\ge r}|Q_{ij}|^4\right\|_{L^p}
       &\le d^{-r+\xi} &&(1\le r\le s,\ r\in\Z). \label{seed:fourth}
\end{align}
\end{theorem}

In \eqref{seed:entries} even a small error of fixed order in
\(d^{-1}\) can be amplified by \(\rho^{-1}\). To overcome this
loss we separate two directions of propagation in the space of
functions of the signs. A single-site difference of \(Q_{ii}\)
will then extend the estimates on finitely many shells to the
full sum in \eqref{seed:fourth}.

\subsection{A conservation law for the reference problem}

For \(b_w=\Im w\) and on either lattice, define
\begin{equation}
 R=(K-w)^{-1},\qquad \tau=\frac{b}{g(c+b)},\qquad
 \mathscr K=-\tau(R-g I),\qquad \ell_i=\frac{k_i}{c+b}.
                                                                    \label{seed:scattering}
\end{equation}
Solving \eqref{seed:cpa} for \(c\) gives \(c=b\Sigma/(b-\Sigma)\),
whence \(\Sigma=bc/(b+c)\), \(g=(c+b)/(c(c+2b))\) and
\(|\tau|\asymp1\). Here \(\ell_i\) is the complex factor of
\eqref{seed:scattering}, distinct from the real quantity
\(\mathfrak l_i\) in \eqref{algebra:compact}.
\begin{lemma}\label{seed:optical}
On both lattices, for every sign field,
\begin{align}
 \mathscr K^*\mathscr K&=I+\gamma\mathscr K+
                  \bar\gamma\mathscr K^*,&
 \gamma&=\bar\tau(\bar g+\ii/(2b_w)),\qquad \Re\gamma=0,       \label{seed:opt1}\\
 Q&=(I-\mathscr K\mu)^{-1}\mathscr K=Q^{\trp},&
 G&=g\ell-\tau^{-1}\ell Q\ell,                                \label{seed:opt2}\\
 \rho Q^*Q&=I+(\mu+\gamma I)Q+Q^*(\mu+\bar\gamma I),&
 \|Q\|+\|G\|&\le \ct/\rho .                                     \label{seed:opt3}
\end{align}
For \(0\le t\le v\), \(U_t=t\mathscr K\mathsf X\) and
\(r_t=(I-U_t)u\),
\begin{equation}
 (1-t^2)\|u\|^2=
  2\Re\{\langle u,r_t\rangle-t\gamma\langle\mathsf X u,r_t\rangle\}
                                                  -\|r_t\|^2 .     \label{seed:coerce}
\end{equation}
In particular \(\|(I-U_t)^{-1}\|\le \ct/\rho\).
\end{lemma}
\begin{proof}
For \(z=0,2b\), put \(s_z=(1+g(z-\Sigma))^{-1}\) and
\(t_z=(z-\Sigma)s_z\). By \eqref{seed:cpa}, \(t_{2b}=\tau\),
\(t_0=-\tau\).  Since \(t_z=(z-\Sigma)\overline{(1+g(z-\Sigma))}|s_z|^2\)
and \(s_z=1-g t_z\),
\[
 \Im t_z=b_w|1-gt_z|^2-(\Im g)|t_z|^2.
\]
Adding and subtracting these equations gives
\((\Im g)|\tau|^2=b_w(1+|g\tau|^2)\) and
\(\Im\tau=-2b_w\Re(g\tau)\). Substitution in
\[
 \begin{aligned}
 R^*R&=(\Im R)/b_w,\\
 \mathscr K^*\mathscr K
 &=|\tau|^2\left(\frac{R-R^*}{2\ii b_w}
                -\bar g R-gR^*+|g|^2 I\right),\\
 \Re\gamma&=\Re(g\tau)+(\Im\tau)/(2b_w)=0
 \end{aligned}
\]
gives \eqref{seed:opt1} on both lattices. The argument uses
\(R^*R=(\Im R)/b_w\) on the torus without requiring its diagonal
to agree with the infinite-volume diagonal.

Expanding the two sides of
\(\|u-r_t\|^2=t^2\|\mathscr K\mathsf X u\|^2\) gives
\[
 \|u\|^2-2\Re\langle u,r_t\rangle+\|r_t\|^2
 =t^2\|u\|^2+2t\Re\big(\gamma\langle\mathsf X u,u-r_t\rangle\big).
\]
The term with \(\langle\mathsf X u,u\rangle\) has zero real part.
This proves \eqref{seed:coerce} and
\(\|(I-U_t)u\|\ge \rho\|u\|/[2(1+|\gamma|)]\).
The set of \(t\in[0,v]\) for which \(I-U_t\) is invertible is
relatively open and contains zero. It is also relatively closed,
since for any such \(t\)
\[
 \|(I-U_t)^{-1}(U_s-U_t)\|
      \le 2(1+|\gamma|)\rho^{-1}\|\mathscr K\|\,|s-t|.
\]
A Neumann series thus gives invertibility at every limit point.

The identities \(y-\Sigma=\tau\mu\ell^{-1}\) and
\(\ell=I-g\tau\mu\) give
\begin{align*}
 I+R(y-\Sigma)&=(I-\mathscr K\mu)\ell^{-1},\\
 G&=\ell(I-\mathscr K\mu)^{-1}(gI-\tau^{-1}\mathscr K)
   =g\ell-\tau^{-1}\ell(I-\mathscr K\mu)^{-1}\mathscr K\ell .
\end{align*}
By the choice of square roots in \eqref{algebra:coords},
\[
 p_i=\frac{g\tau}{\ell_i},\qquad
 \sqrt{b}\sqrt{A_i}\,\ell_i
    =\frac{\sqrt{b}\sqrt c\,\sqrt{c+2b}}{c+b}.
\]
The last expression is independent of \(i\) and its square is
\(\tau\). Substituting in \eqref{seed:def} gives
\(Q=(I-\mathscr K\mu)^{-1}\mathscr K\), with
\(Q^{\trp}=Q\) by symmetry of \(G\). This proves
\eqref{seed:opt2}. Applying \eqref{seed:opt1} to
\(q_0=Qf=\mathscr K(f+\mu q_0)\) gives
\begin{align*}
 \|q_0\|^2
 &=\|f+\mu q_0\|^2+
       2\Re\big(\gamma\langle f+\mu q_0,q_0\rangle\big)\\
 &=\|f\|^2+v^2\|q_0\|^2+
                2\Re\langle f,(\mu+\gamma I)q_0\rangle .
\end{align*}
This is the identity in \eqref{seed:opt3}. The inverse bound,
\(\|\mathscr K\|\lesssim1\) and \(\|\ell\|\lesssim1\) give the two
norm estimates.
\end{proof}

\paragraph{The free column.}
On the infinite lattice the convolution kernel satisfies
\begin{equation}
 \mathscr K(0)=0,\quad \|\mathscr K\delta_0\|=1,\quad
 \|(\mathscr K-\mathscr K_l)\delta_0\|\le \ct e^{-c_*\sqrt l},
 \qquad |(\mathscr K^2)_{00}|\le1-c_* .                           \label{seed:free}
\end{equation}
A subscript \(l\) on a convolution kernel means retention of the
displacements with graph length at most \(l\).
The first two assertions follow from \eqref{seed:cpa} and
\eqref{seed:opt1}. A closed walk with \(2m\) steps can be paired into
opposite unit steps on common axes, with at most \( (2m-1)!!\)
pairings and \((2d)^m\) choices for each pairing. Hence
\(\|K^m\delta_0\|^2\le (2m-1)!!\).  The Taylor approximation to
\(e^{-\ii tK}\delta_0\) of order \(l\) is supported in \(B_l(0)\),
and unitarity bounds the remainder by
\(t^{l+1}\|K^{l+1}\delta_0\|/(l+1)!\) for \(t\ge0\).
For \(t\le c_1\sqrt l\), \(j=l+1\), this remainder is bounded by
\[
 \frac{(c_1\sqrt l)^j(2j)^{j/2}}{(j/e)^j}\le
                           (\sqrt2\,e c_1)^j\le2^{-j}
\]
for \(c_1\) small. For \(t>c_1\sqrt l\) use unitarity in
\(R=\ii\int_0^\infty e^{\ii t w}e^{-\ii t K}\,\dd t\). Thus
\[
 \|(\mathscr K-\mathscr K_l)\delta_0\|
 \le \frac{|\tau|}{b_w}\left(2^{-l-1}+e^{-b_w c_1\sqrt l}\right).
\]
For the last assertion of \eqref{seed:free},
\((\mathscr K^2)_{00}=\tau^2(g_d'(w)-g^2)\).
At \(E=1/b=0\) the limit is the Gaussian average of the square of
\[
 2\ii\beta_\infty\big((x-\ii\beta_\infty)^{-1}-\ii/(2\beta_\infty)\big)
              =\frac{x+\ii\beta_\infty}{x-\ii\beta_\infty}.
\]
The square has modulus one and is nonconstant, so the modulus of
its average is strictly less than one. The uniform derivative
bounds for the reference solution preserve this gap in a fixed
smaller neighborhood.

\paragraph{Comparison of volumes.}
Couple two sign fields on a common centered box, identified with
the smaller torus. The larger lattice can be infinite. We have
\begin{equation}
 h_i=-\Im y_i=\frac{\rho b^2(-\Im c)}{|k_i|^2}\ge c_*\rho,
 \qquad |\ell_i^{-1}|\le \ct/\rho .                                \label{seed:physical}
\end{equation}
The lower bound gives \(\|G\|\le \ct/\rho\), by applying the imaginary
part estimate to the operator and its adjoint. For
\(\phi(x)=\min(|x-i|,M)\), \(\theta=c_2\rho/\sqrt d\),
the absolute row and column sums give
\[
 \|e^{\theta\phi}Ke^{-\theta\phi}-K\|
 \le\sqrt{2d}(e^\theta-1)\le(2\|G\|)^{-1}
\]
if \(c_2\) is small. Thus
\(\|e^{\theta\phi}Ge^{-\theta\phi}\|\le2\|G\|\) uniformly in \(M\).
Applying this to \(\delta_i\) and letting \(M\to\infty\) bounds
the weighted column by \(\ct/\rho\) in either metric.
Extend the smaller column by zero. If its root has distance at
least \(w_0\) from the boundary, the changed bonds create a residual
of norm at most
\(\ct\sqrt d\,\rho^{-1} e^{-c_3\rho w_0/\sqrt d}\), by the row
and column sums of these bonds. Applying the larger inverse costs
a further \(\ct/\rho\). For the \(Q\)-column, use
\(Q=\tau\ell^{-1}(g\ell-G)\ell^{-1}\) from \eqref{seed:opt2}.
The diagonal terms agree at the root, and \eqref{seed:physical}
bounds the product of the two endpoint factors by
\(\ct/\rho^2\). Thus the column error is at most
\begin{equation}\label{seed:coupling}
              \ct\sqrt d\,\rho^{-4}e^{-c_3\rho w_0/\sqrt d}.
\end{equation}
The same bound applies to the norm of a column outside the ball
of radius \(w_0\) without changing lattices. For a torus with
\(N\ge d^{a_0+2}\) center the box at \(i\) and take \(w_0\ge N/3\).
Then \(\rho w_0/\sqrt d\ge d^{3/2}/3\). Since
\(\|\cdot\|_4\le\|\cdot\|_2\) on columns, the error in either
an entry or a restricted fourth norm is smaller than any fixed
power of \(d^{-1}\). It suffices to prove
\eqref{seed:entries}--\eqref{seed:fourth} on \(\Z^d\) with a
slightly smaller \(\xi\).

\subsection{Walsh coordinates and outward steps}\label{seed:paths}

We solve \((I-U_t)u=h\) on the space of square-integrable
\(\ell^2(\Z^d)\)-valued functions of the signs. The parameter
\(0\le t\le v\) permits a continuation argument. The column of
interest corresponds to \(t=v,\ h=\mathscr K\delta_0\).

\paragraph{Scale hierarchy guide.}
Choose \(a'\ge a_0+1\) and \(0<\epsilon<1/10\), both fixed. We use
\begin{equation}\label{seed:scales}
 \begin{aligned}
 D_*&=\lceil8a'+30\rceil,&
 \Delta&=d^{-1/2+\epsilon/4},& L&=\lceil(\log d)^4\rceil,\\
 M_*&=\lfloor d^{2a'+5}\rfloor,&
 p_c&=\lceil 10^5(2a'+6)/\epsilon\rceil .
 \end{aligned}
\end{equation}
In this section \(O_*(x)\) allows multiplication by a fixed power
of \(1+\log d\), depending only on the fixed parameters of the
proof. We call an error negligible if it is \(O(d^{-D})\) for
every fixed \(D\). The order \(D_*\) gives
\[
 \Delta^{D_*}\rho^{-3/2}
    =d^{-(1/2-\epsilon/4)D_*+3a_0/2}
    \le d^{-3a'+3a_0/2-10}.
\]
We use integer cutoffs \(H,R_c=O_*(1)\) with
\[
               L\ll H\ll R_c\ll M_*^{1/p_c}\ll M_* .
\]
Each ratio of consecutive scales tends to zero. The parameter
\(H\) controls the count of nearby points in a Walsh index,
\(R_c\) the avoidance of previously used axes and \(M_*\) the
total size of the index. We derive estimates for any such cutoffs
meeting the local size conditions below. The radii of the finite
expansions will be independent of \(H,R_c\), so these cutoffs can
be chosen last. Nonintegral upper cutoffs for lengths are rounded up.

The real Walsh basis has indices \((x,S)\), \(S\subset\Z^d\) finite,
and vectors \(\delta_x\prod_{j\in S}X_j\). Independence gives
orthonormality, and finite-coordinate functions give completeness.
We call \(S\) the record of a basis state. Multiplication by
\(\mathsf X\) changes \(S\) to \(S\mathbin{\triangle}\{x\}\),
while \(\mathscr K\) moves \(x\) with \(S\) fixed. In this section
a state is marked if \(x\in S\) and unmarked otherwise. This
terminology refers only to the Walsh indices. The layer
\[
 n(x,S)=|S|-\ind_{\{x\in S\}}
\]
is preserved by \(\mathsf X\) and changes by at most one under
\(U=U_t=t\mathscr K\mathsf X\). In this Walsh analysis \(U,P,J\)
denote linear maps, with a set of states identified with its
coordinate projection. Transposition in the real Walsh basis
does not conjugate coefficients. In particular,
\(\mathsf X U^{\trp}\mathsf X=U\).

For integers \(r\ge0\) write \(n_r(x,S)=|S\cap B_r(x)|\).
Let \(h(x,S)\) be the least nonnegative integer \(h\) such that
\[
                n_r(x,S)\le(2r+h)^{p_c}\quad\hbox{for all }r .
\]
Let \(\mathcal F\) be the unmarked states with \(|S|\le M_*\)
and \(h(x,S)\le H\). A point \(z\) has \emph{witnesses} in a set if
two points \(z_1,z_2\) in the set satisfy
\[
 1\le |z_i-z|\le L,\qquad |z_1-z_2|=|z_1-z|+|z-z_2|.
\]
We distinguish a projection \(P\) onto the following unmarked
states of \(\mathcal F\), called safe.
\begin{enumerate}[label=(\roman*)]
\item \(h=0\). If \(x=0\) then \(S=\varnothing\). If \(x\ne0\)
there is a point of \(S\cup\{0\}\) at distance \(1,\ldots,L\)
from \(x\).
\item Each \(z\in S\cap B_L(x)\) other than \(0\) has witnesses in
\(S\cup\{0,x\}\).
\item \(x\) has no witnesses in \(S\cup\{0\}\).
\end{enumerate}
Write \(P_1=\mathcal F-P\) and
\(\mathcal E=\mathcal F+\mathsf X\mathcal F\mathsf X\).
The two summands are orthogonal.  In a fixed record \(T\) the
positions of states of \(\mathsf X P\mathsf X\) have pairwise
distances greater than \(L\). In fact if one position were zero then
\(T=\{0\}\). Otherwise two distinct such positions within \(L\)
would give both the existence and the absence of witnesses for
one of them in \(T\cup\{0\}\).

A step from \((x,S)\in\mathcal F\) to
\((x+\zeta,S\cup\{x\})\) is regular under the following two conditions.
\begin{enumerate}[label=(\alph*)]
\item \(1\le|\zeta|\le L\), and the support of \(\zeta\) is disjoint
from the support of \(z-x\) for every
\(z\in(S\cup\{0\})\cap B_{R_c}(x)\).
\item The new state is unmarked and its \(h\) is at most
\((h(x,S)-1)_+\).
\end{enumerate}
First disregard the cutoff at \(M_*\). A regular step from a safe
state again ends at a safe state. For an old point \(z\) or the origin
within \(R_c\) of \(x\), disjointness of the axes gives
\[
 |x+\zeta-z|=|\zeta|+|x-z|.
\]
In particular every old point near the new position was also near
the old one. All old witnesses persist, since the old position is
now in the record. If \(x\ne0\), its previous neighbor from (i)
and the new position witness \(x\). Two nearby old points cannot
witness the new position, since the sum of their distances to it
exceeds their mutual distance by at least \(2|\zeta|\). A return
to the origin would require \(|x|\le L\), when the distance
identity with \(z=0\) rules it out.

Starting anywhere in \(\mathcal F\), \(H\) regular steps reduce
\(h\) to zero. After \(2L+5\) further steps all record points
within \(L\) of the endpoint arose in the last \(L\) steps.
Indeed a point within \(4L\) increases its distance at each
step, while a point farther than \(4L\) cannot enter \(B_{3L}\)
of the new position in one step. Every recent point has its
predecessor and successor as witnesses. The last step supplies
a neighbor and excludes witnesses for the endpoint as above.
Thus \(4H\) consecutive regular steps suffice to reach a safe state.

Let \(J,J_1\) retain the regular entries of \(PUP,P_1UP_1\),
respectively, with the cutoff restored.
\begin{lemma}\label{seed:one}
Uniformly for \(0\le t\le v\) one has
\begin{align}
 \|J\|,\ \|J_1\|&\le1,\qquad J_1^{4H}=0,\qquad
            \|U\mathcal F\|\le1+O_*(\Delta),                      \label{seed:regular}\\
 \|PUP-J\|+\|P_1UP_1-J_1\|&+\|P_1UP\|
           +\|\mathcal F\mathsf X U\mathcal F\|
                                    =O_*(\Delta),                \label{seed:rare}\\
 J^{\trp}J&=\kappa_t\,P\ind_{\{n<M_*\}}+O_*(\Delta),\qquad
       \kappa_t=t^2(\mathscr K^2)_{00},\quad |\kappa_t|\le1-c_* .
                                                                    \label{seed:bilinear}
\end{align}
\end{lemma}
\begin{proof}
In an output row \((y,T)\), a regular preceding position \(x\)
must belong to \(T\cap B_L(y)\). If there were two candidates
\(x,x'\), rule (a) for \(x\) would give
\(|y-x'|=|y-x|+|x-x'|\), and the rule for \(x'\) would give the
reverse strict inequality.  Thus each regular row has at most one
predecessor. Each column has squared mass at most one by
\eqref{seed:free}. These facts give the contractions, even upon
further entrywise deletion. Nilpotence was just proved.

Group the input states by their record after the flip. The groups
have disjoint sets of output rows because the convolution preserves
this record. Each group has at most \(M_*+1\) columns, since the
preceding position is in the record. By \eqref{seed:free} the
operator norm of the part at distances greater than \(L\) is
bounded by the supremum of the Hilbert--Schmidt norms in these
groups, at most
\[
 \ct\sqrt{M_*+1}\exp(-c_*\sqrt L)
 \le \exp\big(-c_*(\log d)^2+O_{a'}(\log d)\big).
\]
This is negligible by \eqref{seed:scales}. By permutation symmetry and
\eqref{seed:free}, for each prescribed axis \(u\),
\[
 \sum_{\substack{|\zeta|\le L\\\zeta_u\ne0}}
      |\mathscr K(\zeta)|^2
 =\frac1d\sum_{|\zeta|\le L}|\supp\zeta|\,|\mathscr K(\zeta)|^2
 \le L/d .
\]
At most \(R_c((2R_c+H)^{p_c}+1)=O_*(1)\) axes occur in
condition (a), so the squared mass violating that condition is
\(O_*(1/d)\) in each column. Disjointness ensures an unmarked
landing. For \(1\le r\le3L\), the new count is at most
\(1+(2r-2+h)^{p_c}\le(2r+(h-1)_+)^{p_c}\), as each old point
contributing to it was at distance at most \(r-1\) before the step.
At radius zero the count is zero.

For \(r>3L\), count an axis collision when the displacement
from \(x\) to an old point in \(B_{r+L}(x)\) shares an axis
with \(\zeta\). The expected count under the squared masses
is at most
\[
             (2r+2L+h)^{p_c} L(r+L)/d .
\]
All other contributing points were within \(r-1\) of \(x\).
A failure thus requires at least
\[
 (2r+(h-1)_+)^{p_c}-(2r-2+h)^{p_c}-1
                      \ \ge\ c_{p_c}(r+h)^{p_c-1}
\]
axis collisions. It suffices to sum the ratio up to
\(\lceil (M_*+3)^{1/p_c}\rceil=:r_*\). By Markov's inequality
the total failing mass per column is at most
\[
 \frac{\ct_{p_c} L}{d}
     \sum_{3L<r\le r_*}(r+h)(r+L)
 \le O_*\big(d^{-1+3(2a'+5)/p_c}\big).
\]
At larger radii the count bound is automatic. A row with a short
predecessor has at most \(1+(4L+H)^{p_c}\) of them, by applying
the count bound at one such predecessor. Hence any matrix \(D\)
formed by retaining a subset of the failing short entries satisfies
\[
 \|Df\|^2\le\big(1+(4L+H)^{p_c}\big)
          \sum_j |f_j|^2\sum_i|D_{ij}|^2
 \le O_*(d^{-1+3(2a'+5)/p_c})\|f\|^2 .
\]
Since \(3(2a'+5)/p_c<\epsilon/2\), the norm cost is
\(O_*(\Delta)\). The regular entries of \(U\mathcal F\), even the
ones reaching above the cutoff, have at most one predecessor per row
and column squared mass at most one. Regular steps from \(P\) which
stay below the cutoff land in \(P\), and all regular landings are
unmarked. This proves \eqref{seed:regular}--\eqref{seed:rare}.
For \eqref{seed:bilinear}, columns of \(J\) have disjoint supports.
At a safe state below the cutoff, the diagonal entry of
\(J^{\trp}J\) differs from \(t^2\sum_\zeta\mathscr K(\zeta)^2
=\kappa_t\) by at most the discarded squared mass.
Equation \eqref{seed:free} gives the strict gap for \(|\kappa_t|\).
\end{proof}

\subsection{Elimination of intermediate states}

Identify a pair \(u_+,u_-\in\mathcal F\) with
\(u_++\mathsf X u_-\in\mathcal E\). We order the two components
as unmarked and marked. The compression of \(U\) to the
intermediate pair \(P_1\oplus P_1\) has matrix
\[
 Z=\begin{pmatrix}A_1&B_1\\ C_1&A_1^{\trp}\end{pmatrix},
 \quad A_1=P_1UP_1,\quad B_1=P_1U\mathsf X P_1,\quad
 C_1=P_1\mathsf X U P_1 .
\]
Since \(A_1=J_1+O_*(\Delta)\), \eqref{seed:regular} gives
\[
 \max_{j\le4H}\|A_1^j\|\le(1+O_*(\Delta))^{4H}\le2,\qquad
 \|A_1^{4H}\|\le\sum_{j<4H}
    \|A_1^j(A_1-J_1)J_1^{4H-1-j}\|=O_*(\Delta).
\]
Thus \(\mathcal H=(I-A_1)^{-1}\) exists with
\[
 \|\mathcal H\|
 \le \frac{\sum_{j<4H}\|A_1^j\|}{1-\|A_1^{4H}\|}
 \le \frac{8H}{1-O_*(\Delta)}=O_*(1).
\]
For
\[
 Z_C=\begin{pmatrix}0&0\\C_1&0\end{pmatrix},\qquad
 N_1=\begin{pmatrix}
  \mathcal H&\mathcal H B_1\mathcal H^{\trp}\\
  0&\mathcal H^{\trp}
 \end{pmatrix}
\]
we have \(N_1=(I-Z+Z_C)^{-1}\). By \eqref{seed:rare},
\(\|C_1\|=O_*(\Delta)\). Together with
\(\|B_1\|\le\|\mathscr K\|\lesssim1\) this gives
\(\|N_1 Z_C\|=O_*(\Delta)\), whence
\begin{equation}
 (I-Z)^{-1}=(I-N_1 Z_C)^{-1}N_1
       =\sum_{j=0}^{D_*-1}(N_1Z_C)^j N_1+O_*(\Delta^{D_*}).         \label{seed:mid}
\end{equation}

For the exterior pair \(u,w\in P\), write \(E_+u+E_-w\) for
the extension of \(u+\mathsf X w\) obtained by adjoining the
intermediate pair of \(U(u+\mathsf X w)\) acted on by \((I-Z)^{-1}\).
Define \(\mathsf V,\mathsf T,\mathsf R\) by the elimination formula
\begin{align}
 \mathcal E(I-U)(E_+u+E_-w)
 &=u-\mathsf V u-\mathsf T w \nonumber\\
 &\quad+\mathsf X(w-\mathsf R u-\mathsf V^{\trp}w).
                                                                  \label{seed:elim}
\end{align}
In detail, write \(U_{ee},U_{ei},U_{ie},Z\) for the four blocks
of \(\mathcal E U\mathcal E\) in the decomposition into the
exterior pair \(P\oplus P\) and the intermediate pair
\(P_1\oplus P_1\). By the Schur complement,
\[
 \begin{pmatrix}
   \mathsf V&\mathsf T\\ \mathsf R&\mathsf V^{\trp}
 \end{pmatrix}
      =U_{ee}+U_{ei}(I-Z)^{-1}U_{ie}.
\]
The transpose in this formula follows because the involution
\(\mathsf X\) interchanges the two copies on both spaces and
\(\mathsf X U^{\trp}\mathsf X=U\). The same symmetry passes to
the intermediate inverse. In particular \(\mathsf T\) and
\(\mathsf R\) are symmetric.

With \(I_P\) denoting the inclusion we obtain the operator bounds
\begin{align}
 \mathsf V-J&=O_*(\Delta),& \mathsf T&=O_*(1),&
 \mathsf R&=O_*(\Delta^2),\nonumber\\
 E_+-I_P&=O_*(\Delta),& E_-&=O_*(1).                       \label{seed:extbounds}
\end{align}
Indeed both blocks from the first exterior component into the
intermediate pair are \(O_*(\Delta)\) by \eqref{seed:rare}. The
row from that pair to the second exterior component consists of
their transposes in reverse order. The direct term in
\(\mathsf R\) is \(tP\mathsf X\mathscr K\mathsf X P\). Its diagonal
is zero, and its off-diagonal elements at fixed flipped record have
distance greater than \(L\) by safety. The column truncation in Lemma~\ref{seed:one} thus bounds this
term by \(\ct\sqrt{M_*+1}e^{-c_*\sqrt L}\). In particular
\[
 \|\mathsf R\|\le\ct\sqrt{M_*+1}e^{-c_*\sqrt L}
              +O_*(\Delta)\|(I-Z)^{-1}\|O_*(\Delta)=O_*(\Delta^2).
\]
Using only one small block or neither in the other entries gives
the remaining estimates in \eqref{seed:extbounds}.

\subsection{Local expansions independent of the count cutoff}\label{seed:localizing}

The bound \(4H\) on the nilpotence index controls
\(\|\mathcal H\|\). Using it also to determine the range of a
product would require \(H\) to dominate a multiple of itself.
We therefore bound the relevant powers in both directions on a
smaller class of inputs.

\paragraph{Endpoints of regular paths.}
For integers \(R_0\ge r\ge L\) of order \(O_*(1)\), suppose
\(H\ge100R_0\), \(R_c\ge1000R_0 L\). Let \(\mathcal B(R_0)\)
consist of the endpoints in \(P\) of the following paths.
\begin{itemize}
\item A path of \(20R_0\) steps of \(J\) from any safe state.
\item A path of fewer than \(20R_0\) such steps, including zero
steps, starting at \((z,\varnothing)\), \(|z|\le L\).
\end{itemize}
A path here and in the support estimates need only satisfy the
rules for its steps, even if the coefficient is zero. Write
\(\mathcal L_{R_0}(r)\) for all states \((x,T)\), marked or
unmarked, for which some \((z,S)\in\mathcal B(R_0)\) satisfies
\begin{equation}
 |x-z|\le r,\qquad T\mathbin\triangle S\subset B_r(z),\qquad
                  |T\mathbin\triangle S|\le r.                    \label{seed:local}
\end{equation}
For a regular path of \(j\) steps with \(jL\le R_c/10\), the
successive displacements have pairwise disjoint sets of axes.
Indeed, after the first step the initial position of the path stays
in the record and the displacement from it uses all previously used
axes by induction. Thus the path is geodesic with strictly increasing
distance from the starting point. An old record point or the anchor
\(0\) initially at distance at most \(3R_c/4\) increases its distance
by the entire path length. More distant points remain outside the
final \(R_c/2\) ball. Hence in the first type of path defining
\(\mathcal B(R_0)\), record points at distance \(<20R_0\) of the
endpoint all lie on the path. For the second type there are no
old record points.

Temporarily abbreviate \(\mathcal L_{R_0}(r)\) to \(\mathcal L(r)\).
By safety at \(z\), each \((x,T)\in\mathcal L(r)\) satisfies
\[
 n_s(x,T)\le (2s+2r)^{p_c}+r\le(2s+3r)^{p_c}.
\]
At layer at most \(M_*\) it belongs to \(\mathcal E\), since erasing
a mark at the position only lowers the count. Moreover
\(\dist(x,T\cup\{0\})\le3r+L\).  In fact if the regular final path
has total length greater than \(r\), a point of it at distance in
\([r+1,r+L]\) from \(z\) was retained. If the total length is at
most \(r\), the path came from the empty record, and the anchor is
close. These arguments also apply after a bounded number of extra
flips at the present position, increasing \(r\) accordingly.

\begin{lemma}[Exit in the two directions]\label{seed:short}
For \(R_0\ge r\ge L\), \(H\ge100R_0\) and \(R_c\ge1000R_0 L\),
\begin{equation}
   J_1^{10r}\mathcal L(r)=0,\qquad
             (J_1^{\trp})^{10r}\mathcal L(r)=0.              \label{seed:shorten}
\end{equation}
\end{lemma}
\begin{proof}
In the forward direction the initial \(h\) is at most \(3r\).
After that many steps and \(2L+5\) more the state must be safe.
For the reverse direction, suppose a path of \(10r\) reverse
steps exists. Start with \((x_0,T_0)=(x,T)\) from
\eqref{seed:local}.  At step \(i\) it takes
\(x_i\in T_{i-1}\) and \(T_i=T_{i-1}\setminus\{x_i\}\).
Read forward, this is a regular path, so
\(d_i=|x_i-x_0|\) is strictly increasing with increments in
\([1,L]\). Let \(l\) be the first index with \(d_l>6r\). Then
\(d_l\le7r\). Write \(s_i=|x_i-z|\).
When \(2r<d_i\le d_l\), we have \(r<s_i\le8r\).
All these \(x_i\) are unchanged points of \(S\) and lie on the
original regular path ending at \(z\). In this segment \(s_i\)
is strictly monotone. Indeed the middle point of any ordered triple
on a geodesic is determined by the distance equality, and all three
points are on both geodesics. The first point with \(d_i>2r\)
has \(s_i\le4r\), whereas \(s_l>5r\), so \(s_i\) is increasing.
In particular \(x_{l-1}\) is on the original path on the side of
\(x_l\) closer to \(z\).  There is such a predecessor since
\(d_{l-1}>5r\).

No point of \(T_l\) lies in \(B_r(z)\), for it would persist
along the regular path \(x_l,\ldots,x_0\) and increase its distance
by \(d_l>6r\), whereas \(B_r(z)\subset B_{2r}(x_0)\).
Nor can \(T_l\) contain any point of the original path strictly
after \(x_l\). Viewed from \(x_l\), that point and \(x_{l-1}\)
share an axis of the next displacement of the original path, in
violation of (a) for \(x_l\to x_{l-1}\). The distances here are
at most \(s_l<R_c\). Every erased point lies at distance at most
\(s_l\) from \(z\), by monotonicity on the indicated segment and
the bound \(s_i\le3r\) when \(d_i\le2r\). Consequently
\(T_l=S\setminus B_{s_l}(z)\), exactly the record of the original
path at \(x_l\) before its flip. That path was safe throughout.
This contradicts membership of \((x_l,T_l)\) in \(P_1\).
\end{proof}

\paragraph{Products with a prescribed range.}
For an expression \(W\) of norm \(O_*(1)\) we use an increasing
integer bound \(b_W(r)\ge r\) of order \(O_*(1)\) for
\(r=O_*(1)\), independent of \(H,R_c\).
Given \(R_0\ge b_W(r)\), a \emph{local expansion} is a finite sum
\(W^\circ\) of products such that
\begin{align}
 \|(W-W^\circ)\mathcal L_{R_0}(r)\|&=O_*(\Delta^{D_*}),\nonumber\\
 W^\circ\mathcal L_{R_0}(r)&\subset
                    \mathcal L_{R_0}(b_W(r)).                      \label{seed:approx}
\end{align}
The inclusion concerns coordinate support. Each product moves the
position by a total path length at most \(b_W(r)-r\) and flips at
most \(b_W(r)-r\) sites, all at positions so reached.  The number
of products and their lengths are \(O_*(1)\).  These products use
only coordinate projections \(\mathcal F,P,P_1\), layer and
marked-state tests, flips, and finite-range convolutions. A layer
test uses only \(n(x,S)\), and a marked-state test uses only
\(\ind_{\{x\in S\}}\). Each convolution takes \((x,S)\) to
\((x+\zeta,S)\) with coefficient \(c(\zeta)\) independent of both
\(x\) and the record \(S\). The projections just specified are
part of this definition. When only the norm and support in
\eqref{seed:approx} are required, we also allow powers of \(J\).
For comparison of coefficients at different starting points we
exclude these powers, since their entries test the displacements
against the old record.

The following rules construct the expansions and their bounds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Coordinate projections and inclusions preserve \(r\), and
\(\mathsf X\) costs one. For \(\mathscr K\) truncate at
\((Lr)^4\) and take \(b_{\mathscr K}(r)=r+(Lr)^4\). By the
nearby-point property following \eqref{seed:local}, a fixed record
has at most \((M_*+R_0+1)(2d+1)^{4r+1}\) possible input positions.
The Hilbert--Schmidt error for these columns is therefore at most
\[
 \ct\sqrt{M_*+R_0+1}\,(2d+1)^{2r+1/2}e^{-c_*(Lr)^2}.
\]
Its logarithm is \(-c_*(Lr)^2+O((1+r)\log d)\), giving a
negligible error. This applies equally to the transpose convolution.
\item For a sum take the maximum of the bounds. For \(W_2W_1\)
take \(b_{W_2}(b_{W_1}(r))\). The exact error decomposition is
\[
 W_2(W_1-W_1^\circ)+(W_2-W_2^\circ)W_1^\circ .
\]
For the second term we have
\[
 \|(W_2-W_2^\circ)W_1^\circ\mathcal L(r)\|
 \le\|(W_2-W_2^\circ)\mathcal L(b_{W_1}(r))\|
           \|W_1^\circ\mathcal L(r)\|=O_*(\Delta^{D_*}).
\]
This avoids a global norm bound for a large truncated convolution. We use this composition
rule for a fixed number of factors and for sums of \(O_*(1)\)
terms with common bounds.
\item For \(\mathcal H\) and \(\mathcal H^{\trp}\) take
\(b(r)=(1+10L)^{D_*}r\). Put \(A_L=P_1t\mathscr K_L\mathsf X P_1\).
By the column estimate in Lemma~\ref{seed:one},
\(\|A_L-A_1\|=\|A_L^{\trp}-A_1^{\trp}\|\) is negligible.
Let \(T\) denote either \(A_L\) or \(A_L^{\trp}\) and
\(J'\) the corresponding regular operator \(J_1\) or \(J_1^{\trp}\).
Define \(r_i=(1+10L)^ir\) for \(0\le i\le D_*\).
For \(i<D_*\) we have
\begin{align*}
 \|T^{10r_i}\mathcal L(r_i)\|
 &\le \|(J')^{10r_i}\mathcal L(r_i)\|
        +\sum_{j<10r_i}\|T^j(T-J')(J')^{10r_i-1-j}\|\\
 &\le 0+20r_i\|T-J'\|=O_*(\Delta)
\end{align*}
by \eqref{seed:shorten} and the power bound through \(4H\).
These \(10r_i\) steps move the support into \(\mathcal L(r_{i+1})\).
Thus for \(m_1=\sum_{i<D_*}10r_i\),
\[
 m_1L=b(r)-r,\qquad
 \|T^{m_1}\mathcal L(r)\|=O_*(\Delta^{D_*}).
\]
For the corresponding untruncated matrix \(A_1\) or \(A_1^{\trp}\),
denoted by \(T_\infty\), use
\[
 (I-T_\infty)^{-1}-\sum_{j<m_1}T^j
   =\sum_{j<m_1}(T_\infty^j-T^j)+(I-T_\infty)^{-1}T_\infty^{m_1}.
\]
Since \(m_1\le4H\), telescoping bounds each difference of powers
up to \(m_1\) by \(4m_1\|T_\infty-T\|\), which is negligible.
The last term on \(\mathcal L(r)\) therefore costs
\(O_*(1)O_*(\Delta^{D_*})\).
The products use the full restricted convolutions and never test
condition (a) for regularity.
\item By \eqref{seed:mid} and the preceding composition rules,
\((I-Z)^{-1}\) has such an expansion, working one matrix block
at a time. Hence so do the three effective blocks in
\eqref{seed:elim}, \(E_\pm\), and the transposes of these expressions
when needed. For transposes one applies the same construction in
the reversed order with each factor transposed, including the
separate argument for \(\mathcal H^{\trp}\) in part (iii).
\item Let \(V_L=Pt\mathscr K_L\mathsf X P\).
By Lemma~\ref{seed:one} the norm of \(V_L-J\) is
\(O_*(\Delta)\). For \(j=O_*(1)\), use the exact product \(V_L^j\)
or its transpose with bound \(r+jL\). The support version allows \(J^j\)
with the same bound. If \(W\) has \eqref{seed:approx} and
\(W-V_L=O_*(\Delta)\), expand \(W^j\) in the difference, keeping
terms with fewer than \(D_*\) differences. The sum of the norms of
the remaining terms is at most
\[
 \sum_{i=D_*}^j\binom ji(1+\ct_*\Delta)^{j-i}(\ct_*\Delta)^i
                                      =O_*(\Delta^{D_*})
\]
with \(\ct_*=O_*(1)\), since \(\binom ji\le j^i\) and
\(j\ct_*\Delta=o(1)\).
Each retained term has at most \(D_*\) stretches of powers of
\(V_L\) and fewer than \(D_*\) differences, so the number of
composition rules is fixed. An identical argument applies to
an expression close to \(V_L^{\trp}\) using that matrix as the
base. In particular it applies to \(\mathsf V,\mathsf V^{\trp}\).
\end{enumerate}
The bound functions in this list use only \(L,D_*,r\), prescribed
power lengths and a finite number of sums, maxima and compositions.
All coefficients in the products are bounded, and the only stretches
of unbounded length are the powers of \(A_L,V_L\), their transposes,
and, for support only, \(J\).  Each individual product contains a
bounded number of other single steps. The bound on that number can
depend on the finite recursion depth.  This observation follows by
induction through the five rules, since the difference expansion
in part (v) limits the number of insertions.

\subsection{Cancellation in a transposed product}

\begin{lemma}\label{seed:gain}
Suppose \(W=PWP\) has a local expansion as in
\eqref{seed:approx} with no \(J\) in the approximating products
and \(\|W\|=O_*(\Delta^k)\) for an integer \(0\le k<D_*\).
Let
\[
        r=\max\{4L,b_W(L)\},\qquad m_W=200rL .
\]
For \(H\ge100r\), \(R_c\ge1000rL\) and \(m_W L<R_c/10\),
\begin{equation}\label{seed:transgain}
        \|(\mathsf V^{\trp})^{m_W}W\mathsf V^{m_W}\|
                                        =O_*(\Delta^{k+1}).
\end{equation}
\end{lemma}

\begin{proof}
In this proof \(m=m_W\) denotes a path length. By
\eqref{seed:extbounds}, \(\|\mathsf V\|\le1+O_*(\Delta)\), so
\[
 \|\mathsf V^m-J^m\|
 \le \sum_{j<m}\|\mathsf V^j\|\,\|\mathsf V-J\|\,\|J^{m-1-j}\|
 =O_*(\Delta).
\]
The cost of replacing both powers in \eqref{seed:transgain} is
\(O_*(\Delta)\|W\|\). Endpoints of paths of at least \(20r\)
regular steps from \(P\) belong to \(\mathcal B(r)\) by retaining
the final \(20r\) steps. Use \(R_0=r\) with input radius \(L\)
in \eqref{seed:approx}. The cost of replacing \(W\) by \(W^\circ\)
is \(O_*(\Delta^{D_*})\), and
\begin{equation}
                  \|W^\circ\mathcal B(r)\|=O_*(\Delta^k).         \label{seed:restricted}
\end{equation}
Include \(P\) at both ends of \(W^\circ\).
A nonzero matrix element joins positions at distance at most \(r\).
The symmetric difference of the records lies in the intersection
of the two radius-\(r\) balls, by the total path length bound.

\paragraph{A common state of two paths.}
For \(i=100r\), denoting deletion of off-diagonal entries by
\(\diag_{\mathrm{mat}}\), we have
\begin{align}
 (J^m)^{\trp}W^\circ J^m
    &=\sum_{|j-i|\le4r}(J^{m-j})^{\trp}D_j J^{m-i},\nonumber\\
 D_j&=\diag_{\mathrm{mat}}\big((J^j)^{\trp}W^\circ J^i\big).
                                                                    \label{seed:cut}
\end{align}
Consider two \(m\)-step paths contributing to the left side,
\(x_0,\ldots,x_m\) on the right and \(z_0,\ldots,z_m\) on the
left. The point \(x_{m-i}\) has distance in \([i,iL]\) from \(x_m\)
and in \([i-r,iL+r]\subset(r,m)\) from \(z_m\).
The symmetric-difference constraint puts it in both terminal records.
Since \(mL<R_c/10\), every record point at distance strictly less
than \(m\) from the corresponding endpoint was added by its path.
Thus \(x_{m-i}=z_{m-j}\) for a unique \(j\).

The common record points at distance less than \(m\) from both
endpoints have the same order on the two geodesics. There are
such points at distances in \([3r,3r+L]\) and \([10r,10r+L]\)
from \(x_m\), using the step bound and the symmetric-difference
condition. These two points have the same relative order with
respect to the two endpoints since their distance levels differ
by more than \(2r\). On a geodesic the betweenness of any three
points follows from their distances, so this pair fixes the order
on the whole common set. All points added at or after the cut are
within \(iL+2r<m\) of both endpoints. Any point in just one terminal
record was added after the cut, since it is within \(r\) of the
endpoint. Every common point added at or after the cut on one side
was also added at or after it on the other side by the common order.
Subtracting the two final segments therefore leaves equal records
at the cut. In the two final segments only points within distance \(r\)
of the respective endpoints can be unmatched. Each such ball
contains at most \(r+1\) points of its path, so
\(|j-i|\le2r+2\le4r\).
Conversely the terms on the right in \eqref{seed:cut} concatenate
such paths with identical cut states, and the cut on the left is
unique. This proves the identity entry by entry.

\paragraph{Dependence on the layer.}
For each \(j\) in \eqref{seed:cut} we now prove that there is a
scalar function \(d_j\) of the layer such that
\begin{equation}
 D_j=d_j(n)P+O_*(\Delta^{k+1}),\qquad
                \|d_j\|_\infty=O_*(\Delta^k).                    \label{seed:dj}
\end{equation}
Compare two safe starting states of equal layer. The layer cut for
length \(l=i\) or \(l=j\) either kills both columns or kills
neither. In the latter case use the same possible displacement
sequences for these two states, with one-step squared mass
\(t^2|\mathscr K(\zeta)|^2\) on \(1\le|\zeta|\le L\).
Retain sequences regular from both starts for which both records
also satisfy, at each step \(u=1,\ldots,l\),
\begin{equation}
 n_s(x_u,S_u)\le(2s-u)^{p_c}
       \qquad(s\ge\lceil R_c/2\rceil-l+u).                        \label{seed:margin}
\end{equation}
Here \(S_u\) is the current record. The initial inequality is
safety. Given all earlier inequalities, at radius \(s\) the
noncolliding points come from the earlier radius \(s-1\), so
the resulting count including the new mark is at most
\(1+(2s-u-1)^{p_c}\). The gap to the allowance is at least
\(c_{p_c}s^{p_c-1}\), since \(s\ge R_c/2-l\gg l\).
As in Lemma~\ref{seed:one}, the mean number of colliding points
under the squared one-step masses is at most
\((2s+2L)^{p_c}L(s+L)/d\). For
\(s>s_*:=\lceil 2(M_*+3)^{1/p_c}+2m\rceil\) the right side of
\eqref{seed:margin} exceeds \(M_*+1\). Summing over both starts
and all possible first failures of \eqref{seed:margin} costs at most
\[
 2l\sum_{R_c/2-l\le s\le s_*}
 \frac{(2s+2L)^{p_c}L(s+L)}{d\,c_{p_c}s^{p_c-1}}
 \lesssim_{p_c}\frac{lLs_*^3}{d}
       =O_*\big(d^{-1+3(2a'+5)/p_c}\big).
\]
Failures of regularity satisfy the same estimate by the column
bound in Lemma~\ref{seed:one}.
The output determines every regular predecessor. Thus the
discarded regular paths have distinct outputs in each column and
the lost column norm is \(O_*(\Delta)\).
All these columns lie in \(\mathcal B(r)\). If \(u,v\) are the two
columns in a diagonal entry, and \(u',v'\) their restrictions to
the retained paths, then
\[
 |u^{\trp}W^\circ v-(u')^{\trp}W^\circ v'|
 \le(\|u-u'\|\|v\|+\|u'\|\|v-v'\|)\,
                              \|W^\circ\mathcal B(r)\|
 =O_*(\Delta^{k+1})
\]
by \eqref{seed:restricted}.

To compare matrix elements of \(W^\circ\) between retained
paths, we check each of the tests allowed in its products. At
the endpoint of a length-\(l\) path, the product can move the
position by at most \(r\) and make at most \(r\) flips. For a count test of
radius \(s\), if \(s+r<l\), it sees only the new string. If
\(l\le s+r<R_c/2\), the bound on that count is
\[
                 [2(s+r-l)]^{p_c}+l+r\le(2s)^{p_c}
\]
by safety of the old state and the increase in distance of old
points. If \(s+r\ge R_c/2\), \eqref{seed:margin} at the end of
the string gives \((2s+2r-l)^{p_c}+r\le(2s)^{p_c}\).
These inequalities use \(l\ge96r\). For instance, in the middle
range \(s\ge l-r\), the difference of the two powers is at least
\(2(l-r)(2s)^{p_c-1}\), larger than \(l+r\). In the last range
the corresponding difference is at least
\((l-2r)(2s)^{p_c-1}\). Thus counts that could see the old record
pass even the test for \(h=0\). The tests for witnesses see at most
another \(2L\) beyond the modified region and cannot see the
anchor. The layer is initially the same for the two starts, and the
flips in a given product see the same local record under translation.
More explicitly, let \(S_0\) be the starting record and let
\(C_1,C_2\) be the positions added by the two strings. They are
disjoint from \(S_0\) because regular steps start and end at
unmarked positions. The set \(D\) of positions flipped an odd
number of times by a product in \(W^\circ\) also misses \(S_0\),
since every such position is within \(r\) of the endpoint of
the right string. The matching condition for the records is
\[
        (S_0\cup C_1)\mathbin\triangle D=S_0\cup C_2
                \quad\Longleftrightarrow\quad
                      C_1\mathbin\triangle D=C_2 .
\]
The right side is unchanged by translation, as is the condition
on the final position. The convolutions are translation invariant
and the products for \(W^\circ\) contain no regular-step tests.
Thus the retained sums agree.
Choosing one diagonal entry per nonempty layer for \(d_j\), and
zero on empty layers, proves \eqref{seed:dj} by \eqref{seed:restricted}.

\paragraph{The transposed powers.}
Since \(J\) raises the layer by one, \(d(n)J^s=J^s d(n+s)\).
Iterating \eqref{seed:bilinear} therefore yields
\[
 (J^s)^{\trp}J^s=\kappa_t^s P\ind_{\{n+s\le M_*\}}
                     +O_*(\Delta)\qquad(1\le s\le m).
\]
At each step the extra error has norm at most the error in
\eqref{seed:bilinear} times the squared norm of a contraction.
In the summand of \eqref{seed:cut} take \(s=\min(m-i,m-j)\).
After insertion of \eqref{seed:dj}, its middle \(s\) pairs have norm
\begin{align*}
 \|(J^s)^{\trp}d_j(n)J^s\|
 &=\|(J^s)^{\trp}J^s d_j(n+s)\|\\
 &\le\big((1-c_*)^{m-i-4r}+O_*(\Delta)\big)O_*(\Delta^k)
       =O_*(\Delta^{k+1}),
\end{align*}
since \(m-i-4r=r(200L-104)\). There are only \(8r+1\) terms.
The approximation error \(O_*(\Delta^{D_*})\) is admissible
because \(k<D_*\). This proves \eqref{seed:transgain}.
\end{proof}

\subsection{The forward equation and its source}

The off-diagonal blocks in \eqref{seed:elim} have different sizes.
We approximate an invariant graph of the effective transfer, writing
the second component as a function of the first. Throughout this
calculation all norms are on the Walsh Hilbert space.

\paragraph{Approximate invariance.}
We use \(X^{(j)}\) for a sequence of linear maps on \(P\),
distinct from the sign field \(X\). Let \(X^{(2)}=0\), and for
\(2\le j<D_*\) define
\begin{align}
 D^{(j)}
   &=X^{(j)}-\mathsf R-
      \mathsf V^{\trp}X^{(j)}(\mathsf V+\mathsf T X^{(j)}),
       \nonumber\\
 S^{(j)}
   &=\sum_{l=0}^{m_j-1}(\mathsf V^{\trp})^l
                          D^{(j)}\mathsf V^l,\qquad
           X^{(j+1)}=X^{(j)}-S^{(j)},                            \label{seed:iterate}
\end{align}
where \(m_j=m_{D^{(j)}}\) is specified by Lemma~\ref{seed:gain}.
All these expressions have local expansions without a regular-step
test. Indeed \(D^{(2)}=-\mathsf R\) has one. Once \(m_j\) is fixed,
the power rule in Section~\ref{seed:localizing} gives the expansions
in \(S^{(j)}\), hence also those for \(X^{(j+1)}\) and \(D^{(j+1)}\).

Suppose \(\|X^{(j)}\|=O_*(\Delta^2)\) and
\(\|D^{(j)}\|=O_*(\Delta^j)\), as holds initially by
\eqref{seed:extbounds}. Since \(m_j=O_*(1)\),
\(\max_{l\le m_j}\|\mathsf V^l\|\le(1+O_*(\Delta))^{m_j}\le2\),
giving \(S^{(j)}=O_*(\Delta^j)\). The identity
\[
 S^{(j)}-\mathsf V^{\trp}S^{(j)}\mathsf V
 =D^{(j)}-(\mathsf V^{\trp})^{m_j}D^{(j)}\mathsf V^{m_j}
\]
and expansion of the quadratic term yield
\begin{align*}
 D^{(j+1)}
 &= (\mathsf V^{\trp})^{m_j}D^{(j)}\mathsf V^{m_j}\\
 &\quad+\mathsf V^{\trp}\big(
 X^{(j)}\mathsf T S^{(j)}+S^{(j)}\mathsf T X^{(j)}
                 -S^{(j)}\mathsf T S^{(j)}\big).
\end{align*}
The first term is \(O_*(\Delta^{j+1})\) by Lemma~\ref{seed:gain}
applied with \(k=j\). The second line costs
\(O_*(\Delta^{j+2}+\Delta^{2j})=O_*(\Delta^{j+2})\).
Since \(X^{(j+1)}=O_*(\Delta^2)\), induction gives
\begin{align}
 X_*&=X^{(D_*)}=O_*(\Delta^2),&
 Y&=\mathsf V+\mathsf T X_*=J+O_*(\Delta),\nonumber\\
 D_{\mathrm{err}}&=X_*-\mathsf R-\mathsf V^{\trp}X_*Y
                                   =O_*(\Delta^{D_*}).             \label{seed:graph}
\end{align}
The definition of \(D^{(D_*)}\) here uses the first line of
\eqref{seed:iterate}.

For \(w_1\in P\) let \(u_1=E_+w_1+E_-X_*w_1\) and
\(h_1=(I-Y)w_1\). The second component of the residual in
\eqref{seed:elim} is
\[
 (X_*-\mathsf R-\mathsf V^{\trp}X_*)w_1
    =D_{\mathrm{err}}w_1-\mathsf V^{\trp}X_*h_1.
\]
Consequently
\begin{equation}
 \mathcal E(I-U)u_1=h_1+
           \mathsf X(D_{\mathrm{err}}w_1-\mathsf V^{\trp}X_*h_1).
                                                                  \label{seed:projection}
\end{equation}
Since \(u_1,\mathsf X u_1\in\mathcal E\), the two linear terms
in \eqref{seed:coerce} see only this projection. Dropping the
nonpositive term and using \(\|w_1\|\le\|u_1\|\le2\|w_1\|\) gives
\begin{align*}
 \rho\|w_1\|^2
 &\le 2(1+|\gamma|)\|u_1\|\|\mathcal E(I-U)u_1\|\\
 &\le \ct\|w_1\|\|h_1\|+O_*(\Delta^{D_*})\|w_1\|^2 .
\end{align*}
By \eqref{seed:scales} the last coefficient is \(o(\rho)\), so
\(\|(I-Y)w_1\|\gtrsim \rho\|w_1\|\). All lengths can be chosen
independently of \(t\). The intermediate inverse varies continuously
in norm by \eqref{seed:mid}, hence so does \(Y\), with \(Y=0\)
at \(t=0\). The continuation argument of Lemma~\ref{seed:optical}
gives
\begin{equation}
                       \|(I-Y)^{-1}\|\le \ct/\rho .                 \label{seed:forwardinverse}
\end{equation}

\paragraph{The source in the second component.}
At \(t=v\) take \(h=\mathscr K_L\delta_0\) in the empty record.
By \eqref{seed:free} this vector belongs to \(P\), with
\(\|h\|=1+o(1)\) and \(h(0)=0\). Substituting \(h_1=h\) into
\eqref{seed:projection} would leave the term
\(-\mathsf V^{\trp}X_*h\) of order \(O_*(\Delta^2)\). For its
correction define
\[
 W=\mathsf V^{\trp}(I+X_*\mathsf T),\qquad
 \Psi=\mathsf V^{\trp}X_*,\qquad f_j=W^j\Psi h .
\]
By \eqref{seed:extbounds} and \eqref{seed:graph},
\(W-V_L^{\trp}=O_*(\Delta)\) and \(W-J^{\trp}=O_*(\Delta)\). By the power rule for local
expansions, \(W^j\Psi\) has \eqref{seed:approx} for every prescribed
\(j=O_*(1)\). In particular
\begin{equation}
       \|\ind_{\{n>b_{W^j\Psi}(L)\}}f_j\|=O_*(\Delta^{D_*}),        \label{seed:sourcelocal}
\end{equation}
since an initially empty record can acquire at most one point
per flip. Starting with \(j_0=0\), choose
\(j_{i+1}=j_i+b_{W^{j_i}\Psi}(L)+1\). The transpose \(J^{\trp}\)
lowers the layer strictly, so its power \(j_{i+1}-j_i\) kills the
low layers in \eqref{seed:sourcelocal}.  Telescoping against the
same power of \(W\) costs \(O_*(\Delta)\) in norm. Thus
\[
 \|f_{j_{i+1}}\|\le O_*(\Delta)\|f_{j_i}\|+O_*(\Delta^{D_*}).
\]
Iteration from \(\|f_0\|=O_*(\Delta^2)\) gives
\(\|f_{j_*}\|=O_*(\Delta^{D_*})\) for \(j_*=j_{D_*}\).
We take
\begin{align}
 C_h&=\sum_{l<j_*}W^l\Psi,\qquad \alpha=C_hh,\qquad
 h'=(I+\mathsf T C_h)h,\nonumber\\
 w_2&=(I-Y)^{-1}h',\qquad
 u=E_+w_2+E_-(X_*w_2+\alpha).                                    \label{seed:solution}
\end{align}
The powers of \(W\) in this sum have norm at most two, so \(C_h\)
has a local expansion and \(\|C_h\|=O_*(\Delta^2)\). With \(w_2\)
identified with its inclusion, \eqref{seed:extbounds} gives
\begin{gather*}
 \|h'-h\|=O_*(\Delta^2),\qquad
 \|w_2\|\ge\|h'\|/\|I-Y\|\ge c_*>0,\\
 \|u-w_2\|\le\|E_+-I_P\|\|w_2\|+\|E_-\|(\|X_*\|\|w_2\|+\|\alpha\|)
             \le O_*(\Delta)\|w_2\| .
\end{gather*}
In \eqref{seed:elim} the first residual is \(h'-\mathsf T\alpha=h\).
For the second residual, use \(h'=h+\mathsf T\alpha\) to compute
\begin{align*}
 (I-\mathsf V^{\trp})(X_*w_2+\alpha)-\mathsf R w_2
 &=D_{\mathrm{err}}w_2-\Psi h'+(I-\mathsf V^{\trp})\alpha\\
 &=D_{\mathrm{err}}w_2-\Psi h+(I-W)\alpha\\
 &=D_{\mathrm{err}}w_2-f_{j_*}.
\end{align*}
Thus
\begin{equation}
  \mathcal E(I-U)u=h+\mathsf X(D_{\mathrm{err}}w_2-f_{j_*}).            \label{seed:sourceeq}
\end{equation}

\subsection{The residual outside the retained states}

Let \(P_{\mathrm{out}}=(I-\mathcal E)\ind_{\{n\le M_*\}}\) and let
\(\chi,\chi_0\) denote restriction of the position to \(B_L(0)\)
and to \(0\), respectively. We prove
\begin{align}
 \|\chi u\|&\le O_*(1)+O_*(\Delta^{D_*})\|w_2\|,\nonumber\\
 \|\chi_0 u\|&\le O_*(\Delta)+O_*(\Delta^{D_*})\|w_2\|,\nonumber\\
 \|P_{\mathrm{out}}Uu\|&\le O_*(\Delta^{D_*})(1+\|w_2\|).              \label{seed:leakage}
\end{align}
Write \(\mathcal B_*=E_++E_-X_*\). The direct source term
\(E_-C_hh\) has norm \(O_*(\Delta^2)\), and after applying \(U\)
its restriction to \(P_{\mathrm{out}}\) is \(O_*(\Delta^{D_*})\)
by \eqref{seed:approx} on the empty record and the count following
\eqref{seed:local}.

Use the recursion \(w_2=Jw_2+h'+(Y-J)w_2\).
For a left factor \(T\), initially \(\mathcal B_*\) or
\(U\mathcal B_*\), take
\(R_0=\max(2L,b_T(L))\) and \(m=20R_0\).
The support version of \eqref{seed:approx} suffices.
Iteration for \(m\) steps yields
\begin{equation}
 Tw_2=TJ^m w_2+\sum_{l<m}TJ^l h'
                     +\sum_{l<m}TJ^l(Y-J)w_2 .                  \label{seed:expand}
\end{equation}
Each endpoint of \(J^m\) lies in \(\mathcal B(R_0)\) at distance
at least \(m\) from the anchor. The approximation \(T^\circ\)
moves the position by at most \(R_0\), leaving distance
\(m-R_0>L\). Its output lies in \(\mathcal L_{R_0}(R_0)\), so
at layer at most \(M_*\) it is in \(\mathcal E\) by the count
bound following \eqref{seed:local}. Hence
\[
 \|\chi TJ^m\|+\|P_{\mathrm{out}}TJ^m\|
     \le 2\|(T-T^\circ)\mathcal B(R_0)\|=O_*(\Delta^{D_*}).
\]
For the terms applied to \(h'\), use \eqref{seed:approx} on
\(TJ^l(I+\mathsf T C_h)\) with its own required radius and the
empty record. Their components in \(P_{\mathrm{out}}\) are
\(O_*(\Delta^{D_*})\). Their sum of norms is \(O_*(1)\|T\|\).

In the last sum of \eqref{seed:expand} replace \(T\) by
\(TJ^l(Y-J)\) and expand again. Each new factor costs \(O_*(\Delta)\)
in norm.  After \(D_*\) rounds the norm of the unexpanded terms
is \(O_*(\Delta^{D_*})\|w_2\|\). The number of terms at each stage
is bounded by a fixed power of \(1+\log d\), since there are a
fixed number of stages and the lengths are all of this order.
For the restriction \(\chi_0\), the source sums with at least one
factor \(Y-J\) have total norm \(O_*(\Delta)\). At the first
stage replace \(\mathcal B_*\) by the inclusion and \(h'\) by \(h\)
for cost \(O_*(\Delta)\). The remaining terms are \(J^l h\).
For \(l>0\) they are safe with a nonempty record and hence not at
the anchor. For \(l=0\), \(h(0)=0\). This proves
\eqref{seed:leakage}.

\paragraph{Choice of the two count cutoffs.}
Compute first the bounds for the local products, then the
\(m_j\) in \eqref{seed:iterate}, then the \(j_i\) following
\eqref{seed:sourcelocal} and finally the radii in the finite
expansion \eqref{seed:expand}. If the length ranges over a set
of possible values, use an increasing bound in the length by
taking the maximum over shorter lengths. The power rule uses fewer
than \(D_*\) insertions, so this maximum is bounded by a fixed
number of compositions with the largest length.
Let \(B_*\ge L\) dominate all the resulting radii and block lengths,
including all prefix radii of the approximating products.
It is \(O_*(1)\) and independent of the two cutoffs. Choose
\[
                       H=(100B_*)^2,\qquad R_c=H^3 .
\]
Then \(H\ge100R_0,\ R_c\ge1000R_0L\) for each radius used, and
each prescribed path length \(m\) satisfies \(mL<R_c/10\).
The length \(4H\) in the bound on \(\mathcal H\) affects only the
norm constants. Lemma~\ref{seed:short} determines the
local power lengths independently of \(H\).

\paragraph{An energy estimate.}
At \(t=v\), apply \eqref{seed:coerce} to the vector \(u\) of
\eqref{seed:solution}. Since \(u,\mathsf X u\in\mathcal E\)
and \(h\) is supported on \(B_L(0)\), \eqref{seed:sourceeq} gives
\begin{align*}
 \rho\|w_2\|^2
 &\le \ct\|\chi u\|\,\|h\|+
       \ct\|u\|\big(\|D_{\mathrm{err}}\|\|w_2\|+\|f_{j_*}\|\big)\\
 &\le O_*(1)+O_*(\Delta^{D_*})(1+\|w_2\|^2)
\end{align*}
by \eqref{seed:leakage} and \(\|u\|\asymp\|w_2\|\). Since
\(O_*(\Delta^{D_*})\le\rho/2\) for all sufficiently large \(d\),
we obtain
\begin{equation}
             \|w_2\|+\|u\|\le O_*(\rho^{-1/2}).                  \label{seed:energy}
\end{equation}

For the cut at \(M_*\) put \(\vartheta=\min(d^{-1},\rho^2)\)
and use the bounded weight \(\mathcal W=e^{\vartheta n}\) on
\(\mathcal E\). Each block of \(U\) between these spaces changes
by \(O(\vartheta)\) in norm upon conjugation. Indeed the three
layer differences \(-1,0,1\) have norms bounded separately by
\(\|U\|\) by orthogonality, and acquire the corresponding factors
\(e^{-\vartheta},1,e^\vartheta\). Flips preserve the layer. For \(\widetilde Z=\mathcal W Z\mathcal W^{-1}\),
\eqref{seed:mid} gives
\[
 \|(I-\widetilde Z)^{-1}-(I-Z)^{-1}\|
 \le\frac{\|(I-Z)^{-1}\|^2\|\widetilde Z-Z\|}
           {1-\|(I-Z)^{-1}\|\|\widetilde Z-Z\|}
 =O_*(\vartheta).
\]
The effective blocks and \(E_\pm\) therefore change by
\(O_*(\vartheta)\).  In the exact finite expressions
\eqref{seed:iterate} and \eqref{seed:solution} the same holds for
\(X_*,Y,W,C_h\). To see this inductively, for each power of
\(\mathsf V,\mathsf V^{\trp},W\) of length \(O_*(1)\), the
norms of all partial powers before and after conjugation are at
most two, since the one-step bounds are \(1+O_*(\Delta+\vartheta)\).
Telescoping therefore costs \(O_*(\vartheta)\), and the other
sums and products have fixed depth and \(O_*(1)\) bounds. By
\eqref{seed:forwardinverse},
\[
 \|(I-Y)^{-1}\|\|\mathcal W Y\mathcal W^{-1}-Y\|
          =O_*(\vartheta/\rho)=o(1).
\]
Here \(\vartheta/\rho=\rho\le d^{-2}\), so the bound on
\((I-Y)^{-1}\) at most doubles under conjugation. Since
\(\mathcal W h=h\), \eqref{seed:solution} gives
\[
          \|\mathcal W u\|+\|\mathcal W w_2\|\le O_*(1/\rho).
\]
Only layer \(M_*\) contributes to \(Uu\) above the cutoff. Hence
\[
 \|\ind_{\{n>M_*\}}Uu\|
 \le\|U\|e^{-\vartheta M_*}\|\mathcal W u\|
 =O_*(\rho^{-1}e^{-\vartheta M_*}),
\]
which is negligible since
\(\vartheta M_*\ge d^{2a'+5-2a_0}/2\ge d^5/2\) for large \(d\).

\paragraph{Recovery of the column.}
The three components of \((I-U)u-\mathscr K\delta_0\) are
controlled by \eqref{seed:sourceeq}, \eqref{seed:leakage} and
the preceding layer estimate. More precisely,
\begin{align*}
 \|(I-U)u-\mathscr K\delta_0\|
 &\le \|h-\mathscr K\delta_0\|+
    \|D_{\mathrm{err}}\|\|w_2\|+\|f_{j_*}\|\\
 &\quad+\|P_{\mathrm{out}}Uu\|+
        O_*(\rho^{-1}e^{-\vartheta M_*})\\
 &=O_*(\Delta^{D_*}\rho^{-1/2})
\end{align*}
by \eqref{seed:free} and \eqref{seed:energy}.
Applying \((I-U)^{-1}\), using \(\|u-w_2\|\le
O_*(\Delta)\|w_2\|\) and restricting to the root for the last
estimate, we obtain
\begin{align}
 \|Q\delta_0-u\|&=O_*(\Delta^{D_*}\rho^{-3/2}),&
 \|Q\delta_0-w_2\|&=O_*(\Delta\rho^{-1/2}),\nonumber\\
                \|Q_{00}\|_{L^2}&=O_*(\Delta).                    \label{seed:walshcolumn}
\end{align}
The vector norms here are in the full Walsh Hilbert space.
Also, for every fixed \(s\),
\begin{equation}
                   \E\sum_{|x|\le s}|Q_{x0}|^2\le \ct_s.            \label{seed:fixedball}
\end{equation}
Indeed the proof of \eqref{seed:leakage} shows that on this ball
the first source sum in \eqref{seed:expand} for \(\mathcal B_*\)
reduces to the terms \(J^l h\), up to an error \(O_*(\Delta)\)
including all further source sums. The remainder
\(O_*(\Delta^{D_*})\|w_2\|\) is \(o(\Delta)\) by \eqref{seed:energy}. The starting
position of \(h\) has distance at most \(L\) from \(0\), so
regularity increases the distance to \(0\) at every step
of this first segment, by the full step length. At most \(s+1\)
terms survive and each has norm at most \(\|h\|\).

\subsection{Polynomial approximation and moment bounds}

\paragraph{Individual output sites.}
Given an accuracy exponent \(M_0>0\), take
\(a'\ge 2M_0+2a_0+10\) in the construction. We approximate the
random variable \(Q_{x0}\) in \(L^2\) by a finite Walsh polynomial
with an error uniform in \(x\).
For the first term of any instance of \eqref{seed:expand}, with
\(m=20R_0\), and a prescribed position \(z\), one has
\begin{equation}
                 \|\ind_{\{x\in B_{R_0}(z)\}}J^m\|\le d^{-m/4}.
                                                                  \label{seed:longsite}
\end{equation}
For a fixed starting state \((y,S)\) there is nothing to estimate
unless \(|z-y|\le mL+R_0\). The set of axes \(\mathcal A=\supp(z-y)\) then has size at most
\(mL+R_0\). Each step using an axis outside \(\mathcal A\) leaves
at least one unit of distance from \(z\), since no later step can
use that axis. At least \(m-R_0\) steps must therefore use an axis
in \(\mathcal A\). The squared mass of the
corresponding paths is at most
\[
              2^m\big(L(mL+R_0)/d\big)^{m-R_0},
\]
by summing over the choices of steps and using the one-step axis
bound. The output determines its whole path, by the predecessor
property. In particular the restricted columns have disjoint
supports. Taking a square root proves \eqref{seed:longsite}
since \(R_0/m=1/20\) and \(mL+R_0=O_*(1)\).

The approximation \(T^\circ\) in this term has norm \(O_*(1)\)
on \(\mathcal B(R_0)\) by \eqref{seed:approx}. It moves the
position at most \(R_0\). Its output at \(z\) thus reads only the
part of \(J^m\) in \eqref{seed:longsite}.  The error in the
restriction to \(z\) of \(TJ^m w_2\) upon dropping the whole term
is at most \(O_*(\Delta^{D_*}+d^{-m/4})\|w_2\|\).
Drop all such long terms and the final unexpanded remainder, and
use \eqref{seed:approx} on every remaining source term of
\eqref{seed:expand} and on \(E_-C_hh\).  Their approximations are
finite sums of products on the empty-record \(h\).  Each product
has support within a fixed power of \(1+\log d\) in position,
in record size and in the radius of all visited positions.

To introduce spatial weights, choose \(M=O_*(1)\) large enough
to contain the supports of all prefixes of the products, including
the support of \(h\), in the range of the projection
\[
 \mathcal C_M=\ind_{\{|x|\le M,\ |S|\le M,\ S\subset B_M(0)\}} .
\]
Inserting \(\mathcal C_M\) after each step and each flip leaves
the finite products unchanged. We can group a single step with
flips at its ends, enlarging \(M\) by a constant for the intermediate
flips. Keeping the regular steps \(J\), the source \(h\) and the
inserted projections, replace every other truncated convolution
by its full kernel.

For \(A_L,V_L\) and their transposes the unweighted single-step
difference is negligible on the full corresponding spaces by
the column estimate of Lemma~\ref{seed:one} and transposition.
The inserted projections commute with the state tests. To treat
a projection between a convolution and a flip, use
\[
   \mathcal C_M\mathsf X
      =\mathsf X(\mathsf X\mathcal C_M\mathsf X),
\]
and \(\mathsf X\mathcal C_M\mathsf X\) is again a coordinate
projection. It can thus be placed on the input side of a forward
step, or on the output side of a transposed step.  All
stretches of such restricted steps before and after replacement
have norm bounded by two since each step has norm
\(1+O_*(\Delta)\). The same is true for \(J\). For a separate
convolution as in part (i)
of the product rules the unmodified input prefix lies in its
designated \(\mathcal L_{R_0}(r)\). The restricted error is
negligible there, so the truncated kernel on those inputs has
norm at most \(\ct+o(1)\). There are a bounded number of separate
convolutions per product. Each unmodified prefix on \(h\) thus has
bounded norm and each modified suffix has bounded operator norm.
Telescoping with the unmodified prefix on the right and the
modified suffix on the left gives negligible total error. Only
the norm of the truncated convolution on its prescribed inputs
is used.

Denote the resulting finite Walsh polynomials at site \(x\) by
\(Z_x=\sum_S c_{x,S}\prod_{j\in S}X_j\). Their degrees are at most
\(M\). By \eqref{seed:walshcolumn}, the chosen \(a'\), and the
preceding error estimates,
\begin{equation}
  \sup_x\|Q_{x0}-Z_x\|_{L^2}\le d^{-M_0},\qquad
  \|Z_0\|_{L^2}\le O_*(\Delta)+d^{-M_0}.                          \label{seed:proxy}
\end{equation}
The estimate is uniform in a single output and does not involve
a sum of the errors over the lattice. For example, the term
\(\Delta^{D_*}\rho^{-3/2}\) has exponent
\[
 (1/2-\epsilon/4)D_*-3a_0/2
     \ge 3a'+10-3a_0/2>M_0+1
\]
in powers of \(d^{-1}\). The other power \(d^{-m/4}\) in the
error of a long product is negligible, since \(m\ge40L\).

\paragraph{The length needed to visit a record.}
For a finite record \(S\) let \(F(y,S)\) be the minimum length of
a lattice walk from \(0\) visiting every point of \(S\) and ending
at \(y\), minus \(|y|\).  This nonnegative even integer satisfies
\[
 |S|\le F(y,S)+|y|+1,\qquad
 F(y,S)=F(y,S\mathbin\triangle\{y\}).
\]
At fixed \(S\) it is independent of any coordinate of \(y\) on
which all points of \(S\) vanish, since that coordinate contributes
only to the last segment and cancels against its term in \(|y|\).
Also \(F(y,S)\le2\sum_{z\in S}|z|\) by individual round trips.

For \(\alpha=1/2-\epsilon\), \(\beta_1=\alpha/2\) and fixed
\(|x|\le M\), let \(\mathcal A=\supp x\) and define
\[
 \mathcal W_{\mathcal A}(y,S)=d^{\beta_1 F(y,S)
                       +\alpha\min(M,\sum_{j\in\mathcal A}|y_j|)} .
\]
A nearest-neighbor step increasing \(|y|\) changes the minimum
walk length by at most one, so the change in \(F\) lies in
\([-2,0]\).
The change in the truncated sum is in \([0,1]\).  Reversing the
step reverses both changes. Hence both ratios of neighboring
weights are at most \(d^\alpha\). Flipping the current mark keeps
the weight exactly the same.

For each fixed convolution record reachable within the projections,
at most \((M+4)M\) axes can affect the weight. On this record the
weight and its inverse are bounded on the whole position space.
Writing \(W_S\) for that restriction gives
\[
 \|W_S K W_S^{-1}-K\|\le \ct(M+4)M d^{-1/2+\alpha}
                                           =O_*(d^{-\epsilon})
\]
by absolute row and column sums. Since \(\Im w\ge c_*\), applying
the inverse perturbation formula to \(K-w\) gives
\[
            \|W_S\mathscr K W_S^{-1}-\mathscr K\|
                                         =O_*(d^{-\epsilon}).
\]
This bound also holds for a step between coordinate projections,
with the flips in either direction. For a regular step \(J\)
the kernel has been restricted entry by entry. In a fixed
convolution record the possible input positions belong to that
record, since the unmarked predecessor just acquired a mark.
Its size is at most \(M+3\). Thus after any entrywise deletion
the difference is bounded in Hilbert--Schmidt norm by
\(\sqrt{M+3}\) times the unrestricted difference norm. For a
transposed step use the output positions instead. Taking the
orthogonal sum over the convolution records preserves the bound.
This handles the regular steps without assuming that entrywise
deletion is bounded on operator norm.

In each long stretch of \(\ell=O_*(1)\) modified steps the
conjugated product has norm at most
\[
 (1+O_*(\Delta+d^{-\epsilon}))^\ell\le 2 .
\]
The bounded number of other steps each have bounded conjugated
norm. The source \(h\) is the restriction of \(\mathscr K\delta_0\)
to \(B_L(0)\) in the empty record. Since the weight at its input
is one, its weighted norm is bounded as well. Summing the products
and using \(\sum_{j\in\mathcal A}|x_j|=|x|\le M\) gives
\begin{equation}
             \sum_S d^{2\beta_1 F(x,S)}|c_{x,S}|^2
                        \le O_*(1)d^{-2\alpha|x|}.                \label{seed:weight}
\end{equation}
For \(|x|>M\) the polynomial vanishes. All conjugations were on
fixed records, with no need for a bounded weight on the set of
all records simultaneously.

\paragraph{Higher moments.}
For a finite Walsh polynomial \(Z=\sum_S c_S\prod_{i\in S}X_i\)
and an even moment order \(2m\ge2\) one has
\begin{equation}
           \|Z\|_{L^{2m}}^2\le\sum_S(2m-1)^{|S|}|c_S|^2.               \label{seed:walshmoment}
\end{equation}
Indeed for complex \(u,w\),
\[
 \frac{|u+w|^{2m}+|u-w|^{2m}}2
                 \le\big(|u|^2+(2m-1)|w|^2\big)^m.
\]
To see this, bound \(|\Re(\bar u w)|\) by \(|u||w|\) in the even
expansion. The coefficients satisfy
\(\binom{2m}{2j}\le\binom mj(2m-1)^j\), since
\[
 \frac{\binom{2m}{2j+2}/\binom{2m}{2j}}
      {\binom m{j+1}/\binom mj}
 =\frac{2m-2j-1}{2j+1}\le 2m-1 .
\]
Writing \(Z=u+X_iw\) in the last sign and averaging first in
that sign gives by the triangle inequality in \(L^m\)
\[
 \|Z\|_{L^{2m}}^2\le\|u\|_{L^{2m}}^2+(2m-1)\|w\|_{L^{2m}}^2 .
\]
Induction proves \eqref{seed:walshmoment}.

For fixed integral \(p\ge2\), \eqref{seed:weight} gives
\[
 \|Z_x\|_{L^{2p}}\le O_*(1)(2p-1)^{(|x|+1)/2}d^{-\alpha|x|},
\]
since \(2p-1\le d^{2\beta_1}\) for large \(d\). The bound is
\(O_*(1)\) uniformly in \(x\). At \(x=0\), for terms with
\(|S|\le j_0\) fixed use \eqref{seed:proxy} and
\eqref{seed:walshmoment}. For larger terms use
\(F(0,S)\ge |S|-1\) and \(2p-1\le d^{\beta_1}\).
Their squared \(L^{2p}\) norm is at most
\(O_*(1)d^{-\beta_1(j_0-1)}\). Taking \(j_0>4/\beta_1+4\)
and \(M_0\ge2\) yields \(\|Z_0\|_{L^{2p}}=O_*(\Delta)\).
By \eqref{seed:opt3} and the uniform bound just proved,
\(\sup_x\|Q_{x0}-Z_x\|_{L^{2p}}\le d^{a_0+1}\).
Interpolate this with \eqref{seed:proxy} using the \(L^2\) weight
\(1/(p-1)\). The resulting \(L^p\) error is at most
\[
           d^{-M_0/(p-1)+(a_0+1)(1-1/(p-1))}.
\]
Taking \(M_0>(p-1)(a_0+s+4)\) makes the error at most
\(d^{-s-2}\). With \(\epsilon<\xi/(4(s+1))\), the bounds on
\(Z_x\) now give \eqref{seed:entries}. For nonintegral exponents
use a larger integer moment.

For sites \(i,j\) let \(\mathcal J_{ij}\) denote the Walsh
projection retaining just those records which can be visited on
a shortest path from \(i\) to \(j\). For \(1\le l=|i-j|\le s\),
\begin{equation}
       \|(I-\mathcal J_{ij})Q_{ij}\|_{L^p}
                           \le d^{-(l+1)/2+\xi}.                   \label{seed:geodesic}
\end{equation}
Take a larger even integer moment first if \(p\) is not even,
and pass to the smaller norm at the end.
Use translation and \(F\ge2\) for the omitted records. In
\eqref{seed:weight}--\eqref{seed:walshmoment} the extra factor in
the norm is at most
\(\sup_{F\ge2}(p-1)^{F/2}d^{-\beta_1 F}\le \ct_p d^{-\alpha}\).
The projection retains at most \(2^{2^l}\) terms because every
site on a geodesic lies in the coordinate rectangle with the two
given corners, containing at most \(2^l\) sites. Each Walsh
coefficient has modulus at most the \(L^p\) norm, so the
interpolation error can be passed through this finite projection.
This proves \eqref{seed:geodesic}.

\subsection{An entire row from a diagonal entry}

\begin{proof}[Completion of the proof of Theorem~\ref{seed:moments}]
Write \(Y_0=Q_{00}\) and use \(\Delta_j\) for the new value minus
the old value when sign \(j\) is flipped. Superscript \([j]\)
indicates that flip. For the moment the lattice is infinite.
The resolvent identity in \eqref{seed:opt2} gives
\begin{align}
 \Delta_j Q&=\alpha_j Q_{\cdot j}Q_{j\cdot},&
 \alpha_j&=\frac{-2\mu_j}{1+2\mu_j Q_{jj}}
                    =-2\mu_j(1-2\mu_j Q^{[j]}_{jj}),\nonumber\\
         c_*\rho&\le|\alpha_j|\le \ct/\rho .                         \label{seed:flip}
\end{align}
Indeed \(Q^{[j]}-Q=Q(\mu^{[j]}-\mu)Q^{[j]}\) and its \(jj\)
entry gives
\[
 (1+2\mu_jQ_{jj})(1-2\mu_jQ_{jj}^{[j]})=1 .
\]
Both bounds in \eqref{seed:flip} now follow from
\eqref{seed:opt3} and \(v\ge1/2\).

Let \(\mathcal N\) be the multiplier by \(|S|\) on Walsh
coefficients. For every sample \eqref{seed:flip} gives
\[
 \sum_j|\Delta_jY_0|=\sum_j|\alpha_j||Q_{0j}|^2
                  \le\ct\rho^{-1}\|Q\|^2\le\ct\rho^{-3}.
\]
Hence \(-\frac12\sum_j\Delta_jY_0\) converges in \(L^2\) by
dominated convergence and equals \(\mathcal N Y_0\) by comparison
of Walsh coefficients. As
\(\|\mathcal N Z_0\|_{L^2}\le M\|Z_0\|_{L^2}=O_*(1)\),
\eqref{seed:proxy} implies, for any integer \(R_1\ge1\),
\begin{align*}
 \sum_j\|\Delta_j(Y_0-Z_0)\|_{L^2}^2
 &=4\langle Y_0-Z_0,\mathcal N(Y_0-Z_0)\rangle
                       \le O_*(d^{-M_0}\rho^{-3}),\\
 \sum_{|j|>R_1}\|\Delta_jZ_0\|_{L^2}^2
 &=4\sum_S |S\setminus B_{R_1}(0)|\, |c_{0,S}|^2
                       \le O_*(d^{-4\beta_1R_1}).
\end{align*}
The last step uses \eqref{seed:weight}, \(|S|\le M\) and
\(F(0,S)\ge2R_1\) if any such point is present. By the lower
bound in \eqref{seed:flip} we obtain
\begin{equation}
 \E\sum_{|j|>R_1}|Q_{0j}|^4
 \le O_*(\rho^{-2})\big(d^{-M_0}\rho^{-3}+d^{-4\beta_1R_1}\big).
                                                                  \label{seed:tailfirst}
\end{equation}
If \(Z=\sum_{|j|>R_1}|Q_{0j}|^4\), then \eqref{seed:opt3}
gives \(Z\le\ct\rho^{-4}\). Using \eqref{seed:tailfirst},
\[
 \E Z^p\le(\ct\rho^{-4})^{p-1}\E Z
 \le O_*(1)\left(d^{(4p+1)a_0-M_0}
               +d^{(4p-2)a_0-4\beta_1R_1}\right).
\]
For prescribed \(p\ge2\) and \(B'>0\), take
\(\epsilon=.01,\ M_0>pB'+(4p+5)a_0+20\) and then
\(4\beta_1 R_1>M_0\). This gives \(\|Z\|_{L^p}\le d^{-B'}\).
Choosing \(B'>s+2\), \(R_1>s\), apply \eqref{seed:entries}
afresh with radius \(R_1\), moment \(4p\) and loss smaller than
\(\xi/8\). Thus
\begin{align*}
 \left\|\sum_{|j|\ge r}|Q_{0j}|^4\right\|_{L^p}
 &\le d^{-B'}+\sum_{l=r}^{R_1}(2d)^l d^{-2l+\xi/2}
 \le d^{-r+\xi}
\end{align*}
for large \(d\). This proves \eqref{seed:fourth} on the infinite
lattice with room to decrease \(\xi\).

For a centered period box extend the torus column by zero. For
two columns \(u,v\) and any set \(F\),
\[
 \left|\sum_{j\in F}(|u_j|^4-|v_j|^4)\right|
 \le\|u-v\|_2(\|u\|_2+\|v\|_2)^3 .
\]
Apply \eqref{seed:coupling} with \(w_0\ge N/3\) and
\eqref{seed:opt3}. The resulting error is negligible uniformly
in \(N\ge d^{a_0+2}\). The finite projection bound in the proof
of \eqref{seed:geodesic} transfers that estimate as well.
This proves Theorem~\ref{seed:moments}. In particular the radius
in \eqref{seed:fourth} can be fixed before prescribing any higher
moment for a subsequent probability estimate.
\end{proof}

\section{Gram matrices and complex squares in the independent field}
\label{sec:gram}

Throughout this section the signs have the fair product law. We use
\(\rho,v,\mu,b\) and \(c\) as in Section~\ref{sec:seed}, with
\(\rho=d^{-a_0}\) and \(a_0\ge2\) fixed. Until fixing the negative
energy interval below we require \(e_1\le |E|\le e_*\), with
\(0<e_1<e_*\) and \(b\ge b_{\mathrm{ref}}\) as in the scalar reference
equation. In particular the lower bound on \(|E|\) is in force
when restoring a deleted center. On a torus we always assume
\(N\ge d^{a_0+2}\) as in Theorem~\ref{seed:moments}. We keep the notation
\(Q,G,\mathscr K,\tau,\ell_i\) of \eqref{seed:def} and
\eqref{seed:scattering}. We need estimates on the Gram matrix of columns of
\(\sqrt\rho\,Q\) selected after observing the signs. For the
entrywise complex square of \(\sqrt\rho\,Q\) we seek cancellation
on a much larger space, allowing the exclusion of a small set of
sites.

\subsection{Local and sparse compressions}

We say that a test at a fixed site has arbitrarily small polynomial
failure probability if for every prescribed \(P_0>0\) it fails
with probability at most \(d^{-P_0}\) once \(d\) is large enough.
The thresholds and inspection radii are fixed before \(P_0\).
The same statement for a prescribed polynomial number of tests
follows by using a larger failure exponent.

\begin{lemma}\label{seed:local-gram}
For any fixed positive integer \(s\), the following hold at each
prescribed site \(i\) with arbitrarily small polynomial failure
probability.
\begin{align}
 |Q_{ij}|&\le \ct_l d^{-l/2}
   \quad\text{if }j-i\text{ uses }1\le l\le s\text{ axes, one step on each},
                                                        \label{seed:sharpentry}\\
 \|P_{B_s(i)}|Q|P_{B_s(i)}\|&\le \ct_s,\qquad
                   \|\sqrt\rho\,Q P_{B_s(i)}\|\le \ct_s .            \label{seed:localgram}
\end{align}
The constants are independent of \(P_0\).
\end{lemma}
\begin{proof}
By \eqref{seed:fixedball}, the \(L^2\) norm of an entry with the
stated displacement is at most \(\ct_l d^{-l/2}\), since the orbit
has \(2^l\binom dl\) elements. The same is true on the torus
by \eqref{seed:coupling}. The part retained by the geodesic
projection is bounded pointwise by this norm times \(2^{2^{l-1}}\),
by Cauchy--Schwarz on the coefficients.
In fact a shortest path uses only the \(2^l\) vertices of its
coordinate rectangle, so \(\mathcal J_{ij}\) has rank at most
\(2^{2^l}\). By \eqref{seed:geodesic} with \(\xi=1/8\), the
chance that some omitted part exceeds \(d^{-l/2}\) is at most
\(\ct_s d^s d^{-3p/8}\). Choosing \(3p/8>P_0+s+1\) proves
\eqref{seed:sharpentry}.

For \eqref{seed:localgram} center the ball at \(0\) and use
weights \(w_x=d^{-|\supp x|/2}\). Fix \(x\). Group the points
\(y\) of the ball by \(k=|x-y|\), the number \(u\) of axes in
\(\supp y\setminus\supp x\) and the number \(r\) of axes in
\(\supp x\setminus\supp y\). Each class has size at most
\(\ct_s d^u\), with \(w_y/w_x=d^{-(u-r)/2}\) and \(k\ge u+r\).
When \(k=u+r>0\), each changed axis moves by one, so
\eqref{seed:sharpentry} applies with radius \(2s\).
For \(k>u+r\), Markov's inequality and \eqref{seed:entries}
with loss \(1/8\) give
\(\PP(|Q_{xy}|>d^{-k/2+1/4})\le d^{-p/8}\).
The diagonal is bounded with the same failure convention.
There are \(O_s(d^{2s})\) tests in total. On success the contribution
from each class to the weighted row sum satisfies
\[
 \sum_y |Q_{xy}|\,\frac{w_y}{w_x}
 \le \ct_s d^{u-(u-r)/2}
 \begin{cases}
 d^{-(u+r)/2}, & k=u+r,\\
 d^{-k/2+1/4}, & k>u+r
 \end{cases}
 \le \ct_s .
\]
There are a bounded number of classes. Symmetry and Schur's
test give the first norm bound. With \(B=B_s(i)\), the identity
\eqref{seed:opt3} yields
\begin{equation}\label{seed:gramfromblock}
 \|\sqrt\rho\,QP_B\|^2
 =\|P_B\rho Q^*QP_B\|
 \le 1+2(1+|\gamma|)\|P_B QP_B\|.
\end{equation}
\end{proof}

\begin{lemma}\label{seed:sparse}
Fix \(\xi>0\), take integers \(R_1\ge 8a_0+25\) and
\(k>4(a_0+1)/\xi\). At a root \(i\) require the first bound of
\eqref{seed:localgram} on \(B_{kR_1}(i)\) and the test
\[
                 \sum_{|j-i|>R_1}|Q_{ij}|^4\le d^{-8a_0-20}.
\]
These tests have arbitrarily small polynomial failure probability.
Let \(L_1\) be the set of passing sites. For every realization,
simultaneously for all \(F\subset L_1\) with \(|F|\le2/\rho\),
\begin{equation}
      \|P_F QP_F\|\le d^{\xi/2},\qquad
                   \|\sqrt\rho\, QP_F\|\le d^{\xi/4}.               \label{seed:sparsegram}
\end{equation}
\end{lemma}
\begin{proof}
In addition to Lemma~\ref{seed:local-gram}, use
\eqref{seed:fourth} with \(r=R_1+1\) and loss one. The probability
of failure of the tail test is at most
\(d^{p(8a_0+20-R_1)}\le d^{-5p}\), for any fixed \(p\ge2\)
and large enough \(d\). Retain only distances at most \(R_1\)
in \(P_F |Q|P_F\), obtaining a real symmetric matrix \(H_1\)
with nonnegative entries. Any \(k\)
steps from \(i\) stay in \(B_{kR_1}(i)\). Thus the \(i\)-th
row of \(H_1^k\) has norm at most \(\ct_{kR_1}^k\) by nonnegative
domination of all paths by those in this ball. Consequently
\[
        \|H_1\|^k\le\|H_1^k\|_{\HS}\le\sqrt{|F|}\ct_{kR_1}^k.
\]
The far entries are individually at most \(d^{-2a_0-5}\), and
their absolute row sums within \(F\) are at most
\(2d^{-a_0-5}\). Hence the first norm in \eqref{seed:sparsegram}
is \(O(d^{a_0/(2k)})+O(d^{-a_0-5})\), with \(a_0/(2k)<\xi/8\).
By \eqref{seed:gramfromblock} with \(B=F\),
\(\|\sqrt\rho\,QP_F\|^2\lesssim1+d^{a_0/(2k)}
=o(d^{\xi/2})\). This proves both estimates simultaneously
without a union bound over \(F\).
\end{proof}

\subsection{The lower bound on the neighbors of a site}
The constant vector on the \(2d\) neighbors detects the leading
term of the interaction between distinct axes. Even a small
power loss in each entry could obscure the lower bound in this
direction.

\begin{proposition}\label{seed:star}
Let \(m_i=g\ell_i\), and for a prescribed site \(x\) let
\(N_x=N(x)\). With arbitrarily small polynomial failure probability,
on the entire space of vectors supported on \(N_x\),
\begin{equation}
      (\Im G)_{N_x,N_x}\succeq c_1\diag_{i\in N_x}\Im m_i
                  \succeq c_2\diag_{i\in N_x}\ind_{\{X_i=-1\}} .
                                                                  \label{seed:stargram}
\end{equation}
The estimate holds simultaneously for both choices of the center
sign, with constants uniform for \(b\ge b_{\mathrm{ref}}\).
\end{proposition}
\begin{proof}
Take \(x=0\), \(n_0=2d\) and \(f=n_0^{-1/2}\ind_{N_x}\) in
\(\ell^2(N_x)\). By \eqref{seed:scattering} and \eqref{algebra:coords},
\begin{align}
 m_i=(c+y_i)^{-1}
    &=\frac{1-\mu_i}{2c}+\frac{1+\mu_i}{2(c+2b)},\nonumber\\
 |\ell_i|&\asymp
 \begin{cases}1& X_i=-1,\\ b^{-1}+\rho& X_i=1,\end{cases}
 \quad
 \Im m_i\asymp
 \begin{cases}1& X_i=-1,\\ b^{-2}+\rho& X_i=1.\end{cases}
                                                                  \label{seed:colors}
\end{align}
We call sites with sign \(-1\) low and those with sign \(1\)
high, using subscripts \(-,+\) for the two values of each
coordinate. Indeed \(k_i=c+b(1-\mu_i)\) and \(g=(c+b)/(c(c+2b))\)
give
\[
 \ell_i=1-\mu_i+\frac{c\mu_i}{c+b},\qquad
 \Im m_i=\frac{-\Im c}{2}
   \left(\frac{1-\mu_i}{|c|^2}
                   +\frac{1+\mu_i}{|c+2b|^2}\right).
\]
For high sites these comparisons use \(-\Im c\asymp1\),
\(1-v=\rho/(1+v)\), and \(|c+s|\asymp1+s\) for \(s\ge0\).
In particular \(D_0=\diag_{i\in N_x}\sqrt{\Im m_i}\) satisfies
\(\|D_0^{-1}\ell_N\|\le \ct\), where
\(\ell_N=\diag_{j\in N_x}\ell_j\).

Fix \(\nu=1/100\). There exist deterministic coefficients \(A_1,A_2,B_2\) such
that, with arbitrarily small polynomial failure probability, the
following estimates hold simultaneously for \(j,k\in N_x\) with
\(j\ne\pm k\),
\begin{align}
 Q_{j0}&=A_1+O(d^{-1+\nu}),\qquad |A_1|\le \ct d^{-1/2+\nu},\nonumber\\
 Q_{jk}&=A_2+B_2(X_0+X_{j+k})+O(d^{-3/2+\nu}),\qquad
           |A_2|+|B_2|\le \ct d^{-1+\nu}.                          \label{seed:starexp}
\end{align}
We also use \(|Q_{j,-j}|\le d^{-1+\nu}\) and
\(|Q_{ii}|\le d^{-1/2+\nu}\) for \(i\in N_x\cup\{0\}\).
To prove \eqref{seed:starexp}, first average an entry with
distinct endpoints \(i,j\) at distance \(l=1,2\) over the two
endpoint signs. Changing endpoint \(i\) changes the entry by
\(\alpha_i Q_{ii}Q_{ij}\), by \eqref{seed:flip}. On
\(|Q_{ii}|\le1/4\) the coefficient \(\alpha_i\) is bounded by
four. Thus for fixed \(p,p'\ge2\),
\begin{align*}
 \|\Delta_i Q_{ij}\|_{L^p}
 &\le4\|Q_{ii}\|_{L^{2p}}\|Q_{ij}\|_{L^{2p}}
     +\ct\rho^{-1}\PP(|Q_{ii}|>1/4)^{1/p}\\
 &\le4d^{-(l+1)/2+\nu/4}
     +\ct_{p'}d^{a_0-(1/2-\nu/8)p'/p}
 \le d^{-(l+1)/2+\nu/2}
\end{align*}
if \(p'/p>4(a_0+2)\), by \eqref{seed:entries} and
\eqref{seed:opt3}. The bound for endpoint \(j\) follows by
symmetry. The two averages act by \(\Id+\Delta_i/2\) and
\(\Id+\Delta_j/2\).
They commute with the projection \(\mathcal J_{ij}\) and contract
\(L^p\), so \eqref{seed:geodesic} leaves the same order of error.
For length one only a constant remains. For two distinct axes
the two intermediate points of the geodesics are \(0,j+k\),
and no such record contains both. The reflection \(z\mapsto j+k-z\)
interchanges the endpoints and the intermediate points. By the
symmetry of \(Q\) the coefficients of the two signs agree. Signed
coordinate permutations make all the indicated coefficients common
to the pairs of that type. Their bounds come from the \(L^2\) entry
bounds. Taking high moments and a union bound over \(O(d^2)\)
positions proves the claims.
All estimates used here hold on a torus by \eqref{seed:coupling}
and the transfer of \eqref{seed:geodesic}.

Let \(C_N\) be the restriction to \(N_x\) of the inverse with the
center and its incident edges removed. The inverse exists by the
positive lower bound on \(h_i\). Schur elimination gives
\[
       C_N=G_{N_x,N_x}-G_{N_x,0}G_{0,N_x}/G_{00}.
\]
By \eqref{seed:opt2} we have \(G_{00}=m_0+O(|\ell_0|^2 d^{-1/2+\nu})\).
Thus \(|G_{00}|\asymp|\ell_0|\), including when the center is high.
We claim
\begin{equation}
 C_N=g\ell_N+\ell_N\big(\lambda_1 ff^{\trp}+E_N\big)\ell_N,
          \qquad \|E_N\|\le \ct d^{-1/2+3\nu},                      \label{seed:cavity}
\end{equation}
where
\[
 \lambda_1=n_0\left[-\tau^{-1}(A_2+B_2X_0)
               -\frac{\ell_0^2 A_1^2}{\tau^2G_{00}}\right].
\]
In fact, for \(j,k\in N_x\),
\[
 \big[\ell_N^{-1}(C_N-g\ell_N)\ell_N^{-1}\big]_{jk}
 =-\tau^{-1} Q_{jk}
          -\frac{\ell_0^2}{\tau^2G_{00}}Q_{j0}Q_{k0}.
\]
Since \(|\ell_0^2/G_{00}|\lesssim1\), the replacement
\(Q_{j0}Q_{k0}\mapsto A_1^2\) costs
\(O(d^{-3/2+2\nu})\) per entry. For \(j\ne\pm k\) the right side
is therefore
\[
    \lambda_1/n_0-\tau^{-1}B_2X_{j+k}+O(d^{-3/2+3\nu}).
\]
The diagonal and the opposite entries after subtracting
\(\lambda_1/n_0\) cost \(O(d^{-1/2+2\nu})\) per row, using
\(|\lambda_1|\le \ct d^{2\nu}\) at this stage. The matrix
\((\ind_{j\ne\pm k}X_{j+k})\) has independent fair signs on the
nonzero part of its strict upper triangle, since \(j+k\) uniquely
specifies the unordered pair on distinct axes. For a real unit vector \(r\) the corresponding quadratic form
has coefficients with squared sum at most
\(4\sum_{j<k}r_j^2r_k^2\le2\). The inequality
\(\cosh t\le e^{t^2/2}\) bounds its two-sided tail above \(u\)
by \(2e^{-u^2/4}\).
A \(1/4\)-net of the real unit sphere of size at most \(9^{n_0}\)
is obtained by taking a maximal separated set and comparing the
volumes of the disjoint \(1/8\)-balls with the enclosing ball.
Approximating a unit vector by this net changes the quadratic
form by at most half the operator norm. Thus the probability that
the norm exceeds \(8\sqrt{n_0}\) is at most
\(2\cdot9^{n_0}e^{-4n_0}\le e^{-c_*n_0}\). The resulting error
in \eqref{seed:cavity} has norm at most
\[
 \ct\big(|B_2|\sqrt{n_0}
        +n_0d^{-3/2+3\nu}+d^{-1/2+2\nu}\big)
        \le\ct d^{-1/2+3\nu},
\]
using absolute row sums for the other terms.

Set \(\ell_{\mathrm{av}}=f^{\trp}\ell_N f\). The low fraction is
\(1/2+O(d^{-1/2+\nu})\) except on an event of arbitrarily small
polynomial probability by the same sign exponential bound.
Thus \(\ell_{\mathrm{av}}=1+O(d^{-1/2+\nu})\).
Taking the Schur complement at \(0\) gives
\begin{align*}
 g\ell_{\mathrm{av}}+\lambda_1\ell_{\mathrm{av}}^2+O(d^{-1/2+3\nu})
   &= f^{\trp}C_N f
   = y_0-E-1/G_{00}\\
   &= -c-E+O(d^{-1/2+\nu}),
\end{align*}
where the last equality uses
\[
 |G_{00}^{-1}-m_0^{-1}|
  \le \ct\frac{|\ell_0|^2d^{-1/2+\nu}}{|G_{00}||m_0|}
  \le\ct d^{-1/2+\nu}.
\]
It follows that \(\lambda_1=-c-E-g+O(d^{-1/2+3\nu})\).
The reference branch, the free-column gap \eqref{seed:free} and
the Walsh estimates used up to this point hold throughout
\(|E|\le e_*\), including \(E=0\). In the joint reference limit
\(d\to\infty,\ |E|+b^{-1}\to0\),
\[
           \lambda_1\longrightarrow \ii\alpha_0,\qquad
                     \alpha_0=\beta_\infty-\frac1{2\beta_\infty}<0 .
\]
For the strict sign, the normal expectation
\(\E[h^2/(Z^2+h^2)]\), \(Z\) standard normal, equals
\(h\int_0^\infty e^{-ht-t^2/2}\dd t\) by integrating its
characteristic function. At \(h=1/\sqrt2\) the value is
\[
 e^{1/4}\left(\frac{\sqrt\pi}2-\int_0^{1/2}e^{-u^2}\,\dd u\right)
 >\frac54\left(.88-\frac{23}{48}\right)>\frac12 ,
\]
where \(e^{-u^2}\le1-u^2/2\) on that interval. Thus
\(0<\beta_\infty<1/\sqrt2\).

Let \(z=D_0^{-1}\ell_N f\). Its norm is bounded by
\eqref{seed:colors}. On low sites \(\ell_i/\sqrt{\Im m_i}\)
tends to \(2\sqrt{\beta_\infty}\). On high sites its real part tends to
zero uniformly, since
\[
 \ell_+=1-v+\frac{vc}{b+c},\qquad
 \frac{|\Re\ell_+|}{\sqrt{\Im m_+}}
       \le \ct(\sqrt\rho+|\Re c|+b^{-1}).
\]
Consequently \(\|\Re z\|^2\to2\beta_\infty\) in the above joint limit
on the passing events. In real coordinates
\[
 \Im(\ii\alpha_0 zz^{\trp})
   =\alpha_0\big((\Re z)(\Re z)^{\trp}
                      -(\Im z)(\Im z)^{\trp}\big).
\]
As \(\alpha_0<0\), \eqref{seed:cavity} gives
\begin{align*}
 D_0^{-1}(\Im C_N)D_0^{-1}
 &\succeq
 \big(1+\alpha_0\|\Re z\|^2
      -|\lambda_1-\ii\alpha_0|\|z\|^2
      -\|D_0^{-1}\ell_N\|^2\|E_N\|\big)\Id\\
 &=\big(1+2\beta_\infty\alpha_0+o(1)\big)\Id
 =\big(2\beta_\infty^2+o(1)\big)\Id .
\end{align*}
The convergence is uniform as \(d^{-1}+|E|+b^{-1}\to0\)
on the passing events by the bounds on the reference branch
and the displayed estimate for high sites. We can thus reduce
\(e_*\), fix \(e_1\in(0,e_*)\) and increase \(b_{\mathrm{ref}}\) and the
dimension threshold so that
\[
        \Im C_N\succeq c_*D_0^2,\qquad \|D_0^{-1}C_N f\|\le \ct.
\]
The upper bound follows directly from \eqref{seed:cavity} and
\(\|D_0^{-1}\ell_N\|\le \ct\).

Finally let \(a_N\) be any complex vector on \(N_x\), extended by
zero to the whole lattice. Write \(w_0=(Ga_N)_0\) and
\(\varphi=a_N+fw_0\). On the lattice without the center the
solution is the deleted inverse on \(\varphi\).
The equation at the center reads
\((y_0-E)w_0=f^{\trp}C_N\varphi\). In the prescribed window
\(|y_0-E|\ge c(e_1)>0\), since \(y_-=O(\rho)\) and
\(|y_+|\asymp(b^{-1}+\rho)^{-1}\). Symmetry of \(C_N\) now gives
\begin{align*}
 |w_0|&\le |y_0-E|^{-1}\|D_0^{-1}C_N f\|\|D_0\varphi\|
                    \le\ct\|D_0\varphi\|,\\
 \|D_0a_N\|&\le\|D_0\varphi\|+\|D_0 f\||w_0|
                    \le\ct\|D_0\varphi\|.
\end{align*}
The identity \(\Im G=G^*hG\), also for the deleted inverse, gives
\[
 \langle a_N,(\Im G)a_N\rangle
      =h_0|w_0|^2+\langle\varphi,(\Im C_N)\varphi\rangle
      \ge c_*\|D_0a_N\|^2 .
\]
This proves \eqref{seed:stargram}. A prescribed center sign costs
at most a factor two in failure probability, so the statements
can be imposed for both signs simultaneously.
\end{proof}

For a continuous test of the lower bound, let \(u_x\) be the
piecewise linear function of the least eigenvalue of
\(D_0^{-1}(\Im G)_{N_x,N_x}D_0^{-1}\) which equals one up to
\(c_1/2\), decreases linearly to zero at \(c_1\) and vanishes
thereafter. A flip in \(N_x\) changes \(u_x\) by at most one.
Otherwise \(D_0\) is unchanged and
\(\|D_0^{-1}\|\lesssim\rho^{-1/2}\). For \(z=\Delta_j y_j\)
we have
\[
 \Delta_jG=-z(1-zG^{[j]}_{jj})G_{\cdot j}G_{j\cdot},\qquad
 |z(1-zG^{[j]}_{jj})|\lesssim\rho^{-3},
\]
since \(|y_j|+|y_j^{[j]}|\lesssim\rho^{-1}\) by
\eqref{algebra:compact} and \(\|G^{[j]}\|\lesssim\rho^{-1}\).
Using the variational formula for the least eigenvalue gives
\begin{align}
 |\Delta_j u_x|
 &\le \ind_{N_x}(j)+\ct\rho^{-4}\|P_{N_x}G\delta_j\|^2,\nonumber\\
 \sup_x\sum_j|\Delta_j u_x|+\sup_j\sum_x|\Delta_j u_x|
 &\le \ct d(1+\rho^{-4}\|G\|^2)\le\ct d\rho^{-6}.
 \label{seed:starvariation}
\end{align}
Each site occurs in \(2d\) such sets. Squaring \(u_x\) multiplies
these bounds by at most two.

\subsection{The mean of the complex square}

For the estimates on the square we use a diagonal cutoff which
cancels a potentially large change in one row. Define
\begin{equation}\label{seed:phasevariables}
 \begin{aligned}
 {\mathsf q}_{ij}&=|Q_{ij}|^2,&
 {\mathsf C}&=\rho {\mathsf q},& {\mathsf C}_2&=\rho Q^{\circ2},\\
 \psi_i&=\psi(\mu_iQ_{ii}),&
 A_{\mathrm{c}}&=\diag(\psi_i),& {\mathsf C}_{\mathrm{c}}&=A_{\mathrm{c}}{\mathsf C}_2 A_{\mathrm{c}}.
 \end{aligned}
\end{equation}
Here \(\psi\) is a fixed bounded complex Lipschitz function
equal to \((1+z)^{-2}\) on \(|z|\le1/16\) and zero on
\(|z|\ge1/8\), obtained for example with a radial linear cutoff.
By \eqref{seed:opt3},
\begin{equation}
       {\mathsf M}_i:=\sum_j {\mathsf C}_{ij}=1+2\Re((\mu_i+\gamma)Q_{ii}).             \label{seed:mass}
\end{equation}
Whenever \(\psi_i\ne0\), \(|Q_{ii}|\le1/4\).
By \eqref{seed:phasevariables} and \eqref{seed:mass} the absolute
row and column sums of \({\mathsf C}_{\mathrm{c}}\) are therefore
bounded uniformly on every sample.

\begin{proposition}\label{seed:phase-mean}
For every fixed \(\xi>0\), on both lattices,
\begin{equation}
            \|\E {\mathsf C}_2\|+\|\E {\mathsf C}_{\mathrm{c}}\|\le d^{-1/2+\xi}.           \label{seed:mean}
\end{equation}
\end{proposition}
\begin{proof}
For a unit coordinate step \(e\) let
\(\mathfrak k=\sqrt{2d}\,\mathscr K(e)\) on the infinite lattice.
Since \(((K-w)R)_{00}=-\sqrt{2d}\,R_{e0}-wg=1\),
\[
 \mathfrak k=\tau(1+wg)=\frac{b(E+c)}{b+c}.
\]
We need both \(|\Im \mathfrak k|\ge c_*\) and
\(|\Re \mathfrak k|\ge c_*e_1\). At \(1/b=0\) one has \(c=\Sigma\),
\(2\Sigma g_d(E-\Sigma)=1\) and \(\mathfrak k=E+\Sigma\).
At \(E=0\), differentiation gives
\begin{align*}
 0&=\Sigma'g_d(\ii\beta_d)
        +\Sigma g_d'(\ii\beta_d)(1-\Sigma'),\\
 \mathfrak k'(0)&=1+\Sigma'
   =\frac{1+4\beta_d^2g_d'(\ii\beta_d)}
          {1+2\beta_d^2g_d'(\ii\beta_d)} .
\end{align*}
For the limiting normal transform \(m\), integration by parts
gives \(m'(w)=-1-wm(w)\), so \(m'(\ii\beta_\infty)=-1/2\).
Consequently \(\mathfrak k'(0)\to(1-2\beta_\infty^2)/(1-\beta_\infty^2)>0\)
by the strict bound on \(\beta_\infty\) proved above. The uniform second derivative bound, \(\mathfrak k(0)=-\ii\beta_d\)
at \(1/b=0\), and an \(O(1/b)\) perturbation yield, for some
fixed \(c_3,\ct>0\),
\[
 |\Re \mathfrak k|\ge c_3|E|-\ct(E^2+b^{-1}),\qquad
 |\Im \mathfrak k|\ge\beta_d-\ct(|E|+b^{-1}).
\]
Take \(e_*\) small enough for both bounds, then \(e_1\in(0,e_*)\)
and \(b_{\mathrm{ref}}\) so large that \(\ct/b_{\mathrm{ref}}\le c_3 e_1/4\). Fix
\begin{equation}\label{seed:window}
                    I=[-e_*,-e_1]
\end{equation}
with these choices and those of Proposition~\ref{seed:star}.
All subsequent estimates use this common window.

For a real frequency \(p\) define
\[
       \chi_2(p)=\sum_{|x|\le L}\mathscr K(x)^2e^{\ii p\cdot x}.
\]
For each pair \(x,-x\), its contribution to
\(\Re\chi_2(p)\) is \(2\Re(\mathscr K(x)^2)\cos(p\cdot x)\),
at most \(2|\mathscr K(x)|^2\). As \(\|\mathscr K\delta_0\|=1\),
retaining only the deficit from the nearest neighbors gives
\begin{equation}
      1-\Re\chi_2(p)\ge |\mathfrak k|^2-|\Re(\mathfrak k^2)|
        =2\min\{(\Re \mathfrak k)^2,(\Im \mathfrak k)^2\}\ge c(e_1)>0.             \label{seed:transverse}
\end{equation}

In the Walsh construction let \(M_p\) multiply by
\(e^{\ii p\cdot x}\), and \(\pi=P\ind_{\{n<M_*\}}\).
The disjoint regular columns and the squared discarded mass in
Lemma~\ref{seed:one} give
\[
  \|\pi(J^{\trp}M_pJ-v^2\chi_2(p)M_p)\pi\|=O_*(\Delta).
\]
Indeed only diagonal elements occur and every retained displacement
on a column contributes its complex square times the phase of the
new position. Replacing \(J\) with \(Y\) by \eqref{seed:graph}
retains the error bound. Test with \(w_2^{\trp},w_2\).
The last layer has negligible norm by the layer estimate, so
\(Yw_2=w_2-h'\) gives, by \eqref{seed:energy},
\begin{align*}
 |1-v^2\chi_2(p)|\,|w_2^{\trp}M_p w_2|
 &\le O_*(\Delta)\|w_2\|^2+2\|h'\|\|w_2\|+\|h'\|^2+O(d^{-10})\\
 &=O_*(\Delta/\rho+\rho^{-1/2}).
\end{align*}
By \eqref{seed:transverse},
\(|1-v^2\chi_2(p)|\ge\rho+v^2 c(e_1)\), so the same estimate
holds for the transpose form up to a fixed factor.
The real Walsh basis makes the corresponding transpose
form on \(Q\delta_0\) exactly
\(\sum_x e^{\ii p\cdot x}\E Q_{x0}^2\).
By \eqref{seed:walshcolumn}, the cost of replacement is
\(O_*(\Delta/\rho)\). These series are absolutely convergent by
\eqref{seed:opt3}.  At a periodic frequency extend the torus column by zero
as in \eqref{seed:coupling}. For the two columns \(u,u'\),
\[
 \left|\sum_x e^{\ii p\cdot x}\,\E(u_x^2-(u'_x)^2)\right|
 \le \E\big[\|u-u'\|(\|u\|+\|u'\|)\big]
 \le \ct\sqrt d\,\rho^{-5} e^{-c_*\rho N/\sqrt d}.
\]
This yields the same estimate at every periodic frequency. Translation invariance diagonalizes the expected
kernel in Fourier variables, proving
\(\|\E {\mathsf C}_2\|\le O_*(\Delta+\sqrt\rho)\).

Finally, symmetry and translation invariance imply that the absolute
row sum of \(\E({\mathsf C}_{\mathrm{c}}-{\mathsf C}_2)\) is at most
\[
 \ct'\E\sum_j(|\psi_i-1|+|\psi_j-1|) {\mathsf C}_{ij}
    =2\ct'\E(|\psi_i-1|{\mathsf M}_i).
\]
Indeed in the term with \(\psi_j\) we translate \(j\) to \(i\)
and use \({\mathsf C}={\mathsf C}^{\trp}\). Since \(\psi(0)=1\), \eqref{seed:mass}
and \eqref{seed:entries} bound the last expectation by
\[
 \ct\E\big(|Q_{ii}|+|Q_{ii}|^2\big)
                         \le \ct d^{-1/2+\xi/2}.
\]
The same bound holds for the column sums. Use Schur's test and
choose \(\epsilon\) in \eqref{seed:scales} smaller than
\(\min(\xi,1/10)\) to obtain \eqref{seed:mean}.
\end{proof}

\subsection{A probability bound with a diagonal correction}
\label{seed:smalldomain}

We now restrict to a finite torus of volume \(V=N^d\) with
\begin{equation}\label{seed:periodrange}
                  d^{a_0+2}\le N\le3d^{a_0+4}.
\end{equation}
Given a nonnegative site function \(b'\) of the signs, define
\begin{equation}
 \mathcal V(b')=\|b'\|_\infty+
       \max_i\sum_j|\Delta_j b'_i|+\max_j\sum_i|\Delta_j b'_i| .
                                                                  \label{seed:variation}
\end{equation}
We evaluate \(\mathcal V\) at each sample.
For \(0\le t\le1\) let \(\mathsf N_t\) be the averaging operator
that independently retains each sign with probability \(t\) and
otherwise resamples it from the fair law. Since the multiplier of
\(\mathsf N_t\) on Walsh monomials of degree \(n\) is \(t^n\),
\(\mathsf N_t\) is self-adjoint for the uniform law, commutes with
flips and satisfies \(\mathsf N_t^2=\mathsf N_{t^2}\).
By \eqref{seed:periodrange},
\[
 \log V\le (a_0+4)d\log d+d\log 3=o(d^{11/10}).
\]
The restriction on the period will allow an estimate involving
an unnormalized matrix trace.

\begin{theorem}\label{seed:phase-tail}
There are translation-covariant site functions \(u^0,b^0,B_0,\Omega\)
of the signs, with \(0\le u_i^0\le1\), \(b_i^0=(u_i^0)^2\), and a
fixed exponent \(\ct_0\) such that
\begin{align}
 B_0&=d^{\ct_0}(I+{\mathsf q}+{\mathsf q}^2)b^0,\qquad
 \Omega=\int_{-4\log V}^0 t^2\mathsf N_{t^2}B_0\,\dd s,\qquad
                                      t=e^s .                     \label{seed:penalty}
\end{align}
Here \({\mathsf q}^2\) is an ordinary matrix square.
For some fixed \(\ct_1\) and every prescribed \(P_0>0\), the
following bounds hold for all sufficiently large \(d\),
\begin{align}
 \mathcal V(u^0)+\mathcal V(b^0)+\mathcal V(B_0)+\mathcal V(\Omega)
     &\le d^{\ct_1}\quad\hbox{on every sample},\nonumber\\
       \max_i \E (u_i^0+b_i^0+(B_0)_i+\Omega_i)&\le d^{-P_0}.
                                                                  \label{seed:penaltybounds}
\end{align}
The exponents \(\ct_0,\ct_1\) and the test radii are independent of
\(P_0\). For each of the four real symmetric matrices
\[
        Y\in\{\pm\Re({\mathsf C}_{\mathrm{c}}-\E {\mathsf C}_{\mathrm{c}}),\
                         \pm\Im({\mathsf C}_{\mathrm{c}}-\E {\mathsf C}_{\mathrm{c}})\}
\]
the same \(\Omega\) gives
\begin{equation}
    \PP\{\lambda_{\max}(Y-d^2\diag\Omega)>d^{-41/100}\}
                              \le \exp(-d^{11/10}).               \label{seed:phasetail}
\end{equation}
\end{theorem}

\paragraph{The tests at a site.}
Fix \(\xi=1/1000\). In this proof \(d^{O(1)}\) denotes a
bound by a fixed power of \(d\) independent of \(P_0\) and \(V\).
For fixed integers \(B'\ge 10(a_0+100)\) and \(S>B'+10\), let
\[
      N_k^+=B_1(k),\quad M_k=B_S(k)\setminus N_k^+,\quad
                         F_k=B_S(k)^c .
\]
We call \(k\) good if the following tests pass in both the
original field and the field obtained by flipping \(k\).
\begin{itemize}
\item For every \(i,j\in B_S(k)\) with \(l=|i-j|\),
\[
 |Q_{ij}|\le
 \begin{cases}
 d^{-1/2+\xi},& l=0,\\
 \ct_* d^{-1/2},& l=1,\\
 d^{-l/2+\xi},& 2\le l\le 2S .
 \end{cases}
\]
\item The norm of \(P_{B_S(k)}QP_{B_S(k)}\) is at most \(\ct_S\).
\item For each \(i\in N_k^+\),
\(\sum_{|j-i|>S-1}|Q_{ij}|^4\le d^{-B'}\).
\end{itemize}
Choose the constants \(\ct_*,\ct_S\) more than twice the corresponding
ones in Lemma~\ref{seed:local-gram}. Even with the thresholds
halved, these tests have arbitrarily small polynomial failure
probability by that lemma and Theorem~\ref{seed:moments}, since
\(S>B'+10\) and we can use a smaller loss in \eqref{seed:entries}.
A flip preserves the uniform law. For each of these tests, in
both fields, write \(r\) for the tested quantity divided by its
threshold. Define
\[
 u_k^0=\min\left\{1,\sum_{\text{tests at } k}(2r-1)_+\right\},
 \qquad b_k^0=(u_k^0)^2\ge\ind_{\{k\ {\mathrm{bad}}\}}.
\]
The expectation of \(u_k^0\) is at most the probability of failure
with thresholds halved.

Under a flip at \(l\), the change in a local entry or a block
norm is bounded by
\(\ct\rho^{-1}\|P_{B_S(k)}Q\delta_l\|^2\) by \eqref{seed:flip}.
For the tests made after flipping \(k\), use the same expression
with \(Q^{[k]}\). The sums over \(l\) with \(k\) fixed cost
\(d^{O(1)}\) by \eqref{seed:opt3}. With \(l\) fixed use
\[
 |Q^{[k]}_{il}|\le d^{O(1)}(|Q_{il}|+|Q_{kl}|),\qquad
 \sum_k\sum_{i\in B_S(k)} |Q^{[k]}_{il}|^2\le d^{O(1)},
\]
since the number of balls containing any site is \(O_S(d^S)\).
Unflipped tests satisfy the same estimates. The number of tests
and all ramp slopes cost only another fixed power.

For a fourth power use
\(\big||z+w|^4-|z|^4\big|\le\ct(|z|^3|w|+|w|^4)\), with
\(w=\alpha_l Q_{il}Q_{lj}\). Thus the absolute variation of
the tail at \(i\) is at most
\begin{equation}
 d^{O(1)}
     \left(|Q_{il}|\sum_j |Q_{ij}|^3 |Q_{lj}|
                         +|Q_{il}|^4\sum_j |Q_{lj}|^4\right).
                                                                  \label{seed:fourthvariation}
\end{equation}
For fixed \(i\) sum in \(l\) by
\(\sum_l|Q_{il}Q_{lj}|\le\|Q\|^2\) and the row norm bound.
This works also in the preflipped field for fixed \(k\).
For fixed \(l\) we need a sum over \(k,i\in N_k^+\), possibly
using a different field for each \(k\). Write \(a_{ij}'=|Q_{ij}|\)
in this paragraph. For the term quartic in \(Q_{il}\) use
\(\sum_j|Q_{lj}^{[k]}|^4\le\|Q^{[k]}\|^4\) and the preceding
squared entry estimate. For the cubic sum in
\eqref{seed:fourthvariation}, \eqref{seed:flip} gives
\begin{align*}
 \sum_j |Q^{[k]}_{ij}|^3|Q^{[k]}_{lj}|
 \le d^{O(1)}\left(
       \sum_j\big((a_{ij}')^3+(a_{kj}')^3\big)a_{lj}'+a_{kl}'\right).
\end{align*}
Here the terms containing \(a_{kl}'\) use the uniform bound
on sums of products of four entries. The matrix
\(B=((a_{ij}')^3)_{ij}\) has row and column sums at most
\(\|Q\|^3\). With \(v_j=a_{lj}'\) the squared sum of the
expression in parentheses is therefore at most
\[
  \sum_k\sum_{i\in N_k^+}\big((Bv)_i+(Bv)_k+v_k\big)^2
       \le 3(2d+1)(2\|Bv\|^2+\|v\|^2)\le d^{O(1)} .
\]
Cauchy--Schwarz against \(|Q^{[k]}_{il}|\) controls the sum over
\(k,i\). The field without the preliminary flip needs just the
term \((Bv)_i\). By \eqref{seed:variation}, these estimates give
\(\mathcal V(u^0)+\mathcal V(b^0)\le d^{O(1)}\).

For a nonnegative site function \(u\) with
\(\mathcal V(u)\le d^{O(1)}\) on every sample, we have
\begin{equation}\label{seed:varyq}
 \mathcal V({\mathsf q} u)\le d^{O(1)},\qquad
 \E ({\mathsf q} u)_i\le\ct\rho^{-2}\E u_i
       \quad\text{for translation-covariant }u.
\end{equation}
In the decomposition
\(\Delta_l({\mathsf q}u)=(\Delta_l{\mathsf q})u+
{\mathsf q}^{[l]}\Delta_l u\) we retain the phases in the first
term. By \eqref{seed:flip},
\begin{align*}
 ((\Delta_l {\mathsf q})u)_i
 &=2\Re\big(\alpha_l Q_{il}(Q\diag(u)Q^*)_{li}\big)
       +|\alpha_l|^2{\mathsf q}_{il}\sum_j {\mathsf q}_{lj}u_j ,\\
 \sum_l|Q_{il}|\,|(Q\diag(u)Q^*)_{li}|
 &\le\|Q\|^3\|u\|_\infty.
\end{align*}
Summation in \(i\) for fixed \(l\) gives the same bound.
The term \({\mathsf q}^{[l]}\Delta_l u\) is bounded using
\({\mathsf q}^{[l]}_{ij}\le d^{O(1)}({\mathsf q}_{ij}+{\mathsf q}_{il}{\mathsf q}_{lj})\).
For the first summand use the row and column sum bounds for
\((|\Delta_l u_j|)_{jl}\) and \({\mathsf q}\). For the second use
\(\sum_j {\mathsf q}_{lj}|\Delta_l u_j|\le d^{O(1)}\) and sum
\({\mathsf q}_{il}\). Translation covariance gives
\[
 \E({\mathsf q}u)_i
   =\sum_j\E({\mathsf q}_{2i-j,i}u_i)
   =\E\left(u_i\sum_j{\mathsf q}_{ji}\right)
   \le\ct\rho^{-2}\E u_i ,
\]
as claimed in \eqref{seed:varyq}. Two applications of
\eqref{seed:varyq} bound the variation and mean of \(B_0\).
Since noise averaging commutes with flips and preserves the fair
law, the same bounds hold for \(\Omega\), using
\(\int_{-4\log V}^0t^2\dd s\le1/2\). This proves
\eqref{seed:penaltybounds} for any fixed \(\ct_0\).

\paragraph{The two directions of a flip.}
To distinguish a difference concentrated in a few rows from its
transpose, for each signed matrix \(Y\) in
Theorem~\ref{seed:phase-tail} we use
\[
 L_k=\ind_{\{k\ {\mathrm{good}}\}}P_{N_k^+}(\Delta_k Y)P_{F_k},\qquad
 R_k=\Delta_kY-L_k-L_k^* .
\]
Since goodness is tested on both fields, flipping \(k\) reverses
the sign of each matrix. By symmetry of \(Y\), \(R_k=R_k^*\).
Hereafter \(\ct_*\) in estimates denotes a finite positive constant
which can increase at each occurrence, with \(S\) already fixed.

\begin{lemma}\label{seed:flipvariance}
For a suitable fixed \(\ct_0\) in \eqref{seed:penalty} one has, on
every sign field,
\begin{align}
 \sum_k L_k^*L_k&\preceq \ct_*d^{-1}I,\qquad
                   \sum_k L_kL_k^*\preceq d^{-48}I,\nonumber\\
 \sum_k R_k^2&\preceq d^{-2+8\xi}I+\diag B_0 .
                                                              \label{seed:directions}
\end{align}
\end{lemma}
\begin{proof}
In this proof \(P_i=\ind_{\{|Q_{ii}|\le1\}}\) and \(P=\diag P_i\).
Then \(P_i {\mathsf M}_i\le \ct_*\) and \(\|P{\mathsf C}P\|\le \ct_*\) by
\eqref{seed:mass} and symmetry. Write
\(\widetilde{\mathsf q}_{ik}=\ind_{\{i\ne k\}}{\mathsf q}_{ik}\).
We first restrict to good \(k\), so \(P_k=1\). For
\(I_k=N_k^+,M_k,F_k\) define the bounds
\begin{align*}
  h_I&=\sup_{k\ {\mathrm{good}},\,i\in I_k}\widetilde{\mathsf q}_{ik},&
  b_I&=\sup_{k\ {\mathrm{good}}}\sum_{i\in I_k} {\mathsf q}_{ik}^2,&
  c_I&=\sup_i P_i\sum_{k\ {\mathrm{good}},\,i\in I_k} {\mathsf q}_{ik}^2 .
\end{align*}
The labels \(N,M,F\) refer to the three block types. Up to a
factor \(\ct_*\) the upper bounds are
\[
 \begin{array}{c|ccc}
       &N&M&F\\ \hline
 h_I & d^{-1} & d^{-2+2\xi} & d^{-B'/2}\\
 b_I & d^{-1} & d^{-2+4\xi} & d^{-B'}\\
 c_I & d^{-1} & d^{-2+4\xi} & \rho^{-1}d^{-B'/2}.
 \end{array}
\]
The first two columns follow by summing over at most \((2d)^l\)
positions on a shell of radius \(l\) for the positive distances.
The diagonal contributes at most \(d^{-2+4\xi}\) to the last two
rows. The last column uses the tail test at \(k\), and in its last
row also \(P_i\sum_k {\mathsf q}_{ik}\le \ct_*/\rho\). The same counts show
\begin{align}
 \sup_{k\ {\mathrm{good}}}\sum_{i\in B_S(k)}{\mathsf q}_{ik}
    +\sup_i\sum_{k\ {\mathrm{good}},\,i\in B_S(k)}{\mathsf q}_{ik}
          &\le \ct_* d^{2\xi}.                                    \label{seed:localmass}
\end{align}
For a good \(k\) the restriction of \({\mathsf C}\) to the square on
\(B_S(k)\) has all row and column sums at most \(\ct_*\rho d^{2\xi}\),
by applying the pair tests with distances up to \(2S\).
By \eqref{seed:opt3}, compressed to \(B_S(k)\), we have
\(\|P_{B_S(k)}Q\|\le \ct_*/\sqrt\rho\).

For each ordered pair of blocks let
\[
 \mathfrak a_{IJ}(D;f)=
     \sum_{k\ {\mathrm{good}}}\|P_{I_k}D_kP_{J_k} f\|^2,
        \qquad \|f\|=1 .
\]
For \(D_k=\Delta_k {\mathsf C}_{\mathrm{c}}\) we shall prove
\begin{equation}\label{seed:orders}
 \mathfrak a_{IJ}(D;f)\le
 \begin{cases}
    \ct_*d^{-1}          &(I,J)=(N,F),\\
    o(d^{-48})           &(I,J)=(F,N),\\
    \ct_*d^{-2+4\xi}     &\text{otherwise}.
 \end{cases}
\end{equation}
The bounds for \(\bar D_k\) follow on replacing \(f\) by \(\bar f\).
The estimates for the signed real and imaginary parts follow by
the triangle inequality. For those parts the transposed block
is the adjoint. Recombining the seven other blocks costs a fixed
factor by Cauchy--Schwarz.

A prime denotes flipping \(k\), with \(\alpha=\alpha_k\) in
\eqref{seed:flip}. Here \(|\alpha|\le \ct_*\). Since
\(\sup_i {\mathsf q}_{ik}\le \ct_*d^{-1+2\xi}\), the support of both \(\psi_i\)
and \(\psi_i'\) is in \(P\). Let \(\widehat A\) be \(A_{\mathrm{c}}\)
with only \(\psi_k\) changed to \(\psi_k'\), and set
\(D_b=A_{\mathrm{c}}'-\widehat A\). Then
\[
     |(D_b)_{ii}|\le \ct_*P_i\widetilde{\mathsf q}_{ik},\qquad
     \Delta_k {\mathsf C}_{\mathrm{c}}=
        (\widehat A {\mathsf C}_2'\widehat A-A_{\mathrm{c}}{\mathsf C}_2 A_{\mathrm{c}})
       + D_b {\mathsf C}_2'\widehat A+\widehat A {\mathsf C}_2'D_b+D_b {\mathsf C}_2'D_b .
\]
In fact with \(\nu=(1+2\mu_k Q_{kk})^{-1}\) one has
\(Q'_{k\cdot}=\nu Q_{k\cdot}\) and
\(1+\mu'_k Q'_{kk}=\nu(1+\mu_k Q_{kk})\). The two diagonal tests
give \(\psi_k'\nu^2=\psi_k\) exactly because \(\psi(z)=(1+z)^{-2}\)
there. Thus in the parenthesis the \(k\)-th row and column vanish
except at \(kk\). That entry has modulus at most
\(\ct_*\rho d^{-1+2\xi}\), so its squared action summed over \(k\)
is at most \(\ct_*\rho^2d^{-2+4\xi}\). The remaining entries are
\begin{equation}
  \rho \psi_i \psi_j
     (2\alpha Q_{ik}Q_{jk}Q_{ij}+\alpha^2 Q_{ik}^2Q_{jk}^2),
                       \qquad i,j\ne k.                           \label{seed:twoflip}
\end{equation}

For the linear term in \(\alpha\) the squared action for one \(k\)
is at most
\[
 \ct_*\rho^2 h_I\|P_{I_k}QP_{J_k}\|^2
                         \sum_{j\in J_k}P_j\widetilde{\mathsf q}_{jk}|f_j|^2 .
\]
Call \(N,M\) the local blocks. Denote this linear term by
\(D_k^{(1)}\), extending it by zero in row and column \(k\).
For local \(J\) we use \eqref{seed:localmass} to sum the last
factor in \(k\). In general we use
\(P_j\sum_k{\mathsf q}_{jk}\le\ct_*/\rho\) by \eqref{seed:mass}.
The tested compression, the full operator and the restriction to
local rows have norms at most \(\ct_*,\ct_*/\rho,\ct_*/\sqrt\rho\),
respectively. Hence
\[
 \mathfrak a_{IJ}(D^{(1)};f)\le\ct_*\rho^2 h_I
 \begin{cases}
 d^{2\xi}, & I,J\text{ local},\\
 \rho^{-3}, & I=F,\\
 \rho^{-2}, & I\text{ local},\ J=F .
 \end{cases}
\]
For \(I=F\) this is at most
\(\ct_*\rho^{-1}d^{-B'/2}=o(d^{-48})\).

For \(D^{(2)}_k\) equal to the quadratic term of
\eqref{seed:twoflip} extended by zero at \(k\), we have
\begin{align*}
 \mathfrak a_{IJ}(D^{(2)};f)
 &\le \ct_*\rho^2\sum_{k\ {\mathrm{good}}}
  \Big(\sum_{i\in I_k}{\mathsf q}_{ik}^2\Big)
  \Big(\sum_{j\in J_k}{\mathsf q}_{jk}P_j|f_j|\Big)^2\\
 &\le \ct_*\rho^2 b_I
    \|(\ind_{\{k\ {\mathrm{good}}\}}\ind_{\{j\in J_k\}}P_j {\mathsf q}_{jk})_{kj}\|^2 .
\end{align*}
The last norm is at most \(\ct_*/\rho\) by its row and column sums,
or \(\ct_*d^{2\xi}\) for a local input by \eqref{seed:localmass}.
Thus for \((N,F),(M,F),(F,F)\) the bounds are, respectively,
\(\ct_*d^{-1},\ct_*d^{-2+4\xi},\ct_*d^{-B'}\). For \(J=N,M\)
the bounds are \(\ct_*\rho^2 b_I d^{4\xi}\), which give
\(o(d^{-48})\) for \(I=F\) and \(O(d^{-5+4\xi})\) otherwise.

The three terms with \(D_b\) are bounded in modulus by constant
multiples of the following kernels and their transposes, using
\(|({\mathsf C}_2')_{ij}|\le 2{\mathsf C}_{ij}+\ct_*\rho {\mathsf q}_{ik}{\mathsf q}_{jk}\),
\[
          P_i\widetilde{\mathsf q}_{ik} {\mathsf C}_{ij}P_j,\qquad
                 \rho P_i\widetilde{\mathsf q}_{ik}^2 {\mathsf q}_{jk}P_j .
\]
The estimates for the quadratic majorant above included \(k\) in all
sums over \(N_k^+\). They therefore apply to the second kernel
and its transpose, with one extra factor at most \(\ct_*/d\) in
each entry from \(\widetilde{\mathsf q}_{ik}\). For the first kernel extend the nonnegative input to all sites,
giving a summed squared action at most
\[
 \sum_i P_i|(P{\mathsf C}P|f|)_i|^2
                 \sum_{k\ \mathrm{good},\,i\in I_k}\widetilde{\mathsf q}_{ik}^2
 \le c_I\|P{\mathsf C}P|f|\|^2 .
\]
For its transpose, the diagonal weight acts on the input and the
bound is \(c_J\|P{\mathsf C}P\|^2\).
For two local blocks the direct estimate can be improved by
Cauchy--Schwarz using the restricted row sums. This gives
\[
    \ct_*\rho d^{2\xi}\sum_{k\ {\mathrm{good}}}\sum_{i,j}
        P_i\widetilde{\mathsf q}_{ik}^2 {\mathsf C}_{ij} P_j|f_j|^2
                  \le \ct_*\rho d^{-1+2\xi},
\]
by the last row of the table and \(P_j{\mathsf M}_j\le \ct_*\).
For the transposed estimate with two local blocks use
\(\ct_*\rho d^{2\xi}\) in place of \(\|P{\mathsf C}P\|\). The remaining case
requiring improvement is the transpose for \((I,J)=(F,N)\).
There we use
\[
  \|P_{F_k}{\mathsf C}P_{N_k^+}\|^2
       \le \|P_{F_k}{\mathsf C}P_{N_k^+}\|_{\HS}^2
       \le (2d+1)\rho^2d^{-B'},
\]
since any point of \(F_k\) is at distance greater than \(S-1\)
from each point of \(N_k^+\). In particular, the sum of the
bounds for the direct and transposed terms for \((F,N)\) is
\[
 O\big(\rho^{-1}d^{-B'/2}
           +d^{-1}(2d+1)\rho^2d^{-B'}\big)=o(d^{-48}),
\]
since \(a_0-B'/2\le-4a_0-500\). In the other pairs involving
\(F\), the bounds \(c_N=O(d^{-1})\), \(c_M=O(d^{-2+4\xi})\)
suffice. This proves \eqref{seed:orders}.

For a bad \(k\), expand the difference as
\[
 A_{\mathrm{c}}({\mathsf C}_2'-{\mathsf C}_2)A_{\mathrm{c}}
       +(A_{\mathrm{c}}'-A_{\mathrm{c}}){\mathsf C}_2'A_{\mathrm{c}}
       +A_{\mathrm{c}}'{\mathsf C}_2'(A_{\mathrm{c}}'-A_{\mathrm{c}}).
\]
All norms of \(Q,Q'\), all row and column sums of \({\mathsf q},{\mathsf q}'\), and
\(|\alpha|\) are bounded by \(d^{O(1)}\) on every sample.
The first term now uses \eqref{seed:twoflip} for all indices.
Its squared action is at most \(d^{O(1)}\sum_j {\mathsf q}_{jk}|f_j|^2\).
This follows from the norm bound on \(Q\) for the linear term,
and from
\((\sum_j {\mathsf q}_{jk}|f_j|)^2\le(\sum_j {\mathsf q}_{jk})\sum_j {\mathsf q}_{jk}|f_j|^2\)
for the rank-one term. Write
\[
 \beta_i=|\psi_i'-\psi_i|\le \ct_*(\ind_{\{i=k\}}+\rho^{-1}{\mathsf q}_{ik}).
\]
For the last term use the norm of \({\mathsf C}_2'\) to bound the squared
action by \(d^{O(1)}\sum_j\beta_j^2 |f_j|^2\).
For the middle term Cauchy--Schwarz using row sums gives
\(d^{O(1)}\sum_{i,j}\beta_i^2 {\mathsf q}'_{ij}|f_j|^2\).
Now \({\mathsf q}'_{ij}\le d^{O(1)}({\mathsf q}_{ij}+{\mathsf q}_{ik}{\mathsf q}_{jk})\) and
\(\beta_i^2\le d^{O(1)}(\ind_{\{i=k\}}+{\mathsf q}_{ik})\).
Thus the sum of these bounds is at most
\[
     d^{O(1)}\sum_j
              \big(\ind_{\{j=k\}}+{\mathsf q}_{jk}+({\mathsf q}^2)_{jk}\big)|f_j|^2 .
\]
This also bounds the conjugate. Multiplying by
\(\ind_{\{k\ \mathrm{bad}\}}\le b_k^0\) and summing over \(k\)
gives at most \(\sum_j (B_0)_j|f_j|^2\) for a sufficiently large
fixed \(\ct_0\) in \eqref{seed:penalty}. For the good part the
fixed multiple of \(d^{-2+4\xi}\) in \eqref{seed:orders} is
bounded by \(d^{-2+8\xi}\) for large \(d\). This proves
\eqref{seed:directions}.
\end{proof}

\subsection{A martingale of the independent signs}

On an auxiliary probability space let \(X(s_0)\), \(s_0=-4\log V\),
be a field of independent fair signs. Independently of this field
take independent Poisson processes \(\mathfrak n_k\) of rate \(1/2\)
starting at zero at \(s_0\). The field
\(X_k(s)=X_k(s_0)(-1)^{\mathfrak n_k(s)}\) has the fair product
law at every fixed \(s\in[s_0,0]\). We use its natural filtration
together with the counts.
The conditional expectation of a terminal function \(D(X(0))\)
given the path through time \(s\) is
\[
                 D_s=(\mathsf N_tD)(X(s)),\qquad t=e^s .
\]
Indeed the multiplier for a single sign is
\(\E(-1)^{\mathfrak n_k(0)-\mathfrak n_k(s)}=e^{(-s)(-2)/2}=t\),
and future increments are independent across sites. In the fixed
field variables
\begin{equation}
 \partial_s\mathsf N_tD=-\tfrac12\sum_k\Delta_k\mathsf N_tD .
                                                              \label{seed:backward}
\end{equation}
This follows on each Walsh monomial since a flip at a site of its
record multiplies it by \(-1\).

We use the rate \(1/2\) compensation formula for integrals
against the counts. Such an integral is the sum over the jumps
of the values just before the jump. Its expectation is the
integral of the expected integrand against \(\dd s/2\). Indeed,
for step functions with values known at the left endpoints of
deterministic intervals this follows from independent increments.
For left-continuous adapted integrands pass to finer partitions. Almost
surely there are only finitely many jumps and none are simultaneous.
Stopping includes the jump at the stopping time \(\sigma\), since
\(\ind_{\{s\le\sigma\}}\) is left continuous. In the applications
the stopped integrands are bounded for fixed \(d,V\), and the
unstopped products are bounded by polynomials in the total count,
which has all moments. This justifies convergence in expectation.
The same proof with a bounded factor measurable at an earlier
time yields the conditional formula on the remaining interval.

Write \(L_{k,s}=(\mathsf N_tL_k)(X(s-))\) and use the same
convention for \(R_{k,s}\). Oddness in the \(k\)-th sign gives
\(\mathsf N_tL_k=t X_k\mathsf N_t(X_k L_k)\), since \(X_k L_k\)
does not depend on that sign. The same holds for \(R_k\).
Apply Jensen's inequality to the action of each matrix on a vector.
For instance, for any deterministic \(f\),
\[
 \sum_k\|L_{k,s}f\|^2
 \le t^2\mathsf N_t\Big(\sum_k\|X_k L_k f\|^2\Big)(X(s-)).
\]
Applying this also to \(L_k^*\) and \(R_k\), Lemma~\ref{seed:flipvariance}
gives
\begin{align}
 \sum_k L_{k,s}^*L_{k,s}&\preceq \ct_*t^2d^{-1}I,\qquad
          \sum_k L_{k,s}L_{k,s}^*\preceq t^2 d^{-48}I,\nonumber\\
 \sum_k R_{k,s}^2&\preceq
               t^2\big(d^{-2+8\xi}I+\diag(\mathsf N_t B_0)\big).
                                                              \label{seed:noisebounds}
\end{align}
Here the last function is evaluated in the same pre-jump field.
In particular \(\|L_{k,s}\|\le t d^{-24}\) and its range is still
in the coordinates of \(N_k^+\). Define
\begin{align*}
 \mathcal A_s&=\sum_k\int_{s_0}^s
             L_{k,r}\big(\dd\mathfrak n_k(r)-\tfrac12\dd r\big),\\
 \mathcal U_s&=\sum_k\int_{s_0}^s
             R_{k,r}\big(\dd\mathfrak n_k(r)-\tfrac12\dd r\big).
\end{align*}
Uniform boundedness of the integrands and the compensation
formula make both processes martingales. By \eqref{seed:backward},
\begin{equation}
        Y(X(0))=Y_{s_0}+\mathcal A_0+\mathcal A_0^*+\mathcal U_0,
                       \qquad \|Y_{s_0}\|\le \ct_*V^{-3}.            \label{seed:decompose}
\end{equation}
The equality sums the jumps of \(Y_s\) and uses its ordinary
derivative between jumps from \eqref{seed:backward}.
The initial bound follows because \(\E Y=0\), \(\|Y\|\le \ct_*\)
by \eqref{seed:mass} and the support of \(\psi_i\), and at parameter
\(V^{-4}\) the probability that any sign is retained is at most
\(V^{-3}\).

The two bounds on \(L_{k,s}\) serve different purposes.
The sum of \(L_{k,s}^*L_{k,s}\) controls the drift of
\(\mathcal A_s^*\mathcal A_s\), while the smaller bound on the
sum of \(L_{k,s}L_{k,s}^*\) controls its fluctuations. For the
latter we use the following trace inequality.

\begin{lemma}\label{seed:traceineq}
For finite self-adjoint \(H,B\),
\begin{equation}
 \Tr e^{H+B}\le \Tr e^H+\Tr(e^H B)
                   +\tfrac12 e^{\|B\|}\Tr(e^H B^2).              \label{seed:traceexp}
\end{equation}
\end{lemma}
\begin{proof}
Let \(D=H+uB\). Differentiation of the exponential
series and integration of its coefficients give
\[
             \frac{\dd}{\dd u}e^D
                =\int_0^1 e^{vD} B e^{(1-v)D}\,\dd v .
\]
For \(h(u)=\Tr e^D\), \(w(u)=\Tr(e^D B^2)\) we have
\(h'(u)=\Tr(e^D B)\), \(h''(u)\le w(u)\).
In the eigenbasis of \(D\), the second derivative is a sum of
\(|B_{ij}|^2\) with weights \(\int_0^1 e^{vD_i+(1-v)D_j}\dd v\),
at most \((e^{D_i}+e^{D_j})/2\) by convexity. By Cauchy--Schwarz
with those same positive weights applied to \(B\) and \(B^2\),
\[
          |w'(u)|\le\sqrt{w(u)}\sqrt{\Tr(e^D B^4)}
                           \le\|B\| w(u).
\]
Thus \(w(u)\le e^{u\|B\|}w(0)\) for \(u\ge0\). Integrating the
second derivative proves \eqref{seed:traceexp}.
\end{proof}

\begin{lemma}\label{seed:martbound}
For suitable constants \(K_*,c_*>0\),
\[
  \PP\{\|\mathcal A_0\|\ge\sqrt{K_*/d}\}\le e^{-c_*d^3},
      \qquad \E\Tr\mathcal A_0^*\mathcal A_0\le \ct_* V/d .
\]
\end{lemma}
\begin{proof}
For \(Z_s=\mathcal A_s^*\mathcal A_s\) stop at
\[
 \sigma=\inf\{s\in[s_0,0]:\|Z_s\|\ge K_*/d
                   \ \text{or}\ \max_k\mathfrak n_k(s)\ge d^3\}\wedge 0 ,
\]
with \(\inf\varnothing=+\infty\). The constant \(K_*\) will be fixed at the
end. Until the stop the pre-jump matrix \(A'=\mathcal A_{s-}\)
has norm at most one for large \(d\). A row receives terms from
at most \(2d+1\) different counts. The size of each jump is at
most \(d^{-24}\) and the compensating integral per count has norm
at most \(d^{-24}/2\) since \(\int_{s_0}^0 e^s\,\dd s\le1\).
Consequently
\begin{equation}
 \sup_k\|P_{N_k^+}A'\|
      \le\sqrt{2d+1}\,(2d+1)(d^3+1)d^{-24}\le d^{-18}.            \label{seed:countbound}
\end{equation}
The first factor combines row norms in the Hilbert--Schmidt norm.

A flip at \(k\), writing \(F=L_{k,s}\), changes \(Z_s\) by
\(B_k=(A')^*F+F^*A'+F^*F\). The continuous derivative is
\(-\frac12\sum_k((A')^*L_{k,s}+L_{k,s}^*A')\), so after adding
the expected jump rates the drift is
\(\frac12\sum_k L_{k,s}^*L_{k,s}\preceq \ct_*t^2d^{-1}I\).
Without stopping, integration and the trace give
\[
 \E\Tr\mathcal A_0^*\mathcal A_0
   =\tfrac12\int_{s_0}^0\E\sum_k\Tr(L_{k,s}^*L_{k,s})\,\dd s
   \le\frac{\ct_*V}{d}\int_{s_0}^0 e^{2s}\,\dd s\le\frac{\ct_*V}{d}.
\]
Before stopping, including the last jump, we have
\begin{equation}
       \sup_k\|B_k\|\le3t d^{-24},\qquad
                    \sum_k B_k^2\preceq t^2 d^{-34}I .
                                                              \label{seed:jumpvariance}
\end{equation}
Indeed \(F^* A'(A')^*F\preceq d^{-36}F^*F\) by
\eqref{seed:countbound}. The sum of \((A')^*FF^*A'\) over \(k\)
is bounded above by \(t^2d^{-48}I\) by \eqref{seed:noisebounds}.
Also \((F^*F)^2\preceq t^2d^{-48}F^*F\).
Writing \(F_k'=L_{k,s}\) and applying Cauchy--Schwarz to the
three terms of \(B_k\) acting on any vector gives
\begin{align*}
 \sum_k B_k^2
 &\preceq 3(d^{-36}+t^2d^{-48})\sum_k (F_k')^*F_k'
        +3(A')^*\Big(\sum_k F_k'(F_k')^*\Big)A'\\
 &\preceq t^2\big(3\ct_*d^{-37}+3\ct_*d^{-49}+3d^{-48}\big)\Id
 \preceq t^2 d^{-34}\Id .
\end{align*}

For \(\eta=d^5\), let \(\Phi(s)=\E\Tr\exp(\eta Z_{s\wedge\sigma})\).
Apply \eqref{seed:traceexp}
to the jumps with
\(H=\eta Z_{s-}, B=\eta B_k\), and the first derivative formula
between jumps. Compensation combines all linear terms into the
drift above. The quadratic terms use \eqref{seed:jumpvariance},
with \(\exp(\eta\|B_k\|)\le2\). This gives
\[
 \Phi(s)\le V+\int_{s_0}^s e^{2r}
       \big(\ct_*\eta/d+\ct_*\eta^2 d^{-34}\big)\Phi(r)\,\dd r .
\]
Here we dropped the stopping indicator on the right by
nonnegativity. Since \(\eta^2d^{-34}=d^{-24}\) and
\(\int_{s_0}^0 e^{2r}\dd r\le1/2\), Gronwall's inequality gives
\(\Phi(0)\le V\exp(\ct_*\eta/d)\). Hence for \(K_*>\ct_*+2\),
\[
 \PP(\|Z_\sigma\|\ge K_*/d)
     \le e^{-\eta K_*/d}\Phi(0)\le V e^{-2d^4}.
\] For each \(k\)
we have \(\E e^{\mathfrak n_k(0)}=\exp(2(e-1)\log V)\).
Using Markov's inequality on each count, with
\eqref{seed:periodrange}, gives
\[
 \PP(\max_k\mathfrak n_k(0)\ge d^3)
    \le\exp\big((2e-1)\log V-d^3\big)
    \le e^{-d^3/2}.
\]
If the unstopped norm at time zero reaches the threshold,
one of these two stopping events has occurred.
\end{proof}

\subsection{A terminal choice of direction}

\begin{proof}[Proof of Theorem~\ref{seed:phase-tail}]
We have verified \eqref{seed:penaltybounds}. Suppose for one signed
\(Y\) that the event in \eqref{seed:phasetail} has probability
\(p\ge e^{-d^{11/10}}\). In each terminal field in the event choose
a unit eigenvector \(u\) for the largest eigenvalue of
\(Y-d^2\diag\Omega\). This choice is measurable since the field space is finite. Define
\[
     D=p^{-1}\ind_{\{\text{event}\}}uu^*,\qquad
         L_{\mathrm{e}}=\log(V/p)\le 2d^{11/10} ,
\]
where the inequality uses \eqref{seed:periodrange}.
Use \(D=0\) off the event. We have \(\E\Tr D=1\), with no
restriction that its trace be fixed for each sample.
To take logarithms first replace \(D\) by
\(D^\delta=(1-\delta)D+\delta I/V\), \(0<\delta<1\).
Write \(D_s^\delta=(\mathsf N_t D^\delta)(X(s))\).

The product fair law at fixed \(s\), \eqref{seed:backward} and
flip symmetry give
\begin{equation}
 \frac{\dd}{\dd s}\E\Tr(D_s^\delta\log D_s^\delta)
     =\frac14\sum_k \E\Tr\big((\Delta_kD_s^\delta)
                              (\Delta_k\log D_s^\delta)\big).
                                                               \label{seed:dissipation}
\end{equation}
The derivative of the trace of \(x\log x\) uses the scalar
derivative inside the trace. This follows by polynomial
approximation of the derivative on the compact positive spectral
interval and integration, using cyclicity for polynomials.
The contribution of the constant part of the derivative vanishes
since the expected trace is fixed. With the remaining factor
\(\log D_s^\delta\), change variables by flipping \(k\) in half
of each term from \eqref{seed:backward}, giving the displayed
formula. The initial entropy is at least \(-\log V\) by convexity
of \(x\log x\) applied to the list of eigenvalues averaged over
the field and the \(V\) indices. At time zero it tends to
\(\log(1/p)\) as \(\delta\downarrow0\), with the continuous
extension at zero. Hence the time integral of the right side of
\eqref{seed:dissipation} is at most \(L_{\mathrm{e}}+o_\delta(1)\).

For positive definite \(D_1,D_2\) and self-adjoint \(F\) we use
\begin{equation}\label{seed:logmean}
 \begin{aligned}
 |\Tr((D_2-D_1)F)|^2
 &\le \Tr\big((D_2-D_1)(\log D_2-\log D_1)\big)\\
 &\qquad{}\times\Tr\big(\tfrac{D_1+D_2}{2}F^2\big).
 \end{aligned}
\end{equation}
Indeed take respective orthonormal eigenbases \(e_i,e'_j\)
with eigenvalues \(a_i,a'_j\). The first trace on the right is
\(\sum_{ij}(a'_j-a_i)(\log a'_j-\log a_i)
|\langle e'_j,e_i\rangle|^2\), in particular nonnegative. In the
trace on the left, before taking the squared modulus, expand
\[
 \Tr((D_2-D_1)F)=\sum_{ij}(a'_j-a_i)
       \langle e_i,e'_j\rangle\langle e'_j,F e_i\rangle .
\]
Cauchy--Schwarz with the nonnegative weights just obtained
leaves their complementary weights
\[
   \frac{a'_j-a_i}{\log a'_j-\log a_i}
          =\int_0^1 a_i^v(a'_j)^{1-v}\dd v\le\tfrac12(a_i+a'_j)
\]
on the squared moduli of those matrix elements, with the quotient
taken by continuity. Summing over the bases gives the second trace.

In the product of the two martingales \(D_s^\delta,\mathcal U_s\)
the first-order terms have zero expectation by compensation.
At a flip of \(k\) the remaining term is
\((\Delta_kD_{s-}^\delta)R_{k,s}\). Since \(\mathcal U_{s_0}=0\)
and deterministic times have zero jump probability,
\[
 \E\Tr(D^\delta(X(0))\mathcal U_0)
  =\frac12\int_{s_0}^0\sum_k
          \E\Tr((\Delta_kD_s^\delta)R_{k,s})\,\dd s.
\]
Apply \eqref{seed:logmean} and Cauchy--Schwarz over times, sites
and samples. In the second trace the average of the two densities
can be replaced in expectation by \(D_s^\delta\) alone, since
\(R_{k,s}^2\) is invariant under the flip. Thus by
\eqref{seed:dissipation},
\begin{align*}
 |\E\Tr(D^\delta(X(0))\mathcal U_0)|
  &\le \sqrt{L_{\mathrm{e}}+o_\delta(1)}
      \left(\int_{s_0}^0\E\Tr\Big(D_s^\delta
                         \sum_k R_{k,s}^2\Big)\dd s\right)^{1/2}.
\end{align*}
For the diagonal term in \eqref{seed:noisebounds} at time \(s\),
stationarity and self-adjointness of the noise give
\[
  \E\sum_i(\mathsf N_t D^\delta_{ii})(\mathsf N_t(B_0)_i)
               =\E\sum_i D^\delta_{ii}(\mathsf N_{t^2} B_0)_i .
\]
Consequently the integral with its factor \(t^2\) is exactly
the penalty paired with \(D^\delta\). Passing to the limit using
the finite field space and integrability of \(\mathcal U_0\) gives
\begin{equation}
 |\E\Tr(D(X(0))\mathcal U_0)|
       \le\sqrt{L_{\mathrm{e}}}\big(d^{-2+8\xi}+x\big)^{1/2},\qquad
                     x=\E\sum_i D_{ii}\Omega_i .                 \label{seed:entropyend}
\end{equation}

By Lemma~\ref{seed:martbound}, Cauchy--Schwarz on the exceptional
paths, and \(\Tr D\le1/p\), we have
\[
 |\E\Tr(D(X(0))\mathcal A_0)|
   \le \sqrt{K_*/d}+p^{-1}(\ct_*V/d)^{1/2}e^{-c_*d^3/2}.
\]
The same estimate holds for the adjoint term. The second summand
is \(o(d^{-1})\) since \(\log(1/p)\le d^{11/10}\) and
\(\log V=o(d^{11/10})\). Thus the cost of choosing the direction
from the terminal field has been included without conditioning
the path on that choice. Using \eqref{seed:decompose},
\eqref{seed:entropyend} and
\(\sqrt{L_{\mathrm{e}}x}-d^2 x\le L_{\mathrm{e}}/(4d^2)\), we obtain
\begin{align*}
 \E\Tr(D(Y-d^2\diag\Omega))
 &\le \ct_* d^{-1/2}+\sqrt{L_{\mathrm{e}}}\,d^{-1+4\xi}
                 +\sqrt{L_{\mathrm{e}}x}-d^2 x+o(d^{-1})\\
 &\le \ct_*d^{-1/2}
       +\sqrt2\,d^{11/20-1+4\xi}+\tfrac12 d^{11/10-2}+o(d^{-1})\\
 &< d^{-41/100},
\end{align*}
since \(11/20-1+4\xi=-.446\) and \(11/10-2=-.9\).
This contradicts the choice of the eigenvector in \(D\).
The same diagonal correction works for all four matrices in
\eqref{seed:phasetail}.
\end{proof}

\subsection{Tests at two heights}\label{sec:tests}

Return to \(\Lambda\) of period \(N\ge d^{A+124}\), with no upper
bound on \(N\). Every test below is defined on the full cube of sign
configurations, including those excluded by subsequent observations.

\paragraph{Scale hierarchy guide.}
With \(A=10^{14}\), \(T_0=d^{-A}\) as in \eqref{marks:grid} and
\(\xi=1/1000\), take
\begin{equation}\label{tests:levels}
 \rho_*=T_0 d^{-120}<\rho_0=T_0d^{-.31}<T_0,\qquad
 \rho=d^{-a_0}\in\{\rho_*,\rho_0\}.
\end{equation}
The smaller height makes the error of replacing a fully known
report by a sign small. At the larger height we can afford
\(T_0/\rho_0=d^{.31}\) in a linear estimate of order \(d^{-2/5}\).
Write
\[
 \Xi^\rho=\sqrt{1-\rho}\,X,\quad
 Q^\rho=\mathcal R_c(\Xi^\rho),\quad
 G^\rho=G(c,\Xi^\rho),\quad
 \mathcal D_0=\{j:\max_k|Q^{\rho_0}_{jk}|>d^{-.499}\}.
\]
Here \(G(c,\Xi^\rho)\) is the first matrix in \eqref{algebra:B}
at the indicated parameters. We omit \(\rho\) from the notation
when it is fixed. For a vector \(u\) of functions of the signs define
\begin{equation}
 \mathfrak b(u)=\sup_X\left(
 \max_i\sum_j|\Delta_j u_i(X)|+\max_j\sum_i|\Delta_j u_i(X)|\right).
 \label{tests:both}
\end{equation}
The supremum over the cube is taken \emph{after} summation.

A vector of nonnegative weights \emph{covers} a family of failures
if the weight at each failed site is at least one. We treat
separately events of exponentially small probability depending
only on the signs in a prescribed neighborhood. As in
Section~\ref{sec:seed}, a nonnegative quantity is negligible if
it is at most \(d^{-D}\) for every fixed \(D>0\) and sufficiently
large \(d\).

\begin{theorem}\label{tests:static}
There exists \(\ct_0>0\) such that for every \(P>0\) and all
sufficiently large \(d\) depending also on \(P\), one can choose
translation-covariant sets \(L_\rho(X)\) satisfying the following
bounds simultaneously at the two heights.
For \(i\in L_\rho\),
\begin{align}
 \max_j |Q^\rho_{ij}|&\le \ct d^{-1/2+\xi},&
 \sum_j |Q^\rho_{ij}|^4&\le \ct d^{-1+\xi},                       \label{tests:root}\\
 (\Im G^\rho)_{N(i),N(i)}
   &\succeq c_1 P_{\{j\in N(i):X_j=-1\}},&&                    \label{tests:star}\\
 \sum_{j\in\mathcal D_0}|Q^{\rho_0}_{ij}|^2
   &\le d^{-20(A+1)}\qquad(\rho=\rho_0).&&                      \label{tests:mixed}
\end{align}
Here \(c_1>0\) is independent of the height and \(b\).
Every \(F\subset L_\rho\), \(|F|\le 2/\rho\), satisfies
\begin{equation}
 \|P_F Q^\rho P_F\|\le \ct d^{\xi/2},\qquad
 \sqrt\rho\,\|Q^\rho P_F\|\le \ct d^{\xi/4}.
 \label{tests:sparse}
\end{equation}
The full retained set satisfies
\begin{equation}
 \|P_{L_\rho}\rho(Q^\rho)^{\circ2} P_{L_\rho}\|\le d^{-2/5}.
 \label{tests:phase}
\end{equation}
The square here is the entrywise complex square.

There are translation-covariant weights \(0\le b_i\le1\)
and events \(E_i\) such that
\begin{align}
 \ind_{\{i\notin L_{\rho_*}\cap L_{\rho_0}\}}
       &\le b_i+\ind_{E_i},&
 \PP(E_i)&\le \exp(-d^{60}),                                   \label{tests:cost}\\
 \max_i \E b_i&\le d^{-P},&
 \mathfrak b(b)&\le d^{\ct_0}.                                   \label{tests:cost2}
\end{align}
Each \(E_i\) is measurable on the signs in the maximum coordinate
ball \(Q_{d^{A+126}}(i)\). For every deterministic \(S\subset\Lambda\),
\begin{equation}
 \E\exp\left(t\sum_{i\in S} b_i\right)
 \le\exp(2t |S| d^{-P})\qquad(0\le t\le d^{-\ct_0}).
 \label{tests:mgf}
\end{equation}
The sets can also be required to pass any fixed number of further
translation-covariant tests admitting translation-covariant
nonnegative covering weights of negligible mean with
\(\mathfrak b\) bounded by a fixed power of \(d\) independent of
\(P\). The new exponent \(\ct_0\) may depend on these fixed powers.
For additional tests without translation covariance, the estimates
remain valid without a covariance assertion for the new sets and
weights.
\end{theorem}

\begin{lemma}\label{tests:selfbound}
Suppose \(u\ge0\), \(\mathfrak b(u)\le d^D\), and
\(\max_i\E u_i\le d^{-P}\). Then \(b_i=\min(1,u_i)^2\) covers
the same failures and satisfies \eqref{tests:cost2} and
\eqref{tests:mgf} with \(\ct_0=2D+3\), for \(D\ge0\).
\end{lemma}
\begin{proof}
For a nonnegative variable \(Z\) write
\(\Ent Z=\E[Z\log Z]-(\E Z)\log(\E Z)\).
We use the following elementary bound on a finite fair cube, for
any real function \(f\) and \(t\ge0\),
\begin{equation}
 \Ent(e^{tf})\le \tfrac12 t^2 \E\left[
 e^{tf}\sum_j(f-f^{[j]})_+^2\right].
 \label{tests:entropy}
\end{equation}
Indeed \(\Ent Z\le\sum_j\E\Ent_j Z\), with the subscript denoting
the two-point entropy conditional on the other signs. This follows
by splitting entropy into conditional entropy and entropy of the
conditional mean, then inducting and using convexity of the
two-point entropy. Its second derivative in direction \(v\) at
positive \(z\) is
\(\E_j(v^2/z)-(\E_jv)^2/\E_jz\ge0\).
On two points the entropy is at most \(\Cov_j(Z,\log Z)\) by
concavity of the logarithm. For \(f\) taking the values \(x\ge y\)
this covariance equals \(t(x-y)(e^{tx}-e^{ty})/4\), which is at
most \(t^2 e^{tx}(x-y)^2/4\). This proves \eqref{tests:entropy}.

Let \(a_i=\min(1,u_i)\). Both the mean and the flip bound for \(b_i\)
follow from \(b_i\le u_i\) and \(|\Delta_j b_i|\le 2|\Delta_j u_i|\).
For \(f=\sum_i w_i a_i^2\), \(0\le w_i\le1\) deterministic, we have
\[
 (f-f^{[j]})_+\le 2\sum_i w_i a_i|\Delta_j a_i|,\qquad
 \sum_j(f-f^{[j]})_+^2\le 4d^{2D} f.
\]
Indeed, on each configuration the matrix
\((|\Delta_j a_i|)_{ij}\) has operator norm at most \(d^D\)
by Schur's test, and \(\sum_i w_i^2a_i^2\le f\). With
\(L=4d^{2D}\), \(\varphi(t)=\log\E e^{tf}\) we get from
\eqref{tests:entropy}
\[
 \left(\frac{\varphi(t)}t\right)'
 =\frac{\Ent(e^{tf})}{t^2\E e^{tf}}
 \le\frac L2\varphi'(t),
 \qquad
 \frac{\varphi(t)}t-\E f\le\frac L2\varphi(t).
\]
For \(0<t\le d^{-2D-3}\) we have \(Lt/2\le2d^{-3}\le1/2\),
so \(\varphi(t)\le2t\E f\). Use \(w_i=\ind_S(i)\).
\end{proof}

\paragraph{Weights for the local and sparse tests.}
In the construction of \(L_\rho\), all bounds denoted by
\(d^{O(1)}\) are independent of the required precision \(P\).
For a nonnegative quantity \(r\) with threshold \(H>0\) use the
cutoff \(\min\{1,(2r/H-1)_+\}\). If \(H^{-1}\) is bounded by a
fixed power of \(d\), then \(\mathfrak b\le d^{O(1)}\) for the
weights associated with the following tests.
\begin{itemize}
\item For entries of \(Q\) with both endpoints in a fixed radius
of the center, \eqref{seed:flip} gives
\[
 \sum_j |Q_{uj}Q_{jv}|\le\|Q\|^2,\qquad
 \sum_i|Q_{i+z,j}Q_{j,i+z'}|\le\|Q\|^2 .
\]
There are only polynomially many pairs of offsets \(z,z'\).
\item For the fourth powers outside \(B_s(i)\) use
\eqref{seed:fourthvariation} summed in either index. That proof
estimated the sum of the absolute variations of all fourth
powers. It works on every period since only the two sums of
squares of the entries in a row and in a column enter the bound.
\item For the lower bound \eqref{tests:star} use
\eqref{seed:starvariation} with the normalized matrix in
Proposition~\ref{seed:star}. In detail, let \(c_{\mathrm n}\) be the
first constant of \eqref{seed:stargram} and choose \(c_1\) in
\eqref{tests:star} less than a quarter of its second constant.
Where \(u_i<1\) for the cutoff in \eqref{seed:starvariation},
\[
 (\Im G)_{N(i),N(i)}\succeq \tfrac12 c_{\mathrm n}D_0^2
   \succeq 2c_1 P_{\{j\in N(i):X_j=-1\}} .
\]
In particular \(u_i\) covers failure of \eqref{tests:star}.
There is also a margin in the complementary directions, since
\(\Im G=G^*hG\succeq c_*\rho\|G^{-1}\|^{-2}I\succeq c_*'\rho^3I\)
by \eqref{seed:physical} and
\(\|G^{-1}\|\lesssim\sqrt d+\rho^{-1}\lesssim\rho^{-1}\).
Averaging the two lower bounds leaves a margin of at least
\(\rho^4\) in \eqref{tests:star} for large \(d\).
\end{itemize}
Sums, maxima and caps at one preserve the polynomial bound for
any polynomial number of such readings. The weights for
\eqref{tests:star} have negligible mean.

For the local tests used in \eqref{tests:root} and
\eqref{tests:sparse} take
\[
 B'=8(A+121)+32,\qquad s=\lceil B'+4\rceil,\qquad
 k>4(A+122)/\xi
\]
with \(k\) a fixed integer. Require the fourth power sum outside
\(B_s(i)\) to be at most \(d^{-B'}\). On \(B_{ks}(i)\) require every
pair at distance \(l>0\) to have entry modulus at most
\(d^{-l/2+\xi/4}\), and each diagonal entry to have modulus at most
\(d^{-1/2+\xi/4}\). Denote this set of roots by \(L_{\mathrm{g}}\).
Theorem~\ref{seed:moments} gives negligible means for the
corresponding weights. First take the loss \(\eta<\xi/8\)
in \eqref{seed:entries} and \eqref{seed:fourth}, then a sufficiently
high fixed moment.
For the tail there is a fixed gap \(s+1-\eta-B'>1\).
The number of local readings is only a fixed power of \(d\).
In fact, for \(i\in L_{\mathrm{g}}\),
\begin{align*}
 \max_j |Q_{ij}|&\le\max\{d^{-1/2+\xi/4},d^{-B'/4}\},\\
 \sum_j|Q_{ij}|^4&\le d^{-2+\xi}
    +\sum_{l=1}^s(2d)^l d^{-2l+\xi}+d^{-B'}
 \le\ct_s d^{-1+\xi}.
\end{align*}

For \(F\subseteq L_{\mathrm{g}}\), \(|F|\le2/\rho\), apply the
weighted Schur argument of Lemma~\ref{seed:local-gram}
with the extra factor \(d^{\xi/4}\) in every entry. For a pair
with \(u\) new and \(r\) lost axes the row sum in that class is
at most
\(\ct_{ks} d^{u-(u-r)/2-(u+r)/2+\xi/4}=\ct_{ks}d^{\xi/4}\).
With \(H=(\ind_{\{|i-j|\le s\}}|Q_{ij}|)_{i,j\in F}\)
the path argument of Lemma~\ref{seed:sparse} now gives
\begin{align*}
 \|P_F QP_F\|
 &\le \|H^k\|_{\HS}^{1/k}+|F|d^{-B'/4}\\
 &\le \ct_{ks}d^{\xi/4}(2d^{a_0})^{1/(2k)}
              +2d^{a_0-B'/4}\le \ct d^{\xi/2},
\end{align*}
since \(a_0\le A+120\) and \(a_0/(2k)<\xi/8\). Apply
\eqref{seed:gramfromblock} for the second inequality in
\eqref{tests:sparse}. These estimates hold simultaneously
for all eligible \(F\).

At \(\rho_0\) let \(u\) be the sum of the weights defining
\(L_{\mathrm{g}}\), capped at one. The first bound above ensures
\(\ind_{\mathcal D_0}\le u\). Thus
\[
 d^{20(A+1)}({\mathsf q} u)_i\ge
 d^{20(A+1)}\sum_{j\in\mathcal D_0}|Q_{ij}|^2
\]
covers failure of \eqref{tests:mixed}. Its two sums of flip
differences are polynomially bounded by \eqref{seed:varyq}, and
its expectation is at most
\(\ct d^{20(A+1)}\rho_0^{-2}\E u_i\), still negligible.

\subsection{Strengthening the probability estimate on a box}

We return temporarily to a torus satisfying \eqref{seed:periodrange}.
The estimate \eqref{seed:phasetail} controls the mean of the
largest eigenvalue after truncation from below at zero. For a
stronger probability bound we first restrict the variational
problem to vectors with small coordinates. Each single flip then
has a small effect on the maximum. The cost of the omitted
coordinates will be bounded using fourth powers.

Let \(Y\) be one of the four signed matrices of
Theorem~\ref{seed:phase-tail} and set
\(Z=Y-d^2\diag(\Omega)\). For all real vectors \(v\), on each
sample,
\begin{equation}
 |v^{\trp}\Delta_j Z\,v|
 \le\sum_i M_{ij}|v_i|^2,\qquad
 M_{ij}\ge0,\qquad \max_i\sum_j M_{ij}+\max_j\sum_i M_{ij}\le d^{\ct_2}
 \label{tests:quadratic}
\end{equation}
with \(\ct_2\) independent of the precision. To verify it put
\(v^{(j)}=Q_{\cdot j}\). By \eqref{seed:flip} the change of
\(Q^{\circ2}\) is
\[
 2\alpha_j\diag(v^{(j)})Q\diag(v^{(j)})
   +\alpha_j^2\big((v^{(j)})^{\circ2}\big)
                   \big((v^{(j)})^{\circ2}\big)^{\trp}.
\]
With either of the bounded endpoint factors on each side, the first
quadratic form is bounded by \(d^\ct\sum_i {\mathsf q}_{ij}|v_i|^2\) using
\(\|Q\|\le \ct/\rho\). For the other use
\((\sum_i |v_i|{\mathsf q}_{ij})^2\le(\sum_i |v_i|^2{\mathsf q}_{ij})(\sum_i {\mathsf q}_{ij})\).
Change the endpoint factors on the old square, using
\[
 |\Delta_j \psi_i|\le \ct(\ind_{\{i=j\}}+\rho^{-1}{\mathsf q}_{ij}).
\]
Consequently the contribution of both endpoint changes is at most
\begin{align*}
 d^{O(1)}\sum_{i,k}(\ind_{\{i=j\}}+{\mathsf q}_{ij}){\mathsf q}_{ik}
                         (|v_i|^2+|v_k|^2)
 \le d^{O(1)}\sum_i(\ind_{\{i=j\}}+{\mathsf q}_{ij}+({\mathsf q}^2)_{ij})|v_i|^2 .
\end{align*}
In particular we may take
\[
 M_{ij}=d^{\ct_3}(I+{\mathsf q}+{\mathsf q}^2)_{ij}+d^2|\Delta_j\Omega_i|
\]
for sufficiently large fixed \(\ct_3\), where \({\mathsf q}^2\) is the matrix
product. The bound in \eqref{tests:quadratic} follows from the row
and column sums of \({\mathsf q}\) and the variation bound on
\(\Omega\) in \eqref{seed:penaltybounds}.

Fix an integer \(k_*>2\ct_2+70\) and write
\[
 F(X)=\max_{\substack{v\in\R^{|\Lambda|},\ \|v\|\le1\\
                      \|v\|_\infty\le d^{-k_*}}}
                         v^{\trp} Z v .
\]
Zero is admissible. A maximizer \(v\) at \(X\) is admissible at
each flipped configuration as well. Thus the same \(v\) satisfies
\[
 (F-F^{[j]})_+
    \le |v^{\trp}(\Delta_j Z)v|\le\sum_i M_{ij}|v_i|^2
          \quad\text{for every }j,
\]
so \eqref{tests:quadratic} gives
\[
 \max_j(F-F^{[j]})_+\le d^{-2k_*+\ct_2},\quad
 \sum_j(F-F^{[j]})_+\le d^{\ct_2},\quad
 \sum_j(F-F^{[j]})_+^2\le d^{-2k_*+2\ct_2}.
\]
By \eqref{seed:mass} the absolute row and
column sums of \({\mathsf C}_{\mathrm{c}}\) are bounded by a constant. Hence
\(0\le F\le\ct\) and \eqref{seed:phasetail} gives
\(\E F\le d^{-.41}+\ct\exp(-d^{11/10})\).
For \(K_0=d^{-2k_*+2\ct_2}\), inequality \eqref{tests:entropy}
and integration of the derivative of \(t^{-1}\log\E e^{tF}\) give
\(\log\E e^{t(F-\E F)}\le t^2 K_0/2\) for \(t>0\).
Using \(t=d^{-.41}/(2K_0)\) and the preceding mean bound gives
\begin{equation}
 \PP\{F>2d^{-.41}\}\le
       \exp(-d^{-.82}/(8K_0))\le \exp(-32d^{60}).
 \label{tests:flat}
\end{equation}
Let the exceptional event of this torus be failure for any of the
four choices in \eqref{tests:flat}.

\paragraph{The large coordinates.}
With \(k_*\) fixed choose an integer \(s_*>8k_*+20\). At each root \(i\)
require the diagonal and entries at distances \(l\le s_*\) to
satisfy the bounds defining \(L_{\mathrm{g}}\) at their respective
distances, and the fourth power sum outside \(B_{s_*}(i)\) to be
at most \(d^{-4k_*-6}\). The ramp proof above applies with this
fixed radius. Add \(4d^3\Omega_i\) to the sum of these weights
and call the vector \(u\). The same \(\Omega\) works for all four
signs. It has negligible mean and polynomially bounded variation
by \eqref{seed:penaltybounds}. Thus \(\E u_i\) is negligible uniformly
in \(i\), and \(\mathfrak b(u)\le d^{O(1)}\).
Set \(J=\{i:u_i<1\}\). For every \(j\in J\) and any \(D\) of size
at most \(2d^{2k_*}\),
\begin{equation}
 \sum_{i\in D}|Q_{ji}|^2\le \ct_{s_*}d^{\xi/2}.
 \label{tests:largeset}
\end{equation}
Each near layer costs at most \((2d)^l d^{-l+\xi/2}\), and the
far part costs at most \(\sqrt{|D|}d^{-2k_*-3}\).
Since the absolute column sums of \({\mathsf C}_{\mathrm{c}}\) are bounded
and the row sums on \(J\times D\) are at most
\(\ct_{s_*}\rho d^{\xi/2}\) by \eqref{tests:largeset}, we get
\[
 \|P_J {\mathsf C}_{\mathrm{c}} P_D\|\le \ct_{s_*}\sqrt\rho\,d^{\xi/4}
\]
by Schur's test. This applies also to the real and imaginary
parts and their transposes.

Suppose the exceptional event of this torus did not occur. For any
real unit \(v\) supported on \(J\), take
\(D=\{i:|v_i|>d^{-k_*}\}\) and \(v'=v-P_Dv\).
Then \(|D|\le d^{2k_*}\). For a signed real or imaginary part of
the uncentered \({\mathsf C}_{\mathrm{c}}\), the cost of replacing \(v\) by \(v'\) in its
quadratic form is at most \(2\ct_{s_*}\sqrt\rho\,d^{\xi/4}\).
For \(v'\) use \(F\le2d^{-.41}\). In returning to the
uncentered matrix the two further costs are
\(\|\E {\mathsf C}_{\mathrm{c}}\|\le d^{-1/2+\xi}\) by
Proposition~\ref{seed:phase-mean} and
\(\max_{i\in J}d^2\Omega_i\le d^{-1}\). Bounding the two signs of
each part and adding the norms gives
\begin{align*}
 \|P_J {\mathsf C}_{\mathrm{c}}P_J\|
 &\le 2(2d^{-.41}+d^{-1/2+\xi}+d^{-1}
                          +2\ct_{s_*}\sqrt\rho\,d^{\xi/4})\\
 &\le\ct d^{-.41}.
\end{align*}
Since \(\psi_i=1+O(d^{-1/2+\xi/4})\) on \(J\), dividing by the two
endpoint factors gives
\begin{equation}
 \|P_J \rho Q^{\circ2} P_J\|\le \ct d^{-.41}.
 \label{tests:smallphase}
\end{equation}
On the exceptional event take \(J=\varnothing\), which also satisfies
\eqref{tests:smallphase}. This convention will only be used locally.

\subsection{Transfer to all sufficiently large periods}

\begin{proof}[Conclusion of the proof of Theorem~\ref{tests:static}]
At either height take
\(s=\lceil d^{a_0+4}\rceil\), \(w=\lceil d^{a_0+3}\rceil\).
For \(N\le2s\), condition \eqref{seed:periodrange} holds on the
given torus, so we use \eqref{tests:smallphase} directly.
For \(N>2s\), take all translates \(S_x\) of the side-\(s\)
coordinate box and enlarge each by a layer of thickness \(w\)
on all sides. We have
\[
 d^{a_0+2}\le s+2w\le 2s< N,\qquad s+2w\le3d^{a_0+4}.
\]
The actual signs in each enlarged box therefore give a fair
product sample on a torus of side \(s+2w\) in the allowed range.
Write \(J_x\) for its retained set intersected with \(S_x\) and
\(u^{(x)}\) for its weights. Define
\[
 \widetilde u_i=d^4 s^{-d}\sum_{x:i\in S_x}u^{(x)}_i ,
 \qquad
 E_i^\rho=\bigcup_{x:i\in S_x}
             \{\text{the enlarged torus at }x\text{ is exceptional}\}.
\]
When \(N\le2s\) take \(\widetilde u_i=u_i\) and use the exceptional
event specified above for \(E_i^\rho\).
Each \(E_i^\rho\) uses only signs at maximum coordinate distance at
most \(2s\le d^{A+126}\). The union over the two heights has probability at most
\(\exp(-d^{60})\), since even \(8s^d\exp(-32d^{60})\) is smaller
than half that bound for sufficiently large \(d\).
Since each root belongs to \(s^d\) inner boxes when \(N>2s\),
\(\max_i\E\widetilde u_i\le d^4\max_{x,i}\E u_i^{(x)}\)
is negligible. At each root the sum of its absolute flip
differences is at most \(d^4\) times the average of the
corresponding local sums.
For a fixed flip at most \((s+2w)^d\) enlarged boxes use it.
Since \(w/s\le 2/d\), the other sum of absolute flips is bounded by
\[
 d^4s^{-d}(s+2w)^d d^{O(1)}
 \le d^{4+O(1)}e^{2dw/s}\le e^4 d^{4+O(1)} .
\]
All these constructions commute with translations.

Retain globally the roots in \(L_{\mathrm{g}}\) with
\(\widetilde u_i<1\) and \(E_i^\rho\) absent, and call this set \(L'\).
For \(N>2s\) and \(i\in L'\) the absence of the local exceptional
events gives
\[
 s^{-d}\sum_x\ind_{\{i\in S_x\setminus J_x\}}
   \le s^{-d}\sum_{x:i\in S_x}u_i^{(x)}
   =d^{-4}\widetilde u_i<d^{-4}.
\]
Let \(Q^{\mathrm{large}},Q^{\mathrm{small}}\) refer to the two matrices
on the original and enlarged periodic boxes, respectively.
For fixed \(x\), on \(S_x\) the absolute row and column sums
of the difference of their complex squares times \(\rho\)
are bounded, by \eqref{seed:coupling} and Cauchy--Schwarz, by
\[
 \rho(\|Q^{\mathrm{large}}\|+\|Q^{\mathrm{small}}\|)
      \ct\sqrt d\,\rho^{-4}e^{-c_2\rho w/\sqrt d}
 \le \ct d^{1/2+4a_0}e^{-c_2 d^{5/2}} .
\]
Thus \eqref{tests:smallphase} holds on \(J_x\) for the large
matrix with a changed constant.

Take \(H=P_{L'}\rho Q^{\circ2}P_{L'}\). Its absolute row and column
sums are bounded by \eqref{seed:mass}. For unit vectors \(f,g\)
supported in \(L'\) we have
\[
 s^{-d}\sum_x\|P_{S_x} f\|^2=1,\qquad
 s^{-d}\sum_x\|P_{S_x\setminus J_x} f\|^2\le d^{-4}
\]
and the same bounds for \(g\). Replacing both projections by
\(P_{J_x}\) and applying Cauchy--Schwarz in \(x\), we obtain
\begin{align*}
 \left|s^{-d}\sum_x\langle P_{S_x}f,H P_{S_x}g\rangle\right|
 &\le s^{-d}\sum_x\left|\langle P_{J_x}f,H P_{J_x}g\rangle\right|
                      +2d^{-2}\|H\|\\
 &\le\ct d^{-.41}+\ct d^{-2}.
\end{align*}
This average multiplies \(H_{ij}\) by the fraction of boxes
containing \(i\) that also contain \(j\). If the coordinate
distances \(r_1,\ldots,r_d\) satisfy \(\sum_l r_l\le w\),
the fraction is
\(\prod_l(1-r_l/s)\ge1-\sum_l r_l/s\ge1-w/s\).
Beyond graph distance \(w\), the column tail in
\eqref{seed:coupling} makes the absolute row and column sums of
the square negligible. Schur's test thus bounds the error in
recovering \(\langle f,Hg\rangle\) by \(\ct w/s+o(d^{-1})\).
It follows that
\[
 \|H\|\le\ct d^{-.41}+\ct d^{-2}+\ct w/s+o(d^{-1})
        \le d^{-2/5}
\]
for large \(d\). For \(N\le2s\) use \eqref{tests:smallphase}.

Define \(L_\rho\) by intersecting \(L'\) with the set passing
the neighbor test \eqref{tests:star} and, at \(\rho_0\), the
additional test \eqref{tests:mixed}. The operator bounds persist
under these principal compressions. The sum of the covering weights
at both heights, with \(\widetilde u\) included, covers all failures
outside \(E_i=E_i^{\rho_0}\cup E_i^{\rho_*}\). Apply
Lemma~\ref{tests:selfbound} to this sum. The exponents in
\eqref{tests:quadratic} were fixed before \(k_*\) and \(s_*\),
and the radii used for the remaining tests are fixed before the
precision. To add a fixed number of other tests, sum all their
covering weights before applying Lemma~\ref{tests:selfbound}, using
one extra power in the estimates on the means. This last operation
needs no covariance assumption.
\end{proof}

\section{Approximate cavities and screening}\label{sec:screen}

Fix \(E\in I\) as in \eqref{seed:window}, \(a\ge b_{\mathrm{ref}}\) and
\(N\ge d^{A+124}\). We use \eqref{marks:grid} with a terminal
index \(m\) so large that \(T_m\le\rho_*\), and set
\begin{equation}\label{screen:clock}
 T=T_0,\qquad b=\frac a{\sqrt{1-T_m}},\qquad
 r=d^{-1/3},\qquad \xi=.001 .
\end{equation}
All dimension thresholds in this section are uniform in \(m,N,a,E\).
The estimates for the product law and the finite iteration use only
\(e_1\le |E|\le e_*\) and \(b\ge b_{\mathrm{ref}}\).
We begin with the product law of \(X\) at either height in
\eqref{tests:levels}. To estimate the effect of subsequent
conditioning, we construct the approximate cavities on the entire
cube of signs and control their variation under single flips.

\subsection{The contribution of the large diagonal}

Fix a constant \(\ct_*>0\). We use the coordinates
\eqref{algebra:coords} and \eqref{algebra:B} on the whole torus at
\(\mu=\Xi=\Xi^\rho\), with \(\|\kappa-c\|_\infty\le\ct_* r\).
Denote \(\mathcal R_\kappa(\Xi)\) by \(R\) and use a superscript
\(0\) on \(p,A\) for evaluation at the reference cavity \(c\). By
\eqref{algebra:compact} and \eqref{algebra:optical},
\begin{equation}\label{tests:scales}
 \begin{gathered}
  |p_i|\gtrsim1,\qquad b|A_i|\asymp |p_i|^2,\qquad
  h_i\asymp \rho |p_i|^2,\\
  \rho\big(\|p\|_\infty+\|A\|_\infty+\|B\|+\|R\|\big)\le\ct .
 \end{gathered}
\end{equation}
In the coordinate \(x_i=(p_i-p_i^0)/A_i^0\),
\eqref{algebra:kreset} gives
\begin{align}
 x_i&=-\frac{b(\kappa_i-c)}{c(c+2b)}
              \frac{c+b(1-\Xi_i)}{\kappa_i+b(1-\Xi_i)},\nonumber\\
 \kappa_i-c&=-\frac{(2c+c^2/b)x_i}
              {1+p_i^0(2c/b+c^2/b^2)x_i}.                         \label{tests:coord}
\end{align}
Both maps in \eqref{tests:coord} have bounded derivatives on
fixed small neighborhoods of their base points, uniformly in
the sign and \(b\). For any fixed \(\ct'>0\) and
\(\|x\|_\infty\le \ct'r\) let
\[
 \mathcal M=p^0-Q,\qquad
 \mathcal M(x)=(I-\rho\mathcal M\diag x)^{-1}\mathcal M,\qquad
 U=I-\rho p^0 x,\qquad D_A=\sqrt A/\sqrt{A^0}.
\]
The last quotient is taken site by site. The diagonal change is
\(-b\rho A^0x\), so the resolvent identity gives
\(B=D_A\mathcal M(x)D_A\). Since
\(\rho\|\mathcal M\|\le\ct\) by \eqref{tests:scales}, we have
\(\|\mathcal M(x)\|\le \ct/\rho\). Moreover
\[
 D_A^2=I+(2\Xi-2\rho p^0)x-\rho A^0x^2,\qquad
 \|D_A-I\|+\|U-I\|\le\ct r
\]
by \eqref{algebra:Dx} and continuity of the square roots at \(x=0\).
Writing \(\delta=xU^{-1}\) and \(S=D_A U^{-1}\), we obtain
\begin{align}
 \mathcal M(x)&=p^0 U^{-1}
             -U^{-1}Q(I+\rho\delta Q)^{-1}U^{-1},\nonumber\\
 R&=\delta+S Q(I+\rho\delta Q)^{-1}S
   =\delta+S\big(Q+\rho Q Y Q\big)S,\qquad \|Y\|\le \ct r.             \label{tests:cavity}
\end{align}
For the first line multiply by \(I-\rho\mathcal M x=U+\rho Qx\)
on the left, using
\((U+\rho Qx)U^{-1}Q=Q(I+\rho\delta Q)\).
For the second use \(Y=-(I+\rho\delta Q)^{-1}\delta\) and
\[
 pU-D_A^2p^0
    =\big(A^0-2\Xi p^0+\rho(p^0)^2\big)x=x .
\]
In particular no unscaled bound on \(p^0\) is needed.

We shall need the same row bounds when \(x\) depends on all
the signs. For any fixed constant \(\ct'\), let \(i\) satisfy
\(|Q_{ii}|\le \ct'd^{-.48}\). By \eqref{seed:mass},
\(\sqrt\rho\,\|Q_{i,:}\|\le\ct\), and by symmetry
\[
 \rho |(QYQ)_{ii}|\le\ct r,\qquad
 \rho\sqrt\rho\,\|(QYQ)_{i,:}\|
   \le\sqrt\rho\,\|Q_{i,:}\|\|Y\|\rho\|Q\|\le\ct r .
\]
Since \(\|S-I\|\le\ct r\), \eqref{tests:cavity} yields
\begin{equation}
 |R_{ii}|\le \ct r,\qquad \sqrt\rho\,\|R_{i,:}\|\le \ct,\qquad
 \sqrt\rho\,\|(R-Q)_{i,:}\|\le \ct r .
 \label{tests:row}
\end{equation}
The off-diagonal rows of \(B\) and \(\mathcal M\) are the
negatives of those of \(R\) and \(Q\), respectively.
For \(F\subseteq L_\rho\) with \(|F|\le2/\rho\),
\eqref{tests:sparse} gives
\begin{equation}\label{screen:goodblock}
 \begin{aligned}
 \sqrt\rho\,\|RP_F\|
 &\le\ct\sqrt\rho\,r+
       \ct(1+\rho\|Q\|\|Y\|)\sqrt\rho\,\|QP_F\|
      \le\ct d^{\xi/4},\\
 \|P_FRP_F\|
 &\le\ct r+\ct\|P_FQP_F\|+\ct\rho\|QP_F\|^2\|Y\|
      \le\ct d^{\xi/2}.
 \end{aligned}
\end{equation}
These bounds are simultaneous in the cavity and the set \(F\)
for a given reference field.

Recall the larger set \(L_{\mathrm{g}}\) from the proof of
Theorem~\ref{tests:static}, defined by the entry thresholds on
\(B_{ks}(i)\) and the fourth-power threshold outside \(B_s(i)\).
The estimates \eqref{tests:root} and \eqref{tests:sparse} hold on
\(L_{\mathrm{g}}\), with \(\PP(i\notin L_{\mathrm{g}})\) negligible
at each prescribed site.

\begin{lemma}\label{tests:fourth}
For any translation-covariant function \(X\mapsto\kappa(X)\) with
\(\|\kappa-c\|_\infty\le \ct_*r\), any fixed \(p\ge1\) and any \(i\),
\begin{equation}
 \left\|\sum_j |(\mathcal R_\kappa(\Xi))_{ij}|^4\right\|_{L^p}
                 \le \ct_p d^{-.95}.
 \label{tests:fourthrow}
\end{equation}
For \(i,j\in L_{\mathrm{g}}\) one also has the deterministic estimate
\(|(\mathcal R_\kappa(\Xi))_{ij}|\le \ct r\), for all such cavities.
\end{lemma}
\begin{proof}
For \(i\in L_{\mathrm{g}}\), \eqref{tests:row} applies. Let
\(v=e_i^{\trp}\rho QYQ\). Then
\[
 \|v\|\le \ct r/\sqrt\rho,\qquad
 \|vP_F\|\le \ct r d^{\xi/4}\qquad
    (F\subset L_{\mathrm{g}},\ |F|\le 2/\rho).
\]
Choose \(F\) to contain the \(\lceil1/\rho\rceil\) largest
moduli in \(L_{\mathrm{g}}\), or all sites if fewer. We have
\begin{align*}
 \sum_{j\in F}|v_j|^4&\le\|vP_F\|^4\le\ct r^4d^\xi,\\
 \sum_{j\in L_{\mathrm{g}}\setminus F}|v_j|^4
 &\le\rho\|vP_F\|^2\|v\|^2\le\ct r^4d^{\xi/2}.
\end{align*}
The diagonal \(\delta\) contributes at most \(\ct r^4\). Hence
\eqref{tests:cavity} and \eqref{tests:root} give
\[
 \sum_{j\in L_{\mathrm{g}}} |R_{ij}|^4
          \le \ct(d^{-1+\xi}+r^4d^\xi).
\]
For the individual entries use
\(\rho|(QYQ)_{ij}|\le\rho\|Q_{i,:}\|\|Y\|\|Q_{:,j}\|
\le\ct r\) when \(i,j\in L_{\mathrm{g}}\).

For the omitted endpoints use translation covariance to write
\[
 \E\sum_{j\notin L_{\mathrm{g}}}|R_{ij}|^2
  =\E\left[\ind_{\{i\notin L_{\mathrm{g}}\}}\|R_{\cdot i}\|^2\right]
  \le \ct\rho^{-2}\PP(i\notin L_{\mathrm{g}}).
\]
This identity follows by summing in \(i\), interchanging the sums,
and dividing by volume. The bad-root probability is negligible and
\(\|R\|\le\ct/\rho\) deterministically. Thus for \(p\ge1\)
\[
 \E\Big(\sum_{j\notin L_{\mathrm{g}}} |R_{ij}|^4\Big)^p
 \le (\ct/\rho)^{4p-2}
               \E\sum_{j\notin L_{\mathrm{g}}}|R_{ij}|^2
 \le (\ct/\rho)^{4p}\PP(i\notin L_{\mathrm{g}}).
\]
The same last bound applies to the whole row on \(i\notin L_{\mathrm{g}}\).
These costs are negligible for each fixed moment. Since
\(d^{-1+\xi}+r^4d^\xi=o(d^{-.95})\), this proves
\eqref{tests:fourthrow}.
\end{proof}

\subsection{A finite iteration on the cube of signs}

Let \(\chi_i\) be the piecewise linear function of \(|Q_{ii}|\)
which equals one up to \(d^{-.48}\) and zero from \(2d^{-.48}\)
onwards, with linear interpolation in between. Both the cutoff
and the set \(I_+=\{i:\chi_i>0\}\) are fixed by the reference field.
For a vector \(x\), let \(x^{(i)}\) agree with \(x\) off \(i\)
and vanish at \(i\). We iterate the maps
\begin{align}
 p_i^0-q_i(x)&=\mathcal M(x^{(i)})_{ii}
      =\frac{\mathcal M(x)_{ii}}{1+\rho x_i\mathcal M(x)_{ii}},
 &d_i&=2\Xi_i-\rho p_i^0,                                      \label{tests:q}\\
 \mathcal T_i(x)&=-\frac{q_i(x)}{1+d_iq_i(x)}
                         \quad(i\in I_+),&
 x^{n+1}_i&=\chi_i\Pi_r\mathcal T_i(x^n),\qquad x^0=0 .              \label{tests:iteration}
\end{align}
Here \(\Pi_r\) is the metric projection onto the closed complex disk
of radius \(r\). At \(\chi_i=0\) the output is defined to be zero.
The vectors \(x^n\) and the corresponding physical cavities
\(f^n\) given by \eqref{tests:coord} are translation-covariant
functions of \(X\).

\begin{proposition}\label{tests:picard}
For every \(D>0\) there is an iteration count \(\ell=\ell(D)\),
independent of \(d\), such that for each prescribed site \(i\)
\begin{align}
 \PP\{\chi_i<1\ \text{or } |x_i^\ell|>r/2\
               \text{or } |x_i^{\ell+1}-x_i^\ell|>d^{-700}\}
                   &\le d^{-D},                                    \label{tests:iterate}\\
 \PP\{|(\mathcal R_{f^\ell}(\Xi))_{ii}|>\ct d^{-700}\}
                   &\le d^{-D}.                                    \label{tests:residual}
\end{align}
For every fixed \(n\), \(\|f^n-c\|_\infty\le \ct r\) on the entire
cube and \(\mathfrak b(f^n)\le \ct_n d^{\ct_4}\) with \(\ct_4\) independent
of \(n,D\). For every fixed \(p\ge2\),
\begin{equation}
 \left\|\left(\sum_j|\Delta_j f_i^n|^2\right)^{1/2}\right\|_{L^p}
 +\left\|\left(\sum_k|\Delta_i f_k^n|^2\right)^{1/2}\right\|_{L^p}
              \le \ct_{n,p}d^2.                                     \label{tests:columns}
\end{equation}
\end{proposition}

\begin{proof}
The rank-one identity for changing \(x_i\) gives \eqref{tests:q}.
For \(\|x\|_\infty\le \ct'r\), the denominator in \eqref{tests:q}
differs from one by \(O(r)\). With site \(i\) removed from \(x\),
the resolvent identity yields
\[
 q_i(x)=Q_{ii}-\rho\, e_i^{\trp}\mathcal M x^{(i)}
            (I-\rho\mathcal M x^{(i)})^{-1}\mathcal M e_i.
\]
The matrix \(x^{(i)}(I-\rho\mathcal M x^{(i)})^{-1}\) vanishes in
row and column \(i\) and has norm at most \(\ct r\). Hence
\[
 |q_i(x)|\le 2d^{-.48}+\ct r\rho\,\|Q_{i,:}\|^2\le \ct''r
 \qquad(i\in I_+)
\]
by \eqref{seed:mass}. Since \(d_i\) is bounded by
\eqref{tests:scales}, \(\mathcal T_i\) is defined throughout this
neighborhood for \(i\in I_+\).

For \(j\ne i\), differentiating \(\mathcal M(x^{(i)})\) gives
\(\partial_j q_i=-\rho \mathcal M(x^{(i)})_{ij}^2\). Restoring
site \(i\) gives
\begin{equation}
 \partial_j\mathcal T_i(x)
  =\rho\left(\frac{1-\rho x_i(p_i^0-q_i(x))}
                       {1+d_iq_i(x)}\right)^2\mathcal M(x)_{ij}^2,
 \qquad \partial_i\mathcal T_i(x)=0 .
 \label{tests:derivative}
\end{equation}
The ratio is \(1+O(r)\) on \(I_+\). By \eqref{tests:row} and
\(\mathcal M(x)=D_A^{-1} B D_A^{-1}\), the off-diagonal row of
\(\mathcal M(x)-\mathcal M\), multiplied by \(\sqrt\rho\), has
norm at most \(\ct r\) for \(i\in I_+\), with the corresponding
column estimate by symmetry. In particular, denoting the
off-diagonal parts of \(\mathcal M,\mathcal M(x)\) by \(L,L'\),
respectively, we have
\[
 \rho\sum_j|(L'_{ij})^2-L_{ij}^2|
 \le \rho\|(L'-L)_{i,:}\|(\|L'_{i,:}\|+\|L_{i,:}\|)
 \le\ct r\qquad(i\in I_+).
\]
For \(P_0=\rho\,\off(Q^{\circ2})\), restricted to \(I_+\) on both
sides, Cauchy--Schwarz in \eqref{tests:derivative} gives
\begin{equation}
 \begin{aligned}
 \|D\mathcal T-P_0\|_{1\to1}+
      \|D\mathcal T-P_0\|_{\infty\to\infty}&\le \ct r,\\
 \|D\mathcal T\|_{1\to1}+\|D\mathcal T\|_{\infty\to\infty}
      &\le \ct .
 \end{aligned}                                                     \label{tests:derivativeerr}
\end{equation}
Here the derivative is restricted in the same way. For the column
estimate the factor depending on the output site in
\eqref{tests:derivative} has uniform error \(O(r)\).

For \(p\ge2\), any matrix \(H\) with absolute row and column
sums at most \(\ct\) satisfies
\[
 \sum_i|(Hz)_i|^p\le\ct^{p-1}\sum_{i,j}|H_{ij}||z_j|^p
                    \le\ct^p\sum_j|z_j|^p .
\]
We apply this inequality to the restricted derivative, extended
by zero. Integrating from \(0\) to \(x^n\), using
\(|\mathcal T_i(0)|\le\ct |Q_{ii}|\) on \(I_+\) and the
nonexpansiveness of \(\Pi_r\), gives
\[
 \|x^{n+1}\|_{\ell^p}
 \le \ct\|(Q_{ii})_{i\in\Lambda}\|_{\ell^p}+\ct\|x^n\|_{\ell^p}.
\]
Taking \(L^p\) norms and dividing by \(V_{\vol}^{1/p}\),
we obtain by translation covariance and \eqref{seed:entries}
\begin{equation}
 \|x_i^{n+1}\|_{L^p}\le \ct d^{-.49}+\ct\|x_i^n\|_{L^p},
 \qquad \|x_i^n\|_{L^p}\le\ct_{n,p}d^{-.49}.
 \label{tests:momentx}
\end{equation}

For the increments \(v^n=x^{n+1}-x^n\) take
\(J_+=I_+\cap L_\rho\). Given \(D_{\mathrm v}>0\), take the
precision \(P>D_{\mathrm v}+1\) in Theorem~\ref{tests:static}
so that \eqref{tests:cost}--\eqref{tests:cost2} give
\(\E|I_+\setminus J_+|/|\Lambda|\le d^{-D_{\mathrm v}}\).
This restriction is used only in estimating the increments.
By \eqref{tests:phase}, the deletion of the diagonal on \(I_+\)
and \eqref{tests:derivativeerr},
\[
 \|P_{J_+}D\mathcal T(x)P_{J_+}\|
 \le d^{-2/5}+4\rho d^{-.96}+\ct r\le \ct' r .
\]
Let \(H\) be the average of \(D\mathcal T\), restricted to \(I_+\),
on the segment joining \(x^n\) to \(x^{n+1}\).
The input \(P_{I_+\setminus J_+}v^n\) has norm at most
\(2r\sqrt{|I_+\setminus J_+|}\), and the full restricted norm
\(\|H\|\) is bounded by \eqref{tests:derivativeerr}. Applying
the disk projection coordinatewise to the two outputs gives
\begin{align*}
 \|P_{J_+}v^{n+1}\|&\le\|P_{J_+}Hv^n\|\\
 &\le \ct r\|v^n\|+2r\|H\|\sqrt{|I_+\setminus J_+|},\\
 \|v^{n+1}\|&\le \ct r\|v^n\|+\ct r\sqrt{|I_+\setminus J_+|},
\end{align*}
since the remaining outputs have modulus at most \(2r\) and
vanish off \(I_+\).
The vectors \(v^n\) are translation covariant independently of
the sets used in this estimate. Squaring and dividing the expectation
by \(V_{\vol}\) yields
\[
 \E|v_i^{n+1}|^2
 \le\ct r^2\E|v_i^n|^2+\ct r^2d^{-D_{\mathrm v}}.
\]
Choose \(D_{\mathrm v}>D+1410\), then an integer \(\ell>2(D+1410)\).
Since \(\ct r^2\le d^{-1/2}\) for large \(d\) and
\(\|v^0\|_\infty\le r\), Markov's inequality gives
\[
 \PP(|v_i^\ell|>d^{-700})\le
 d^{1400}\big(d^{-\ell/2}r^2+2d^{-D_{\mathrm v}-1/2}\big)=o(d^{-D}).
\]
By \eqref{seed:entries} and \eqref{tests:momentx}, the other
two failure probabilities in \eqref{tests:iterate} sum to at most
\(\ct_{\ell,p}(d^{-.01p}+d^{-(.49-1/3)p})=o(d^{-D})\)
for \(p>100(D+2)\).

Outside the event in \eqref{tests:iterate} we have
\(|x_i^{\ell+1}|\le r/2+d^{-700}<r\) and \(\chi_i=1\),
so \(x_i^{\ell+1}=\mathcal T_i(x^\ell)\). For \(x=x^\ell\),
the exact formula at \(i\in I_+\) is
\[
 p_i-B_{ii}
  =\frac{(1+d_i q_i(x))(x_i-\mathcal T_i(x))}
             {1-\rho x_i(p_i^0-q_i(x))}.
\]
Indeed, writing \(q_i=q_i(x)\),
\begin{align*}
 (1-\rho x_i(p_i^0-q_i))(p_i-B_{ii})
 &=p_i-((D_A^2)_{ii}+\rho x_i p_i)(p_i^0-q_i)\\
 &=p_i^0+(1+d_i p_i^0)x_i-(1+d_ix_i)(p_i^0-q_i)\\
 &=q_i+(1+d_iq_i)x_i .
\end{align*}
The coefficient multiplying \(x_i-\mathcal T_i(x)\) is
\(1+O(r)\) on \(I_+\). This proves \eqref{tests:residual}.

\paragraph{Changes under a flip.}
Set \(H^n_{ij}=|\Delta_j x_i^n|\), abbreviate
\(R=\mathcal R_{f^n}(\Xi)\), and let
\(M_{ik}=\rho\ind_{\{i\ne k\}}|R_{ik}|^2\). We prove, on every
sample,
\begin{equation}
 \begin{aligned}
 H^{n+1}_{ij}
 &\le \ct d(1+d^{\ct_5}\ind_{\{j\notin I_+\}})
       \big(\ind_{\{i=j\}}+|Q_{ij}|^2+|R_{ij}|^2\big)\\
 &\quad + \ct\ind_{\{i\in I_+\}}\sum_k M_{ik}H^n_{kj}.
 \end{aligned}                                                     \label{tests:fliprec}
\end{equation}
Both \(\ct\) and the exponent \(\ct_5\) here are independent of \(n\).
The change of cutoff contributes at most \(r|\Delta_j \chi_i|\),
which bounds the entire difference when either cutoff vanishes.
By \eqref{seed:flip},
\[
 r|\Delta_j \chi_i|\le r d^{.48}|\alpha_j||Q_{ij}|^2,\qquad
 |\alpha_j|\le\ct(1+\rho^{-1}\ind_{\{j\notin I_+\}}).
\]
The power \(r d^{.48}=d^{.48-1/3}\) is less than \(d\).
When \(i=j\) we can also bound the change directly by \(2r\).

Assume \(i\ne j\) and both cutoffs at \(i\) are positive. First
keep the physical cavity fixed and flip the sign at \(j\).
By \eqref{algebra:single},
\[
 R'=R+\alpha R_{\cdot j}R_{j\cdot},\qquad
 \alpha=\frac{-2\Xi_j}{1+2\Xi_j R_{jj}} .
\]
For \(j\in I_+\), \eqref{tests:row} gives \(|\alpha|\le\ct\).
In general the identity
\((1+2\Xi_jR_{jj})^{-1}=1-2\Xi_jR'_{jj}\)
and \eqref{tests:scales} on the flipped field give
\(|\alpha|\le\ct/\rho\).
In the coordinates \eqref{tests:coord} for the new signs, the
cavity is given by a vector \(\widetilde x\) which agrees with
\(x^n\) off \(j\), with \(|\widetilde x_j|\le \ct r\). At \(i\),
\(p_i,p_i^0,(D_A)_{ii}\) and \(x_i\) are unchanged. The change of
the diagonal of \(\mathcal M(x)\) at \(i\) is therefore at most
\(\ct|\alpha||R_{ij}|^2\), using \(B=D_A\mathcal M(x)D_A\).
Both denominators in \eqref{tests:q}--\eqref{tests:iteration}
are bounded away from zero on the two sides. The difference of
\(m/(1+\rho x_i m)\) at two arguments is their difference divided
by the product of the denominators, and the same assertion up to
sign holds for \(-q/(1+d_i q)\). Thus this part of the change in
\(\mathcal T_i\) is at most \(\ct|\alpha||R_{ij}|^2\).

Next, under the new signs, move \(\widetilde x\) to \(x^n(X^{[j]})\).
Since \(\mathcal T_i\) is independent of \(x_i\) by \eqref{tests:q},
we may leave \(x_i\) unchanged. The resulting increment
\(D\), written as a diagonal matrix, satisfies
\[
 |D_{kk}|\le H^n_{kj}+\ct r\ind_{\{k=j\}},\qquad \|D\|\le \ct r .
\]
Let \(M'\) be \(\mathcal M(\widetilde x)\) for the new signs.
Its change is
\(\rho M'D(I-\rho M'D)^{-1}M'\).
Writing \(D=|D|^{1/2}U_D |D|^{1/2}\), \(\|U_D\|\le1\), the
middle product equals
\[
 D(I-\rho M'D)^{-1}
 = |D|^{1/2}U_D
   (I-\rho |D|^{1/2}M'|D|^{1/2}U_D)^{-1}|D|^{1/2}.
\]
The inverse is bounded by a constant since
\(\rho\|M'\|\|D\|\le \ct r\). Hence the diagonal change at \(i\) is
bounded by \(\ct\rho\sum_{k\ne i}|M'_{ik}|^2 |D_{kk}|\), which
also bounds the change in \(\mathcal T_i\) up to a constant.
For \(k\ne i\), \(|M'_{ik}|\le \ct|R'_{ik}|\). Since
\(|R'_{ik}|^2\le2|R_{ik}|^2+2|\alpha|^2|R_{ij}|^2|R_{jk}|^2\)
and \(H^n_{kj}\le2r\), it follows that
\begin{align*}
 \rho\sum_{k\ne i}|M'_{ik}|^2|D_{kk}|
 &\le\ct\sum_k M_{ik}H^n_{kj}
      +\ct\rho r |R_{ij}|^2\big(1+|\alpha|^2\|R_{j,:}\|^2\big).
\end{align*}
For \(j\in I_+\) the second term is bounded by
\(\ct r |R_{ij}|^2\), by \eqref{tests:row}. In general its bound is
\(\ct r\rho^{-3}|R_{ij}|^2\) by \eqref{tests:scales}. Since
\(\rho^{-1}\le d^{A+120}\), nonexpansiveness of \(\Pi_r\) gives
\eqref{tests:fliprec} with \(\ct_5=4(A+121)\).

\paragraph{Uniformity in the number of iterations.}
Write \(b_n=\mathfrak b(x^n)\). The first line of
\eqref{tests:fliprec} has both absolute sums bounded by a fixed
power, because \(\|Q\|+\|R\|\le \ct/\rho\). On \(I_+\times I_+\),
the row and column sums of \(M\) are at most a constant by
\eqref{tests:row} and symmetry. Thus the cost of this part in
the second line is at most \(\ct b_n\). To handle the other columns,
observe that for \(k\notin I_+\),
\[
           H^n_{kj}\le r|\Delta_j \chi_k|
\]
for all \(n\), including \(n=0\). Indeed the unflipped output at
that site vanishes at every iteration. Also
\(\mathfrak b(\chi)\le d^\ct\) by \eqref{seed:flip}, and the full
matrix \(M\) has both sums bounded by \(\ct/\rho\).
If \(\|L\|_{\mathrm{s}}\) denotes the maximum of the absolute row
and column sums, then
\begin{align*}
 \|P_{I_+}M H^n\|_{\mathrm{s}}
 &\le\|P_{I_+}M P_{I_+}\|_{\mathrm{s}}\|H^n\|_{\mathrm{s}}
       +\|M\|_{\mathrm{s}}\|P_{I_+^c}H^n\|_{\mathrm{s}}\\
 &\le\ct b_n+\ct\rho^{-1}r\mathfrak b(\chi).
\end{align*}
Taking the supremum in \eqref{tests:both} gives
\(b_{n+1}\le\ct b_n+d^{\ct_6}\) for a fixed \(\ct_6\).
Since \(b_0=0\),
\[
 b_n\le(1+\ct+\cdots+\ct^{n-1})d^{\ct_6}.
\]
In particular the exponent is independent of \(n\).

It remains to estimate the row and column Euclidean norms of \(H^n\)
under the product law. Consider first the matrix
\[
 U_{ij}=\ct d\big(\ind_{\{i=j\}}+|Q_{ij}|^2+|R_{ij}|^2\big).
\]
The \(L^p\) norms of its row and column Euclidean norms are
at most \(\ct_p d\) by Lemma~\ref{tests:fourth} applied also at \(\kappa=c\).
Two exceptional matrices in \eqref{tests:fliprec} are
\[
 d^{\ct_5} U P_{I_+^c},\qquad P_{I_+} M P_{I_+^c} H^n .
\]
Each has every row and column sum bounded by \(\ct_n d^\ct\)
deterministically, and the sum of all its entries is at most
\(\ct_n d^\ct |I_+^c|\). For the product, sum first over the two
outer indices at fixed intermediate index. By translation the
expectation of any row or column sum is at most
\(\ct_n d^\ct\PP(i\notin I_+)\). Hence for the sum \(S\) of any row or column in either matrix,
\[
 \E S^p\le\|S\|_\infty^{p-1}\E S
 \le(\ct_n d^\ct)^p\PP(i\notin I_+).
\]
This is negligible at each fixed \(n,p\) by \eqref{seed:entries},
so the Euclidean norms are negligible in \(L^p\) as well.

For the remaining product put \(M_+=P_{I_+}MP_{I_+}\).
Each column norm of \(M_+ H^n\) is at most a constant times the
corresponding column norm of \(H^n\), by Schur's inequality. For
row norms write \(L_i^n=\|H^n_{i,:}\|\). The triangle inequality
and row Jensen give
\[
 \|(M_+H^n)_{i,:}\|^p
       \le \ct^{p-1}\sum_k (M_+)_{ik}(L_k^n)^p .
\]
Summing in \(i\) and taking expectations gives
\[
 \E\|(M_+H^n)_{i,:}\|^p
 \le\frac{\ct^{p-1}}{V_{\vol}}\,
     \E\sum_k(L_k^n)^p\sum_u(M_+)_{uk}
 \le\ct^p\E(L_i^n)^p
\]
by translation covariance at both ends. Starting at \(H^0=0\),
\eqref{tests:fliprec} gives \eqref{tests:columns} for \(x^n\)
with \(\ct_{n,p}d\) on the right. For the change from \(x^n\)
to \(f^n\), \eqref{tests:coord} gives
\[
 |\Delta_j f_i^n|\le\ct H^n_{ij}+\ct r\ind_{\{i=j\}} .
\]
It also gives \(\|f^n-c\|_\infty\le\ct r\) on the whole cube.
This proves both bounds on the differences of \(f^n\). In
particular the exponent \(\ct_4\) can be fixed before choosing
\(\ell\). After that choice \(\ct_\ell\) can be absorbed in a
single additional power of \(d\) by increasing the dimension
threshold. No simultaneous success of all the events used in
the tests was assumed.
\end{proof}

\subsection{Smoothing the approximate solution}\label{screen:smooth}

We specialize to \(\rho=\rho_*\), \(\Xi=\Xi^{\rho_*}\) and
choose \(f=f^\ell\) as in Proposition~\ref{tests:picard}. Although
\(\ell\) depends on the precision \(D\), we have
\(\mathfrak b(f^\ell)\le\ct_\ell d^{\ct_4}\le d^{\ct_4+1}\)
for all sufficiently large \(d\) depending on \(D\). To pass to
conditional laws, we need to control the sum of squared differences
at every configuration.

Use the operator \(\mathsf N_s\) defined after
\eqref{seed:variation}. Equivalently,
\(\mathsf N_s f(X)=\E_Y f(XY)\), where the signs \(Y_j\)
are independent with mean \(s\), and the product is coordinatewise.
For a scalar function set \(D(f)^2=\sum_j|\Delta_j f|^2\).

\begin{lemma}\label{screen:noise}
For any complex function on the finite fair cube, even integer
\(p\ge2\), and \(0<v<1\),
\[
    \|\mathsf N_{e^{-2v}}f-f\|_{L^p}
       \le \ct_p\sqrt v\,\big(1+\|D(f)\|_{L^{2p}}^2\big).
\]
\end{lemma}
\begin{proof}
It suffices to consider a real function.  Let \(Z_t\) be the stationary
chain which reverses each sign at rate one.  It is reversible for the
uniform law, its semigroup is \(\mathsf N_{e^{-2t}}\), and its
generator is \(\mathcal L f=\sum_j\Delta_j f\).
Split the oriented edge differences at \(\sqrt v\), retaining
\[
           u_j(x)=\Delta_j f(x)\ind_{\{|\Delta_j f(x)|\le\sqrt v\}}.
\]
Both parts are antisymmetric under reversal of the edge.
The discarded part has integrated sum with \(L^p\) norm at most
\[
         v\,\|v^{-1/2}D(f)^2\|_{L^p},
\]
by stationarity.  On the forward path the process
\[
     M_t=\sum_{\text{jump times }s\le t} u_{j(s)}(Z_{s-})
           -\int_0^t\sum_j u_j(Z_s)\,\dd s
\]
is a martingale, where \(j(s)\) is the reversed site.  This follows
from the rate-one clocks and conditioning on the present state.
On the time-reversed path over \([0,v]\) the same formula defines
a martingale with the same law.  The two terminal jump sums cancel
term by term.  Hence the integral of the retained sum is minus
one half the sum of the two terminal martingale values.

For \(m_p=\sup_{t\le v}\|M_t\|_{L^p}\), expanding the \(p\)th power
at the jumps and integrating the compensating continuous part gives
\[
 m_p^p\le \ct_p\sum_{h=2}^p v^{h/2}m_p^{p-h}
                           \|D(f)^2\|_{L^{p/h}} .
\]
Indeed the linear term cancels the compensator. For \(h\ge2\)
we use \(\sum_j |u_j|^h\le v^{(h-2)/2}D(f)^2\), so that H\"older's
inequality gives
\[
 \int_0^v\E\Big[|M_{s-}|^{p-h}\sum_j|u_j(Z_{s-})|^h\Big]\dd s
 \le v^{h/2}m_p^{p-h}\|D(f)^2\|_{L^{p/h}} .
\]
If \(m_p>0\), some summand is at least a fixed multiple of
\(m_p^p\), whence
\(m_p\le \ct_p\sqrt v\,\|D(f)\|_{L^{2p/h}}^{2/h}
\le \ct_p\sqrt v(1+\|D(f)\|_{L^p}^2)\).
All these computations are integrable since the state space is finite
and the number of jumps has all moments.
Finally the conditional mean given \(Z_0\) of
\(\int_0^v\mathcal L f(Z_s)\,\dd s\) equals
\((\mathsf N_{e^{-2v}}f-f)(Z_0)\).
Conditional Jensen and the two estimates prove the result.
\end{proof}

Choose
\begin{equation}\label{screen:smoothing}
       v=d^{-2000},\qquad s=e^{-2v},\qquad
       \Theta_i=\mathsf N_s f_i .
\end{equation}
The cavity \(\Theta\) is translation covariant with
\(\|\Theta-c\|_\infty\le \ct r\).  At fixed \(X\), reversing \(X_j\)
is equivalent in the noise average to changing the mean of \(Y_j\)
from \(s\) to \(-s\).  The likelihood ratio minus one is
\(-2s(Y_j-s)/(1-s^2)\).  The normalized centered signs are
orthonormal, so Bessel's inequality applied to \(f_i(XY)-c\)
gives the deterministic bound
\begin{equation}\label{screen:bessel}
 \sum_j|\Delta_j\Theta_i|^2
 \le \frac{4s^2}{1-s^2}\E_Y|f_i(XY)-c|^2
 \le\ct d^{2000}.
\end{equation}
With \(v\) as in \eqref{screen:smoothing}, \eqref{tests:columns}
and Lemma~\ref{screen:noise} give, under the product law and
for fixed \(p\ge2\),
\begin{equation}\label{screen:smerr}
 \begin{aligned}
 \|\Theta_i-f_i\|_{L^p}
 &\le \ct_{\ell,p}d^{-1000}(1+d^4)\le\ct'_{\ell,p}d^{-996},\\
 \left\|\left(\sum_k|\Delta_i\Theta_k|^2\right)^{1/2}\right\|_{L^p}
 &\le\ct_{\ell,p}d^2.
 \end{aligned}
\end{equation}
For the second inequality the differences commute with
\(\mathsf N_s\). Apply Jensen's inequality and use stationarity
of the fair law. For other moment orders use the next even integer.

\begin{proposition}\label{screen:smoothprop}
Let \(R_*=\mathcal R_\Theta(\Xi^{\rho_*})\). For each prescribed
precision \(P\) in Theorem~\ref{tests:static} one can choose the
precision \(D\) of \(f\) and intersect both \(L_{\rho_*}\) and
\(L_{\rho_0}\) with a common additional set so that every
remaining root satisfies
\begin{equation}\label{screen:smtests}
 |(R_*)_{ii}|\le d^{-600},\qquad
 \sum_j |(R_*)_{ij}|^4\le d^{-3/4},\qquad
 \sum_k |\Delta_i\Theta_k|^2\le d^{10}.
\end{equation}
The covering estimates \eqref{tests:cost}--\eqref{tests:mgf}
hold with a possibly larger exponent \(\ct_0\) independent of
\(P,D,\ell\).
\end{proposition}
\begin{proof}
With each threshold halved, the last two failures have
arbitrarily small polynomial probability by Lemma~\ref{tests:fourth}
and \eqref{screen:smerr}, taking high enough fixed moments.
For the first, put \(L=\mathcal R_f(\Xi)\),
\(I_{\mathrm{g}}=\{i:|Q^{\rho_*}_{ii}|\le 2d^{-.48}\}\).
At \(i\in I_{\mathrm{g}}\) the formula \eqref{algebra:rreset} gives
\begin{equation}\label{screen:diagsmooth}
  |(R_*-L)_{ii}|\le \ct|\Theta_i-f_i|
          +\ct\rho\sum_{k\ne i}|L_{ik}|^2|\Theta_k-f_k|.
\end{equation}
To see this, take \(x\) for the change from \(f\) to \(\Theta\),
so \(|x_k|\le \ct|\Theta_k-f_k|\).  In the correction to the
middle kernel in \eqref{algebra:rreset} set \(Z=\rho xU^{-1}\).
In terms of the diagonal \(Z=|Z|^{1/2}V_Z|Z|^{1/2}\) with
\(\|V_Z\|\le1\), the middle difference is
\[
 L(I+ZL)^{-1}-L
 =-L|Z|^{1/2}V_Z
  \big(I+|Z|^{1/2}L|Z|^{1/2}V_Z\big)^{-1}|Z|^{1/2}L.
\]
Since \(\|Z\|\|L\|\le\ct r\) the inverse has norm at most two,
and \(|Z_{kk}|\le\ct\rho|\Theta_k-f_k|\). This gives the sum in
\eqref{screen:diagsmooth}, with the diagonal term absorbed by
the first summand using \eqref{tests:row}. The endpoint factors
differ from one at site \(i\) by at most \(\ct|\Theta_i-f_i|\).

On \(I_{\mathrm{g}}\times I_{\mathrm{g}}\) the matrix with entries
\(\rho|L_{ik}|^2\) has bounded row and column sums.  Jensen with
the row sums, followed by summation using the column sums, gives
a bounded operator on every \(\ell^p\), \(1\le p<\infty\).
Apply this inequality to \(|\Theta-f|\), take expectation and
divide by the volume.  By translation covariance this computes
the \(p\)th moment at any one root.  For the other columns,
\[
 \E\sum_{k\notin I_{\mathrm{g}}}|L_{ik}|^2
    =\E\big[\ind_{\{i\notin I_{\mathrm{g}}\}}\|L_{:,i}\|_2^2\big]
    \le \ct\rho^{-2}\PP(i\notin I_{\mathrm{g}}).
\]
For every fixed \(p\), the deterministic bound
\(\sum_k |L_{ik}|^2\le\ct/\rho^2\) and the negligible probability
of \(i\notin I_{\mathrm{g}}\) by \eqref{seed:entries} make the
contribution of these columns negligible in \(L^p\). Thus
\[
 \big\|\ind_{\{i\in I_{\mathrm{g}}\}}(R_*-L)_{ii}\big\|_{L^p}
     \le\ct_{\ell,p}d^{-996}.
\]
Choose \(D>P+3\) in \eqref{tests:residual} and \(396p>P+3\).
Since \(\ct d^{-700}\le d^{-600}/4\), Markov's inequality gives
the needed estimate for threshold \(d^{-600}/2\). The same
argument allows any additional fixed precision in these choices.

We next verify deterministic bounds on the differences of
the three quantities in \eqref{screen:smtests}.
In this proof \(d^{\ct_1}\) denotes bounds with exponent independent
of \(P\) and of the iteration count after absorbing fixed multipliers.
Set
\[
             h_{kj}^{\,0}=\mathsf N_s|\Delta_j f_k|.
\]
This nonnegative matrix has absolute row and column sums at most
\(d^{\ct_1}\), and \(|\Delta_j\Theta_k|\le h_{kj}^{\,0}\).
Changing one input sign changes the noise law by a likelihood
ratio bounded by \(\ct/v\).  Thus
\[
 |\Delta_j\Delta_i\Theta_k|
        \le (\ct/v)\min(h_{ki}^{\,0},h_{kj}^{\,0}).
\]
Consequently, with \(\widehat H=(h_{ki}^0)\),
\[
 \left|\Delta_j\sum_k|\Delta_i\Theta_k|^2\right|
 \le \ct v^{-2}\sum_k h_{ki}^{\,0}h_{kj}^{\,0}
 =\ct v^{-2}\big(\widehat H^{\trp}\widehat H\big)_{ij}.
\]
The first inequality uses \(|\Delta_i\Theta_k|\le h_{ki}^0\)
and \(\min(a,b)^2\le ab\). Both absolute sums are at most
\(\ct d^{4000+2\ct_1}\).

For the two resolvent tests abbreviate \(R=R_*\) in this proof.
We first record
\begin{equation}\label{screen:diffR}
 \begin{split}
  \|\Delta_j R\|_{\mathfrak S_1}&\le d^{\ct_1},\\
  \sum_j\big(|(\Delta_j R)_{ii}|+
                         \|(\Delta_j R)_{i,:}\|_2^2\big)&\le d^{\ct_1},
 \end{split}
\end{equation}
where \(\mathfrak S_1\) is the trace norm.
Flip the report first, holding \(\Theta\) fixed.  Write
\[
  R'=R+\alpha_j R_{\cdot j}R_{j\cdot},\qquad
  \alpha_j=\frac{-2\Xi_j}{1+2\Xi_j R_{jj}}.
\]
The reciprocal denominator is \(1-2\Xi_jR'_{jj}\), so
\(|\alpha_j|\le \ct/\rho\).  The rank-one formula and \(\|R\|\le \ct/\rho\)
give
\begin{align*}
 \|R'-R\|_{\mathfrak S_1}
 &\le|\alpha_j|\,\|R_{\cdot j}\|_2^2\le\ct\rho^{-3},\\
 \sum_j \big(|(R'-R)_{ii}|+\|(R'-R)_{i,:}\|_2^2\big)
 &\le\ct(\rho^{-1}+\rho^{-4})\sum_j|R_{ij}|^2\le\ct\rho^{-6}.
\end{align*}
Here \(R'\) uses the flipped report at \(j\).
Now change the cavity at the flipped report.
In \eqref{algebra:rreset}, \(|x_k|\le \ct h_{kj}^{\,0}\) and
\(\|x\|_\infty\le \ct r\).  Write \(H_j=\diag(h_{kj}^{\,0})_k\).
The correction to the middle kernel has the form
\(\rho R'H_j^{1/2}Y_jH_j^{1/2}R'\) with \(\|Y_j\|\le \ct\),
by the same factorization as in \eqref{screen:diagsmooth}.
Each diagonal multiplier at an endpoint differs from one by
at most \(\ct h_{kj}^{\,0}\) at site \(k\).
The trace norm is therefore bounded by a fixed power times
\(\sum_k h_{kj}^{\,0}\), using the two Hilbert--Schmidt factors
in the middle correction.  The absolute diagonal change and the
squared row norm of the change at \(i\) are bounded by a fixed
power times
\[
        h_{ij}^{\,0}+\sum_k|R'_{ik}|^2 h_{kj}^{\,0}.
\]
Indeed,
\(\|R'H_j^{1/2}\|_{\HS}^2\le\|R'\|^2\sum_k h_{kj}^0\).
For the second bound, the two terms where the right endpoint
or the middle product changes use
\(\|e_i^{\trp}R'H_j^{1/2}\|^2=\sum_k|R'_{ik}|^2h_{kj}^0\).
Since \(h_{kj}^0\) is bounded and \(|\alpha_j|\lesssim\rho^{-1}\),
\begin{align*}
 \sum_{j,k}|R'_{ik}|^2h_{kj}^0
 &\le 2\sum_k|R_{ik}|^2\sum_j h_{kj}^0
       +\ct\rho^{-2}\sum_j |R_{ij}|^2\sum_k |R_{jk}|^2h_{kj}^0\\
 &\le d^{O(1)} .
\end{align*}
This proves \eqref{screen:diffR}, increasing \(\ct_1\) if needed.
The absolute values of the diagonal changes also sum over \(i\),
since their sum is at most the trace norm.

For the fourth powers, at fixed \(j\) the matrix
\((|R_{ik}|^3+|R^{[j]}_{ik}|^3)_{ik}\) has row and column sums
bounded by fixed powers.  Choose phases in this matrix to pair
with the entrywise differences in \(\Delta_j R\).  The resulting
matrix has operator norm bounded by the same Schur estimate.
Trace duality and \eqref{screen:diffR} bound the sum of absolute
differences of the fourth-power sums over \(i\).
For fixed \(i\), terms of degree at least two in \(\Delta_j R\)
are covered by \eqref{screen:diffR} and the deterministic norm.
It remains to bound
\[
                 \sum_{j,k}|R_{ik}|^3 |\Delta_j R_{ik}|.
\]
For the first change, use
\(\sum_j |R_{ij}R_{jk}|\le \ct/\rho^2\).
For the second, the endpoint changes are bounded entrywise by
\(d^{\ct_1}(h_{ij}^{\,0}+h_{kj}^{\,0})\).
The middle correction is bounded entrywise by
\[
 d^{\ct_1}\left(\sum_l|R'_{il}|^2h_{lj}^{\,0}\right)^{1/2}
         \left(\sum_l|R'_{kl}|^2h_{lj}^{\,0}\right)^{1/2}.
\]
The sum over \(j\) is bounded uniformly in \(i,k\) by
Cauchy--Schwarz and the same replacement of \(R'\) by \(R\)
as in \eqref{screen:diffR}.  Finally
\(\sum_k|R_{ik}|^3\le \|R\|^3\).
This bounds both sums in \eqref{tests:both} for the fourth-power test.

Use linear cutoffs from half the displayed thresholds in
\eqref{screen:smtests} to the full thresholds, clipped to
\([0,1]\). Their slopes cost at most \(2d^{600}\). Add their
sum to the covering weights before applying
Lemma~\ref{tests:selfbound}. The bounds on the differences use
only fixed powers of \(d\). The half-threshold probabilities
give the required precision for the means.
\end{proof}

\subsection{The information used in screening}\label{screen:laws}

Use the probability space of Section~\ref{sec:marks}. In particular
the original signs \(\sigma\) are observed first. The estimates
on \(X\) just proved use its unconditional law \eqref{marks:true}.
We keep one choice of \(\ell,\Theta\) and the tests throughout.
Let \(L_{\mathrm{good}}\) be the intersection of the two sets in
Theorem~\ref{tests:static} with the additional set in
Proposition~\ref{screen:smoothprop}. Write \(b_i,E_i\) for its
cover as in \eqref{tests:cost}--\eqref{tests:mgf}. The functions
and events may depend on \(E\). Determining whether a given site
belongs to \(L_{\mathrm{good}}(X)\) would generally require hidden
information.

Let \(\pi\) denote conditional probability or expectation given
the history. During screening only full site reads and pair tests
as in Lemma~\ref{marks:graph} are made. The additional edges must
satisfy \eqref{marks:table} throughout. Let \(U_{\mathrm{rd}}\) consist
of all sites read in full and put \(J=\Lambda\setminus U_{\mathrm{rd}}\).
If a mark is observed, every unread neighbor in \(B_{40}\) or
along an additional edge is read in the same operation. Such
neighbors are forced empty. A positive pair answer is taken
together with the two full reads and the resulting forced reads.
The other geometric conflicts delete only a final segment of
possible times at an unread site. We keep the deletions in the
conditional law and record for freezing any affected site still
unread when screening ends. By \eqref{marks:deletion}, the
conditional probabilities of a mark in an individual full read
and of a positive pair answer are at most \(z_0\le\ct T\) and
\(z_0^2\le\ct T^2\), respectively, just before each operation.

For both heights \(\rho\), denote the report of
\eqref{marks:initialreport} by \(\mu_i^\rho\). In particular,
\begin{equation}\label{screen:reports}
 \mu^\rho_i=\sigma_i \mathfrak v_0\sqrt{1-\rho}/\mathfrak v_m,\quad
 T\le1-(\mu^\rho_i)^2
 =T+(1-T)\frac{\rho-T_m}{1-T_m}\le T+\rho\qquad(i\in J).
\end{equation}
Indeed \((1-z_0)/(1+z_0)=\mathfrak v_0/\mathfrak v_m\), so a single system of
labels works at both heights. On \(U_{\mathrm{rd}}\) we have
\(\mu_i^\rho=\Xi_i^\rho\). By \eqref{screen:reports} the difference from the
physical starting report satisfies
\[
 |\sigma_i \mathfrak v_0-\mu_i^{\rho_*}|
 =\frac{\mathfrak v_0(\rho_*-T_m)}{\mathfrak v_m(\mathfrak v_m+\sqrt{1-\rho_*})}
 \le\ct\rho_*\qquad(i\in J).
\]

Use the conditional mean and variance
\(\bar\mu_i^\rho,V_i^\rho\) of \(\Xi_i^\rho\) given also
all the other marks. For either height \eqref{marks:init}
gives
\begin{equation}\label{screen:mom}
 V_i^\rho\le \ct T,\qquad
 |\bar\mu_i^\rho-\mu_i^\rho|\le \ct T,\qquad
 \pi|\bar\mu_i^\rho-\mu_i^\rho|\le \ct T^{7/4}.
\end{equation}
We call \(\pi\{i\notin L_{\mathrm{good}}\}\) the risk at \(i\).
For numerical tests we impose the condition
\begin{equation}\label{screen:risk}
 N_0=200(A+121),\qquad \epsilon_{\mathrm{risk}}=d^{-N_0},\qquad
                 \pi\{i\notin L_{\mathrm{good}}\}\le\epsilon_{\mathrm{risk}}
                                      \quad(i\in J).
\end{equation}
At any screening history define
\begin{equation}\label{screen:average}
 \begin{aligned}
 \kappa^*&=\pi\Theta,& Q_*&=\mathcal R_{\kappa^*}(\mu^{\rho_*}),\\
 R_*&=\mathcal R_\Theta(\Xi^{\rho_*}),&
 W^{\mathrm{pre}}&=-\off (Q_*)_{JJ}.
 \end{aligned}
\end{equation}
Here \(R_*\) remains a function of the true signs. The
conditional law determines the other three quantities in
\eqref{screen:average}, since finite sums over completions can
be evaluated from the residual graph.

\paragraph{Conditional variance.}
At the present history let \(D=(D_{ji})\) be the symmetric
matrix in \eqref{marks:influence} with \(n=0\) on the unread
sites. It bounds the influence of changing the mark at \(i\)
on the conditional law at \(j\). For boundary conditions
differing at several sites, sum these bounds. Indeed every
time whose availability changes is affected by at least one
such site. Deleting or adding a time in a single-site list
changes the distribution by at most its weight, so there is
no need to interpolate through feasible global configurations.
We have
\begin{equation}\label{screen:dob}
 \max_i\sum_j D_{ij}=\max_j\sum_i D_{ij}
          \le\ct(d^{400}T+T^{1-\beta})\le\ct T^{7/8}.
\end{equation}

For \(j\in J\) let \(P_j\) be conditional averaging at \(j\) given
all the other sites and let \(\Var_j(g)=P_j|g|^2-|P_j g|^2\).
The rate-one heat bath at each unread site has joint generator
\(\mathcal G=\sum_{j\in J}(P_j-I)\), self-adjoint in \(L^2(\pi)\).
The chain is irreducible since one may first empty every site and
then insert the specified marks. If \(J=\varnothing\) the
configuration space consists of one point.

\begin{lemma}\label{screen:poincare}
For any function \(g\) on this space,
\[
          \Var_\pi(g)\le 2\sum_j\pi\Var_j(g).
\]
In particular at \emph{every} site, including \(U_{\mathrm{rd}}\),
\begin{equation}\label{screen:variance}
          \pi|\Theta_i-\kappa_i^*|^2\le \ct Td^{2000}.
\end{equation}
\end{lemma}
\begin{proof}
The one-point case is immediate. For a real function on a
nontrivial configuration space, let its oscillation be the largest absolute
difference between states differing at only one site.  At a pair
attaining this difference for \(e^{t\mathcal G}g\), say at site
\(i\), the \(i\) update erases the difference.  Couple every other
update maximally.  A common outcome gives a difference at most the
current oscillation.  In case of disagreement it is at most three
times the oscillation, by emptying the updated site, changing \(i\),
and restoring the other outcome. Writing \(\alpha(t)\) for the
oscillation and \(D^+\) for the upper right derivative, we obtain
at any maximizing pair
\[
 D^+\alpha(t)\le
 \Big(-1+2\sup_i\sum_jD_{ji}\Big)\alpha(t)\le-\alpha(t)/2
\]
by \eqref{screen:dob}, since the maximum is over finitely
many differences. Applied to a real nonconstant eigenfunction,
this inequality gives a spectral gap of at least \(1/2\).
The spectral theorem, also for complex \(g\), now yields
\[
 \tfrac12\Var_\pi(g)\le-\pi[\bar g\mathcal Gg]
                       =\sum_j\pi\Var_j(g).
\]
For a function of the true signs, \(\Var_j(g)=p(1-p)|\Delta_jg|^2\),
where \(p\le z_0\) is the conditional probability of a mark at
\(j\) given the other sites. This formula includes the case of a
forced empty site. Thus \eqref{screen:bessel} gives
\(\Var_\pi(\Theta_i)\le 2z_0\pi\sum_{j\in J}|\Delta_j\Theta_i|^2
\le\ct T d^{2000}\), even if \(i\notin J\).
\end{proof}

\paragraph{Exponential tilts of the posterior law.}

Let \(\mathcal I\) be any set of positions, with no requirement
that their marks remain unread.  At the current history put
\[
    H=\frac{\exp(\lambda_0\sum_{i\in\mathcal I} b_i)}
               {\pi\exp(\lambda_0\sum_{i\in\mathcal I} b_i)} .
\]
Here \(b_i\) is the covering weight in \eqref{tests:cost}.
The parameter \(\lambda_0\) is unrelated to the disorder.

\begin{lemma}\label{screen:tilt}
For \(0\le\lambda_0 d^{\ct_0}\le1/4\) and any position \(z\),
\[
               |\pi(H b_z)-\pi b_z|\le \ct\lambda_0 d^{2\ct_0}.
\]
\end{lemma}
\begin{proof}
The assertion is trivial on a one-point space. Otherwise, for a
positive function \(h\) let \(L(h)\) be the oscillation of
\(\log h\) over single-site changes.  We claim
\[
        L(e^{t\mathcal G}h)\le e^{-t/2}L(h)
                                   \quad\text{if }L(h)\le1/4.
\]
Write \(u=e^{t\mathcal G}h\) and choose a pair
\(\omega,\omega'\) differing at \(i\) with
\(u(\omega)=e^\alpha u(\omega')\), \(\alpha=L(u)\).
The \(i\) update has the same mean in both states, at least
\(e^{-\alpha}u(\omega')\).  Its contribution to the derivative of
the log difference is at most
\(-(1-e^{-\alpha})e^{-\alpha}\).
Under a maximal coupling at \(j\ne i\), on agreement the ratio of
the two updated values is at most \(e^\alpha\).  Thus the contribution
on this event is nonpositive.  On disagreement both ratios of an
updated value to its own old value belong to
\([e^{-\alpha},e^\alpha]\).  Hence the upper right derivative is at
most
\[
    -(1-e^{-\alpha})e^{-\alpha}
        +(e^\alpha-e^{-\alpha})\sum_{j\ne i}D_{ji}
                  \le-\alpha/2\qquad(0\le\alpha\le1/4).
\]
For the last step use
\((1-e^{-\alpha})e^{-\alpha}\ge\alpha e^{-2\alpha}\)
and \(e^\alpha-e^{-\alpha}\le2e^{1/4}\alpha\) together with
\eqref{screen:dob}. The upper derivative is strictly negative
at \(1/4\), so the estimate persists for all \(t\ge0\).

Changing a mark at one site leaves every other true sign unchanged,
so \(L(H)\le\lambda_0 d^{\ct_0}\) by the column bound in
\eqref{tests:cost2}. By irreducibility on the finite state space,
\(e^{t\mathcal G}H\to\pi H=1\). Hence
\[
     \pi[b_z(H-1)]=-\int_0^\infty
                       \pi[b_z\mathcal G e^{t\mathcal G}H]\,\dd t .
\]
For \(u_t=e^{t\mathcal G}H\) and a single resampling at \(j\),
write \(b'_z,u'_t\) for the resulting values. Reversibility and
the oscillation estimate give
\begin{align*}
 -\pi[b_z\mathcal G u_t]
 &=\frac12\sum_j\pi\big[(b'_z-b_z)(u'_t-u_t)\big],\\
 |\pi[b_z\mathcal G u_t]|
 &\le \ct\lambda_0 d^{\ct_0}e^{-t/2}
       \pi\Big[u_t\sum_j|\Delta_j b_z|\Big]
 \le\ct\lambda_0 d^{2\ct_0}e^{-t/2}.
\end{align*}
The expectation in the first line includes the resampling.
We used \(\pi u_t=1\) and took the row sum at the original
configuration. Integration proves the lemma.
\end{proof}

\paragraph{Influence of distant observations.}
Let the deterministic sites \(x_1,\ldots,x_k\) have pairwise
graph distances greater than \(T^{-4}/2\). For each \(l\) consider
a set \(S_l\subset Q_{2d^{A+126}}(x_l)\) and a \([0,1]\)-valued
function \(Z_l\) of the true signs in \(S_l\). At any history,
let \(\mathscr F_{-l}\) denote the information supplied by the marks
on all the other sets \(S_{l'}\). Then for every feasible value
of those marks,
\begin{equation}\label{screen:boundary}
    \big|\pi(Z_l\mid\mathscr F_{-l})-\pi Z_l\big|
                                      \le \epsilon_{\mathrm{risk}}/4 .
\end{equation}
The functions and sets may be chosen on the basis of the
history, which we now fix.

Compare two feasible boundary conditions on the other sets.
Couple the interior heat baths by updating the
same site with a maximal coupling.  The finite coupled chain has
a stationary distribution whose marginals are the two desired
conditional laws by irreducibility.  For the disagreement
probabilities \(p_i\) in this coupling, stationarity at one site
and \eqref{screen:dob} give \(p_i\le\sum_j D_{ij}p_j\) in the
interior, with \(p_i\le1\) on the boundary (and \(p_i=0\) at
sites already read). Iteration bounds \(p_i\) by the sum of
products of \(D\) along paths to the boundary, since the
remainder after \(n\) steps is at most \(2^{-n}\).
By the tail estimate after \eqref{marks:influence}, the row
sum for steps longer than \(2T^{-3}\) in the maximum coordinate
metric is at most
\[
 \ct(1+4T^{-3})^{-d(1-\beta)/\beta}
 \le \ct T^{3d(1-\beta)/\beta}\le T^{18d}.
\]
The total weight of paths with such a step is at most
\(\sum_{u,v\ge0}2^{-u-v}T^{18d}=4T^{18d}\),
splitting at the first long step. All other paths reaching
the boundary from \(S_l\) require at least \(c/(dT)\) steps. Indeed each
step has graph length at most \(2dT^{-3}\) and
\(4d^{A+127}\ll T^{-4}/2\). Since
\(|S_l|\le d^{(A+127)d}\), the probability of any disagreement
on \(S_l\) is at most
\[
 d^{(A+127)d}\big(4T^{18d}+2^{1-c/(dT)}\big)
 \le 4d^{-(17A-127)d}
     +2^{1-c/(dT)}d^{(A+127)d}\le\epsilon_{\mathrm{risk}}/4.
\]
Averaging the second boundary condition proves
\eqref{screen:boundary}. It follows in particular that any tilt
by a nonnegative function of the other supports with positive
mean changes \(\pi Z_l\) by at most \(\epsilon_{\mathrm{risk}}/4\).

\subsection{The matrix at a conditional mean cavity}
\label{screen:conditional}

For reports \(\nu\in(-1,1)^\Lambda\) and
\(L=\mathcal R_\kappa(\nu)\) in the fixed compact range of
cavities, all sites enter the Ward sum. Thus the calculation
in Lemma~\ref{algebra:ward} gives
\begin{equation}\label{screen:opt}
 \begin{aligned}
 \|\sqrt t L\sqrt t\|&\le\ct,\\
 \sum_jt_j\varrho_j|L_{ij}|^2
 &=\varrho_i-|A_i|\Im(L_{ii}/A_i)+2t_i\varrho_i\Re(\overline p_i L_{ii})
 =\varrho_i+O(|L_{ii}|).
 \end{aligned}
\end{equation}
We retain the defect on the right until the diagonal has been
estimated.

\begin{proposition}\label{screen:pre}
At any screening history satisfying \eqref{screen:risk}, the matrices
in \eqref{screen:average} satisfy
\begin{equation}\label{screen:preest}
 \begin{gathered}
  \|\kappa^*-c\|_\infty\le \ct r,\quad
  \max_{i,j\in J}|(Q_*)_{ij}-\pi[(R_*)_{ij}]|
        +\max_{i\in J}|(Q_*)_{ii}|\le d^{-300},\\
  \|(Q_*)_{JJ}\|_{\max}\le \ct r,\qquad
  \sup_{i\in J}\sum_{j\in J}|(Q_*)_{ij}|^4\le \ct d^{-3/4},\\
  \sqrt T\sup_{i\in J}\|(Q_*)_{i,J}\|_2+T\|(Q_*)_{JJ}\|\le \ct .
 \end{gathered}
\end{equation}
At the second height \(\rho_0\) the same history satisfies
\eqref{screen:mom}. At each \(i\in J\) the conditional
probability of failure of any of the tests defining
\(L_{\rho_0}\), including \eqref{tests:mixed}, is at most
\(\epsilon_{\mathrm{risk}}\).
\end{proposition}
\begin{proof}
In this proof write \(\rho=\rho_*,\ \Xi=\Xi^{\rho_*}\),
\(\mu=\mu^{\rho_*}\), \(Q=Q_*\).
Averaging \(\Theta-c\) gives the cavity bound.
Since \(t_j\ge\rho\) throughout the torus, \eqref{screen:opt}
gives, with \(\mathfrak m_i=\sqrt{1+|Q_{ii}|}\),
\begin{equation}\label{screen:qbound}
 \|Q\|\le \ct/\rho,\qquad
    \sqrt\rho\,\|Q_{i,:}\|_2\le \ct \mathfrak m_i .
\end{equation}
We keep the factor \(\mathfrak m_i\) until we estimate \(Q_{ii}\).

\paragraph{Changing coordinates at the true report.}
Keep \(\kappa^*\) fixed, including when a true sign is reversed.
Use \eqref{algebra:rreset} for the change from \(\kappa^*\) to
\(\Theta\), with report \(\Xi\) on both sides.  Put
\begin{equation}\label{screen:coords}
 \begin{aligned}
 p(\Theta,\Xi)&=p(\kappa^*,\Xi)+A(\kappa^*,\Xi)x,&
 U&=I-\rho\diag(p(\kappa^*,\Xi)x),\\
 \delta&=U^{-1}x,&
 S&=\diag\left(\frac{\sqrt{A(\Theta,\Xi)}}{\sqrt{A(\kappa^*,\Xi)}}\right)\,U^{-1},\\
 L&=\mathcal R_{\kappa^*}(\Xi),&
 C_X&=L(I+\rho\diag(\delta)L)^{-1}.
 \end{aligned}
\end{equation}
Thus \(R_*=\diag(\delta)+S C_X S\).
For \(z\in J\) let \(C_X^{[z]}\) denote the same matrix evaluated
at \(X^{[z]}\). Throughout this flip the history and
\(\kappa^*\) remain fixed. The functions \(\Theta,x,\delta,S\)
are reevaluated even at configurations of conditional probability
zero. By \eqref{algebra:mobius} and the
inverse difference identity,
\begin{align}
  C_X&=Q+Q(\Xi-\mu-\rho\delta)C_X,
                       \label{screen:resexp}\\
  C_X^{[z]}-C_X
   &=C_X^{[z]}\big((\Delta_z\Xi_z)e_ze_z^{\trp}
                                -\rho\diag(\Delta_z\delta)\big)C_X.
                       \label{screen:flipC}
\end{align}
Indeed, multiplying \(L=Q+Q(\Xi-\mu)L\) on the right by
\((I+\rho\delta L)^{-1}=I-\rho\delta C_X\) gives
\eqref{screen:resexp}. For
\(L'=\mathcal R_{\kappa^*}(\Xi^{[z]})\), multiply
\(L'-L=L'(\Xi^{[z]}-\Xi)L\) on the left by
\((I+\rho L'\delta^{[z]})^{-1}\) and on the right by
\((I+\rho\delta L)^{-1}\). The left side becomes
\[
 C_X^{[z]}(I-\rho\delta C_X)-
 (I-\rho C_X^{[z]}\delta^{[z]})C_X,
\]
giving \eqref{screen:flipC}. Transposition interchanges the two
outer factors. Neither identity requires \(L\) or \(Q\) to be
invertible.

At \(\Theta=\kappa^*\) one has \(\delta=0,\ S=I\).
By \eqref{algebra:kreset} and \eqref{algebra:Dx}, the cavity
derivatives are uniformly bounded, since \(\rho p\) is bounded.
Using the uniform \(O(r)\) errors for a flip at the site itself
yields
\begin{equation}\label{screen:delta}
 \begin{aligned}
 |\delta_l|+|S_{ll}-1|&\le \ct|\Theta_l-\kappa_l^*|,&
 |\Delta_z\delta_l|&\le \ct(\ind_{\{l=z\}}+|\Delta_z\Theta_l|),\\
 \max_l\pi(|\delta_l|^2+|S_{ll}-1|^2)&\le \ct T d^{2000},&
 \sup_l\sum_z|\Delta_z\delta_l|^2&\le \ct d^{2000}.
 \end{aligned}
\end{equation}
The second line uses \eqref{screen:variance} and
\eqref{screen:bessel}, respectively.  It includes completed
coordinates.  We also have \(\|\delta\|_\infty\le \ct r\),
\(\|\Delta_z\delta\|_\infty\le \ct r\), and
\(\|C_X\|+\|C_X^{[z]}\|\le \ct/\rho\) for every configuration.

\paragraph{The reversed site.}
When \(z\in J\cap L_{\mathrm{good}}\), \eqref{screen:smtests},
\eqref{tests:row} and \eqref{screen:coords} give
\[
 \begin{gathered}
  |(C_X)_{zz}|\le \ct(d^{-600}+|\delta_z|),\qquad
  \sup_l |(C_X)_{zl}|\le \ct,\\
  \|\Delta_z\delta\|_2\le \ct d^5,\qquad
  \sqrt\rho\,\|(C_X)_{z,:}\|_2\le \ct.
 \end{gathered}
\]
To bound the same row of \(C_X^{[z]}\), take the transposed form
of \eqref{screen:flipC}.  The term multiplying that row by
\((\Delta_z\Xi_z)(C_X)_{zz}\) can be absorbed because its coefficient
is \(O(r)\).  The other new term has norm at most
\(\rho\|(C_X)_{z,:}\|_2\|\Delta_z\delta\|_\infty\|C_X^{[z]}\|\).
Thus \(\sqrt\rho\,\|(C_X^{[z]})_{z,:}\|_2\le \ct\).
Using the diagonal of \eqref{screen:flipC} now gives
\begin{align*}
 |(C_X^{[z]})_{zz}|
 &\le \ct|(C_X)_{zz}|+
   \ct\rho\|(C_X^{[z]})_{z,:}\|_2
        \sup_l |(C_X)_{lz}|\,\|\Delta_z\delta\|_2\\
 &\le \ct(d^{-600}+|\delta_z|+\sqrt\rho\,d^5).
\end{align*}
No test has been imposed at \(X^{[z]}\). On
\(z\notin L_{\mathrm{good}}\) we use the deterministic bound
\(\ct/\rho\) for either matrix. By \eqref{screen:risk} and
\eqref{screen:delta},
\begin{align*}
 \pi |(C_X^{[z]})_{zz}|^2
 &\le\ct\big(d^{-1200}+T d^{2000}+\rho d^{10}
                                      +\epsilon_{\mathrm{risk}}\rho^{-2}\big),\\
 \pi\big(\|(C_X)_{z,:}\|^2+\|(C_X^{[z]})_{z,:}\|^2\big)
 &\le\ct(\rho^{-1}+\epsilon_{\mathrm{risk}}\rho^{-2}).
\end{align*}
Since \(\epsilon_{\mathrm{risk}}\rho^{-2}=d^{-200(A+121)+2(A+120)}\),
for all \(z\in J\) this gives
\begin{equation}\label{screen:reverse}
 \pi |(C_X^{[z]})_{zz}|^2\le \ct d^{-1200},\qquad
 \pi\big(\|(C_X)_{z,:}\|_2^2+\|(C_X^{[z]})_{z,:}\|_2^2\big)
                                            \le \ct/\rho .
\end{equation}

\paragraph{Covariance at one site.}
Write \(\bar\mu_z=\bar\mu_z^\rho,\ V_z=V_z^\rho\) as in
\eqref{screen:mom}.  At fixed other marks, any function \(g\) of
the sign word takes at most two values.  Direct subtraction gives
\[
  \pi[(\Xi_z-\mu_z)g]
     =\pi\left[(\bar\mu_z-\mu_z)g+
                 V_z\frac{g^{[z]}-g}{\Delta_z\Xi_z}\right].
\]
The quotient is the same on either sign and is multiplied by zero
when one sign is forced.  Applying \eqref{screen:flipC} yields
\begin{equation}\label{screen:cov}
 \begin{split}
 \pi[(\Xi_z-\mu_z)(C_X)_{zj}]
   =\pi\bigg[&
   \big(\bar\mu_z-\mu_z+V_z(C_X^{[z]})_{zz}\big)(C_X)_{zj}\\
   &-\frac{V_z\rho}{\Delta_z\Xi_z}
     \sum_l(C_X^{[z]})_{zl}(\Delta_z\delta_l)(C_X)_{lj}
               \bigg] \qquad (z\in J).
 \end{split}
\end{equation}
The coefficient in parentheses on the first line has conditional
\(L^2\) norm at most \(\ct T d^{-600}\).
In fact
\[
 \pi|\bar\mu_z-\mu_z|^2\le\ct T^{11/4},
 \qquad
 \big(\pi|V_z(C_X^{[z]})_{zz}|^2\big)^{1/2}
                         \le\ct T d^{-600}
\]
by \eqref{screen:mom} and \eqref{screen:reverse}, and
\(T^{11/8}=T d^{-3A/8}\).

Let \(\zeta_z=\bar\mu_z-\mu_z+V_z(C_X^{[z]})_{zz}\).
We estimate the mean of \eqref{screen:resexp} at \(i,j\in J\).
For the diagonal perturbation and the first term in
\eqref{screen:cov}, we use \eqref{screen:qbound},
\eqref{screen:delta} and \eqref{screen:reverse} to obtain
\begin{align*}
 \rho\left|\sum_l Q_{il}\pi[\delta_l(C_X)_{lj}]\right|
 &\le\rho\Big(\sum_l |Q_{il}|^2\pi|\delta_l|^2\Big)^{1/2}
              \big(\pi\|(C_X)_{\cdot j}\|^2\big)^{1/2}\\
 &\le\ct \mathfrak m_i\sqrt T d^{1000},\\
 \left|\sum_{z\in J} Q_{iz}\pi[\zeta_z(C_X)_{zj}]\right|
 &\le\|Q_{i,:}\|\sup_{z\in J}\|\zeta_z\|_{L^2(\pi)}
               \big(\pi\|(C_X)_{\cdot j}\|^2\big)^{1/2}\\
 &\le\ct \mathfrak m_i(T/\rho)d^{-600}.
\end{align*}
Here the perturbation involving \(\delta\) ranges over the entire
torus. The report error is zero on \(U_{\mathrm{rd}}\). For the second
term of \eqref{screen:cov} we have \(|\Delta_z\Xi_z|\ge1\), so
Cauchy--Schwarz gives
\begin{equation}\label{screen:besselsum}
 \begin{aligned}
 &\left|\sum_{z\in J} Q_{iz}
 \pi\left[\frac{V_z\rho}{\Delta_z\Xi_z}
 \sum_l(C_X^{[z]})_{zl}(\Delta_z\delta_l)(C_X)_{lj}\right]\right|\\
 &\quad\le\ct T\rho
 \left(\sum_{z\in J}|Q_{iz}|^2
              \pi\|(C_X^{[z]})_{z,:}\|^2\right)^{1/2}
 \left(\pi\sum_l |(C_X)_{lj}|^2
                  \sum_{z\in J}|\Delta_z\delta_l|^2\right)^{1/2}\\
 &\qquad\le \ct T\rho (\mathfrak m_i/\rho)(d^{1000}/\sqrt\rho)
      =\ct \mathfrak m_i T\rho^{-1/2} d^{1000}.
 \end{aligned}
\end{equation}
Here \eqref{screen:delta} is applied to the sum over \(z\)
\emph{inside} the expectation, since \((C_X)_{lj}\) depends on
the unknown signs.

To restore the endpoints in \(R_*=\diag(\delta)+S C_X S\), use
\(|(C_X)_{ij}|\le\ct\) when both sites pass, by
\eqref{screen:smtests} and \eqref{screen:coords}. The complement
has conditional probability at most \(2\epsilon_{\mathrm{risk}}\).
By \eqref{screen:delta},
\begin{align*}
 \pi|(R_*-C_X)_{ij}|
    &\le\ct\big(\sqrt T d^{1000}+\rho^{-1}\epsilon_{\mathrm{risk}}\big),\\
 \pi|(R_*)_{ii}|&\le d^{-600}+\ct\rho^{-1}\epsilon_{\mathrm{risk}}.
\end{align*}
Together with the two contributions above and
\eqref{screen:besselsum}, this yields
\begin{align*}
 |Q_{ij}-\pi[(R_*)_{ij}]|
 &\le\ct \mathfrak m_i\big(\sqrt T d^{1000}+(T/\rho)d^{-600}
                         +T\rho^{-1/2}d^{1000}\big)\\
 &\le\ct \mathfrak m_i\big(d^{-A/2+1000}+d^{-480}
                         +d^{-A/2+1060}\big)\le\ct \mathfrak m_i d^{-480}.
\end{align*}
In particular \(x=|Q_{ii}|\) satisfies
\(x\le\ct d^{-480}\sqrt{1+x}\), which forces \(x<1\) and
then \(x\le d^{-470}\) for large \(d\). This gives the first
line of \eqref{screen:preest}. The last line follows from
\eqref{screen:opt} and \(t_i\ge T\) on \(J\). For the entry
bound, use Lemma~\ref{tests:fourth} on the two passing endpoints
and the cost \(2\ct\rho^{-1}\epsilon_{\mathrm{risk}}\) on their complement.

\paragraph{A whole row on a sparse set.}
For the fourth powers we need a bound on a whole set of entries.
We claim that
\begin{equation}\label{screen:sparse}
 \sup_{\substack{i\in J,\ F\subseteq J\\ |F|\le 2/T}}
    \|e_i^{\trp}(Q-\pi R_*)P_F\|_2\le d^{-460}.
\end{equation}
Fix a unit vector \(g\) supported on \(F\) and put \(F'=F\cup\{i\}\).
Since \(|F'|\le2/\rho\), on \(F'\subset L_{\mathrm{good}}\) we can use
\eqref{screen:goodblock} for \(R_*\), and then
\eqref{screen:coords} for \(C_X\).  On failure the cost is at most
\(\ct\rho^{-2}|F'|\epsilon_{\mathrm{risk}}\) in the second moment.  Thus
\[
 \pi\|C_X P_F\|^2\le \ct d^{2\xi}/\rho,\qquad
 \pi\|P_{F'} C_X P_{F'}\|^2\le \ct d^{4\xi}.
\]
Here \(\|S^{-1}-I\|\lesssim r\) and
\[
 \rho^{-2}|F'|\epsilon_{\mathrm{risk}}
 \le 3d^{3A+240-200(A+121)}\le d^{-2000}.
\]
In the two bounds preceding \eqref{screen:besselsum} and in
\eqref{screen:besselsum} itself one may contract the free column
index against \(g\) before applying Cauchy--Schwarz. This replaces
the last column norm by
\((\pi\|C_X g\|^2)^{1/2}\le\ct d^\xi/\sqrt\rho\).
The contribution of the endpoint factors satisfies
\begin{align*}
 &\pi|e_i^{\trp}(R_*-C_X)g|\\
 &\quad\le\pi|\delta_i|+
  \ct\big(\pi\|P_{F'}C_X P_{F'}\|^2\big)^{1/2}
    \big(\pi[|S_{ii}-1|^2+\|(S-I)g\|^2]\big)^{1/2}\\
 &\quad\le\ct d^{2\xi}\sqrt T d^{1000}.
\end{align*}
Thus the left side of \eqref{screen:sparse} is bounded by
\(\ct d^{-480+\xi}+\ct d^{-A/2+1000+2\xi}\le d^{-460}\).
Here \(F\) and \(g\) are fixed at the given history. We take
a supremum only after computing conditional expectations.
This order avoids a union bound over the possible supports.

For each row let \(F\) index the \(\lceil1/T\rceil\) largest
differences on \(J\), or all of \(J\) if smaller.
By \eqref{screen:sparse} the sum of their fourth powers is at
most \(d^{-1840}\), and each remaining squared modulus is at
most \(T d^{-920}\). Also \eqref{screen:qbound}, \eqref{tests:row}
and \eqref{screen:risk} give
\[
 \|e_i^{\trp}(Q-\pi R_*)\|^2
 \le 2\|Q_{i,:}\|^2+2\pi\|(R_*)_{i,:}\|^2
 \le\ct(\rho^{-1}+\epsilon_{\mathrm{risk}}\rho^{-2})\le\ct'/\rho .
\]
Consequently
\begin{align*}
 \sum_{j\in J}|Q_{ij}|^4
 &\le 8\big(d^{-1840}+\ct(T/\rho)d^{-920}\big)
               +8\pi\sum_{j\in J}|(R_*)_{ij}|^4\\
 &\le \ct\big(d^{-1840}+d^{-800}+d^{-3/4}
                         +\rho^{-4}\epsilon_{\mathrm{risk}}\big)
 \le\ct' d^{-3/4}.
\end{align*}
The estimate for \(R_*\) uses \eqref{screen:smtests} at \(i\)
and the deterministic norm on the failure set. The assertions
at \(\rho_0\) follow from the common intersection and
\eqref{marks:init}.
\end{proof}

\subsection{Counting full reads caused by conditional risk}
\label{screen:alarms}

\paragraph{Scale hierarchy guide.}
With \(\ct_0\) from Proposition~\ref{screen:smoothprop}, put
\[
 \ct_2=2\ct_0+N_0+10,\qquad \lambda_0=d^{-\ct_2}.
\]
Choose a fixed integer \(R\), a multiple of \(200\), satisfying
\[
 R/200>\ct_2+N_0+65,\qquad R\ge 100\cdot10^5 .
\]
We use two counting radii
\begin{equation}\label{screen:radii}
 \begin{gathered}
    l_A=R,\quad K_A=R/100,\qquad
    l_D=47000,\quad K_D=470,\\
    R_\nu=2\lceil5000K_\nu\rceil(l_\nu+1)
                            \qquad(\nu=A,D).
 \end{gathered}
\end{equation}
In particular \(R_D=220904700000<10^{12}\).  These subscripts
distinguish the fixed counting radii from the time-dependent
geographical radii.  We can now fix
\(P>2R_A+2N_0+100\), then the iteration count and moment orders,
and finally take \(d\) sufficiently large.
The order of choice is possible because the exponent \(\ct_0\)
is independent of \(P\). In particular
\[
 8002<l_D<10^5\le R/100,\qquad
 R_D<R_A\ll d^{A+126}\ll T^{-4}/d .
\]
The first inequalities refer to fixed distances and the two
asymptotic comparisons follow with \(d\) tending to infinity.

\begin{lemma}\label{screen:alarm}
Consider any finite sequence of the permitted operations.
A site may be counted once if it is selected for a full read while
its conditional risk in \eqref{screen:risk} is greater than
\(\epsilon_{\mathrm{risk}}\).  Let \(Z\) be the set so counted.
For deterministic lattice balls \(S_l=B_{R_A}(x_l)\),
\(1\le l\le k\), with centers separated by lattice distance
greater than \(T^{-4}/2\),
\begin{equation}\label{screen:alarmprob}
 \PP\{|Z\cap S_l|\ge d^{R/200}\ \text{for every }l\}
                                  \le \exp(-k d^{55}).
\end{equation}
The bound permits arbitrary preliminary reads and intervening edge
answers.  The sequence may stop at a history-dependent time.
\end{lemma}
\begin{proof}
First count the reads with \(\pi b_i>\epsilon_{\mathrm{risk}}/2\).
For a deterministic set \(S\) start with \(\mathcal I=S\).
Each time such a site \(z\in\mathcal I\) is about to be counted,
remove it from \(\mathcal I\) just before its answer is obtained.
Leave all other sites in \(\mathcal I\), even if they are read for
a different reason.  By Lemma~\ref{screen:tilt}, applied with
\(\mathcal I\setminus\{z\}\), the tilted mean of \(b_z\) is at
least \(\epsilon_{\mathrm{risk}}/4\), since the cost
\(\ct\lambda_0 d^{2\ct_0}=\ct\epsilon_{\mathrm{risk}} d^{-10}\)
is smaller than \(\epsilon_{\mathrm{risk}}/4\). Consequently
\[
   \pi\exp\left(\lambda_0\sum_{i\in\mathcal I}b_i\right)
   \ge (1+\lambda_0\epsilon_{\mathrm{risk}}/4)
        \pi\exp\left(\lambda_0\sum_{i\in\mathcal I\setminus\{z\}}b_i\right).
\]
For a fixed current set the conditional expectation is a martingale
as information is acquired.  Multiplying by
\((1+\lambda_0\epsilon_{\mathrm{risk}}/4)\) for each site counted therefore
defines a nonnegative supermartingale.  We start it before observing
\(\sigma\), regarding the initial observation and preliminary reads
as increases of information.  The initial expectation is bounded
by \eqref{tests:mgf}.  Since the residual exponential is at
least one and \(\log(1+x)\ge x/2\) for \(0\le x\le1\), the count
\(N_b(S)\) satisfies, for any \(h>0\),
\begin{equation}\label{screen:ordinary}
  \PP\{N_b(S)\ge h\}\le
       \exp\left(2\lambda_0 |S|d^{-P}-\lambda_0\epsilon_{\mathrm{risk}} h/8\right).
\end{equation}
This argument can be run for any sequence bounded by a deterministic
finite number of operations by padding after it stops.  It also holds
by truncation for an almost surely finite sequence.

Take \(S=\bigcup_l S_l\).  The balls are disjoint and
\(|S|\le \ct_{R_A}k d^{R_A}\).  If at least half of the balls have
\(d^{R/200}/2\) or more reads of the first kind then
\(h=k d^{R/200}/4\) is admissible. The exponent in
\eqref{screen:ordinary} is at most
\[
 \ct_{R_A} k d^{R_A-P-\ct_2}
       -\tfrac{k}{32} d^{R/200-\ct_2-N_0}\le-kd^{60}.
\]

For the other reads set \(E_l'=\bigcup_{i\in S_l}E_i\).
By \eqref{tests:cost},
\[
 \PP(E_l')\le\ct_{R_A}d^{R_A}e^{-d^{60}}\le e^{-d^{59}/2}.
\]
Each \(E_l'\) uses only the true signs in \(Q_{2d^{A+126}}(x_l)\).
These cubes are disjoint, so the events are independent before
observing \(\sigma\). Remove a ball from the list at the first
crossing \(\pi(E_l')>\epsilon_{\mathrm{risk}}/2\).
If several crossings occur at once, remove the corresponding
balls in the fixed order without any intervening observations.
Every risk read not counted in \(N_b\) requires such a crossing
on its ball, possibly earlier.  Use the conditional exponential
\[
           \pi\exp\left(\eta\sum_{l\text{ still listed}}\ind_{E_l'}\right),
                  \qquad \eta=d^{59}/4.
\]
By \eqref{screen:boundary} the conditional mean of the indicator
at a crossing is at least \(\epsilon_{\mathrm{risk}}/4\) even after tilting by
the other listed events.  Removing this ball therefore gives a
factor at least \(1+(e^\eta-1)\epsilon_{\mathrm{risk}}/4\).
The initial expectation is at most \((1+e^{-\eta})^k\).
By the same supermartingale inequality, the probability of a
crossing in at least \(k/2\) balls is at most
\[
 \frac{(1+e^{-\eta})^k}{(1+(e^\eta-1)\epsilon_{\mathrm{risk}}/4)^{k/2}}
 \le\exp\big(k e^{-\eta}-k\eta/4\big)\le e^{-kd^{57}},
\]
since \(|\log\epsilon_{\mathrm{risk}}|=N_0\log d=o(\eta)\).
The sum of the two bounds is at most \(\exp(-k d^{55})\).
\end{proof}

\subsection{The initial colors and their neighborhoods}
\label{cut:initial}
The preliminary reads will depend only on the initial signs
\(\sigma\) and a fixed partition of the coordinate axes. Use
\[
 k_{\mathrm{gr}}=10^5,\quad a_{\mathrm{bl}}=201,\quad q_*=10^9,\quad
 r_{\mathrm{cut}}=10^5,\quad n_{\mathrm{ax}}=\lfloor d^{4/5}\rfloor .
\]
The constants \(q_*\) and \(r_{\mathrm{cut}}\) specify the threshold
\(d/q_*\) for counts of neighbors and the short distance used
with that partition. Here \(R=l_A\ge100r_{\mathrm{cut}}\).
Take \(N>1000R\) and larger than four times each fixed counting
radius. All these local calculations lift to \(\Z^d\).

Before sampling the signs, partition the \(d\) axes into
\(k_{\mathrm{gr}}\) groups and each group into \(a_{\mathrm{bl}}\)
blocks, dividing as evenly as possible at both steps. For the initial signs put
\(\xi_x=\ind_{\{\sigma_x=-1\}}\). In statements about these
colors, low refers to \(\xi_x=1\). Define a real symmetric matrix
\(L(w)\) indexed by the \(2d\) signed coordinate vectors by
\begin{equation}\label{cut:wigner}
  L(w)_{e,e'}=
  \begin{cases}
      \xi_{w+e+e'}-1/2 & \text{if the axes of \(e,e'\) differ},\\
      0 & \text{otherwise}.
  \end{cases}
\end{equation}
Let \(\mathfrak B\) be the sites \(w\) failing at least one of the
following three tests.
\begin{enumerate}[label=(\roman*)]
\item At least \(d/2\) neighbors of \(w\) are low.
\item In every block at least \(d/(8a_{\mathrm{bl}}k_{\mathrm{gr}})\) axes have both neighbors
      of \(w\) on that axis low.
\item \(\|L(w)\|\le n_{\mathrm{ax}}/(100R)\).
\end{enumerate}
With \(B_j(\varnothing)=\varnothing\), define
\begin{align}
 B_*&=B_{8002}(\mathfrak B),&
 \mathcal C&=\{x:|\mathfrak B\cap B_{30R}(x)|>d^{600}\},\nonumber\\
 \mathcal L_{\mathrm{fr}}&=B_{200R}(\mathcal C),&
 B_*^{\mathrm{sp}}&=B_*\setminus B_{21R}(\mathcal C).
 \label{cut:crowding}
\end{align}
The set \(\mathcal L_{\mathrm{fr}}\) is reserved for exclusion
from the active sites. This leaves open whether the true values
on it will be installed.

\begin{lemma}[Initial color estimates]\label{cut:color}
For independent fair initial signs,
\[
  \PP(w\in\mathfrak B)\le \ct_R e^{-c_R d},\qquad
  \PP(w\in B_*)\le \ct_R d^{8002} e^{-c_R d}.
\]
For any fixed radius \(b_0\) and any \(p\) prescribed centers
separated by more than \(2b_0+4\),
\begin{equation}\label{cut:manybad}
 \PP\big\{|\mathfrak B\cap B_{b_0}(x_j)|>d^{600}
                    \text{ for all }1\le j\le p\big\}
       \le \exp(-p d^{595}).
\end{equation}
For \(p\) prescribed sites separated by more than \(600R\),
the probability that all belong to \(\mathcal L_{\mathrm{fr}}\) is at
most \(\exp(-p d^{594})\). Deterministically,
\begin{equation}\label{cut:sparsecolor}
       \sup_x |B_*^{\mathrm{sp}}\cap B_{20R}(x)|
                           \le \ct_R d^{8602}\le d^{8603}.
\end{equation}
\end{lemma}

\begin{proof}
For a sum \(S\) of independent Bernoulli variables with mean \(\mu\),
\(\E e^{-tS}\le \exp(-(1-e^{-t})\mu)\) for \(t>0\). For any
fixed \(\alpha<1\), choosing a sufficiently small constant \(t\)
gives \(\PP(S\le\alpha\mu)\le e^{-c_\alpha\mu}\). The first test
has mean \(d\). In a fixed block the count in the second test is
binomial with individual probability \(1/4\) and with
\(d/(a_{\mathrm{bl}}k_{\mathrm{gr}})+O(1)\) trials. A union bound over the fixed number of
blocks gives the required rate.

In \eqref{cut:wigner} the nonzero entries strictly above the diagonal
use different signs. Indeed a sum of two signed unit vectors on
different axes specifies the unordered pair. For a fixed real unit
vector \(v\) the quadratic form is a sum of independent fair signs
with coefficients \(v_e v_{e'}\), one per unordered pair on
different axes. The squares of these coefficients sum to at most
\(1/2\). The bound \(\cosh t\le e^{t^2/2}\) and exponential Markov
give a two-sided tail \(2e^{-c s^2}\) at \(s\).
The same net estimate used in Proposition~\ref{seed:star}
now gives
\[
 \PP\{\|L(w)\|>n_{\mathrm{ax}}/(100R)\}
 \le 2\cdot9^{2d}e^{-c_R n_{\mathrm{ax}}^2}\le e^{-c'_R d^{8/5}}.
\]
This proves the single-site bound. Since
\(|B_{8002}(w)|\le\ct d^{8002}\), the estimate for \(B_*\)
follows by a union bound.

The tests at \(w\) read only \(B_2(w)\). From more than \(d^{600}\)
failures in one ball we can choose \(\lceil d^{595}\rceil\) of
them at mutual distances greater than four, since a greedy choice
removes at most \(\ct d^4\) sites at a time. The chosen sites from
different balls in \eqref{cut:manybad} also have disjoint test
regions. The number of choices per site is at most \(\ct_{b_0}d^{b_0}\).
Putting \(p'=\lceil d^{595}\rceil\), the probability in
\eqref{cut:manybad} is bounded by
\[
 (\ct_{b_0}d^{b_0}\ct_R e^{-c_Rd})^{pp'}
       \le \exp(-pp' c_R d/2)\le \exp(-p d^{595}).
\]
Each site in \(\mathcal L_{\mathrm{fr}}\) has a center of
\(\mathcal C\) in its \(200R\)-ball. For \(p\) sites at the
stated separation, these centers are at distances greater than
\(60R+4\). Taking \(b_0=30R\) in \eqref{cut:manybad} and summing
over the centers gives
\((\ct_R d^{200R})^p e^{-p d^{595}}\le e^{-p d^{594}}\).

If \(B_{20R}(x)\) meets \(B_*^{\mathrm{sp}}\), then \(x\notin\mathcal C\).
Each site of \(B_*\) in this ball lies within \(8002\) steps of
one of the at most \(d^{600}\) bad centers in \(B_{30R}(x)\).
This gives \eqref{cut:sparsecolor}. If a count in \(B_{R_A}(x)\)
is also required, one may apply \eqref{cut:manybad} directly with
\(b_0=R_A+8002\). Outside that event the number from \(B_*\) in
this larger ball is at most \(\ct_R d^{8602}\).
\end{proof}

\subsection{The screening procedure and the record of pair tests}
\label{screen:heat}

For the rest of the initialization put
\[
 u=d^{-48},\qquad M=d^{35},\qquad
 s_0=\frac{1}{2000A(M+1)},\qquad
 \varpi_{ij}=(1+\dist_\infty(i,j))^{s_0}.
\]
All the arguments here allow any \(0\le s_0\le(2000A)^{-1}\).
A pair of distinct unread sites is eligible for a new query
if it has never been tested, all risks satisfy \eqref{screen:risk}
and
\begin{equation}\label{screen:hot}
               \varpi_{ij}|W^{\mathrm{pre}}_{ij}|>u/2 .
\end{equation}
We first verify the length restriction on additional edges.
At every physical input considered here \(h\ge c_1\rho_*\) and
\(|y|\le \ct/\rho_*\). For a real \(1\)-Lipschitz function
\(\phi\) in graph distance take \(\alpha=c_2\rho_*/\sqrt d\)
with \(c_2\) sufficiently small. The absolute row and column
sums give
\[
 \|e^{\alpha\phi}K e^{-\alpha\phi}-K\|
 \le\sqrt{2d}(e^\alpha-1)\le c_1\rho_*/2,\qquad
 \|e^{\alpha\phi}G e^{-\alpha\phi}\|\le 2/(c_1\rho_*),
\]
where the second estimate follows by a Neumann series from
\(\|G\|\le1/(c_1\rho_*)\).
The endpoint factors, the physical diagonal
and their first cavity derivatives are bounded by a fixed power
of \(d\), since \(|p_i|\le \ct/\rho_*\) and
\(\sqrt{b|A_i|}\le \ct/\rho_*\).
Taking \(\phi=\dist_\infty(\,\cdot\,,j)\) therefore gives, for
\(i\ne j\) and \(z=\dist_\infty(i,j)\),
\[
 \varpi_{ij}|W^{\mathrm{pre}}_{ij}|\le
 d^{O(1)}(1+z)^{s_0}e^{-\alpha z}.
\]
For \(z\ge d^{A+123}\) the last two factors decrease in \(z\),
since \(s_0/(1+z)<\alpha\). At the left endpoint the exponential
is \(e^{-c_2d^{5/2}}\). Thus \eqref{screen:hot} implies
\(z\le d^{A+123}<T^{-2}<T^{-3}\). This uses the screening height
and the compact range of \(\pi\Theta\) alone. The length
restriction in \eqref{marks:table} therefore holds inductively
from the empty graph.

Read all sites of \(B_*=B_{8002}(\mathfrak B)\) in full
with the forced neighbors specified in Section~\ref{screen:laws}.
Skip repeated sites and use the fixed order whenever choices
are necessary. Initially each site has degree zero in the list
of all pairs queried. After the preliminary reads perform the
following operations in order, returning to (i) after each
individual read or pair test and any resulting forced reads.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If any unread site fails \eqref{screen:risk}, select one
for a full read, including the resulting forced reads.
\item Otherwise, if any unread site has already been involved
in \(\lfloor d^{400}\rfloor\) pair queries, select one such
site for a full read, again including the forced reads.
\item If neither rule applies, compute \(\kappa^*,Q_*\) and
\(W^{\mathrm{pre}}\). Query one eligible pair if there is one.
Count this query permanently at both endpoints, for either
answer, and complete the operation as in Section~\ref{screen:laws}.
\item When no rule applies, stop.
\end{enumerate}
Every operation permanently reads at least one new site or
queries a previously untested pair. Thus there are at most
\(V_{\vol}+\binom{V_{\vol}}2\) operations. The degree bound
in \eqref{marks:table} holds at every stage, since a site at
the threshold is removed before any further pair query.
The graph \(H_0\) retains every negative answer even when
one or both endpoints leave the unread set. At termination
all previously tested pairs within \(J\) have negative answers,
and
\begin{equation}\label{screen:unqueried}
       \varpi_{ij}|W^{\mathrm{pre}}_{ij}|\le u/2
             \qquad(i,j\in J,\ j\notin H_0(i)).
\end{equation}
We retain the separate record of all lost final segments
of label lists. Freezing the sites in that record before
the first ordinary observation leaves all times available
to each remaining active site as far as the known marks are
concerned. Frozen unread sites retain the information clock
of Section~\ref{sec:marks}.

\paragraph{Localization of a row used to count the queries.}
For each root \(i\), replace \(X\) outside \(Q_{d^{A+126}}(i)\)
by the constant sign \(+1\), and recompute the whole function
\(R_*\) on the same torus.  Denote its \(i\)th row by \(Y_{ij}\).
Put \(\mathcal C_i=Q_{d^{A+123}}(i)\).  We claim
\begin{equation}\label{screen:ct}
 \sup_{j\in\mathcal C_i}|Y_{ij}-(R_*)_{ij}|\le e^{-d^3}.
\end{equation}
By the length estimate for \eqref{screen:hot}, this covers
every pair which can be queried. To prove \eqref{screen:ct}, suppose two inputs agree in their reports
on a ball enlarged by \(d^{A+125}\), and their cavities there differ
by at most \(\zeta\).  On the original ball, the two normalized
resolvent entries with both endpoints there differ by at most
\[
        d^{\ct_3}\big(\zeta+e^{-\alpha d^{A+125}}\big).
\]
Indeed, for the two physical resolvents \(G_1,G_2\), the enlarged
ball \(F\) and endpoints in the original ball, the preceding
conjugation bound gives
\(\|P_{F^c}G_1e_j\|\le\ct\rho_*^{-1}e^{-\alpha d^{A+125}}\).
Thus the resolvent identity yields, without a volume factor,
\begin{align*}
 |(G_2-G_1)_{ij}|
 &\le \|G_2\|\|G_1\|\|P_F(y_1-y_2)\|_\infty\\
 &\quad+\|G_2\|\|y_1-y_2\|_\infty
                               \|P_{F^c}G_1e_j\|\\
 &\le d^{O(1)}(\zeta+e^{-\alpha d^{A+125}}).
\end{align*}
The multipliers in the normalized resolvent satisfy the same
comparison since their values and derivatives have polynomial
bounds. Apply this at \(c\) to the cutoff \(\chi_i\). Then use
\(B_{kk}=(A_k/A_k^0)\mathcal M(x)_{kk}\) at each iterate.
For positive cutoffs on both inputs the denominators in
\eqref{tests:q} and \eqref{tests:iteration} are bounded away
from zero, by \(\rho_*\|\mathcal M(x)\|\le\ct\) and
\(|q_k(x)|\le\ct r\) from the proof of
Proposition~\ref{tests:picard}.
If one cutoff vanishes, the output difference is at most \(r\)
times the cutoff difference.  Projection is nonexpanding.
By \eqref{tests:coord} the remaining coordinate changes have
bounded derivatives. Thus the supremum error \(\zeta\) in the
cavities over the enlarged ball leads to an error at most
\(d^{\ct_3}(\zeta+e^{-\alpha d^{A+125}})\) over the original ball
after one iteration, increasing the fixed \(\ct_3\) if necessary.
For the noise average couple the two inputs with identical noise
signs, which preserves agreement on the enlarged ball.  Apply the
resolvent comparison once more to \(\Theta\).
Starting with two inputs agreeing in \(Q_{d^{A+126}}(i)\),
we reduce the radius by \(d^{A+125}\) at most \(\ell+3\) times.
For fixed \(\ell\) and large \(d\),
\begin{align*}
 d^{A+126}-(\ell+3)d^{A+125}&\ge d^{A+123},\\
 (\ell+3)d^{\ct_3(\ell+3)}e^{-\alpha d^{A+125}}
 &\le (\ell+3)e^{\ct_3(\ell+3)\log d-c_2 d^{9/2}}\le e^{-d^3}.
\end{align*}
This proves \eqref{screen:ct}.

Define the fixed local variables
\begin{equation}\label{screen:localheat}
 Z_{ij}=
 \frac{\ind_{\{j\in\mathcal C_i,\ |Y_{ij}|\ge d^{-48.1}\}}|Y_{ij}|}
                 {1+\sum_{k\in\mathcal C_i}|Y_{ik}|^4}.
\end{equation}
They satisfy \(0\le Z_{ij}\le1\) and
\(\sum_j Z_{ij}\le d^{145}\) at every configuration, by
\(|Y_{ij}|\le d^{144.3}|Y_{ij}|^4\) in the numerator's range.
Whenever \eqref{screen:hot} is queried, in either orientation
\begin{equation}\label{screen:heatmean}
                            \pi Z_{ij}\ge d^{-49}.
\end{equation}
Indeed \(\varpi_{ij}\le d^{.002}\) on \(\mathcal C_i\) in large
dimension.  Equations \eqref{screen:preest} and \eqref{screen:ct}
give
\(\pi |Y_{ij}|\ge \tfrac12 d^{-48.002}-d^{-300}-e^{-d^3}\).
When \(i\in L_{\mathrm{good}}\), the denominator in
\eqref{screen:localheat} is bounded using \eqref{screen:smtests}
and \eqref{screen:ct} by
\[
 1+8d^{-3/4}+8d^{(A+124)d}e^{-4d^3}\le 3.
\]
On the remaining event the contribution to \(\pi |Y_{ij}|\)
is at most \(\ct\epsilon_{\mathrm{risk}}/\rho_*\). Therefore
\[
 \pi Z_{ij}\ge\frac13
 \big(\tfrac12 d^{-48.002}-d^{-300}-e^{-d^3}
       -\ct\epsilon_{\mathrm{risk}}/\rho_*-d^{-48.1}\big)\ge d^{-49}.
\]
One family of functions \(Z_{ij}\) works at every history.

\paragraph{The accumulated degree.}
For \(k\) specified sites \(i_l\) separated by lattice distance
greater than \(T^{-4}/2\), the probability that every one of them
reaches the degree threshold is at most
\begin{equation}\label{screen:full}
                              \exp(-k d^{100}).
\end{equation}
To prove this, let \(\mathcal I_l\) be the set of sites not yet
queried as neighbors of \(i_l\).  Keep sites that leave without a
query in the sum.  Just before each edge answer remove the
corresponding directed entries, and consider
\[
       \pi\exp\left(\lambda_1
               \sum_l\sum_{j\in\mathcal I_l}Z_{i_l j}\right),
                           \qquad \lambda_1=d^{-146}.
\]
By \eqref{screen:heatmean} and \eqref{screen:boundary}, tilting
by the other roots leaves the mean of an entry about to be
removed at least \(d^{-49}-\epsilon_{\mathrm{risk}}/4\).
The tilt from its own remaining row lies in \([1,e^{1/d}]\).
Hence the mean under the two tilts is at least
\(e^{-1/d}(d^{-49}-\epsilon_{\mathrm{risk}}/4)\ge d^{-49}/3\).
As in Lemma~\ref{screen:alarm}, removing this entry decreases
the conditional exponential by a factor at least
\(1+\lambda_1 d^{-49}/3\).
The initial exponential is bounded deterministically by
\(\exp(\lambda_1 k d^{145})\).  On the event in question at least
\(k\lfloor d^{400}\rfloor\) entries have been removed.
Every queried pair has graph distance at most
\(d\cdot d^{A+123}<T^{-4}/2\). Thus no query joins two specified
sites and each query affecting this count removes just one
of the relevant directed entries. The same supermartingale
argument therefore gives the bound
\[
 \exp(\lambda_1 k d^{145}-c\lambda_1 k d^{400-49})
       =\exp(k/d-ckd^{205})\le\exp(-kd^{100}),
\]
as claimed in \eqref{screen:full}. The number of times a pair
can cross the numerical threshold before it is tested is
irrelevant to the estimate.

\subsection{The size and spatial distribution of the read set}

Let \(U_0=U_{\mathrm{rd}}\) at the end of screening. We partition it into
\(\mathscr A_0\), consisting of \(B_*\) and the sites selected
for reasons of conditional risk or degree, and
\(\mathscr D_0=U_0\setminus\mathscr A_0\).
For each individual full read, including a preliminary read, list
the site, its \(B_{40}\) and its current additional neighbors.
For a pair query take the union of the two such lists. All lists
are specified before the answer and may contain sites already
read. For an occupied site answer or a positive pair answer keep
the corresponding list, counting the whole operation once.
The forced empty answers start no new lists. The union of the
lists kept in this way covers \(\mathscr D_0\). The deletions
of distant final segments have a separate record.

Consider also any initial sequence of ordinary layers
with \(R_n^{\mathrm{mark}}=0\), without intervening protections.
In this sequence let \(\mathscr D_{\mathrm{pre}}\) be the union of
\(\mathscr D_0\) with the sets \(F_n(i)\) of \eqref{marks:recipients}
for all hits, including those at pending sites. No condition on
acceptance is imposed. This list can be taken at any stopping
time, in particular at the end of screening.

\begin{proposition}\label{screen:counts}
Uniformly over the permitted energies, periods and terminal times,
\begin{equation}\label{early:initialmean}
                      \E |U_0|/V_{\vol}=o_d(1).
\end{equation}
Fix \(c_*>0\) and radii \(L_*,r_{\mathrm{col}}>0\) independent of \(d\).
For \(k\) specified sites \(x_l\) separated by graph distance
greater than \(T^{-4}\), the probability that for every \(l\)
some \(y_l\in B_{L_*}(x_l)\) satisfies at least one of
\begin{equation}\label{early:heavy}
 \begin{aligned}
  |\mathscr A_0\cap B_{R_A}(y_l)|&>c_*d^{K_A},\\
  |\mathscr D_{\mathrm{pre}}\cap B_{R_D}(y_l)|&>c_*d^{K_D},\\
  |\mathfrak B\cap B_{r_{\mathrm{col}}}(y_l)|&>d^{600}
 \end{aligned}
\end{equation}
is at most \(\exp(-kd^{50})\).
This bound also holds if, for the estimate \eqref{early:heavy},
we enlarge \(\mathscr D_0\) in \(\mathscr D_{\mathrm{pre}}\)
to the union of all lists kept during screening.
\end{proposition}

\begin{proof}
For a given \(i\), let \(I_j\) indicate selection at the \(j\)th
operation for excessive conditional risk at \(i\). It is known
before that answer and \(\sum_j I_j\le1\). With \(\pi_{j-}\)
denoting the corresponding conditional expectation,
\begin{align*}
 \epsilon_{\mathrm{risk}}\,\PP\{\text{a risk read at }i\}
 &\le \sum_j \E[I_j\pi_{j-}\{i\notin L_{\mathrm{good}}\}]\\
 &=\E\big[\ind_{\{i\notin L_{\mathrm{good}}\}}\sum_j I_j\big]
 \le d^{-P}+e^{-d^{60}}
\end{align*}
by \eqref{tests:cost}--\eqref{tests:cost2}. The estimate uses
the unconditional product law of \(X\) at the last step.
There are at most \(V_{\vol}\) first full reads and at most
\(d^{400}V_{\vol}\) new pair tests. By \eqref{marks:deletion}
their conditional probabilities of requiring more reads
are at most \(z_0\) and \(z_0^2\), respectively.
Each operation lists at most \(d^{401}\) sites. Thus
Lemma~\ref{cut:color} and \eqref{screen:full} give
\[
 \frac{\E|U_0|}{V_{\vol}}
 \le \ct_R d^{8002}e^{-c_Rd}
    +d^{N_0}(d^{-P}+e^{-d^{60}})+e^{-d^{100}}
    +d^{401}(z_0+d^{400}z_0^2).
\]
Here \(P>2N_0\) and \(z_0\le\ct d^{-A}\), proving
\eqref{early:initialmean}.

Fix the \(y_l\) and first consider one type of excess in all
\(k\) balls. Apply \eqref{cut:manybad} with
\(b_0=\max(r_{\mathrm{col}},R_A+8002)\). Outside the excess of color
failures in a given enlarged ball, \(B_*\) contributes at most
\(\ct d^{8602}\) in the corresponding \(B_{R_A}\). If the count
of risk reads there is smaller than \(d^{R/200}\), their combined
contribution is at most
\[
   \ct d^{8602}+d^{R/200}=o(d^{K_A}).
\]
The risk excess is covered by \eqref{screen:alarmprob}.
For the degree contribution, one site reaching the threshold
in each ball costs at most
\((2d)^{(R_A+1)k}\exp(-kd^{100})\) by \eqref{screen:full}.
All separations are still greater than \(T^{-4}/2\)
after the choices in these fixed balls.

For the second line of \eqref{early:heavy}, take the union \(S\)
of the \(k\) disjoint balls \(B_{R_D}(y_l)\). A fixed target
in \(S\) has at most \(d^{401}\) possible sources along any
history, counting its \(B_{40}\) and the permanent record of
additional edges. Each source has at most one individual full
read and participates in at most \(d^{400}\) pair tests.
In ordinary layers its slots have total conditional probability
bound \(\sum_{n<m}\mathfrak w_n=z_0\). Within a batch whose positions are
fixed before its answers, we disclose those positions first and
then reveal the raw answers in order. By \eqref{marks:deletion}
the conditional hit probability is at most \(\mathfrak w_n\),
including the case of a label already deleted.

Let \(Y_j\) indicate an occupied individual read, a positive
pair answer or an ordinary hit, in each case on an operation
whose list meets \(S\). Forced reads are included in the operation
that produced them. Take \(p_j=0\) if the list misses \(S\), and
otherwise use the appropriate bound \(z_0,z_0^2\) or \(\mathfrak w_n\).
Counting once per operation and bounding the total from above
by the sum over targets gives
\begin{align*}
 \sum_j p_j
 &\le \ct k d^{R_D+1}(d^{401}T+d^{802}T^2)\\
 &\le \ct k (d^{R_D+402-A}+d^{R_D+803-2A})
 \le k d^{-A/2}.
\end{align*}
This uses \(R_D<10^{12}\) and \(A=10^{14}\). Since
\(\pi_{j-}e^{Y_j}\le e^{(e-1)p_j}\), the successive products
of \(\exp(Y_j-(e-1)p_j)\) form a nonnegative supermartingale.
There are only finitely many slots and we can pad with zeros
after stopping. Even counting every site on the lists kept
during screening, an excess in each ball requires at least
\(c_*k d^{470-401}\) operations, so its probability is at most
\[
 \exp\big((e-1)k d^{-A/2}-c_*kd^{69}\big)\le e^{-kd^{65}}.
\]

In the general case one of the four types just estimated occurs
at \(k/4\) or more centers. Choosing the type, the subfamily
and the \(y_l\) gives the final bound
\[
 4\cdot 2^k(2d)^{(L_*+1)k}\exp(-kd^{55}/4)
                   \le\exp(-kd^{50}).
 \qedhere
\]
\end{proof}

\section{Passage to the physical initial state}\label{sec:bridge}

At the end of screening the known signs carry the auxiliary
variance \(\rho_*\). We shall install the terminal values on
some of these sites and leave the others at variance \(T\).
All sites remain in the physical inverse, including those where
the cavity equation is no longer imposed. Even a change of the
diagonal at very few sites can have large operator norm. To
control its effect we reconstruct the values of a solution on
these sites from its values on surrounding lattice spheres.
Two comparisons of inverses prepare the correction of the
cavities. A third comparison at the corrected state gives the
estimates for the initial step of the evolution.

\subsection{The two heights and a block estimate}\label{bridge:inputs}

Fix a screening history at \(E\in I\), with
\(J=\Lambda\setminus U_0\). In this section \(J\) always means
this original unread set, even when we solve the equations on
a smaller set. All probabilities of true-sign tests at the
present history refer to \(\pi\). The sign field on \(U_0\)
is known and the remaining marks have the conditional law of
Lemma~\ref{marks:graph}. In particular \eqref{screen:mom},
\eqref{screen:risk} and \eqref{screen:preest} hold. We abbreviate
\(L=L_{\mathrm{good}}\). Statements on \(L\) need only be used on
the corresponding events under \(\pi\).

\paragraph{Scale hierarchy guide.}
In the notation of \eqref{tests:levels} and \eqref{screen:clock},
\begin{equation}\label{bridge:heights}
 T_m\le \rho_*=T d^{-120}<\rho_0=T d^{-.31}< T=d^{-A},
 \qquad \xi=.001,\quad \varepsilon=.0001 .
\end{equation}
The small constant \(\varepsilon\) measures losses in powers of \(d\).
At \(\rho_0\), \((T/\rho_0)^{3/2}d^{-1/2+\xi}=d^{-.034}\)
is small enough to estimate the complex square after conditioning.
At \(\rho_*\), changing the report on \(J\) back to \(\sigma_i \mathfrak v_0\)
costs \(O(\rho_*/T)=O(d^{-120})\) in units of the current variance.
At both heights the initial report \(\mu^\rho\) is given by
\eqref{marks:initialreport}, with variances as in
\eqref{screen:reports}. Thus
\begin{equation}\label{bridge:reports}
 T'_\rho=1-(\mu_i^\rho)^2
 =T+(1-T)\frac{\rho-T_m}{1-T_m}\quad(i\in J),\qquad
 \mu_i^\rho=\Xi_i^\rho\quad(i\in U_0).
\end{equation}
In particular \(T\le T'_\rho\le T+\rho\) at both heights and
the two computations use the same conditional distribution.
We take the period large enough for the fixed balls used here
to embed and for the estimates of Theorem~\ref{tests:static}.
The constants can depend on the energy window, the fixed radii
and the compact cavity domains. They are uniform in the period,
in \(m\) subject to \eqref{bridge:heights} and in \(a\ge a_*\),
where we take \(a_*\ge b_{\mathrm{ref}}\) and may increase it by a fixed
amount.

We need the matrix version of \eqref{screen:opt}. For reports
in \((-1,1)\) on the full torus let \(Z=\mathcal R_\kappa(\mu)\).
The formulas
\[
 r_i=\frac{k_i}{R_i}=(\kappa_i+y_i)^{-1},\qquad
 d_i'=\frac{k_i}{\sqrt b\sqrt{R_i}}=\frac1{\sqrt{bA_i}}
\]
use the branch from \eqref{algebra:coords}. We have
\begin{equation}\label{bridge:optical}
 \begin{gathered}
   G=r-d' Z d',\qquad
   Z^*\varrho t Z=\varrho+\gamma Z+Z^*\gamma^*,\\
   \gamma_i=(\ii/2+\overline r_i h_i)d'_i/\overline{d'_i},
                 \qquad |\gamma_i|\le\ct .
 \end{gathered}
\end{equation}
Indeed, \(h_i|d'_i|^2=\varrho_it_i\), \(h_i|r_i|\le1\) and
\[
  \Im r_i-h_i|r_i|^2=(-\Im\kappa_i)|r_i|^2=\varrho_i|d_i'|^2.
\]
Substitution in \(G^*hG=\Im G\) and division by
\(\overline{d'}\) on the left and \(d'\) on the right give the
second identity. Testing it on a unit vector supported on \(F\)
bounds the linear terms by \(2\|\gamma\|\|P_FZP_F\|\).
Together with \eqref{algebra:optical} and complex symmetry
this yields
\begin{equation}\label{bridge:opticalbound}
\begin{aligned}
 \|\sqrt t\,ZP_F\|&\le \ct\sqrt{1+\|P_F ZP_F\|},&
 \|\sqrt t\, Z\sqrt t\|&\le \ct ,\\
 \sqrt{\min_i t_i}\,\|Z_{j,:}\|_2
      &\le \ct\sqrt{1+|Z_{jj}|},&
 \|Z\|&\le \ct/(\min_i t_i).
\end{aligned}
\end{equation}

For the small height we retain the notation \(R_*,Q_*,W^{\mathrm{pre}}\)
of \eqref{screen:average}. In addition to
\eqref{screen:variance} and \eqref{screen:preest} we have
\begin{equation}\label{bridge:smoothinputs}
 \sup_{i\in J}\pi\sum_j |(R_*)_{ij}|^4
 \le d^{-3/4}+\ct \rho_*^{-4}d^{-N_0}\le\ct .
\end{equation}
Here we used \eqref{screen:smtests} on \(\{i\in L\}\)
and \eqref{bridge:opticalbound} on its complement.
We estimate the complex square at the larger height, where the
loss from the ratio of the two variances is smaller.

\subsection{A conditional estimate of the complex square}
\label{bridge:phase}

Throughout this subsection the cavity is \(c\) and
\(\rho=\rho_0\). Suppress the superscript \(\rho\) on
\(\Xi,\mu,\bar\mu,V_k\) and write \(T'=T'_\rho\). We use
\[
 Q=\mathcal R_c(\mu),\qquad
 Z=\mathcal R_c(\Xi),\qquad Z_{\mathrm{av}}=\pi Z .
\]
The vectors in conditional estimates may be fixed functions of
the history. In particular they are held fixed when averaging
over the unknown marks.

\begin{proposition}\label{bridge:phaseprop}
Under the hypotheses of Section~\ref{bridge:inputs},
\begin{equation}\label{bridge:phaseclaims}
\begin{aligned}
  \|Q_{JJ}\|_{\max}&\le \ct d^{-.343},&
  \sup_{i\in J}\sum_{j\in J}|Q_{ij}|^4&\le \ct d^{-.999},\\
  \|\sqrt t\,QP_F\|&\le \ct d^\xi,&
  \|T' (Q_{JJ})^{\circ2}\|&\le \ct d^{-.034}.
\end{aligned}
\end{equation}
Here \(t_i=1-\mu_i^2\), \(F\subseteq J\), \(|F|\le 2/\rho\).
For \(|F|=1\) the factor \(d^\xi\) can be omitted.  In addition,
\(T\|Q_{JJ}\|\le \ct\).
\end{proposition}

\begin{proof}
We begin with a two-point formula at \(k\in J\). Denote by
\(Z^{[k]}\) the result of reversing \(\Xi_k\), including the
case in which the opposite sign has zero conditional probability.
Superscripts \(+\) and \(-\) refer to setting this entry equal to
\(\pm v\), respectively, with \(v=\sqrt{1-\rho}\). Since
\(\mathcal R=p-B\), the signs in \eqref{algebra:mobius} give
\begin{equation}\label{bridge:rankone}
\begin{aligned}
 Z&=Q+Q(\Xi-\mu)Z,\\
 Z^+-Z^-&=2v Z^- e_ke_k^{\trp}Z^+
           =2v Z^+ e_ke_k^{\trp}Z^-,\\
 Z^{[k]}-Z&=\alpha'_k Z_{\cdot k} Z_{k\cdot},\qquad
       \alpha'_k=\frac{-2\Xi_k}{1+2\Xi_k Z_{kk}} .
\end{aligned}
\end{equation}
All inverses exist by positive dissipation.  In particular
\((1+2\Xi_k Z_{kk})^{-1}=1-2\Xi_k Z^{[k]}_{kk}\), so
\(|\alpha'_k|\le \ct/\rho\).  Set
\[
 E_k^{(1)}=\bar\mu_k-\mu_k+V_k Z^{[k]}_{kk},\qquad
 E_k^{(2)}=\frac{V_k}{(1+2\Xi_k Z_{kk})^2}
          \quad(k\in J).
\]
Use zero on \(U_0\) for both diagonal matrices.  Conditional on all
other marks, the covariance of \(\Xi_k\) with any function of its
sign is its variance times the two-point divided difference of
that function.  The product \(Z^-_{kk}Z^+_{kj}\) equals
\(Z^+_{kk}Z^-_{kj}\) by \eqref{bridge:rankone}.  Consequently
\begin{equation}\label{bridge:conditionalres}
 \pi[(\Xi_k-\mu_k)Z_{kj}]=\pi[E_k^{(1)}Z_{kj}],
 \qquad Z_{\mathrm{av}}-Q=Q\,\pi[E^{(1)} Z].
\end{equation}
In fact for probabilities \(p_+,p_-\) at that site the covariance
with a scalar function \(f\) equals
\[
 p_+p_-(2v)(f^+-f^-)=V_k\,\frac{f^+-f^-}{2v}.
\]
This verifies the formula without conditioning on either sign
separately. On \(k\in L\), \eqref{tests:root} gives
\(|Z^{[k]}_{kk}|\le 2|Z_{kk}|\), and on the complementary event
we use \(\ct/\rho\). Squaring the conditional mean error in
\eqref{screen:mom} by multiplying its uniform and first moment
bounds gives
\begin{equation}\label{bridge:meanerror}
 \begin{aligned}
 \sup_{k\in J}\pi|E_k^{(1)}|^2
 &\le \ct\big[T^{11/4}
       +T^2(d^{-1+2\xi}+\rho^{-2}d^{-N_0})\big]\\
 &\le \ct T^2d^{-1+2\xi}.
 \end{aligned}
\end{equation}

For each \(F\) fixed at the given history,
\(\pi(F\not\subseteq L)\le |F|d^{-N_0}\) by \eqref{screen:risk}.
On \(F\subseteq L\) use \eqref{tests:sparse}. The contribution of
the complementary event to \(\pi\|ZP_F\|^2\) is at most
\(\ct\rho^{-2}|F|d^{-N_0}\le 2\ct\rho^{-3}d^{-N_0}\). Jensen's
inequality for the compression then gives
\begin{equation}\label{bridge:sparseZ}
       \pi\|ZP_F\|^2\le \ct d^{\xi}/\rho,\qquad
                   \|P_FZ_{\mathrm{av}} P_F\|\le \ct d^{\xi}.
\end{equation}
For a singleton the first right side can be replaced by
\(\ct/\rho\) by \eqref{bridge:opticalbound} and \eqref{tests:root}.
Let \(u_F=\|P_F QP_F\|\). For unit vectors \(f,g\) supported on
\(F\), we use symmetry of \(Q\) and
\eqref{bridge:conditionalres} to obtain
\begin{align*}
 |f^{\trp}(Z_{\mathrm{av}}-Q)g|
 &\le \big(\pi\|E^{(1)}Q f\|^2\big)^{1/2}
                   \big(\pi\|Zg\|^2\big)^{1/2}\\
 &\le\|P_J QP_F\|\sup_{k\in J}\big(\pi|E_k^{(1)}|^2\big)^{1/2}
                             \big(\pi\|ZP_F\|^2\big)^{1/2}\\
 &\le \ct\sqrt{T/\rho}\,d^{-1/2+3\xi/2}\sqrt{1+u_F}.
\end{align*}
Here \(\sqrt{T'}\|P_J QP_F\|\le \ct\sqrt{1+u_F}\) by
\eqref{bridge:opticalbound}, and the two moments are bounded in
\eqref{bridge:meanerror} and \eqref{bridge:sparseZ}.
Since \((T/\rho)^{1/2}d^{-1/2+3\xi/2}=d^{-.3435}\), we obtain
\[
 u_F\le \ct d^\xi+\ct d^{-.3435}\sqrt{1+u_F}
     \le \ct d^\xi+\tfrac12 u_F.
\]
For a single point one may omit \(d^\xi\) on the right by
\eqref{tests:root} and the single-column estimate.
Substituting \(u_F\le\ct d^\xi\) in the pairing gives the first
bound below. Taking \(f=e_i\), using \(u_{\{i\}}\le\ct\) and
allowing \(g\) to range over the full unit sphere, we use
\(\|Z\|\le\ct/\rho\) in the first line of the pairing to obtain
the second,
\begin{equation}\label{bridge:rowcomparison}
\begin{aligned}
     \|P_F(Z_{\mathrm{av}}-Q)P_F\|&\le \ct d^{-.343},\\
     \sup_{i\in J}\sqrt{T'}\|(Z_{\mathrm{av}}-Q)_{i,:}\|_2
                   &\le \ct(T/\rho)d^{-1/2+\xi}=\ct d^{-.189}.
\end{aligned}
\end{equation}
The first exponent is \(.155-.5+2\xi=-.343\). Applying this
estimate on \(F=\{i,j\}\) and using
\(\pi|Z_{ij}|\le\ct(d^{-.499}+\rho^{-1}d^{-N_0})\) gives
the maximum bound in \eqref{bridge:phaseclaims}.

For the fourth powers write \(D=Z_{\mathrm{av}}-Q\). For each
\(i\in J\) let \(F\) contain \(i\) and the indices of the
\(\lceil1/T'\rceil\) largest moduli of \(D_{ij}\) in \(J\),
taking \(F=J\) if necessary. This choice depends only on the
history and \(|F|\le 2/\rho\) for large \(d\).
By \eqref{bridge:rowcomparison},
\begin{align*}
 \sum_{j\in F}|D_{ij}|^4
 &\le \|P_FDP_F\|^4\le\ct d^{-4(.343)},\\
 \sum_{j\in J\setminus F}|D_{ij}|^4
 &\le T'\|P_FDP_F\|^2\|D_{i,:}\|^2\le\ct d^{-2(.343+.189)},\\
 \sum_{j\in J}|Q_{ij}|^4
 &\le 8\sum_{j\in J}|D_{ij}|^4+8\pi\sum_{j\in J}|Z_{ij}|^4\\
 &\le\ct\big(d^{-1.372}+d^{-1.064}+d^{-.999}
                       +\rho^{-4}d^{-N_0}\big)\le\ct' d^{-.999}.
\end{align*}
In the last line we used Jensen's inequality and \eqref{tests:root}
on \(\{i\in L\}\), with the deterministic norm on its complement.
The sparse column and operator bounds follow from
\eqref{bridge:opticalbound} and the estimate for \(u_F\).

\paragraph{A conditional variance estimate.}
We now compress \(Q\) and \(Z\) to \(J\), which contains the support
of \(E^{(1)}\) and \(E^{(2)}\). The estimate needed for
\(A_{\mathrm{mix}}=Q\circ Z\) is, for each fixed unit vector \(f\),
\begin{equation}\label{bridge:mixedvariance}
 \pi\left\|(A_{\mathrm{mix}}-\pi A_{\mathrm{mix}})^* f\right\|^2
                              \le \ct d^{-.998}/\rho^2 .
\end{equation}
For any vector function \(Y\) of the signs, Lemma~\ref{screen:poincare}
applied to its real and imaginary coordinates gives
\begin{equation}\label{bridge:poincare}
 \pi\|Y-\pi Y\|^2\le 2\sum_j\pi\Var_j(Y)
                  \le \ct T\sum_j\pi\|Y-Y^{[j]}\|^2 .
\end{equation}
Indeed the one-site conditional probability of a mark is at most
\(\ct T\), and all nonempty choices produce the same sign. Thus
the right side may include flips of zero conditional probability.

For \(Y=A_{\mathrm{mix}}^* f\) define
\(H_f=Q^*\diag(f)\overline Z\), where the bar denotes entrywise
conjugation. Only \(Z\) changes in the comparison. By
\eqref{bridge:rankone},
\[
 |Y_k-Y_k^{[j]}|=|\alpha'_j Z_{jk}|\,|(H_f)_{kj}|.
\]
Recall \(\mathcal D_0=\{j:\max_k|Z_{jk}|>d^{-.499}\}\) with
the maximum taken before compression. For \(j\notin\mathcal D_0\),
\(|\alpha'_j|\le\ct\). Factoring \(H_f\) into \(Q^*\diag(f)\)
in Hilbert--Schmidt norm and \(\bar Z\) in operator norm
bounds this part of \eqref{bridge:poincare} by
\[
 \ct T d^{-.998}\pi\|H_f\|_{\HS}^2
 \le \ct T d^{-.998}\rho^{-2}
                   \sum_i |f_i|^2\|Q_{i,:}\|_2^2
 \le \ct d^{-.998}\rho^{-2}.
\]
For \(j\in\mathcal D_0\) we use
\(|\alpha'_j Z_{jk}|\le\ct\rho^{-2}\) and
\[
     \|(H_f)_{\cdot j}\|^2\le \ct\rho^{-2}
                                  \sum_i |f_i|^2|Z_{ij}|^2 .
\]
For each \(i\in J\), \eqref{tests:mixed} and \eqref{screen:risk}
imply
\[
 \pi\sum_{j\in\mathcal D_0}|Z_{ij}|^2
 \le d^{-20(A+1)}+\ct\rho^{-2}d^{-N_0}
 \le 2d^{-20(A+1)}.
\]
Thus the remaining contribution is at most
\(\ct T\rho^{-6}d^{-20(A+1)}\), which, divided by
\(d^{-.998}\rho^{-2}\), is at most
\(\ct d^{-17A+1.24+.998-20}\). This proves
\eqref{bridge:mixedvariance}.

\paragraph{The product identity.}
Take the entrywise product of the first identity in
\eqref{bridge:rankone} with \(Z\).  Applying the same conditional
two-point covariance to a product gives
\begin{equation}\label{bridge:productidentity}
 \pi Z^{\circ2}=Q\circ Z_{\mathrm{av}}+
      \pi[(Q E^{(1)}Z)\circ Z]+
      \pi[A_{\mathrm{mix}} E^{(2)} Z^{\circ2}].
\end{equation}
To check the last term, take the divided difference of
\(Z_{kj}Z_{ij}\) at the site \(k\). When \(\Xi_k=v\), write
\begin{align*}
 \frac{Z_{kj}^+Z_{ij}^+-Z_{kj}^-Z_{ij}^-}{2v}
 &= Z^-_{kk}Z^+_{kj}Z^+_{ij}+Z^-_{kj}Z^-_{ik}Z^+_{kj}\\
 &= Z^{[k]}_{kk} Z_{kj}Z_{ij}
       +\frac{Z_{ik} Z_{kj}^2}{(1+2\Xi_k Z_{kk})^2}.
\end{align*}
For \(\Xi_k=-v\) interchange \(+\) and \(-\) in the numerator
and use the increment \(-2v\). Both divisions in the second
summand are on the row or column through \(k\), giving a complex
square.

In this proof denote by \(\mathcal P=T' Q^{\circ2}\) the
complex square including the diagonal. By
\eqref{bridge:rowcomparison} and row and column Cauchy--Schwarz,
\begin{align*}
 \|T'\pi A_{\mathrm{mix}}-\mathcal P\|
 &\le T'\sup_{i\in J}\sum_{j\in J}
                      |Q_{ij}|\,|(Z_{\mathrm{av}}-Q)_{ij}|\\
 &\le \ct T'(T')^{-1/2}(T')^{-1/2}d^{-.189}
 \le\ct' d^{-.189}.
\end{align*}
Since \(T'd^{-.499}/\rho\le \ct d^{-.189}\),
\eqref{bridge:mixedvariance} gives, for each fixed unit \(f\),
\begin{equation}\label{bridge:mixedbound}
       T'(\pi\|A_{\mathrm{mix}}^*f\|^2)^{1/2}
                    \le\|\mathcal P\|+\ct d^{-.189}.
\end{equation}
We estimate the three other expressions in
\eqref{bridge:productidentity} after multiplication by \(T'\).

Let \(P_g=P_{J\cap L}\), \(P_b=P_{J\setminus L}\), with the
identity now on \(J\). For every fixed unit vector \(f\) we have
\(\pi\|P_b f\|^2\le d^{-N_0}\). The contribution of the good
principal block to the left of \eqref{bridge:productidentity}
after scaling is bounded by \((T'/\rho)d^{-.4}\) by
\eqref{tests:phase}. Pair the discarded terms against fixed vectors
and use \(\|Z^{\circ2}\|\le\|Z\|^2\). This gives
\[
 \|T'\pi Z^{\circ2}\|
 \le (T'/\rho)d^{-.4}+\ct T'\rho^{-2}d^{-N_0/2}
 \le \ct d^{-.09}.
\]

For the middle term let \(B_1=Q E^{(1)} Z\).
Use \(\|Z\|\le\ct/\rho\), \(\|Q_{i,:}\|_2^2\le\ct/T\),
\eqref{bridge:meanerror} and the singleton estimate following
\eqref{bridge:sparseZ} to obtain
\begin{align*}
 \pi\|(B_1)_{i,:}\|_2^2
 &\le\ct\rho^{-2}\sum_{k\in J}|Q_{ik}|^2\pi|E_k^{(1)}|^2
 \le \ct T d^{-1+2\xi}/\rho^2,\qquad
 \pi\|Z_{:,j}\|_2^2\le \ct/\rho .
\end{align*}
For fixed unit vectors \(f,g\), Cauchy--Schwarz jointly in
\(i,j\) and the conditional law gives
\begin{align*}
 T'|\pi[f^*(B_1\circ Z)g]|
 &\le T'\Big(\pi\sum_i|f_i|^2\|(B_1)_{i,:}\|^2\Big)^{1/2}
         \Big(\pi\sum_j|g_j|^2\|Z_{:,j}\|^2\Big)^{1/2}\\
 &\le\ct(T/\rho)^{3/2}d^{-.499}=\ct d^{-.034}.
\end{align*}

For the last term, \(\|P_g E^{(2)}\|\le\ct T\) by
\eqref{tests:root} and \eqref{screen:mom}, whence
\[
 \|P_g E^{(2)}Z^{\circ2}P_g\|\le\ct (T/\rho)d^{-.4}.
\]
Testing on fixed unit vectors and using \eqref{bridge:mixedbound}
on the left gives
\[
 \big\|T'\pi[A_{\mathrm{mix}} P_g E^{(2)} Z^{\circ2}P_g]\big\|
 \le \ct d^{-.09}\big(\|\mathcal P\|+\ct d^{-.189}\big).
\]
A discarded right endpoint again costs \(d^{-N_0/2}\) in
mean norm. For the discarded middle index we need the estimate
on the random vector \(A_{\mathrm{mix}}^*f\) itself. Cauchy--Schwarz
on each column gives
\[
 \pi\|P_{J\setminus L} A_{\mathrm{mix}}^* f\|^2
  \le \ct\rho^{-2}\pi\sum_{k\in J\setminus L}\sum_{i\in J}
                                |f_i|^2|Q_{ik}|^2
  \le \ct\rho^{-2}T^{-1}d^{-N_0}.
\]
Here \(Q\) and \(f\) are fixed under \(\pi\). By
\eqref{bridge:rankone}, \eqref{bridge:opticalbound} and
\eqref{screen:mom}, we have
\[
 \|A_{\mathrm{mix}}\|\le\|Q\|\|Z\|\le\ct\rho^{-2},\quad
 \|E^{(2)}\|\le\ct T\rho^{-2},\quad
 \|Z^{\circ2}\|\le\ct\rho^{-2}.
\]
The two Schur products are compressions of tensor products.
The discarded right and middle terms therefore contribute at most
\[
 \ct T'T\rho^{-4}d^{-N_0/2}
       \big(\rho^{-2}+\rho^{-1}T^{-1/2}\big)
 \le\ct\rho^{-6}d^{-N_0/2}=o(d^{-2}),
\]
since \(T\ge\rho\) and \(N_0=200(A+121)\).
Finally \(T'Q\circ Z_{\mathrm{av}}=T'\pi A_{\mathrm{mix}}\) differs from
\(\mathcal P\) in norm by at most \(\ct d^{-.189}\).
Thus \eqref{bridge:productidentity} yields
\[
 (1-\ct d^{-.09})\|\mathcal P\|
 \le \ct\big(d^{-.189}+d^{-.09}+d^{-.034}+d^{-2}\big).
\]
The coefficient on the left exceeds \(1/2\) for all sufficiently
large \(d\), proving the last assertion of
\eqref{bridge:phaseclaims}.
\end{proof}

\subsection{Outward maps on lattice spheres}\label{bridge:shells}

For local estimates we use graph distance. All radii in the next
construction are fixed before \(d\) is chosen. The sphere
estimates and the local reconstruction hold for any fixed
integer cutoff \(R\), with \(N\) large enough to embed the
balls. For the probability estimates on the spheres we return to
the unconditional fair product law of \(X\). The estimates will apply to masks depending
on the history through deterministic inclusions.

Write \(S_j(x)\) for the sphere of
radius \(j\) about \(x\).  In a calculation at a single center suppress
\(x\) and put
\[
       \mathsf A_j=-K_{S_{j+1},S_j},\qquad
       \mathsf D^{\,X}(z)=\ind_{\{X_z=-1\}} .
\]
For any mask \(\mathsf D\) with values in \(\{0,1\}\) let
\(\mathsf D_j\) denote its restriction to \(S_j\), and put
\begin{equation}\label{bridge:defect}
\begin{aligned}
 \mathcal M(\mathsf D)
    &=\left\{z:\sum_{w\in N(z)}\mathsf D(w)<d/2\right\},\\
 \mathsf Q_j(\mathsf D)
    &=\mathsf A_j^*\mathsf D_{j+1}\mathsf A_j
                   +P_{\mathcal M(\mathsf D)\cap S_j}.
\end{aligned}
\end{equation}
The added projection records a small set of coordinates that can
be left as undetermined sources in the outward recursion.

\paragraph{Commutator and trace estimates.}
The exact dimensional bounds needed here are
\begin{equation}\label{bridge:commutator}
   (1-3j/(2d))I\preceq \mathsf A_j^*\mathsf A_j
                             \preceq(j+1)I .
\end{equation}
The upper bound follows from the counts of at most \(j+1\) inward
and \(2d\) outward neighbors.  On one axis let
\(U e_0=e_{-1}+e_1\) and \(U e_s=e_{s+\operatorname{sgn}s}\) for
\(s\ne0\).  Then
\[
 U^*U-UU^*=2P_{\{0\}}-e_1e_{-1}^*-e_{-1}e_1^*
                 \succeq 2P_{\{0\}}-P_{\{1\}}-P_{\{-1\}} .
\]
Distinct coordinate operators commute with one another and with one
another's adjoints.  The corresponding commutator for
\((2d)^{-1/2}\sum_{\ell=1}^d U_\ell\) restricted to \(S_j\) has
left side \(\mathsf A_j^*\mathsf A_j-\mathsf A_{j-1}\mathsf A_{j-1}^*\),
where \(\mathsf A_{-1}=0\).  There are at most \(j\) nonzero
coordinates, proving the lower bound.

For \(0\le j<R\) let
\(v_z=\mathsf A_j^*e_z,\ \mathsf B_z=v_z v_z^*\) for \(z\in S_{j+1}\).
Since \(\|v_z\|^2\le(j+1)/(2d)\),
\[
 \sum_z\mathsf B_z^2\preceq \frac{j+1}{2d}\mathsf A_j^*\mathsf A_j
                       \preceq\frac{(j+1)^2}{2d}I .
\]
For independent fair signs \(\epsilon_z\) and every integer \(k\ge1\),
\begin{equation}\label{bridge:tracemoment}
 \E\Tr\left(\sum_z\epsilon_z \mathsf B_z\right)^{2k}
       \le |S_j|(2k-1)!!\,\left\|\sum_z \mathsf B_z^2\right\|^k .
\end{equation}
Indeed all matrix entries of the factors \(\mathsf B_z\) are
nonnegative. Thus each product in the trace expansion has a
nonnegative trace, and replacing \(\epsilon_z\) by independent
standard real Gaussians \(g_z\) can only increase the moment.
For \(Y_g=\sum_z g_z\mathsf B_z\), Gaussian integration by parts
gives
\[
 \E\Tr Y_g^{2k}
 =\sum_{u=0}^{2k-2}\E\sum_z
       \Tr\big(\mathsf B_z Y_g^u\mathsf B_z Y_g^{2k-2-u}\big).
\]
In the eigenbasis of \(Y_g\) let \(\lambda_i\) denote its
eigenvalues. For \(k>1\), \(w=u/(2k-2)\), symmetry gives
\begin{align*}
 \Tr\big(\mathsf B_z Y_g^u\mathsf B_z Y_g^{2k-2-u}\big)
 &\le\sum_{i,j}|(\mathsf B_z)_{ij}|^2
      \big(w|\lambda_j|^{2k-2}+(1-w)|\lambda_i|^{2k-2}\big)\\
 &=\Tr(\mathsf B_z^2Y_g^{2k-2}).
\end{align*}
Hence the moment is at most
\((2k-1)\|\sum_z\mathsf B_z^2\|\E\Tr Y_g^{2k-2}\).
The case \(k=1\) follows by direct expansion. This proves
\eqref{bridge:tracemoment} by
induction. The moment bound for \(k=\lfloor c_{R,\alpha}d\rfloor\)
gives
\[
 \PP\left(\left\|\sum_z\epsilon_z \mathsf B_z\right\|>\alpha\right)
 \le (2d)^R\left(\frac{k(j+1)^2}{\alpha^2 d}\right)^k
 \le e^{-c d}
\]
for any fixed \(\alpha>0\) by choosing \(c_{R,\alpha}>0\)
sufficiently small. Deleting the diagonal increases the operator
norm by at most a factor of two. For the part remaining after
this deletion we can improve the exponent.

\begin{lemma}\label{bridge:offtail}
For \(j<R\) and any fixed \(\alpha>0\), put
\[
 Y=\off\big(\mathsf A_j^*(\mathsf D^{\,X}_{j+1}-I/2)
                                  \mathsf A_j\big).
\]
Then \(\PP(\|Y\|>\alpha)\le e^{-c_{\alpha,R}d^2}\).
\end{lemma}

\begin{proof}
Let \(s=(\|Y\|-\alpha/2)_+\) and let \(s^{[z]}\) denote the value
after flipping \(X_z\).  By \eqref{bridge:tracemoment} and the
deterministic bound \(\|Y\|\le \ct_R\), one has \(\E s\le \ct_R e^{-cd}\).
When \(s>0\), take a real unit eigenvector \(u\) of \(Y\) for an
eigenvalue of modulus \(\|Y\|\).  Two distinct inner sites have at
most two common outer neighbors.  Every row has at most \(\ct_R d\)
nonzero entries, each of modulus at most \(\ct/d\).  The eigenvector
equation gives \(\|u\|_\infty\le \ct_{\alpha,R}d^{-1/2}\).
Using the same unit vector as a test after flipping a sign gives
\begin{align*}
 (s-s^{[z]})_+
     &\le |u^*\off(\mathsf B_z)u|\le \ct_R b_z,\qquad
 b_z=\frac1{2d}\sum_{w\in S_j\cap N(z)} |u_w|^2,\\
 \max_z b_z&\le \ct_{\alpha,R}d^{-2},\qquad \sum_z b_z\le 1.
\end{align*}
When \(s=0\) every positive difference vanishes.  Thus
\(\sum_z (s-s^{[z]})_+^2\le \ct_{\alpha,R}d^{-2}\) pointwise.

Apply \eqref{tests:entropy} on the signs of the outer sphere.
If \(\varphi(t)=\log\E e^{ts}\), then for \(t>0\)
\[
 \left(\frac{\varphi(t)}t\right)'
 \le \frac{\E[e^{ts}\sum_z(s-s^{[z]})_+^2]}{2\E e^{ts}}
 \le \ct_{\alpha,R}d^{-2}.
\]
Since \(\varphi'(0)=\E s\), exponential Markov gives
\[
 \PP(\|Y\|>\alpha)
 \le\exp\left(\ct_{\alpha,R}t^2/d^2-t(\alpha/2-\E s)\right).
\]
For large \(d\) we have \(\E s\le\alpha/4\), so we can take
\(t=\alpha d^2/(8\ct_{\alpha,R})\).
\end{proof}

\paragraph{Enlargements of the set of observed coordinates.}
The deficient projection in \eqref{bridge:defect} decreases
when more outer coordinates are retained. We give the margins
for two successive changes of mask.
\begin{proposition}\label{bridge:visible}
For a fixed neighborhood of a prescribed center, except on a true
sign event of probability at most \(e^{-c d^{11/10}}\), the following
statements hold simultaneously.  The neighborhood can be any fixed
ball, with its fixed enlargement to include the relevant spheres
and neighbors.
\begin{enumerate}[label=(\alph*)]
 \item The count of \(\mathcal M(\mathsf D^{\,X})\) in the
 enlarged ball is at most \(d^{.1}\).
 \item For every required center and \(0\le j<R\),
 \(\mathsf Q_j(\mathsf D^{\,X})\succeq (3/16)I\).
 \item Every mask \(\mathsf D^1\ge\mathsf D^{\,X}\) has the same
 count bound and \(\mathsf Q_j(\mathsf D^1)\succeq I/8\).
\end{enumerate}
Moreover, deterministically, if the count bound and the \(I/8\)
test hold for a given \(\mathsf D^1\), then for every
\(\mathsf D^2\ge\mathsf D^1\) the count bound holds and
\(\mathsf Q_j(\mathsf D^2)\succeq I/10\) on those spheres.
Events used for the exceptional probability depend only on true
signs in the enlarged ball with one extra neighbor layer.  In
particular the bounds multiply for disjoint such supports.
\end{proposition}

\begin{proof}
Take \(k=\lfloor d^{.1}\rfloor+1\) distinct prescribed sites.  At each
one delete from its neighbor list all neighbors shared with any
of the others.  At most \(2(k-1)\) entries are deleted.  The remaining
lists are disjoint and each has length at least \(2d-2k\).  On each
list the probability of at most \(d/2\) low signs is at most \(e^{-cd}\),
by exponential Markov with \(t>0\) small, as in the proof of Lemma~\ref{cut:color}. Taking the product
over the disjoint lists and allowing all choices in a fixed ball
of radius \(H\), we obtain
\[
 (\ct_H d^H)^k e^{-ckd}\le e^{-c' d^{11/10}},
\]
which proves (a).

For (b) use Lemma~\ref{bridge:offtail} with \(\alpha=1/32\).
The nonrandom off-diagonal part
\(\tfrac12\off(\mathsf A_j^*\mathsf A_j)\) is bounded below by
\(-\ct_R I/d\) by \eqref{bridge:commutator} and the diagonal upper
bound one.  At an inner site outside the deficient set the diagonal
is at least \(1/4-j/(2d)\) since at most \(j\) low neighbors point
inwards.  On the deficient set the added unit projection suffices.
The resulting lower bound is
\(1/4-j/(2d)-1/32-\ct_R/d\ge3/16\).
For a fixed enlarged neighborhood of radius \(H\), the failure
probability for (b) is at most
\(\ct_H R d^H e^{-c_Rd^2}\). This can be added to the cost of (a).

For each enlargement \(\mathsf D'\ge\mathsf D\) the deficient set
shrinks.  Split the inner sphere into \(F=\mathcal M(\mathsf D)\cap S_j\)
and its complement.  On the complementary principal block the
old lower bound is preserved.  On \(F\) the new diagonal, including
its new projection, is at least \(1/4-j/(2d)\).  The sum of absolute
off-diagonal entries within \(F\) in each row is at most \(\ct d^{-.9}\).
The cross block has at most \(d^{.1}\) rows, each of Euclidean norm
at most \(\ct_R d^{-1/2}\).  Its norm is at most \(\ct_R d^{-.45}\).
More precisely, a previous lower bound \(b_1 I\) becomes at
least
\[
 \left(\min\{b_1,1/4-j/(2d)-\ct d^{-.9}\}
                         -\ct_R d^{-.45}\right)I .
\]
Using this first for \(b_1=3/16\), then for \(b_1=1/8\),
proves both claims. The event we used was specified entirely
in terms of the true signs before the choices of masks.
\end{proof}

For the initial state let \(V\subseteq U_0\) denote the sites at
which the terminal values are to be installed. The two masks are
\begin{equation}\label{bridge:visiblemasks}
 \mathsf D^1(z)=\ind_{\{z\notin U_0\ \text{or}\ X_z=-1\}},
 \qquad
 \mathsf D^2(z)=\ind_{\{z\notin V\ \text{or}\ X_z=-1\}},
 \qquad V\subseteq U_0 .
\end{equation}
Thus \(\mathsf D^{\,X}\le\mathsf D^1\le\mathsf D^2\), and
both masks can be evaluated using only the known signs on \(U_0\).
The first is tested at \(I/8\). The deterministic assertion gives
the test at \(I/10\) for the second mask even when the choice of
\(V\) uses the outcome of the first test.

\subsection{Reconstruction of a value by outward recursion}
\label{bridge:localest}

Let \(U'\) be a set of sites whose values are to be estimated.
Write \(Y=\Lambda\setminus U'\) and
\(\mathsf D(z)=\ind_{\{z\in Y\ \text{or}\ X_z=-1\}}\).
In this construction low and high refer to \(X_z=-1\) and
\(X_z=1\), respectively. Write
\(\mathcal M=\mathcal M(\mathsf D)\) for the deficient set.
We assume \(\mathsf Q_j(\mathsf D)\succeq I/10\) at the centers
and levels used. For a vector \(u\) let
\begin{equation}\label{bridge:source}
         f=(K-E+y)u,\qquad
         b_z'=|f_z|+\ind_Y(z)\sqrt{h_z/T}\,|u_z|.
\end{equation}
In the definition of \(b_z'\) the second term is zero off \(Y\).
On \(Y\) suppose \(h_z\ge c_3 T\) and \(|y_z|^2\le \ct h_z/T\).
On \(U'\) suppose \(|y_z-E|\ge c_3>0\) everywhere and
\(|y_z|\le\ct\) on low sites. These two conditions on \(U'\)
hold for the true diagonal \(D\) and also for reports
\(\mu_z=X_z\sqrt{1-t_z}\) with \(0<t_z\le\rho_0\) and cavity
in the fixed compact domain. In fact, for a low report
\(|y_z|\le\ct t_z\) while \(|E|\ge e_1\). For a high report,
\begin{equation}\label{bridge:reciprocal}
       \frac{1}{y_z}
       =\frac1{b(1+\mu_z)}
          +\frac{1-\mu_z}{(1+\mu_z)\kappa_z},
\end{equation}
so \(|1/y_z|\le b^{-1}+\ct t_z\) and \(|y_z|\ge 2e_*+1\)
after increasing the fixed lower bound for \(a\) if necessary.

For \(x\in U'\) use the equation at the center first,
\[
 u_x=\frac{f_x-K_{x,S_1}u_{S_1}}{y_x-E}.
\]
For \(1\le j<R\) let
\(L_j=\mathsf Q_j(\mathsf D)^{-1}\mathsf A_j^*\mathsf D_{j+1}\).
On \(S_{j+1}\) the equation reads
\[
 \mathsf A_j u_{S_j}
   =(y-E)_{S_{j+1}}u_{S_{j+1}}-\mathsf A_{j+1}^*u_{S_{j+2}}
                -f_{S_{j+1}}.
\]
Since \(L_j\mathsf A_j=I-\mathsf Q_j(\mathsf D)^{-1}
P_{\mathcal M\cap S_j}\), we obtain
\begin{equation}\label{bridge:recursion}
\begin{aligned}
 u_{S_j}={}&L_j\big[(y-E)_{S_{j+1}}u_{S_{j+1}}
                    -\mathsf A_{j+1}^*u_{S_{j+2}}-f_{S_{j+1}}\big]\\
       &+\mathsf Q_j(\mathsf D)^{-1}
                              P_{\mathcal M\cap S_j}u_{S_j}.
\end{aligned}
\end{equation}
In \eqref{bridge:recursion} we leave the last term unexpanded.
At a site \(z\in Y\) we can include both \(u_z\) and
\((y_z-E)u_z\) in the source, since
\[
 (1+|y_z-E|)|u_z|\le\ct\sqrt{h_z/T}\,|u_z|\le \ct b_z' .
\]
The other diagonal actions in \(L_j\) are bounded since this map
annihilates the high sites in \(U'\). Starting at \(j=1\), stop each
branch when it first reaches level \(l\) or \(l+1\) for a given
\(2\le l\le R\). Including values at endpoints in \(Y\) in the
source gives an expansion with coefficients \(\mathsf U,\mathsf V\)
and error \(\mathfrak e\) satisfying
\begin{equation}\label{bridge:rowexpansion}
\begin{aligned}
 u_x&=\sum_{\substack{z\in U'\\|z-x|_1\in\{l,l+1\}}}\mathsf U_{xz}u_z
       +\sum_{\substack{z\in\mathcal M\cap U'\\1\le |z-x|_1<l}}
                     \mathsf V_{xz}u_z + \mathfrak e_x,\\
 |\mathsf U_{xz}|+|\mathsf V_{xz}|&\le \ct_R d^{-|z-x|_1/2},\\
 |\mathfrak e_x|&\le \ct_R\sum_{z\in B_{l+1}(x)}d^{-|z-x|_1/2} b_z'.
\end{aligned}
\end{equation}
The two matrices are zero outside their indicated supports.
In particular \(\mathsf V_{xx}=0\), including when the center is deficient.

To prove the coefficient bounds, translate the center to zero
and fix the endpoint \(z\). Use the weight
\[
        W_z(v)=(c_R\sqrt d)^{\sum_{i:\ z_i\ne0}|v_i|}.
\]
Conjugation by this weight or its inverse changes
\(\mathsf A_j,\mathsf A_j^*\) by operators of norm at most
\(\ct_R(c_R+d^{-1/2})\).  Only the axes in the support of \(z\) change
an entry, and there are at most \(2(R+1)\) such entries per row
or column.  By \eqref{bridge:commutator} the change of the
masked Gram has the same order.  Both the mask and the deficient
projection commute with the weight. Choose \(c_R>0\) small
and then \(d\) large so that the perturbation of
\(\mathsf Q_j(\mathsf D)\) has norm at most \(1/20\).
As \(\|\mathsf Q_j(\mathsf D)^{-1}\|\le10\), the conjugated
inverse has norm at most \(20\). Each branch of the recursion,
including the starting row and excluding the scalar source at
its endpoint, is now a product of \(O_R(1)\) factors of bounded
norm after conjugation. Thus for its coefficient matrix \(M\),
\[
 |M_{0z}|\le \frac{W_z(0)}{W_z(z)}
          \|W_z^{-1} M W_z\|
          \le\ct_R(c_R\sqrt d)^{-|z|_1}.
\]
There are at most \(\ct_R\) branches, proving
\eqref{bridge:rowexpansion}.

\subsection{A local estimate on a prescribed support}\label{bridge:localtrue}

In this subsection \(H=K+D\) denotes the true normalized operator
on the torus. We keep the mask equal to one outside the prescribed
support. This allows us to use equations on that complement without
knowing its potential values.

\begin{proposition}\label{bridge:localprop}
Let \(s\ge100\), \(R\ge100s\) be fixed integers, and let
\(U'=\mathscr A\sqcup\mathscr D\). Use the mask
\(\mathsf D(z)=\ind_{\{z\notin U'\ \text{or}\ X_z=-1\}}\).
Fix \(x_0\) and assume the following bounds at all
\(x\in B_{20R}(x_0)\), with \(\mathsf Q_j\) centered at \(x\).
\begin{equation}\label{bridge:smallcounts}
\begin{gathered}
   |\mathscr A\cap B_{20R}(x)|\le \ct_R d^{R/100},\qquad
   |\mathscr D\cap B_{2s}(x)|\le \ct_R d^{s/100},\\
   |\mathcal M\cap B_{50R}(x_0)|\le d^{.1},\qquad
                  \mathsf Q_j(\mathsf D)\succeq I/10
                         \quad(0\le j<R).
\end{gathered}
\end{equation}
For every vector supported on \(U'\),
\begin{equation}\label{bridge:localbound}
 |u_{x_0}|\le d^{-R/4}\max_{B_{20R}(x_0)}|u|
              +d^{5R}\max_{B_{20R}(x_0)}|(H-E)u|.
\end{equation}
All values of the potential needed to apply this test are known
once \(X\) is known on \(U'\).
\end{proposition}

\begin{proof}
For \(x_0\notin U'\) the left side vanishes. Otherwise use
\(y=D\) on \(U'\) and, for instance, \(y=-\ii T\) on its
complement. The vanishing of \(u\) there ensures that
\(f=(H-E)u\) and \(b'=|f|\) in \eqref{bridge:source}.
Move every deficient site of \(U'\) in the region into the long
class \(\mathscr A\).  Its count bound changes by a constant factor
only.  Use \eqref{bridge:rowexpansion} at length \(R\) for the long
class, and at length \(s\) for the short class \(\mathscr D\).
In the proof we abbreviate the classes by subscripts \(a,d\) and
use \(m\) for the deficient endpoints.  All row sums below are sums
of absolute values.

Put \(n=\lceil4R/s\rceil\).  From a long center expand only short
endpoints further, until reaching a long endpoint, a deficient
source, an ordinary source, or completing \(n\) short steps.
Writing \(x\) for the starting long site, these paths stay in
\(B_{7R}(x)\) since \(R+1+(n+1)(s+1)<7R\).
All estimates below for such an \(x\) are used only when
\(B_{7R}(x)\subset B_{20R}(x_0)\).

The row sums of \(\mathsf U_{aa},\mathsf U_{dd}\) are at most \(\ct_R d^{-.49R}\) and
\(\ct_R d^{-.49s}\).  The first step to short endpoints costs at most
\(\ct_R d^{R/2+1}\) by counting the entire sphere.  Thus the terms
with \(n\) successive short-to-short steps cost at most
\(\ct_R d^{R/2+1-.49ns}\le\ct_R d^{-R}\).
For \(0\le k<n\), a more useful estimate for the returns is
\begin{align}
 \sum_z (|\mathsf U_{ad}|\,|\mathsf U_{dd}|^k\,|\mathsf U_{da}|)_{xz}
        &\le \ct_R d^{-.49R-.49(k+1)s},\label{bridge:reversea}\\
 \sum_z (|\mathsf U_{ad}|\,|\mathsf U_{dd}|^k\,|\mathsf V_{dm}|)_{xz}
        &\le \ct_R d^{-R/2-ks/2-1/2+(k+1)s/100+.1}
          \le \ct_R d^{-.48R}. \label{bridge:reversem}
\end{align}
Here \(|\cdot|\) inside a matrix product is entrywise modulus.
For \eqref{bridge:reversea} first choose the long endpoint, in
at most \(\ct_R d^{R/100}\) ways.  Working backwards from it gives
at most \(\ct_R d^{s/100}\) choices of the preceding short site at
each step.  Multiply by the coefficient bounds of
\eqref{bridge:rowexpansion}.  For \eqref{bridge:reversem} choose
one of at most \(d^{.1}\) deficient endpoints and count backwards
in the same order.  Its last edge has length at least one.  This
avoids a product of the unrestricted row sums for a long step
and a short step.

The ordinary source in a length-\(l\) row has coefficient sum
at most \(\ct_R\sum_{h=0}^{l+1}(2d)^h d^{-h/2}\le\ct'_R d^{(l+1)/2}\).
The sum over direct and indirect sources is therefore at most
\[
 \ct_R\left(d^{(R+1)/2}
       +d^{R/2+1+(s+1)/2}\sum_{k=0}^{n-1}(\ct_R d^{-.49s})^k\right)
 \le\ct'_R d^{2R}.
\]
The deficient terms met directly in the long row remain, giving
\begin{equation}\label{bridge:longrec}
 |u_x|\le \ct_R\left(d^{-.44R}\max_{B_{7R}(x)}|u|
                    +d^{2R}\max_{B_{7R}(x)}|f|\right)
                     +\sum_{z\in\mathcal M\cap U'}|\mathsf V_{xz}|\,|u_z|.
\end{equation}
There is no self term, so by \eqref{bridge:smallcounts},
\[
 \sum_z d^{|x-z|_1/4}|\mathsf V_{xz}|
 \le \ct_R d^{.1}d^{-1/4}\le 1/2 .
\]
Every such endpoint is itself long.  Iterate \eqref{bridge:longrec}
only along these last terms and stop when the accumulated length
first reaches \(2R\).  Each step has positive length, so there are
at most \(2R\) steps and the accumulated length is below \(3R\).
The sum of the absolute terminal coefficients is at most
\(d^{-2R/4}\sum_{k=1}^{2R}2^{-k}\le d^{-R/2}\).
The other coefficients in \eqref{bridge:longrec} are multiplied
by at most \(\sum_{k\ge0}2^{-k}=2\) upon replacing \(B_{7R}(x)\)
by \(B_{10R}(x)\).

If \(x_0\) is short, first expand short rows for at most \(n\) steps
or up to the first long endpoint.  Their surviving short tail
costs at most \(\ct_R d^{-R}\).  The total coefficient sum reaching
long endpoints, including the deficient sources, is at most
\(\ct_R d^{s/2+1}\) by the geometric sum for \(\mathsf U_{dd}\).
At these endpoints use the long estimate. Each extended path
stays in \(B_{20R}(x_0)\), since
\(n(s+1)+10R<20R\). For \(s\le R/100\), the coefficient
bounds, including the initial short steps, are at most
\begin{align*}
 \ct_R\big(d^{-R}+d^{s/2+1}(d^{-.44R}+d^{-R/2})\big)
      &\le d^{-R/4} &&\text{on }\max |u|,\\
 \ct_R\big(d^{(s+1)/2}+d^{s/2+1+2R}\big)
      &\le d^{5R} &&\text{on }\max |f|.
\end{align*}
This proves \eqref{bridge:localbound}.
\end{proof}

\subsection{A weighted estimate on the sites to be installed}
\label{bridge:install}

\paragraph{Scale hierarchy guide.}
We now use \(R=l_A\) and the lengths and counts of
\eqref{screen:radii}, so \(l_D\le R/100\) and \(K_\nu=l_\nu/100\).
For \(\nu=A,D\) we use the powers and radii
\begin{equation}\label{bridge:countparams}
 s_\nu=\lceil5000K_\nu\rceil,\qquad
 R_\nu=2s_\nu(l_\nu+1),\qquad L_*=10^5(R_A+R_D+R+A+1).
\end{equation}
The point of the larger radii is to allow closed walks of
length \(2js_\nu\) for every \(j\le l_\nu+1\), so that
\(K_\nu/(2s_\nu)\le\varepsilon\). These are all fixed lengths,
with \(R_D<10^{12}\) and \(R_A\) possibly much larger.

Use the classes \(\mathscr C_A=\mathscr A_0\) and
\(\mathscr C_D=\mathscr D_0\) of Proposition~\ref{screen:counts}.
To install \(V\subseteq U_0\) we impose the following tests at
each site of \(V\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item At every center \(x\) within distance \(10(R+1)\) of the site,
require
 \begin{equation}\label{bridge:bigcounts}
        |\mathscr C_\nu\cap B_{R_\nu}(x)|
                        \le \ct_R d^{K_\nu}\qquad(\nu=A,D).
 \end{equation}
\item Require at most \(d^{.1}\) sites of
\(\mathcal M(\mathsf D^1)\) within \(L_*/4\) of the site,
and \(\mathsf Q_j(\mathsf D^1)\succeq I/8\) for \(0\le j<R\)
at the centers in the first test.
\end{enumerate}
Failure of the second test implies a true-sign event supported in
the \(L_*\)-ball, of probability at most \(e^{-c d^{11/10}}\)
by Proposition~\ref{bridge:visible}, uniformly over the choices
of the list of read sites. The first test involves that actual
list. The estimates continue to hold if we omit any sites from
\(V\), since the tests use all of \(U_0\).
Write \(B_0=U_0\setminus V\).

\begin{lemma}[Weighted observation on the installed sites]
\label{bridge:weightedobs}
Suppose the two tests hold on \(V\) and \(h_i=-\Im y_i\ge0\) there.
Consider either of the following choices of \(U'\) and \(Y\),
with the diagonal conditions of \eqref{bridge:source} on the
whole of \(U'\) and \(Y\), respectively.
\begin{enumerate}[label=(\roman*)]
 \item Take \(U'=U_0\), \(Y=J\) and \(\mathsf D=\mathsf D^1\),
 with \(h_i\ge c_3\rho_0\) on \(B_0\).
 \item Take \(U'=V\), \(Y=J\cup B_0\) and \(\mathsf D=\mathsf D^2\).
\end{enumerate}
In particular the source conditions at height \(T\) are imposed
on all of \(J\), including any of its sites that have been frozen.
Then for any vector \(u\),
\begin{equation}\label{bridge:weightedobseq}
 \|(1+|y|)u_V\|\le \ct d^{8\varepsilon}
         \left(\|(K-E+y)u\|+
                      T^{-1/2}\|\sqrt h\,u_{V^c}\|\right).
\end{equation}
In particular the inverse exists, even if some \(h_i\) vanish
on \(V\), and
\begin{equation}\label{bridge:strongctbase}
     \|G\|\le
       \begin{cases}
        \ct/\rho_0 &\text{in case (i)},\\
        \ct d^{16\varepsilon}/T &\text{in case (ii)} .
       \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
In case (ii) apply the deterministic second enlargement of
Proposition~\ref{bridge:visible} to the masks in
\eqref{bridge:visiblemasks}.  The
sites in \(B_0\) may now even have a different sign because their
diagonal actions are treated as sources.  Promote
\(\mathcal M\cap U'\) to the long class.  This preserves
\eqref{bridge:bigcounts} up to a fixed factor, including at
new long centers.  We apply the count tests on the original
list also when \(U'\) is smaller.

Let \(F_\nu\) consist of the centers in class \(\nu\) within
\(10(R+1)\) of \(V\), after promoting the deficient sites.
At each \(x\in F_A\) the new long sites in \(B_{R_A}(x)\)
are counted in the \(L_*/4\)-ball of some point of \(V\)
since \(R_A+10(R+1)<L_*/4\). For \(\mathsf A=-K\), which has
nonnegative entries, and \(0\le j\le l_\nu+1\) we claim
\begin{equation}\label{bridge:walk}
                  \|P_{F_\nu}\mathsf A^j\|\le \ct_R d^\varepsilon .
\end{equation}
In fact, a closed walk of length \(2r\) uses at most \(r\)
coordinate axes. The factor \((2d)^{-r}\) from the entries of
\(\mathsf A\) compensates the at most \(\ct_r d^r\) choices of the axes
and their order and signs. Consequently
\[
 (\mathsf A^{2r})_{xx}\le\ct_r,\qquad
 |(\mathsf A^{2r})_{xz}|\le\sqrt{(\mathsf A^{2r})_{xx}(\mathsf A^{2r})_{zz}}\le\ct_r.
\]
For \(r=js_\nu\) the nonzero entries of each row in the principal
block on \(F_\nu\) lie in \(B_{R_\nu}(x)\). By Jensen's inequality
in the spectral measure of \(\mathsf A\), followed by the row and column
sum bound from \eqref{bridge:bigcounts}, a unit vector \(g\)
supported on \(F_\nu\) satisfies
\[
 \|\mathsf A^j g\|^{2s_\nu}
 \le\langle g,\mathsf A^{2js_\nu}g\rangle\le\ct_R d^{K_\nu}.
\]
Taking roots and passing to adjoints proves \eqref{bridge:walk}.
Any matrix with rows in \(F_\nu\), range \(l_\nu+1\), and
entries bounded by \(\ct_R d^{-|x-z|_1/2}\) in modulus is dominated
entrywise in absolute value by
\(\ct'_R\sum_{j=0}^{l_\nu+1}P_{F_\nu}\mathsf A^j\), using one shortest
path per pair. The operator norm bound \(\ct_R d^\varepsilon\)
therefore holds even with absolute values on all entries.

Put \(V^+=U'\cap B_1(V)\).  Apply \eqref{bridge:rowexpansion}
to its sites, using \(l_A\) or \(l_D\) according to the class, and
expand the unknown terms for seven successive steps. A row
at the end of a prefix of length \(j<7\) has distance at most
\(1+j(R+1)<10(R+1)\) from \(V\). Its count and Gram tests
are available, and its \(R_\nu\)-ball lies within \(L_*/4\)
of the original point of \(V\). Each step, of
type \(\mathsf U\) or \(\mathsf V\) in \eqref{bridge:rowexpansion}, has norm at
most \(\ct_R d^\varepsilon\) by \eqref{bridge:walk}.  The same
holds for the ordinary source map on \(b'\).  We record the
smaller factors that occur in seven steps, again using subscripts
\(a,d,m\) for long, short and deficient sites.

\begin{itemize}
\item The row and column sums of a same-class \(\mathsf U\) step are at
most \(\ct_R d^{-l_\nu/2+K_\nu}\).  For a column with an untested
endpoint, take any tested predecessor.  Its ball of radius
\(2(l_\nu+1)\) contains every possible predecessor.
\item The row and column sums of \(|\mathsf U_{ad}||\mathsf U_{da}|\) are at
most \(\ct_R d^{-(R+l_D)/2+K_A+K_D}\).  From either end the other
long endpoint has at most \(\ct_R d^{K_A}\) choices. Indeed,
all candidate starting sites for a given final site lie within
\(2(R+l_D+2)\le R_A\) of any one of them. After fixing both
endpoints, count the intermediate short sites backwards from the
short step, in at most \(\ct_R d^{K_D}\) ways. If a final site
has not been tested, center the count for the preceding short
sites at one possible predecessor and take a ball of radius
\(2(l_D+1)\). Thus any three consecutive \(\mathsf U\) steps
contain a subproduct of norm at most \(\ct_R d^{-.4}\), as
do two starting from a long site. Indeed, in the absence of a
same-class step the classes alternate, so a long--short--long
subsequence occurs.
\item Consecutive \(\mathsf V\) steps have the second step from
\(\mathcal M\) to \(\mathcal M\).  Both row and column sums of
that step are at most \(\ct_R d^{-.4}\) by the local count and
the absence of self terms.  If exactly one \(\mathsf U\) separates two
\(\mathsf V\) steps, it starts at a deficient long site.  It either
reaches another long site, or is followed by \(\mathsf V_{dm}\).  For
the latter product, restricted to deficient starting sites,
the row and column sums are at most
\(\ct_R d^{-R/2-1/2+K_D+.1}\).  There are at most \(d^{.1}\)
choices for the deficient site at the other end, and for
fixed endpoints the short sites lie within distance \(l_D+1\)
of the last one. As above, a ball of twice this radius about one
of the possible short sites suffices for the count. Two or more
intervening \(\mathsf U\) steps give the preceding estimate
starting at a long site.
\end{itemize}

Every seven-step product therefore has norm at most
\(\ct_R d^{-.4+6\varepsilon}\). With at most one occurrence of
\(\mathsf V\) there are three consecutive \(\mathsf U\) steps.
Otherwise two successive occurrences of \(\mathsf V\) give the
last case above. For the ordinary sources the sum of norms is
bounded by
\(\sum_{j=1}^7\ct_R^j d^{j\varepsilon}\le\ct'_R d^{7\varepsilon}\),
including the last step to the source. Since
\(-.4+6\varepsilon=-.3994<-1/3\), it follows that
\begin{equation}\label{bridge:seven}
  \|u_{V^+}\|
    \le \ct_R d^{7\varepsilon}
        \left(\|f\|+T^{-1/2}\|\sqrt h\,u_Y\|\right)
                    +\ct_R d^{-1/3}\|u_{U'}\|.
\end{equation}
The term \(\ct_R d^{-1/3}\|u_V\|\) is absorbed into the left
side since \(V\subseteq V^+\). In case (i), the part on \(B_0\)
is bounded by
\[
 \ct_R d^{-1/3}\rho_0^{-1/2}\|\sqrt h\,u_{B_0}\|
 =\ct_R d^{-1/3+.155}T^{-1/2}\|\sqrt h\,u_{B_0}\|.
\]
In case (ii) the entire last term has already been absorbed.
Only \(V^+\) and \(Y\) can enter the hopping term at \(V\).
As \(\|P_VK\|\le\ct_R d^\varepsilon\) by \eqref{bridge:walk},
\[
 \|y u_V\|\le\|f\|+|E|\,\|u_V\|
           +\ct_R d^\varepsilon(\|u_{V^+}\|+\|u_Y\|).
\]
Using \(h_Y\ge c_3 T\) proves \eqref{bridge:weightedobseq}.

Finally \(\|\sqrt h\,u\|^2=-\Im\langle u,f\rangle\le\|u\|\|f\|\).
In case (i), \(d^{8\varepsilon}/\sqrt T\le1/\sqrt{\rho_0}\),
and in case (ii) \(h\ge c_3T\) on \(V^c\). We deduce
\[
 \|u\|\le\ct_R d^{8\varepsilon}\|f\|
 +\ct_R\sqrt{\|u\|\|f\|}\,
 \begin{cases}
    \rho_0^{-1/2}&\text{in case (i)},\\
    d^{8\varepsilon}T^{-1/2}&\text{in case (ii)}.
 \end{cases}
\]
Bounding the product by \(\|u\|/2\) plus a constant times the
square of its other factor proves injectivity and
\eqref{bridge:strongctbase}.
\end{proof}

\subsection{Changing the diagonal on the installed sites}
\label{bridge:change}

We use Lemma~\ref{bridge:weightedobs} twice.  In its first use
the uninstalled part \(B_0\) has height \(\rho_0\).  In the second
use \(B_0\) already has height \(T\).  In particular the factor
\(d^{60}\) that would arise from using \(\rho_*\) on \(B_0\) in
\eqref{bridge:seven} never occurs.

\paragraph{Two-sided control of the change.}
Suppose the two physical diagonals \(y,y'\) coincide off \(V\).
On \(V\) let the old one have report \(\sqrt{1-\rho}\,X_i\)
and the new one report \(\sqrt{1-\eta_i}\,X_i\), where
\(0<\eta_i\le\rho\le\rho_0\).  Their cavities in the compact domain may be
different.  Set
\(\mathcal D_y=\diag_{i\in V}(1+|y_i|)\) and define
\(\mathcal D_{y'}\) in the same way.  There are uniform bounds
\begin{equation}\label{bridge:heightchange}
\begin{gathered}
 h_V\asymp\rho\mathcal D_y^2,\qquad
 h'_V\le \ct\rho\mathcal D_{y'}^2,\qquad
 \mathcal D_y\le \ct\mathcal D_{y'},\\
       \|\mathcal D_y^{-1}(y_V-y'_V)\mathcal D_{y'}^{-1}\|
                                                       \le \ct\rho.
\end{gathered}
\end{equation}
The first two bounds follow from \eqref{algebra:compact}.
At low sites use \(|y_i|\le \ct\rho,\ |y_i'|\le \ct\eta_i\).
At high sites \eqref{algebra:compact} and
\eqref{bridge:reciprocal} give
\[
 |y_i|\asymp (b^{-1}+\rho)^{-1},\qquad
 |y_i'|\asymp (b^{-1}+\eta_i)^{-1},\qquad
 \frac{|y_i-y_i'|}{|y_i y_i'|}
 =|y_i^{-1}-(y_i')^{-1}|\le\ct\rho .
\]
Indeed the difference of the first terms in
\eqref{bridge:reciprocal} is \(O(\rho/b)\) and the remaining
terms are each \(O(\rho)\). This proves \eqref{bridge:heightchange}
uniformly in \(b\).

Let \(\Jc\subset J\) be a set of old active endpoints on which
\(t_i\asymp T\) and \(|B_{ii}-p_i|=o(1)\) before the change.
For a vector \(f\) on \(\Jc\) define
\[
 \mathfrak m(f)=
 \begin{cases}
 \|f\|&|\supp f|\le1,\\
 T^{-1/2}\|f\|&\text{otherwise}.
 \end{cases}
\]
We will also use a stronger version, replacing \(\mathfrak m(f)\) by
\(d^\xi\|f\|\) for \(2\le|\supp f|\le 2/T\).  We specify when
this version is justified.

\begin{lemma}\label{bridge:changelemma}
Suppose the two physical diagonals described above are dissipative,
both full inverses exist and \eqref{bridge:weightedobseq} holds for
both diagonals. These hypotheses hold in either case of
Lemma~\ref{bridge:weightedobs}. On \(\Jc\) the reports and
cavities are unchanged. For
\(\Delta B=b\sqrt{A_\Jc}(G'-G)_{\Jc\Jc}\sqrt{A_\Jc}\)
and any \(f,g\) on \(\Jc\),
\begin{equation}\label{bridge:pairing}
       |f^{\trp}\Delta B g|
           \le \ct\sigma_\rho\, \mathfrak m(f)\mathfrak m(g),\qquad
           \sigma_\rho=d^{16\varepsilon}\rho/T.
\end{equation}
The stronger version holds if, before the change, the full
reduced matrix \(Z=\mathcal R_\kappa(\mu)\) satisfies
\[
             \|\sqrt t\, ZP_F\|\le \ct d^\xi
                           \quad(F\subset \Jc,\ |F|\le2/T).
\]
There is also a comparison of quadratic forms for sources \(f\)
supported off \(V\),
\begin{equation}\label{bridge:gramchange}
            f^*\Im G'f\ge c_4 f^*\Im G f
                      -\ct d^{16\varepsilon}\rho\|f\|^2.
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{bridge:pairing} subtract the diagonal response at
the source. Extend all vectors on \(\Jc\) by zero. For \(f\)
supported there let
\[
  v=P_\Jc\diag(G_{ii})\sqrt{h_\Jc} f,\qquad
  u=G\sqrt{h_\Jc}f-v,\qquad u'=G'\sqrt{h_\Jc}f-v .
\]
Since \(v_V=0\), both equations have the same right side,
\[
 (K-E+y)u=(K-E+y')u'=\sqrt{h_\Jc}f-(y-E)v-Kv.
\]
For \(i\in\Jc\) and \(e_i^{\mathrm{def}}=p_i-B_{ii}\),
\begin{align*}
  G_{ii}&=(p_i-e_i^{\mathrm{def}})/(bA_i),
  &\sqrt{h_i}|G_{ii}|&\le\ct\sqrt T,\\
  1-(y_i-E)G_{ii}&=e_i^{\mathrm{def}}/p_i+(\kappa_i+E)G_{ii},
  &\sqrt{h_i}|1-(y_i-E)G_{ii}|&\le\ct\sqrt T.
\end{align*}
Indeed \(b|A_i|\asymp |p_i|^2\), \(h_i\asymp T|p_i|^2\)
and \((\kappa_i+y_i)p_i=bA_i\).
The remaining term \(-Kv\) costs at most \(\sqrt{2d}\|v\|\).
Thus the common right side has norm at most
\(\ct\sqrt{dT}\|f\|\), uniformly in the contrast.

We claim
\begin{equation}\label{bridge:removed}
                           \|\sqrt h\,u\|\le \ct\sqrt T\,\mathfrak m(f).
\end{equation}
For a general vector this follows from Lemma~\ref{algebra:ward} and
\(h_i|G_{ii}|\le1\). For \(f=e_i\), the Ward identity gives
\begin{align*}
 \|\sqrt h\,u\|^2
 &=h_i\sum_{j\ne i}h_j|G_{ji}|^2
   =h_i(\Im G_{ii}-h_i|G_{ii}|^2)\\
 &=h_i|G_{ii}|^2\big[-\Im(G_{ii}^{-1}-y_i)\big]\le \ct T ,
\end{align*}
where \eqref{algebra:physicalerror} bounds \(G_{ii}^{-1}-y_i\).
For the stronger version, off the diagonal the matrix from
\(f\) to \(\sqrt h\,u\) equals \(-\sqrt h\,d' Z d'\sqrt{h_\Jc}\)
by \eqref{bridge:optical}.  The diagonal has been removed.
Since \(h_i|d_i'|^2\asymp t_i\), the assumed sparse estimate
gives \eqref{bridge:removed} also in this case.  Deleting the
diagonal costs at most \(\ct T\max_{i\in \Jc}|e_i^{\mathrm{def}}|\) in norm.

Apply \eqref{bridge:weightedobseq} to \(u\).  This gives
\(\|\mathcal D_y u_V\|\le \ct d^{8\varepsilon}\mathfrak m(f)\).
By \(u'-u=G(y-y')u'\), Lemma~\ref{algebra:ward} applied to
the old inverse and \eqref{bridge:heightchange} give
\begin{equation}\label{bridge:cross}
   \|\sqrt{h_{V^c}}(u'-u)_{V^c}\|
     \le \|h_V^{-1/2}(y_V-y'_V)u'_V\|
     \le \ct\sqrt\rho\,\|\mathcal D_{y'}u'_V\|.
\end{equation}
Consequently \eqref{bridge:weightedobseq} for \(u'\) gives
\begin{align*}
 \|\mathcal D_{y'}u'_V\|
 &\le\ct d^{8\varepsilon}\big(\sqrt{dT}\|f\|+\mathfrak m(f)
                       +\sqrt{\rho/T}\|\mathcal D_{y'}u'_V\|\big)\\
 &\le\ct' d^{8\varepsilon}\mathfrak m(f)
                       +\tfrac12\|\mathcal D_{y'}u'_V\|,
\end{align*}
since \(d^{8\varepsilon}\sqrt{\rho/T}\le d^{.0008-.155}\)
and \(\sqrt{dT}\le1\). As \(v_V=0\), we obtain
\begin{equation}\label{bridge:twosides}
 \|\mathcal D_y G_{V,\Jc}\sqrt{h_\Jc} f\|
    +\|\mathcal D_{y'} G'_{V,\Jc}\sqrt{h_\Jc} f\|
                              \le \ct d^{8\varepsilon}\mathfrak m(f).
\end{equation}
The endpoints \(\sqrt{bA_\Jc}\) differ from \(\sqrt{h_\Jc}\) by
diagonal factors bounded in modulus by \(\ct/\sqrt T\).  The diagonal factors are nonzero and hence preserve the support
classes defining \(\mathfrak m\).
Using transposes by complex symmetry, \(G'-G=G(y-y')G'\) gives
\begin{align*}
 |f^{\trp}\Delta B g|
 &\le\|\mathcal D_y G_{V,\Jc}\sqrt{bA_\Jc} f\|
   \|\mathcal D_y^{-1}(y_V-y'_V)\mathcal D_{y'}^{-1}\|
   \|\mathcal D_{y'} G'_{V,\Jc}\sqrt{bA_\Jc} g\|\\
 &\le\ct d^{16\varepsilon}T^{-1}\rho\,\mathfrak m(f)\mathfrak m(g)
\end{align*}
by \eqref{bridge:heightchange} and \eqref{bridge:twosides}.
This proves \eqref{bridge:pairing}.

For \eqref{bridge:gramchange}, put \(w=G'f\) and
\(b_f=\|\sqrt{h_{V^c}}w_{V^c}\|\).  Compare the two responses in
the old damping norm.  The same inverse identity as in
\eqref{bridge:cross} gives
\begin{align*}
 \|\sqrt h\,G f\|
   &\le \|\sqrt h\,w\|+
                     \|h_V^{-1/2}(y_V-y'_V)w_V\|\\
   &\le b_f+\ct\sqrt\rho\,\|\mathcal D_{y'}w_V\|\\
   &\le (1+\ct d^{8\varepsilon}\sqrt{\rho/T})b_f
                          +\ct d^{8\varepsilon}\sqrt\rho\,\|f\|.
\end{align*}
The second line uses \(\mathcal D_y\le \ct\mathcal D_{y'}\)
and the last uses \eqref{bridge:weightedobseq}. As
\(d^{8\varepsilon}\sqrt{\rho/T}=o_d(1)\) and
\(b_f^2\le f^*\Im G'f\), we deduce
\[
 f^*\Im G f\le 8 f^*\Im G'f+\ct d^{16\varepsilon}\rho\|f\|^2.
\]
This is \eqref{bridge:gramchange}, with an additive error of
order \(d^{16\varepsilon}\rho\) for unit sources on an entire
block of neighbors.
\end{proof}

\paragraph{Row estimates and changes on the active set.}
For any complex symmetric matrix \(L'\) satisfying
\eqref{bridge:pairing} with constant \(\ct\sigma\), use arbitrary
vectors at both ends, then a singleton at one or both ends.  This
gives
\begin{equation}\label{bridge:three}
 T\|L'\|+\sqrt T\sup_i\|L'_{i,:}\|_2+\|L'\|_{\max}
                                              \le \ct\sigma .
\end{equation}
Under the stronger version one also has
\begin{equation}\label{bridge:fourth}
 \|\sqrt T L'P_F\|\le \ct\sigma d^\xi\quad(|F|\le2/T),\qquad
               \sup_i\sum_j |L'_{ij}|^4\le \ct\sigma^4 d^{2\xi}.
\end{equation}
Indeed if \(F\) indexes the largest \(\lceil1/T\rceil\)
moduli in row \(i\), or the whole row when it is shorter,
the pairing with \(e_i\) and a unit vector supported on \(F\)
gives \(\|e_i^{\trp}L'P_F\|\le\ct\sigma d^\xi\). Thus
\[
 \sum_j |L'_{ij}|^4
 \le \big(\|L'\|_{\max}^2+T\|L'_{i,:}\|_2^2\big)
                     \|e_i^{\trp}L'P_F\|^2\le\ct\sigma^4 d^{2\xi}
\]
by \eqref{bridge:three}.

For changes of reports and cavities on \(\Jc\), suppose the
complex symmetric matrix \(M=B_{\Jc\Jc}-p_\Jc\) satisfies
\begin{equation}\label{bridge:rowconditions}
       T\|M\|+\sqrt T\sup_i\|M_{i,:}\|_2\le \ct .
\end{equation}
If also \(\|\sqrt T MP_F\|\le \ct d^\xi\) on sets \(|F|\le 2/T\),
we will use the stronger version throughout.  Then
\(\sqrt T\|Mf\|\le \ct \mathfrak m(f)\) in the respective versions.
For \(\|\Delta\|\le T\eta\) and \(\eta=o(1)\),
the real report change \eqref{algebra:mobius} adds the term
\[
 L'=-M\Delta(I+M\Delta)^{-1}M,\qquad
 |f^{\trp}L'g|\le 2T\eta\|Mf\|\|Mg\|
                   \le\ct\eta\,\mathfrak m(f)\mathfrak m(g).
\]
For a cavity change of size \(\eta=o(1)\),
\eqref{algebra:kreset}--\eqref{algebra:rreset} give
\(\|X_x\|\le\ct T\eta\) when \(t_i\asymp T\).
Writing \(D_x U^{-1}=S\) as in \eqref{algebra:rreset}, the new
reduced matrix is
\[
 -xU^{-1}+S\big[M+ M X_x(I-M X_x)^{-1}M\big] S .
\]
The additive term inside the brackets satisfies the same pairing
estimate, since \(\|M X_x\|\le\ct\eta\). The two endpoint factors
are \(I+O(\eta)\) in norm. Thus \eqref{bridge:three} preserves
\eqref{bridge:rowconditions}, and \eqref{bridge:fourth} preserves
the sparse column estimate when it is used. The total change
in the maximum entry norm is \(O(\eta)\) if
\(\|M\|_{\max}\le \ct\).

For later use, if two such matrices have row and column
differences of Euclidean norm at most \(\ct\eta/\sqrt T\),
then
\begin{equation}\label{bridge:squaredifference}
       \left\|T\big[(\off M_1)^{\circ2}
                       -(\off M_2)^{\circ2}\big]\right\|\le \ct\eta .
\end{equation}
Indeed, in each row, writing \(a,b\) for the corresponding
off-diagonal rows, we have
\[
 T\sum_j|a_j^2-b_j^2|
 \le T\|a-b\|_2(\|a\|_2+\|b\|_2)\le\ct\eta .
\]
The same column bound gives \eqref{bridge:squaredifference}
by Schur's test. Proposition~\ref{bridge:phaseprop} supplies
the initial bound for the complex square.

\paragraph{A reference state at the larger auxiliary height.}
\begin{proposition}\label{bridge:rough}
Assume the two tests of Section~\ref{bridge:install} on \(V\).
Give the sites of \(B_0\) their true reports at \(\rho_0\) and cavity
\(c\).  On \(V\) give each site its true report at any height
\(0<\eta_i\le\rho_0\) with a cavity in the compact domain.  On the entire old
set \(J\) use any reports within \(\ct\rho_0\) of
\(\mu^{\rho_0}\) and cavities within \(\ct d^{-1/3}\) of \(c\).
Then on \(J\) one has
\begin{equation}\label{bridge:roughbounds}
\begin{aligned}
  \|\diag B-p\|_{\max}+\|W\|_{\max}&\le \ct d^{-.304},&
  \sup_i\sum_{j\in J}|W_{ij}|^4&\le \ct d^{-.999},\\
  T\|W\|+\sqrt T\sup_i\|W_{i,:}\|_2&\le \ct,&
                \|T W^{\circ2}\|&\le \ct d^{-.034}.
\end{aligned}
\end{equation}
Here \(\diag B\) denotes the diagonal part of the matrix.
The bounds apply to all these choices at the fixed history.
\end{proposition}

\begin{proof}
Start from the reports \(\mu^{\rho_0}\) with uniform cavity \(c\).
The reduced matrix \(B-p\) on \(J\) equals \(-Q_{JJ}\) of
Proposition~\ref{bridge:phaseprop}.  The estimate for \(\sqrt t\,QP_F\) applies to all the supports in
Lemma~\ref{bridge:changelemma} since \(2/T\le 2/\rho_0\), and the
diagonal error is \(O(d^{-.343})\).  Change \(V\) first, using case (i)
of Lemma~\ref{bridge:weightedobs} for both diagonals.  The cost
in \eqref{bridge:pairing} with the stronger version is
\[
                   \sigma_{\rho_0}=d^{.0016}\rho_0/T
                                          =d^{-.3084}.
\]
Next apply \eqref{algebra:mobius} on \(J\) with
\(\eta=\ct\rho_0/T\), then \eqref{algebra:rreset} with
\(\eta=\ct d^{-1/3}\).
By \eqref{bridge:three} and \eqref{bridge:fourth},
\eqref{bridge:rowconditions} and the sparse column estimates
persist at each change. The largest additive error in the
pairing is \(O(d^{-.3084})\). Its fourth-power sum is bounded
by \(\ct d^{2\xi-4(.3084)}=\ct d^{-1.2316}\).
The old matrix is multiplied only by bounded endpoint factors,
so the triangle inequality in \(\ell^4\) gives the fourth-power
bound. The maximum entry and diagonal errors are
\[
 O\big(d^{-.343}+d^{-.3084}+d^{-.31}+d^{-1/3}\big)
 =O(d^{-.304}),
\]
including the term \(-xU^{-1}\).
Finally \eqref{bridge:squaredifference} and
\eqref{bridge:phaseclaims} give
\begin{align*}
 \|T W^{\circ2}\|&\le \frac T{T'_{\rho_0}}
      \|T'_{\rho_0}(Q_{JJ})^{\circ2}\|
       +\ct T d^{-.686}+\ct d^{-.3084}\\
 &\le \ct' d^{-.034}.
\end{align*}
The second summand accounts for the removal of the diagonal.
This proves \eqref{bridge:roughbounds}.
\end{proof}

\subsection{A local rank bound}\label{bridge:comparisons}

We next localize the effect of changing the diagonal on \(B_0\).
The estimate must hold even when the rows on which the comparison
is made depend on the change itself.

Consider a full inverse on the torus with
\(h=-\Im y\ge0\) and \(\|G\|\le \ct/\rho_*\).  This is true in particular when the
smallest damping is at least \(c_3\rho_*\), or under
\eqref{bridge:strongctbase}.  If \(\psi\) is a real function with
increments at most one on lattice edges and \(w=T^{3/2}\),
conjugation by \(\mathcal W=e^{w\psi}\) changes the matrix to be
inverted by
\(\Delta K=\mathcal W K\mathcal W^{-1}-K\).  Both row and column
absolute sums are at most \(\ct\sqrt d\,w\), which is \(o(\rho_*)\).
In fact \(\sqrt d\,w/\rho_*=d^{120.5-A/2}\).
Thus
\begin{equation}\label{bridge:ct}
   \|\mathcal W G\mathcal W^{-1}\|\le \ct/\rho_*,
   \qquad \|\mathcal W\sqrt h\,G\sqrt h\,\mathcal W^{-1}\|
                                                           \le 2 .
\end{equation}
For the second inequality, Lemma~\ref{algebra:ward} implies
\(\|\sqrt h\,G\|+\|G\sqrt h\|\le \ct/\sqrt{\rho_*}\).
The change of the weighted inverse with these two damping
factors is bounded by
\[
       \|\sqrt h\,G\|\,
       \|\Delta K(I+G\Delta K)^{-1}\|\,\|G\sqrt h\|
                              \le \ct\sqrt d\,w/\rho_*=o(1).
\]
In particular when \(t_i\asymp T\) on the endpoints under study,
\begin{equation}\label{bridge:weightedrows}
     \sup_i\left(\sum_j e^{2T^{3/2}|i-j|_1}
                                 |B_{ij}|^2\right)^{1/2}\le \ct/T .
\end{equation}
Take \(\psi(j)=-|j-i|_1\) for each row and use
\eqref{algebra:compact}. Here the sum is over the specified
endpoints and the conjugation is on the whole lattice.

The full inverse also has the short-range tail
\begin{equation}\label{bridge:shorttail}
 \sup_i\sum_{j:\ |i-j|_\infty>T^{-3}}
                 e^{T^{22}|i-j|_\infty}|G_{ij}|\le e^{-4/T}.
\end{equation}
For a fixed row use \eqref{bridge:ct} with
\(\psi(j)=-|j-i|_1\). Since \(T^{22}<w/4\), the left side
is bounded by
\[
 \frac{\ct}{\rho_*} e^{-wT^{-3}/2}
       \left(\sum_{n\in\Z}e^{-w|n|/4}\right)^d
 \le \frac{\ct}{\rho_*}(\ct/w)^d e^{-wT^{-3}/2}.
\]
To compare the exponents, observe that
\[
 \log(\ct/\rho_*)+d\log(\ct/w)=O_A(d\log d),\qquad
 \tfrac12 wT^{-3}-4/T=T^{-1}(\tfrac12 T^{-1/2}-4).
\]
This proves \eqref{bridge:shorttail} uniformly in the terminal time.

\begin{lemma}[A local trace bound]\label{bridge:ranklemma}
Suppose that two full inverses \(G_1,G_2\) satisfy the hypotheses
of \eqref{bridge:ct}.  They differ in their physical diagonals
only on \(B_0\), where both diagonals have modulus at most
\(\ct/\rho_*\).  Take a common set \(\Jc\subset J\) with the same
reports and cavities in both states and \(t_i\asymp T\).
Put
\[
 L'=b\sqrt{A_\Jc}(G_2-G_1)_{\Jc\Jc}\sqrt{A_\Jc},\qquad
 q_i(L')=\big[(L'(L')^*)^{1/2}\big]_{ii},\qquad
 Q_{\mathrm{cut}}=T^{1/3}d^{-1/3}.
\]
Include the diagonal in \(L'\).  Then
\begin{equation}\label{bridge:polar}
  \|L'\|\le \ct/T,\qquad
  |L'_{ij}|\le\sqrt{q_i(L')q_j(L')},\qquad
          T\sum_j|L'_{ij}|^2\le \ct q_i(L') .
\end{equation}
For any set \(S\) put
\(S^+=\{x:\dist_\infty(x,S)\le\lceil T^{-3}\rceil\}\).
Then
\begin{equation}\label{bridge:ranklocal}
 \#\{i\in \Jc\cap S:q_i(L')>Q_{\mathrm{cut}}\}
       \le \ct d^{1/3}T^{-4/3}|B_0\cap S^+|.
\end{equation}
In particular every failing site is within distance
\(\lceil T^{-3}\rceil\) of \(B_0\).
\end{lemma}

\begin{proof}
Since \(b|A_i|/h_i\lesssim T^{-1}\) at the common endpoints,
the norm bound follows from Lemma~\ref{algebra:ward} in both
full systems. By complex symmetry of \(L'\), the positive square
roots of \(L'(L')^*\) and \((L')^*L'\) are conjugates with the
same diagonal. For a singular value decomposition
\(L'=U_1\Sigma U_2^*\), splitting each singular value into two
square roots gives
\[
 |L'_{ij}|\le
 \|\sqrt\Sigma U_1^*e_i\|\,\|\sqrt\Sigma U_2^*e_j\|
 =\sqrt{q_i(L')q_j(L')}.
\]
The last inequality of \eqref{bridge:polar} follows from
\(L'(L')^*\preceq\|L'\|(L'(L')^*)^{1/2}\).

Let \(D_y\) be the difference of the diagonals with sign chosen
so \(G_2-G_1=G_1D_yG_2\).  On restricting output to \(\Jc\cap S\),
split
\[
 P_S L'=P_S\sqrt{bA_\Jc}G_1(P_{S^+}D_y+P_{(S^+)^c}D_y)
                              G_2\sqrt{bA_\Jc}=N_S+E_S .
\]
The rank of \(N_S\) is at most \(|B_0\cap S^+|\).
Applying Schur's test to \eqref{bridge:shorttail} and its
transpose gives \(\|P_S G_1P_{(S^+)^c}\|\le e^{-4/T}\).
For nonempty \(S\), take \(\psi(x)=-\dist_\infty(x,S)\) in
\eqref{bridge:ct} to get the sharper bound \(\ct\rho_*^{-1}e^{-wT^{-3}}\).
Since \(\|\sqrt{bA_\Jc}\|\le \ct/T\),
\[
 \|E_S\|\le\ct T^{-2}\rho_*^{-3}e^{-wT^{-3}}
       =\ct d^{5A+360}e^{-d^{3A/2}}\le Q_{\mathrm{cut}}/2.
\]
Consequently \(\|N_S\|\le \ct/T\).  Set
\(F=\{i\in \Jc\cap S:q_i(L')>Q_{\mathrm{cut}}\}\), and use a polar
decomposition \(L'=(L'(L')^*)^{1/2}\mathcal U\).  We obtain
\begin{align*}
  Q_{\mathrm{cut}}|F|
      &\le\sum_{i\in F}q_i(L')=\Tr(P_F L'\mathcal U^*)\\
       &\le \rank(N_S)\|N_S\|+\rank(P_F)\|E_S\|\\
       &\le (\ct/T)|B_0\cap S^+|+(Q_{\mathrm{cut}}/2)|F|.
\end{align*}
Since \(F\subset S\), the far part is tested against \(P_F\).
Its contribution is absorbed into the left side, yielding
\[
 |F|\le\frac{2\ct}{TQ_{\mathrm{cut}}}|B_0\cap S^+|
       =2\ct d^{1/3}T^{-4/3}|B_0\cap S^+|,
\]
with no term involving the size of \(S\).
\end{proof}

For the set \(\Jc'\) of passing indices, \eqref{bridge:polar} gives
\begin{equation}\label{bridge:polarconsequences}
\begin{aligned}
 \|L'_{\Jc'\Jc'}\|_{\max}&\le Q_{\mathrm{cut}},&
 \sup_{i\in \Jc'}\sqrt T\|L'_{i,:}\|_2&\le \ct\sqrt{Q_{\mathrm{cut}}},\\
 \sup_{i\in \Jc'}\sum_{j\in \Jc'} |L'_{ij}|^4
              &\le \ct Q_{\mathrm{cut}}^3/T=\ct/d .
\end{aligned}
\end{equation}
Indeed, on a passing row restricted to passing columns one has
\(\sum_j|L'_{ij}|^4\le Q_{\mathrm{cut}}^2\sum_j|L'_{ij}|^2
\le\ct Q_{\mathrm{cut}}^3/T\).
By \eqref{bridge:squaredifference}, the change in the complex
square multiplied by \(T\) on \(\Jc'\) is at most
\(\ct\sqrt{Q_{\mathrm{cut}}}\) in norm whenever the first
matrix has the row bound in \eqref{bridge:rowconditions}.

\subsection{Two comparisons before the cavity correction}
\label{bridge:actual}

Take \(V\) satisfying both tests of Section~\ref{bridge:install}.
On \(B_0=U_0\setminus V\) use a fixed cavity in the compact
domain and a report of modulus \(\sqrt{1-T}\), for instance
with the same sign as the old report. We keep the known true
sign in the history. This choice freezes the numerical diagonal
pending installation and satisfies
\(h_i\asymp T(1+|y_i|^2)\), \(|y_i|\le\ct/T\).
On \(V\) the terminal reports are \(X_i \mathfrak v_m\), with the cavities
chosen in the same compact domain and fixed at installation.

For the moment use \((\mu_i^{\rho_*},\kappa_i^*)\) on all of
\(J\). A height in the table means the true sign at that
height unless the entry is designated frozen.
\begin{center}
\smallskip
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Index & Sites in \(V\) & Sites in \(B_0\)\\
\midrule
\(*\) & \(\rho_*\) with \(\kappa^*\) & \(\rho_*\) with \(\kappa^*\)\\
\(0\) & \(\rho_*\) with \(\kappa^*\) & \(\rho_0\) with \(c\)\\
\(t\) & \(\rho_*\) with \(\kappa^*\) & \(T\) frozen\\
\(e\) & \(T_m\) with the installation cavity & \(T\) frozen\\
\bottomrule
\end{tabular}
\par\smallskip
\end{center}
Use superscripts \((*),(0),(t),(e)\) for the four inverse and
endpoint matrices to distinguish them from the adjoint.
State \((*)\) is exactly the screening state.  On \(J\) its reduced
matrix \(B^{(*)}_{JJ}-p_J^*\) is \(-(Q_*)_{JJ}\) and
its off-diagonal part is \(W^{\mathrm{pre}}\).
State \((0)\) satisfies Proposition~\ref{bridge:rough} since
\(\|\mu_J^{\rho_*}-\mu_J^{\rho_0}\|_\infty\le \ct\rho_0\) and
\(\|\kappa^*-c\|_\infty\le \ct d^{-1/3}\).  The first three states
have damping bounded below by \(c_3\rho_*\) at every site.

On the same old index set \(J\) form
\[
 L^{(*)}=B^{(t)}_{JJ}-B^{(*)}_{JJ},\qquad
 L^{(0)}=B^{(t)}_{JJ}-B^{(0)}_{JJ}.
\]
Let
\[
       F_0=\{i\in J:\max(q_i(L^{(*)}),q_i(L^{(0)}))>Q_{\mathrm{cut}}\}.
\]
Both tests are at one common input on \(V\).  They satisfy
Lemma~\ref{bridge:ranklemma}. Freeze \(F_0\) and every site
of \(J\) at graph distance one from \(F_0\cup B_0\). We can
freeze further sites of \(J\) at this point, keeping the same
physical diagonal on every frozen site.
Use \(\Jc\subseteq J\setminus F_0\) for those still active and let
\begin{equation}\label{bridge:goodends}
                  J_{\mathrm{good}}=\{i\in J:q_i(L^{(*)})\le Q_{\mathrm{cut}}\}.
\end{equation}
Thus even a frozen neighbor may be in \(J_{\mathrm{good}}\).

The estimates \eqref{bridge:roughbounds} on off-diagonal entries,
fourth powers, row norms, operator norm and phase hold in state
\((t)\) on \(\Jc\), by the comparison with \((0)\).
In fact \eqref{bridge:polar} gives the operator bound and
\eqref{bridge:polarconsequences} costs at most
\(\ct\sqrt{Q_{\mathrm{cut}}}\) in the scaled complex square and
\(\ct/d\) in the fourth-power sum of the difference.
The other comparison gives
\begin{equation}\label{bridge:highaccuracy}
\begin{aligned}
   \max_{i\in \Jc}|B^{(t)}_{ii}-p_i^*|
                   &\le d^{-300}+Q_{\mathrm{cut}},\\
   \|(B^{(t)}-B^{(*)})_{\Jc\Jc}\|_{\max}&\le Q_{\mathrm{cut}},
\end{aligned}
\end{equation}
where \(p^*\) uses \((\kappa^*,\mu^{\rho_*})\).  The bound
\(Q_{\mathrm{cut}}\ll d^{-300}\) follows from \eqref{bridge:heights}.

\paragraph{Installation and return to variance \(T\).}

Change state \((t)\) to \((e)\), keeping \(B_0\) frozen at \(T\).
Case (ii) of Lemma~\ref{bridge:weightedobs} applies before
and after the change.  It is important here that all previously
frozen sites of \(J\) are still sources with \(t_i\asymp T\).
Use \eqref{bridge:highaccuracy} to remove the source diagonals
as in Lemma~\ref{bridge:changelemma}.  Only the singleton and
unrestricted versions of the pairing are needed.  This gives
for \(\Delta B=(B^{(e)}-B^{(t)})_{\Jc\Jc}\)
\begin{equation}\label{bridge:lastchange}
       T\|\Delta B\|+\sqrt T\sup_{i\in \Jc}\|\Delta B_{i,:}\|_2+
       \|\Delta B\|_{\max}\le \ct d^{.0016}\rho_*/T
                                               =\ct d^{-119.9984}.
\end{equation}
No sparse-column estimate has been passed through the two rank
comparisons.  In particular we will establish the fourth-power
bound separately after the exact solution.

Next on \(\Jc\) only change the reports to
\(\mu_i^{\mathrm{act}}=\sigma_i\sqrt{1-T}\).  Keep all other values
fixed.  The change \(\Delta=\diag(\mu^{\mathrm{act}}-\mu^{\rho_*})\)
on \(\Jc\) satisfies \(\|\Delta\|\le \ct\rho_*\) by
\eqref{bridge:reports}.  If \(M'=B^{(e)}_{\Jc\Jc}-p_\Jc^*\) then the
reduced matrix at this new input is
\[
    Y=B^{\mathrm{act}}_{\Jc\Jc}-p_\Jc^{\mathrm{act}}
        =M'-M'\Delta(I+M'\Delta)^{-1}M'.
\]
Here \(p^{\mathrm{act}}\) is recomputed with the actual reports and
the unchanged cavities.  By \eqref{bridge:rowconditions} for
\(M'\), the second term costs \(O(d^{-120})\) in
\eqref{bridge:three}.

\begin{proposition}[Input for the exact correction]\label{bridge:correctinput}
With \(W^{\mathrm{act}}=\off Y\), the matrix on \(\Jc\) satisfies
\begin{equation}\label{bridge:correctiondata}
\begin{gathered}
  \|Y+(Q_*)_{\Jc\Jc}\|_{\max}\le \ct d^{-119.99},\qquad t_i=T,\\
  T\|W^{\mathrm{act}}\|+\sqrt T\sup_{i\in \Jc}\|W^{\mathrm{act}}_{i,:}\|_2\le \ct,
  \qquad \|T(W^{\mathrm{act}})^{\circ2}\|\le \ct d^{-.034},\\
  \sup_{i\in \Jc}\left(\sum_{j\in \Jc} e^{2 T^{3/2}|i-j|_1}
                   |W^{\mathrm{act}}_{ij}|^2\right)^{1/2}
          \le \ct/T,\qquad \|G^{\mathrm{act}}\|\le \ct d^{.0016}/T .
\end{gathered}
\end{equation}
\end{proposition}

\begin{proof}
Using \eqref{bridge:highaccuracy}, \eqref{bridge:lastchange}
and the change to the report \(\mu^{\mathrm{act}}\), we obtain
\[
 \|Y+(Q_*)_{\Jc\Jc}\|_{\max}\le Q_{\mathrm{cut}}
      +\ct d^{-119.9984}+\ct d^{-120}\le\ct' d^{-119.99}.
\]
The changes of the operator norm multiplied by \(T\) and the row
norms multiplied by \(\sqrt T\) from state \((t)\) are bounded
by \(\ct d^{-119.9984}\), as is the change in the scaled
complex square by \eqref{bridge:squaredifference}. For the last
line use
\eqref{bridge:strongctbase} in case (ii) with the actual reports,
then \eqref{bridge:weightedrows}.  All the unchanged physical
diagonals outside \(\Jc\) enter these full inverses.
\end{proof}

\subsection{The exact cavity correction}\label{screen:physical}

The correction on \(\Jc\) leaves the exterior diagonal fixed.
We shall use the small complex square to invert the linearized
equation in \(\ell^2\), then the weighted rows to pass to
\(\ell^\infty\). Only the bounds in \eqref{bridge:correctiondata}
and the information from screening are needed here.

\begin{lemma}\label{screen:exact}
At the state of Proposition~\ref{bridge:correctinput} there is a
measurable choice of cavities \(\kappa_\Jc^*+z\) on \(\Jc\) such that
\begin{equation}\label{bridge:exactdata}
 \|z\|_\infty\le d^{-117},\qquad B_{ii}=p_i\ \ (i\in \Jc),\qquad
 \|W_{\Jc\Jc}-W^{\mathrm{pre}}_{\Jc\Jc}\|_{\max}\le d^{-116}.
\end{equation}
Here \(B,p,W\) are evaluated after the change. The bounds of
\eqref{bridge:correctiondata} on the row norms, operator norm
and complex square remain valid up to a constant. For the
graph \(H_0\) of additional edges we have
\begin{equation}\label{screen:cold}
 \begin{aligned}
  \sup_{i,j\in \Jc}\varpi_{ij}|W_{ij}|
       &\le \ct d^{-.33},\\
  \varpi_{ij}|W_{ij}|&\le d^{-48}
              &&(i,j\in \Jc,\ j\notin H_0(i)).
 \end{aligned}
\end{equation}
The assertions also hold with any fixed dissipative exterior
provided the first two lines of \eqref{bridge:correctiondata}
hold with \(d^{-119}\) in place of \(d^{-119.99}\) and
\(\|G^{\mathrm{act}}\|\le\ct/\rho_*\).
\end{lemma}

\begin{proof}
If \(\Jc=\varnothing\) there is nothing to solve. Otherwise let
\(F_i\) be as in \eqref{algebra:cavity} and \(Y(z)\) the reduced
matrix \(B-p\) at \(\kappa_\Jc^*+z\). Since the diagonal of
\(Q_*\) on \(J\) is at most \(d^{-300}\) in modulus, we have
\[
 \|Y\|_{\max}\le\ct d^{-1/3},\qquad
 \max_{i\in \Jc}|Y_{ii}|\le\ct d^{-119}
\]
by \eqref{screen:preest} and the first line of
\eqref{bridge:correctiondata} with the weaker exponent.
Apply Lemma~\ref{algebra:analytic} to \(\mathcal R=-Y\) and the
fixed exterior. On a fixed ball in \(\ell^\infty(\Jc)\),
\begin{equation}\label{screen:pert}
  \|Y(z)-Y\|_{\max}
  +\sqrt T\sup_{i\in \Jc}\|(Y(z)-Y)_{i,:}\|_2
  +T\|Y(z)-Y\|\le \ct\|z\|_\infty .
\end{equation}
On a smaller fixed ball \(F_\Jc\) has uniformly bounded second
derivative in maximum norm. At its center \eqref{algebra:physicalerror}
gives
\begin{equation}\label{screen:residual}
            \|F_\Jc(\kappa^*)-\kappa_\Jc^*\|_\infty\le \ct d^{-119}.
\end{equation}

Write \(\mathcal A=D F_\Jc(\kappa^*)\). By \eqref{algebra:cavder}
it is the complex square \(T(W^{\mathrm{act}})^{\circ 2}\) with
multipliers \(1/(G_{ii}^2 A_i)\) and \(1/R_j\) on its two ends,
all quantities evaluated at the input of the lemma. Since
\(G_{ii}=(p_i+Y_{ii})/(bA_i)\),
\[
 \frac1{|G_{ii}^2A_i|}=\frac{|R_i|}{|1+Y_{ii}/p_i|^2}
      \le\ct b,\qquad |R_j|^{-1}\le\ct/b,\qquad
 \|\mathcal A\|\le\ct d^{-.034}.
\]
The diagonal of \(\mathcal A\) is zero. The weighted row sums
for \(\upsilon_i=-\Im\kappa_i^*\asymp1\) satisfy
\begin{equation}\label{screen:sub}
 \sum_{j\in \Jc}|\mathcal A_{ij}|\upsilon_j
    \le\sum_{j\ne i} h_j|G_{ij}/G_{ii}|^2
    =-\Im F_i(\kappa^*)\le (1+\ct d^{-119})\upsilon_i .
\end{equation}
Here the full sum includes the frozen and terminal sites
by the Ward identity. The last inequality uses
\eqref{screen:residual}. The weighted row bound in
\eqref{bridge:correctiondata} follows already from
\(\|G^{\mathrm{act}}\|\le\ct/\rho_*\) by
\eqref{bridge:weightedrows}, whence
\[
  \sup_i\sum_{j\in \Jc}e^{T^{3/2}|i-j|_1}|\mathcal A_{ij}|
           \le \ct T\sup_i\sum_{j\in \Jc}e^{2T^{3/2}|i-j|_1}
                       |W^{\mathrm{act}}_{ij}|^2\le\ct/T.
\]

To pass to the maximum norm without a factor depending on the
period, take \(n=\lceil c_{\mathrm{it}}d\log d\rceil\) with
\(c_{\mathrm{it}}=100(A+2)\). By \eqref{screen:sub},
\(\|\mathcal A^k\|_{\infty\to\infty}
 \le\ct(1+\ct d^{-119})^n\le 2\ct\) for \(0\le k<n\).
Submultiplicativity of the exponential weight controls the
outside of \(B_{nT^{-2}}(i)\). Inside this ball use
Cauchy--Schwarz and the Euclidean norm. Thus
\[
 \|\mathcal A^n\|_{\infty\to\infty}
 \le (\ct/T)^n e^{-n/\sqrt T}
       +(3nT^{-2})^{d/2}(\ct d^{-.034})^n .
\]
The first term tends to zero since \(T^{-1/2}\gg\log(\ct/T)\).
For large \(d\), \(\log(3n)\le 2\log d\) and
\(\ct d^{-.034}\le d^{-.03}\). The logarithm of the second term
is at most
\[
 (A+1)d\log d-.03c_{\mathrm{it}} d(\log d)^2\longrightarrow-\infty .
\]
Once the sum is less than \(1/2\), the series for the inverse
converges in blocks of \(n\) terms, giving
\begin{equation}\label{screen:maxinverse}
       \|(\Id-\mathcal A)^{-1}\|_{\infty\to\infty}
                          \le 4\ct n\le \ct_A d\log d\le d^{3/2}.
\end{equation}

Consider the fixed point equation, with \(z\) extended by zero
outside \(\Jc\),
\[
     z=(\Id-\mathcal A)^{-1}
            \big(F_\Jc(\kappa^*+z)-\kappa_\Jc^*-\mathcal A z\big).
\]
By \eqref{screen:residual} and \eqref{screen:maxinverse} the image
of zero has norm at most \(\ct d^{-117.5}\).  On the closed ball of
radius \(d^{-117}\) the Lipschitz constant is at most
\(\ct d^{3/2}d^{-117}=\ct d^{-115.5}\) by the second derivative
bound. The image has radius at most
\[
 \ct d^{-117.5}+\ct d^{-115.5}d^{-117}
 =d^{-117}\big(\ct d^{-.5}+\ct d^{-115.5}\big)<d^{-117}.
\]
Iteration from zero thus converges to a measurable solution
satisfying \(F_i=\kappa_i\), equivalently \(B_{ii}=p_i\).
By \eqref{screen:pert}, \eqref{bridge:correctiondata} and
\eqref{bridge:squaredifference}, the row and operator estimates
persist, the complex square changes by \(O(d^{-117})\) in norm
after multiplication by \(T\), and
\[
 \|W_{\Jc\Jc}-W^{\mathrm{pre}}_{\Jc\Jc}\|_{\max}
      \le \ct d^{-117}+\ct d^{-119}\le d^{-116}.
\]
No additional mark is inspected.

By \eqref{algebra:pert} the new full inverse has norm at most
\(2\|G^{\mathrm{act}}\|\le\ct/\rho_*\), so
\eqref{bridge:weightedrows} applies again. For
\(s=\dist_\infty(i,j)\ge T^{-2}\) we have
\[
 \varpi_{ij}|W_{ij}|
 \le (\ct/T)(1+s)^{s_0}e^{-T^{3/2}s}
 \le (\ct/T)(1+T^{-2})^{s_0}e^{-T^{-1/2}}< d^{-48}/2 .
\]
The middle inequality follows from \(s_0/(1+s)<T^{3/2}\)
in this range. At shorter distances \(\varpi_{ij}\le d^{.002}\).
Since \(d^{.002-116}<d^{-48}/2\) and
\(.002-1/3<-.33\), \eqref{screen:unqueried} and
\eqref{screen:preest} prove \eqref{screen:cold}.
\end{proof}

\subsection{The third comparison and the initial state}

The maximum entry error in \eqref{bridge:exactdata}, combined
only with a row norm of order \(T^{-1/2}\), would allow a
fourth-power sum of order \(d^{-232}T^{-1}\). We make the
remaining comparison at the corrected cavities to recover a
bound of order \(d^{-.999}\).
Denote the full inverse at the exact solution by \(G^0\).
Compare it to the inverse \(G^{\mathrm{cmp}}\) with \(B_0\) temporarily
computed at its true report at \(\rho_0\) and cavity \(c\).
Use precisely the same terminal values on \(V\), and the same
reports and cavities on all of the old \(J\).  This includes the
sites in \(J\setminus \Jc\) that were frozen earlier.  On these sites
the report is still \(\mu_i^{\rho_*}\) and the cavity is still
\(\kappa_i^*\).  Proposition~\ref{bridge:rough} applies to this
comparison state on the full \(J\).  Indeed all the reports on
\(J\) differ from \(\mu_J^{\rho_0}\) by at most \(\ct\rho_0\), and
the cavities are within \(\ct d^{-1/3}\) of \(c\).

Form
\[
 L^{\mathrm{end}}=b\sqrt{A_\Jc}(G^0-G^{\mathrm{cmp}})_{\Jc\Jc}\sqrt{A_\Jc},\qquad
            F_1=\{i\in \Jc:q_i(L^{\mathrm{end}})>Q_{\mathrm{cut}}\}.
\]
Both full inverses satisfy the bound required for
\eqref{bridge:ct}, by the two cases of
\eqref{bridge:strongctbase}.  All the sites in \(B_0\) have
physical values bounded by \(\ct/\rho_*\) in both states.
Lemma~\ref{bridge:ranklemma} therefore applies to this last
comparison as well.  Freeze \(F_1\) and its one-step active
neighbors in their exact numerical state.  Let \(J_{\mathrm{in}}\) be the
active sites left.  The physical inverse is still \(G^0\).

\begin{theorem}[Initial physical state]\label{bridge:final}
Under the screening inputs and the tests of Section~\ref{bridge:install},
on \(J_{\mathrm{in}}\) the actual initial state with \(V\) at \(T_m\), \(B_0\) frozen
at \(T\) and \(t_i=T\) for \(i\in J_{\mathrm{in}}\) satisfies
\begin{equation}\label{bridge:finalbounds}
\begin{gathered}
       B_{ii}=p_i,\qquad
       \max_{i\in J_{\mathrm{in}}}|\kappa_i-c|\le \ct d^{-1/3},\qquad
       \|W_{J_{\mathrm{in}}J_{\mathrm{in}}}\|_{\max}\le \ct d^{-1/3},\\
       \sup_{i\in J_{\mathrm{in}}}\sum_{j\in J_{\mathrm{in}}}|W_{ij}|^4\le \ct d^{-.999},
       \qquad \|T(W_{J_{\mathrm{in}}J_{\mathrm{in}}})^{\circ2}\|\le \ct d^{-.034},\\
       T\|W_{J_{\mathrm{in}}J_{\mathrm{in}}}\|+
             \sqrt T\sup_{i\in J_{\mathrm{in}}}\|W_{i,J_{\mathrm{in}}}\|_2\le \ct,\qquad
       \|G^0\|\le \ct d^{.0016}/T .
\end{gathered}
\end{equation}
Moreover, with the weight and the graph obtained at screening,
\begin{equation}\label{bridge:hot}
    \sup_{i,j\in J_{\mathrm{in}}}\varpi_{ij}|W_{ij}|\le \ct d^{-.33},\qquad
    \varpi_{ij}|W_{ij}|\le d^{-48}
                    \quad(i,j\in J_{\mathrm{in}},\ j\notin H_0(i)).
\end{equation}
\end{theorem}

\begin{proof}
The last test only restricts the active equations. Hence
\eqref{bridge:exactdata} and \eqref{screen:preest} give the first
line of \eqref{bridge:finalbounds}. On a surviving row, the
comparison at the corrected input gives, by
\eqref{bridge:roughbounds} and \eqref{bridge:polarconsequences},
\[
 \sum_{j\in J_{\mathrm{in}}}|W_{ij}|^4
 \le8\sum_{j\in J_{\mathrm{in}}}|W^{\mathrm{cmp}}_{ij}|^4
       +8\sum_{j\in J_{\mathrm{in}}}|L^{\mathrm{end}}_{ij}|^4
 \le\ct(d^{-.999}+d^{-1}).
\]
The row, operator and complex square estimates follow by
principal compression from Lemma~\ref{screen:exact}.
The full inverse estimate follows from
\eqref{bridge:strongctbase} in case (ii), and
\eqref{bridge:hot} is the restriction of \eqref{screen:cold}
to \(J_{\mathrm{in}}\). This restriction leaves the physical diagonal
unchanged, as well as the record of negative pair tests involving
any unread frozen sites.
\end{proof}

\subsection{The neighbor Gram matrix at the physical initial state}
\label{bridge:neighborsection}

The error \(O(d^{-.304})\) per entry permitted by
\eqref{bridge:roughbounds} would be too large on a block of
\(2d\) sites. Instead, we transfer the quadratic form from
the smaller auxiliary height and use only the first of the
two initial rank tests for a frozen neighbor.

\begin{lemma}\label{bridge:relative}
Let \(G_j=(K-E+y_j)^{-1}\) have \(h_j=-\Im y_j\ge0\)
for \(j=1,2\). Suppose \(|y_2-y_1|\le\delta_1 h_1\) pointwise,
\(0\le\delta_1\le1/2\).  Then
\begin{equation}\label{bridge:relativeform}
              \Im G_2\succeq \frac{1-\delta_1}{(1+\delta_1)^2}
                                                   \Im G_1 .
\end{equation}
\end{lemma}

\begin{proof}
The identity \(G_1=G_2+G_1(y_2-y_1)G_2\) and
Lemma~\ref{algebra:ward} imply
\[
 \|\sqrt{h_1}G_1 f\|\le(1+\delta_1)\|\sqrt{h_1}G_2 f\|
             \le (1+\delta_1)(1-\delta_1)^{-1/2}\|\sqrt{h_2}G_2 f\|.
\]
On zero damping sites the change is zero.  Square and use
Lemma~\ref{algebra:ward} again.
\end{proof}

For a fixed report the fractional linear formula gives
\begin{equation}\label{bridge:relativecav}
 \frac{|y_i(\kappa',\mu)-y_i(\kappa,\mu)|}{h_i(\kappa,\mu)}
        =\frac{|\kappa'_i-\kappa_i|}{-\Im\kappa_i}
                  \frac{|k_i(\kappa,\mu)|}{|k_i(\kappa',\mu)|}
        \le \ct|\kappa'_i-\kappa_i|.
\end{equation}
At a fixed cavity and two reports of the same sign with
\(t_i,t_i'\asymp T\), one has
\begin{equation}\label{bridge:relativereport}
   y_i(\kappa,\mu')-y_i(\kappa,\mu)
       =\frac{bR_i(\mu'_i-\mu_i)}
                          {k_i(\kappa,\mu')k_i(\kappa,\mu)} .
\end{equation}
Since the two denominator moduli are comparable, the modulus
of this difference is at most
\(\ct|\mu_i'-\mu_i|h_i(\kappa,\mu)/T\).

\begin{proposition}\label{bridge:neighborprop}
Let \(G^0\) be the actual initial inverse in
Theorem~\ref{bridge:final}.  For every \(x\in J\) define
\(S_x=N(x)\cap J_{\mathrm{good}}\) by \eqref{bridge:goodends}.
There is a constant \(c_5>0\) such that
\begin{equation}\label{bridge:neighbor}
      (\Im G^0)_{S_x,S_x}
         \succeq c_5\diag_{i\in S_x}\ind_{\{\sigma_i=-1\}}
                                      -d^{-90}\Id_{S_x}.
\end{equation}
The signs in the lower bound are the original reports
\(\sigma\), independent under their unconditional law. The set
\(S_x\) includes passing endpoints that were subsequently frozen.  If \(x\in J_{\mathrm{in}}\)
has no neighbor in \(V\), then \(S_x=N(x)\).
\end{proposition}

\begin{proof}
For the full auxiliary inverse \(G(\Theta,\Xi^{\rho_*})\),
\eqref{bridge:relativecav} bounds the relative change by
\(\ct\|\Theta-c\|_\infty\le\ct' d^{-1/3}\).
Lemma~\ref{bridge:relative} then yields
\[
 \Im G(\Theta,\Xi^{\rho_*})\succeq
             (1-\ct d^{-1/3})\Im G(c,\Xi^{\rho_*}).
\]
For a center \(x\in J\), on the event \(x\in L\) we can therefore
use \eqref{tests:star}.  On its complement the form
is still nonnegative.  For each \(i\in N(x)\cap J\) with
\(\sigma_i=-1\), the conditional probability of
\(x\in L,\ X_i=-1\) is at least \(1-d^{-N_0}-\ct T\) by
\eqref{screen:risk} and \eqref{marks:deletion}. Consequently
on \(S'_x=N(x)\cap J\),
\[
  (\pi\Im G(\Theta,\Xi^{\rho_*}))_{S'_x,S'_x}
          \succeq c_6\diag_{i\in S'_x}\ind_{\{\sigma_i=-1\}} .
\]
Only individual diagonal indicators on the lower bound have
been averaged.

We compare this conditional average with \(G^{(*)}\).
The fields \(r_i\) and \(d'_i\) in \eqref{bridge:optical} are
bounded Lipschitz functions of \((\kappa_i,\mu_i)\) on the required
compact cavity domain, uniformly in \(b\).  Indeed the factors
\(k_i/b\) and \(R_i/b\) and their first derivatives are bounded,
and \(|R_i/b|\) is bounded below.  For \(i\in J\),
\[
   \pi|\Xi_i^{\rho_*}-\mu_i^{\rho_*}|^2\le \ct T,\qquad
   \pi|\Theta_i-\kappa_i^*|^2\le \ct T d^{2000}.
\]
The first estimate uses the reversal probability \(\le z_0\)
and \eqref{screen:reports}. The second is \eqref{screen:variance}.
In the identity \(G=r-d'Z d'\) the change of each endpoint factor
has conditional \(L^2\) norm at most \(\ct\sqrt T d^{1000}\).
Using \eqref{bridge:smoothinputs} and \eqref{screen:preest},
we obtain for \(i,j\in J\)
\begin{align*}
 |G^{(*)}_{ij}-\pi G(\Theta,\Xi^{\rho_*})_{ij}|
 &\le\ct\sqrt T d^{1000}
         \big(1+(\pi|(R_*)_{ij}|^2)^{1/2}\big)
              +\ct\|(Q_*-\pi R_*)_{JJ}\|_{\max}\\
 &\le\ct'(d^{-A/2+1000}+d^{-300}).
\end{align*}
In particular,
\begin{equation}\label{bridge:physicalaverage}
   \max_{i,j\in J}
    |G^{(*)}_{ij}-\pi G(\Theta,\Xi^{\rho_*})_{ij}|\le d^{-99}.
\end{equation}
On \(S'_x\), \eqref{bridge:physicalaverage} bounds the operator
error by \(2d\,d^{-99}\).

Pass to \(S_x\subseteq S'_x\) and compare state \((*)\) with state
\((t)\) by the first polar test.  On \(S_x\) the difference of the
physical entries satisfies
\(G^{(t)}_{ij}-G^{(*)}_{ij}=d'_i L^{(*)}_{ij}d'_j\).
Its modulus is at most \(\ct Q_{\mathrm{cut}}\) since both
endpoints passed this test.  The operator error on the block is
at most \(2\ct d Q_{\mathrm{cut}}\).  No estimate on the second polar
test at a frozen neighbor was used.

With \(B_0\) at \(T\) apply \eqref{bridge:gramchange} from \((t)\) to
\((e)\) at \(\rho=\rho_*\).  This comparison is on the full vectors
supported in \(S_x\), even when only a subset of \(S_x\) remains
active.  The additive cost is \(\ct d^{.0016}\rho_*\).  The report
change on \(\Jc\) then obeys \eqref{bridge:relativereport} with
relative cost \(\ct\rho_*/T\), and the correction on \(\Jc\) obeys
\eqref{bridge:relativecav} with relative cost \(\ct d^{-117}\).
Equation~\eqref{bridge:relativeform} preserves the lower bound
after decreasing its positive constant.  All additive errors
together are bounded by
\[
 \ct\big(d\,d^{-99}+d Q_{\mathrm{cut}}+d^{.0016}\rho_*\big)
 \le d^{-90}
\]
for large \(d\), proving \eqref{bridge:neighbor}.
Further freezing without a change of the diagonal leaves this
same inverse.

Finally an \(x\in J_{\mathrm{in}}\) has no neighbor in \(B_0\) or in \(F_0\)
because their old active one-step neighbors were frozen.  If
it has no neighbor in \(V\), all its neighbors are old endpoints
passing the first test, so \(S_x=N(x)\).
\end{proof}

\subsection{Local cost of the three comparisons}
\label{bridge:cost}

All three polar tests leave the observed history unchanged.
For every set \(S\), including one chosen after the tests, their
combined deterministic bound is
\begin{equation}\label{bridge:rankcombined}
          |(F_0\cup F_1)\cap S|
              \le \ct d^{1/3}T^{-4/3}|B_0\cap S^+|.
\end{equation}
This follows by adding \eqref{bridge:ranklocal} for the first
two differences on \(J\) and the third on \(\Jc\).  For
\(\mathcal F=B_0\cup F_0\cup F_1\) and the one-step lattice
enlargement \(\mathcal F^{[1]}\), we also have
\begin{equation}\label{bridge:collarcount}
       |\mathcal F^{[1]}\cap S|
           \le \ct d^{4/3}T^{-4/3}|B_0\cap (B_1(S))^+|.
\end{equation}
Indeed a failing center in \(B_1(S)\) can contribute at most
\(2d+1\) endpoints in \(S\). The right side of
\eqref{bridge:collarcount} counts only sites of \(B_0\) in a
neighborhood of \(S\). Any additional sites frozen for other
reasons must be counted separately.

For a local count at a smaller variance, fix \(K_0>0\), then
\(A_1\) with \(A_1/1000>K_0+2A+3\). Let
\(\theta_1\) be the first \(T_n\le d^{-A_1}\).
Since \(1+\lceil T^{-3}\rceil<\theta_1^{-21}\), taking
\(S=Q_{\theta_1^{-21}}(x)\) gives
\((B_1(S))^+\subset Q_{2\theta_1^{-21}}(x)\). If
\(|B_0\cap Q_{2\theta_1^{-21}}(x)|\le d^{K_0}\), then
\[
    |\mathcal F^{[1]}\cap Q_{\theta_1^{-21}}(x)|
       \le \ct d^{K_0+4A/3+4/3}<\theta_1^{-.001}/2 .
\]
In the graph on \(\mathcal F^{[1]}\) joining sites of maximum
coordinate distance at most \(\theta_1^{-20}\), the component
of any such \(x\in\mathcal F^{[1]}\) is contained in
\(Q_{\theta_1^{-21}}(x)\).  Otherwise, following a simple path
until it first exits would already require at least
\(\theta_1^{-1}\) vertices inside that ball.  Its component
therefore has fewer than \(\theta_1^{-.001}/2\) sites.
The same reasoning applies to a union with other deferred
sets whenever the combined local count satisfies the bound.

\section{Admission before the first protection}\label{sec:early}

At the first protection we need both the mean density of
pending sites and a bound on their local concentration. An
exceptional probability of order \(\exp(-cd)\) per site suffices
for some density estimates. For a local estimate the first
large boxes already contain up to \(d^{\ct d}\) sites. We
therefore distinguish losses counted site by site from events
rare enough to justify discarding an entire box.

\subsection{Protection times and the location of an exceptional event}
\label{early:times}

\paragraph{Scale hierarchy guide.}
Use the grid \eqref{marks:grid} and write \(u_i=\log(1/T_i)\)
as in Lemma~\ref{marks:late}.
With \(L_*\) fixed by \eqref{bridge:countparams}, choose
\(A_1>10^7 L_*\), independently of \(d\), and set
\begin{equation}\label{pending:times}
 \begin{aligned}
  g_{\mathrm{pr}}&=d^4,\qquad
   \chi_{\mathrm{cap}}=10^{-3},\qquad
   N_i^{\mathrm{cap}}=\lfloor T_i^{-\chi_{\mathrm{cap}}}\rfloor,\\
  s_1&=\min\{i:T_i\le d^{-A_1}\},\\
  s_{h+1}&=\min\{i:u_i\ge g_{\mathrm{pr}}u_{s_h}\},\qquad
  \theta_h=T_{s_h}\quad(h\ge1).
 \end{aligned}
\end{equation}
In particular,
\[
 qd^{-A_1}<\theta_1\le d^{-A_1},\qquad
 q\theta_h^{d^4}<\theta_{h+1}\le\theta_h^{d^4}.
\]
The sequence is defined even beyond \(m\). We take \(m\ge2s_1\)
so that
\(T_m\le T_{2s_1}=\theta_1^2/T_0\le d^{-2A_1+A}\le\rho_*\).
Protections are performed only at those \(j=s_h\) with
\(j\le\lfloor m/2\rfloor\), on arrival at \(T_j\) and before
the ordinary layer from \(T_j\) to \(T_{j+1}\).
Write \(\mathcal B_j^-\) for the pending set on arrival,
\(\mathcal B_j^+\) for the set after a protection and
\(\mathcal B_m^-\) for the terminal remainder. The number \(N_{j}^{\mathrm{cap}}\)
is the largest component size treated in a protection.

We record an exceptional event at a center \(z\) and a test
index \(t\), which may differ from the time of discovery.
The radii for counting affected sites, comparing neighborhoods
and imposing separation, respectively, are
\begin{equation}\label{pending:scales}
 \mathscr H_t=T_t^{-50d^2},\qquad
 \mathscr W_t=T_t^{-60d^2},\qquad
 \mathscr S_t=T_t^{-100d^2}.
\end{equation}
For a random set \(Y_t\) of centers the probability bound with
exponent \(p\) means that for all deterministic \(z_1,\ldots,z_k\)
at pairwise maximum coordinate distances greater than
\(\mathscr S_t\),
\begin{equation}\label{pending:joint}
             \PP(z_1,\ldots,z_k\in Y_t)\le T_t^{pk}.
\end{equation}
This probability concerns the union of all discoveries
assigned to a given index and center, including repeat tests.
We make no assertion about joint probabilities at distinct indices.
In counting sites we assign to such an event the box
\(Q_{\mathscr H_t}(z)\), called its support. The event may
depend on observations outside this box.

For a union of \(b_0\) types, each satisfying \eqref{pending:joint}
with exponent \(c d^{23}\), the joint probability is at most
\[
       b_0^k T_t^{c d^{23}k/b_0}\le T_t^{d^{22}k}
       \qquad\big(b_0=O_q(A_1\log d)\big).
\]
Indeed, for each assignment of types, some type occurs at least
\(k/b_0\) times. The last inequality follows from
\(cd^{23}/b_0-(\log b_0)/u_t\ge d^{22}\) for sufficiently large
\(d\). In particular this argument uses no independence between
different types of tests.

\subsection{Visible masks and initial installation}

With the fixed graph radii of \eqref{screen:radii} we have
\begin{equation}\label{early:radii}
 2r_{\mathrm{cut}}<R_D<10^{12}<A/2,\qquad 20R<R_A<L_*/8,
 \qquad r_{\mathrm{cut}}=10^5 .
\end{equation}
Use the screening procedure of Section~\ref{screen:heat} and
the partition \(U_0=\mathscr A_0\sqcup\mathscr D_0\) of the
fully read sites. For every \(n<s_1\),
\[
 T_n^{-\beta/d}<d^{A_1/d^{101}}<3,\qquad R_n^{\mathrm{mark}}=0 .
\]
Thus Proposition~\ref{screen:counts} applies throughout the
initial interval, including every prefix of its ordinary layers.
A deletion beyond the fixed and additional neighbors during
screening requires \(R_l^{\mathrm{mark}}\ge1\) at the time \(l\)
of the observed mark. Thus
\[
 u_l\ge d^{101}\log 3>d^{40}u_0,\qquad
             T_l<T_0^{d^{40}} .
\]
We record the source of this deletion at the index \(t(l)\)
of Lemma~\ref{marks:late}.

For any list \(U\) on which the true signs are known, form
\[
     \mathsf D(U)_z=\ind_{\{z\notin U\ \text{or}\ X_z=-1\}} .
\]
Suppose \(U\) is the disjoint union of two classes of types
\(A,D\). At \(x\in U\), for a threshold \(\alpha>0\), use the
following local requirements.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At each center within \(L_*/8\) of \(x\), require
      the counts for the two classes of \(U\) in the corresponding
      balls \(B_{R_\nu}\) to be at most \(d^{K_\nu}/10\).
\item Require at most \(d^{.1}\) deficient sites of the mask
      in \(B_{L_*/4}(x)\), and require all the matrices
      \(\mathsf Q_j(\mathsf D(U))\) in Proposition~\ref{bridge:visible}
      at centers within \(L_*/8\), \(0\le j<R\), to be bounded
      below by \(\alpha I\).
\end{enumerate}
The region inspected is contained in \(B_{L_*/2}(x)\). For each \(x\), let
\(F_x^{\mathrm{mask}}\) be the exceptional event in
Proposition~\ref{bridge:visible} for this neighborhood, enlarged if
necessary for the local estimate \eqref{bridge:localbound}. It
depends only on \(X\) in \(B_{L_*}(x)\). Failure of (ii) at any
time with \(\alpha\le1/8\) implies \(F_x^{\mathrm{mask}}\), since every
tested mask dominates the true low mask. In particular
\begin{equation}\label{early:F}
 \PP\Big(\bigcap_{i=1}^k F_{x_i}^{\mathrm{mask}}\Big)
       \le \exp(-c_R k d^{11/10})
       \qquad\big(\min_{i\ne j}\dist_1(x_i,x_j)>2L_*\big).
\end{equation}
This estimate uses the unconditional law of the true signs.
There is no conditioning on the history that selected the lists.

For \(U=U_0\) and \(\alpha=1/8\), let \(V\) consist of the
sites passing both tests. These are the sites we install.
On replacing \(U_0\) by \(V\), the count tests remain valid.
For (ii) use the deterministic assertion of
Proposition~\ref{bridge:visible} with
\(\mathsf D^1=\mathsf D(U_0)\) and \(\mathsf D^2=\mathsf D(V)\),
which allows for the decrease of the deficient projection.
Thus (ii) holds on \(V\) at threshold \(1/10\).
If \(B_{R_\nu}(y)\) contains any retained point of type \(\nu\),
then \(y\) was tested at that point since \(R_\nu<L_*/8\).
Consequently the retained count bound holds at all centers,
including those outside \(V\).

These requirements with \(U=U_0\) imply both tests of
Section~\ref{bridge:install}, since \(10(R+1)<L_*/8\).
Take \(B_0=U_0\setminus V\) and perform the three comparisons
of Section~\ref{sec:bridge}, freezing the rows of \(F_0,F_1\)
and the active neighbors of \(B_0\cup F_0\cup F_1\) at the
indicated stages. The estimate \eqref{bridge:rankcombined} holds
for every \(S\), with \(S^+=Q_{\lceil T_0^{-3}\rceil}(S)\).
Here \(Q_b(S)=\bigcup_{x\in S}Q_b(x)\).

From \(J_{\mathrm{in}}\) of Theorem~\ref{bridge:final} remove
the remaining active sites of \(\mathcal L_{\mathrm{fr}}\) in
\eqref{cut:crowding} and every active site with a remote final
segment deleted. These operations restrict the equations while
preserving the diagonal. Denote the resulting active set by
\(J^0\). Since \(B_*\subset U_0\),
\begin{equation}\label{cut:exclude}
 J\cap(B_*\cup\mathcal L_{\mathrm{fr}})=\varnothing
                  \qquad\text{for every subsequent active set }J
                         \subseteq J^0 .
\end{equation}
The set \((V\cap\mathscr A_0)\cup B_*^{\mathrm{sp}}\) has at most
\(d^{K_A}/10+\ct_R d^{8602}\le d^{R/100}\) sites in any
\(B_{20R}\) by \eqref{cut:sparsecolor}. Only \(V\cap\mathscr A_0\)
is installed in this class.

The estimates \eqref{bridge:finalbounds} and \eqref{bridge:hot}
hold on \(J^0\). If \(x\in J^0\) and \(N(x)\cap V=\varnothing\),
all neighbors are old unread endpoints outside \(F_0\).
Proposition~\ref{bridge:neighborprop} then gives
\eqref{bridge:neighbor} on the full block \(N(x)\).
In particular further removal of active equations with the
physical diagonal fixed preserves the full block, including the
newly frozen neighbors.

\subsection{Proposals during the initial ordinary layers}

Initially \(U=V\). Consider batches in which the sets
\(F_n(i)\) of \eqref{marks:recipients} for selected sites are
disjoint. At a hit at an active site before \(s_1\),
the affected active sites form a proposed addition to \(U\).
By this time they have all been read in full. They are of
type \(D\) and belong to \(\mathscr D_{\mathrm{pre}}\) regardless of
the outcome. Test (i) and (ii) at threshold \(\alpha=1/10\) on the
proposed union. Only sites within \(L_*\) of the proposed addition
need checking, since all other tests have unchanged inputs.
Process the proposals of a batch in a fixed order, including
earlier approvals in the list. Upon a veto record the first
failed test and freeze the affected active sites at the temporary
numerical values. The permanent changes for the approved proposals
are made together. Pending sites retain their information slots
without making ordinary proposals. A hit in one of these slots
freezes all affected active sites as in rule (ii) following
\eqref{marks:recipients}. All answers are retained.

By induction both tests hold for \(U\) after each approval.
For a vector \(z\) supported on \(U\) use the proof of
Lemma~\ref{bridge:weightedobs}(ii) with \(V=U\), mask
\(\mathsf D(U)\), and the verified bound \(I/10\).
Take \(y=D\) on \(U\) and \(y=-\ii T_0\) off \(U\). The
exterior multiplies zero and the source involving
\(\sqrt h\,z_{U^c}\) vanishes, so
\begin{equation}\label{early:thin}
         \|z\|\le \ct d^{.0008}\|(K+D-E)z\|
                    \le d^{.001}\|(K+D-E)z\|
                  \quad(\supp z\subseteq U).
\end{equation}
The mask can be kept fixed for vectors supported on any subset
of \(U\). For the physical inverse during layer \(n<s_1\) take
terminal diagonals on \(U\) and suppose
\(h_i\gtrsim T_n(1+|y_i|^2)\) off \(U\). In the proof of
Lemma~\ref{bridge:weightedobs}(ii) only the source weights and the
estimate off \(U\) involve \(T\). Using \(T_n\) there gives,
with \(f=(K-E+y)u\),
\[
 \|u\|\le\ct d^{.0008}
   \left(\|f\|+T_n^{-1/2}\sqrt{\|u\|\|f\|}\right),
 \qquad \|G\|\le\ct' d^{.0016}/T_n .
\]
Denote by \(U^\circ=\mathscr A^\circ\sqcup\mathscr D^\circ\)
the installed set and its two classes on arrival at \(s_1\).

\subsection{The pending set at the first protection}

We give the counting argument with its input on numerical tests
specified separately. Write \(\theta=\theta_1\).

\begin{proposition}\label{early:snapshot}
Suppose that before \(s_1\) every freeze due to a numerical
alarm lies within \(\mathscr H_t/2\) of its center, with
\(0\le t\le m\), and the sets of such centers satisfy
\eqref{pending:joint} with exponent \(d^{23}\). Apart from
these freezes, use the screening, ordinary observations and
admission rules specified above. Then there are sets \(Y_t\)
satisfying \eqref{pending:joint} with \(p=d^{22}\), and a number
\(\epsilon_1\) such that
\begin{equation}\label{pending:firstmean}
      \E|\mathcal B_{s_1}^-|\le\epsilon_1 V_{\vol},\qquad
      \epsilon_1\le \ct\exp(-c d^{11/10}).
\end{equation}
For every \(x\) we have
\begin{equation}\label{pending:light}
\begin{aligned}
  &|\mathcal B_{s_1}^-\cap Q_{\theta_1^{-30}}(x)|>N_{s_1}^{\mathrm{cap}}\\
  &\hspace{12mm}\Longrightarrow\quad
       \dist_\infty(x,z)\le 2\mathscr W_{s_1}+\mathscr H_t
       \quad\text{for some }0\le t\le m,\ z\in Y_t .
\end{aligned}
\end{equation}
Moreover,
\begin{equation}\label{early:survival}
                   \E|\Lambda\setminus J^0|=o_d(1)V_{\vol}.
\end{equation}
\end{proposition}
\begin{proof}
At index \(s_1\) include in \(Y_{s_1}\) all the centers \(z\)
of an excess in \eqref{early:heavy}, with \(y_l=x_l\),
\(c_*=1/50\), \(r_{\mathrm{col}}=30R\). Thus the third event is membership
of \(\mathcal C\). Include also the event
\begin{equation}\label{early:manyF}
    |\{x\in Q_{\theta^{-60}}(z):F_x^{\mathrm{mask}}\}|
                           \ge d^{3L_*+80}
\end{equation}
at a center \(z\). Consider \(k\) prescribed centers at
pairwise maximum coordinate distances greater than
\(\theta^{-70}\). If \eqref{early:manyF} holds at all of them,
choose successively \(\lceil d^{71}\rceil\) failing sites in each
box with graph separation greater than \(2L_*\). This is possible
since \(\ct_R d^{2L_*}\lceil d^{71}\rceil<d^{3L_*+80}\).
Sites chosen in distinct boxes have separation at least
\(\theta^{-70}-2\theta^{-60}>2L_*\).
For each chosen site the logarithm of the number of choices
is at most \(d\log(3\theta^{-60})=O(A_1d\log d)\).
By \eqref{early:F} the joint probability is at most
\[
 \exp\big(k\lceil d^{71}\rceil
           [d\log(3\theta^{-60})-c_R d^{11/10}]\big)
 \le \exp(-kd^{70}).
\]
The first family of events has joint bound \(\exp(-kd^{50})\)
by Proposition~\ref{screen:counts}, since
\(\theta^{-70}>T_0^{-4}\). At the required separation
\(\mathscr S_{s_1}>\theta^{-70}\), both bounds are smaller
than \(T_{s_1}^{kd^{23}}\) because \(u_{s_1}\le2A_1\log d\).

Include the centers of numerical alarms at their original test
indices and the sources of distant deletions at \(t(l)\) as in
Lemma~\ref{marks:late}. For these last events the exponent is
\(d^{38}\). The union estimate following \eqref{pending:joint}
gives \(p=d^{22}\). The boxes \(Q_{\mathscr H_t}(z)\) cover all
losses due to the corresponding events, including their
descendants. Indeed the initial tests use fixed enlargements,
the rank estimate \eqref{bridge:rankcombined} adds
\(\lceil T_0^{-3}\rceil\), and each ordinary descendant before
\(s_1\) is within \(40+T_0^{-3}\) of its parent. By
Lemma~\ref{pending:offspring}, there is no second generation
from these ordinary hits. A remote deletion adds at most
\(T_t^{-2/d^{61}}\) for \(t=t(l)\). In particular
\[
 2L_*+200R+10(40+\lceil T_0^{-3}\rceil)+T_t^{-2/d^{61}}
 <\mathscr H_t/2.
\]
This leaves the other half of the radius for the possible
displacement of a numerical freeze from its center.
By the single-center bound the expected fraction of
the torus covered by these boxes is at most
\begin{equation}\label{early:heavymean}
       \sum_{t\ge0}(3\mathscr H_t)^d T_t^{d^{22}}
                \le \sum_{t\ge0} T_t^{d^{22}-51d^3}
                \le \exp(-d^{21}).
\end{equation}
Indeed \((3\mathscr H_t)^d\le T_t^{-51d^3}\), and for
\(p'=d^{22}-51d^3\) the middle sum equals
\(d^{-Ap'}/(1-q^{p'})\le e^{-d^{21}}\).

Fix \(z\) and consider \(Q_{\theta^{-30}}(z)\).
If any \(Q_{\mathscr H_t}(x)\), \(x\in Y_t\), meets
\(Q_{\theta^{-60}}(z)\), then
\(\dist_\infty(z,x)\le\mathscr H_t+\theta^{-60}\)
and \eqref{pending:light} holds. This includes the case of a
distant center at a late index. Otherwise let
\[
           f_z=|\{x\in Q_{\theta^{-60}}(z):F_x^{\mathrm{mask}}\}| .
\]
A failure of (i) at a tested center would give a count
greater than \(d^{K_\nu}/10\), hence greater than
\(d^{K_\nu}/50\), in the corresponding ball of
\eqref{early:heavy}. Indeed every proposed union has its
two classes contained in \(\mathscr A_0\) and
\(\mathscr D_{\mathrm{pre}}\), respectively. A removal due to
\(\mathcal L_{\mathrm{fr}}\) would have a center of \(\mathcal C\)
within \(200R\). Thus within the region needed below, the
only remaining cause of membership in \(B_0\) is failure of (ii).
Let \(S\) be the observation box \(Q_{\theta^{-30}}(z)\)
enlarged by \(40+\lceil T_0^{-3}\rceil\) in maximum coordinate
distance to include parents of ordinary descendants.
Every relevant site of \(B_0\) in \((B_1(S))^+\) is a mask
failure counted by \(f_z\). Thus \eqref{bridge:collarcount} bounds
the number of initially pending sites still to count in \(S\) by
\[
 \ct d^{4/3}T_0^{-4/3} f_z
 \le \ct d^{L_*+2}(1+d^{1/3}T_0^{-4/3})\, f_z.
\]
For a later veto there must be a member of the new
proposal within \(L_*\) of a failed mask test, since the old
list passed all its tests before this addition. For each such
member there are at most \(d^{401}\) possible hit sources by
the reverse degree bound. Each source can hit at most once
and each hit has at most \(d^{401}\) recipients. Vetoes are
therefore responsible for at most
\(\ct_R d^{L_*+804} f_z\) further sites.
By Lemma~\ref{pending:offspring} a pending site which is still
undecided can add at most \(d^{401}\) sites, all fully read.
This factor is used only once. All distances incurred are
bounded by
\[
  2L_*+200R+10(40+\lceil T_0^{-3}\rceil)
                         <\theta^{-60}-\theta^{-30}.
\]
The total count is thus at most
\begin{equation}\label{early:small}
 \ct(1+d^{401})\left[d^{L_*+2}(1+d^{1/3}T_0^{-4/3})
                    +d^{L_*+804}\right] f_z
       \le d^{6L_*}<\lfloor\theta^{-.001}\rfloor.
\end{equation}
Indeed \(f_z<d^{3L_*+80}\) since \eqref{early:manyF} fails
at \(z\). The largest power on the left of \eqref{early:small}
is bounded by \(4L_*+4A/3+1300<6L_*\), and
\(.001A_1>10^4L_*\). This proves \eqref{pending:light}.

For the expectation first discard the union of the boxes in
\eqref{early:heavymean}. On the complement use the expression
on the left of \eqref{early:small}, replacing \(f_z\) by the
total number of mask failures on the torus, without applying
the local cutoff on \(f_z\). In \eqref{bridge:collarcount} take
\(S\) to be this complement enlarged to include the immediate
parents. The margin \(\mathscr H_t/2\) ensures that the centers
needed for the count tests lie outside the regions affected by
the exceptional events. By \eqref{early:F},
\(\E\sum_x\ind_{F_x^{\mathrm{mask}}}\le V_{\vol}e^{-c_Rd^{11/10}}\).
Consequently
\begin{align*}
 \frac{\E|\mathcal B_{s_1}^-|}{V_{\vol}}
 &\le e^{-d^{21}}+
  \ct_R(1+d^{401})\left[d^{L_*+2}(1+d^{1/3}T_0^{-4/3})
                         +d^{L_*+804}\right]e^{-c_Rd^{11/10}}\\
 &\le \ct'_R e^{-c'_R d^{11/10}},
\end{align*}
since \(L_*,A\) are fixed. This argument applies in particular
to the part already pending after initialization. The remaining
sites outside \(J^0\) at that time are installed in \(V\subseteq U_0\).
Equation \eqref{early:initialmean} proves \eqref{early:survival}.
\end{proof}

\section{Admissible supports and decay of the inverse}
\label{sec:admit}

An installation may reduce the damping on its support to the
terminal scale. To control the inverse we test the true real
equation on vectors supported on the installed set. We use a
coarse test for the norm and a finer test to find regions in
which exponential conjugation has small cost. Both tests must be
available for proposals that are subsequently rejected.

\subsection{A local inequality and the allowed supports}
\label{admit:cover}

Fix \(a\ge a_*\), \(E\in I\) and \(m\ge2s_1\). In this section let
\(H=K+D\) be the true normalized operator on the torus and abbreviate
\(\dist_1,\dist_\infty\) to \(d_1,d_\infty\). Here the period need
only allow the balls used in the local spectral and independence
estimates to lift to the lattice. For example,
\(N>T_m^{-30d^2}\) suffices for these estimates. The constants
are uniform in the period and in the finite parameter \(a\).
Given the two initial support estimates below, the geometric
argument works for any fixed \(1/2<q<1\) and \(m\ge s_1\),
with constants allowed to depend on \(q\). It applies on any
fixed interval in \(e_1\le |E|\le e_*\) with the same two
inputs.

For an integer \(s\ge0\) and \(h>0\), let \(\mathcal O(U,x,s,h)\) mean that every
complex vector \(z\) supported on \(U\) satisfies
\begin{equation}\label{admit:obs}
 |z_x|\le e^{-h}\max_{B_s(x)}|z|
       +e^{32h}\max_{B_s(x)}|(H-E)z|.
\end{equation}
This is a measurable finite matrix condition. One can restrict \(z\) to
\(B_{s+1}(x)\) and take a maximum on its unit sphere, with the empty
support case automatic. The only signs used in the test belong to
\(U\cap B_s(x)\). The test persists under shrinking \(U\).

The initial choice of parameters for \eqref{admit:obs} is
\[
 s_*=20R,\qquad h_*=(R/4)\log d .
\]
Off \(F_x^{\mathrm{mask}}\) of \eqref{early:F},
\(\mathcal O(U,x,s_*,h_*)\) holds simultaneously for all \(U\)
whose intersection with \(B_{50R}(x)\) can be partitioned into
two classes satisfying the counts in \eqref{bridge:smallcounts}
with short radius parameter \(l_D\). Indeed the visible mask
dominates \(\mathsf D^{\,X}\), so Proposition~\ref{bridge:visible}
supplies the mask bounds there. Apply
Proposition~\ref{bridge:localprop} with its parameter \(s=l_D\)
to the restricted vector. In \eqref{bridge:localbound} the two
coefficients are \(d^{-R/4}=e^{-h_*}\) and \(d^{5R}\le e^{32h_*}\).
The same conclusion holds with \(s=r_{\mathrm{cut}}\) if the
short count holds for this choice.
The set \(U^\circ=\mathscr A^\circ\sqcup\mathscr D^\circ\)
immediately before the first protection satisfies
\eqref{early:thin}. Its two counts are at most
\(d^{K_\nu}/10\) on every ball of radius \(R_\nu\) for its
respective type, by the admission rule of Section~\ref{sec:early}.
For the local use of these counts, tests centered at points of the
respective class suffice. Indeed a ball of radius \(20R\) or
\(2r_{\mathrm{cut}}\) meeting that class is contained in the ball
of twice its radius about any such point, with
\(40R\le R_A\) and \(4r_{\mathrm{cut}}\le R_D\).

Throughout this section write \(\theta=\theta_1\).
At \(n\ge s_1\) we allow \(U\) to be any subset of the union of
\(U^\circ\) and the following three sets. We use this cover in
probability estimates only. A test on a proposed installation
uses only true signs already observed.
\begin{enumerate}[label=\textup{(\alph*)}]
\item At each site \(i\) with an ordinary slot in layer \(n\ge s_1\)
let \(\mathcal H_{i,n}=B_{40}(i)\cup H_0(i)\). These sets, fixed
after the initial screening, satisfy
\[
 |\mathcal H_{i,n}|\le d^{401},\qquad
 \sup_y\#\{i:y\in\mathcal H_{i,n}\}\le d^{401}.
\]
This follows from \eqref{marks:table} and symmetry.
For the counting argument it suffices that these sets be
specified before their respective answers and satisfy both
bounds on each realized history, with at most one slot per
site per layer. A slot for a still unknown mark has conditional hit probability
at most \(\mathfrak w_n\le\ct T_n\) by Lemma~\ref{marks:graph},
with all earlier answers, including rejections, in the history.
Write \(\mathscr D^+\) for the union of \(\mathcal H_{i,n}\)
over actual hits in these layers, including hits on pending
sites and on proposals subsequently rejected. Full observations
in a protection are treated in (c). The union is over the
whole finite run. Slots never attempted can be omitted.

\item For each site \(i\) with a mark at time \(s\) let
\(r(i)=R_s^{\mathrm{mark}}\) of \eqref{marks:geometry}, and set
\(r(i)=0\) at unmarked sites. When \(r(i)>0\), include its
cube \(Q_{r(i)}(i)\), clipping the radius in layer \(n\)
to \(\lfloor T_n^{-1/(80d^2)}\rfloor\). Together with (a)
this covers all recipients of ordinary hits from \(s_1\)
through the current layer. It also suffices for a mark
of time \(s\) observed earlier with \(T_s\ge T_n^{d^{40}}\),
since
\[
          T_s^{-\beta/d}\le T_n^{-1/d^{61}}
                              \le T_n^{-1/(80d^2)} .
\]
Exceptionally late marks used only to freeze sites do not
install those sites.

\item At protection time \(\theta_j\) allow groups \(C_{j,b}\) with
\begin{equation}\label{admit:groups}
 \begin{split}
 |C_{j,b}|&\le \ct\theta_j^{-1.185},\\
 d_\infty(C_{j,b},C_{j,b'})&\ge\Delta_j\quad(b\ne b'),\\
 \Delta_1&=c\theta^{-20},\qquad
 \Delta_j=c\theta_j^{-20d^2}\quad(j\ge2),
 \end{split}
\end{equation}
with fixed positive \(c,\ct\). A group consists of all sites
counted in one proposal. Its separation from other groups of
the same index concerns the actual sets of sites. There is no
diameter bound and no separation between different indices.
\end{enumerate}
In (c) the family can vary from one test to the next. We include
only groups through the current time and allow, in particular,
every choice of a new group compatible with those already
accepted.

\subsection{Simultaneous estimates for the tests}

\paragraph{Scale hierarchy guide.}
For \(n\ge s_1\) let \(T=T_n\). The fine length \(l=l(n)\) comes from a
sequence \(L_\alpha\), while the coarse radius \(b_n\) is chosen
directly from the clock. Use
\begin{equation}\label{admit:scales}
 \begin{aligned}
 P_0&=10^8,\quad B_{\mathrm{geo}}=10^4P_0,\quad
 L_0=\lceil\theta^{-4}\rceil,\quad L_{\alpha+1}=L_\alpha^2,\\
 l&=\min\{L_\alpha:L_\alpha\ge T^{-1}\},\qquad
                  h(l)=B_{\mathrm{geo}}d\log l,\\
 b_n&=\lceil T^{-5}\rceil,\qquad H_n=d^{32}\log(1/T),\qquad
                       N_f=\lceil d^{36}\rceil,\\
 R_n'&=\lceil T^{-10d^2}\rceil,\qquad D_n'=T^{-d^2}.
 \end{aligned}
\end{equation}
In particular \(T^{-1}\le l\le 2T^{-4}\), and \(l\le T^{-2}\)
if \(l>L_0\) by the minimality of the scale. We have
\[
 N_f l\ll b_n\ll D_n'\ll R_n',\qquad H_n/h(l)\asymp d^{31}/B_{\mathrm{geo}}
\]
uniformly in the layer. The last two length parameters are used
for paths. Let \(\mathcal E_n(U)\) consist of the centers failing
\(\mathcal O(U,x,l,h(l))\) and set
\[
 Y_n(U)=\{x:d_1(x,\mathcal E_n(U))>N_f l\}.
\]
An edge has cost one if both ends lie in a specified set \(Y\) and
cost zero otherwise. Let \(r_Y\) denote the corresponding path
pseudometric.

\begin{theorem}[Simultaneous geometric bounds]\label{admit:events}
For every sufficiently large \(d\) and fixed finite \(a\ge a_*\)
there is a deterministic Borel set \(I'=I'(d,a)\subseteq I\),
independent of \(m,N\), with
\[
 |I\setminus I'|\le 2L_0^{-2B_{\mathrm{geo}}d}
              +\frac{\theta^{2d^{32}}}{1-q^{2d^{32}}}=o_d(1)
\]
uniformly in \(a\). For each fixed \(E\in I'\) and each
\(s_1\le n\le m\) there are events \(Z_n(x)\) such that
\begin{equation}\label{admit:joint}
 \PP\Big(\bigcap_{i=1}^k Z_n(x_i)\Big)\le T^{d^{25}k}
 \quad\text{if}\quad
 d_\infty(x_i,x_j)>T^{-20d^2}/10\quad(i\ne j).
\end{equation}
They cover the following alternatives at \(x\), simultaneously for
every support allowed at that layer.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\mathcal O(U,x,b_n,H_n)\) fails.
\item A path from \(x\) reaches \(d_\infty\)-distance at least \(R_n'/2\)
at cost at most \(D_n'\) for \(Y_n(U)\).
\end{enumerate}
For (i) alone one has the joint bound \(T^{d^{27}k}\) at
\(d_1\)-separations greater than \(300b_n\).
These are unconditional probabilities. The inclusions need the
support assumptions only on the realizations to which they are
applied.
\end{theorem}

\begin{proof}
We transfer the local inequality across an annulus and bound the
probability that no such annulus is available. The signs and
marks can be counted under their original laws. For the ordinary
hits we use conditional probabilities at the time of each test.

\paragraph{A choice of annulus.}
At the target \(\mathcal O(U,x,L,H')\) first replace \(U\)
by \(U_L=U\cap B_{L+1}(x)\) and \(z\) by \(P_{U_L}z\).
This leaves both \(z\) and \((H-E)z\) unchanged on \(B_L(x)\).
It suffices to use smaller tests in an interior annulus, where
all the test balls are contained in \(B_L(x)\).

Consider two parameter pairs \((s,h)\) and \((L,H')\), with \(h\ge1\),
\(H'\ge3h/2\), \(s<L\), and
\begin{equation}\label{admit:vol}
 \log(2+\sqrt{2d})+\log |B_{L+1}|\le H'/10.
\end{equation}
Suppose that for all integers \(L/3\le b\le2L/3\) the true Dirichlet
restriction satisfies
\begin{equation}\label{admit:spec}
       \dist(E,\spec H_{B_b(x)})\ge e^{-5H'} .
\end{equation}
Let \(p=\lceil12H'/h\rceil\). Assume that one such \(b\) can be chosen
so that the annulus
\(|d_1(x,y)-b|\le (p+1)s+2\) has no center failing the smaller test
\(\mathcal O(U_L,y,s,h)\), and \((p+1)s+2<L/4\).
Then \(\mathcal O(U,x,L,H')\) holds.

Indeed, put \(Z_{\max}=\max_{B_L(x)}|z|\),
\(F=\max_{B_L(x)}|(H-E)z|\). Starting on the shell of radius
\(b+1\), use \eqref{admit:obs} at successive maximizing sites.
The centers stay in the annulus and the test balls in
\(B_L(x)\). Thus
\[
 \max_{d_1(x,y)=b+1}|z_y|
 \le e^{-ph}Z_{\max}+e^{32h}F\sum_{j=0}^{p-1}e^{-jh}
 \le e^{-12H'}Z_{\max}+2e^{32h}F.
\]
Solving the restricted equation by \eqref{admit:spec} and bounding
the boundary hopping by \(\|K\|\le\sqrt{2d}\) gives
\[
 |z_x|\le e^{5H'} |B_{L+1}|^{1/2}
         \big(F+\sqrt{2d}\,(e^{-12H'}Z_{\max}+2e^{32h}F)\big).
\]
By \eqref{admit:vol} the coefficient of \(Z_{\max}\) is at most
\(e^{(5.1-12)H'}\le e^{-H'}\). That of \(F\) is at most
\(3e^{(5.1+64/3)H'}\le e^{32H'}\).
A ball of exceptional centers of radius \(w\) excludes at most
\(2w+2(p+1)s+7\) integers \(b\), by projection on the distance
from \(x\). Fewer than \(L/4\) exclusions in total suffice
to choose \(b\).

\paragraph{A common set of energies.}
The pairs \((L,H')=(L_\alpha,h(L_\alpha))\) and \((b_n,H_n)\)
both satisfy \eqref{admit:vol}. In fact
\[
 \log(2+\sqrt{2d})+d\log(2L+3)
 \le 3d\log L\le H'/10 ,
\]
since \(\log b_n\le 6\log(1/T_n)\).
Let \(p_{L,H'}(E)\) be the probability of failure of
\eqref{admit:spec} at the origin on the infinite lattice.
For each fixed sign configuration on \(B_L\) and each radius
\(b\), the excluded energies lie in at most \(|B_L|\) intervals
of length \(2e^{-5H'}\). Summing over the radii and averaging
over the signs with their probability weights gives
\begin{align*}
 \int_I p_{L,H'}(E)\,\dd E
 &\le 2(L+1)|B_L|e^{-5H'},\\
 \big|\{E\in I:p_{L,H'}(E)>e^{-2H'}\}\big|
 &\le 2(L+1)|B_L|e^{-3H'}\le e^{-2H'} .
\end{align*}
Thus we discard a Borel set, since the probability is a finite
average of Borel functions. Translation invariance gives the same
set for all centers. We sum the exclusions once per \(L_\alpha\) and once
per \(b_n\), even beyond the chosen terminal index. Denoting
the remaining Borel set by \(I'=I'(d,a)\), we get
\begin{equation}\label{admit:energy}
 \begin{aligned}
 |I\setminus I'|
 &\le\sum_{\alpha\ge0}L_0^{-2^{\alpha+1}B_{\mathrm{geo}}d}
                    +\sum_{n\ge s_1}T_n^{2d^{32}}\\
 &\le 2L_0^{-2B_{\mathrm{geo}}d}
             +\frac{\theta^{2d^{32}}}{1-q^{2d^{32}}}=o_d(1).
 \end{aligned}
\end{equation}
The Dirichlet matrices use \(D_i=a(1+X_i)\) throughout. Their
laws are independent of the terminal index, and only the number
of their eigenvalues enters the length bound. Hence
\eqref{admit:energy} is uniform in \(a\). At each fixed \(E\in I'\)
the probability bound \(e^{-2H'}\) holds in every period in
which the ball embeds, with independence for disjoint balls
of true signs. Only scales up to the given layer are needed
on that period.

\paragraph{Ordinary hits and marked cubes.}
For \(k\) disjoint prescribed \(B_{R_D}\), the chance that every one
contains more than \(d^{470}/10\) sites of \(\mathscr D^+\) is at most
\begin{equation}\label{admit:stars}
                    \exp(-k d^{65}).
\end{equation}
In fact at least \(k d^{69}/10\) successful slots must have recipient
sets meeting the union. Count such a hit once even when it goes to
several balls. Predictably restrict the trials to the sets meeting
that union. By the incoming bound, the sum of conditional success
probabilities on any path is at most
\[
 \ct k |B_{R_D}| d^{401}\sum_{n\ge s_1}T_n
 \le \ct_{R_D,q} k d^{R_D+401}\theta\le k .
\]
The supermartingale used in Proposition~\ref{screen:counts}
bounds the probability by
\(\exp((e-1)k-kd^{69}/10)\le\exp(-kd^{65})\), proving
\eqref{admit:stars} with no independence hypothesis on the
sets recorded.

For any distinct prescribed centers \(i_\alpha\) and integers
\(v_\alpha\ge1\),
\begin{equation}\label{admit:mark}
 \PP\{r(i_\alpha)\ge v_\alpha\text{ for all }\alpha\}
       \le\prod_\alpha \ct(2v_\alpha+1)^{-d/\beta}.
\end{equation}
A radius at least \(v\) requires
\(T_s\le(2v+1)^{-d/\beta}\). Apply \eqref{marks:deletion}
to the original graph at each choice of times, then use
\eqref{marks:weights} to sum over these times separately.
This gives \eqref{admit:mark} for all the inspections at once.

\paragraph{Insertion at a fine scale.}
For the induction take the full cover by the old thin sets and
\(\mathscr D^+\). Add the cube of each positive-radius center at
the first \(L_\alpha\ge4d r(i)\), using its full radius.
Add the first protection groups at \(L_0\). For \(j\ge2\) insert all
groups of index \(j\) at the first \(L_\alpha\) for which
\begin{equation}\label{admit:insert}
                      \theta_j^{-1.185}\le L_\alpha^{1/4}.
\end{equation}
No such \(j\) is inserted at \(L_0\) because \(\theta_2\le\theta^{d^4}\).
The groups in this construction may be arbitrary subject to
\eqref{admit:groups}. They may also be absent. The bad center sets
constructed below do not depend on which groups are used.
For each scale reached we construct a random set
\(\mathcal F_\alpha\) such that outside it
\(\mathcal O(U,x,L_\alpha,h(L_\alpha))\) holds for every subset
of the cover so far, with
\begin{equation}\label{admit:fine}
 \PP(x_i\in\mathcal F_\alpha,\ 1\le i\le k)
 \le L_\alpha^{-P_0dk}
 \quad\text{if }d_1(x_i,x_j)>300L_\alpha\quad (i\ne j).
\end{equation}

At level \(L=L_\alpha\), include \(x\) as exceptional whenever
\(B_{L+1}(x)\) meets a newly inserted marked cube. Its center
is within \(B_{2L}(x)\), since \(d r(i)\le L/4\), and there
are at most \(L^{2d}\) choices of this center. For separated roots
the centers are distinct. At \(\alpha=0\) use \(v=1\) in
\eqref{admit:mark}. At \(\alpha\ge1\) use
\(v=\lfloor\sqrt L/(4d)\rfloor+1\), since insertion did not
occur at \(\sqrt L\). The joint bound is
\[
 \left(\ct L^{2d}(2v+1)^{-d^{101}}\right)^k
                          \le L^{-100P_0dk}.
\]
For the first level this uses
\(d\log L_0=O(A_1d\log d)=o(d^{101})\), and at subsequent
levels \(\log(2v+1)\ge (\log L)/3\).

At \(L=L_0\) also flag the root \(x\) for any of the following events.
\begin{itemize}
\item A shell event \(F_y^{\mathrm{mask}}\) occurs at \(y\in B_L(x)\).
\item Some \(z\in B_{2L}(x)\) has more than \(d^{470}/10\) points of
\(\mathscr D^+\) in \(B_{R_D}(z)\).
\item The spectral test \eqref{admit:spec} fails at \(L,h(L)\).
\end{itemize}
Each type has joint bound at most \(L^{-100P_0 d k}\). For the first
type, the \(k\) selected \(B_{L_*}\) are disjoint. For the second, the
\(k\) selected \(B_{R_D}\) are disjoint, so \eqref{admit:stars} applies.
The position cost in both cases is at most \(L^{2dk}\) and
\(d^{11/10}\gg d\log L_0\). For the third, use the spectral probability
bound already proved.

At a root with none of these exceptions, the tests with
parameters \((s_*,h_*)\) hold at all interior centers needed
for the truncated union of the thin sets.
Indeed the short counts from old and new
sites together are at most \(d^{470}/5\), the long counts are unchanged,
and all the smaller balls used for these counts have centers within
\(B_{2L}(x)\). The new marked cubes do not meet \(B_{L+1}(x)\).
By \eqref{admit:groups} at most one first group meets \(B_{2L}(x)\).
Declare the \((s_*+1)\)-neighborhood of each of its sites in this
ball temporarily bad at the small scale. Outside those neighborhoods
the small tests still apply, by their dependence only on the support
within distance \(s_*+1\). With \(p=\lceil12 h(L)/h_*\rceil=O_{R,A_1}(d)\),
the number of excluded radii is at most
\[
 \ct_{R,A_1}(1+\theta^{-1.185})d
 \le \ct'_{R,A_1} d\,\theta^{4-1.185}L_0=o_d(L_0).
\]
The annulus estimate gives the assertion at \(L_0\). The radius
can depend on the actual group, since \eqref{admit:spec} covers
every possible radius. No enumeration of group shapes or positions
is involved.

For \(\alpha\ge1\) put \(s=L_{\alpha-1}\), \(L=L_\alpha=s^2\). In addition to the
new-cube and spectral flags, flag \(x\) if \(B_L(x)\) contains \(100\)
points of \(\mathcal F_{\alpha-1}\) at pairwise \(d_1\)-distance \(>300s\).
This last event has joint bound
\[
           (L^{2d}s^{-P_0d})^{100k}\le L^{-40P_0 d k}.
\]
Indeed all the lists at separated parent roots remain mutually
separated at the smaller scale. Off that flag, at most \(99\) balls
of radius \(300s\) cover the old bad centers in \(B_L(x)\).

For every newly inserted protection index \(j\ge2\),
\eqref{admit:insert} failed at \(\sqrt L\), so
\(L^{1/8}<\theta_j^{-1.185}\le L^{1/4}\). Consequently
\[
 \Delta_j>cL^{20d^2/(8\cdot 1.185)}>4L,\qquad
 \sum_{j\ {\mathrm{newly\ inserted}}}\ct\theta_j^{-1.185}
              \le \frac{\ct L^{1/4}}{1-q^{1.185}}.
\]
Here the heights form a subsequence of the geometric clock,
and at most one group of each index meets \(B_{2L}(x)\).
Exclude also the \((s+1)\)-neighborhoods of these new sites.
Now \(p=24\) and the number of excluded radii is at most
\(\ct_q(100+L^{1/4})\sqrt L=o_d(L)\), uniformly at all
subsequent levels. This proves the induction step on applying
the annulus estimate to the truncated support.

Let \(\mathcal F_\alpha\) consist of the centers at which any
of these exceptions occurs. There are at most four types, each
with joint probability at most \(L^{-40P_0dk}\). Assigning a type to
each root and retaining the largest class gives an upper
bound \(4^k L^{-10P_0dk}\le L^{-P_0dk}\), proving
\eqref{admit:fine} even if the true-sign, slot and mark events
are dependent.

\paragraph{The current fine and coarse bounds.}
At \(l=L_\alpha=l(n)\), add to \(\mathcal F_\alpha\) all
centers where \(B_{l+1}\) meets a clipped marked cube not
yet inserted. The unclipped radius exceeds \(l/(4d)\), and
\[
       T^{-1/(80d^2)}\le l^{1/(80d^2)}< l/(4d).
\]
There are again at most \(l^{2d}\) choices for the cube center.
By \eqref{admit:mark} with \(v=\lfloor l/(4d)\rfloor+1\)
and the two-type bound, the enlarged set \(F_n'\) satisfies
\begin{equation}\label{admit:flags}
 \PP(x_i\in F_n',\ 1\le i\le k)\le l^{-10^7dk}
       \quad\text{at pairwise }d_1\text{-distances }>300l .
\end{equation}
Write \(C_*\) for the current sites from protection groups whose
indices have not yet been inserted. Then, simultaneously for the
supports under consideration,
\begin{equation}\label{admit:dom}
 \mathcal E_n(U)\subseteq F_n'\cup\{x:d_1(x,C_*)\le l+1\}.
\end{equation}
Each such index \(j\) has
\[
      l<\theta_j^{-4.74},\qquad
      \Delta_j=c\theta_j^{-20d^2}\gg T^{-6}.
\]
Indeed, \(T^{-1}\le l<\theta_j^{-4.74}\) implies
\(\Delta_j>cT^{-20d^2/4.74}\). If \(C_*\ne\varnothing\),
then \(T\le\theta_2\le\theta^{d^4}\), whence \(l>L_0\)
and \(l\le T^{-2}\). Each \(B_{2b_n}\) meets at most one
such group per index, with at most \(\ct_q T^{-1.185}\)
sites in total.

Take \(p=\lceil12 H_n/h(l)\rceil\le \ct d^{31}\) and
\(K_*=\lceil d^{27}\rceil\). If \(B_{b_n}(x)\) has fewer than \(K_*\)
mutually \(300l\)-separated flags (strict separations), cover its flags
by fewer than \(K_*\) balls of radius \(300l\). Include the \((l+1)\)-balls
at the relevant sites of \(C_*\). The excluded radial length is at most
\[
 \ct_q d^{31}l\big(d^{27}+\ind_{\{C_*\ne\varnothing\}}T^{-1.185}\big)
 \le \ct_q d^{31}(2d^{27} T^{-4}+T^{-3.185})=o_d(b_n).
\]
Thus the coarse test holds except for the spectral failure at
\(b_n,H_n\) and the indicated flag event. At \(k\) prescribed roots at
pairwise \(d_1\)-distances greater than \(300b_n\), these two types have
respective joint bounds
\[
       T^{2d^{32} k},\qquad
       \big(|B_{b_n}|l^{-10^7d}\big)^{K_*k}
                        \le T^{10^6 d^{28} k}.
\]
Indeed \(|B_{b_n}|\le T^{-6d}\) and \(l^{-1}\le T\), and
the selected flags at distinct roots are mutually separated.
The union bound by types gives an upper bound
\(2^k T^{5\cdot10^5d^{28}k}\le T^{d^{27}k}\), proving
the assertion about (i).

\paragraph{Paths of small cost.}
By \eqref{admit:dom}, every zero-cost edge for \(Y_n(U)\) has both
ends in a cube of radius \(P_*=\lceil3(N_f+2)l\rceil\) centered at a
point of \(F_n'\) or of \(C_*\). Use an auxiliary graph with a free jump
between any two sites of each such cube, and a paid edge of cost one
between nearest neighbors. Different sites of a protection group
supply separate cubes. The auxiliary graph has no free edge between
group members solely on account of their membership.

Suppose alternative (ii) holds. In the auxiliary graph take a
path of least cost reaching distance \(R_n'/2\) or more from
\(x\), breaking ties by the least number of edges.
Stop at its first exit. Write \(p_1\) for its paid length and
\(k_F,k_C\) for its numbers of jumps certified by flags and protection
sites respectively. Choose one certificate cube for each jump.
No cube is used twice, since two uses and the intervening segment
could be replaced by one jump. Replace each jump by a walk through
its center of length at most \(2dP_*\). This gives one lattice walk
of length at most
\[
           m_0=p_1+2dP_*(k_F+k_C)\ge R_n'/2,\qquad p_1\le D_n' .
\]

For a given uninserted index \(j\), list the first encountered jump
center of each distinct group in order along this walk. Consecutive
entries are at least \(\Delta_j\) apart. The number of groups of that
index used is thus at most \(1+m_0/\Delta_j\). Counting all their sites,
\begin{align}
 2dP_* k_C
 &\le \ct dP_*\sum_{j\ {\mathrm{uninserted}}}
       \theta_j^{-1.185}(1+m_0/\Delta_j)\nonumber\\
 &\le \ct_q dP_*T^{-1.185}
     + \ct d^{37}m_0\sum_{j\ge2}\theta_j^{20d^2-1.185-4.74}
       \le T^{-6}+o_d(1)m_0 .\label{admit:walk}
\end{align}
The same walk is used for every index. In the coefficient of
\(m_0\) we used \(l<\theta_j^{-4.74}\) before enlarging the sum.
In detail,
\begin{align*}
 dP_* T^{-1.185}
 &\le\ct d^{37}T^{-5.185}=o_d(T^{-6}),\\
 d^{37}\sum_{j\ge2}\theta_j^{20d^2-1.185-4.74}
 &\le \frac{d^{37}\theta_2^{20d^2-5.925}}
               {1-q^{20d^2-5.925}}=o_d(1).
\end{align*}
Since \(D_n'+T^{-6}=o_d(R_n')\) and \(m_0\ge R_n'/2\),
\eqref{admit:walk} leaves
\[
  2dP_*k_F=m_0-p_1-2dP_*k_C
     \ge (1-o_d(1))m_0-D_n'-T^{-6}\ge m_0/2.
\]

Keep every other flag jump, starting with the first flag jump.
The retained cubes are pairwise disjoint. Otherwise the portion from
the first start to the second end, containing at least three jumps,
could be replaced by two jumps via an intersection point.
For the selected centers \(y_1,\ldots,y_j\) with \(y_0=x\) this gives
\begin{align*}
 d_1(y_i,y_{i'})&>2P_*>300l \quad(1\le i<i'\le j),\\
 j&\ge R_n'/(16dP_*),\qquad
 \sum_{i=1}^j d_1(y_{i-1},y_i)\le m_0\le8dP_*j .
\end{align*}
There are at most \(2^{dj}\binom{\lfloor8dP_*j\rfloor+dj}{dj}\)
such lists, by recording the signs and absolute values of the \(dj\)
components of shortest coordinate increments. This is at most
\([2\exp(1)(1+8P_*)]^{dj}\le l^{3dj}\) for large \(d\).
Every selected center is within \(R_n'/2+P_*+1\) of \(x\) in maximum
distance. For the separated roots in \eqref{admit:joint}, all selected
lists are therefore mutually separated as required by
\eqref{admit:flags}. The existence of these lists is an event using
only the flags. Its joint probability is at most
\[
   \left(\sum_{j\ge R_n'/(16dP_*)} l^{-(10^7-3)dj}\right)^k
                           \le T^{d^{27}k},
\]
where \(R_n'/(16dP_*)\ge T^{-d^2}\) follows from
\(P_*\le\ct d^{36}T^{-4}\).
Take \(Z_n(x)\) to be the union of this event and the two
exceptions to the coarse test. Since the separation in
\eqref{admit:joint} exceeds \(300b_n\), the two-type bound
for the coarse and path events gives
\[
          2^kT^{d^{27}k/2}\le T^{d^{25}k}.
\]
Only the lists of separated flags and the coarse exceptions
entered this probability. It is therefore valid simultaneously
for all the allowed supports.
\end{proof}

\subsection{Tests on increasing supports}

In each layer the test on the current set uses a reference
set from the preceding layer. The reference remains fixed
while the support is enlarged. This distinction is needed to
keep the losses independent of the number of proposals.
\begin{proposition}[Admission at the current clock]\label{admit:rule}
Use the following tests before accepting an increase in the permanent
set. The first protection is carried out with no other additions
interleaved.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The coarse condition at \(n\ge s_1\) is that at every \(x\) there
is at least one \(i\in[s_1,n]\) for which
\(\mathcal O(U,x,b_i,H_i)\) holds.
During the first protection this is the only test.
\item At the end of the first protection, let \(C^{(1)}\) be
the union of its accepted additions. The two reference sets are
\[
 U_*=U^\circ\cup C^{(1)},\qquad
 \mathcal X_\circ=\{x:d_\infty(x,C^{(1)})>\theta^{-1}\}.
\]
For the remainder of that layer use
\[
 \mathcal X_{s_1}(U)=Y_{s_1}(U)\ \cup\
 \{x\in \mathcal X_\circ:d_\infty(x,U\setminus U_*)>\theta^{-3}\}.
\]
In later layers let \(U_-, \mathcal X_-\) denote the preceding layer's final
permanent set and final good set. Use
\begin{equation}\label{admit:carry}
 \mathcal X_n(U)=Y_n(U)\ \cup\
 \{x\in \mathcal X_-:d_\infty(x,U\setminus U_-)>R_{n-1}'\}.
\end{equation}
In each case the reference pair is fixed throughout the indicated
part of a layer. Distance from the empty set is infinite.
\item Once (b) applies, require
\begin{equation}\label{admit:path}
 d_\infty(x,y)\ge R_n'\quad\Longrightarrow\quad
                    r_{\mathcal X_n(U)}(x,y)>D_n' .
\end{equation}
\end{enumerate}
The first coarse test holds on \(U^\circ\). Conditions (b)--(c) can
start on \(U_*\) with no further rejection. Advancing a layer without
increasing \(U\) preserves admission. Whenever a proposed addition \(A'\)
to an admitted set fails, there is a site \(x\) with \(Z_n(x)\)
at maximum coordinate distance at most \(2R_n'\) from \(A'\).
During the first protection we may take the distance at most
\(b_n+1\) and the coarse exception alone. A refusal restores
the admitted set and retains all information already observed.
These statements apply to the covers of Section~\ref{admit:cover}.
\end{proposition}

\begin{proof}
First \eqref{early:thin} implies every coarse and fine test in
\eqref{admit:scales} for \(U^\circ\). Fix one of the pairs \((s,h)\).
Multiply \(z\) by
\(V(y)=e^{-d^{-2}d_1(x,y)}\ind_{B_{s-1}(x)}(y)\).
On internal edges the commutator \([K,V]z\) is bounded in norm by
\(\ct\sqrt d\,d^{-2}\|Vz\|\). Indeed the multiplier changes by at most
\(2d^{-2}\) times the input multiplier, and the absolute hopping has
norm at most \(\sqrt{2d}\). The boundary term is bounded by
\(\ct\sqrt d\, e^{-d^{-2}(s-1)} |B_s|^{1/2}\max_{B_s}|z|\).
Apply \eqref{early:thin} to \(Vz\) and absorb the internal term to get
\[
 |z_x|\le 2d^{.001}|B_s|^{1/2}
   \left(\max_{B_s}|(H-E)z|
                  +\ct\sqrt d\,e^{-d^{-2}(s-1)}\max_{B_s}|z|\right).
\]
At both choices in \eqref{admit:scales},
\[
 h+\log|B_s|\le\ct d^{32}\log s,\qquad
 \frac{d^{34}\log s}{s}\longrightarrow0
\]
uniformly since \(s\ge \theta^{-1}\). Together with
\eqref{admit:vol} this gives \eqref{admit:obs}.

For a partial state of the first protection define
\(C^{(1)}\) and \(\mathcal X_\circ\) using the additions so far.
In the auxiliary graph of the proof of Theorem~\ref{admit:events},
use free cubes of radius
\(P_\circ=2\lceil\theta^{-1}\rceil\) at each added site, with no
flag cubes. For a shortest auxiliary path between specified endpoints
use the same walk length \(m_0=p_1+2dP_\circ k_C\). By first visits
to distinct groups,
\[
 2dP_\circ k_C\le \ct' d\theta^{-2.185}(1+c^{-1}m_0\theta^{20})
                 \le o_d(1)(\theta^{-3}+m_0).
\]
Indeed the coefficients relative to the two summands are
\(O(d\theta^{.815})\) and \(O(d\theta^{17.815})\), respectively.
The original pseudometric is at least the auxiliary cost
\(p_1=m_0-2dP_\circ k_C\). Since \(m_0\ge d_\infty(x,y)\),
we obtain
\begin{equation}\label{admit:shortmetric}
     r_{\mathcal X_\circ}(x,y)\ge d_\infty(x,y)/2
                     \qquad(d_\infty(x,y)\ge\theta^{-3}).
\end{equation}
This gives \eqref{admit:path} at \(U_*\) because
\(\mathcal X_{s_1}(U_*)\supseteq \mathcal X_\circ\). On any subsequent layer change,
the coarse condition persists by definition and \(\mathcal X_n(U_-)\supseteq \mathcal X_-\).
Divide a path into segments, cutting each segment at the first time
it reaches maximum distance \(R_{n-1}'\) from its starting point.
For endpoints at distance at least \(R_n'\) there are at least
\(\lfloor R_n'/R_{n-1}'\rfloor\) complete segments, by the triangle
inequality and the strict bound on the remainder. Their costs
suffice since
\[
 \frac{\lfloor R_n'/R_{n-1}'\rfloor D_{n-1}'}{D_n'}
 \ge (\tfrac12 q^{-10d^2}-1)q^{d^2}>1
\]
for large \(d\). Here the factor \(1/2\) allows for rounding.

A newly failing coarse condition at \(x\) fails in particular for
\(i=n\). Its old passing test was affected, so \(x\) is within \(b_n+1\)
of \(A'\). For a failure of \eqref{admit:path} choose a path of cost
at most \(D_n'\) with endpoint distance at least \(R_n'\). Truncate it
the first time its maximum-distance diameter reaches \(R_n'\) and
start the retained portion at a point realizing this diameter with
the last point. The retained portion has diameter \(R_n'\) and
still violates \eqref{admit:path}. Its old cost exceeded \(D_n'\),
so at least one edge has just lost its unit cost. One of the two
endpoints \(x\) of this edge has just left \(\mathcal X_n\).
A change in \(Y_n\) at \(x\) requires a changed fine test within
\(N_f l\), and that test uses the support only within \(l+1\).
A change in the second set in \eqref{admit:carry} requires a
new site within \(R_{n-1}'\). Thus
\[
 d_\infty(x,A')\le\max\{(N_f+1)l+2,R_{n-1}'\}\le 2R_n',
\]
with \(\theta^{-3}\) in place of \(R_{n-1}'\) in the first layer.
At least one end of the retained portion lies at distance
\(\ge R_n'/2\) from \(x\). The cost to that end, measured using
\(Y_n\subseteq\mathcal X_n\), is at most \(D_n'\). This proves
the asserted inclusion in the event of
Theorem~\ref{admit:events}.
\end{proof}

Only tests determined within \(2R_n'\) of their centers can
change once the preceding reference set is stored. The
violating path just extracted has diameter \(R_n'\).
Thus one can test the changed sites and paths in the
\(6R_n'\)-neighborhood of the proposed addition. Two or more
additions at mutual distances greater than \(20R_n'\) can
be tested separately against the old admitted set, since a
new witness and every test on the extracted path involve
at most one of them. At the first protection only coarse tests
in the \(2(b_{s_1}+1)\)-neighborhood are needed.
For \(k\) deterministic anchors at separations greater than
\(T^{-20d^2}\), moving each witness to an anchor within
\(T^{-15d^2}\) allows at most \(T^{-16d^3}\) choices per anchor,
and the witnesses still meet the separation of
\eqref{admit:joint}. Thus the joint bound is
\[
           T^{-16d^3 k} T^{d^{25} k}\le T^{d^{24}k}.
\]
If this displacement is unavailable, we retain the witness
itself as the center. Neither estimate conditions on a random
choice of anchors.

\subsection{Norm estimates for vectors on the installed set}

Write \(F=(H-E)z\) and suppose \(\supp z\subseteq U\). At an accepted
coarse state, choose one passing index for each center and group the
centers by that index. For each fixed radius \(s\) the sum of the squared
local maxima of a vector is bounded by \(|B_s|\) times its squared norm,
by bounding each squared maximum by a local square sum. Thus
\[
 \|z\|\le \sum_{i=s_1}^n |B_{b_i}|^{1/2}
            (e^{-H_i}\|z\|+e^{32H_i}\|F\|).
\]
Since \(|B_{b_i}|^{1/2}\le T_i^{-4d}\), the two coefficients
are bounded respectively by
\begin{align*}
 \sum_{i=s_1}^n T_i^{d^{32}-4d}
 &\le \theta^{d^{32}-4d}/(1-q^{d^{32}-4d})=o_d(1),\\
 \sum_{i=s_1}^n T_i^{-32d^{32}-4d}
 &\le T^{-32d^{32}-4d}/(1-q^{32d^{32}+4d})
                         \le 2T^{-33d^{32}}.
\end{align*}
In particular
\begin{equation}\label{admit:full}
                  \|z\|\le 4T^{-33d^{32}}\|F\|\le T^{-34d^{32}}\|F\| .
\end{equation}

We next retain a bound from an old support in regions far
from the additions. Denote the former support and the region
in which the old bound holds by \(U_{\mathrm{old}}\) and \(\mathcal X_0\).
Suppose \(U_{\mathrm{old}}\subseteq U\) and
\(\|P_{\mathcal X_0}z\|\le A_0\|(H-E)z\|\) for \(z\) supported on
\(U_{\mathrm{old}}\), with \(A_0\ge0\). Let \(D'=U\setminus U_{\mathrm{old}}\).
For \(0<\alpha\le1\) and \(D_0>0\) take
\[
 b_0=e^{-\alpha D_0},\qquad
 \psi(x)=\min(1,b_0e^{\alpha r_{\mathcal X_0}(x,D')})-b_0 ,
\]
with \(\psi=1-b_0\) for \(D'=\varnothing\). Then \(\psi z\) is supported
in \(U_{\mathrm{old}}\). Along a nearest-neighbor edge,
\[
 |\psi(x)-\psi(y)|\le \ct\alpha(\psi(y)+b_0)
                             \ind_{\mathcal X_0}(x)\ind_{\mathcal X_0}(y).
\]
Using the commutator in the old estimate gives
\begin{align*}
 \|P_{\mathcal X_0}\psi z\|
 &\le A_0\|(H-E)\psi z\|\\
 &\le A_0\big(\|F\|+\ct\sqrt d\,\alpha
            (\|P_{\mathcal X_0}\psi z\|+b_0\|z\|)\big).
\end{align*}
Whenever \(\ct\sqrt d\,\alpha A_0=o_d(1)\) and
\(b_0 T^{-34d^{32}}=o_d(1)\), absorb the first commutator term and
use \eqref{admit:full} on the second. Explicitly the total
coefficient of \(\|F\|\) after division by \(1-b_0\) is at most
\[
 A_0\frac{1+4\ct\sqrt d\,\alpha b_0 T^{-33d^{32}}}
               {(1-b_0)(1-\ct\sqrt d\,\alpha A_0)}
 \le 3 A_0 .
\]
Here \(\sqrt d\,\alpha b_0 T^{-33d^{32}}\le
(\sqrt d\,T^{d^{32}})(b_0 T^{-34d^{32}})=o_d(1)\).
Consequently
\begin{equation}\label{admit:persist}
       \|P_{\mathcal X_0\cap\{r_{\mathcal X_0}(\cdot,D')\ge D_0\}} z\|
                           \le 3A_0\|F\|.
\end{equation}

During the first protection take \(U_{\mathrm{old}}=U^\circ\),
\(\mathcal X_0=\Lambda\), \(A_0=d^{.001}\), \(\alpha=d^{-2}\) and
\(D_0=\theta^{-1}\). We have
\[
 \sqrt d\,\alpha A_0=d^{-1.499},\qquad
 b_0\theta^{-34d^{32}}=
 \exp(34d^{32}\log(1/\theta)-d^{-2}\theta^{-1})=o_d(1).
\]
Graph distance dominates maximum coordinate distance, so
\begin{equation}\label{admit:firstlocal}
                \|P_{\mathcal X_\circ} z\|\le 3d^{.001}\|F\| .
\end{equation}

For the ordinary rule of Proposition~\ref{admit:rule} we claim
\begin{equation}\label{admit:local}
     \|P_{\mathcal X_n(U)} z\|\le A_n'\|F\|,\qquad
                           A_n'=T^{-d^{3/2}/10}.
\end{equation}
On \(Y_n(U)\), \eqref{admit:obs} can be iterated \(N_f\) times with
\(s=l\), since each successive center stays within \(N_f l\) of the
first one. Taking norms as above gives
\[
 \|P_{Y_n(U)}z\|\le |B_{N_f l}|^{1/2}
   (e^{-N_f h(l)}\|z\|+2e^{32h(l)}\|F\|)
                    \le T^{-d^{3/2}/20}\|F\|.
\]
For the last inequality we used \eqref{admit:full} and
\begin{align*}
  N_f h(l)&\ge B_{\mathrm{geo}}d^{37}\log(1/T),\\
  32h(l)&\le160B_{\mathrm{geo}}d\log(1/T),\qquad
      \log |B_{N_f l}|\le\ct d\log(1/T).
\end{align*}
In particular the exponent of \(T\) in the first term after
substitution is at least \(B_{\mathrm{geo}}d^{37}-34d^{32}-\ct d\).
The loss in the second is at most
\((160B_{\mathrm{geo}}+\ct)d<d^{3/2}/21\) for sufficiently large \(d\).

For the extra sites kept just after the first protection, use
\eqref{admit:persist} with the support \(U_*\), \(\mathcal X_0=\mathcal X_\circ\),
\(A_0=3d^{.001}\), \(\alpha=\theta^{3/2}\) and
\(D_0=\theta^{-3}/2\). The required lower bound on the old distance
follows from \eqref{admit:shortmetric}. Here
\[
 \sqrt d\,\alpha A_0=3d^{.501}\theta^{3/2}=o_d(1),\qquad
 b_0\theta^{-34d^{32}}=\exp\big(34d^{32}\log(1/\theta)
                          -\tfrac12\theta^{-3/2}\big)=o_d(1).
\]
The added coefficient \(9d^{.001}\) and the bound on \(Y_{s_1}(U)\)
sum to at most \(\theta^{-d^{3/2}/10}\).
On later layers take \(U_{\mathrm{old}}=U_-\), \(\mathcal X_0=\mathcal X_-\) and use the induction
hypothesis \(A_0=A_{n-1}'\). Put
\[
       \alpha=T_{n-1}^{2d^{3/2}},\qquad D_0=D_{n-1}'/2 .
\]
The old path condition gives the distance requirement on the sites
kept in \eqref{admit:carry}. Since \(T=qT_{n-1}\),
\[
 \sqrt d\,\alpha A_0=\sqrt d\,T_{n-1}^{1.9d^{3/2}}=o_d(1),
 \qquad
 \frac{b_0}{T^{34d^{32}}}
 =\exp\left(34d^{32}u_n-\tfrac12 T_{n-1}^{-d^2+2d^{3/2}}\right)
 =o_d(1).
\]
These estimates are uniform in \(n\), since \(u_n\le 2u_{n-1}\)
and \(u_{n-1}\ge A\log d\). Finally
\[
 \frac{3A_{n-1}'+T^{-d^{3/2}/20}}{A_n'}
        =3q^{d^{3/2}/10}+T^{d^{3/2}/20}<1 .
\]
This proves \eqref{admit:local} with one application of
\eqref{admit:persist} per layer, regardless of the number of
trials within the layer.

\subsection{The physical inverse in the three regimes}

Let \(T=T_n\), \(h=-\Im y\), and when the inverse exists write
\(G=(K-E+y)^{-1}\) and \(Z=\sqrt h\,G\sqrt h\).
We impose the following bounds on the physical diagonal, with
constants independent of the contrast.
\begin{equation}\label{admit:y}
 \begin{array}{ll}
 h_i\ge0,\quad |y_i-D_i|^2/(1+D_i^2)\le \ct T h_i,
                        &i\in U,\\
 h_i\ge c T d^{-120},\quad |y_i|^2\le \ct d^{120}h_i/T,
                        &i\notin U .
 \end{array}
\end{equation}
For any auxiliary report in \eqref{algebra:coords} we have
\(h_i/(1+|y_i|^2)\asymp t_i\) by \eqref{algebra:compact}.
For an installed report \(\mu_i=\pm a/b\), the deviation from the
true potential for the minus and plus signs, respectively, is
\[
          y-D_i=(b-a)\kappa/k,\qquad
          y-D_i=(b-a)(\kappa-2a)/k .
\]
Since \(b-a\le bT_m\) and
\(|\kappa-2a|^2/(1+4a^2)\le\ct\), both cases give
\[
 \frac{|y_i-D_i|^2}{1+D_i^2}\le
        \frac{\ct b^2 T_m^2}{|k_i|^2}\le\ct T_m h_i\le\ct T h_i .
\]
This also holds for a real installation
\(y_i=D_i\). Thus the actual frozen sites with retained
\(t_i\gtrsim T d^{-120}\) satisfy the second line, including the
initial exceptional list \(B_0\) returned to \(T_0\). In auxiliary
comparisons at \(T_0\) the members of \(B_0\) may individually have
\(t_i=T_0d^{-120},T_0d^{-.31}\) or \(T_0\). If the entire proposed
permanent set is still at one of those reference heights, one may
take \(U=\varnothing\) for that auxiliary inverse.

\begin{theorem}[Physical inverse and spatial tails]\label{admit:physical}
Suppose \eqref{admit:y} holds. Write \(s=d_\infty(x,y')\) for the
distance between two sites and \(M=d^{35}\). The inverse exists in
each of the following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Before the first protection, under \eqref{early:thin},
\(\|G\|\le T^{-1.1}\) and
\[
       |G_{xy'}|\le 2T^{-1.1} e^{-T^{5/4}s}.
\]
\item During the first protection \(T=\theta\). Suppose \(U\)
is the union of \(U^\circ\) with groups satisfying
\eqref{admit:groups} for \(j=1\) and passes the coarse test in
Proposition~\ref{admit:rule}. Then \(\|G\|\le\theta^{-M}\) and
\[
      |G_{xy'}|\le\theta^{-3M}e^{-\theta^{3/2}s/2}
                            \qquad(s\ge\theta^{-3}).
\]
\item After the first protection, including subsequent
protections, suppose \(U\) is admitted under all the conditions
of Proposition~\ref{admit:rule}. Then \(\|G\|\le T^{-M}\) and
\[
      |G_{xy'}|\le T^{-3M}
            \exp\big(-T^{2d^{3/2}-d^2}\lfloor s/R_n'\rfloor\big)
                                  \qquad(s\ge R_n').
\]
\end{enumerate}
In each pointwise estimate \(G\) may be replaced by \(Z\) with prefactor
\(2\). No positive minimum of the damping on \(U\) occurs in the bounds.
\end{theorem}

\begin{proof}
Given \(u\), without assuming invertibility set
\[
 w=(K-E+y)u,\quad f=\|w\|+d^{60}T^{-1/2}\|\sqrt h\,u\|,\qquad
 z=-P_U(D-\ii I)^{-1}(K-E+\ii I)u .
\]
On \(U\), \(u-z=(D-\ii I)^{-1}(w+(D-y)u)\). On the complement both
\(u\) and \(yu\) have restricted norms at most \(\ct f\) by \eqref{admit:y}.
Thus
\begin{align}
 \|u-z\|&\le \ct f,\nonumber\\
 (H-E)z&=(K-E+\ii I)(z-u)+P_{U^c}(K-E+\ii I)u,\nonumber\\
 \|(H-E)z\|&\le \ct\sqrt d\,f .\label{admit:repair}
\end{align}
The complement term in the identity is
\(P_{U^c}(w+(\ii I-y)u)\), which avoids any unbounded true diagonal.
Also
\[
       \|\sqrt h\,u\|^2=-\Im\langle u,w\rangle
                       \le\|u\|\|w\| .
\]
Before the first protection,
\eqref{early:thin} and \eqref{admit:repair} give
\[
    \|u\|\le \ct d^{60.501} T^{-1/2}
                       (\|w\|+\|\sqrt h\,u\|).
\]
More generally, if \(\|u\|\le B(\|w\|+\|\sqrt h\,u\|)\)
with \(B\ge1\), then
\[
 \|u\|\le B\|w\|+B\sqrt{\|u\|\|w\|}
       \le (B+B^2/2)\|w\|+\tfrac12\|u\|,
 \qquad \|u\|\le4B^2\|w\|.
\]
This gives the inverse bound \(\ct d^{121.002}T^{-1}\le T^{-1.1}\).
In the other two cases, \eqref{admit:full} and \eqref{admit:repair}
allow the choice
\[
 B=\ct d^{60.5}T^{-1/2-34d^{32}}\le T^{-35d^{32}},
 \qquad 4B^2\le4T^{-70d^{32}}\le T^{-M}.
\]
These estimates prove invertibility on the finite space.

For the projection onto the region in \eqref{admit:firstlocal}
or \eqref{admit:local}, \eqref{admit:repair} gives
\[
 \|P_{\mathcal X}u\|\le\|u-z\|+\|P_{\mathcal X}z\|
              \le B_{\mathcal X}(\|w\|+\|\sqrt h\,u\|),
\]
where one can take
\[
 \begin{aligned}
 B_{\mathcal X_\circ}&=\ct d^{60.501}\theta^{-1/2}\le\theta^{-.6}
                                                &&\text{in (ii)},\\
 B_{\mathcal X_n(U)}&=\ct d^{60.5}T^{-1/2-d^{3/2}/10}
                         \le T^{-d^{3/2}/8} &&\text{in (iii)}.
 \end{aligned}
\]
For \(w\) supported on \(\mathcal X\) one can use
\(\|\sqrt h\,u\|^2\le\|P_{\mathcal X}u\|\|w\|\), so
\[
 \|P_{\mathcal X}GP_{\mathcal X}\|\le4B_{\mathcal X}^2,\qquad
 \|\sqrt h\,GP_{\mathcal X}\|^2\le\|P_{\mathcal X}GP_{\mathcal X}\|.
\]
By transposition \(\|P_{\mathcal X}G\sqrt h\|=\|\sqrt h\,GP_{\mathcal X}\|\),
since \(G\) is complex symmetric. Taking \(w=\sqrt h\,v\) gives
\(\|Zv\|^2=-\Im\langle Zv,v\rangle\le\|Zv\|\|v\|\), whence
\(\|Z\|\le1\), including when \(h\) has zero entries.

Let \(\varphi\) be one-Lipschitz for \(r_{\mathcal X}\) and \(0<\alpha\le1\). The
change in \(K\) under conjugation by \(e^{\alpha\varphi}\) is
\(P_{\mathcal X}\Delta P_{\mathcal X}\) with \(\|\Delta\|\le \ct\sqrt d\,\alpha\), by
the absolute row and column sums. If \(\|\Delta\|\|P_{\mathcal X}GP_{\mathcal X}\|\le1/2\),
the resolvent identity on the range of \(P_{\mathcal X}\) gives
\begin{equation}\label{admit:ct}
 e^{\alpha\varphi}G e^{-\alpha\varphi}
 =G-GP_{\mathcal X}\Delta(I+P_{\mathcal X}GP_{\mathcal X}\Delta)^{-1}P_{\mathcal X}G .
\end{equation}
Consequently the norm is at most \(\|G\|+2\|\Delta\|\|G\|^2\).
Multiplying \eqref{admit:ct} on both sides by \(\sqrt h\) gives
\[
 \|e^{\alpha\varphi}Z e^{-\alpha\varphi}\|
 \le 1+2\|\Delta\|\|\sqrt h\,GP_{\mathcal X}\|^2
 \le 1+2\|\Delta\|\|P_{\mathcal X}GP_{\mathcal X}\|\le2.
\]
In (i) take \(\mathcal X=\Lambda\) and \(\alpha=T^{5/4}\).
In (ii) use \(\alpha=\theta^{3/2}\) and in (iii)
\(\alpha=T^{2d^{3/2}}\). The three bounds for the small
parameter \(\|\Delta\|\|P_{\mathcal X}GP_{\mathcal X}\|\) are, respectively,
\[
 \ct\sqrt d\,T^{5/4-1.1},\qquad
 \ct\sqrt d\,\theta^{3/2-1.2},\qquad
 \ct\sqrt d\,T^{(2-1/4)d^{3/2}}.
\]
Each is less than \(1/2\) uniformly in the clock.
In (i) the norm of the conjugated inverse is at most \(2T^{-1.1}\).
In (ii) and (iii) it is at most \(T^{-M}+2\|\Delta\|T^{-2M}
\le T^{-3M}\). Use \(\varphi=r_{\mathcal X}(\cdot,y')\). In (ii)
apply \eqref{admit:shortmetric}. In (iii) every path to distance
\(s\) has at least \(\lfloor s/R_n'\rfloor\) complete segments
reaching maximum distance \(R_n'\) from their starting points.
Thus \eqref{admit:path} gives
\[
 \alpha r_{\mathcal X}(x,y')\ge
 T^{2d^{3/2}}D_n'\lfloor s/R_n'\rfloor
 =T^{2d^{3/2}-d^2}\lfloor s/R_n'\rfloor .
\]
This proves all three estimates.
\end{proof}

\subsection{Summable tails and compression to a sparse set}

For the respective cases of Theorem~\ref{admit:physical} use
\begin{equation}\label{admit:decay}
 (R_{\mathrm{phys}},\gamma)=
 \begin{cases}
  (\lceil T^{-2}\rceil,T^3),\\
  (\lceil\theta^{-3}\rceil,\theta^4),\\
  (R_n',T^{11d^2}).
 \end{cases}
\end{equation}
For any fixed \(c_0>0\), form the weighted absolute row or column
sum outside \(s>R_{\mathrm{phys}}\) with weight \(e^{c_0\gamma s}\).
Even with an entrywise supremum of \(|G|+|Z|\) over all admitted
states at this layer and stage, both sums are at most
\begin{equation}\label{admit:tails}
      e^{-T^{-.7}},\qquad e^{-\theta^{-1.4}},\qquad
      e^{-T^{-3}}
\end{equation}
respectively. In (i) with cutoff \(\lceil T^{-3}\rceil\) one can
use \(e^{-T^{-1.6}}\), and in (ii) with cutoff
\(\lceil\theta^{-4}\rceil\) one can use \(e^{-\theta^{-2}}\).
To verify these inequalities in (i)--(ii), use the decay rate
\(\xi_{\mathrm{dec}}=T^{5/4}\) or \(\xi_{\mathrm{dec}}=\theta^{3/2}/2\). For a cutoff \(R'\) and large
\(d\), the spatial factor after summation is at most
\[
 \sum_{j>R'}(2j+1)^d e^{-(\xi_{\mathrm{dec}}-c_0\gamma)j}
     \le e^{-\xi_{\mathrm{dec}} R'/3}(\ct d/\xi_{\mathrm{dec}})^{d+1}.
\]
Indeed one bounds \((2j+1)^d e^{-\xi_{\mathrm{dec}} j/6}\) by its maximum and
sums a geometric series with the remaining exponential.
With the original cutoffs \(\xi_{\mathrm{dec}} R'\) is at least
\(T^{-.75}\) or \(\theta^{-1.5}/2\), respectively. With the larger
cutoffs the lower bounds are \(T^{-1.75}\) or \(\theta^{-2.5}/2\).
The logarithms of the prefactors, even with an additional
\(T^{-\ct_0 M}\) for fixed \(\ct_0\), are
\(O_{\ct_0}(d^{35}\log(1/T))=o_d(T^{-.7})\).
In (iii) sum on \(jR_n'\le s<(j+1)R_n'\) for \(j\ge1\). The spatial
sum is bounded by
\[
 \sum_{j\ge1}(5(j+1)R_n')^d
       \exp\!\big(2c_0(j+1)T^{d^2}-jT^{2d^{3/2}-d^2}\big).
\]
Writing \(a_d=d^2-2d^{3/2}>4\), the logarithm of its \(j\)th
term is bounded by
\[
 \ct d^3\log(1/T)+d\log(j+1)+2c_0(j+1)T^{d^2}
                        -jT^{-a_d}\le -jT^{-a_d}/2 .
\]
The sum is at most \(2e^{-T^{-a_d}/2}\), which still gives
the last bound of \eqref{admit:tails} after multiplication
by \((T^{-3M}+2)T^{-\ct_0 M}\). At the common longer cutoff
\(R_n'\), in cases (i) and (ii),
\[
 \xi_{\mathrm{dec}} R_n'\ge \tfrac12 T^{3/2-10d^2}\gg T^{-3},
 \qquad T^{11d^2}\le\gamma .
\]
Hence the bound \(e^{-T^{-3}}\) with weight \(e^{c_0 T^{11d^2}s}\)
holds at this cutoff at all stages, including layers \(n<s_1\)
where \(R_n'\) is defined by the same formula.

For active endpoints with \(t_i,t_j\asymp T\), the relation
\(h_i=bt_i|A_i|\varrho_i\) and \eqref{algebra:compact} show that
\(b|A_i|/h_i\le\ct/T\). The off-diagonal kernel and both squares
of \eqref{algebra:kernels} therefore satisfy
\begin{equation}\label{admit:active}
 |W_{ij}|\le \ct T^{-1}|Z_{ij}|,\qquad
       |\mathcal P_{ij}|=P_{ij}\le \ct T^{-1}|Z_{ij}|^2 .
\end{equation}
With zero extension off the active set their tails satisfy the same
bounds by the preceding summations. For example, one may sum the
entrywise supremum of \(P\) from different times in a single layer
with weight \(e^{T^{10d^2+1}s}\) outside \(R_n'\) and obtain at most
\(e^{-T^{-1}}\). For this slightly larger weight the preceding sum in
case (iii) has \(2(j+1)T\) in place of \(2c_0(j+1)T^{d^2}\).
All these bounds require the indicated support estimates at each
state used for the supremum. A numerical trial before admission
must justify its own inverse, for instance by local perturbation
of a certified inverse.

\begin{corollary}\label{admit:kernel}
Just before the first protection let \(P\) be the kernel in
\eqref{admit:active} with \(T=\theta\), extended by zero off the
active set. Suppose \eqref{admit:y} and \eqref{early:thin} hold,
\(t_i\asymp\theta\) on the active set,
\(\|P\|\le1\) and \(\sup_i\|Pe_i\|^2\le\ct\theta^{3/2}\).
For any set \(D'\) with
\(\sup_i|D'\cap Q_{\theta^{-3}}(i)|\le\theta^{-1.25}\), and any
diagonal \(c'\le w\le1\) with \(c'>0\) fixed, one has
\[
     \|PP_{D'}\|+\|\Gamma_w(P)P_{D'}\|
                          \le \ct_{c'}\theta^{.125}.
\]
\end{corollary}

\begin{proof}
For the part of \(P\) at distances greater than \(\theta^{-3}\),
\eqref{admit:active} and the shell sum in case (i) bound the norm
by \(e^{-\theta^{-1.6}}\), also with a nonintegral cutoff.
For the remaining part Cauchy--Schwarz gives
\begin{align*}
 \sum_i\left|\sum_{\substack{j\in D'\\d_\infty(i,j)\le\theta^{-3}}}
       P_{ij} f_j\right|^2
 &\le \theta^{-1.25}\sum_{j\in D'}|f_j|^2\|Pe_j\|^2
       \le \ct\theta^{.25}\|f\|^2 .
\end{align*}
Since \(\|P(I-w)\|\le1-c'\) and \(\sqrt w\) commutes with
\(P_{D'}\), \eqref{algebra:gamma} gives
\[
 \|\Gamma_w(P)P_{D'}\|
 \le \|(I-P(I-w))^{-1}\|\|PP_{D'}\|
 \le (c')^{-1}\|PP_{D'}\| . \qedhere
\]
\end{proof}

For example, the first groups of \eqref{admit:groups} have
at most \(\ct(2d+1)\theta^{-1.185}\le\theta^{-1.25}\) sites
per cube of radius \(\theta^{-3}\) even after adjoining their
nearest neighbors. More generally, suppose groups with the same
separation have at most \(\theta^{-1.19}\) sites each. Suppose
also that their enlargement \(D'\) has at most
\(\ct(n+n^{200/199})\) sites in any cube containing \(n\) original
sites after increasing its radius by \(8\theta^{-2}\).
A cube of radius \(\theta^{-3}+8\theta^{-2}\) meets at most one
group, so
\[
 \sup_i|D'\cap Q_{\theta^{-3}}(i)|
 \le \ct\big(\theta^{-1.19}+\theta^{-1.19\cdot200/199}\big)
 \le\theta^{-1.25}.
\]
Corollary~\ref{admit:kernel} therefore gives the compression
bound \(O_{c'}(\theta^{.125})\) in both situations, using only
the short cutoff available before the first protection.

\section{A Nash inequality for the active conductances}\label{sec:cut}

At a fixed state of the observation process we compare two graphs.
A directed subgraph of the lattice supplies a count of the edges
leaving a set of active sites. The physical inverse defines symmetric
conductances and hence a Dirichlet form. This form includes edges to
all inactive sites, even those at which the diagonal has long been
frozen.

The usual comparison by individual edges would require information
at both ends of each edge. The current cavity equation is available
only at the active end. We compare the squared norm of a sum of
rows with its initial value, using a different expression for the
same sum at each time. A second issue is the absence of a lower
bound on the damping at installed sites. We solve the lattice
equations on layers determined by subsets of the axes. Averaging
these representations gives a fixed spatial range, so the
exceptional regions from earlier times need only one enlargement.

\subsection{Removal of sparse sets in the lattice graph}

Use the coloring and the partition of the axes from
Section~\ref{cut:initial}. In this section write
\(k=k_{\mathrm{gr}}=10^5\), \(a_{\mathrm{bl}}=201\) and
\(r=r_{\mathrm{cut}}=10^5\). We continue to use \(R\ge100r\)
and \(q_*=10^9\). The distances written as \(\dist\) here
are graph distances. We assume the period sufficiently large
for the local path counts, for instance \(N>1000R^2\).
The counting radii are fixed before \(d\) is taken large.
Constants with subscript \(R\) can depend on these radii,
the energy window and the fixed bounds in the hypotheses.
They are uniform in the period, time and upper range of the
contrast. We use counting measure in all vector norms.

Let \(\mathscr A,\mathscr D\) be any two sets of sites satisfying
\begin{equation}\label{cut:counts}
 \sup_x|\mathscr A\cap B_{20R}(x)|\le d^{R/100},
 \qquad
 \sup_x|\mathscr D\cap B_{2r}(x)|\le d^{r/100}.
\end{equation}
For example, \eqref{early:radii} and the count tests before
the first protection give these bounds with room to add
\(B_*^{\mathrm{sp}}\) to the first set by \eqref{cut:sparsecolor}.
The remainder of \(B_*\) is contained in \(B_{21R}(\mathcal C)\),
where activity has been excluded by removing \(B_{200R}(\mathcal C)\).
Such a site is subject to the same damping condition as every other
inactive site outside the exceptional sets.

Starting separately from \(B_1(\mathscr A)\) and \(B_1(\mathscr D)\),
adjoin one vertex at a time whenever it has at least \(d/q_*\)
neighbors already present. Once neither set can grow, denote
the first by \(Z_A\) and the second, with \(Z_A\) removed, by
\(Z_D\). We use \(Z=Z_A\cup Z_D\) and \(Y=\Lambda\setminus Z\).
This construction leaves all physical entries and the active
set unchanged.

\begin{lemma}\label{cut:closure}
For sufficiently large \(d\), the above construction gives
\begin{align}
 \sup_x|B_{8R}(x)\cap Z_A|&\le d^{R/50},&
 \sup_x|B_r(x)\cap Z_D|&\le d^{r/50},\nonumber\\
 |N(x)\cap Z|&\le 2d/q_* &&(x\in Y).
 \label{cut:closed}
\end{align}
\end{lemma}

\begin{proof}
For one of the sets use \((s,n)=(R,8R)\) or \((r,r)\).
Let \(Z_0\) be its initial one-step enlargement, and \(Z'\)
any intermediate set. Write \(L_{\mathrm{rw}}=A_{\adj}/(2d)\).
For each fixed integer \(b'\), the number of length \(b'\)
walks between two sites at distance \(l\) is zero for \(l>b'\)
and at most \(\ct_{b'}d^{(b'-l)/2}\) otherwise. After choosing
the necessary \(l\) steps, the remaining steps can be put into
opposite pairs, each with at most \(2d\) choices and only a
bounded number of orderings. In particular
\(\max_{x,y}(L_{\mathrm{rw}}^n)_{xy}\le \ct_n d^{-n/2}\).

The addition rule gives
\(\ind_{Z'}\le\ind_{Z_0}+2q_*L_{\mathrm{rw}}\ind_{Z'}\).
Iteration by positivity yields
\begin{equation}\label{cut:closurepower}
 \ind_{Z'}\le \sum_{j=0}^{n-1}(2q_*L_{\mathrm{rw}})^j\ind_{Z_0}
                  +(2q_*L_{\mathrm{rw}})^n\ind_{Z'} .
\end{equation}
By \eqref{cut:counts} the initial count in any \(B_{2n}(x)\)
is at most \(\ct_R d^{s/100+2}\). One factor \(2d+1\) accounts
for the enlargement, and \(2d+1\) balls of radius \(2n\) cover
\(B_{2n+1}(x)\). Suppose an \(n\)-ball first exceeds \(d^{s/50}\)
at some addition. Every \(n\)-ball then contains at most
\(d^{s/50}+1\) sites of \(Z'\), so the last term in
\eqref{cut:closurepower} is bounded pointwise by
\(\ct_R d^{-n/2}(d^{s/50}+1)<1/2\). On \(Z'\) this term can be
absorbed. Summing over the offending ball and using the range
and unit column sums of \(L_{\mathrm{rw}}^j\) gives
\[
 d^{s/50}<|Z'\cap B_n(x)|\le
 2\sum_{j=0}^{n-1}(2q_*)^j|Z_0\cap B_{2n}(x)|
 \le \ct_R d^{s/100+2},
\]
a contradiction since \(s\ge10^5\).
The last inequality in \eqref{cut:closed} follows from the two
stopping rules.
\end{proof}

\subsection{Hypotheses on a pair of states}

Fix \(0<T\le T_0\), \(E\in I\), \(b=a/\sqrt{1-T_m}\),
and an active set \(J\) satisfying \eqref{cut:exclude}.
Let \(H_{\mathrm{exc}}\) denote a set of sites excepted from
the damping requirement on account of previous installations.
The physical matrix is
\begin{equation}\label{cut:physical}
 \mathcal B=G^{-1}=K-E+\diag y,\qquad
 K=-A_{\adj}/\sqrt{2d},\qquad h_i=-\Im y_i\ge 0 ,
\end{equation}
with a full inverse \(G\). Assume coherence on \(J\) with
\(t_i\asymp T\) and the compact cavity bounds of
Section~\ref{sec:algebra}. By \eqref{algebra:coords}--\eqref{algebra:cavity},
\begin{equation}\label{cut:compact}
 G_{ii}=\frac{k_i}{R_i}=\frac{1}{\kappa_i+y_i},\qquad
 G_{ij}=\frac{k_i k_j W_{ij}}{b\sqrt{R_i}\sqrt{R_j}}
    \quad(i,j\in J,\ i\ne j),\qquad W_{ii}=0.
\end{equation}
We compare \eqref{cut:physical} with an initial inverse \(G^0\)
having the same \(K,E,b\) and nonnegative damping \(h^0\).
We require \eqref{algebra:coords} and \eqref{cut:compact} also for
the initial data on the current \(J\), with \(t_i^0\asymp T_0\), and assume
\begin{equation}\label{cut:stable}
 \begin{aligned}
 |W_{ij}|+|W^0_{ij}|&\le \ct,\\
 |\kappa_i-\kappa_i^0|+|\mu_i-\mu_i^0|+
 |t_i-t_i^0|+|W_{ij}-W^0_{ij}|&\le \ct d^{-12}
                  &&(i,j\in J).
 \end{aligned}
\end{equation}
The current state needs no cavity equations on \(J^c\).

For active sites we have \(|k_i|\le \ct b\), \(|R_i|\asymp b\) and
\begin{equation}\label{cut:height}
           cT(1+|y_i|^2)\le h_i\le \ct T(1+|y_i|^2)
\end{equation}
by \eqref{algebra:compact}. For some \(1\le D_{\mathrm{damp}}\le d^{120}\)
we assume
\begin{equation}\label{cut:damping}
       h_i\ge c(T/D_{\mathrm{damp}})(1+|y_i|^2)
            \qquad(i\notin\mathscr A\cup\mathscr D\cup H_{\mathrm{exc}}).
\end{equation}
Freezing the diagonal from \eqref{algebra:coords} at a variance
comparable to or greater than \(T\) gives this inequality with
\(D_{\mathrm{damp}}=1\). We allow zero damping on inactive exceptional sites.

\paragraph{Two selections of initially low sites.}
Let \(\eta,\zeta\) be zero-one fields bounded above by the
initial field \((\xi_x)\) of Section~\ref{cut:initial}.
In each field at most one initially low neighbor of any given
site may be lost. The first field occurs in the initial Gram
inequality
\begin{equation}\label{cut:gram}
  (\Im G^0)_{N(x),N(x)}
       \succeq c\diag(\eta|_{N(x)})-d^{-3}I
       \quad(x\in J\cap Y,\ \dist(x,H_{\mathrm{exc}})>1)
\end{equation}
on the entire neighbor block. In the setting of
Proposition~\ref{bridge:neighborprop}, suppose the initial
installation \(V\) of Section~\ref{sec:early} lies in
\(\mathscr A\cup\mathscr D\) and \(J\subseteq J^0\).
Then \(x\in J\cap Y\) has \(N(x)\cap V=\varnothing\) by the
one-step enlargement. Hence all neighbors belong to
\(J_{\mathrm{good}}\) at initialization and \eqref{bridge:neighbor}
gives \eqref{cut:gram} with \(\eta_i=\xi_i\), including the rows
of any neighbors frozen since that time.

The second field selects rows for solving the lattice equations.
For every \(z\notin H_{\mathrm{exc}}\) with \(\zeta_z=1\) assume that
\begin{equation}\label{cut:rows}
  |y_z|\le \ct_y
  \quad\text{or}\quad
  \big(z\in J^c\ \text{and}\ h_z\ge c(T/D_{\mathrm{damp}})(1+|y_z|^2)\big).
\end{equation}
Here \(\ct_y\) is fixed. In applications we can take
\(\zeta\) to omit the initially low sites at which a reversal
has been installed. By \eqref{marks:geometry}, two marks at any
times are separated by more than 40 steps, so at most one
loss occurs in each \(N(w)\). For \(\mu_i<0\),
\eqref{algebra:coords} gives \(|y_i|\le\ct\) on active sites
and installed low sites. A frozen diagonal can instead use the
second option of \eqref{cut:rows}.

\paragraph{Conductances and exceptional regions.}
Use \(C_{ij},M_i,P,\mathscr E\) of \eqref{algebra:kernels}--%
\eqref{algebra:dirichlet}. In particular the sum in
\(M_i=\sum_{j\in\Lambda}C_{ij}\) includes every inactive site.
For functions supported on \(J\) we use extension by zero. The
identities read
\begin{equation}\label{cut:degrees}
 M_i=\frac{b^2t_i(-\Im\kappa_i)^2}{T|R_i|^2}\asymp1,\qquad
 P=M_J^{-1/2}C_{JJ} M_J^{-1/2}.
\end{equation}
Here \(M_J\) is diagonal. With \(g=M_J^{1/2}f_J\),
\begin{equation}\label{cut:conjugate}
 \mathscr E(f)=\tfrac12\sum_{i,j\in\Lambda}C_{ij}|f_i-f_j|^2
                 =\langle g,(I-P)g\rangle .
\end{equation}
All principal compressions use these original degrees.

Consider the directed lattice graph with sources \(x\in J\cap Y\)
and arrows to \(y\in Y\cap N(x)\) with \(\eta_y=1\).
Before removal of historical obstacles every source has, in
each block of axes, an axis with both arrows present. Indeed
the second initial test applies at \(x\) by \eqref{cut:exclude},
and by \eqref{cut:closed} the number of surviving axes in that
block is at least
\[
               d/(8a_{\mathrm{bl}}k)-2d/q_*-1>0 .
\]
Arrows to inactive sites are allowed. No arrow leaving an inactive
site will be used.

\begin{assumption}[Historical bounds]\label{cut:history}
There are sets \(\mathcal W,\mathcal X_{\mathrm{hist}}\) with
\begin{equation}\label{cut:histnorm}
 B_{5R+2}(H_{\mathrm{exc}})\subseteq\mathcal W\subseteq \mathcal X_{\mathrm{hist}},\qquad
         \|\ind_{\mathcal X_{\mathrm{hist}}\cap J} P\|\le \ct T_0^{.04}.
\end{equation}
Here the indicator in a matrix product acts as a diagonal projection.
For every \(S\subset J\cap Y\) of cardinality at most \(T^{-4}\),
the number of directed arrows from \(S\) to \(Y\setminus S\)
with both endpoints outside \(\mathcal W\) is at least
\begin{equation}\label{cut:histcut}
                       k |S\setminus \mathcal X_{\mathrm{hist}}|^{1-1/k}.
\end{equation}
\end{assumption}

Assumption~\ref{cut:history} specifies the information we need
about earlier installations. The block property above concerns
the graph before the removal of \(\mathcal W\). In
\eqref{cut:histcut} we count only arrows with both ends outside
\(\mathcal W\).

Before there are any historical exceptions, take
\(H_{\mathrm{exc}}=\mathcal W=\mathcal X_{\mathrm{hist}}=\varnothing\) and \(N>T^{-4}\).
For each group \(j\), project \(S\) away from that group by
\(\pi_{-j}\). Each nonempty fiber meets fewer than \(N\) residue
classes of the sum of coordinates in group \(j\) modulo \(N\).
There is an occupied class with vacant successor. At a point in
that class some positive arrow in this group leaves \(S\).
The selected arrows for different fibers or groups are distinct.
To count the fibers, take a uniform point of a nonempty \(S\)
and write its groups as \(\mathsf Z_1,\ldots,\mathsf Z_k\).
With Shannon entropy \(\mathsf H(p)=-\sum p\log p\),
the chain rule and the decrease of entropy under conditioning give
\begin{equation}\label{history:projection}
 \sum_j\log|\pi_{-j} S|
 \ge \sum_j\sum_{i\ne j}\mathsf H(\mathsf Z_i\mid\mathsf Z_h,\ h<i,\ h\ne j)
 \ge (k-1)\log|S|.
\end{equation}
Indeed each term in the chain rule for the full point occurs
\(k-1\) times with at most one variable removed from its
conditioning set. The inequality holds for any number of coordinate
groups, since each shortened conditioning gives a mixture of the
full conditional laws and \(-x\log x\) is concave. The
arithmetic-geometric mean inequality
gives \(\sum_j|\pi_{-j}S|\ge k|S|^{1-1/k}\), verifying
\eqref{cut:histcut}.

\begin{theorem}[Active Nash inequality]\label{cut:nash}
Under \eqref{cut:counts}, the hypotheses on the pair of states
above and Assumption~\ref{cut:history}, for sufficiently large
\(d\) every complex function supported on \(J\) satisfies
\begin{equation}\label{cut:nashbound}
 \begin{aligned}
  \|f\|_2^2
  &\le 2T^4\|f\|_1^2+\ct_R d^{10}D_{\mathrm{damp}}^4 T^{-8/k}\mathscr E(f)\\
  &\le 2T^4\|f\|_1^2+\ct_R T^{-1/2000}\mathscr E(f).
 \end{aligned}
\end{equation}
The estimate is uniform in the size of the frozen set and in
the damping on \(H_{\mathrm{exc}}\).
\end{theorem}

\subsection{Comparison of the directed cut and the physical energy}

We keep the hypotheses of Theorem~\ref{cut:nash} through its
proof.

\begin{lemma}\label{cut:directed}
For any \(F\subseteq J\) with \(|F|\le T^{-4}\),
\begin{equation}\label{cut:directedbound}
 k T^{4/k}|(F\cap Y)\setminus \mathcal X_{\mathrm{hist}}|
             \le \ct d^3 D_{\mathrm{damp}}\,\mathscr E(\ind_F).
\end{equation}
\end{lemma}

\begin{proof}
For \(\Pi=\diag\ind_F\), consider the row vectors
\[
 g_i=(G\sqrt h)_{i,\cdot},\qquad
 d_i=(y_i-E)g_i-\sqrt{h_i}\,e_i^{\trp}
          =\frac{1}{\sqrt{2d}}\sum_{j\in N(i)} g_j .
\]
The equality uses \(\mathcal B G=I\) in \eqref{cut:physical}.
For \(x\in F\) the
\(x\)-row of \(L=[\mathcal B,\Pi]G\sqrt h\) satisfies
\begin{equation}\label{cut:comm}
 L_x=d_x-\frac1{\sqrt{2d}}\sum_{j\in N(x)\cap F}g_j
          =\frac1{\sqrt{2d}}\sum_{j\in N(x)\setminus F}g_j .
\end{equation}
We compare the squared norm of the first expression at the
two states using only active indices. Since \(G^{\trp}=G\),
the entries of \(\Im G\) are the imaginary parts of the entries
of \(G\). Lemma~\ref{algebra:ward} gives
\begin{align}
 g_i g_j^*&=\Im G_{ij},\nonumber\\
 d_i g_j^*&=(y_i-E)\Im G_{ij}-h_i\overline{G_{ij}}
                     =\Im((y_i-E)G_{ij}),\label{cut:inner}\\
 \|d_i\|_2^2&=\frac{-\Im\kappa_i}{|R_i|^2}
    \left(b^2 t_i|\kappa_i+E|^2+
             |b(1+\mu_i)\kappa_i-E k_i|^2\right)
                  \quad(i\in J).\nonumber
\end{align}
In the middle identity the imaginary part of \(y_i-E\)
is \(-h_i\), so the expression reduces to
\[
 (y_i-E)\Im G_{ij}-h_i\overline{G_{ij}}
  =(\Re y_i-E)\Im G_{ij}-h_i\Re G_{ij}.
\]
For the last line the \(i\)-component contributes
\(h_i|(\kappa_i+E)G_{ii}|^2\) since
\(1-(y_i-E)G_{ii}=(\kappa_i+E)G_{ii}\). The other components
contribute \(|y_i-E|^2(-\Im\kappa_i)|G_{ii}|^2\), since
\(\Im G_{ii}-h_i|G_{ii}|^2=(-\Im\kappa_i)|G_{ii}|^2\).
Substituting \eqref{cut:compact} and
\(h_i=(-\Im\kappa_i)b^2t_i/|k_i|^2\) gives the stated formula.

For active indices all three quantities in \eqref{cut:inner}
differ by at most \(\ct d^{-12}\) between the two states.
Indeed, the functions \(k_i/b,\ R_i/b,\ \sqrt{R_i}/\sqrt b\)
and the reciprocals of the latter two have uniformly bounded
derivatives on the compact parameter region by
\eqref{algebra:coords}. The lower bound on \(-\Im\kappa_i\)
persists on the line segment to \(\kappa_i^0\). In both
expressions for \(G\) in \eqref{cut:compact}, multiplication
by \(y_i-E\) replaces the factor \(k_i/b\) by
\[
 (y_i-E)k_i/b=(1+\mu_i)\kappa_i-Ek_i/b .
\]
This removes the possible small denominator. The last line of
\eqref{cut:inner} has the same property after division by \(b^2\)
in numerator and denominator. Apply \eqref{cut:stable} and
expand the squared norm of the first expression in
\eqref{cut:comm}. All indices used there belong to \(F\subseteq J\),
and the absolute coefficients sum to at most \(1+\sqrt{2d}\).
Consequently
\[
 \big|\|L_x\|_2^2-\|L_x^0\|_2^2\big|
 \le\ct d^{-12}(1+\sqrt{2d})^2\le\ct d^{-11},
 \qquad L^0=[(G^0)^{-1},\Pi]G^0\sqrt{h^0}.
\]

Apply \eqref{cut:histcut} to \(S=F\cap Y\) and let \(I_F\)
be the sources of the counted arrows. Each target lies in
\(Y\setminus S\), hence outside \(F\). For \(x\in I_F\) the
vector \(v=\ind_{N(x)\setminus F}/\sqrt{2d}\) contains at
least one target with \(\eta_y=1\). Since \(x\notin\mathcal W\),
we have \(\dist(x,H_{\mathrm{exc}})>1\).
The second expression in \eqref{cut:comm} at the initial state
uses the full Gram matrix in \eqref{cut:gram}, giving
\[
 \|L_x^0\|_2^2=\langle v,\Im G^0 v\rangle
       \ge c/(2d)-d^{-3},\qquad
 \|L_x\|_2^2\ge c/(4d).
\]
Here the comparison with the current state used only active
indices, even if the target has since been frozen.

The one-step enlargement defining \(Z\) and the distance from
\(H_{\mathrm{exc}}\) give \(h_j\ge cT/D_{\mathrm{damp}}\) for all \(j\in N(x)\),
\(x\in I_F\). Set \(h^{-1/2}=0\) where \(h=0\). By
\eqref{cut:height} at the sources and \(\|K\|\le\sqrt{2d}\),
\[
 \ind_{I_F}\mathcal B h^{-1/2}\sqrt h=\ind_{I_F}\mathcal B,
 \qquad \|\ind_{I_F}\mathcal B h^{-1/2}\|^2\le \ct d D_{\mathrm{damp}}/T.
\]
By \([\mathcal B,\Pi]G=-\mathcal B[G,\Pi]\), the conductances in
\eqref{algebra:kernels} give
\begin{align*}
 \|\sqrt h [G,\Pi]\sqrt h\|_{\HS}^2
 &=T\sum_{i,j}C_{ij}|\ind_F(i)-\ind_F(j)|^2
   =2T\mathscr E(\ind_F),\\
 \frac{c}{4d}|I_F|
 &\le\|\ind_{I_F} L\|_{\HS}^2
 \le\|\ind_{I_F}\mathcal B h^{-1/2}\|^2
             \|\sqrt h [G,\Pi]\sqrt h\|_{\HS}^2\\
 &\le \ct d D_{\mathrm{damp}}\,\mathscr E(\ind_F).
\end{align*}
As there are at most \(2d\) arrows per source and
\(|S|\le T^{-4}\), this gives
\[
 kT^{4/k}|S\setminus\mathcal X_{\mathrm{hist}}|
 \le k|S\setminus\mathcal X_{\mathrm{hist}}|^{1-1/k}
 \le 2d|I_F|\le\ct d^3D_{\mathrm{damp}}\,\mathscr E(\ind_F),
\]
which proves \eqref{cut:directedbound}.
\end{proof}

\subsection{Local equations on layers determined by a set of axes}

To control the part of \(J\) in \(Z\) we use the second
selection \(\zeta\). The averages over sets of axes below are
finite deterministic averages at the given state. They require
no observation of a random sign or mark. Let
\(n_{\mathrm{ax}}=\lfloor d^{4/5}\rfloor\) as in Section~\ref{cut:initial}
and let \(\rho_{\mathrm{ax}}^2=n_{\mathrm{ax}}/d\).

\paragraph{Scale hierarchy guide.}
The number \(l\) of layers and the radius \(2l+2\) of the
resulting representation depend on the class. They satisfy
\[
 8000<r/8=12500,\qquad
 r/4+2<r,\qquad 1+2(r/4+2)+(2R+2)<3R<5R .
\]
For \(x\in Z_A\) put \(l=R\), and for \(x\in Z_D\) put
\(l=r/8\). A center is eligible for the representation if
\begin{equation}\label{cut:eligible}
 \dist(x,\mathfrak B)>8000,\qquad x\notin\mathcal C,\qquad
                      \dist(x,H_{\mathrm{exc}})>2l+2 .
\end{equation}
The distance to the empty set is infinite. For offsets in
\(B_{3R}(0)\) write \(v=z-x\) in lattice coordinates.
For a set \(\mathfrak I\) of \(n_{\mathrm{ax}}\) axes define
\begin{align}
  s(v)&=|\{\alpha\in\mathfrak I:v_\alpha\ne0\}|,\nonumber\\
  \mathcal U_j&=\{x+v:s(v)=j,\ |v|_1\le 2j\},\nonumber\\
  \mathcal V_{j+1}&=\{x+v:s(v)=j+1,\ |v|_1\le 2j+1\},\nonumber\\
  A_j&=-K_{\mathcal V_{j+1},\mathcal U_j},\qquad
  D_{j+1}=\diag(\zeta|_{\mathcal V_{j+1}}).
 \label{cut:layers}
\end{align}
We use \(\mathcal U_j\) up to \(l+1\) and the equations on
\(\mathcal V_{j+1}\) for \(0\le j<l\). Every step from
\(\mathcal U_j\) to \(\mathcal V_{j+1}\) changes a zero coordinate
of \(\mathfrak I\) to \(1\) or \(-1\). Conversely all steps of that form
are present. From \(\mathcal V_{j+1}\) any step decreasing \(s\)
ends in \(\mathcal U_j\), and all other steps end in
\(\mathcal U_{j+1}\) or \(\mathcal U_{j+2}\).

\begin{lemma}\label{cut:boolean}
At every eligible center at least \(9/10\) of the subsets \(\mathfrak I\)
satisfy simultaneously
\begin{equation}\label{cut:layerlower}
       A_j^*D_{j+1} A_j\succeq \tfrac1{16}\rho_{\mathrm{ax}}^2 I_{\mathcal U_j}
                      \qquad(0\le j<l).
\end{equation}
\end{lemma}

\begin{proof}
First, for every \(\mathfrak I\),
\begin{equation}\label{cut:unmasked}
  \frac{n_{\mathrm{ax}}-4j}{d}I_{\mathcal U_j}
       \preceq A_j^* A_j\preceq (j+1)\rho_{\mathrm{ax}}^2 I_{\mathcal U_j}.
\end{equation}
The upper bound follows from at most \(j+1\) entries per row
and \(2n_{\mathrm{ax}}\) entries per column, all \(1/\sqrt{2d}\).
For the lower bound fix all coordinates outside \(\mathfrak I\), and fix
the positions and values in \(\mathfrak I\) of absolute value at least two.
The remaining \(n\ge n_{\mathrm{ax}}-2j\) coordinates take values
\(-1,0,1\), with exactly \(p\le j\) nonzero on the input side.
The norm cutoff for the output includes the whole next level
once the input level is present, since the \(\ell^1\) norm
increases by one. Distinct fixed data have disjoint output
blocks. On one coordinate let \(Ue_0=e_{-1}+e_1\) and
\(Ue_{\pm1}=0\). With \(P_\alpha\) denoting the projection onto \(e_\alpha\),
\[
            U^*U-UU^*\succeq 2P_0-2(P_{-1}+P_1).
\]
For \(V=\sum_{\alpha=1}^n U_\alpha\) acting on the tensor product, mixed
commutators vanish. On the level with \(p\) nonzero entries,
\(V^*V\succeq V^*V-VV^*\succeq2(n-2p)I\). This proves the
lower bound since the block of \(A_j\) is \(V/\sqrt{2d}\)
on that level.

For a fixed offset \(v\) with \(|v|_1\le3R\) and an integer
\(\alpha\ge0\), the uniform law on subsets \(\mathfrak I\)
of the given size satisfies
\begin{equation}\label{cut:subset}
 \PP_{\mathfrak I}\{s(v)\ge\alpha\}\le\ct_R(n_{\mathrm{ax}}/d)^\alpha.
\end{equation}
Indeed the probability is zero for \(\alpha>n_{\mathrm{ax}}\).
Otherwise the chance of including a prescribed \(\alpha\)-subset
is \(\prod_{i=0}^{\alpha-1}(n_{\mathrm{ax}}-i)/(d-i)
\le(n_{\mathrm{ax}}/d)^\alpha\), and the support of \(v\)
has at most \(2^{3R}\) subsets.

The centers for which we need the color tests are all inputs
\(u\in\mathcal U_j\) and the points \(w\) obtained by zeroing
one coordinate in \(\mathfrak I\) of value \(1\) or \(-1\) in \(u-x\).
For all such points,
\(s(w-x)\ge |w-x|_1/2-1\), including the inputs themselves.
By \eqref{cut:eligible}, a bad center among them must have
\(s(w-x)\ge3999\), and there are at most \(d^{600}\) possible
bad centers in the ball. The probability that any is used is
at most
\[
             \ct_R d^{600}(n_{\mathrm{ax}}/d)^{3999}
             \le\ct_R d^{600-3999/5}=o_d(1).
\]
For every good \(w\) in \(B_{2R+2}(x)\) we also require that
at least \(n_{\mathrm{ax}}/4\) of the signed neighbors along \(\mathfrak I\) are
initially low. Each axis has weight \(0,1\) or \(2\) and the
mean over all axes is at least \(1/2\). Expose the sampled axes
in order without replacement, taking conditional means of the
total selected weight \(Z_w\). Exchanging two possible next
choices in all completions changes this total by at most two.
Each martingale difference has conditional mean zero and lies
in \([-2,2]\). Its conditional exponential moment at \(t\) is
at most \(\cosh(2t)\le e^{2t^2}\) by convexity. Hence
\[
 \PP_{\mathfrak I}(Z_w<n_{\mathrm{ax}}/4)\le
     \exp(-tn_{\mathrm{ax}}/4+2n_{\mathrm{ax}} t^2)=e^{-n_{\mathrm{ax}}/128}
                           \qquad(t=1/16).
\]
Even after a union over the \(\ct_Rd^{2R+2}\) possible points
the cost tends to zero.

For a subset \(\mathfrak I\) passing these tests fix \(j<l\)
and use \(D^0=\diag(\xi|_{\mathcal V_{j+1}})\) in place of
\(D_{j+1}\) from \eqref{cut:layers}. The diagonal of
\(A_j^*D^0 A_j\) is bounded below by
\((n_{\mathrm{ax}}/4-2j)/(2d)\) since at most \(j\) axes are
occupied. For the off-diagonal part use \(L(w)\) of
\eqref{cut:wigner} in the identity
\begin{equation}\label{cut:wignerblocks}
 \off\big(A_j^*(D^0-\tfrac12 I_{\mathcal V_{j+1}})A_j\big)
       =\frac1{2d}\sum_w S_w^* L(w) S_w,\qquad
                       \sum_w S_w^*S_w\preceq j I_{\mathcal U_j}.
\end{equation}
Here the sum is over the points obtained by zeroing one
coordinate as above. The map \(S_w\) reads \(u=w+e\) into
slot \(e\) precisely when \(u\in\mathcal U_j\), the axis of
\(e\) is in \(\mathfrak I\), and its coordinate in \(w-x\) is zero.
Other slots are zero. Two different inputs having a common
output must be obtained from it by clearing different
coordinates of value \(1\) or \(-1\). Clearing both gives
the unique \(w\), and the output is \(w+e+e'\). Conversely
two slots on different axes give exactly this common output,
with norm at most \(2j+1\). This proves the first formula
in \eqref{cut:wignerblocks}, while the second follows since
each input occurs in at most \(j\) blocks.
For \(j=0\) the sum is empty. For \(j\ge1\) the third color
test bounds its norm, including the prefactor, by
\[
 \frac1{2d}\sup_w\|L(w)\|\,
           \Big\|\sum_w S_w^*S_w\Big\|
 \le \frac{j n_{\mathrm{ax}}}{200Rd} .
\]
Moreover \(\off(A_j^*A_j)/2\succeq -2j I_{\mathcal U_j}/d\)
by \eqref{cut:unmasked} and the diagonal upper bound
\(\rho_{\mathrm{ax}}^2\).
Finally the matrix of the lost rows has at most one nonzero
per column and \(j+1\) per row. Its squared norm is at most
\((j+1)/(2d)\). Combining these estimates,
\[
 A_j^*D_{j+1} A_j
 \succeq
 \left(\frac{n_{\mathrm{ax}}/4-2j}{2d}-\frac{j n_{\mathrm{ax}}}{200Rd}
                -\frac{2j}{d}-\frac{j+1}{2d}\right)I_{\mathcal U_j}
 \succeq \frac{\rho_{\mathrm{ax}}^2}{16} I_{\mathcal U_j}
\]
for sufficiently large \(d\). The same tests work for every
\(j<l\), proving the lemma.
\end{proof}

\subsection{A representation excluding specified endpoints}

For \(u\in\C^\Lambda\) let \(w=\mathcal B u\) and define
\[
 \mathcal S=\{z\notin H_{\mathrm{exc}}:\zeta_z=1,\ |y_z|>\ct_y\},\qquad
 \widetilde w=w-\ind_{\mathcal S}(y-E)u .
\]
In products such as \((y-E)u\) the multiplication is pointwise.
By \eqref{cut:rows}, \(\mathcal S\subseteq J^c\) and
\begin{equation}\label{cut:source}
       |\widetilde w_z|\le |w_z|
                 +\ct\ind_{J^c}(z)\sqrt{D_{\mathrm{damp}} h_z/T}\,|u_z|.
\end{equation}

\begin{lemma}\label{cut:representation}
There are matrices \(L_A,L_D,B_A,B_D\) whose only nonzero
rows are indexed by eligible centers of the indicated class.
For every \(u\), every \(\nu=A,D\) and every eligible \(x\in Z_\nu\),
\begin{equation}\label{cut:rep}
                 u_x=(L_\nu u)_x+(B_\nu\widetilde w)_x.
\end{equation}
The matrices in each class have range at most \(b_A=2R+2\)
or \(b_D=r/4+2\), respectively, and
\begin{equation}\label{cut:entry}
       |(L_\nu)_{xz}|+|(B_\nu)_{xz}|
                       \le \ct_R d^{-\dist(x,z)/2}.
\end{equation}
Every nonzero entry \((L_\nu)_{xz}\) has
\(\dist(z,\mathfrak B)>8000\). Also \(L_D\) has no endpoint
\(z\in Z_D\), and \(L_A\) has no endpoint at distance at most
\(b_D\) from \(Z_A\).
\end{lemma}

\begin{proof}
Fix an eligible center and a subset as in Lemma~\ref{cut:boolean}.
For \(0\le j<l\), the left inverse
\(B_j'=(A_j^*D_{j+1}A_j)^{-1}A_j^*D_{j+1}\) satisfies
\[
 B_j'A_j=I_{\mathcal U_j},\qquad
 B_j'(B_j')^*=(A_j^*D_{j+1}A_j)^{-1}
        \preceq16\rho_{\mathrm{ax}}^{-2}I_{\mathcal U_j}
\]
by \(D_{j+1}^2=D_{j+1}\) and \eqref{cut:layerlower}.
Take the bounded diagonal \(b'(z)\) equal to
\(y_z-E\) on \(\{\zeta=1\}\setminus(H_{\mathrm{exc}}\cup\mathcal S)\) and
zero elsewhere. The equations on \(\mathcal V_{j+1}\) give
\begin{equation}\label{cut:rec}
 \begin{aligned}
 u_{\mathcal U_j}=B_j'\big(&b'_{\mathcal V_{j+1}}u_{\mathcal V_{j+1}}
       +K_{\mathcal V_{j+1},\mathcal U_{j+1}}u_{\mathcal U_{j+1}}\\
       &+K_{\mathcal V_{j+1},\mathcal U_{j+2}}u_{\mathcal U_{j+2}}
                           -\widetilde w_{\mathcal V_{j+1}}\big).
 \end{aligned}
\end{equation}
Here \(B_j'\) includes the row selection. No selected point
lies in \(H_{\mathrm{exc}}\), and the diagonal removed from \(b'\) on \(\mathcal S\)
was included in \(\widetilde w\). Starting at \(\mathcal U_0=\{x\}\),
substitute \eqref{cut:rec} up to first arrival at \(\mathcal U_l\)
or \(\mathcal U_{l+1}\), or until a source term occurs. This
terminates since each substitution increases the layer index.
All source terms and all endpoints lie in \(B_{2l+2}(x)\).

To estimate a coefficient, first split the same-layer matrix
\(K_{\mathcal V_{j+1},\mathcal U_{j+1}}\) into pairs of
consecutive graph-distance levels about \(x\). In each pair an
outer vertex has at most \(2R+2\) neighbors on the inside and
each inner vertex at most \(2d\) outside. For the block
leading to \(\mathcal U_{j+2}\) the corresponding bounds on
backward and forward degrees are \(j+2\) and \(2n_{\mathrm{ax}}\).
The row and column sums therefore give
\begin{align*}
 \|K_{\mathcal V_{j+1},\mathcal U_{j+1}}\|
 &\le\ct_R\sqrt{(2R+2)2d/(2d)}\le\ct'_R,\\
 \|K_{\mathcal V_{j+1},\mathcal U_{j+2}}\|
 &\le\sqrt{(j+2)2n_{\mathrm{ax}}/(2d)}\le\ct_R\rho_{\mathrm{ax}} .
\end{align*}
The first estimate includes the sum over level pairs and orientations.
Thus advancing one level in the recursion costs at most
\(\ct_R/\rho_{\mathrm{ax}}\), advancing two costs \(\ct_R\), and stopping at a
source one level ahead costs \(\ct_R/\rho_{\mathrm{ax}}\).
For a term ending in layer \(s\), the product norm is at most
\(\ct_R\rho_{\mathrm{ax}}^{-s}\), absorbing the bounded number of factors.

For a target \(z=x+v_*\) in \(B_{2l+2}(x)\) let
\(\mathfrak I_*=\supp v_*\) denote the set of its nonzero axes.
We use the weight
\[
 \begin{aligned}
 n_*(v)&=|\supp v\cap\mathfrak I\cap\mathfrak I_*|,\qquad
 m(v)=\sum_{\alpha\in\mathfrak I_*}|v_\alpha|,\\
 \varpi(v)&=(\gamma\sqrt{n_{\mathrm{ax}}})^{n_*(v)}
                 (\gamma\sqrt d)^{m(v)-n_*(v)}.
 \end{aligned}
\]
Here \(\gamma>0\) is a sufficiently small constant depending only
on the fixed parameters. For matrices between layers use the
conjugation \(\Omega^{-1}(\cdot)\Omega\), restricting
\(\Omega=\diag\varpi\) to the appropriate sides. We check
that the preceding norm estimates persist. Only steps on
axes in \(\mathfrak I_*\) can change an entry. Each row and each column
has at most \(2|\mathfrak I_*|\le4R+4\) such steps. For a step creating
or clearing an occupied axis of \(\mathfrak I\) the ratio or its reciprocal
is at most \(\gamma\sqrt{n_{\mathrm{ax}}}\) for large \(d\). The other
steps have ratios in both directions at most \(\gamma\sqrt d\).
In particular the conjugates of \(A_j\) and \(A_j^*\)
differ from them in norm by at most
\[
 \delta=\ct_R(\gamma\sqrt{n_{\mathrm{ax}}}+1)/\sqrt d
       =\ct_R(\gamma+n_{\mathrm{ax}}^{-1/2})\rho_{\mathrm{ax}}
\]
by the absolute row and column sums. This estimate applies
separately in each direction and also to the block leading to
\(\mathcal U_{j+2}\). For the same-layer matrix the bound is
\(\ct_R(\gamma+d^{-1/2})\). Diagonals and restrictions are unchanged.
With \(Q_j=A_j^*D_{j+1}A_j\), \eqref{cut:unmasked} gives
\[
 \|\Omega^{-1}Q_j\Omega-Q_j\|
 \le2\sqrt{j+1}\rho_{\mathrm{ax}}\delta+\delta^2
 \le \rho_{\mathrm{ax}}^2/32
\]
if \(\gamma\) is chosen small and then \(d\) large.
By \eqref{cut:layerlower} the least singular value after
conjugation is at least \(\rho_{\mathrm{ax}}^2/32\). Hence
\[
 \|\Omega^{-1}B_j'\Omega\|
 \le (32/\rho_{\mathrm{ax}}^2)(\sqrt{j+1}\rho_{\mathrm{ax}}+\delta)
 \le\ct_R/\rho_{\mathrm{ax}} .
\]
This proves the product estimate for the conjugated factors.

Write \(s=s(v_*)\) and \(p_*=|v_*|_1\). Since \(\varpi(0)=1\),
dividing the conjugated entry by \(\varpi(v_*)\) bounds its
original modulus. With \(n_*(v_*)=s\) and \(m(v_*)=p_*\),
the bound is
\begin{equation}\label{cut:oneI}
 \ct_R\rho_{\mathrm{ax}}^{-s}n_{\mathrm{ax}}^{-s/2}d^{-(p_*-s)/2}
              =\ct_R(d/n_{\mathrm{ax}})^s d^{-p_*/2}.
\end{equation}
Here \(\ct_R\) includes \(\gamma^{-p_*}\) and the sum over at
most \(4^{R+1}\) terms of \eqref{cut:rec}, since \(p_*\le2R+2\).

We now restrict the subsets \(\mathfrak I\) further, before averaging
the representations. In both classes exclude any \(\mathfrak I\) for
which some \(w'\in\mathfrak B\cap B_{3R}(x)\) has
\(s(w'-x)\ge l-8000\). In class \(D\) exclude any \(\mathfrak I\)
for which some \(z'\in Z_D\cap B_{b_D}(x)\) has
\(s(z'-x)\ge r/8\). In class \(A\) exclude any \(\mathfrak I\)
for which some \(z'\in Z_A\cap B_{3R}(x)\) has
\(s(z'-x)\ge R-r\). By \eqref{cut:eligible},
\eqref{cut:closed} and \eqref{cut:subset}, the respective
proportions are bounded by
\[
 \ct_R d^{600-(l-8000)/5},\qquad
 \ct_R d^{r/50-r/40},\qquad
 \ct_R d^{R/50-(R-r)/5}.
\]
All tend to zero since \(r/8=12500\) and \(R\ge100r\).
The function \(s\) changes by at most one in a lattice step.
An endpoint lies at layer at least \(l\), so none is within
\(8000\) of a bad center. In class \(D\) none belongs to
\(Z_D\). In class \(A\) an endpoint within \(b_D\) of \(Z_A\)
would yield a point in \(Z_A\cap B_{3R}(x)\) with layer at
least \(R-b_D\ge R-r\). This proves the exclusions.

By Lemma~\ref{cut:boolean} and these three exclusions,
at least half of all \(\mathfrak I\) remain at each eligible center.
Average the expanded representation \eqref{cut:rec} over them
with equal weights. For each \(v_*\), \eqref{cut:subset} bounds
the corresponding average of \((d/n_{\mathrm{ax}})^{s(v_*)}\) by
\[
 2\sum_{\alpha=0}^{2R+2}
     (d/n_{\mathrm{ax}})^\alpha\,\PP_{\mathfrak I}(s(v_*)\ge\alpha)
 \le 2\ct_R\sum_{\alpha=0}^{2R+2}
      (d/n_{\mathrm{ax}})^\alpha(n_{\mathrm{ax}}/d)^\alpha
 \le\ct'_R .
\]
Thus the loss in \eqref{cut:oneI} is canceled by the
frequency with which the axes of the endpoint are selected.
This proves \eqref{cut:entry} for every endpoint and source.
The exclusions persist under averaging. Set the other rows
to zero to obtain \eqref{cut:rep}.
\end{proof}

\subsection{Norms on the sparse sets}

\begin{lemma}\label{cut:norm}
For each of \(L_A,L_D,B_A,B_D\), written as \(L\), the matrix
of entrywise moduli satisfies
\begin{equation}\label{cut:layernorm}
                            \|\,|L|\,\|\le \ct_R d^{.01}.
\end{equation}
The bound persists under any further restriction of rows and
columns.
\end{lemma}

\begin{proof}
Let \((s_0,n,b')=(R,8R,b_A)\) or \((r,r,b_D)\) according
to the class. We have \(2b'+n/3\le n\) and every ball of radius
\(n\) meets the row set in at most \(d^{s_0/50}\) sites.
Consider \(Q=|L|\,|L|^*\) on this row set. For every
\(j\le s_0\),
\[
                          (Q^j)_{xz}\le \ct_R d^{-\dist(x,z)/2}.
\]
In fact the product giving each term has at most \(2s_0\)
segments of length at most \(b'\). Fix their lengths and
replace each by a shortest lattice path. With total length
\(p\), the number of resulting choices is bounded by the
walk count \(\ct_p d^{(p-\dist(x,z))/2}\) used in the proof of
Lemma~\ref{cut:closure}, since segment ends are specified by
the chosen lengths along this path. The product of the
entry bounds is at most \(\ct_R d^{-p/2}\). Summing the fixed
number of length choices proves the claim. We can and do
take \(N>4(2s_0 b'+1)\) for these walk counts.

We next show that the row sums of \(Q^j\) are at most
\(\ct_R d^{s_0/50}\) for \(0\le j\le s_0\), by induction.
This holds at \(j=0\). Starting at \(x\), the paths that stay
in \(B_{n/3}(x)\) end at at most \(d^{s_0/50}\) sites, with
weight at most \(\ct_R\) per endpoint. The first exit, if it
occurs at step \(a\le j\), lies in \(B_n(x)\) since \(Q\) has
range \(2b'\). The weights through this exit sum to at most
\(\ct_R d^{s_0/50-n/6}\) by the entry estimate for \(Q^a\).
The rest has sum at most \(\ct_R d^{s_0/50}\) by the induction
hypothesis. Summing over \(a\) proves the bound because
\(s_0/50<n/6\), and the constants at the finitely many
induction steps can be increased. By symmetry
\[
 \|\,|L|\,\|^{2s_0}=\|Q^{s_0}\|\le
          \max_x\sum_z (Q^{s_0})_{xz}\le \ct_R d^{s_0/50}.
\]
Taking the \(2s_0\)-th root proves \eqref{cut:layernorm}.
Row and column restrictions are contractions.
\end{proof}

\subsection{Escape from the sparse part}

For any site \(i\) and set \(S\), let \(m_i(S)\) denote the
conductance from \(i\) into \(S\). We use
\[
 m_i(S)=\sum_{z\in S}C_{zi},\quad
 H_{\mathrm{exc}}^+=B_{5R}(H_{\mathrm{exc}}),\quad
 \mathcal X_{\mathrm{sp}}=(J\cap Z)\setminus H_{\mathrm{exc}}^+ .
\]
\begin{lemma}\label{cut:sparse}
For \(i\in \mathcal X_{\mathrm{sp}}\),
\begin{equation}\label{cut:escape}
           m_i(J^c)+m_i(Y)+m_i(H_{\mathrm{exc}}^+)\ge c_R d^{-2}D_{\mathrm{damp}}^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
For any \(x\in B_1(\mathcal X_{\mathrm{sp}})\cap Z\),
\eqref{cut:exclude} gives
\(\dist(x,\mathfrak B)>8000\), and \(x\) is at distance
greater than \(5R-1\) from \(H_{\mathrm{exc}}\). Apply \eqref{cut:rep}
until reaching \(Y\) or a source. In class \(D\) each new
endpoint lies outside \(Z_D\). In class \(A\) it is outside
\(Z_A\) and at distance greater than \(b_D\) from it. If
an endpoint of the latter kind is in \(Z_D\), its next
endpoints are outside both sets since that next representation
has range at most \(b_D\). Thus the longest possible succession
of classes is \(D,A,D\).

We verify eligibility throughout. The total range including
the first step from \(\mathcal X_{\mathrm{sp}}\) is at most \(1+2b_D+b_A<3R\).
All visited centers are outside \(\mathcal C\) by
\eqref{cut:exclude} and \eqref{cut:crowding}. After the
first step of the representation, the distance condition on
\(\mathfrak B\) follows from the endpoint exclusion in
Lemma~\ref{cut:representation}. Before each substitution
the distance to \(H_{\mathrm{exc}}\) exceeds its required range since even
the total possible range is less than \(5R\). All final
endpoints lie in \(Y\setminus H_{\mathrm{exc}}\). Each coefficient
matrix is a sum of a bounded number of products with at most
three factors as in Lemma~\ref{cut:norm}, interspersed with
coordinate restrictions. Thus \eqref{cut:layernorm} gives
\begin{equation}\label{cut:three}
 \|u_{B_1(\mathcal X_{\mathrm{sp}})}\|_2\le \ct_R d^{.03}
       \big(\|u_{Y\setminus H_{\mathrm{exc}}}\|_2+\|\widetilde w\|_2\big).
\end{equation}
This also includes starting points in \(B_1(\mathcal X_{\mathrm{sp}})\cap Y\)
directly. In particular no bound on the solution on \(H_{\mathrm{exc}}\)
is needed.

For \(i\in \mathcal X_{\mathrm{sp}}\) take
\[
        u=\sqrt{h_i/T}\,(Ge_i-G_{ii}e_i),\qquad
        w=\mathcal B u=\sqrt{h_i/T}\,(e_i-G_{ii}\mathcal B e_i).
\]
Then \(h_z |u_z|^2=C_{zi}\), including at \(z=i\). We have
\(\|w\|_2\le \ct\), since its \(i\)-component is
\(\sqrt{h_i/T}(\kappa_i+E)G_{ii}\), the off-diagonal column
of \(K\) has norm one, and
\[
             (h_i/T)|G_{ii}|^2
             =(-\Im\kappa_i)b^2t_i/(T|R_i|^2)\le \ct .
\]
By \eqref{cut:damping} on \(Y\setminus H_{\mathrm{exc}}\) and \eqref{cut:source},
\[
 \|u_{Y\setminus H_{\mathrm{exc}}}\|_2^2+\|\widetilde w\|_2^2
       \le \ct\left(1+D_{\mathrm{damp}}\frac{m_i(Y)+m_i(J^c)}{T}\right).
\]
Only the sum of the conductances to inactive sites occurs,
independently of their number. For \(z\in \mathcal X_{\mathrm{sp}}\) use
\(y_z u_z=w_z+E u_z-(Ku)_z\) and
\(\|(Ku)_{\mathcal X_{\mathrm{sp}}}\|_2\le\sqrt{2d}\|u_{B_1(\mathcal X_{\mathrm{sp}})}\|_2\). It follows
from \eqref{cut:height} and \eqref{cut:three} that
\begin{align*}
 m_i(\mathcal X_{\mathrm{sp}})
 &\le \ct T\sum_{z\in \mathcal X_{\mathrm{sp}}}(1+|y_z|^2)|u_z|^2\\
 &\le \ct T\big(\|w\|_2^2+d\|u_{B_1(\mathcal X_{\mathrm{sp}})}\|_2^2\big)\\
 &\le \ct_R d^{1.06}\big(T+D_{\mathrm{damp}}(m_i(Y)+m_i(J^c))\big)
 \le \ct_R d^2\big(T+D_{\mathrm{damp}}(m_i(Y)+m_i(J^c))\big).
\end{align*}
The complement of \(\mathcal X_{\mathrm{sp}}\) is contained in \(J^c\cup Y\cup H_{\mathrm{exc}}^+\).
Using the total degree of \(i\) in \eqref{cut:degrees}, we find
\[
 c\le M_i\le \ct_Rd^2T+
     \ct'_Rd^2D_{\mathrm{damp}}\big(m_i(Y)+m_i(J^c)+m_i(H_{\mathrm{exc}}^+)\big).
\]
Since \(d^2T\le d^{2-A}\), this proves \eqref{cut:escape}
for large \(d\).
\end{proof}

\subsection{The Nash inequality and the heat kernel}

\begin{proof}[Proof of Theorem~\ref{cut:nash}]
Let \(F\subseteq J,\ |F|\le T^{-4}\), and write
\(g=M_J^{1/2}\ind_F\) as a vector on \(J\).
By the spectral bound \(-I\preceq P\preceq I\) we have
\((I-P)^2\preceq2(I-P)\). Thus \eqref{cut:histnorm} and
\eqref{cut:conjugate} yield
\begin{align}
 |F\cap \mathcal X_{\mathrm{hist}}|
 &\le \ct\|\ind_{\mathcal X_{\mathrm{hist}}}g\|_2^2\nonumber\\
 &\le \ct\|(I-P)g\|_2^2+
            \ct\|\ind_{\mathcal X_{\mathrm{hist}}} P g\|_2^2\nonumber\\
 &\le \ct\mathscr E(\ind_F)+\ct T_0^{.08}|F|.
 \label{cut:histcost}
\end{align}
Since \(H_{\mathrm{exc}}^+\subseteq\mathcal X_{\mathrm{hist}}\),
the set \(F'=(F\cap Z)\setminus\mathcal X_{\mathrm{hist}}\)
lies in \(\mathcal X_{\mathrm{sp}}\). Sum \eqref{cut:escape}
of Lemma~\ref{cut:sparse} over \(F'\). The edges counted there
have at most three occurrences. By symmetry and the degree bound,
\begin{align*}
 c_R d^{-2}D_{\mathrm{damp}}^{-1}|F'|
 &\le 3\sum_{i\in F,\,j\notin F}C_{ij}
         +3\sum_{j\in F\cap(Y\cup H_{\mathrm{exc}}^+)}M_j\\
 &\le 3\mathscr E(\ind_F)+
    \ct\big(|(F\cap Y)\setminus\mathcal X_{\mathrm{hist}}|
                    +|F\cap\mathcal X_{\mathrm{hist}}|\big).
\end{align*}
Adding the other points of \(F\) gives
\begin{align*}
 |F|\le \ct_R d^2 D_{\mathrm{damp}}
 \left(\mathscr E(\ind_F)+|(F\cap Y)\setminus \mathcal X_{\mathrm{hist}}|
                                        +|F\cap \mathcal X_{\mathrm{hist}}|\right).
\end{align*}
Applying Lemma~\ref{cut:directed} to the middle term and
\eqref{cut:histcost} to the last gives
\[
 |F|\le \ct_R d^5D_{\mathrm{damp}}^2T^{-4/k}\mathscr E(\ind_F)
                           +\ct_Rd^2D_{\mathrm{damp}} T_0^{.08}|F|.
\]
In particular no negative power of \(T\) occurs in the
coefficient of the historical remainder. That coefficient is
at most \(\ct_R d^{122-.08A}<1/2\) uniformly over all clocks.
Thus
\begin{equation}\label{cut:small}
               |F|\le \ct_R d^5 D_{\mathrm{damp}}^2 T^{-4/k}\mathscr E(\ind_F).
\end{equation}

For \(f\ne0\) put \(u=(|f|-T^4\|f\|_1)_+\). Its support has
size at most \(T^{-4}\). Integrate \eqref{cut:small} over
\(F=\{i:u_i^2>s\},\ s\ge0\). The integral of the absolute
difference of two level indicators equals \(|u_i^2-u_j^2|\).
Cauchy--Schwarz and the full degrees give
\begin{align*}
 \|u\|_2^2
 &\le \ct_Rd^5D_{\mathrm{damp}}^2 T^{-4/k}
         \frac12\sum_{i,j} C_{ij}|u_i^2-u_j^2|,\\
 \frac12\sum_{i,j} C_{ij}|u_i^2-u_j^2|
 &\le \mathscr E(u)^{1/2}
                  \left(2\sum_i M_i u_i^2\right)^{1/2}\\
 &\le \ct\mathscr E(f)^{1/2}\|u\|_2,
\end{align*}
since the truncation is 1-Lipschitz and vanishes at zero.
It follows that
\begin{align*}
 \|u\|_2^2&\le\ct_R d^{10}D_{\mathrm{damp}}^4 T^{-8/k}\mathscr E(f),\\
 \||f|-u\|_2^2&\le \||f|-u\|_\infty\|f\|_1\le T^4\|f\|_1^2 .
\end{align*}
Adding twice these bounds gives the first inequality of
\eqref{cut:nashbound}, which holds also for the zero function.
Finally
\[
 d^{10}D_{\mathrm{damp}}^4 T^{-8/k}\le d^{490}T^{-8/k}
             \le T^{-490/A-8/k}\le T^{-1/2000}
\]
by \(T\le d^{-A}\), \(A=10^{14}\) and \(k=10^5\).
\end{proof}

\begin{corollary}[Heat kernel and small eigenvalues]\label{cut:heat}
Let \(P'\) be any principal compression of \(P\), with the
same degrees, and \(L'=I-P'\). Uniformly for all its sites
\(i\) and \(s\ge0\),
\begin{equation}\label{cut:heatbound}
        (e^{-sL'})_{ii}\le \ct_R(T^4+e^{-c_R s T^{1/2000}}).
\end{equation}
For \(z>0\) the diagonal of the spectral projection of \(L'\)
on \([0,z]\) is bounded by
\(\ct_R(T^4+e^{-c_R T^{1/2000}/z})\).
\end{corollary}

\begin{proof}
For a vector \(g\) on the retained sites let \(f\) be the
extension by zero of \((g_j/\sqrt{M_j})_j\). By
\eqref{cut:degrees}, \eqref{cut:conjugate} and \eqref{cut:nashbound},
\[
 \|g\|_2^2\le \ct_R T^4\|g\|_1^2+
             \ct_R T^{-1/2000}\langle g,L'g\rangle .
\]
With \(v_j=\sqrt{M_j}\) on these sites we have \(P'v\le v\).
The power series in \(P'\) gives \(g(s)=e^{-sL'}e_i\ge0\).
By symmetry,
\[
 \|g(s)\|_1\le\ct\langle v,g(s)\rangle
 =\ct e^{-s}\sum_{j\ge0}\frac{s^j}{j!}\big((P')^j v\big)_i
 \le\ct v_i\le\ct' .
\]
It follows that \(u(s)=\|g(s)\|_2^2\) satisfies
\[
 u'(s)=-2\langle g(s),L'g(s)\rangle
   \le -c_R T^{1/2000}\big(u(s)-\ct_R T^4\big).
\]
As \(u(0)=1\), we have
\[
 (e^{-2sL'})_{ii}=u(s)\le\ct_R T^4+e^{-c_RsT^{1/2000}},
\]
which proves \eqref{cut:heatbound} after changing the constant.
The spectral theorem and
\(\ind_{[0,z]}(\tau)\le e^{1-\tau/z}\) for \(\tau\ge0\)
give the projection estimate at \(s=1/z\).
\end{proof}

\section{Ordinary observations and the restoration of coherence}\label{sec:update}

We schedule the observations of a layer in batches of well-separated
sites. To analyze one batch we first consider all its possible
observations individually, starting each time from the same coherent
state. Both answers at a site give the new report the same modulus.
This makes the variance change deterministic. We solve the resulting
diagonal equations on the entire old active set, including a site
at which we have just found a mark.

\subsection{Order of observation and conditional laws}

In this section write \(d_\infty=\dist_\infty\). For a set \(B\)
let \(B^{+u}=\{i:d_\infty(i,B)\le u\}\).
At the ordinary layer \(t=T_n\) use the lengths
\begin{equation}\label{local:lengths}
 \begin{aligned}
 R(t)&=\lceil t^{-10d^2}\rceil, & D(t)&=\lceil t^{-12d^2}\rceil,\\
 L(t)&=\lceil t^{-14d^2}\rceil, & K(t)&=96(d+1)L(t).
 \end{aligned}
\end{equation}
We take \(N\) divisible by all \(K(T_i)\), \(0\le i\le m\), and
larger than \(1000K(T_m)\). These are finitely many conditions for
fixed \(m\). All the estimates are uniform in the allowed periods.

\begin{lemma}\label{local:schedule}
Each site can be given one slot per layer so that the sites selected
in a common batch have mutual distances at least \(96L(t)\).
With \(s\) slots left per cell, each individual site has conditional
selection probability at most \(p_*=1/s\) given the past. The number
of batches in a layer is at most \(t^{-\ct d^3}\) and their selection
probabilities satisfy
\begin{equation}\label{local:cost}
 \sum_{\text{one layer}}p_*\le\ct d^4\log(2/t),\qquad
 \sum_{\tau\le t\le S}\ \sum_{\text{batches at }t}p_*
 \le\ct_q d^4\log^2(2/\tau)\le\tau^{-1/1000}
\end{equation}
for \(0<\tau\le S\le T_0\).
\end{lemma}

\begin{proof}
Let \(l=96L(t)\), so \(K(t)=(d+1)l\). For \(j=0,\ldots,d\)
partition the torus into cells of side \(K(t)\), translating the
original grid by \(jl\) on every axis. The core of a cell is obtained
by omitting the first \(l\) coordinate levels along each axis. For each coordinate of
a site exactly one translated grid excludes it in that coordinate.
Thus at least one grid has the site in a core. Assign it to the
first such grid. Different cores of one grid have the stated
separation.

Process the grids consecutively. In each cell of the current grid use
all \(K(t)^d\) slots, with unassigned positions in this grid counted as
empty. At each batch choose one of the remaining slots uniformly in
each cell, independently between cells and using fresh randomness.
The future order is unavailable to the procedure. At the chosen site
perform the instruction due there at the start of the batch. This can
be an active step, an information query at a pending site or an empty
operation. A change of status does not change the slot allocation.
The number of batches is \((d+1)K(t)^d\le t^{-\ct d^3}\), and
\[
 (d+1)\sum_{s=1}^{K(t)^d}\frac1s
 \le (d+1)(1+d\log K(t))\le\ct d^4\log(2/t).
\]
The number of layer times in the indicated interval is at most
\(1+\log(S/\tau)/\log(1/q)\). Since
\(\log(1/\tau)\ge A\log d\), this proves \eqref{local:cost}.
\end{proof}

For a test at scale \(0<u\le t\) take any translate \(B\) of a
cube of side \(L(u)\). Its data in a batch consist of the slots and
the raw time-\(n\) answers in all cells meeting \(B^{+10L(u)}\).
There is no bound required on the number of cells per list.
For cubes at mutual distances at least \(100K(u)\), the lists
use disjoint cells since \(K(t)\le K(u)\). Fix an ordering of
such lists. Write \(\PP'\) and \(\E'\) for probability and
expectation conditional on the past and the data of the earlier
lists in the current batch.
No subsequent installation decisions are included.

No numerical decision is made between lists. The earlier lists use
permutations in other cells, independent of all remaining choices
given the past. Their answers reveal only the time-\(n\) labels at
the selected sites, together with any forced deletions. Indeed the
largest possible radius of a deletion caused by such an answer
is at most
\[
 \max(40,T_0^{-3},R_n^{\mathrm{mark}})\le R(t)<96L(t)
\]
by \eqref{marks:geometry}, \eqref{marks:table} and
\eqref{marks:recipients}. Thus these answers delete no remaining
label at a center selected in a later list of this batch.
Lemma~\ref{marks:graph} gives the law on the reduced graph,
and the selection probability in each unprocessed cell is still
bounded by \(p_*\).
The past includes all earlier observations at frozen sites, whose
remaining suffixes may have missing labels. No remaining label at
any site has time less than \(n\).

For the single-site calculations let \(\alpha\) denote the chosen center.
Write \(\E'_\alpha\) for \(\E'\) conditioned also on its selection,
when this has positive probability. For an active center the hit
indicator \(I_\alpha=\ind_{\{(\alpha,n)\in\mathfrak D\}}\) has conditional
mean \(\pi'_\alpha\). With \(\mu_\alpha=\sigma_\alpha \mathfrak v_n\) and
\(\Delta_\alpha=\sigma_\alpha((1-2I_\alpha)\mathfrak v_{n+1}-\mathfrak v_n)\), we have
\begin{equation}\label{local:raw-law}
 \begin{aligned}
  0\le\pi_\alpha'&\le \mathfrak w_n,\qquad
  \left|\pi_\alpha'-\frac{\mathfrak w_n}{1+z_n}\right|
     \le \ct\mathfrak w_n\big(d^{400}t+t^{1-\beta}\big),\\
  |\E'_\alpha\Delta_\alpha|&\le \ct t^{15/8},\qquad
  \E'_\alpha|\Delta_\alpha|^h\le \ct_h t\quad (h\ge1),\\
  \Delta_\alpha^2+2\mu_\alpha\Delta_\alpha&=(1-q)t .
 \end{aligned}
\end{equation}
Indeed, the active suffix is intact, so \eqref{marks:probability}
and Lemma~\ref{marks:clock} apply with the enlarged history.
For an information query at a frozen site we use only
\(\pi'_\alpha\le\mathfrak w_n\). One may also reveal all current
slot choices first and then expose the answers one list at a time.
The bounds on the answers remain valid under this conditioning,
in which each selection indicator is already known.

\subsection{State and trial laws}\label{update:state}

Fix \(T=T_n\) and a coherent state on \(J\) in the coordinates
\eqref{algebra:coords}--\eqref{algebra:B}, with \(qT\le t_i\le T\).
Assume that the support of the installed sites and the fixed
exterior diagonal satisfy the hypotheses of
Theorem~\ref{admit:physical}, including the corresponding support
conditions before the first protection. Fix a slightly larger compact
neighborhood in \(\C_-\) of the compact set of allowed cavities.
The constants may depend on these two sets, \(q\) and a fixed
positive lower bound on the phase gap defined below.
They are uniform in \(N,m,T,d\) and in \(b\) above the specified
lower bound.

With \(P,\mathcal P\) as in \eqref{algebra:kernels}, write
\[
 s_{ij}=|W_{ij}|^2,\qquad S=(s_{ij}),\qquad
 \Pi_{ij}=t_jW_{ij}^2,\qquad
 \sqrt t\,\Pi(\sqrt t)^{-1}=\mathcal P.
\]
We assume
\begin{equation}\label{update:assume}
 \max_{ij}|W_{ij}|\le \epsilon_0,\qquad
 \sup_i T\sum_j s_{ij}^2\le \ct T^{1/2},\qquad
 \Re(I-\mathcal P)\succeq gI,\qquad 0<g\le1/2 .
\end{equation}
Here \(\Re\) denotes the Hermitian part of a matrix, which equals
entrywise real part for a complex symmetric matrix. The constant
\(\epsilon_0\) is sufficiently small and the phase gap \(g\)
is fixed. None of these assumptions involves a three-step return
probability.

An eligible active center has \(t_\alpha=T\) and \(\mu_\alpha=\sigma_\alpha \mathfrak v_n\).
Consider abstract two-point laws \(\E_\alpha\) for the change
\(\Delta=\mu'_\alpha-\mu_\alpha\), with \(\mu'_\alpha=\sigma_\alpha \mathfrak v_{n+1}\)
on a miss and \(\mu'_\alpha=-\sigma_\alpha \mathfrak v_{n+1}\) on a hit. Set
\(\vartheta=1-q\). It suffices for now to assume
\begin{equation}\label{update:clock}
 \left|\PP_\alpha(\mathrm{hit})-\frac{1-\sqrt{1-T}/\sqrt{1-qT}}{2}\right|
                                     \le \ct T^{3/2}.
\end{equation}
For the conditional laws in \eqref{local:raw-law} the error is
even \(O(T^{15/8})\), since
\[
 \left|\pi'_\alpha-\frac{\mathfrak v_{n+1}-\mathfrak v_n}{2\mathfrak v_{n+1}}\right|
   =\frac{|\E'_\alpha\Delta_\alpha|}{2\mathfrak v_{n+1}}.
\]
The centering probability in \eqref{update:clock} is \(O(T)\).
Using the deterministic new square and
\(\mathfrak v_{n+1}-\mathfrak v_n=\vartheta T/(\mathfrak v_n+\mathfrak v_{n+1})\) gives
\begin{equation}\label{update:mom}
 \begin{gathered}
 \Delta^2+2\mu_\alpha\Delta=\vartheta T,\qquad
 |\E_\alpha\Delta|+|\E_\alpha\Delta^2-\vartheta T|\le \ct T^{3/2},\\
 |\Delta|\le2,\qquad |\Delta|\le \ct T\ \text{on a miss},\qquad
 \E_\alpha|\Delta|^j\le \ct_j T\quad(j\ge1).
 \end{gathered}
\end{equation}
For a list of distinct eligible centers let
\(\Sigma F_\alpha=\sum_\alpha\E_\alpha F_\alpha\) denote the
sum over their trial laws. The laws may vary with the site and
need not come from a common product law. The coefficients
\(\ell_\alpha\) in signed sums are arbitrary fixed complex numbers
of modulus at most one, chosen without using the outcome of the
trial. All matrices are extended by zero where necessary.
For a matrix \(Y\)
and \(\delta\ge0\) define
\[
 |Y|_\delta=\max\left\{\sup_i\sum_j e^{\delta d_\infty(i,j)}|Y_{ij}|,
              \ \sup_j\sum_i e^{\delta d_\infty(i,j)}|Y_{ij}|\right\}.
\]
It is a submultiplicative norm, by the triangle inequality.

\paragraph{Scale hierarchy guide.}
For the ordinary batches use \(R_{\mathrm{phys}}=R(T)\) and
\begin{equation}\label{update:radii}
   \gamma=T^{11d^2},\qquad D_{\mathrm{sep}}=D(T),\qquad L_{\mathrm{batch}}=L(T),\qquad
   R_{\mathrm{phys}}\ll\gamma^{-1}\ll D_{\mathrm{sep}}\ll L_{\mathrm{batch}}.
\end{equation}
Here \(R_{\mathrm{phys}}\) controls the tails and \(D_{\mathrm{sep}}\) is used for
separating corrections. For estimates on an individual state, the
two shorter choices of \eqref{admit:decay} are also available.
Use \(D_{\mathrm{sep}}=\lceil T^{-6}\rceil\) in case (i) and
\(D_{\mathrm{sep}}=\lceil T^{-7}\rceil\), \(T=\theta_1\), in case (ii),
with \(L_{\mathrm{batch}}=D_{\mathrm{sep}}\) in either case. In these two shorter versions take
\((R_{\mathrm{phys}},\gamma)\) from the corresponding line
of \eqref{admit:decay}. In all three versions
\[
 \gamma R_{\mathrm{phys}}\le 2T,\qquad \gamma D_{\mathrm{sep}}\ge T^{-3},\qquad
 L_g=\ct_g d^3\log(2/T)\le T^{-1/4000}.
\]
We choose the constant \(\ct_g\) sufficiently large depending on
the gap before taking \(d\) large. The last comparison is uniform
since \(T\le d^{-A}\). Any fixed multiplier of \(\gamma\) in a
spatial weight is allowed, with \(d\) sufficiently large depending
on that multiplier.

At all trial states with unchanged permanent set and active cavities
in the enlarged compact neighborhood, \eqref{admit:y} still holds.
In particular the tails of \(W\) or \(B\) beyond \(R_{\mathrm{phys}}\) with any of
the indicated weights are smaller than \(T^K\) for each fixed \(K\),
by \eqref{admit:tails}--\eqref{admit:active}. The same bounds
apply to a kernel normalized at its ends by the old factors instead
of the new ones whenever their ratios are bounded. Also, the full
weighted absolute sums of \(G,Z,B,W\) with weight \(c\gamma\) are at
most \(T^{-\ct M}\), \(M=d^{35}\), for fixed \(c\). Indeed,
on the nearer part the weight is bounded and
\[
 (2R_{\mathrm{phys}}+1)^d\le T^{-12d^3},\qquad
 \|G\|\le T^{-M},\qquad \|Z\|\le1,\qquad
 T(\|B\|+\|W\|)\le\ct
\]
by Theorem~\ref{admit:physical} and Lemma~\ref{algebra:ward}.
We use these full sums only in estimates with exponential decay.

\subsection{Changing a single report and inverting the phase operator}

By \eqref{algebra:compact} and \eqref{algebra:optical},
\begin{equation}\label{update:ward}
  \sum_j t_j s_{ij}\varrho_j\le \varrho_i,\qquad
  \|\mathcal P\|\le\|P\|\le1,\qquad
  T\sup_i\sum_j s_{ij}+T\|W\|\le\ct .
\end{equation}
For an initial defect of modulus at most \(\varepsilon\le1\)
the first two upper bounds become \(\varrho_i+\ct\varepsilon\) and
\(1+\ct\varepsilon\), respectively, by the same row inequality
and the Schur test with the positive weight \(\sqrt t\,\varrho\).
For the moment the initial state is coherent.

Denote the variables at the new report, with cavities unchanged,
by primes. The three scalar identities
\[
 p'_\alpha=p_\alpha/(1-\Delta p_\alpha),\qquad
 \sqrt{A'_\alpha}=\sqrt{A_\alpha}/(1-\Delta p_\alpha),\qquad
 (y'_\alpha-y_\alpha)/(bA_\alpha)=\Delta/(1-\Delta p_\alpha)
\]
follow from \eqref{algebra:coords}. The denominator is
\(k'_\alpha/k_\alpha\ne0\). In particular \eqref{algebra:singlecoh} gives
\begin{equation}\label{update:rank}
 \begin{aligned}
  H^\alpha&=B'-\diag(p')=W-\Delta {\mathbf v}_\alpha {\mathbf v}_\alpha^{\trp},&
    {\mathbf v}_\alpha&=W_{\cdot\alpha},\\
  W'&=\off H^\alpha,&
  \mathfrak e_i&=p'_i-B'_{ii}=\Delta W_{i\alpha}^2 .
 \end{aligned}
\end{equation}
The incident off-diagonal entries are
unchanged since \(W_{\alpha \alpha}=0\). Let
\(\Pi'_{ik}=t'_k(W'_{ik})^2\), \(s'_{ik}=|W'_{ik}|^2\).
Since \(s'_{ik}\le |H^\alpha_{ik}|^2\le
2s_{ik}+8s_{i\alpha}s_{k\alpha}\), symmetry,
\eqref{update:assume} and \eqref{update:ward} give
\[
 T\sum_k(s'_{ik})^p\le\ct_p T\Big(\sum_k s_{ik}^p+
           s_{i\alpha}^p\sum_k s_{k\alpha}^p\Big)
 \le\ct T^{(p-1)/2}\qquad(p=1,2).
\]
Moreover
\begin{equation}\label{update:prime}
 \|\mathcal P'-\mathcal P\|_{\HS}+\|P'-P\|_{\HS}\le \ct T^{1/4}.
\end{equation}
Changing \(t_\alpha\) contributes at most
\(\ct T^2\sum_k s_{\alpha k}^2\le \ct T^{3/2}\) to each squared norm.
Expanding the two squares in \eqref{update:rank} bounds the
remaining contribution by a constant times
\begin{align*}
 T^2\sum_{i,k}(s_{ik}s_{i\alpha}s_{k\alpha}+s_{i\alpha}^2s_{k\alpha}^2)
 &\le T\sum_i s_{i\alpha}
     \sup_i\Big(T\sum_k s_{ik}s_{k\alpha}\Big)
              +\Big(T\sum_i s_{i\alpha}^2\Big)^2\\
 &\le\ct(T^{1/2}+T),
\end{align*}
where Cauchy--Schwarz gives the first power of \(T^{1/2}\).

\begin{lemma}[Spatial phase inverse]\label{update:inverse}
Let \(\Pi_1\) be \(\Pi\) at a coherent state satisfying
\eqref{update:assume}, or \(\Pi'\) after a single change of report
as above. One may also take the kernel of a state with the same
compactness, variance and spatial bounds, maximum defect at most
\(T^{1/4}\) and phase gap at least \(g/2\). For every principal
set \(F\subseteq J\)
and fixed \(c>0\),
\[
        |(I_F-(\Pi_1)_{FF})^{-1}|_{c\gamma}\le\ct L_g .
\]
\end{lemma}

\begin{proof}
Let \(t^{(1)}\) be the diagonal of variances for \(\Pi_1\) and
\(Q_1=(I+\Pi_1)/2\). The conjugate
\(\sqrt{t^{(1)}}\,Q_1(\sqrt{t^{(1)}})^{-1}\) is symmetric and has
norm at most \(1-c_g\) for some \(c_g>0\). Indeed, for a coherent state
\[
 \|(I+\mathcal P)f/2\|^2
 \le\tfrac14\big(1+2(1-g)+1\big)\|f\|^2 .
\]
For a changed report use \eqref{update:prime}. With a small defect,
use the modified \eqref{update:ward} to replace the last 1 by
\((1+\ct T^{1/4})^2\) and \(g\) by \(g/2\).

We claim that \(Q_1\) admits a weight \(\varrho^{(1)}\asymp1\) satisfying
\[
  \sum_k |(Q_1)_{ik}| \varrho^{(1)}_k
       \le (1+\ct T^{1/4})\varrho^{(1)}_i .
\]
For the coherent and small-defect cases take \(\varrho^{(1)}=\varrho\).
For the single change of report, \(t'_\alpha\le t_\alpha\) and
\eqref{update:rank} give
\begin{align*}
  \sum_k t'_k s'_{ik} \varrho_k
     &\le \varrho_i+\ct |W_{i\alpha}|T\sum_k |W_{ik}W_{k\alpha}|
                 +\ct s_{i\alpha}T\sum_k s_{k\alpha}
      \le \varrho_i+\ct |W_{i\alpha}|,\\
  T\sum_k s'_{ik}|W_{k\alpha}|
     &\le \Big(T\sum_k s'_{ik}\Big)^{1/2}
          \Big(T\sum_k s'_{ik}s_{k\alpha}\Big)^{1/2}
      \le\ct T^{1/4}.
\end{align*}
In fact, for \(\varrho^{(1)}_i=\varrho_i(1+\ct_0|W_{i\alpha}|)\)
these estimates give
\[
 \sum_k t'_k s'_{ik}\varrho^{(1)}_k
 \le\varrho_i+\ct|W_{i\alpha}|+\ct\ct_0T^{1/4}
 \le(1+\ct' T^{1/4})\varrho_i^{(1)}
\]
on choosing \(\ct_0\ge\ct/\min_i\varrho_i\). Taking the average
with \(I\) proves the claim for \(Q_1\).
All three kernels have the tails of Section~\ref{update:state}.
The contraction and the weighted row bound persist under
compression, so we work on \(F\) for the rest of the proof.

Inserting \(e^{(c+1)\gamma d_\infty(i,k)}\) into the weighted
row sum changes the relative bound by \(O(T)+O(T^2)\), since
\(\gamma R_{\mathrm{phys}}\le2T\) and the far tail is \(O(T^2)\).
For \(n_g=\lceil L_g\rceil\) the powers up to \(n_g\) therefore
have bounded absolute row sums, as
\((1+\ct'T^{1/4})^{n_g}\le\exp(\ct''T^{1/4-1/4000})\).
For \(j>n_g\), split the row of \(Q_1^j\) at \(jD_{\mathrm{sep}}\).
Outside this distance its unweighted absolute sum is at most
\(\ct(1+\ct'T^{1/4})^j e^{-\gamma jD_{\mathrm{sep}}}\le\ct e^{-j}\).
Inside, by Cauchy--Schwarz and the Euclidean bound, it is at most
\[
 \ct (3jD_{\mathrm{sep}})^{d/2}(1-c_g)^j
 \le\ct\exp\big(\tfrac d2\log(3jD_{\mathrm{sep}})-c_gj\big)
 \le\ct e^{-c_gj/2}.
\]
Indeed \(\log D_{\mathrm{sep}}\le\ct d^2\log(2/T)\), so the last inequality
holds at \(n_g\) by choosing \(\ct_g\) large and persists
by the decrease of \(\log(3jD_{\mathrm{sep}})/j\).
Both tails are summable. Thus \((I-\Pi_1)^{-1}=\frac12\sum_{j\ge0}Q_1^j\)
has absolute row sums bounded by \(\ct L_g\).
Conjugating \(\Pi_1\) by \(e^{c\gamma\varphi}\) with \(\varphi\)
one-Lipschitz for \(d_\infty\) changes it in absolute row norm
by \(O(\gamma R_{\mathrm{phys}})+O(T^2)\), again by splitting at
\(R_{\mathrm{phys}}\). The product with \(\ct L_g\) is
\(O(T^{1-1/4000})<1/2\), so a Neumann series gives row norm
at most \(2\ct L_g\) for the conjugated inverse. Taking
\(\varphi(j)=-d_\infty(i,j)\) gives the weighted sum at row
\(i\). If \(D=(I_F-(\Pi_1)_{FF})^{-1}\), then
\(t_i^{(1)}D_{ij}=t_j^{(1)}D_{ji}\), so \(t_i^{(1)}\asymp T\)
gives the column bound.
\end{proof}

\subsection{The exact correction after an observation}

We change the cavities, keeping the primed reports. In the
notation of Lemma~\ref{algebra:reset}, seek \(x\) such that
\begin{equation}\label{update:x}
 p_i''=p_i'+A_i' x_i,\qquad
 \kappa_i''-\kappa_i=-\frac{R_i}{b}
                        \frac{x_i}{1+(A_i'/p_i')x_i}.
\end{equation}
By \eqref{algebra:kreset}, the change in \(y'_i\) is
\(-bA'_i t'_i x_i\). Formula \eqref{algebra:compact} guarantees
that the corrected cavities remain in the enlarged compact set for
\(\|x\|_\infty\) sufficiently small. For \(L=\diag(t'_i x_i)\),
the change of potential gives \((I-B'L)^{-1}B'\) in the primed
endpoint factors. We separate the change at \(i\) from that on
\(I_i=J\setminus\{i\}\) by introducing
\begin{align}
 x_i(z_i)&=-z_i/(1+(2\mu_i'-t_i'p_i')z_i),\nonumber\\
 \mathcal F_i(z)&=\mathfrak e_i-
 B'_{iI_i} L_{I_i}(I_{I_i}-B'_{I_iI_i}L_{I_i})^{-1}B'_{I_i i},
                       \qquad L_{kk}=t'_k x_k(z_k).
 \label{update:map}
\end{align}
The inverses exist in a fixed small ball since \(T\|B'\|\le \ct\).
When \(z=\mathcal F(z)\), the diagonal at \(i\) after changing the
potential on \(I_i\), still with the primed endpoint factors, is
\(p'_i-z_i\). After changing \(y_i'\) and the two endpoint factors
it becomes
\[
 \frac{(p'_i-z_i)\big(1+(2\mu_i'-2t_i'p_i')x_i-t_i'A_i'x_i^2\big)}
      {1-t_i'x_i(p_i'-z_i)} .
\]
After subtracting \(p_i'+A_i'x_i\), the numerator of the
difference reduces by \eqref{algebra:coords} to
\[
 -z_i-\big[1+(2\mu'_i-t'_i p'_i)z_i\big]x_i=0 .
\]
Thus the fixed point gives exact coherence. The same algebra
applies to any admissible input with its own defect \(\mathfrak e\).

\begin{lemma}[Nonlinear remainder]\label{update:rem}
Let \(\mathcal N(z)=\mathcal F(z)-\mathfrak e-\Pi' z\).
On the small ball,
\begin{align}
 |\mathcal N_i(z)|&\le \ct\sum_k T s'_{ik}|z_k|^2,\nonumber\\
 \sum_k|\partial_k\mathcal N_i(z)|
     &\le \ct\left(\sum_k T s'_{ik}|z_k|^2\right)^{1/2}.
 \label{update:der}
\end{align}
With the weight \(e^{c\gamma d_\infty(i,k)}\) on the derivative sum
the second estimate holds with an extra \(O(T^2)\) on the right.
\end{lemma}

\begin{proof}
Expanding the inverse once in \eqref{update:map}, the term
linear in \(L\) differs from \((\Pi'z)_i\) by at most
\(\ct\sum_k T s'_{ik}|z_k|^2\) since \(x_k=-z_k+O(|z_k|^2)\).
For \(B'_0=B'_{I_i I_i}\) and \(L_0=L_{I_i}\), the remaining term is
\[
 -B'_{iI_i}L_0 (I-B'_0L_0)^{-1}B'_0 L_0 B'_{I_i i}.
\]
The central factor \((I-B'_0L_0)^{-1}B'_0\) has norm at most
\(\ct/T\). Since the outer factors are transposes, the modulus
is bounded by
\[
 \frac{\ct}{T}\|B'_{iI_i}L_{I_i}\|^2
       \le\ct\sum_k T s'_{ik}|z_k|^2 .
\]
For the derivative consider the row
\[
       Y=B'_{iI_i}(I_{I_i}-L_{I_i}B'_{I_iI_i})^{-1}.
\]
For \(k\ne i\) the derivative of \(\mathcal F_i\) is
\(-t'_k x_k'(z_k)Y_k^2\), by the inverse rule and transposition.
The \(i\)th derivative vanishes. Also
\[
 \sqrt T\,\|Y-B'_{iI_i}\|
        \le \ct\Big(\sum_k T s'_{ik}|z_k|^2\Big)^{1/2}.
\]
Indeed the difference on the left is obtained by multiplying
\(B'_{iI_i}L_{I_i}\) on the right by a matrix of norm at most
\(\ct/T\). Using \(|1+x'_k(z_k)|\le\ct |z_k|\) and
\(\sqrt T(\|Y\|+\|B'_{iI_i}\|)\le\ct\), we get
\[
 \sum_k|\partial_k\mathcal N_i|
 \le \ct T\sum_k s'_{ik}|z_k|+
        \ct\sqrt T\,\|Y-B'_{iI_i}\|
 \le\ct\Big(\sum_k T s'_{ik}|z_k|^2\Big)^{1/2}.
\]
Within distance \(R_{\mathrm{phys}}\) the extra weight is bounded.
For the remaining entries, the same inverse formula with
\(L_{ii}=0\) identifies \(Y\) with row \(i\) on \(I_i\) of the physical
update omitting the correction at \(i\), normalized by the primed
factors. The ratios of primed to corrected factors are bounded
by \eqref{algebra:Dx}. Hence the tails of
Section~\ref{update:state} give
\[
 T\sum_{k:\,d_\infty(i,k)>R_{\mathrm{phys}}}
  e^{c\gamma d_\infty(i,k)}(|Y_k|^2+s'_{ik})=O(T^2)
\]
throughout the small ball, as required for the derivative.
\end{proof}

\begin{theorem}[Reset after one observation]\label{update:reset}
Under the hypotheses of Section~\ref{update:state}, each outcome
at a center \(\alpha\) has an exact reset \eqref{update:x} on
all of \(J\). Denote the solution of \eqref{update:map} and the
corresponding correction by \(z^{[\alpha]},x^{[\alpha]}\).
Let \(E_{i\alpha}=\max_\Delta|z_i^{[\alpha]}/\Delta|\)
over the two outcomes. Both changes are nonzero since
\(0<\mathfrak v_n<\mathfrak v_{n+1}\).
For any fixed spatial multiplier \(c>0\),
\begin{align}
 |z_i^{[\alpha]}-\Delta W_{i\alpha}^2|
      &\le \ct|\Delta|L_g T^{1/2}e^{-c\gamma d_\infty(i,\alpha)},
                       \label{update:profile}\\
 \sup_i\sum_\alpha T E_{i\alpha}^2&\le \ct T^{1/2}L_g^2,\qquad
 \sup_\alpha\sum_i T E_{i\alpha}^2\le \ct T^{1/2},\label{update:envelope}\\
 \sup_i\sum_\alpha|\E_\alpha x_i^{[\alpha]}|&\le \ct T^{1/4}L_g^2 .
                  \label{update:xmean}
\end{align}
Here \(|x_i^{[\alpha]}|\le \ct|\Delta| E_{i\alpha}\), and the mean bound also
holds for \(z_i^{[\alpha]}\) and for \(\kappa_i''-\kappa_i\).
\end{theorem}

\begin{proof}
Fix a center and an outcome. Write \(z=\mathfrak e+\delta z\)
and solve
\begin{equation}\label{update:fp}
 \delta z=(I-\Pi')^{-1}\big(\Pi'\mathfrak e+
                   \mathcal N(\mathfrak e+\delta z)\big).
\end{equation}
Use the norm
\(\|u\|_{\infty,\alpha}=\max_i e^{c\gamma d_\infty(i,\alpha)}|u_i|\).
The row fourth-power bounds hold with any fixed multiple of the
spatial weight by Section~\ref{update:state}. In particular
\begin{align*}
 e^{c\gamma d_\infty(i,\alpha)}T\sum_k s'_{ik}s_{k\alpha}
 &\le \Big(T\sum_k e^{2c\gamma d_\infty(i,k)}(s'_{ik})^2\Big)^{1/2}
      \Big(T\sum_k e^{2c\gamma d_\infty(k,\alpha)}s_{k\alpha}^2\Big)^{1/2}
 \le\ct T^{1/2}.
\end{align*}
Since \(|\mathfrak e_k|=|\Delta|s_{k\alpha}\le2\epsilon_0^2\),
\eqref{update:der} gives
\[
 \|\Pi'\mathfrak e\|_{\infty,\alpha}+
 \|\mathcal N(\mathfrak e)\|_{\infty,\alpha}\le\ct|\Delta|T^{1/2}.
\]
On \(\|\delta z\|_{\infty,\alpha}\le\ct_1|\Delta|L_g T^{1/2}\),
the derivative in \eqref{update:der} has weighted row sum at most
\(\ct(T^{1/4}+\ct_1L_g T^{1/2})\) since
\(T\sum_k s'_{ik}s_{k\alpha}^2\le \ct T^{1/2}\). The Lipschitz
constant of \eqref{update:fp}, by Lemma~\ref{update:inverse},
is bounded by
\[
 \ct L_g\big(T^{1/4}+\ct_1L_g T^{1/2}\big)
 \le\ct\big(T^{1/4-1/4000}+\ct_1 T^{1/2-2/4000}\big)<1/2 .
\]
Choose \(\ct_1\) large enough to include twice the norm of the
image of zero, then take \(d\) large. Iteration from zero yields
a measurable solution and proves \eqref{update:profile}. The iterates
are independent of the weight, so the solution is common to all
the stated estimates.

By \eqref{update:prime} and the gap, the Euclidean norm of
\((I-\Pi')^{-1}\) is at most \(\ct_g\), and \(T(s'_{ik})\)
has bounded norm by its row and column sums. Entrywise,
\begin{equation}\label{update:smallremainder}
 |z_i|^2\le |z_i||\mathfrak e_i|+\|\delta z\|_\infty|z_i|
 \le\tfrac12(|z_i|^2+|\mathfrak e_i|^2)+\|\delta z\|_\infty |z_i|.
\end{equation}
Apply \((I-\Pi')^{-1}\) to
\((I-\Pi')z=\mathfrak e+\mathcal N(z)\).
By \eqref{update:der} and \eqref{update:smallremainder},
\(\|\mathcal N(z)\|\le\ct\||z|^2\|_2\) and therefore
\begin{align*}
 \sqrt T\|z\|
 &\le\ct\sqrt T\big(\|\mathfrak e\|+
        \|\mathfrak e\|_\infty\|\mathfrak e\|+
        2\|\delta z\|_\infty\|z\|\big)\\
 &\le\ct|\Delta|T^{1/4}+\ct L_g T^{1/2}\sqrt T\|z\| .
\end{align*}
Here \(\sqrt T\|\mathfrak e\|
=|\Delta|(T\sum_i s_{i\alpha}^2)^{1/2}\le\ct|\Delta|T^{1/4}\).
Since \(L_gT^{1/2}=o_d(1)\), the bound after division by
\(|\Delta|\) is uniform over the two outcomes. Thus
\[
 T\sum_i E_{i\alpha}^2
 \le\sum_{\Delta}T\|z^{[\alpha]}/\Delta\|^2\le\ct T^{1/2}.
\]

For the row estimate in \eqref{update:envelope} we use a common
inverse for all trials. The equation is
\begin{equation}\label{update:old}
       (I-\Pi)z=\mathfrak e+(\Pi'-\Pi)z+\mathcal N(z)
\end{equation}
and we seek a bound for
\(H_{\mathrm{row}}=\sup_i(\sum_\alpha T E_{i\alpha}^2)^{1/2}\).
For each term on the right take the larger absolute quotient by
\(\Delta\) at each center, followed by the \(\ell^2\) norm over
centers with mass \(T\) per center. For \(\mathfrak e\) this gives
\((T\sum_\alpha s_{i\alpha}^2)^{1/2}\le\ct T^{1/4}\).
For the second term \eqref{update:rank} gives
\begin{align}
 \frac{|[(\Pi'-\Pi)z]_i|}{|\Delta|}
 &\le \ct T s_{i\alpha} E_{\alpha \alpha}
    +\ct |W_{i\alpha}|\sum_k T |W_{ik} W_{k\alpha} z_k|
    +\ct s_{i\alpha}\sum_k T s_{k\alpha}|z_k| .
 \label{update:pdiff}
\end{align}
In the middle term,
\[
 \sum_k T|W_{ik}W_{k\alpha}z_k|
 \le\Big(T\sum_k s_{ik}s_{k\alpha}\Big)^{1/2}
             \sqrt T\|z\|\le\ct T^{1/2}.
\]
The factors multiplying \(s_{i\alpha}\) in the other terms are bounded.
Thus the row norm of the right side of \eqref{update:pdiff} is
bounded by \(\ct(T^{1/2}+T^{1/4})\). Next split the kernel in
\eqref{update:der} using \(s'_{ik}\le 2s_{ik}+\ct s_{i\alpha}s_{k\alpha}\).
After division by \(|\Delta|\) the second part costs at most
\(\ct s_{i\alpha}\), since \(E_{k\alpha}\) is bounded. For the first part
\eqref{update:smallremainder} gives
\[
 T\sum_k s_{ik}\frac{|z_k|^2}{|\Delta|}
 \le\ct T\sum_k s_{ik}\big(s_{k\alpha}^2+L_g T^{1/2} E_{k\alpha}\big).
\]
The row norm of \(s_{k\alpha}^2\) over \(\alpha\) is at most \(\ct T^{1/4}\).
Minkowski's inequality, first with \(TS\) and then with the
absolute entries of \((I-\Pi)^{-1}\) in \eqref{update:old}, yields
\[
 H_{\mathrm{row}}\le\ct L_g(T^{1/4}+L_g T^{1/2}H_{\mathrm{row}}).
\]
As \(L_g^2T^{1/2}\le T^{1/2-2/4000}\), this proves the other
bound in \eqref{update:envelope}.

For the mean in \eqref{update:old} the source costs
\(\sum_\alpha|\E_\alpha \mathfrak e_i|\le \ct T^{3/2}\sum_\alpha s_{i\alpha}\le \ct T^{1/2}\).
By \eqref{update:der} the sum of expected absolute remainders is
bounded by
\[
 \ct\sum_{\alpha,k}T^2(s_{ik}+s_{i\alpha}s_{k\alpha})E_{k\alpha}^2
                       \le \ct T^{1/2}L_g^2 .
\]
In the first term use the row estimate of \eqref{update:envelope},
in the second the column estimate and \(T\sum_\alpha s_{i\alpha}\le\ct\).
Since \(W_{\alpha\alpha}=0\), \eqref{update:profile} gives
\(E_{\alpha\alpha}\le\ct L_g T^{1/2}\).
Restoring \(|\Delta|\) in \eqref{update:pdiff} and summing
expectations, we bound the first term by
\(\ct T^2\sum_\alpha s_{i\alpha}E_{\alpha\alpha}
\le\ct L_gT^{3/2}\). The other two terms have total cost at most
\begin{equation}\label{update:mix}
  \ct\sum_{\alpha,k} T^2\big(|W_{i\alpha}W_{ik}W_{k\alpha}|+s_{i\alpha}s_{k\alpha}\big)
                    E_{k\alpha}\le \ct T^{1/4}L_g .
\end{equation}
To prove \eqref{update:mix}, use
\(2|W_{i\alpha}W_{ik}|\le s_{i\alpha}+s_{ik}\) and
\(s_{k\alpha}\le\ct|W_{k\alpha}|\). By Cauchy--Schwarz,
\begin{align*}
 T\sum_k |W_{k\alpha}| E_{k\alpha}
 &\le \Big(T\sum_k s_{k\alpha}\Big)^{1/2}
        \Big(T\sum_k E_{k\alpha}^2\Big)^{1/2}
 \le\ct T^{1/4},\\
 T\sum_\alpha |W_{k\alpha}| E_{k\alpha}
 &\le \Big(T\sum_\alpha s_{k\alpha}\Big)^{1/2}H_{\mathrm{row}}
 \le\ct T^{1/4}L_g.
\end{align*}
The remaining sum uses \(T\sum_j s_{ij}\le\ct\).
The absolute row sums of the common inverse in \eqref{update:old}
are \(O(L_g)\), giving
\[
 \sup_i\sum_\alpha|\E_\alpha z_i^{[\alpha]}|
 \le\ct L_g(T^{1/2}L_g^2+T^{1/4}L_g)\le\ct T^{1/4}L_g^2.
\]
Finally \(x_i=-z_i+O(|z_i|^2)\) and
\(\kappa_i''-\kappa_i=-(R_i/b)x_i+O(|x_i|^2)\)
with a common, bounded linear coefficient by \eqref{update:x}.
The remainders have total expectation at most
\(\ct\sup_i\Sigma |z_i|^2\le\ct T^{1/2}L_g^2\)
by \eqref{update:envelope} and \eqref{update:mom}.
This proves \eqref{update:xmean}.
\end{proof}

\begin{corollary}\label{update:small}
Let an admissible state have phase gap at least \(g/2\), the
compactness, variance and spatial bounds of
Section~\ref{update:state} and maximum defect
\(\varepsilon\le T^{1/4}\). There is a measurable coherent
correction with \(\|x\|_\infty\le \ct L_g\varepsilon\).
This assertion requires no fourth-power bound.
\end{corollary}

\begin{proof}
On the ball of radius \(\ct_1L_g\varepsilon\) the map
\(z\mapsto(I-\Pi)^{-1}(\mathfrak e+\mathcal N(z))\)
has Lipschitz constant at most \(\ct\ct_1L_g^2\varepsilon
\le\ct\ct_1T^{1/4-2/4000}\), by Lemmas~\ref{update:inverse}
and~\ref{update:rem} and the modified Ward estimate.
The image of zero has norm at most \(\ct L_g\varepsilon\),
so the same iteration works for \(\ct_1\ge2\ct\).
\end{proof}

\subsection{Endpoint factors and the change of a row}

For any exact reset with \(x\) as above, set
\begin{align}
 \widehat L&=L(I-\diag(p')L)^{-1},\qquad \mathsf X^\alpha=T^{-1}\widehat L,
                         \nonumber\\
 \upsilon_i&=\frac{\sqrt{1+(2\mu'_i-2t'_i p'_i)x_i-t'_i A'_i x_i^2}}
                  {1-t'_i p'_i x_i},\qquad V^\alpha=\diag(\upsilon_i).
                  \label{update:end}
\end{align}
The square root is the branch near one. Its choice is consistent
with \eqref{algebra:coords} by continuity in \(x\). For a single
observation on the common old state the resulting \(W^\alpha\) satisfies
\begin{align}
  W^\alpha&=\off\big[V^\alpha(H^\alpha+R^\alpha)V^\alpha\big],\nonumber\\
  T R^\alpha&=(T H^\alpha)\mathsf X^\alpha(I-T H^\alpha \mathsf X^\alpha)^{-1}(T H^\alpha),\label{update:R}\\
  W^\alpha_{ij}&=\upsilon_i \upsilon_j(W_{ij}+\xi^\alpha_{ij}),\qquad
  \xi^\alpha_{ij}=-\Delta W_{i\alpha}W_{\alpha j}+R^\alpha_{ij}\quad(i\ne j).
                  \label{update:xi}
\end{align}
Here \(R^\alpha\) includes its diagonal and we put \(\xi^\alpha_{ii}=0\). In fact \(H^\alpha=-\mathcal R_\kappa(\mu')\)
and \(\widehat L\) is the factor \(X_x\) in \eqref{algebra:rreset}.
The term \(xU^{-1}\) there is diagonal, and
\[
 H^\alpha(I-\widehat L H^\alpha)^{-1}
   =H^\alpha+H^\alpha\widehat L(I-H^\alpha\widehat L)^{-1}H^\alpha .
\]
This gives \eqref{update:R} and \eqref{update:xi}, since \(V^\alpha\)
is the endpoint factor \(D_x U^{-1}\). All inverses are uniformly
bounded by \(T\|H^\alpha\|+T\|\diag p'\|\le\ct\) and smallness of
\(\|x\|_\infty\).

For a scalar \(d^\alpha_i\) equal to \((\mathsf X^\alpha)_{ii}\), \(\log \upsilon_i\), \(\upsilon_i-1\),
\(\upsilon_i^2-1\) or \(|\upsilon_i|^2-1\), we have
\begin{align}
 |d_i^\alpha|&\le \ct|\Delta| E_{i\alpha},\qquad
 |d_\alpha^\alpha|\le \ct|\Delta| L_g T^{1/2},\nonumber\\
 \sup_i\Sigma |d_i^\alpha|^2&\le \ct T^{1/2}L_g^2,\qquad
 \sup_i\sum_\alpha|\E_\alpha d_i^\alpha|\le \ct T^{1/4}L_g^2 .
                         \label{update:umom}
\end{align}
Indeed \(\log \upsilon_i=\mu_i' x_i+O(|x_i|^2)\) for the branch satisfying \(\log 1=0\),
and \((\mathsf X^\alpha)_{ii}=(t_i'/T)(x_i+O(|x_i|^2))\).
The linear coefficient is common to the trials with \(\alpha\ne i\).
For \(\alpha=i\) the entire contribution to the mean is at most
\(\ct L_g T^{1/2}\E_i|\Delta|\) by \eqref{update:profile}.
Taking linear combinations with the conjugate for the modulus
square and using \eqref{update:envelope} and \eqref{update:xmean}
for the quadratic and linear terms proves \eqref{update:umom}.

\begin{lemma}[Common row bounds]\label{update:row}
For all centers and outcomes put
\[
     F_i^\alpha=\sum_k T(s_{ik}+s_{i\alpha}s_{k\alpha})E_{k\alpha}^2 .
\]
Then, uniformly for \(|\ell_\alpha|\le1\),
\begin{align}
 \sup_j|R^\alpha_{ij}|^2+T\|R^\alpha_{i,:}\|^2
      &\le \ct|\Delta|^2 F_i^\alpha,\notag\\
 \sup_{i,\alpha}F_i^\alpha\le \ct T^{1/2},\qquad &
 \sup_i\sum_\alpha T F_i^\alpha\le \ct T^{1/2}L_g^2 ,
                              \label{update:row2}\\
 \sup_{i,j}\sum_\alpha|\E_\alpha R^\alpha_{ij}|
 +\sup_i\left\|\sqrt T\sum_\alpha\ell_\alpha\E_\alpha R^\alpha_{i,:}\right\|
      &\le \ct T^{1/4}L_g^2 .\label{update:row1}
\end{align}
In particular \(\sup_i\Sigma(\sup_j|R^\alpha_{ij}|^2+
T\|R^\alpha_{i,:}\|^2)\le \ct T^{1/2}L_g^2\).
\end{lemma}

\begin{proof}
The \(i\)th row of \(T H^\alpha \mathsf X^\alpha\) has squared norm bounded by
\(\ct T|\Delta|^2 F_i^\alpha\) by \eqref{update:rank} and
\eqref{update:umom}. The rightmost \(T H^\alpha\) in \eqref{update:R}
has norm at most \(\ct\) and column norms at most \(\ct\sqrt T\).
This proves the first estimate. The uniform bound on \(F_i^\alpha\)
uses the envelope column bound and bounded entries of \(S\).
For its sum over centers, use the envelope row bound on the part
with \(s_{ik}\) and the column bound followed by \(T\sum_\alpha s_{i\alpha}\le \ct\)
on the other part.

To prove \eqref{update:row1} take
\(\mathsf U=TW,\ \mathsf U_\alpha=T H^\alpha,\ r=\sqrt T W_{i,:}\) and
\(r_\alpha=\sqrt T H^\alpha_{i,:}\).
We test against a single coordinate or a unit vector \(f\),
using respectively
\[
 (\mathbf b,\mathbf b_\alpha)=
   (\sqrt T W_{\cdot j},\sqrt T H^\alpha_{\cdot j})
       \quad\text{or}\quad
   (\mathsf U f,\mathsf U_\alpha f).
\]
The quantities \(R^\alpha_{ij}\) and \(\sqrt T R^\alpha_{i,:} f\) both have
the form \(r_\alpha \mathsf X^\alpha(I-\mathsf U_\alpha \mathsf X^\alpha)^{-1}\mathbf b_\alpha\). All four vectors
have bounded norm. We claim
\begin{align}
 \Sigma(\|r_\alpha-r\|^2+\|\mathbf b_\alpha-\mathbf b\|^2)&\le \ct,\nonumber\\
 \Sigma(\|r_\alpha \mathsf X^\alpha\|^2+\|\mathsf X^\alpha \mathbf b_\alpha\|^2)&\le \ct T^{1/2}L_g^2 .
                             \label{update:aux}
\end{align}
By \eqref{update:rank}, the differences are multiples of
\(\sqrt T {\mathbf v}_\alpha\) or its transpose, with coefficients of modulus
\(|\Delta|\) times one of
\[
       |W_{i\alpha}|,\quad |W_{j\alpha}|,\quad
       \sqrt T\,|{\mathbf v}_\alpha^{\trp}f|.
\]
The sum with weight \(T\) of their squares before multiplication
by \(|\Delta|\) is bounded by \eqref{update:ward} and
\(\|TW f\|^2\le\ct\). As \(\E_\alpha|\Delta|^2\le\ct T\), the first
line follows. For the second line the fixed vectors \(r,\mathbf b\)
use \eqref{update:umom}. On the differences, multiplication by
\(\mathsf X^\alpha\) supplies the estimate
\[
 \|\mathsf X^\alpha\sqrt T {\mathbf v}_\alpha\|^2
    \le\ct T\sum_i E_{i\alpha}^2 s_{i\alpha}\le\ct T^{1/2}
\]
from \eqref{update:envelope}.

Expand the inverse once. The resulting term with two \(\mathsf X^\alpha\) factors
is bounded by \(\ct\|r_\alpha \mathsf X^\alpha\|\|\mathsf X^\alpha \mathbf b_\alpha\|\) and hence costs
\(\ct T^{1/2}L_g^2\) in summed expectation. In the linear term,
replace \(r_\alpha\) by \(r\) and then \(\mathbf b_\alpha\) by \(\mathbf b\), at total cost
\(\ct T^{1/4}L_g\) by \eqref{update:aux} and Cauchy--Schwarz.
Finally \(\|\sum_\alpha\ell_\alpha\E_\alpha \mathsf X^\alpha\|\le \ct T^{1/4}L_g^2\) by
\eqref{update:umom}. Choosing phases of \(\ell_\alpha\) separately
for a fixed pair and taking a supremum over \(f\) for the row gives
\eqref{update:row1}.
\end{proof}

We need two more estimates when a set of active coordinates has
been designated for removal. In what follows \(P_D\) denotes
coordinate projection onto a set \(D\). For a family \((S_\alpha)_\alpha\)
its incoming multiplicity means \(\sup_i\#\{\alpha:i\in S_\alpha\}\).
\begin{proposition}[Bounds for subsequent groups]\label{update:groups}
Select either outcome separately for each center, allowing every
center to use the hit branch. Write \(\delta_\alpha W=W^\alpha-W\) and denote
the sum \(\sum_\alpha T f_\alpha\) by \(\Sigma_T f_\alpha\).
For arbitrary \(S_\alpha\subset J\) of cardinality and incoming multiplicity
at most \(m_1\ge1\), one has
\begin{align}
 \sup_i\Sigma_T T\|(\delta_\alpha W)_{i,:}\|^2&\le \ct,\qquad
             \Sigma_T\|T \delta_\alpha W f\|^2\le \ct\|f\|^2,\nonumber\\
 \sup_i\Sigma_T T\|P_{S_\alpha}W^\alpha e_i\|^2&\le \ct Tm_1,\qquad
      \Sigma_T\|P_{S_\alpha} T W^\alpha f\|^2\le \ct Tm_1\|f\|^2 .
                 \label{update:groupbounds}
\end{align}
Also \(\max |W^\alpha_{ij}|+T\|W^\alpha\|+
\sup_i\sqrt T\|W^\alpha_{i,:}\|\le \ct\).
\end{proposition}

\begin{proof}
The last bound follows directly from \eqref{update:rank},
\eqref{update:R} and \eqref{update:row2}, using compactness and
coherence for the operator bound. For the first row estimate the
rank term costs \(T\|(H^\alpha-W)_{i,:}\|^2\le \ct s_{i\alpha}\).
The contribution of the right endpoint to the squared row
norm with factor \(T\) is bounded by
\[
 T\sum_j|H^\alpha_{ij}|^2|\upsilon_j-1|^2
 \le\ct T\sum_j(s_{ij}+s_{i\alpha}s_{j\alpha})E_{j\alpha}^2
 =\ct F_i^\alpha .
\]
The left endpoint costs \(O(E_{i\alpha}^2)\) since
\(T\|H^\alpha_{i,:}\|^2\le\ct\). By \eqref{update:row2}
the remainder costs \(O(F_i^\alpha)\), while the removed
diagonal of \(H^\alpha\) costs \(O(Ts_{i\alpha}^2)\).
This gives the first row estimate by \eqref{update:envelope}.
For the restricted estimate use symmetry and the individual
bound \(|W^\alpha_{ij}|^2\le\ct(s_{ij}+s_{i\alpha}s_{j\alpha}+F_i^\alpha)\).
Counting the first term by incoming multiplicity and the
others by \(|S_\alpha|\le m_1\) gives
\[
 \Sigma_T T\|P_{S_\alpha}W^\alpha e_i\|^2
 \le\ct Tm_1\left(T\sum_j s_{ij}
             +T\sum_\alpha(s_{i\alpha}+F_i^\alpha)\right)
 \le\ct Tm_1 .
\]

For the vector bounds take a unit vector \(f\).
With \(\mathsf U,\mathsf U_\alpha\) as in the proof of Lemma~\ref{update:row}, the
rank term satisfies
\[
 \Sigma_T\|(\mathsf U_\alpha-\mathsf U)f\|^2
 \le 4T^3\sum_\alpha \|{\mathbf v}_\alpha\|^2 |{\mathbf v}_\alpha^{\trp}f|^2
 \le \ct\|TW f\|^2\le\ct .
\]
For any diagonal \(D^\alpha\) with entries bounded by \(\ct E_{i\alpha}\),
\[
 \Sigma_T\big(\|D^\alpha f\|^2+\|D^\alpha \mathsf U_\alpha f\|^2\big)
                              \le \ct T^{1/2}L_g^2 .
\]
Indeed the fixed vectors \(f,\mathsf U f\) use
\eqref{update:envelope}. On the rank term,
\[
 \Sigma_T\|D^\alpha(\mathsf U_\alpha-\mathsf U)f\|^2
 \le4\sup_\alpha\|D^\alpha\sqrt T {\mathbf v}_\alpha\|^2
          \|TW f\|^2\le\ct T^{1/2}.
\]
Moreover
\[
    \|TR^\alpha f\|+T^{-1/2}\|TR^\alpha f\|_\infty\le \ct\|\mathsf X^\alpha \mathsf U_\alpha f\|.
\]
Indeed move \(\mathsf X^\alpha\) through the inverse in \eqref{update:R},
leaving \(\mathsf U_\alpha\) on the left with row norms \(O(\sqrt T)\).
Before removing the diagonal, the difference from \(\mathsf U_\alpha\) is
\[
 V^\alpha(\mathsf U_\alpha+TR^\alpha)(V^\alpha-I) +(V^\alpha-I)\mathsf U_\alpha+V^\alpha TR^\alpha .
\]
The sum of the squared norms of these three terms on \(f\)
is bounded after summation with weight \(T\) by
\[
 \ct\Sigma_T\big(\|(V^\alpha-I)f\|^2+
       \|(V^\alpha-I)\mathsf U_\alpha f\|^2+
       \|\mathsf X^\alpha\mathsf U_\alpha f\|^2\big)
 \le \ct T^{1/2}L_g^2.
\]
By \eqref{update:row2} and \eqref{update:assume} the removed
diagonal contributes at most
\[
 \ct T^2\sup_i\sum_\alpha T(s_{i\alpha}^2+F_i^\alpha)
 \le \ct T^{5/2}L_g^2\le \ct T^2 .
\]
This proves the first vector bound.

For the restricted bound keep \(V^\alpha \mathsf U_\alpha\) intact. Its common input
part \(V^\alpha \mathsf U f\) costs \(\ct Tm_1\) by multiplicity, and its rank part
costs at most
\(\ct T m_1\sum_\alpha T^2|{\mathbf v}_\alpha^{\trp}f|^2\le \ct Tm_1\) by bounded
entries of \({\mathbf v}_\alpha\). For the first and last terms of the difference
above each coordinate is bounded respectively by
\(\ct\sqrt T\|(V^\alpha-I) f\|\) and \(\ct\sqrt T\|\mathsf X^\alpha \mathsf U_\alpha f\|\).
Keeping at most \(m_1\) coordinates and including the diagonal
yields
\[
 \Sigma_T\|P_{S_\alpha}TW^\alpha f\|^2
 \le\ct\big(Tm_1+Tm_1 T^{1/2}L_g^2+T^2\big)\le\ct' Tm_1,
\]
as in \eqref{update:groupbounds}.
\end{proof}

\subsection{The drift of the two kernels}

For \(F=P\) or \(F=\mathcal P\), denote by \(F'\) its value at
the changed report and by \(F^\alpha\) its value after the coherent
correction. With the transformation in \eqref{algebra:gamma}, let
\[
 Q_\alpha=I-\vartheta e_\alpha e_\alpha^{\trp},\qquad
 \mathcal X_\alpha(F)=F^\alpha-\Gamma_{Q_\alpha}(F).
\]
The inverse in \(\Gamma_{Q_\alpha}\) exists since
\(\|I-Q_\alpha\|=1-q\) and \(\|F\|\le1\). We retain the diagonal of
\(\Gamma_{Q_\alpha}(F)\).

\begin{theorem}[Kernel moments]\label{update:noise}
Under \eqref{update:assume} and \eqref{update:clock},
\begin{align}
 \|\mathcal X_\alpha(F)\|&\le \ct T^{1/4}L_g,\nonumber\\
 \left\|\sum_\alpha\ell_\alpha\E_\alpha \mathcal X_\alpha(F)\right\|
        &\le \ct T^{1/4}L_g^2,\qquad
 \Sigma\|\mathcal X_\alpha(F) f\|^2\le \ct T^{1/4}\|f\|^2 . \label{update:kernel}
\end{align}
The same estimates hold for adjoints and real parts.
The temporary kernels satisfy \(\|F^\alpha-F\|\le \ct T^{1/4} L_g\),
so the phase gap is at least \(g/2\).
\end{theorem}

\begin{proof}
Let \(p^\alpha=Fe_\alpha\), \(B_\alpha^0=\Gamma_{Q_\alpha}(F)-F\), and
\(N_\alpha=F'-F-B_\alpha^0\). Since \(F_{\alpha \alpha}=0\), the series terminates after
one intermediate visit. Hence
\begin{equation}\label{update:B0}
 B_\alpha^0=(\sqrt q-1)(e_\alpha(p^\alpha)^{\trp}+p^\alpha e_\alpha^{\trp})
                            +\vartheta p^\alpha(p^\alpha)^{\trp}.
\end{equation}
Thus \(\|B_\alpha^0\|\le \ct T^{3/4}\) and
\(\sum_\alpha\|B_\alpha^0 f\|^2\le \ct\) for a unit \(f\), by
\(\|p^\alpha\|\le \ct T^{3/4}\) from \eqref{update:assume} and
\(\sum_\alpha|(p^\alpha)^{\trp}f|^2\le1\).

For \(F=\mathcal P\) let \(\mathsf W_{ij}=\sqrt{t_it_j}W_{ij}\),
\(\mathbf y^\alpha_i=\sqrt{t_i}W_{i\alpha}^2\), \(\mathsf C_\alpha=\diag({\mathbf v}_\alpha) \mathsf W\diag({\mathbf v}_\alpha)\).
For \(F=P\) use the same \(\mathsf W\) and put
\(\mathbf y^\alpha_i=\sqrt{t_i}s_{i\alpha}\),
\(\mathsf C_\alpha=\Re(\diag({\mathbf v}_\alpha)\overline{\mathsf W}\diag({\mathbf v}_\alpha))\).
In both cases \(p^\alpha=\sqrt T \mathbf y^\alpha\). The time change accounts
exactly for the first term of \eqref{update:B0}. The cross term
from \eqref{update:rank} is \(-2\Delta \mathsf C_\alpha\), and the quadratic term
is \(\Delta^2\off(\mathbf y^\alpha(\mathbf y^\alpha)^{\trp})\). Hence \eqref{update:mom} gives
\begin{equation}\label{update:N}
 N_\alpha=-2\Delta \mathsf C_\alpha
      -2\mu_\alpha\Delta\,\off(\mathbf y^\alpha(\mathbf y^\alpha)^{\trp})
      -\vartheta\diag\big(p^\alpha(p^\alpha)^{\trp}\big).
\end{equation}
The last \(\diag\) keeps the diagonal as a matrix. The terms
incident with \(\alpha\) vanish since \({\mathbf v}_\alpha(\alpha)=0\). By
\eqref{update:prime} and \eqref{update:B0},
\(\|N_\alpha\|\le \ct T^{1/4}\).

To sum the fluctuations, note that
\(\|\mathsf W\|\le \ct\) and \(\|\mathsf W f\|_\infty\le \ct\sqrt T\) for unit \(f\),
also for \(\overline{\mathsf W}\). Hence
\[
  \|\diag({\mathbf v}_\alpha)\mathsf W f\|^2
  \le\left(\sum_i s_{i\alpha}^2\right)^{1/2}
             \left(\sum_i|(\mathsf W f)_i|^4\right)^{1/2}
  \le \ct T^{1/4}.
\]
Together with \(\sum_\alpha T\|\diag({\mathbf v}_\alpha) f\|^2\le \ct\), this proves
\(\sum_\alpha T\|\mathsf C_\alpha f\|^2\le \ct T^{1/4}\). Also
\(\|\mathbf y^\alpha\|^2\le \ct T^{1/2}\) and
\(\sum_\alpha T|(\mathbf y^\alpha)^{\trp} f|^2\le1\).
For any family of matrices \(L_\alpha\), its diagonal part satisfies
\[
 \Sigma\|\diag(L_\alpha) f\|^2
 \le \sum_i |f_i|^2\,\Sigma\|L_\alpha e_i\|^2 .
\]
For the last term of \eqref{update:N} the sum of the absolute
diagonal entries at each site \(i\) is at most
\(\sum_\alpha |F_{i\alpha}|^2\le\ct T^{3/2}\).
Consequently the squared norms on a unit vector, summed in
expectation, cost at most
\(\ct(T^{1/4}+T^{1/2}+T^3)\) for the three terms. We obtain
\begin{equation}\label{update:Nmom}
 \Sigma\|N_\alpha f\|^2\le \ct T^{1/4},\qquad
       \left\|\sum_\alpha\ell_\alpha\E_\alpha N_\alpha\right\|\le \ct T^{1/2}.
\end{equation}
Indeed for the mean, pairing \(\mathsf C_\alpha\) against unit vectors
\(f_1,f_2\) costs at most
\[
 \ct\sup_\alpha|\E_\alpha\Delta|
       \prod_{j=1}^2\Big(\sum_\alpha\|\diag({\mathbf v}_\alpha)f_j\|^2\Big)^{1/2}
 \le\ct T^{3/2}T^{-1}.
\]
Complex conjugation of either coefficient makes no difference to
this bound. For \(\mathbf y^\alpha(\mathbf y^\alpha)^{\trp}\) the corresponding factors are
bounded by \(T^{-1/2}\) since \(\|F\|\le1\). Removing a diagonal
costs at most a factor of two in operator norm, which proves
\eqref{update:Nmom}.

Let \(D_\alpha\) be diagonal with entries \(\upsilon_i^2-1\) for
\(\mathcal P\) or \(|\upsilon_i|^2-1\) for \(P\). Before applying the endpoint
multipliers write the reset contribution \(J_\alpha\) with zero diagonal
and, off the diagonal, with entries
\[
 (J_\alpha)_{ij}=\sqrt{t_i't_j'}
 \begin{cases}
        2W'_{ij}R^\alpha_{ij}+(R^\alpha_{ij})^2,&F=\mathcal P,\\
        2\Re(\overline{W'_{ij}}R^\alpha_{ij})+|R^\alpha_{ij}|^2,&F=P .
 \end{cases}
\]
Then
\begin{equation}\label{update:factor}
 F^\alpha=(I+D_\alpha)(F+B_\alpha^0+N_\alpha+J_\alpha)(I+D_\alpha).
\end{equation}
We claim
\begin{equation}\label{update:Jbounds}
 \|J_\alpha\|\le \ct T^{1/4},\quad
 \Sigma\|J_\alpha f\|^2\le \ct T^{1/2}L_g^2,\quad
 \left\|\sum_\alpha\ell_\alpha\E_\alpha J_\alpha\right\|\le \ct T^{1/4}L_g^2 .
\end{equation}
The first two estimates in \eqref{update:Jbounds} follow
from Cauchy--Schwarz and \eqref{update:row2}. Indeed,
\begin{align*}
 \sum_j|(J_\alpha)_{ij}|
 &\le\ct\left(T\sum_j(|W'_{ij}|^2+|R^\alpha_{ij}|^2)\right)^{1/2}
              \left(T\sum_j|R^\alpha_{ij}|^2\right)^{1/2}
 \le\ct T^{1/4},\\
 \Sigma\|J_\alpha f\|^2
 &\le\ct\sum_j |f_j|^2\,\Sigma T\sum_i|R^\alpha_{ij}|^2
 \le\ct T^{1/2}L_g^2 ,
\end{align*}
using symmetry for the column bounds. In the signed mean the
purely quadratic part has absolute row sums at most
\(\ct T^{1/2}L_g^2\). For the cross term use
\[
 \sup_i\Sigma\sum_j T^{-1}
        |\sqrt{t'_it'_j}W'_{ij}-\sqrt{t_i t_j}W_{ij}|^2\le \ct .
\]
Here \(\alpha=i\) contributes at most \(\ct T\sum_j s_{ij}\),
and the same bound covers \(\alpha=j\) after summation over \(j\).
For the rank term \eqref{update:mom} gives
\(\ct\sum_\alpha T s_{i\alpha}\sum_j T s_{j\alpha}\le\ct\).
Cauchy--Schwarz over both centers and columns now bounds
the error in replacing the coefficient by \(\sqrt{t_i t_j}W_{ij}\)
in absolute row norm by
\[
 \ct\left(\Sigma T\sum_j|R^\alpha_{ij}|^2\right)^{1/2}
   \le\ct T^{1/4} L_g.
\]
For this common coefficient the remaining bound is
\[
 \sum_j T|W_{ij}|\,\Big|\sum_\alpha\ell_\alpha\E_\alpha R^\alpha_{ij}\Big|
 \le \Big(T\sum_j s_{ij}\Big)^{1/2}
     \Big\|\sqrt T\sum_\alpha\ell_\alpha\E_\alpha R^\alpha_{i,:}\Big\|
 \le\ct T^{1/4}L_g^2 ,
\]
by \eqref{update:row1}. Column estimates follow by symmetry.
For \(F=P\) expand the real part into two terms and conjugate
the coefficients \(\ell_\alpha\) in one of the estimates.

It remains to verify the effects of the two endpoint factors of
\eqref{update:factor}. We have
\begin{align*}
 \|D_\alpha\|&\le \ct,\qquad
 \Sigma\|D_\alpha f\|^2\le \ct T^{1/2}L_g^2,\qquad
 \left\|\sum_\alpha\ell_\alpha\E_\alpha D_\alpha\right\|\le \ct T^{1/4}L_g^2,\\
 \|D_\alpha F\|_{\HS}^2
 &\le \ct T^{3/2}\sum_i E_{i\alpha}^2\le \ct T .
\end{align*}
These follow from \eqref{update:umom} and the column envelope.
In particular the norm of the change due to the endpoints on
\(F\) alone is at most \((2+\|D_\alpha\|)\|D_\alpha F\|_{\HS}\le\ct T^{1/2}\).
Subtract \(F+B_\alpha^0\) in \eqref{update:factor} and use
the individual norm estimates following \eqref{update:B0}
and \eqref{update:N}, together with \eqref{update:Jbounds}.
This gives
\[
 \|\mathcal X_\alpha(F)\|\le\ct T^{1/2}+\|B_\alpha^0\|
   +(1+\|D_\alpha\|)^2
       \big(\|B_\alpha^0\|+\|N_\alpha\|+\|J_\alpha\|\big)
 \le\ct T^{1/4}.
\]

In the signed mean, \(D_\alpha F,F D_\alpha\) use the mean of
\(D_\alpha\). For \(L_\alpha=B_\alpha^0,N_\alpha,J_\alpha\)
and unit vectors \(f_1,f_2\),
\[
 \Sigma|\langle f_1,D_\alpha L_\alpha f_2\rangle|
 \le(\Sigma\|D_\alpha^* f_1\|^2)^{1/2}
          (\Sigma\|L_\alpha f_2\|^2)^{1/2}
 \le\ct T^{1/4}L_g .
\]
Transposition covers the reverse order. Two endpoint factors
with a uniformly bounded matrix between them cost
\(O(T^{1/2}L_g^2)\) by the same inequality.
This proves the mean bound.

In the second moment a rightmost \(D_\alpha\) contributes at
most \(\ct T^{1/2}L_g^2\) by its summed squares, as does
\(D_\alpha F\) by applying that estimate to \(Ff\).
The terms \(D_\alpha N_\alpha,D_\alpha J_\alpha\) use
\(\sup_\alpha\|D_\alpha\|\le\ct\) and the respective second
moments in \eqref{update:Nmom} and \eqref{update:Jbounds}.
The one term requiring the center estimate is \(D_\alpha B_\alpha^0\).
By \eqref{update:B0} it is controlled on \(f\) by
\[
 \ct L_g T^{1/2}|(p^\alpha)^{\trp}f|
       +\ct T^{3/4}\big(|f_\alpha|+|(p^\alpha)^{\trp}f|\big)
\]
since \(|(D_\alpha)_{\alpha \alpha}|\le \ct L_g T^{1/2}\).
This has summed square cost \(O(T L_g^2)\).
All terms now give \eqref{update:kernel}. Transposition symmetry
gives the adjoint estimates by conjugating \(f\) and the coefficients.
The gap follows from the jump bound and \eqref{update:B0}.
\end{proof}

In this comparison the deterministic part satisfies
\(\Re\Gamma_{Q_\alpha}(F)\preceq h_0I\) if
\(\Re F\preceq h_0I\) and \(0\le h_0\le1\), by
Lemma~\ref{algebra:composition} with the weight from
\eqref{algebra:masses}.

\subsection{Combining the observations of a batch}

\begin{theorem}[Simultaneous temporary update]\label{update:batch}
Under the hypotheses of Section~\ref{update:state}, take
a set \(\mathcal A\) of eligible active centers at pairwise
\(d_\infty\)-distances at least \(96 L_{\mathrm{batch}}\). For every set of
answers there is a simultaneous temporary state coherent on the
whole old \(J\). Its reports agree with the answers at the centers
and are unchanged elsewhere. Its cavities lie in the enlarged compact
set, its phase gap is at least \(g/2\) and
\[
 \|W^{\mathrm{tmp}}\|_{\max}+T\|W^{\mathrm{tmp}}\|
                +\sup_i\sqrt T\|W^{\mathrm{tmp}}_{i,:}\|\le \ct .
\]
Set \(\varepsilon_*=\exp(-T^{-2})\) in \eqref{update:radii}
and \(\varepsilon_*=\exp(-T^{-3/2})\) for the short versions.
The following comparisons hold, with the same conclusions if \(\gamma\)
in the error norms is multiplied by any fixed positive constant.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On \(Q_{D_{\mathrm{sep}}}(\alpha)\) for \(\alpha\in\mathcal A\)
the simultaneous state agrees with the corresponding single-center
state up to \(\varepsilon_*\) in each cavity and in the weighted
absolute row sums of differences of \(W\). Two batches agreeing
on all centers and answers within distance \(2D_{\mathrm{sep}}\) of a region
have this agreement throughout the region.
\item Use the diagonal projection
\(\mathsf P_\alpha=P_{Q_{D_{\mathrm{sep}}}(\alpha)\cap J}\)
and let \(Q=I-\vartheta P_{\mathcal A}\). For \(F=P,\mathcal P\)
the trials
\(\mathcal X_{0,\alpha}=\mathsf P_\alpha\mathcal X_\alpha(F)\mathsf P_\alpha\)
satisfy \eqref{update:kernel} with an additive \(\varepsilon_*\)
in the mean and second-moment coefficients under \eqref{update:clock}.
These moment estimates hold even when summed over the full list of
eligible centers. For the separated set \(\mathcal A\),
\begin{equation}\label{update:fit}
 \left|F^{\mathrm{tmp}}-\Gamma_Q(F)
                   -\sum_{\alpha\in\mathcal A}\mathcal X_{0,\alpha}\right|_{\gamma}
                                \le\varepsilon_* .
\end{equation}
The same holds on taking Hermitian real parts, with real symmetric
trial errors. All statements allow subsets of the candidate list.
\end{enumerate}
\end{theorem}

\begin{proof}
Within this proof abbreviate \(d_\infty(i,j)\) to \(d(i,j)\).
Every error of the form \(T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}}\), for fixed
\(c,\ct>0\), is at most \(\varepsilon_*^2\). Indeed the exponent
\(\gamma D_{\mathrm{sep}}\) is at least \(T^{-d^2}\) in \eqref{update:radii}
and \(T^{-3}\) in the two shorter versions, while
\(\ct M\log(1/T)=o_d(T^{-1})\) uniformly. We also have
\begin{equation}\label{update:sumexp}
 \sup_i\sum_z e^{-\gamma d(i,z)}
                 \le(\ct d/\gamma)^{d+1}\le T^{-\ct M}.
\end{equation}
This follows by summing the bound \((2j+1)^d\) on the size of each
integer shell against the exponential. Thus all constants \(\ct\) in
such polynomial factors may increase a fixed number of times.

Use the superscript \(\alpha\) on all quantities for the exact
single-center solution. The differences from the original
\(\kappa,\mu,t,y\) and endpoint factors \(\sqrt{bA_i}\)
are pointwise bounded by
\(T^{-\ct M}e^{-c_1\gamma d(i,\alpha)}\) with any fixed \(c_1>0\).
Indeed use \eqref{update:profile}, the spatial bounds on \(W_{i\alpha}\),
\eqref{update:x}, and the explicit fractions in
\eqref{algebra:coords}. In particular
\(1-\mu_i\ge t_i/2\ge qT/2\) at both reports. By
\eqref{algebra:compact}, \(|k_i|\gtrsim1+bT\), so on \(J\)
\[
 \begin{aligned}
  |p_i|+|\sqrt{bA_i}|+|y_i|&\le\ct b/|k_i|\le\ct/T,\\
  \partial_{\kappa_i}\sqrt{bA_i}
    &=\sqrt{bA_i}\left(\frac{\kappa_i+b}{R_i}-\frac1{k_i}\right),
   &\partial_{\kappa_i}y_i&=\frac{b^2t_i}{k_i^2}.
 \end{aligned}
\]
Both derivatives are bounded by \(\ct/T\) since \(|R_i|\asymp b\)
and \(t_i\le T\). Outside \(J\) the potential is unchanged. The inverse identity
\(G^\alpha-G=-G^\alpha(y^\alpha-y)G\) therefore proves
\begin{equation}\label{update:twoends}
 |(B^\alpha-B)_{ij}|+|(F^\alpha-F)_{ij}|
       \le T^{-\ct M}e^{-c_2\gamma(d(i,\alpha)+d(j,\alpha))}
\end{equation}
for any fixed \(c_2>0\), choosing \(c_1\) and the physical weights
sufficiently large. In the inverse term use
\(d(i,\alpha)+d(j,\alpha)\le d(i,k)+d(j,k)+2d(k,\alpha)\) at the changed diagonal
\(k\) and the absolute sums of the two weighted inverses. In the
endpoint term use \(d(j,\alpha)\le d(j,i)+d(i,\alpha)\), or interchange the
indices. Squaring the entries for \(F\) only costs a bounded number of
factors of \(T^{-\ct M}\). Equation \eqref{update:B0} also has the
two-end estimate, by the old physical tails. In particular it holds
for \(\mathcal X_\alpha(F)\).

For a matrix \(L_\alpha\) satisfying \eqref{update:twoends} let
\(L_\alpha^{\mathrm{out}}=L_\alpha-\mathsf P_\alpha L_\alpha \mathsf P_\alpha\). On the discarded pairs
\(d(i,\alpha)+d(j,\alpha)\ge D_{\mathrm{sep}}\), so with \(c_2\) large we get
\begin{align*}
 \sup_i\sum_j e^{\gamma d(i,j)}\sum_\alpha |(L_\alpha^{\mathrm{out}})_{ij}|
 &\le T^{-\ct M} e^{-c\gamma D_{\mathrm{sep}}}
       \sup_i\sum_\alpha e^{-\gamma d(i,\alpha)}\sum_j e^{-\gamma d(j,\alpha)}
 \le T^{-\ct' M}e^{-c\gamma D_{\mathrm{sep}}}.
\end{align*}
This holds also for columns and after maximizing over both answers.
For \(L_\alpha=\mathcal X_\alpha(F)\) it preserves the signed mean estimate
even over \emph{all} centers. For the second moment use
\[
  \Big(\sum_\alpha\E_\alpha|(L_\alpha^{\mathrm{out}}f)_i|^2\Big)^{1/2}
   \le\sum_j\Big(\sum_\alpha\max_\Delta|(L_\alpha^{\mathrm{out}})_{ij}|\Big)|f_j|.
\]
The Schur test bounds the Euclidean norm of the right side by
\(\varepsilon_*^2\|f\|\), uniformly in volume. Adding this to
the square root of the bound in \eqref{update:kernel} and squaring
increases its coefficient by at most \(\varepsilon_*\).

For all new reports together, take the exact single-center
cavities on \(Q_{D_{\mathrm{sep}}/4}(\alpha)\) at each selected center and
the old cavities elsewhere. The exterior and its admission
conditions are unchanged, so Theorem~\ref{admit:physical} gives
the inverse of this trial state. Denote its variables by a tilde.
At a site \(k\) the potential differs from the old one by at most
\[
 T^{-\ct M}\sum_{\alpha\in\mathcal A}e^{-c_1\gamma d(k,\alpha)}.
\]
In comparison with the solution at a selected \(\alpha\), the
corresponding bound is
\[
 T^{-\ct M}\left(\ind_{\{d(k,\alpha)>D_{\mathrm{sep}}/4\}}e^{-c_1\gamma d(k,\alpha)}
                   +\sum_{\alpha'\in\mathcal A\setminus\{\alpha\}}
                                  e^{-c_1\gamma d(k,\alpha')}\right).
\]
The same statements hold for endpoint factors and for changes
of the cavities and reports on \(J\). The inverse identity used in
\eqref{update:twoends} transfers either bound to the weighted
absolute row difference at \(i\). For example the inverse term
from a center \(\alpha'\), after summation in \(j\), is bounded by
\[
  T^{-\ct M}\sum_k e^{\gamma d(i,k)}|\widetilde G_{ik}|
          e^{-c_1\gamma d(k,\alpha')}
      \sup_k\sum_j e^{\gamma d(k,j)} |G^{\alpha}_{kj}|
  \le T^{-\ct' M} e^{-c_2\gamma d(i,\alpha')} .
\]
Here \(c_1>c_2\) and the sums for the first inverse are taken with
multiplier \(1+c_2\). In the term with the indicator we can also
extract \(e^{-c_2\gamma D_{\mathrm{sep}}/4}\) by increasing \(c_1\). For a change
of the second endpoint factor use \(d(i,\alpha')\le d(i,j)+d(j,\alpha')\).
For \(d(i,\alpha)\le D_{\mathrm{sep}}\) the other centers are at distance at
least \(95D_{\mathrm{sep}}\) from \(i\). Consequently \eqref{update:sumexp}
gives
\[
 \sum_{\alpha'\in\mathcal A\setminus\{\alpha\}}
       e^{-c_2\gamma d(i,\alpha')}
 \le e^{-95c_2\gamma D_{\mathrm{sep}}/2}
       \sum_z e^{-(c_2/2)\gamma d(i,z)}
 \le T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}}.
\]
The entire row comparison with the solution for \(\alpha\) has
this order. Outside the cubes \(Q_{D_{\mathrm{sep}}}(\alpha)\), comparison
with the old state uses the same sum over all centers with
\(D_{\mathrm{sep}}\) in place of \(95D_{\mathrm{sep}}\).

In particular the maximum diagonal defect is bounded by
\(T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}}\). For either kernel,
\[
 \left|\widetilde F-F-
        \sum_{\alpha\in\mathcal A}\mathsf P_\alpha(F^\alpha-F)\mathsf P_\alpha\right|_\gamma
 \le T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}}.
\]
Here \eqref{update:twoends} controls the discarded entries even
in rows at cube boundaries. The sum is an orthogonal direct sum
of norm at most \(\ct T^{1/4}L_g\) by Theorem~\ref{update:noise}.
Thus \(\Re(I-\widetilde{\mathcal P})\succeq (3g/4)I\),
and the defect is at most \(T^{1/4}\).
Corollary~\ref{update:small} restores coherence, changing each
cavity by at most \(T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}}\), with a possibly
larger \(\ct\). The physical resolvent identity gives
\[
 |G^{\mathrm{tmp}}-\widetilde G|_\gamma
 \le |G^{\mathrm{tmp}}|_\gamma
         \|y^{\mathrm{tmp}}-\widetilde y\|_\infty
          |\widetilde G|_\gamma
 \le T^{-\ct' M}e^{-c\gamma D_{\mathrm{sep}}}.
\]
The endpoint estimates used in \eqref{update:twoends} give
this order also for the normalized matrices. The resulting
phase gap is at least \(g/2\). The entry bound follows from
the row comparisons with the single-center states, and the
other bounds follow from \eqref{update:ward}.
To compare two batches at any site, either there is a selected
center within distance \(D_{\mathrm{sep}}\) and the single-center comparisons agree,
or both use the old state there. This proves (i).

For (ii) it remains to compare \(\Gamma_Q(F)-F\) with the individual
terms \eqref{update:B0}. Let \(P_*=P_{\mathcal A}\) in this
paragraph only. The weighted absolute sums of \(F\) are bounded,
by \eqref{update:ward} and the tail beyond \(R_{\mathrm{phys}}\). The diagonal
vanishes and the weighted absolute sums of \(P_* F P_*\) are
\(O(T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}})\), since distinct centers are separated
by at least \(96D_{\mathrm{sep}}\) and the weight may be doubled. Expand
\[
 \Gamma_Q(F)=\sqrt Q\big[F+\vartheta F P_* F+
  \vartheta^2 F P_* F P_* F+\cdots\big]\sqrt Q.
\]
For \(h=|P_* F P_*|_\gamma\), the sum of the terms from the second
intermediate visit on is bounded in this norm by
\[
 |F|_\gamma^2\sum_{j\ge2}\vartheta^j h^{j-1}
       = |F|_\gamma^2\frac{\vartheta^2 h}{1-\vartheta h}.
\]
In the first two terms expand \(\sqrt Q=I+(\sqrt q-1)P_*\).
Every term containing \(P_* F P_*\) has norm \(O(h)\).
The remaining terms are
\[
 F+(\sqrt q-1)(P_* F+F P_*)+\vartheta F P_* F
   =F+\sum_{\alpha\in\mathcal A}B_\alpha^0 .
\]
Their truncation is controlled by \eqref{update:twoends}.
Subtracting from the comparison for the corrected state proves
\eqref{update:fit}.
\end{proof}

We record the corresponding factorization for a batch. Use a prime
for the joint new reports with old cavities, and compute the net
\(x_i\) from the final cavities by
\[
              x_i=\frac{b(\kappa_i-\kappa_i^{\mathrm{tmp}})}{R_i}
                      \frac{k_i'}{k_i^{\mathrm{tmp}}} .
\]
Indeed subtract \(p_i'=b/k_i'\) from
\(p_i^{\mathrm{tmp}}=b/k_i^{\mathrm{tmp}}\) and divide by
\(A_i'=R_i/(k_i')^2\). The resulting formula is uniformly
Lipschitz in the final cavities near the old values, since
\(|k_i^{\mathrm{tmp}}|\gtrsim1\) and \(|R_i|\asymp b\).
Compute \(\upsilon_i\) by \eqref{update:end} and set
\(\xi_{ij}=W_{ij}^{\mathrm{tmp}}/(\upsilon_i\upsilon_j)-W_{ij}\)
for \(i\ne j\), with \(\xi_{ii}=0\). Each \(x_i\) is in the
fixed small ball and each \(\upsilon_i\) is close to one.
For each of the increments \(\kappa_i^{\mathrm{tmp}}-\kappa_i\),
\(\log \upsilon_i\) and \(\xi_{ij}\), the actual batch values are the sum
of the single-center values restricted to the corresponding cubes,
up to \(\varepsilon_*\) in maximum norm for vectors and weighted
absolute row and column sums for matrices. Indeed the proof above
gives this for the cavities and \(W\). The formulas for \(x_i,\upsilon_i\)
give the same estimates for the factors, with the single-center
changes bounded by \(T^{-\ct M}e^{-c_1\gamma d_\infty(i,\alpha)}\).
Multiplying by \(W_{ij}\) or \(W_{ij}^{\mathrm{tmp}}\) gives the two-end
estimate for the single-center increments and the asserted
comparison for \(\xi\). The logarithm always uses the branch near one.

\subsection{Scalar increments and the fourth power of a row}

Use \(M=d^{35}\), \(s_0=1/(2000A(M+1))\) and
\(\varpi_{ij}=(1+d_\infty(i,j))^{s_0}\) from
Section~\ref{screen:heat}. Write \(u_*=d^{-48}\).
Suppose every trial center \(\alpha\) has a prescribed set \(S_\alpha\)
of old active sites that are nominated on a hit, with
\begin{equation}\label{update:cold}
 \begin{gathered}
  \sup_i\#\{\alpha:i\in S_\alpha\}\le T^{-.00024},\\
  i\notin S_\alpha\quad\Longrightarrow\quad
   \varpi_{i\alpha}|W_{i\alpha}|\le2u_*,\qquad
          1+d_\infty(i,\alpha)\ge \tfrac12 T^{-\beta/d}.
 \end{gathered}
\end{equation}
For example, the distance condition holds if \(S_\alpha\) contains
\(\mathcal N_n(\alpha)\cap J\), by \eqref{marks:geometry}. The bound on
\(W_{i\alpha}\) is an assumption on the old state. Let \(g_i,\gamma_i\)
denote products of endpoint factors before the observation, with
\(1/3\le |g_i|,|\gamma_i|\le3\). At the temporary step both are
multiplied by \(\upsilon_i\) of \eqref{update:end}. The two products can
be initialized at different times.

\begin{proposition}[Scalar trial estimates]\label{update:scalars}
For each possible center use the following increments on the
\emph{old} sites.
\begin{align}
 C_i^\alpha&=\kappa_i''-\kappa_i,\qquad
 Y_i^\alpha=\log \upsilon_i,\qquad Z_{ij}^\alpha=\frac{\varpi_{ij}}{g_i g_j}
                       \xi^\alpha_{ij}\quad(i\ne j),\nonumber\\
 U_i^\alpha&=\sqrt T\sum_{j\ne i}
 \left(\left|\frac{W_{ij}+\xi^\alpha_{ij}}{\gamma_i\gamma_j}\right|^4
                -\left|\frac{W_{ij}}{\gamma_i\gamma_j}\right|^4\right).
                         \label{update:records}
\end{align}
For \(U_i^\alpha\) assume also the old-state bound
\begin{equation}\label{update:return}
 \mathcal T_i=T^{3/2}\sum_{k,j\in J}s_{ik}s_{kj}s_{ji}
                                                \le \ct_R T^{1/64}.
\end{equation}
On a hit, set an increment to zero if a recorded endpoint is in
\(S_\alpha\). The endpoints are \(i,j\) for \(Z_{ij}^\alpha\) and just \(i\) in the
other three cases. In particular every nonomitted fourth-power
increment uses all old columns. Denote any one of these records at
fixed endpoints by \(\mathsf x_\alpha\). Then
\begin{align}
 \sum_\alpha |\E_\alpha \mathsf x_\alpha|+\Sigma |\mathsf x_\alpha|^2
   &\le
     \begin{cases}
       \ct T^{1/6} &\text{for } C_i^\alpha,Y_i^\alpha,Z_{ij}^\alpha,\\
       \ct_R T^{1/64}&\text{for } U_i^\alpha ,
     \end{cases}\label{update:scalarbudget}\\
 |\mathsf x_\alpha|&\le
     \begin{cases}
       \ct u_*^2 T^{\beta s_0/d} &\text{for } C_i^\alpha,Y_i^\alpha,Z_{ij}^\alpha,\\
       \ct u_*&\text{for } U_i^\alpha .
     \end{cases}\label{update:scalarjump}
\end{align}
The moment bounds also hold before omission.
\end{proposition}

\begin{proof}
Consider first the records before any omissions. The cavity
change and the logarithm have summed
absolute means at most \(\ct T^{1/4}L_g^2\) and summed second moments
at most \(\ct T^{1/2}L_g^2\) by Theorem~\ref{update:reset},
\eqref{update:x} and \eqref{update:umom}. The same bounds hold
for each \(\xi_{ij}^\alpha\) by Lemma~\ref{update:row},
\eqref{update:mom} and
\[
 \sum_\alpha T s_{i\alpha}s_{j\alpha}\le \ct T^{1/2},\qquad
        T^{3/2}\sum_\alpha|W_{i\alpha}W_{\alpha j}|\le \ct T^{1/2}.
\]
For distances at most \(4D_{\mathrm{sep}}\) one has
\[
 \varpi_{ij}\le(1+4D_{\mathrm{sep}})^{s_0}\le\ct T^{-1/(500A)},
 \qquad \frac{12d^2}{2000A(M+1)}\le\frac{1}{500A}.
\]
For greater distances the two-end bound on \(\xi^\alpha\) following
Theorem~\ref{update:batch} gives an exponentially small absolute
sum over all centers, since \((1+r)^{s_0}\le \ct\gamma^{-s_0}e^{\gamma r}\)
and \eqref{update:sumexp} applies. The weighted errors in the mean
and second moment cost at most
\[
 \ct\big(T^{1/4-1/(500A)-2/4000}
          +T^{1/2-2/(500A)-2/4000}\big)\le\ct T^{1/6}.
\]

For the fourth power it is useful to retain the full row mean.
Put \(m_j=\sum_\alpha\ell_\alpha\E_\alpha\xi^\alpha_{ij}\). Then
\begin{equation}\label{update:mrow}
    \|m\|_\infty+\sqrt T\|m\|_2\le \ct T^{1/4}L_g^2 .
\end{equation}
For the remainder this is \eqref{update:row1}, and for the
rank-one term the Euclidean part is bounded by
\(\sqrt T\|W\|\,\ct T^{3/2}\|W_{i,:}\|\le \ct T^{1/2}\).
Removing the diagonal at \(j=i\) does not increase either norm.
In particular, with \(\|m\|_{4,T}^4=T\sum_j|m_j|^4\),
\[
 \|m\|_{4,T}\le\|m\|_\infty^{1/2}
          \big(\sqrt T\|m\|_2\big)^{1/2}\le\ct T^{1/4}L_g^2 .
\]

Write \(v_j=W_{ij}/(\gamma_i\gamma_j)\),
\(z_j=\xi^\alpha_{ij}/(\gamma_i\gamma_j)\) with zero diagonal, and put
\[
       D_2^\alpha=\sqrt T\sum_j |v_j|^2|z_j|^2,\qquad
       D_4^\alpha=\sqrt T\sum_j |z_j|^4.
\]
Since \(\sqrt T\sum_j |v_j|^4\le \ct\), we have
\(D_2^\alpha\le \ct(D_4^\alpha)^{1/2}\). The individual bound
\begin{equation}\label{update:d4}
           D_4^\alpha\le \ct\big(|\Delta W_{i\alpha}|^4+T^{1/2}\big)
\end{equation}
follows for the rank term by \eqref{update:assume} on row
\(\alpha\). For the remainder, \eqref{update:row2} gives
\[
 \sqrt T\sum_j|R^\alpha_{ij}|^4
 \le T^{-1/2}\sup_j|R^\alpha_{ij}|^2\cdot T\sum_j|R^\alpha_{ij}|^2
 \le\ct T^{1/2}.
\]
Expanding the fourth power and bounding
\(|v_j||z_j|^3\le(|v_j|^2|z_j|^2+|z_j|^4)/2\) gives
\begin{align*}
 U_i^\alpha&=4\sqrt T\sum_j|v_j|^2\Re(\overline v_j z_j)
                       +O(D_2^\alpha+D_4^\alpha),\\
        |U_i^\alpha|^2&\le \ct(D_2^\alpha+D_4^\alpha),\qquad
        |U_i^\alpha|\le \ct(D_4^\alpha)^{1/4}.
\end{align*}
Indeed the linear term is at most \(\ct(D_2^\alpha)^{1/2}\) and
\(D_4^\alpha\) is bounded.

Choose the signs \(\ell_\alpha\) to align the means of the real
linear terms. Since \(\|v\|_{4,T}\le\ct T^{1/8}\),
\eqref{update:mrow} and H\"older's inequality bound their total by
\[
 \ct T^{-1/2}\|v\|_{4,T}^3\|m\|_{4,T}
      \le\ct T^{-1/2+3/8+1/4}L_g^2 .
\]
The rank-one parts in \eqref{update:xi}, using
\(\E_\alpha|\Delta|^2+\E_\alpha|\Delta|^4\le\ct T\), contribute to
\(\Sigma D_2^\alpha,\Sigma D_4^\alpha\) at most, respectively,
\[
  \ct T^{3/2}\sum_{\alpha,j}s_{ij}s_{i\alpha}s_{\alpha j}
         \le\ct\mathcal T_i,\qquad
  \ct T^{3/2}\sum_\alpha s_{i\alpha}^2\sum_j s_{\alpha j}^2\le\ct T^{1/2}.
\]
This is the only place here where the return bound
\eqref{update:return} is used. It involves only the old state.
For the reset portions let \(r_j=\Sigma|R^\alpha_{ij}|^2\).
By \eqref{update:row2},
\(\sup_j r_j+T\sum_j r_j\le \ct T^{1/2}L_g^2\), so
\[
 \sqrt T\sum_j s_{ij}r_j
   \le T^{-1/2}\Big(T\sum_j s_{ij}^2\Big)^{1/2}
                      \Big(T\sum_j r_j^2\Big)^{1/2}
   \le \ct T^{1/4}L_g^2 .
\]
For the fourth term multiply \(\sqrt T\sum_j r_j\) by the
single-entry squared bound \(\ct T^{1/2}\) to get \(\ct T^{1/2}L_g^2\).
As \(1/8-2/4000>1/64\), these estimates prove
\eqref{update:scalarbudget} before omission.

Let \(O_\alpha\) denote the omission event for a fixed record
and \(\mathsf x_\alpha^0\) its value before omission.
By \eqref{update:cold}, \(\sum_\alpha\PP_\alpha(O_\alpha)
\le\ct T^{1-.00024}\). For \(\delta=1/6\) or \(1/64\), as
appropriate, the change in the means is bounded by
\[
 \sum_\alpha\big|\E_\alpha(\mathsf x_\alpha^0\ind_{O_\alpha})\big|
 \le\Big(\sum_\alpha\PP_\alpha(O_\alpha)\Big)^{1/2}
      \big(\Sigma|\mathsf x_\alpha^0|^2\big)^{1/2}
 \le\ct_R T^{(1-.00024+\delta)/2}=o(T^\delta).
\]
The second moments can only decrease. For the individual jump
we have \(|\Delta|\le\ct T\) on a miss. At a hit retained at
endpoint \(i\), \eqref{update:cold} gives
\[
 |W_{i\alpha}|\le2u_*(1+d_\infty(i,\alpha))^{-s_0}
 \le 2^{1+s_0} u_*T^{\beta s_0/d}.
\]
When both endpoints are kept, use
\(\varpi_{ij}\le 2^{s_0}\max(\varpi_{i\alpha},\varpi_{j\alpha})\) to obtain
\(\varpi_{ij}|W_{i\alpha}W_{\alpha j}|\le \ct u_*^2 T^{\beta s_0/d}\).
By \eqref{update:profile}, the individual cavity and logarithm
changes cost at most \(\ct|\Delta|(s_{i\alpha}+L_g T^{1/2})\).
The weighted remainder at a near pair costs at most
\(\ct T^{1/4-1/(500A)}\) by \eqref{update:row2}, and a far pair is
exponentially small by the preceding spatial argument.
These estimates give \eqref{update:scalarjump} since
\[
  1/4-1/(500A)-\beta s_0/d>1/5,\qquad
  T^{1/5}\le d^{-A/5}\ll u_*^2 .
\]
Finally \eqref{update:d4} gives \(|U_i^\alpha|\le
\ct(|\Delta W_{i\alpha}|+T^{1/8})\le\ct u_*\) on a miss or a retained
hit. This argument uses the full row at \(\alpha\), including columns
which have themselves been nominated.
\end{proof}

For a fixed record in a separated batch one may thus use a single
local trial, with zero increments if no center is nearby. To see the
precise error, discard pairs at distance greater than \(4D_{\mathrm{sep}}\) and
restrict the fourth power to columns within that distance. The
weighted absolute tails of the old and temporary matrices give an
error \(O(\exp(-c/\sqrt T))\). If multiple raw selections are made,
include the information-only centers in the separation condition
and use all selected sites within \(10L_{\mathrm{batch}}\) of the root. There is at
most one. When each nomination set is within \(D_{\mathrm{sep}}\) of its center,
all possible nominations of the relevant endpoints are determined
there. The batch comparison of Theorem~\ref{update:batch} with only
that center retained applies to the entire restricted region.
The products and fourth powers in the records have bounded
derivatives on the ranges in question apart from the spatial
weight. Even with the count of columns the resulting error is
bounded by
\[
 \ct(10D_{\mathrm{sep}})^d(1+4D_{\mathrm{sep}})^{s_0}\varepsilon_*
 \le \exp\big(\ct' d^3\log(2/T)-T^{-3/2}\big)
 \le e^{-c/\sqrt T}.
\]
An information query at a pending site makes no temporary
numerical change. If \(p_\alpha^{\mathrm{sel}}\le p_*\) denotes the conditional
probability of selecting a particular local active center and
\(\mathsf x\) the local trial, then
\[
 |\E'\mathsf x|+\E'|\mathsf x|^2
 \le\sum_\alpha p_\alpha^{\mathrm{sel}}\big(|\E'_\alpha\mathsf x_\alpha|
               +\E'_\alpha|\mathsf x_\alpha|^2\big)+O(e^{-c/\sqrt T}).
\]
Here the alternatives are disjoint and each conditional law
satisfies \eqref{update:clock}. Thus the cost is at most \(p_*\)
times \eqref{update:scalarbudget} up to the displayed error.
This accounts for the temporary changes and their prescribed
omissions. Installation following the batch requires a separate
estimate.

\section{Permanent installation after an ordinary hit}\label{sec:ordinary}

A hit determines the true signs on an entire group. Once the
temporary correction is complete, approved groups are installed
at terminal variance. Approval may depend on all the answers in a
batch. We keep the centered part of the first correction intact
by estimating the second change separately, uniformly over all
choices of the approved groups.

\subsection{Order of the operations}

Fix \(n<m\), \(T=T_n\) and the active set \(J\) just before a
batch, with the hypotheses of Section~\ref{update:state}.
An ordinary candidate \(z\) is an active site with \(t_z=T\)
whose slot has yet to be used. At an undecided frozen site an
outstanding slot gives an information query, with a negative
answer for a deleted label. These types are determined by the
old history. In this section write \(\dist=\dist_\infty\) and use
\begin{equation}\label{ordinary:scales}
  R_T=R(T),\qquad D_T=D(T),\qquad L_T=L(T),\qquad
  \gamma=T^{11d^2}
\end{equation}
from \eqref{local:lengths} and \eqref{update:radii}, also before
the first protection. Lemma~\ref{local:schedule} separates queried
sites by at least \(96L_T\). For either type of query the group
nominated on a hit is
\begin{equation}\label{ordinary:group}
 S_z=J\cap(\mathcal N_n(z)\cup H_0(z)),\qquad
 |S_z|,\ \#\{z:i\in S_z\}\le m_1,\qquad
 m_1=\ct(d^{400}+T^{-\beta})\le T^{-.00024}.
\end{equation}
The two bounds follow by symmetry from \eqref{marks:geometry}
and \eqref{marks:table}, since \(T^{-1}\ge d^A\) and
\(\beta=d^{-100}<.00024\) for large \(d\). We have
\(S_z\subset Q_{R_T}(z)\), with \(z\in S_z\) for an ordinary
query. In particular the groups of distinct selected sites are
disjoint.

Let \(I_z=\ind_{\{(z,n)\in\mathfrak D\}}\). At each selected
active site the temporary step is
\begin{equation}\label{ordinary:jump}
 \mu_z=\sigma_z \mathfrak v_n\longmapsto
   \mu_z+\Delta_z=\sigma_z(1-2I_z)\mathfrak v_{n+1}.
\end{equation}
We use the conditioning \(\E'\) of Section~\ref{sec:update},
possibly including the raw data in earlier separated lists from
this batch. In a remaining list each candidate is selected with
probability at most \(p_*\). With all the relevant slots already
given one takes \(p_*=1\). No approval decisions are given.
Conditional on selection the hit probability for either type is
at most \(\mathfrak w_n\le\ct T\), and at an ordinary site we
have \eqref{local:raw-law}. In particular refusal of installation
does not undo \eqref{ordinary:jump}.

Apply Theorem~\ref{update:batch} on \(J\). At a hit all remaining
labels at the other sites of \(S_z\) are forced absent. Indeed
their times are at least \(n\), so \eqref{marks:geometry} excludes
the geographic neighbors, and a negative pair test excludes
simultaneous occupancy regardless of time. Thus the temporary
reports throughout \(S_z\) have the true signs.

Process the ordinary hits in a specified order. At each one,
test the proposed union with the permanent set including all
approvals so far. We impose the rule of Section~\ref{sec:early}
before the first protection and that of Section~\ref{sec:admit}
thereafter. Further restrictions on approval are permitted.
Each approved group is installed at
\begin{equation}\label{ordinary:permanent}
             y_i^*=y(\kappa_i^{\mathrm{tmp}},X_i \mathfrak v_m) .
\end{equation}
The cavity in this formula is that of the common temporary reset.
A refused group keeps its temporary physical diagonal and enters
\(B_{\fr}\). At an information hit all active members of the group
likewise keep their temporary diagonals and enter \(B_{\fr}\).
Already frozen sites retain their old physical values throughout.
Every answer and every forced deletion is recorded in the residual
graph, including those in a refused group.

Let \(S\) be the union of the approved groups and \(F\) the union
of the other hit groups in \(J\). The second correction is made on
\[
                   J_0=J\setminus(S\cup F).
\]
Further removals caused by numerical alarms are pure compressions
after this reset. For a matrix record on \(J\) we use the new kernel
on \(J_0\times J_0\) and the temporary kernel on every other pair.
This extension retains the full temporary change on the removed
rows. A later compression of the active set leaves the recorded
increment unchanged.

\subsection{Bounds inherited from the temporary state}

The estimates for the second correction must hold for each
subcollection of the batch and for certain sums over all
potential hits.

\begin{lemma}\label{ordinary:input}
In the old state, in every temporary state for a subcollection of
the queries and in every separate temporary hit trial, coherence
holds on \(J\), the cavities lie in a fixed compact subset of
\(\C_-\) and \(qT\le t_i\le T\). In this section \(g>0\) denotes
half the gap in \eqref{update:assume}. For \(W\) in any of
the indicated states,
\begin{equation}\label{ordinary:basic}
 \|W\|_{\max}+T\|W\|+\sup_i\sqrt T\|W_{i,:}\|_2\le \ct,\qquad
             \Re(I-\mathcal P)\succeq g I ,
\end{equation}
\begin{equation}\label{ordinary:physical}
 \sup_i\sum_{\dist(i,j)>R_T} e^{64\gamma\dist(i,j)}|W_{ij}|
                       \le e^{-T^{-2}} .
\end{equation}
For each queried ordinary site \(z\), the joint and separate
observations with the same answer give temporary cavities in
\(Q_{D_T}(z)\) differing by at most \(\exp(-c/\sqrt T)\), and
the same holds for the absolute row sums of the differences of \(W\).
More generally two batches agreeing on all queries within distance
\(2D_T\) of a region have this agreement on the region. The temporary
report changes themselves agree there exactly.

For the sums let \(W\) denote the old matrix, \(W^z\) the separate
temporary matrix on a hit at \(z\) and \(\delta_z W=W^z-W\).
Use \(\Sigma_T f_z=T\sum_z f_z\) over the ordinary candidates
with one hit branch per candidate, as in
Proposition~\ref{update:groups}. For any fixed \(f\) on \(J\),
\begin{equation}\label{ordinary:suminput}
\begin{aligned}
 \delta_i^z&=T\|(\delta_z W)_{i,:}\|_2^2,&
 \sup_i\Sigma_T \delta_i^z&\le \ct,&
 \Sigma_T\|T (\delta_z W) f\|^2&\le \ct\|f\|^2,\\
 r_i^z&=T\sum_{k\in S_z}|W^z_{ik}|^2,&
 \sup_i\Sigma_T r_i^z&\le \ct Tm_1,&
 \Sigma_T\|\ind_{S_z}T W^z f\|^2&\le \ct Tm_1\|f\|^2 .
\end{aligned}
\end{equation}
The changes of \(t\) from the old state to the \(z\)-trial are
confined to \(z\). In particular the factors \(t_i\) on the
complement of \(S_z\) are common to the old and temporary states.
\end{lemma}

\begin{proof}
Theorem~\ref{update:batch} gives \eqref{ordinary:basic} and the
comparison of temporary states with error \(e^{-T^{-2}}\).
The tail \eqref{ordinary:physical} follows from
\eqref{admit:tails}--\eqref{admit:active} with spatial multiplier
64 at the common cutoff \(R_T\). This use of the physical estimate
allows previously installed sites with arbitrarily small damping.
Proposition~\ref{update:groups} applied to the hit branches and
\eqref{ordinary:group} gives \eqref{ordinary:suminput}. Only the
report at \(z\) changes in that trial.
\end{proof}

\begin{lemma}[Weighted inverses on the active set]\label{ordinary:inv}
For any matrix \(W\) in Lemma~\ref{ordinary:input} put
\(\Pi_{ij}=t_j W_{ij}^2\). For each principal block of \(\Pi\),
denoted by the same symbol, and any real function \(\phi\) of
Lipschitz constant at most one,
\begin{equation}\label{ordinary:invbound}
 \left\|e^{v\phi}(I-\Pi)^{-1}e^{-v\phi}\right\|_{\infty\to\infty}
       \le L_g,\qquad |v|\le 32\gamma,\qquad
 L_g=\ct_g d^3\log(2/T)\le T^{-1/64}.
\end{equation}
Also \(T W\) has bounded operator norm under these conjugations,
and \(\sqrt T W\) has bounded row and column Euclidean norms
after multiplication entrywise by \(e^{32\gamma\dist(i,j)}\).
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{update:inverse} for an exact state uses
only \eqref{update:ward}, the gap and the tails. Applying it to
\eqref{ordinary:basic}--\eqref{ordinary:physical} gives
\eqref{ordinary:invbound} after increasing the constant in \(L_g\).
In particular the bound is valid without a new fourth-power estimate
at the temporary state.
For \(W\) the row and column assertions follow directly by splitting
at \(R_T\). To bound the conjugated operator, partition the torus
into coordinate boxes of side lengths between \(R_T\) and \(2R_T\).
Each box has at most \(5^d\) boxes at distance at most \(R_T\).
On each such pair of boxes \(B,C\), subtract a common constant
from \(\phi\) so that its magnitude is \(O(R_T)\) on both.
The change in the corresponding block of \(TW\) has norm at
most \((e^{\ct |v|R_T}-1)T\|W\|\le\ct'\gamma R_T\).
The row and column test for the matrix of block norms gives a
total change of at most
\[
 \ct 5^d\gamma R_T+2e^{-T^{-2}}\le
  2\ct 5^d T^{d^2}+2e^{-T^{-2}}=o_d(1),
\]
where \eqref{ordinary:physical} bounds all remaining blocks.
\end{proof}

\paragraph{Scale hierarchy guide.}
For the rest of this section use
\begin{equation}\label{ordinary:budget}
 \eta=Tm_1,\qquad \rho=L_g\eta,\qquad H_*=L_g^3\eta,\qquad
 1\le L_g\le T^{-1/64}.
\end{equation}
Here \(\eta\) bounds the cost of a single group, \(\rho\)
bounds a correction after applying the phase inverse and \(H_*\)
allows two further factors of \(L_g\) in the sum over trials.
Since \(m_1\le T^{-.00024}\),
\[
   \eta\le\rho\le T^{1-.00024-1/64}\le T^{.98},\qquad
   \rho\le H_*\le T^{1-.00024-3/64}\le T^{.95}.
\]
Both strict power margins absorb any fixed multiplier for large \(d\).

\subsection{The second correction}

Throughout this subsection the symbols \(p,A,t,\mu,\kappa,B,W\) refer
to a coherent temporary state. The sets \(S,F,J_0\) may come from the entire
batch or from any trial with a chosen subset of the ordinary
hits approved. Approval of a single isolated hit means
\(S=S_z,\ F=\varnothing\). We construct the inverse for all
these trials directly from the temporary inverse.

\paragraph{Separating the diagonal on the installed sites.}
At \(i\in S\) the signs agree, so
\[
 d_i=X_i\mathfrak v_m-\mu_i,\qquad
 |d_i|=\frac{t_i-T_m}{\sqrt{1-T_m}+\sqrt{1-t_i}}\le\ct T .
\]
Since the cavity is fixed, replacing \(k_i\) by \(k_i-bd_i\)
and using \(bA_iG_{ii}=p_i\) gives
\[
 \mathsf V_i=\frac{y_i^*-y_i}{bA_i}=\frac{d_i}{1-p_id_i},
 \qquad
 1+\mathsf V_i p_i=\frac1{1-p_id_i},\qquad
 \frac{\mathsf V_i}{1+\mathsf V_i p_i}=d_i .
\]
Here \(1-p_i d_i=(k_i-bd_i)/k_i\ne0\) since both cavity
denominators have negative imaginary part. We need no lower
bound for this ratio uniform in \(b\).
Let \(d_S=\diag_{i\in S}d_i\), \(\mathsf V=\diag_{i\in S}\mathsf V_i\)
and denote \(J_0\) by the block subscript \(0\).
By the determinant identity for rectangular products, the ratio
of the new physical determinant to the temporary one is
\[
 \det(I+\mathsf V B_{SS})
  =\det(I+\mathsf V\diag p_S)\det(I+d_S W_{SS}).
\]
Here \(\det(I+\mathsf V\diag p_S)\ne0\) by the scalar identities.
It remains to control the factor containing \(W_{SS}\).
For a single group \(\|W_{SS}\|\le \ct m_1\) by the maximum entry
bound, and \(\|W_{0S}\|\le \ct\sqrt{m_1/T}\) by the column bounds.
Both hold also after conjugating by \(e^{v\phi}\),
\(|v|\le 32\gamma\). For the first bound use the diameter
\(\le2R_T\), and for the second use Lemma~\ref{ordinary:inv}.
For several groups split the columns by group and keep only rows
at distance at most \(R_T\) from that group. These row sets are
disjoint, so the operator bound is the maximum of the block bounds.
The discarded entries have absolute row and column sums bounded
by \eqref{ordinary:physical}, and the off-block entries of
\(W_{SS}\) have the same estimate. Thus the displayed bounds hold
for the union, in either direction. The column argument works
with \(J\) in place of \(J_0\), so
\(\|\ind_S W\|\le\ct\sqrt{m_1/T}\) as well. In particular
\(\|d_S W_{SS}\|\le \ct\eta<1/2\), also after conjugation.
Consequently both determinants are nonzero. On \(J_0\) the new
matrix, before changing its cavities, is given by the resolvent
identity
\begin{equation}\label{ordinary:woodbury}
 \begin{aligned}
 \widehat B&=B_{00}-W_{0S}(I+\mathsf V B_{SS})^{-1}\mathsf V W_{S0}
            =B_{00}-K_S,\\
 K_S&=W_{0S}(I+d_S W_{SS})^{-1}d_S W_{S0}.
 \end{aligned}
\end{equation}

At most one group lies within distance \(R_T\) of any fixed row.
Hence \(r_i=T\sum_{k\in S}|W_{ik}|^2\le\ct\eta\), using
\eqref{ordinary:physical} on the other groups.
In \(K_S\) the factor \((I+d_S W_{SS})^{-1}d_S\) has norm at most
\(2\|d_S\|\le\ct T\), whereas
\(\|(W_{0S})_{i,:}\|_2=\sqrt{r_i/T}\) and
\(\|W_{S0}\|\le\ct\sqrt{m_1/T}\). Thus
\begin{equation}\label{ordinary:K}
 |(K_S)_{ij}|\le \ct\sqrt{r_i r_j},\qquad
 T\|K_S\|\le \ct\eta,\qquad
 T\|(K_S)_{i,:}\|_2^2\le \ct\eta r_i .
\end{equation}
The last two bounds hold under the same conjugations if \(r_i\)
is replaced by
\(r_i(v)=T\sum_{k\in S}e^{2|v|\dist(i,k)}|W_{ik}|^2\le \ct\eta\).
The last inequality uses \eqref{ordinary:physical} on the far part.
With \(\widehat W=\off\widehat B\) put
\(\widehat\Pi_{ij}=t_j\widehat W_{ij}^2\).
Let \(\Pi_{00}\) be the principal block of \(\Pi\) on \(J_0\).
Row Cauchy--Schwarz gives
\begin{align*}
 \sum_j e^{16\gamma\dist(i,j)}
              |(\widehat\Pi-\Pi_{00})_{ij}|
 &\le\Big(T\sum_j e^{32\gamma\dist(i,j)}|(K_S)_{ij}|^2\Big)^{1/2}
      \Big(T\sum_{j\ne i}(|W_{ij}|+|\widehat W_{ij}|)^2\Big)^{1/2}\\
 &\le\ct\sqrt{\eta r_i(16\gamma)}\le\ct\eta ,
\end{align*}
where the conjugation for \eqref{ordinary:K} uses the function
\(j\mapsto-\dist(i,j)\). Hence the bound for \((I-\widehat\Pi)^{-1}\)
in \eqref{ordinary:invbound}, for \(|v|\le16\gamma\), is at most
\(L_g/(1-\ct L_g\eta)\le2L_g\).

\paragraph{The surviving cavities.}
Keep the just installed physical values fixed. On \(J_0\) now take
\(p_i^+=p_i+A_i x_i\) and keep the reports fixed. This changes
\(y_i\) by \(-b t_i A_i x_i\). Write \(\mathfrak e_i=(K_S)_{ii}\) and
\(I_i=J_0\setminus\{i\}\). From the same change of variables
as in \eqref{update:map} the coherence equations become
\begin{equation}\label{ordinary:fixed}
\begin{aligned}
 x_i&=-\frac{\zeta_i}{1+(2\mu_i-t_i p_i)\zeta_i},\qquad
             F_x=\diag(t_i x_i),\\
 \zeta_i&=\mathfrak e_i-\widehat W_{i I_i}(F_x)_{I_i}
   (I-\widehat B_{I_i I_i}(F_x)_{I_i})^{-1}\widehat W_{I_i i}
      =\mathfrak e_i+(\widehat\Pi \zeta)_i+\mathcal E_i(\zeta).
\end{aligned}
\end{equation}
The row and operator bounds
\[
 \sup_i\sqrt T\|\widehat W_{i,:}\|_2+T\|\widehat B\|\le\ct
\]
follow from \eqref{ordinary:basic}, \eqref{algebra:compact} and
\eqref{ordinary:K}. Thus all the inverses, including the potential
update on \(J_0\), exist for a sufficiently small fixed ball in the
maximum norm. The unweighted proof of Lemma~\ref{update:rem}
uses only these operator and row bounds, so it gives
\begin{equation}\label{ordinary:nonlinear}
 |\mathcal E_i(\zeta)|\le \ct\sum_j T|\widehat W_{ij}|^2|\zeta_j|^2,
 \qquad \|\mathcal E'(\zeta)\|_{\infty\to\infty}\le \ct\|\zeta\|_\infty .
\end{equation}
Only the temporary inverse was used. On the ball of radius
\(\ct_0\rho\), the map
\(\mathcal T(\zeta)=(I-\widehat\Pi)^{-1}(\mathfrak e+\mathcal E(\zeta))\)
satisfies
\[
 \|\mathcal T(0)\|_\infty\le\ct L_g\eta=\ct\rho,\qquad
 \|\mathcal T'(\zeta)\|_{\infty\to\infty}
       \le\ct\ct_0 L_g\rho\le\ct\ct_0 H_* .
\]
Fixing \(\ct_0\) large enough and then \(d\) large makes this
a contraction into the ball. Its fixed point satisfies
\begin{equation}\label{ordinary:small}
  \|\zeta\|_\infty\le \ct\rho,\qquad
  |x_i|+|\kappa_i^+-\kappa_i|\le \ct|\zeta_i|.
\end{equation}
For the cavity bound use
\(\kappa_i^+-\kappa_i=-(R_i/b)x_i/(1+(A_i/p_i)x_i)\).
The new variables stay in a slightly enlarged fixed compact set.

If \(S=\varnothing\) this solution is zero. Otherwise take
\(\phi(i)=\dist(i,S)\). Equations \eqref{ordinary:K} and
\eqref{ordinary:physical} give
\(\|e^{16\gamma\phi}\mathfrak e\|_\infty\le \ct\eta\). For example
\(e^{16\gamma\phi(i)}r_i\le r_i(8\gamma)\).
Multiplying the first bound of \eqref{ordinary:nonlinear} by
\(e^{16\gamma\phi(i)}\), move the weight to one \(\zeta_j\) with
cost \(e^{16\gamma\dist(i,j)}\). The weighted row bounds and the
conjugated inverse bound then give
\[
 \|e^{16\gamma\phi}\zeta\|_\infty
 \le \ct L_g(\eta+\rho\|e^{16\gamma\phi}\zeta\|_\infty).
\]
Since \(\ct L_g\rho<1/2\), this proves
\begin{equation}\label{ordinary:qdecay}
       |x_i|+|\zeta_i|\le \ct\rho e^{-16\gamma\dist(i,S)}.
\end{equation}

\paragraph{A joint formula.}
Extend \(\zeta,x\) by zero on \(J\setminus J_0\). Let \(\mathsf D_0\) denote
the diagonal projection on \(J_0\), and set
\begin{equation}\label{ordinary:joint}
\begin{aligned}
 l_i&=\ind_S(i)+|x_i|,\qquad l=\diag(l_i),\\
 d_i&=\begin{cases}
      X_i \mathfrak v_m-\mu_i & i\in S,\\
      -t_i x_i/(1-t_i p_i x_i)&i\in J_0,\\
      0&i\in F ,
     \end{cases}\\
 \upsilon_i^+&=\ind_{J_0}(i)\,
  \frac{\sqrt{1+(2\mu_i-2t_i p_i)x_i-t_i A_i x_i^2}}
            {1-t_i p_i x_i},\qquad \Upsilon=\diag(\upsilon_i^+),\\
 \mathcal M&=(I+\diag(d_i)W)^{-1}\diag(d_i),\\
 Y&=\off\big[\Upsilon(W-W\mathcal M W)\Upsilon-\mathsf D_0 W \mathsf D_0\big].
\end{aligned}
\end{equation}
The square root in the endpoint factor \(\Upsilon\) is taken
near \(1\), giving the ratio of the prescribed analytic roots by
continuity. To see that \(Y\) is the exact change in \(W\) on the
surviving pairs, extend the normalized diagonal perturbation
\(\mathsf V\) by \(\mathsf V_i=-t_i x_i\) on \(J_0\) and
\(\mathsf V_i=0\) on \(F\). Temporarily denote \(\diag p\) by
\(p\) and \(\diag(d_i)\) by \(d'\). Thus
\(d'=(I+\mathsf V p)^{-1}\mathsf V\), and
\begin{align*}
 I+\mathsf V B&=(I+\mathsf V p)(I+d'W),\\
 B(I+\mathsf V B)^{-1}
 &=\big[p+(I-pd')W(I+d'W)^{-1}\big](I+\mathsf V p)^{-1},\\
 I-pd'&=(I+\mathsf V p)^{-1},\qquad
 W(I+d'W)^{-1}=W-W\mathcal M W .
\end{align*}
The term \(p(I+\mathsf V p)^{-1}\) is diagonal. Multiplying
the remaining two outer factors on surviving indices by
\(\sqrt{A_i^+}/\sqrt{A_i}\) gives \(\upsilon_i^+\) and hence
\eqref{ordinary:joint}.

For \(a_i=T\sum_j|W_{ij}|^2 l_j\), we have
\begin{equation}\label{ordinary:mass}
 a_i\le \ct\rho,\qquad
 \|T l^{1/2} W\|\le \ct\sqrt\rho,\qquad
 \mathcal M=T l^{1/2} \mathsf C_1 l^{1/2},\quad \|\mathsf C_1\|\le \ct .
\end{equation}
Indeed
\begin{align*}
 a_i&\le r_i+\ct\rho T\sum_j |W_{ij}|^2\le\ct\rho,\\
 \|T l^{1/2} W\|&\le T\|\ind_S W\|
        +\ct\sqrt\rho\,T\|W\|
       \le\ct(\sqrt\eta+\sqrt\rho).
\end{align*}
Write \(\diag(d_i)=T l^{1/2}\mathsf C_2 l^{1/2}\)
with \(\mathsf C_2\) diagonal, setting its entries to zero
where \(l_i=0\). By \eqref{ordinary:joint},
\(|d_i|\le\ct T l_i\), so \(\|\mathsf C_2\|\le\ct\). Factoring
through \(l^{1/2}\) gives
\[
 \mathsf C_1=(I+\mathsf C_2 T l^{1/2} W l^{1/2})^{-1}\mathsf C_2,
 \qquad
 \|\mathsf C_2 T l^{1/2} W l^{1/2}\|\le\ct\sqrt\rho<1/2 .
\]
Here \(\|l\|\le1\) for large \(d\). These estimates persist under
spatial conjugations up to \(32\gamma\). By
\(\|(Wl^{1/2})_{i,:}\|_2=\sqrt{a_i/T}\) and \eqref{ordinary:mass},
\begin{equation}\label{ordinary:middle}
 |(W\mathcal M W)_{ij}|\le \ct\sqrt{a_i a_j},\qquad
 T\|(W\mathcal M W)_{i,:}\|_2^2\le \ct\rho a_i .
\end{equation}
Under the conjugations, \(a_i\) in the row estimate can be replaced
by \(T\sum_j e^{2|v|\dist(i,j)}|W_{ij}|^2 l_j\le \ct\rho\).
The remaining change in \eqref{ordinary:joint} is the sum of
\((\Upsilon-\mathsf D_0)W\Upsilon\) and \(\mathsf D_0W(\Upsilon-\mathsf D_0)\), with
\(|(\Upsilon-\mathsf D_0)_{ii}|\le \ct|x_i|\).
We conclude that
\begin{equation}\label{ordinary:weightedY}
 \|Y\|_{\max}+\sup_i
  \left(T\sum_j e^{32\gamma\dist(i,j)}|Y_{ij}|^2\right)^{1/2}
              \le \ct\rho .
\end{equation}
For the row estimate, choose \(\phi(j)=-\dist(i,j)\) and
\(v=16\gamma\) in the conjugation. These bounds also hold for
\(\widetilde Y=-\off[\mathsf D_0W\mathcal M W \mathsf D_0]\), the change after
factoring out the two new endpoint multipliers.

\paragraph{Compatibility with admission.}
In an actual batch the tests of Section~\ref{sec:early} or
Section~\ref{sec:admit} use the previously approved groups,
including earlier approvals in the current batch. The true
signs on the proposed union are known by rule~(i) following
\eqref{marks:recipients}. Each approval certifies the new
union, and a veto preserves the old certificate. Hence at the end
the certified support is precisely the former permanent set
enlarged by \(S\), even if the last decision was a veto.

For that union the exact reset satisfies \eqref{admit:y}, with
the enlarged compact bounds of \eqref{ordinary:small}. On \(S\)
this uses \(t_i=T_m\) in \eqref{algebra:coords} and a cavity taken
from the temporary state. On \(F\) the old temporary \(t_i\ge qT\)
and the physical value are retained. On \(J_0\) the report is
unchanged from the temporary state and the new cavity is in the
same enlarged region. Previously frozen sites and earlier permanent
installations have not moved. Pure freezing at the ensuing tests
also preserves these physical conditions. Thus
Theorem~\ref{admit:physical} applies again to the resulting
state. In hypothetical trials, the invertibility and spatial
bounds in this subsection followed from the common temporary
state before admission of the proposed union.

\subsection{Sums over all possible ordinary hits}

All single-site trials in this subsection start at the same state.
Use the superscript \(z\) on the quantities in the preceding subsection
for the trial installing \(S_z\) after the single temporary hit at
\(z\). Thus \(W^z\) is the temporary matrix and \(W\) without a
superscript is again the common old one. Put \(\mathsf D_z=\ind_{J\setminus S_z}\).
Let \(Z^z\) be the real symmetric change of \(P\) on the retained
pairs, or the real symmetric change of \(\Re\mathcal P\) there,
extended by zero elsewhere. In the complex case the same bounds
below for signed sums and Euclidean norms apply also before taking
real parts.

\begin{lemma}[Uniform sums for the additional change]\label{ordinary:sums}
For all \(|b_z|\le1\), every vector \(f\), and either choice of
kernel,
\begin{align}
 \sup_i\Sigma_T |\zeta_i^z|&\le \ct H_*,
                         \label{ordinary:sumq}\\
 \sup_{i,j}\Sigma_T |Y^z_{ij}|
   +\sup_i\sqrt T\left\|\Sigma_T b_z Y^z_{i,:}\right\|_2
     &\le \ct H_*,
 \qquad \sup_i\Sigma_T T\|Y^z_{i,:}\|_2^2\le \ct\rho H_*,
                         \label{ordinary:sumY}\\
 \sup_z\|Z^z\|\le \ct\rho,\quad
 \left\|\Sigma_T b_z Z^z\right\|&\le \ct H_*,
 \qquad\Sigma_T\|Z^z f\|^2\le \ct\rho H_*\|f\|^2 .
                         \label{ordinary:sumZ}
\end{align}
The estimates in \eqref{ordinary:sumY} hold for
\(\widetilde Y^z\) as well. For \(Y_*^z=Y^z\) or \(\widetilde Y^z\),
\begin{equation}\label{ordinary:sum4}
 \sup_i\Sigma_T T^{1/2}\sum_j
    \left|\,|W^z_{ij}+(Y_*^z)_{ij}|^4-|W^z_{ij}|^4\,\right|
                                         \le \ct T^{-1/2} H_*.
\end{equation}
In particular these are sums with the weight \(T\) per candidate,
without any factor for its selection probability.
\end{lemma}

\begin{proof}
First return every equation \eqref{ordinary:fixed} to the same
operator \(I-\Pi\) of the old state. Let \(H_{\mathrm{sum}}=\sup_i\Sigma_T|\zeta_i^z|\)
and \(N^z=\widehat W^z-\mathsf D_z W \mathsf D_z\), extending
\(\widehat W^z\) by zero. With \(b_i^z=T\|N^z_{i,:}\|_2^2\),
we obtain from \eqref{ordinary:suminput} and \eqref{ordinary:K}
\[
 b_i^z\le \ct(\delta_i^z+\eta r_i^z),\qquad
                       \sup_i\Sigma_T b_i^z\le \ct.
\]
Where \(\zeta_j^z\ne0\) the old and temporary \(t_j\) agree.
In a fixed row \(i\), the contribution to
\(\Sigma_T|((\widehat\Pi^z-\Pi)\zeta^z)_i|\)
from trials with \(i\notin S_z\) is at most
\begin{align*}
  \ct\Sigma_T\left[
    \sqrt{b_i^z}
      \left(\sum_j T|W_{ij}|^2|\zeta_j^z|^2\right)^{1/2}
      +\rho b_i^z\right]
          &\le \ct(\sqrt{\rho H_{\mathrm{sum}}}+\rho).
\end{align*}
Indeed \(|\zeta_j^z|^2\le \ct\rho |\zeta_j^z|\), so by Fubini for the
finite sums,
\[
 \Sigma_T\sum_j T|W_{ij}|^2 |\zeta_j^z|^2
       \le \ct\rho H_{\mathrm{sum}} T\sum_j|W_{ij}|^2\le\ct\rho H_{\mathrm{sum}} .
\]
Cauchy--Schwarz first in \(j\) and then in \(z\) proves the bound
for the mixed term.
Equation \eqref{ordinary:nonlinear} gives
\(\Sigma_T|\mathcal E_i(\zeta^z)|\le \ct(\rho H_{\mathrm{sum}}+\rho^2)\) on these
rows, using \(|\widehat W^z|^2\le2|W|^2+2|N^z|^2\) entrywise.
The source \(\mathfrak e_i^z\) has absolute sum at most \(\ct\eta\) by the
bound on \(\Sigma_T r_i^z\). On an omitted row \(i\in S_z\), the
right side of the equation for \((I-\Pi)\zeta^z\) is
\(-(\Pi \zeta^z)_i\), of modulus at most \(\ct\rho\). Its total cost is
\(\ct\rho Tm_1\) by the incoming multiplicity in \eqref{ordinary:group}. The common inverse has
absolute row sums at most \(L_g\). It follows that
\[
 H_{\mathrm{sum}}\le \ct L_g(\eta+\rho+\sqrt{\rho H_{\mathrm{sum}}}+\rho H_{\mathrm{sum}}).
\]
Use \(L_g\rho=o(1)\) and
\(\ct L_g\sqrt{\rho H_{\mathrm{sum}}}\le H_{\mathrm{sum}}/4+\ct^2 L_g^2\rho\).
Since \(L_g^2\rho=H_*\), this proves \eqref{ordinary:sumq}.

Use \(l^z,a_i^z\) from \eqref{ordinary:joint}--\eqref{ordinary:mass}.
The consequences required for the middle factor are
\begin{align}
 \sup_i\Sigma_T(l_i^z+a_i^z)&\le \ct H_*,
   &\Sigma_T\|T(l^z)^{1/2}W^z f\|^2&\le \ct H_* \|f\|^2 .
 \label{ordinary:cost}
\end{align}
For \(l_i^z\) use \eqref{ordinary:sumq} and \eqref{ordinary:group}.
For the part of \(a_i^z\) from \(S_z\), use \(\Sigma_T r_i^z\).
The other part is bounded by
\[
 2\sum_j T |W_{ij}|^2\Sigma_T|x_j^z|+\ct\rho \Sigma_T \delta_i^z .
\]
For the vector bound on the groups use the last inequality of
\eqref{ordinary:suminput}. Away from the groups the two terms
after writing \(W^z=W+(\delta_z W)\) cost at most
\[
 2\sum_i |(TWf)_i|^2\Sigma_T |x_i^z|
       + \ct\rho\Sigma_T\|T (\delta_z W) f\|^2.
\]
This proves \eqref{ordinary:cost}. The vector estimate also holds
with \(f\) on the left replaced by either \(\Upsilon^z f\) or
\(\mathsf D_z f\). Indeed
\begin{align*}
 \Sigma_T(\|(\Upsilon^z-I)f\|^2+\|(\mathsf D_z-I)f\|^2)
 &\le\ct\sum_i |f_i|^2
     \Sigma_T\big(\ind_{S_z}(i)+|x_i^z|^2\big)
 \le\ct(\eta+\rho H_*)\|f\|^2
\end{align*}
and \(\|T(l^z)^{1/2}W^z\|\le\ct\sqrt\rho\) by \eqref{ordinary:mass}.

Consider the middle term \(\Upsilon^z W^z\mathcal M^z W^z \Upsilon^z\)
in \eqref{ordinary:joint}. By \eqref{ordinary:middle} its entry
at \(i,j\) is bounded by \(\ct\sqrt{a_i^z a_j^z}\), and the
squared norm of row \(i\) multiplied by \(T\) is at most
\(\ct\rho a_i^z\). These bounds and \eqref{ordinary:cost} give the
entrywise sum and the sum of the row squares. For the signed
sum of the rows, test against \(f\). Its modulus after multiplication
by \(\sqrt T\) is at most
\[
   \ct\Sigma_T\sqrt{a_i^z}\,\|T(l^z)^{1/2}W^z \Upsilon^z f\|
                                   \le \ct H_* \|f\| .
\]
Dropping the diagonal costs at most the already proved entrywise
bound. With \(\mathsf D_z\) on both sides the same argument gives all the
assertions about \(\widetilde Y^z\) in \eqref{ordinary:sumY}.

For the endpoint terms put \(B_z'=\Upsilon^z-\mathsf D_z\). The term
\(B_z' W^z \Upsilon^z\) has row norm after multiplication by \(\sqrt T\)
and maximum entry in row \(i\) both at most \(\ct|x_i^z|\).
For \(\mathsf D_z W^z B_z'\) the entrywise bound uses \(|x_j^z|\).
The squared row norm multiplied by \(T\) is at most
\(\ct\rho a_i^z\). For its signed row sum, the common \(W\) part
tested against a unit \(f\) costs at most
\[
 \ct\sqrt T\sum_j |W_{ij}|\,|f_j|\Sigma_T|x_j^z|
                       \le \ct H_* .
\]
For the part with \(\delta_z W\), use \(\|f\|=1\) and
\eqref{ordinary:suminput} to obtain
\[
 \Sigma_T\sqrt{\delta_i^z}\|B_z'f\|
 \le\ct\Big(\sum_j |f_j|^2\Sigma_T |x_j^z|^2\Big)^{1/2}
 \le\ct'\sqrt{\rho H_*}\le\ct' H_* .
\]
The last two inequalities use \eqref{ordinary:sumq} and
\(\rho\le H_*\). This proves \eqref{ordinary:sumY}.

For \(Z^z\) the weights \(\sqrt{t_i t_j}\) on retained pairs
are the old ones, since \(z\in S_z\). Thus, using the zero
extension of \(Y^z\), the changes before taking real parts are
\[
 \sqrt{t_i t_j}
 \begin{cases}
  2\Re(\overline{W^z_{ij}}Y^z_{ij})+|Y^z_{ij}|^2 &\text{for }P,\\
  2W^z_{ij}Y^z_{ij}+(Y^z_{ij})^2 &\text{for }\mathcal P .
 \end{cases}
\]
Expand \(W^z=W+(\delta_z W)\). The terms linear in \(Y^z\) with common coefficient
\(W\) give an absolute row sum for the signed total bounded by
\(\ct\sqrt T\|W_{i,:}\|_2\sqrt T\|\Sigma_T b_z Y^z_{i,:}\|_2\).
For complex conjugates one can conjugate the coefficients
\(b_z\) as well. The mixed terms with \((\delta_z W)\) cost
\[
 \ct\Sigma_T\sqrt{\delta_i^z}\sqrt T\|Y^z_{i,:}\|_2
     \le\ct'\sqrt{\rho H_*}
\]
by \eqref{ordinary:suminput} and \eqref{ordinary:sumY}. The terms
quadratic in \(Y^z\) cost at most \(\ct\rho H_*\).
Symmetry gives the same column bound. The one-trial
estimate follows directly from \eqref{ordinary:weightedY} and
\eqref{ordinary:basic}. For the last estimate in
\eqref{ordinary:sumZ}, row Cauchy--Schwarz yields
\[
             |(Z^z f)_i|^2\le \ct \sum_j T |Y^z_{ij}|^2 |f_j|^2 .
\]
Sum in \(i,z\) and use symmetry and \eqref{ordinary:sumY}.

For the fourth powers, write \(u=(Y_*^z)_{ij}\). The entries
of \(W,W^z\) and \(Y_*^z\) are bounded, so the mean value
inequality, first for the fourth power and then for the cube, gives
\begin{align*}
 \big|\,|W^z_{ij}+u|^4-|W^z_{ij}|^4\,\big|
 &\le \ct\big(|W^z_{ij}|^3|u|+|u|^2\big)\\
 &\le \ct'\big(|W_{ij}|^3|u|+|(\delta_z W)_{ij}u|+|u|^2\big).
\end{align*}
Summing the first term by \eqref{ordinary:sumY} costs at most
\(\ct H_*\sqrt T\sum_j |W_{ij}|^3\le\ct T^{-1/2}H_*\).
By \eqref{ordinary:suminput}, \eqref{ordinary:sumY} and
Cauchy--Schwarz, the last two terms cost at most
\[
  \ct T^{-1/2}\left\{\Sigma_T\sqrt{\delta_i^z}
        \sqrt T\|(Y_*^z)_{i,:}\|_2 +\Sigma_T T\|(Y_*^z)_{i,:}\|_2^2\right\}
 \le\ct' T^{-1/2}(\sqrt{\rho H_*}+\rho H_*)\le\ct'' T^{-1/2}H_* .
\]
This proves \eqref{ordinary:sum4}.
\end{proof}

\subsection{Locality of the second correction}

In the notation of Section~\ref{update:state}, let
\(\mathcal A_v(M')=|M'|_v\) denote the weighted absolute row
and column norm. The cutoff \(D_T\) will suffice even for trials
without an admission certificate.

\begin{lemma}[Separation of decisions]\label{ordinary:patch}
Let \(Z\) be the correction to the temporary kernel in a whole
batch, using the extension on \(J\) described above. This may be
the correction to \(P\), to \(\mathcal P\), or to \(\Re\mathcal P\).
Write \(H_z^+\) for the indicator of selection as an ordinary site
and of a hit there, and \(\chi_z\) for the indicator of its approval.
Let \(P_z^D\) be the coordinate projection onto \(Q_{D_T}(z)\).
Uniformly in the choices,
\begin{align}
 \mathcal A_{\gamma}(Z)&\le \ct\rho, \label{ordinary:zweight}\\
 \mathcal A_{\gamma}\left(
    Z-\sum_z H_z^+\chi_z P_z^D Z^z P_z^D\right)
       &\le \epsilon_T,\qquad \epsilon_T=e^{-c/\sqrt T},
                                               \label{ordinary:zpatch}\\
 \mathcal A_{\gamma}\left(
       \sum_z |Z^z-P_z^D Z^z P_z^D|\right)&\le\epsilon_T.
                                               \label{ordinary:ztail}
\end{align}
The last sum ranges over all potential ordinary sites. Moduli in it
are entrywise. The matching statements
\eqref{ordinary:zpatch}--\eqref{ordinary:ztail} hold also for \(Y\)
and \(\widetilde Y\), and for the diagonal changes of cavity and
the logarithms of the new endpoint factors on surviving sites,
extended by zero. For each of these quantities \(Z^z\) is then
replaced by its corresponding single-hit value. If the temporary
matching errors are at most \(e^{-cT^{-2}}\), the conclusion holds
with \(\epsilon_T=e^{-T^{-3/2}}\).
\end{lemma}

\begin{proof}
The first bound follows from \eqref{ordinary:weightedY} and the
weighted Euclidean row bounds for the temporary \(W\). In a row
the kernel difference is bounded in modulus by
\[
 \ct T\sum_j e^{\gamma\dist(i,j)}
            (2|W_{ij}|+|Y_{ij}|)|Y_{ij}|,
\]
where \(W\) denotes the joint temporary state. Use Cauchy--Schwarz
and symmetry. The bound holds with \(8\gamma\) in place of \(\gamma\).

To estimate the effect of distant changes we allow a factor
\(T^{-\ct d^3}\), uniformly in the number of observations.
Since \(\dist\ge\dist_1/d\), a product of geometric series gives
\begin{equation}\label{ordinary:volume}
 \sup_i\sum_j e^{-\gamma\dist(i,j)}
 \le\left(1+2\sum_{k\ge1}e^{-\gamma k/d}\right)^d
 \le (\ct d/\gamma)^d\le T^{-\ct d^3}.
\end{equation}
If \(M'\) has operator norm at most \(\ct/T\) under the
conjugations \(e^{v\phi}\), \(|v|\le16\gamma\), then
\[
 \sum_j e^{8\gamma\dist(i,j)}|M'_{ij}|
 \le\Big(\sum_j e^{-16\gamma\dist(i,j)}\Big)^{1/2}
   \Big(\sum_j e^{32\gamma\dist(i,j)}|M'_{ij}|^2\Big)^{1/2}
 \le T^{-\ct' d^3}.
\]
Here the last factor uses \(\phi(j)=-\dist(i,j)\), \(v=16\gamma\).
Transposition gives the column bound, so
\(\mathcal A_{8\gamma}(M')\le T^{-\ct' d^3}\).

This applies to \(W,\widehat B\), the reduced inverse
\((I+d_S W_{SS})^{-1}\) in \eqref{ordinary:woodbury} and the
inverses in \eqref{ordinary:fixed} and \eqref{ordinary:joint}
on \(\|\zeta\|_\infty\le\ct_0\rho\). In fact the conjugated product
subtracted from the identity in \eqref{ordinary:fixed} has norm
\(O(\rho)\). In \eqref{ordinary:joint} the perturbation of the
identity has norm \(O(\sqrt\rho)\) by \eqref{ordinary:mass}
and \(|d_i|\le\ct T l_i\). We insert coordinate projections and use
the identity outside each restricted block. This gives estimates
on a common space, uniform in particular in the omitted coordinate
\(i\) of \eqref{ordinary:fixed}.

The formula for \(Y\) is a sum of products, each with a factor
\(\diag(d_i)\) or \(\Upsilon-\mathsf D_0\). Both factors have entries bounded by
\(\ct e^{-16\gamma\dist(i,S)}\) by \eqref{ordinary:qdecay}.
To put \(e^{4\gamma\dist(i,S)}\) on row \(i\), move it along
the product to such a factor. The cost is bounded by the product
of \(e^{4\gamma\dist}\) along the intervening matrix indices.
We can simultaneously use \(e^{4\gamma\dist(i,j)}\) between the
two ends. Submultiplicativity at \(8\gamma\) now gives
\begin{equation}\label{ordinary:anchor}
 \sum_j e^{4\gamma\dist(i,j)}|Y_{ij}|
   \le T^{-\ct d^3}e^{-4\gamma\dist(i,S)} .
\end{equation}
The same is true for columns, for \(\widetilde Y,Z\), and for the
diagonal changes in the statement. These changes are identically
zero when \(S\) is empty. Entries that leave the retained block
are zero in all these differences. For the kernel bounds one uses
the uniform entry bounds on both old and new \(W\).
For a single trial we may replace \(\dist(i,S)\) by \(\dist(i,z)\)
at cost \(e^{4\gamma R_T}\le2\). Whenever \(i\) or \(j\) lies
outside \(Q_{D_T}(z)\), \(\dist(i,z)+\dist(i,j)>D_T\).
Thus, for example,
\[
 \sup_i\sum_{z,j}e^{\gamma\dist(i,j)}
       |(Z^z-P_z^D Z^z P_z^D)_{ij}|
 \le T^{-\ct d^3}e^{-2\gamma D_T}
       \sup_i\sum_z e^{-\gamma\dist(i,z)} .
\]
This yields \eqref{ordinary:ztail} by \eqref{ordinary:volume}
and \(\gamma D_T\ge T^{-d^2}\), before any operator norm or
random selection is used.

We next compare the actual solution of \eqref{ordinary:fixed} to
the function \(\zeta^\flat\) which equals \(\zeta^z\) in
\(Q_{D_T/4}(z)\) for every approved hit and is zero elsewhere.
Round noninteger ball radii down. These balls are disjoint and
\(\|\zeta^\flat\|_\infty\le \ct_0\rho\). We use the following elementary
local comparison. Suppose the inputs to a fixed finite product
have \(\mathcal A_{8\gamma}\le T^{-\ct d^3}\) in two calculations
and their absolute row differences on a region \(B\) are at most
\(\delta\). On rows at distance at least \(h\) from the exterior
of \(B\), the difference of the products has absolute row sum at
most
\[
             T^{-\ct' d^3}(\delta+e^{-8\gamma h}).
\]
Telescope the product. Before the changed factor, paths reaching
a row outside \(B\) have accumulated distance at least \(h\),
so the exponential weight pays their contribution. The other
paths use the bound \(\delta\) on the changed factor. For an
inverse use \(A^{-1}-B^{-1}=A^{-1}(B-A)B^{-1}\), with the same
argument on the extra factors. Diagonal projections and restrictions
are ordinary factors here. The local scalar operations in
\eqref{ordinary:fixed} and \eqref{ordinary:joint} are Lipschitz
with cost at most \(\ct T^{-\ct}\) in the indicated inputs.
In particular \(|p|+|A|\le \ct/T\) and
\(\partial_\kappa p=-b/k^2=-b A/R_i\), so no contrast factor
enters a comparison of the temporary coordinates.

Fix an approved hit \(z\). In \(Q_{D_T}(z)\) the local groups
and the retained projection agree with the single-hit calculation,
since all other selected sites have distance at least \(96L_T\)
from \(z\).
The temporary inputs agree there up to the errors in
Lemma~\ref{ordinary:input}. Moreover \(\zeta^\flat\) and \(\zeta^z\)
agree there up to \(\ct e^{-c\gamma D_T}\) by
\eqref{ordinary:qdecay}. Applying the local comparison
first to the reduced expression for \(K_S\) in
\eqref{ordinary:woodbury} and then to \eqref{ordinary:fixed}
bounds the residual of \(\zeta^\flat\) in the latter equation
on \(Q_{D_T/2}(z)\) by
\[
       T^{-\ct d^3}(\epsilon_{\mathrm{tmp}}+e^{-c'\gamma D_T}),
\]
where \(\epsilon_{\mathrm{tmp}}\) is the temporary matching error.
Only a fixed number of product and inverse comparisons is needed,
so the available distance \(D_T/2\) can be divided equally among
them. On rows outside all these half-radius balls the source
\(\mathfrak e_i\) is exponentially small by \eqref{ordinary:K}.
The product in \eqref{ordinary:fixed} first visits
\(\supp \zeta^\flat\) at distance at least \(D_T/4\), because the
first \(F_x\) vanishes away from that support. The same residual
bound follows. On omitted rows both sides are extended by zero.

By the bound \(2L_g\) for \((I-\widehat\Pi)^{-1}\) and the
Lipschitz constant \(1/2\) of the fixed-point map,
\[
   \|\zeta-\zeta^\flat\|_\infty
    \le 4 L_g T^{-\ct d^3}
         (\epsilon_{\mathrm{tmp}}+e^{-c'\gamma D_T}).
\]
Applying the local comparison once more in \eqref{ordinary:joint}
on \(Q_{D_T/4}(z)\) bounds the absolute row sums of the output
differences there. Truncating the trial at \(D_T\) costs at most
the tail in \eqref{ordinary:ztail}. Outside the smaller cubes
use \eqref{ordinary:anchor} and sum the single-trial tails by
\eqref{ordinary:volume}. Symmetry gives the column bounds.
Moreover the \(4\gamma\) norm of the sum of the truncated trials
is at most the largest individual \(4\gamma\) norm by disjointness.
Hence for any of the resulting errors \(E'\), H\"older's inequality
and \eqref{ordinary:anchor} give
\[
  \mathcal A_\gamma(E')\le
  \mathcal A_0(E')^{3/4}\mathcal A_{4\gamma}(E')^{1/4}
   \le T^{-\ct' d^3}
       (\epsilon_{\mathrm{tmp}}+e^{-c'\gamma D_T})^{3/4}.
\]
Since \(d^3\log(1/T)=o_d(T^{-1/2})\), this proves
\eqref{ordinary:zpatch} with the stated errors, including the
stronger version.
\end{proof}

\subsection{Signed matrix estimates with decisions after observation}

For either \(\mathcal H=P\) or \(\mathcal H=\mathcal P\)
write \(\mathcal H_{\mathrm{tmp}}\) for the temporary kernel and
\(\widetilde{\mathcal H}\) for the kernel after the second
correction, extended by the temporary entries on all omitted pairs.
Use \(\Gamma_Q\) of \eqref{algebra:gamma}, with its full diagonal,
where
\[
 Q_{ii}=
 \begin{cases}q& i\text{ selected for an ordinary query},\\
               1&\text{otherwise}.\end{cases}
\]
Information queries leave \(Q\) unchanged. Let \(\mathfrak r\)
denote the identity on the real kernel and the Hermitian real part
on the complex kernel. The two errors are
\begin{equation}\label{ordinary:X}
\begin{aligned}
 \mathcal X_0&=\mathfrak r\{\mathcal H_{\mathrm{tmp}}-\Gamma_Q(\mathcal H)\},\\
 \mathcal X&=\mathfrak r\{\widetilde{\mathcal H}-\Gamma_Q(\mathcal H)\}
        =\mathcal X_0+Z .
\end{aligned}
\end{equation}
Thus the deterministic change
\(\mathfrak r\{\Gamma_Q(\mathcal H)-\mathcal H\}\) is exactly the
one used by the temporary update.

\begin{proposition}\label{ordinary:matrix}
Under the hypotheses of Lemma~\ref{ordinary:input}, for every
ordinary candidate \(z\) there is a real symmetric temporary error
\(\mathcal X_{0,z}(I_z)\) supported on \(Q_{D_T}(z)\times Q_{D_T}(z)\)
such that
\begin{equation}\label{ordinary:temporaryX}
\begin{aligned}
 \sup_{z,I_z}\|\mathcal X_{0,z}\|&\le \ct T^{1/4}L_g,\\
 \left\|\sum_z b_z\E_z \mathcal X_{0,z}\right\|&\le \ct T^{1/4}L_g^2+\epsilon_T,\\
 \sum_z\E_z\|\mathcal X_{0,z} f\|^2&\le(\ct T^{1/4}+\epsilon_T)\|f\|^2 .
\end{aligned}
\end{equation}
Here \(|b_z|\le1\), and each \(\E_z\) uses any allowed law of the
current label conditional on selection, as in
\eqref{local:raw-law}. In each separated batch,
\(\|\mathcal X_0-\sum_{z\ {\mathrm{selected\ ordinary}}}\mathcal X_{0,z}\|\le\epsilon_T\).
The same estimates hold with \(\mathcal X\) in place of \(\mathcal X_0\) and
\begin{equation}\label{ordinary:trialX}
        \mathcal X_z(I_z,\chi_z)=\mathcal X_{0,z}(I_z)+I_z\chi_z P_z^D Z^z P_z^D
\end{equation}
for every assignment of approval decisions to the individual
answers. These conclusions also apply to any subset of candidates.

Moreover, for the entire batch or any list of local query cells,
even for arbitrary measurable and simultaneous decisions after
seeing the answers of the list, the error satisfies
\begin{equation}\label{ordinary:batch}
 \begin{aligned}
  \|\mathcal X\|&\le \ct T^{1/4}L_g,\\
  \|\E'\mathcal X\|&\le \ct p_*T^{1/4}L_g^2+\epsilon_T,\qquad
  \|\E'\mathcal X^2\|\le \ct p_*T^{1/4}+\epsilon_T .
 \end{aligned}
\end{equation}
Both mean bounds in particular hold with \(T^{1/8}\) in place of
\(T^{1/4}L_g^2\), since \(L_g\le T^{-1/64}\). For a list
one can take \(\mathcal X\) to be the sum of its selected
\eqref{ordinary:trialX}, or the exact trial on that list. The mean
bound controls either sign. For a list we condition on the past and possibly on earlier
separated lists, as in Section~\ref{sec:update}, and estimate only
the contribution from the current list. For the whole batch
we condition on the past alone and the decisions can use every
current answer.
\end{proposition}

\begin{proof}
Use the compressed single-site errors in Theorem~\ref{update:batch}
and take \(\mathfrak r\). Equation \eqref{update:kernel} and the
truncation estimate in that theorem give
\eqref{ordinary:temporaryX}. The temporary approximation follows
from \eqref{update:fit}. For the second correction
Lemma~\ref{ordinary:patch} gives the additional error, including
information hits, which remove rows without installing them.
By Lemma~\ref{ordinary:sums}, a single installation changes the
kernel by at most \(\ct\rho\) in norm. For fixed individual
decisions, the untruncated correction to the signed mean sum is
\[
        \ct\Sigma_T b'_z Z^z,\qquad
        b'_z=b_z\PP_z(I_z=1)\chi_z(1)/(\ct T),\qquad |b'_z|\le1 .
\]
This costs \(\ct H_*\), at most \(\ct T^{1/4}L_g^2\) since
\(H_*/L_g^2=\rho\le T^{.98}\). The sum of squared norms of the corrections
applied to \(f\) costs \(\ct\rho H_*\|f\|^2\) by the last bound of
\eqref{ordinary:sumZ}. In both sums the truncation costs only an
exponentially small error by \eqref{ordinary:ztail}. Indeed the
sum of the absolute matrix tails applied to \(|f|\) dominates the
absolute value of their signed sum on \(f\) and the coordinatewise
square root of their sum of squared outputs. Its operator norm
is bounded by the absolute row and column test. Use
\(\|(A+B)f\|^2\le2\|Af\|^2+2\|Bf\|^2\) and
\eqref{ordinary:budget} to obtain \eqref{ordinary:temporaryX} for
the new trials.

Consider now an arbitrary decision made using all the answers.
The matrices \(Z^z\) are fixed by the old history once the hit
at \(z\) is prescribed. The exclusion rule after \eqref{ordinary:jump}
determines all signs on \(S_z\) and the single-site computations use no
other answer. In each realization the selected truncated matrices
have disjoint supports. Hence their sum has norm at most the largest individual
norm and the squared norm of its output on \(f\) is the sum of
the squared output norms. In particular the installation part
alone satisfies
\begin{equation}\label{ordinary:batchZ}
 \|Z\|\le \ct\rho,\qquad
 \|\E' Z\|\le \ct p_* H_*+\epsilon_T,\qquad
 \|\E' Z^2\|\le \ct p_*\rho H_*+\epsilon_T .
\end{equation}
To prove \eqref{ordinary:batchZ}, first use the disjointness and
\eqref{ordinary:zpatch} for the norm. For the mean use
\[
 0\le\E'(H_z^+\chi_z)\le\E' H_z^+
   =\PP'(z\text{ selected})\PP'(I_z=1\mid z\text{ selected})
   \le\ct p_*T ,
\]
with the product taken as zero when the first probability vanishes.
For \(p_*>0\), take \(b_z=\E'(H_z^+\chi_z)/(\ct p_*T)\)
in \eqref{ordinary:sumZ}. For the second moment we have, with
\(Z_z^D=P_z^D Z^z P_z^D\),
\begin{align*}
 \E'\Big\|\sum_z H_z^+\chi_z Z_z^D f\Big\|^2
 &=\sum_z\E'(H_z^+\chi_z)\|Z_z^D f\|^2\\
 &\le\ct p_*\Sigma_T\|Z_z^D f\|^2
 \le(\ct' p_*\rho H_*+\epsilon_T)\|f\|^2
\end{align*}
by \eqref{ordinary:sumZ} and \eqref{ordinary:ztail}.
If \(p_*=0\) there are no selected sites in the list.
For \(\mathcal X_0\) the same disjointness gives the corresponding
bounds from \eqref{ordinary:temporaryX}, using the individual laws
given selection and the weights \(\PP'(z\text{ selected})/p_*\)
when \(p_*>0\). Finally,
\(\mathcal X^2\preceq 2\mathcal X_0^2+2Z^2\)
by symmetry. This proves \eqref{ordinary:batch} in view of
\eqref{ordinary:budget}. All matching errors are absorbed in
\(\epsilon_T\) by decreasing \(c\).
\end{proof}

\subsection{Compression and local choices}

In the real case \(\widetilde P\) is symmetric and entrywise
nonnegative by its definition on retained and omitted pairs.
By \eqref{ordinary:zweight} its operator norm is at most
\(1+\ct\rho\). Write \(J'\subseteq J_0\) for the set remaining
after any further pure compressions. For \(rI\le w'\le I\)
with \(r\ge c T^{2/31}\), one has
\begin{equation}\label{ordinary:window}
 I-\sqrt{I-w'}\,\widetilde P\sqrt{I-w'}\succeq(r/2)I .
\end{equation}
Indeed
\(1-(1-r)(1+\ct\rho)\ge r-\ct T^{.98}\ge r/2\).
On compression to \(J'\), the transform of the restricted matrix
is bounded above by the restriction of the transform, both
entrywise and in quadratic form. For the entrywise assertion
restrict the intermediate indices in the nonnegative series,
which converges by the preceding norm bound. The assertion on
quadratic forms follows from \eqref{windows:compress}.
The signed record \eqref{ordinary:X} stays on the old set \(J\).

For a longer time interval, fix the old diagonal \(w\) before
selection so that \(rI\le w\le Q\) for the allowed choices,
and let \(w'=wQ^{-1}\). Thus
\(rI\le w\le w'\le I\). Fix a region \(C\) and include the cells
meeting its \(10L_T\) enlargement, or any larger enlargement.
Use their slot choices and raw answers, setting \(Q_{ii}=1\)
outside the list. Consider all binary choices on
the ordinary hits of this list, without imposing a geometric test on
the trials. One choice matches the actual decisions on those hits.
For that choice the exact trial and actual extended kernel agree in
absolute row sums on \(C^{+4L_T}\) to error \(\epsilon_T\).
Indeed the temporary states have that agreement by
Lemma~\ref{ordinary:input} and their bounded entries, and the
corrections agree there by \eqref{ordinary:zpatch}. The weights
\(w'\) agree exactly there.

By \eqref{algebra:masses}, with the temporary coordinates
\(v_i=\sqrt{t_i}\varrho_i/\sqrt T\asymp1\) we have
\(P_{\mathrm{tmp}}v\le v\). Splitting at \(R_T\) and using
\eqref{ordinary:physical} gives
\[
 \frac1{v_i}\sum_j e^{\gamma\dist(i,j)}
      (P_{\mathrm{tmp}})_{ij}v_j
 \le e^{\gamma R_T}+\ct e^{-T^{-2}}
 \le 1+\ct' T^{d^2}.
\]
For \(\widetilde P\) the bound increases by at most \(\ct\rho\)
by \eqref{ordinary:zweight}, including in an exact trial. In
either order of multiplication by \(I-w'\) we obtain a relative
row bound of at most
\[
 (1-r)(1+\ct T^{d^2}+\ct\rho)\le1-r/2 .
\]
Using the triangle inequality for distances in the two Neumann
series and transposing for columns gives
\[
 \mathcal A_\gamma\big((I-(I-w')\widetilde P)^{-1}\big)
 +\mathcal A_\gamma\big((I-\widetilde P(I-w'))^{-1}\big)
 \le\ct/r .
\]
The two calculations may use different vectors \(v\), since
both are comparable to one. The inverse difference identity and
the product comparison in Lemma~\ref{ordinary:patch} now show
that the two values of \(\Gamma_{w'}(\widetilde P)\) on \(C\times C\)
agree in norm to error at most
\[
             \ct r^{-\ct}(\epsilon_T+e^{-\gamma L_T}) .
\]
For a fixed \(w'\), the exact identity for two inputs \(A,B\) is
\[
 \Gamma_{w'}(B)-\Gamma_{w'}(A)
 =\sqrt{w'}(I-B(I-w'))^{-1}(B-A)
         (I-(I-w')A)^{-1}\sqrt{w'} .
\]
Taking \(A\) to be the trial \(\widetilde P\) and replacing its
error by the sum of the truncated terms in \eqref{ordinary:trialX}
gives \(\|B-A\|\le\epsilon_T\). Since
\((1-r)\|B\|\le1-r/2+\epsilon_T\le1-r/3\), the change in the
transform costs at most \(6r^{-2}\epsilon_T\).
For the simple transform \(\Gamma_Q\) on the old kernels one
uses \(Q\ge qI\) and \(|\mathcal P|=P\), with the same proof.
All these errors have the form \(\epsilon_T\) after adjusting
constants. For example, the two conditions
\(T\le \ct\tau^{31/32}\) and \(r\ge c\tau^{1/16}\)
imply \(r\ge c'T^{2/31}\).

Let \(H\) be the actual Hermitian block on \(C\)
of the transform difference
\(\Gamma_{w'}(\widetilde P)-\Gamma_w(P)\), or of
\(\Re\widetilde{\mathcal P}\). Use the old set \(J\) for both.
Denote the local trials of this block by \(H^\chi\).
The possible vectors \(\chi\) are obtained by choosing approval
or refusal on each local ordinary hit. All signs needed for either
choice are determined by the local raw answers and the old state.
All these trials use the same temporary reports. A refusal and an
information hit still remove their groups in the equation for
the surviving cavities. The actual decisions on the list provide
one vector \(\chi_*\) for which \(\|H-H^{\chi_*}\|\le\epsilon_T\)
after adjusting \(c\). This vector itself need not be locally
measurable.

For a fixed Hermitian matrix \(A_0\) on the block, either sign and
\(s\ge0\), the min--max principle gives
\begin{equation}\label{ordinary:max}
  \Tr\exp(A_0\pm s H)
       \le e^{s\epsilon_T}\max_\chi\Tr\exp(A_0\pm s H^\chi).
\end{equation}
Indeed each ordered eigenvalue on the left before exponentiating
is at most its counterpart for \(\chi_*\) plus \(s\epsilon_T\).
The left side can also be replaced by the trace exponential of
a principal compression of the same exponent, by eigenvalue
interlacing. When recomputing a positive transform after deletion,
one may first use the quadratic form comparison following
\eqref{ordinary:window} for the upper sign. For the signed
record we keep the entire old block. Fix a deterministic rule for
ties. The maximizer on the right of \eqref{ordinary:max} is a
measurable decision on the local answers, so
Proposition~\ref{ordinary:matrix} applies to its input error.
For a product over separated lists we can now condition successively
on their raw data. This avoids a factor for the number of approval
vectors. Giving an earlier actual decision could reveal information
about an unprocessed list.

\subsection{Endpoint records and the fourth power of a row}

We use the products \(g_i,\gamma_i\) of Section~\ref{sec:update},
restarting the latter at the beginning of each layer. Denote their
values after the temporary observation by
\(g_i^\circ,\gamma_i^\circ\). Assume these products and their
reciprocals are bounded by fixed constants, including the change
in the current temporary step. Use \(g_i^+=\upsilon_i^+ g_i^\circ\),
\(\gamma_i^+=\upsilon_i^+\gamma_i^\circ\) on \(J_0\). Equation
\eqref{ordinary:joint} gives the exact additional increment
\begin{equation}\label{ordinary:divide}
 \frac{W^+_{ij}}{g_i^+g_j^+}
     -\frac{W^{\mathrm{tmp}}_{ij}}{g_i^\circ g_j^\circ}
       =\frac{\widetilde Y_{ij}}{g_i^\circ g_j^\circ}
                    \qquad(i,j\in J_0).
\end{equation}
The increments of the cavity and the logarithm of the endpoint
product have moduli bounded by \(\ct|\zeta_i|\), by
\eqref{ordinary:small} and the branch of \(\upsilon_i^+\) near one.
We extend all these additional increments by zero at omitted
endpoints.

With \(c_*=(500A)^{-1}\), the calculation after
\eqref{update:records} gives
\[
 \varpi_{ij}\le\ct T^{-c_*}\quad(\dist(i,j)\le2D_T),\qquad
 \varpi_{ij}\le\ct T^{-c_*}e^{\gamma\dist(i,j)/2}
\]
since \(12d^2s_0\le c_*\) and \(\gamma=T^{11d^2}\).
For a retained row \(i\), define the additional fourth-power
increment using the layer products \(\gamma^\circ\) by
\begin{equation}\label{ordinary:row4}
 U_{4,i}=T^{1/2}\sum_{j\in J}
  \frac{|W^{\mathrm{tmp}}_{ij}+\widetilde Y_{ij}|^4
                -|W^{\mathrm{tmp}}_{ij}|^4}{|\gamma_i^\circ \gamma_j^\circ|^4}.
\end{equation}
At removed rows take \(U_{4,i}=0\). The new row sum on the
surviving columns is bounded above by the temporary row sum plus
\(U_{4,i}\), since \(\widetilde Y\) was set to zero on the omitted
pairs. This accounts for the old contribution of a column that
leaves the active set.

\begin{proposition}[Scalar increments at installation]\label{ordinary:scalar}
Denote by \(V_{ij}\) the right side of \eqref{ordinary:divide}
multiplied by \(\varpi_{ij}\), with the zero extension.
Let \(V\) be \(V_{ij}\) or one of the additional cavity or logarithm
increments. Under the conditional law and trial choices of
Proposition~\ref{ordinary:matrix}, the following bounds hold
up to an additional \(\epsilon_T\) on each right side.
\begin{equation}\label{ordinary:scalar-cost}
\begin{aligned}
 |V|&\le \ct T^{-c_*}\rho,&
 \E'|V|&\le \ct p_*T^{-c_*}H_*,\\
 \E'|V|^2&\le \ct p_*T^{-2c_*}\rho H_* ,&
 \sum_j\E'|V_{ij}|^2&\le \ct p_* T^{-1-2c_*}\rho H_* ,\\
 |U_{4,i}|&\le \ct T^{-1/2}\rho,&
 \E'(|U_{4,i}|+U_{4,i}^2)&\le \ct p_*T^{-1/2}H_* .
\end{aligned}
\end{equation}
The row sum in the second line concerns the pair record. The bounds
on absolute values also hold with a nonnegative upper bound computed
from the local raw answers in place of the modulus.
\end{proposition}

\begin{proof}
For a fixed \(i\), at most one selected center \(z\) has
\(i\in Q_{D_T}(z)\). Denote this membership by \(i\in Q_z\).
By \eqref{ordinary:divide} and Lemma~\ref{ordinary:patch},
\[
 |V_{ij}|\le
  \ct T^{-c_*}\sum_z H_z^+\ind_{Q_z}(i)\ind_{Q_z}(j)
                   |\widetilde Y^z_{ij}|
  +\ct T^{-c_*}\epsilon_T e^{-\gamma\dist(i,j)/2}.
\]
The first term allows every ordinary hit to be approved. The last
term bounds the matching error using \(\mathcal A_\gamma\).
Its absolute row sum is at most \(\epsilon_T\) after decreasing
\(c\), by \eqref{ordinary:volume} with \(\gamma/2\).
Thus \eqref{ordinary:weightedY} bounds the maximum, and
\(\E'H_z^+\le\ct p_*T\) gives
\begin{align*}
 \E'|V_{ij}|&\le\ct p_* T^{-c_*}\Sigma_T|\widetilde Y^z_{ij}|
                           +\epsilon_T
          \le\ct' p_* T^{-c_*}H_*+\epsilon_T ,\\
 \sum_j\E'|V_{ij}|^2
  &\le\ct p_* T^{-2c_*}\Sigma_T\|\widetilde Y^z_{i,:}\|_2^2
                           +\epsilon_T
          \le\ct' p_* T^{-1-2c_*}\rho H_*+\epsilon_T .
\end{align*}
The second line uses uniqueness at \(i\) before taking expectations,
and both lines use \eqref{ordinary:sumY}. The corresponding local
upper bound for a cavity or logarithm increment is
\(\ct\sum_z H_z^+\ind_{Q_z}(i)|\zeta_i^z|+\epsilon_T\), with
maximum \(\ct\rho+\epsilon_T\) and mean at most
\(\ct p_*H_*+\epsilon_T\) by \eqref{ordinary:small} and
\eqref{ordinary:sumq}. Multiplying each first absolute moment by
the corresponding maximum gives the pointwise second moment.

For bounded complex \(a,b\),
\[
 \big|\,|a+b|^4-|a|^4\,\big|
            \le \ct(|a|\,|b|+|b|^2)
                  \quad (|a|+|b|\le \ct'),
\]
so \eqref{ordinary:weightedY} gives
\[
 |U_{4,i}|\le\ct\sqrt T
   (\|W^{\mathrm{tmp}}_{i,:}\|_2+\|\widetilde Y_{i,:}\|_2)
            \|\widetilde Y_{i,:}\|_2
     \le\ct T^{-1/2}\rho .
\]
For its expectation, use the absolute values of the summands
inside the one relevant ball. By Lemma~\ref{ordinary:input} the
temporary joint row can be replaced there by the single-hit row
at a cost bounded by the matching error times a constant, since
the fourth power is Lipschitz on bounded sets. For the additional
change we use \eqref{ordinary:zpatch}--\eqref{ordinary:ztail}.
Outside the ball its absolute row sum is exponentially small.
Allowing approval and bounding the reciprocal products by a
constant therefore gives
\[
 |U_{4,i}|\le
 \ct\sum_z H_z^+\ind_{Q_z}(i)\sqrt T\sum_j
  \big|\,|W^z_{ij}+\widetilde Y^z_{ij}|^4-|W^z_{ij}|^4\,\big|
       +\epsilon_T .
\]
The right side has mean at most \(\ct p_*T^{-1/2}H_*+\epsilon_T\)
by \eqref{ordinary:sum4}. The row estimate above, applied to the
absolute summands of the single trial, bounds its maximum by
\(\ct T^{-1/2}\rho+\epsilon_T=o_d(1)\). This gives the second
moment bound without conditioning on an approval decision.
\end{proof}

\paragraph{Stopping and accumulation.}
In the temporary scalar records omit a cavity or logarithm
increment at a site nominated by an actual hit and omit a pair
increment if either endpoint is nominated. For the fourth power
omit the temporary increment only when the row site itself is
nominated. In particular keep the temporary fourth-power change
on columns about to be removed. This convention is justified by
the order of numerical operations and \eqref{ordinary:row4}.
The omitted endpoints have exited regardless of the admission
choice. An alarm using the new numerical data is processed only
after these records, so the first alarm-producing increment is
included.

Denote the omission event for a record by \(O\). In a local trial
we count nominations from its own list. For an endpoint at \(i\)
and a pair at distance at most \(4D_T\) from \(i\), the cells meeting
\(Q_{10L_T}(i)\) include every possible nominating center,
since \(S_z\subset Q_{R_T}(z)\). With at most two endpoints
in a record, \eqref{ordinary:group} gives
\[
 \PP'(O)\le 2m_1\sup_z\PP'(z\text{ selected and hit})
       \le\ct p_*Tm_1,
\]
including information queries. Before omission the temporary
changes of the cavities and logarithms are bounded by a constant
under the temporary estimates. Those of a weighted pair are at most
\(\ct T^{-c_*}\) by \eqref{ordinary:physical}, and those of the
fourth power at most \(\ct T^{-1/2}\) by \eqref{ordinary:basic}.
Hence for the temporary increment \(V_0\),
\[
 \big|\E'(V_0\ind_{O^c})-\E' V_0\big|\le\ct p_* T^{1/2}m_1,\qquad
 \E'|V_0\ind_{O^c}|^2\le\E'|V_0|^2 .
\]
Suppose that the estimate before omission is
\[
        |\E'V_0|+\E'|V_0|^2
                  \le \ct p_* T^{1/64}+\epsilon_T .
\]
Write \(V_1\) for the corresponding installation increment
and \(V_*=V_0\ind_{O^c}+V_1\). By \eqref{ordinary:scalar-cost},
\eqref{ordinary:budget} and \(2c_*<1/2\),
\begin{align*}
 |\E' V_*|+\E'|V_*|^2
 &\le |\E' V_0|+2\E'|V_0|^2
       +\ct p_*T^{1/2}m_1+\E'(|V_1|+2|V_1|^2)\\
 &\le\ct' p_*\big(T^{1/64}+T^{1/2-.00024}+T^{.95-1/2}\big)+\epsilon_T
 \le\ct''p_*T^{1/64}+\epsilon_T .
\end{align*}
For a one-sided test, replace the temporary increment by its
local trial as at the end of Section~\ref{sec:update}, make the
prescribed omissions and add the local absolute upper bound
from Proposition~\ref{ordinary:scalar} and the matching error.
The resulting upper bound is measurable from the old history and
the raw data of its own list.

For the pairs satisfying \eqref{update:cold}, the additional maximum
is \(o_d(d^{-96}T^{\beta s_0/d})\), since
\[
 d^{96}T^{-c_*-\beta s_0/d}\rho
   \le d^{96-A(.98-c_*-\beta s_0/d)}=o_d(1).
\]
The additional maximum in the fourth power is
\(O(T^{.48})=o_d(d^{-48})\), uniformly in the layer. By
Lemma~\ref{local:schedule}, matching errors over a layer sum to at most
\(T^{-\ct d^3}\exp(-c/\sqrt T)\le\exp(-c'/\sqrt T)\).
By \eqref{local:cost}, \(\sum_{\text{one layer}}p_*\le T^{-1/1000}\).
Hence the sum of the absolute values of the conditional means and
the conditional second moments per record along the stopped history
over \(S^2<T\le S\) is bounded by
\[
 \ct\sum_{S^2<T\le S}T^{1/64-1/1000}+\exp(-c''/\sqrt S)
 \le \ct_q S^{1/64-1/1000}+\exp(-c''/\sqrt S)
 \le S^{1/100}.
\]
For the installation increments alone the first absolute moments
sum to at most \(\ct_q S^{.4}\), since \(.45-1/1000>.4\).
These estimates include only ordinary operations. A change of the
potential at frozen sites in a protection step has its own cost.

\section{Directed cuts in the presence of earlier installations}
\label{sec:history}

The range of the positive kernel grows as the variance decreases.
A set of exceptional sites that is sparse when it first appears
need not be sparse on the range of a later kernel. We estimate
its effect in two stages. We first enlarge the set by a rule
depending only on the locations of the obstacles. The directed
graph in the cut estimate is then free to change. We next bound
the norm of the kernel on the enlarged set at its first use and
transport the bound through subsequent layers with coefficient
one at a change of layer.

\subsection{The exceptional starting points}

Fix the energy throughout. Subject to the input bounds, the estimates
are uniform in the period, the terminal index and the contrast. They
apply for any fixed \(1/2<q<1\) in \(T_n=d^{-A}q^n\), with \(q=3/4\)
in our construction. We use the lattice balls \(B_s\),
the coordinate cubes \(Q_s\) and the enlargement \(D^{+s}\) in
\(d_\infty\). Write \(\Pi_D=\diag(\ind_D)\) for coordinate
projection on \(D\). Retain the partition into \(k=k_{\mathrm{gr}}=10^5\)
groups of axes and \(p=a_{\mathrm{bl}}=201\) blocks in each group.
Recall \(R,R_D,r_{\mathrm{cut}}\) from \eqref{screen:radii}
and \eqref{early:radii} and the times \(\theta_j\) of
\eqref{pending:times}. In particular \(.0005 A_1>5R+3A+1000\)
by \eqref{bridge:countparams} and \(A_1>10^7 L_*\).
These times may be continued for indexing scales even when no
further physical operation is scheduled.

\paragraph{Scale hierarchy guide.}
We use boxes of side \(\ell_j\). The parameters
\(b_j^{\mathrm{del}}\) and \(\nu_j\) bound the numbers of
discarded children and of obstacles, respectively.
\[
  \ell_0=1,\qquad
  \ell_j=2^{\lceil 2\log_2(1/\theta_j)\rceil},\qquad
  b_j^{\mathrm{del}}=\theta_j^{-1.3},\qquad \nu_j=\theta_j^{-1.19}.
\]
Since \(q\theta_j^{d^4}<\theta_{j+1}\le\theta_j^{d^4}\),
for \(j\ge 1\) we have
\begin{equation}\label{history:scale}
  \ell_{j-1}^{d}\le\theta_j^{-.01},
  \qquad M_j:=\ell_j/\ell_{j-1}>\theta_j^{-1.5},
  \qquad \nu_j+2d b_j^{\mathrm{del}}<M_j.
\end{equation}
For \(j=1\) the first two bounds use \(\ell_0=1\). For
\(j>1\), \( \theta_j\le\theta_{j-1}^{d^4}\le d^{-A_1d^4}\), so
\[
 \ell_{j-1}^d\le 2^d\theta_j^{-2/d^3}\le\theta_j^{-.01},\qquad
 M_j\ge\tfrac12\theta_j^{-2+2/d^4}>\theta_j^{-1.5}.
\]
The last bound in \eqref{history:scale} follows from
\((1+2d)\theta_j^{.2}<1\).
For a fixed terminal time use the additional period conditions
that \(N\) be divisible by the largest
\(\ell_j\) reached, including \(\ell_0\), with
\(N/\max_j\ell_j>2T_m^{-4}\). These are compatible with Section~\ref{sec:update}.
Use aligned boxes at every scale with the same origin.

Consider an arbitrary set \(Y\) with active vertices \(J\cap Y\)
and terminals \(Y\setminus J\). A directed graph on \(Y\) has
nearest-neighbor arcs starting at active vertices. We require
the block property of Section~\ref{sec:cut}. At every active
vertex, each block contains an axis on which both outgoing
signs are available. Equivalently, for every prescription of one
sign on each axis of a block, at least one prescribed arc is
available. Indeed, if no axis has both signs, one can prescribe a
missing sign on each axis. At each reached level \(j\ge1\), let
the obstacle set \(\mathcal W_j\) satisfy
\begin{equation}\label{history:count}
  \sup_x|\mathcal W_j\cap Q_{4\ell_j}(x)|\le \nu_j,\qquad
  \mathcal W=\bigcup_j\mathcal W_j .
\end{equation}
The block property is imposed on the graph before removing these
obstacles. Arcs incident to \(\mathcal W\) may be formal.
We count only arcs whose two endpoints avoid \(\mathcal W\).
For \(F\subseteq J\cap Y\), let \(\partial_{\to}F\) consist of
the counted arcs from \(F\) to \(Y\setminus F\).

\begin{proposition}\label{history:cut}
There are monotone maps \(\mathcal E_j\) depending only on the partition
and the scales, with
\[
   \mathfrak X_j=\mathcal E_j(\mathcal W_j)\supset\mathcal W_j,\qquad
   \mathcal X_{\mathrm{hist}}=\bigcup_j \mathfrak X_j .
\]
For all graphs as above and \(F\subset J\cap Y\), \(|F|\le T^{-4}\),
\(T\ge T_m\), one has
\begin{equation}\label{history:boundary}
    |\partial_{\to}F|\ \ge\ k |F\setminus \mathcal X_{\mathrm{hist}}|^{1-1/k}.
\end{equation}
For any region \(\Omega\), if
\(v=|\mathcal W_j\cap \Omega^{+4\ell_j}|\), then
\begin{equation}\label{history:size}
  |\mathfrak X_j\cap\Omega|\le k\ell_{j-1}^{d}
                       \big(v+p v^{200/199}\big).
\end{equation}
In particular the right side is at most \(\theta_j^{-1.25}\) for
\(v\le \nu_j\). Adding obstacles at level \(j\) changes its envelope only
in the aligned full-dimensional \(\ell_j\)-boxes meeting the additions.
The other levels' envelopes stay unchanged.
\end{proposition}

\begin{proof}
For a set \(D\) in a product of \(u\ge2\) coordinate blocks,
let \(\pi_{-I}\) delete block \(I\). We will use the inequality
\[
             |D|^{u-1}\le\prod_{I=1}^u |\pi_{-I}D|
\]
proved in \eqref{history:projection}. For \(D=\varnothing\)
both sides vanish.

\paragraph{Directed paths inside a box.}
Fix one group and all coordinates outside it. Work within this
fiber, using only arcs in its directions. An aligned box in the
fiber is its intersection with an aligned full-dimensional box.
At each level we retain some of the original vertices as starting
points, called roots. A retained root has one of two certificates.
\begin{enumerate}[label=(\roman*)]
  \item It can reach a terminal by a directed path in its own box.
  A terminal uses a path of length zero.
  \item For every block of this group and every prescription of signs
  in that block it can follow a directed path inside its box and then
  cross by one prescribed arc to a retained root of the neighboring
  box of the same level.
\end{enumerate}
All paths avoid the obstacles through the current level. At level zero
every vertex is retained, since each singleton is either terminal or
has all the required exits by the graph hypothesis.

Pass from level \(j-1\) to \(j\). A parent box has \(M_j\) children
along each axis of the group. Delete each child meeting
\(\mathcal W_j\) within this fiber, including its terminals. The other
children keep their roots provisionally. Regard each certified exit of
a child as an arc to the root reached by that exit. One such exit for
each prescription suffices. An exit into a deleted child is blocked.
The arcs internal to a parent between undeleted children are now fixed.
For a provisional root \(x\) let \(\mathcal R(x)\) be all roots reachable
from it using these internal arcs, including \(x\) itself.

If \(\mathcal R(x)\) contains a root of type (i) at the previous level,
then \(x\) has a path to a terminal in the parent, and is retained.
Otherwise test whether for each block and prescription there is a
prescribed exit from some root in \(\mathcal R(x)\) to a currently
retained root of a neighboring parent. If a test fails, discard \(x\)
as a start and record a failing block and prescription. Repeat one
discard at a time in any order among the parents until no further test
fails. Discarding a start only changes eligibility as the target of
a cross-parent exit. It leaves the internal arcs and the sets
\(\mathcal R(x)\) fixed. Thus a path may use vertices discarded as starts.
These vertices are physically present. The procedure terminates on the
finite fiber, and concatenation gives both stated types of certificates.
Each constituent path stays in its source child until its last step.
This proves that it avoids the newly deleted children as well as the
earlier obstacles. The same property holds for the new paths in their
parent boxes.

\paragraph{Counting discarded children.}
In each parent identify the child coordinates with
\(\{1,\ldots,M_j\}^{v_0}\), where \(v_0\) is the group size.
Let \(D\) be its set of deleted child coordinates. For each block \(B\)
let \(F_B\) consist of the coordinates occupied by the full sets
\(\mathcal R(x)\) for starts already discarded in this parent with
witness block \(B\). Consider any step up to and including the first
one that could make \(|\bigcup_B F_B|>b_j^{\mathrm{del}}\)
in any parent. In the parent under consideration include the
current discard. All neighboring parents still satisfy the bound.

From a root in \(\mathcal R(x)\) use the previous level exits for the
failing prescription of \(x\) in block \(B\). No root of this reachable
set is of type (i) at the previous level. As long as a step stays inside
the parent and misses \(D\), its target is again in \(\mathcal R(x)\).
The signed sum of the \(B\)-coordinates of the children increases by one
per step. Thus a step must eventually hit a deleted child or exit the
parent. In the latter case, if the target child was undeleted, the target
root had already been discarded at the time \(x\) failed. Otherwise the
path would have furnished the required exit. The child coordinates outside
\(B\) stay fixed, including at an exit when expressed in the aligned
neighboring parent. A single \(Q_{4\ell_j}\) covers the parent
and its neighbors. The deleted children there account for at most
\(\nu_j\) possible transverse coordinates. Among undeleted
children of the neighboring parents the previously discarded
starts occupy at most \(2d b_j^{\mathrm{del}}\) children, since
each such start belongs to its own reachable set. Consequently
\begin{equation}\label{history:transverse}
   |\pi_{-B}F_B|\le \nu_j+2d b_j^{\mathrm{del}}<M_j .
\end{equation}

Fix the coordinates \(z\) on \(B\), and use \(F_{B,z}\) and \(D_z\)
for the sections on the complementary blocks. For every block \(I\ne B\)
we claim
\begin{equation}\label{history:section}
   \pi_{-I}F_{B,z}\subseteq \pi_{-I}D_z .
\end{equation}
Fix any nonempty fiber of \(F_{B,z}\) varying only \(I\).
By \eqref{history:transverse} it occupies fewer than \(M_j\) child
coordinates. On each axis in \(I\) choose a coordinate value absent
from this fiber. Among its occupied children take one minimizing the
sum of distances to those values. A witnessing root there belongs to
some \(\mathcal R(x)\) of the kind just considered. Apply its previous
level certificate in \(I\), directing each axis towards the absent
value. This exit cannot leave the parent. If it misses \(D\), its target
is in the same \(\mathcal R(x)\) and in the same fiber, at a strictly
smaller distance sum. This contradiction proves \eqref{history:section}.

For each section define the intersection of cylinders
\[
  C_{B,z}=\bigcap_{I\ne B}\pi_{-I}^{-1}(\pi_{-I}D_z).
\]
By \eqref{history:section}, \(F_{B,z}\subseteq C_{B,z}\).
Since \(\pi_{-I} C_{B,z}\subseteq\pi_{-I}D_z\) for every \(I\ne B\),
applying \eqref{history:projection} to the \(p-1\) remaining
blocks gives
\[
 |C_{B,z}|^{p-2}\le\prod_{I\ne B}|\pi_{-I}C_{B,z}|
                     \le |D_z|^{p-1}.
\]
In particular
\[
 \left|\bigcup_B F_B\right|
  \le\sum_B\sum_z |D_z|^{200/199}
 \le p|D|^{200/199}\le p\nu_j^{200/199}<b_j^{\mathrm{del}},
\]
because \(1.19(200/199)<1.3\). This rules out a first
violation in any parent and proves the bound through termination.

For each \(B,z\) fill the children with \(B\)-coordinates \(z\)
whose complementary coordinates lie in \(C_{B,z}\), and fill all
children in \(D\). Take the union over parents and fibers and
then over the \(k\) groups. This defines \(\mathcal E_j\) from
\(\mathcal W_j\) alone. The definition by cylinders is monotone.
Each fiber parent lies in an aligned full-dimensional parent, which gives
the locality assertion. For a fixed group the fiber parents partition
the lattice. Those meeting \(\Omega\) account for at most \(v\) deleted
children altogether. Each child has at most \(\ell_{j-1}^d\) sites.
Summing with the power \(200/199\) proves \eqref{history:size}.
The numerical consequence follows from \eqref{history:scale} and
\(.01+1.19(200/199)<1.21\), with room to absorb the factors
\(k\) and \(p\).

\paragraph{Counting arcs.}
Every group fiber meeting \(F\setminus\mathcal X_{\mathrm{hist}}\)
contains a root in that set still retained at the last level,
since each deleted or discarded start is in the corresponding
envelope. Follow a path to a terminal if available. Otherwise
repeatedly use all-positive exits
in one fixed block of the group. If no terminal is used, the sum of
box coordinates on this block increases by one modulo the number of
boxes per axis at each crossing. The path therefore visits at least
\(N/\max_j\ell_j>|F|\) different boxes. In either case it must leave
\(F\), along an available arc avoiding \(\mathcal W\). The case with
no positive levels uses the level-zero certificates. Distinct fibers
of a group and distinct groups give distinct arcs. The sum of the
projection sizes of \(F\setminus \mathcal X_{\mathrm{hist}}\) after deleting each of
the \(k\) groups is at least the right side of \eqref{history:boundary},
by \eqref{history:projection} and the arithmetic-geometric mean
inequality.
\end{proof}

\subsection{Transport through one layer}

The ordinary layer from \(T=T_n\) to \(qT\) begins after any
protection at \(T\). The active set can only decrease. We use
extension by zero for matrices on active sets unless another
extension is specified.

\begin{assumption}[Bounds at the exact states]\label{history:positive}
At the exact states used in the comparison, \(P\) is real
symmetric and entrywise nonnegative. These include the states
just before each batch, at the end of the ordinary layer and on
both sides of a protection operation. There is a vector \(v\) on \(J\) with \(c\le v_i\le \ct\)
and \(Pv\le v\). At scale \(T\) we require
\begin{equation}\label{history:row}
   \sup_i\|P e_i\|_2^2\le \ct T^{3/2},\qquad
   \sup_i\sum_{y\notin Q_{R(T)}(i)}P_{iy}\le T^2.
\end{equation}
Immediately before the first protection, require the same tail bound
at radius \(\lceil\theta_1^{-3}\rceil\).
\end{assumption}

For \eqref{algebra:kernels} we may take
\(v=(\sqrt{M_i})_{i\in J}\) by \eqref{algebra:masses}, and the required row
and tail estimates follow, respectively, from
\[
  \|P e_i\|^2\le T^2\sum_j |W_{ji}|^4\le\ct T^{3/2}
\]
when \(\sqrt T\sum_j |W_{ji}|^4\le\ct\), and from
\eqref{admit:tails}--\eqref{admit:active}. In particular, even a
tail of the form
\(T^{-\ct d^{35}}\exp(-cT^{-2}\lfloor d_\infty(i,y)/R(T)\rfloor)\)
suffices at \(R(T)\). The count on shell \(h\ge1\) costs at most
\((3(h+1)R(T))^d\), so the logarithm including the prefactor is
\(O(d^{35}\log(2/T)+d\log(h+1))\le chT^{-2}/2\).

Index the batches within this layer by \(b\), writing \(J_b\)
and \(P_b\) for the active set and its kernel just before batch
\(b\). The state just after the last batch is indexed by
\(\mathrm{end}\). A surviving site starts with variance \(T\)
and changes once to \(qT\). Thus if
\begin{equation}\label{history:virtual}
  w_i=qT/t_i,\qquad \mathsf A_b=\Gamma_w(P_b),\qquad
  \mathsf A_T=\Gamma_{qI}(P_{\mathrm{beg}}),
\end{equation}
then \(\mathsf A_{\mathrm{end}}=P_{\mathrm{end}}\).
The subscript \(T\) on \(\mathsf A_T\) denotes the beginning
of the layer. Here and in comparisons between layers, \(w_i\)
denotes a variance ratio. The optical weight \(\varrho_i\) enters
the vector in Assumption~\ref{history:positive}.

\begin{lemma}\label{history:weights}
Under Assumption~\ref{history:positive} the matrices
\(\mathsf A_b\) are symmetric, entrywise nonnegative
contractions. Uniformly in \(b\),
\begin{align}
  &qP_b\le \mathsf A_b\ \text{entrywise},\qquad
    \sup_i\sum_y(\mathsf A_b)_{iy}\le \ct_q,\qquad
    \sup_i\|\mathsf A_b e_i\|_2\le \ct_q T^{3/4},\label{history:rows}\\
  &\sup_i\sum_{y\notin Q_{R_\Gamma(T)}(i)}(\mathsf A_b)_{iy}\le \ct_q T^2,
                   \qquad R_\Gamma(T)=\lceil T^{-11d^2}\rceil.\label{history:tail}
\end{align}
For every set \(D\) one has
\begin{equation}\label{history:one}
   \|\mathsf A_T\Pi_D\|\le\|P_{\mathrm{beg}}\Pi_D\|.
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{algebra:composition} gives contraction, positivity and
\(\mathsf A_b\sqrt w\,v\le\sqrt w\,v\), which proves the row sum estimate.
The term without intermediate indices in the series for \(\mathsf A_b\)
dominates \(qP_b\) entrywise, and
\[
 \|\mathsf A_b e_i\|
   =\sqrt{w_i}\|\sqrt w\,(I-P_b(I-w))^{-1}P_b e_i\|
   \le q^{-1}\|P_b e_i\|.
\]
For the tail, weight each path of length \(h\) in the series by
\(v_{\mathrm{last}}/v_{\mathrm{first}}\). The associated transition weights
\(P_{iy}v_y/v_i\) have row sums at most one. Paths with \(h>T^{-1}\)
have total weight at most \(\sum_{h>T^{-1}}(1-q)^{h-1}\).
Shorter paths reaching beyond \(R_\Gamma(T)\) must use a step longer than
\(R(T)\), since \(T^{-1}R(T)<R_\Gamma(T)\). Their total weight is at most
\(\ct T^2\sum_{h\ge1}h(1-q)^{h-1}\) by \eqref{history:row}.
The endpoint weights are comparable to one. Finally the multiplier
\(q(I-(1-q)P_{\mathrm{beg}})^{-1}\) has norm at most one, proving
\eqref{history:one} with no loss at a change of layer.
\end{proof}

\subsection{The increment on the old active set}

Let \(P=P_b\) on \(J_b\). For the temporary variances \(t_i'\)
set \(Q_{ii}=t_i'/t_i\) there. Every selected active center,
including a hit, has \(Q_{ii}=q\). All other sites have
\(Q_{ii}=1\). With \(w'=wQ^{-1}\), write
\begin{equation}\label{history:temporary-input}
  P^\circ=\Gamma_Q(P),\qquad
  \widetilde P=P^\circ+\mathcal X,\qquad
  P_{b+1}=\Pi_{J_{b+1}}\widetilde P\Pi_{J_{b+1}} .
\end{equation}
In the actual batch \(\widetilde P\) is the nonnegative symmetric
extension in \eqref{ordinary:X}. On pairs involving sites removed
by a hit it retains the full temporary change. Pure removals after
the second correction are implemented by the last compression
in \eqref{history:temporary-input}.
The matrix to be recorded is
\begin{equation}\label{history:increment}
   E_b=\Gamma_{w'}(\widetilde P)-\Gamma_w(P)
           \quad\text{on }J_b,\qquad E_b=0\text{ on omitted pairs}.
\end{equation}
In the last convention a pair is omitted only if an index lies outside
\(J_b\). In particular the stored record is never projected again as
the active set decreases. A pure compression has \(E_b=0\).
For the actual extension the series in \(\Gamma_{w'}\) converges
by \eqref{ordinary:window}. Its entries are nonnegative. A path
surviving the compression also occurs in the series on \(J_b\).
Consequently
\begin{equation}\label{history:survive}
   (\mathsf A_{b+1})_{iy}\le (\mathsf A_b)_{iy}+(E_b)_{iy}\qquad(i,y\in J_{b+1}).
\end{equation}

We give the increment estimate with a variable lower bound for
the comparison weight. This permits comparisons extending beyond
the end of the current layer.

\begin{lemma}\label{history:temporary}
Let \(P\) be a fixed real symmetric contraction. Take a fixed
diagonal \(rI\le w\le I\) with \(r>0\) and a random diagonal \(Q\) with entries
in \(\{q,1\}\) and \(w\le Q\). Use
\eqref{history:temporary-input} and \eqref{history:increment},
with no positivity assumption on the trial extension, and put
\(w'=wQ^{-1}\). In the conditional law \(\E'\), assume
\(\PP'(Q_{ii}=q)\le p_*\le1\). For a real symmetric error \(\mathcal X\)
suppose \(\|\mathcal X\|\le r/2\) and, with \(1\le L_g\le T^{-1/64}\),
\(\epsilon=\exp(-c/\sqrt T)\),
\begin{align}
  \|\mathcal X\|&\le \ct T^{1/4}L_g,\label{history:trial1}\\
  \|\E' \mathcal X\|&\le \ct p_* T^{1/8}+\epsilon,\qquad
  \|\E' \mathcal X^2\|\le \ct p_* T^{1/4}+\epsilon .\label{history:trial2}
\end{align}
Then the increment exists and
\begin{equation}\label{history:general}
 \begin{aligned}
  \|E_b\|&\le\ct_q r^{-1}T^{1/4} L_g ,\\
  \|\E'E_b\|&\le\ct_q\big[r^{-1}(p_*T^{1/8}+\sqrt\epsilon)
                        +r^{-2}(p_*T^{1/4}+\epsilon)\big],\\
  \|\E'E_b^2\|&\le\ct_q r^{-2}(p_*T^{1/4}+\epsilon).
 \end{aligned}
\end{equation}
In particular for \(r=q\), with
\(\epsilon'=\exp(-c'/\sqrt T)\) and some \(c'>0\),
\begin{align}
  \|E_b\|&\le \ct_q T^{1/4}L_g,\label{history:jump}\\
  \|\E'E_b\|&\le \ct_q p_* T^{1/8}+\epsilon',\qquad
  \|\E'E_b^2\|\le \ct_q p_* T^{1/4}+\epsilon'.\label{history:noise}
\end{align}
The bounds are uniform over any family of choices for which
the assumptions hold with uniform constants.
\end{lemma}

\begin{proof}
Use \(L,U\) in \eqref{windows:LU} and let
\(D'=I-w'\). Since \(\|P^\circ\|\le1\) by
Lemma~\ref{windows:order}, we have
\[
  \|D'\|\,\|\widetilde P\|\le(1-r)(1+r/2)\le1-r/2 .
\]
Thus \(\mathsf R=\sqrt{D'}(I-\sqrt{D'}\widetilde P\sqrt{D'})^{-1}
\sqrt{D'}\) satisfies \(0\preceq \mathsf R\preceq2r^{-1}I\).
We have the two exact differences
\begin{align*}
 \widetilde P(I-D'\widetilde P)^{-1}-P^\circ(I-D'P^\circ)^{-1}
   &=(I-P^\circ D')^{-1}\mathcal X(I-D'\widetilde P)^{-1},\\
 (I-D'\widetilde P)^{-1}
   &=(I+\mathsf R \mathcal X)(I-D'P^\circ)^{-1},
\end{align*}
where the second follows from \(\mathsf R=(I-D'\widetilde P)^{-1}D'\).
By \eqref{windows:compose}--\eqref{windows:LU} this gives
\begin{equation}\label{history:formula}
       E_b=L U(\mathcal X+\mathcal X \mathsf R \mathcal X)U^*L^* .
\end{equation}
Since \(\|L\|\le\sqrt{2/r}\), \(\|U\|\le\ct_q\) and
\(\|\mathcal X \mathsf R\|\le1\), the first bound in \eqref{history:general}
follows.
To estimate the mean, write
\[
 U=I+V,\qquad
        V=(Q^{-1/2}-I)-P(I-Q)Q^{-1/2}.
\]
Let \(\Pi_{\mathrm{sel}}\) denote the projection onto the selected centers,
where \(Q_{ii}=q\). The two diagonal differences in \(V\) are
constant multiples of \(\Pi_{\mathrm{sel}}\), and \(\E'\Pi_{\mathrm{sel}}\preceq p_*I\).
Consequently
\[
 \E'VV^*\preceq\ct_q\E'(\Pi_{\mathrm{sel}}+P \Pi_{\mathrm{sel}} P)
 \preceq\ct_q p_*(I+P^2)\preceq2\ct_q p_* I .
\]
In particular
\begin{align*}
 \|\E' V \mathcal X\|&\le\|\E'VV^*\|^{1/2}\|\E'\mathcal X^2\|^{1/2}
      \le \ct p_* T^{1/8}+\ct\sqrt{\epsilon},\\
 \|\E' V \mathcal X V^*\|&\le \ct p_* T^{1/4}L_g .
\end{align*}
The first inequality uses Cauchy--Schwarz on
\(\E'\langle V^*f,\mathcal X g\rangle\) for deterministic unit vectors.
In the second one can bound \(\mathcal X\) in both signs by its
pointwise norm. By expansion and \eqref{history:trial2},
\begin{align}
 \|\E' U \mathcal X U^*\|&\le \ct(p_* T^{1/8}+\sqrt{\epsilon}),\nonumber\\
 \E' U \mathcal X^2 U^*&\preceq 2\E' \mathcal X^2+2\E' V \mathcal X^2 V^*
                     \preceq \ct(p_*T^{1/4}+\epsilon) I .
 \label{windows:ux}
\end{align}
Here \(T^{1/4}L_g\le T^{1/8}\) and \(T^{1/2}L_g^2\le T^{1/4}\).
By \eqref{windows:ux}, the quadratic term in the mean of
\eqref{history:formula}
is now bounded in norm by \(\ct r^{-2}(p_*T^{1/4}+\epsilon)\),
since \(\mathcal X \mathsf R \mathcal X\preceq 2r^{-1} \mathcal X^2\). The linear term costs
\(\ct r^{-1}(p_*T^{1/8}+\sqrt{\epsilon})\).
For the second moment use
\(\|(\mathcal X+\mathcal X\mathsf R\mathcal X)f\|_2
\le 2\|\mathcal X f\|_2\) for every \(f\). Evaluating
\eqref{history:formula} on deterministic unit vectors and taking
conditional expectations gives
\[
       \|\E' E_b^2\|\le \ct\|L\|^4\,\|\E' U \mathcal X^2 U^*\|
                        \le \ct r^{-2}(p_*T^{1/4}+\epsilon).
\]
These are the remaining bounds in \eqref{history:general}.
For \(r=q\) the factors multiplying the exponential errors can
be absorbed by decreasing \(c'\).
\end{proof}

Proposition~\ref{ordinary:matrix} gives \eqref{history:trial1} and
\eqref{history:trial2} for the ordinary updates, including the local
decisions of \eqref{ordinary:max}. In particular
\(\|\mathcal X\|\le q/2\) for large \(d\). The same conclusion
extends to several possible installations per hit. Suppose that
the probability \(p_\alpha^+\) of a selected hit at \(\alpha\)
is at most \(\ct p_*T\). Suppose also that the additional
symmetric corrections \(Z_\alpha^\chi\) range over families fixed
by the old history, include zero for refusal and satisfy, for all individual choices \(\chi_\alpha\) and
all \(|c_\alpha|\le1\),
\begin{align}
 \sup_\alpha\|Z_\alpha^{\chi_\alpha}\|&\le \ct\rho,\qquad
 \left\|\sum_\alpha T c_\alpha Z_\alpha^{\chi_\alpha}\right\|\le \ct H_*,\notag\\
 \sum_\alpha T\|Z_\alpha^{\chi_\alpha} f\|^2&\le \ct\rho H_*\|f\|^2,\qquad
 \rho=L_g T m_1,\quad H_*=L_g^3 T m_1,\quad m_1\le \ct T^{-3/16}.
 \label{history:install}
\end{align}
Assume the realized corrections can be restricted to disjoint
blocks with total error \(O(\epsilon)\) in norm, and the sum of
the squared norms of the discarded parts applied to \(f\) is
\(O(\epsilon)\|f\|^2\). Both follow if the sum of the entrywise
absolute discarded kernels has row and column sums \(O(\epsilon)\),
as in the proof of Proposition~\ref{ordinary:matrix}.

For \(p_*>0\), let \(\mathfrak m_\alpha\) be the conditional law
of the chosen correction index at \(\alpha\) given a selected hit,
arbitrary if \(p_\alpha^+=0\), and write
\(\mathfrak m=\bigotimes_\alpha\mathfrak m_\alpha\). Denote
the sum of the unrestricted realized corrections by \(Z\).
Since the expectation of a sum
uses only the marginals,
\[
 \|\E' Z\|=
 \left\|\int\sum_\alpha p_\alpha^+ Z_\alpha^{\chi_\alpha}
                  \,\dd\mathfrak m(\chi)\right\|
 \le\ct p_*H_*
\]
by \eqref{history:install} with
\(c_\alpha=p_\alpha^+/(\ct p_*T)\).
For the second moment, first restrict to disjoint blocks so that
squared norms add, then restore the discarded parts to obtain
\[
 \E'\|Zf\|^2\le
 \ct\sum_\alpha p_\alpha^+\int
   \|Z_\alpha^{\chi_\alpha}f\|^2\,\dd\mathfrak m_\alpha(\chi_\alpha)
   +O(\epsilon)\|f\|^2
 \le \ct'(p_*\rho H_*+\epsilon)\|f\|^2.
\]
The last step integrates the vector bound in \eqref{history:install}
against the same product. On each realization
\(\|Z\|\le\ct\rho+O(\epsilon)\) by disjointness. These bounds
also hold if \(p_*=0\). Even for \(m_1\le\ct T^{-3/16}\),
\[
  H_*\le\ct T^{1-3/16-3/64}=\ct T^{49/64},\qquad
  \rho\le\ct T^{1-3/16-1/64}=\ct T^{51/64}.
\]
These errors preserve \eqref{history:trial1}--\eqref{history:trial2}
using \((X+Y)^2\preceq2X^2+2Y^2\). At no point is the law of a
hit conditioned on the approval of its installation.

\subsection{A local test of the signed sum}

Take all translates \(C\) of a coordinate cube of side
\(L_2=L(T)\) of \eqref{local:lengths}. Start a fresh record in each
layer and form, before batch \(b\),
\begin{equation}\label{history:test}
     S_b=\sum_{v<b}E_v,\qquad
     \text{test }\ \|\Pi_C S_b\Pi_C\|>T^{1/24}/2 .
\end{equation}
Test immediately after every batch as well, using the extended sum.
At the first alarm of a cube freeze every still active site there
before any further ordinary batch. All later summands are zero on
its principal block. Since the jump in \eqref{history:jump} is
\(O(T^{1/4-1/64})=o(T^{1/24})\), on every path this gives
\begin{equation}\label{history:record}
   \sup_{C,b}\|\Pi_C S_b\Pi_C\|\le T^{1/24}
\end{equation}
including the last prefix. This rule only uses pure compression after
the temporary update and any accepted installations.

\begin{lemma}\label{history:alarms}
For each cube suppose there are finitely many local trials
using the known old state and its list of raw data as in
Section~\ref{sec:update}. Suppose the principal block of \(E_b\)
is within \(\epsilon'\) in norm of one of the trial blocks
and that Lemma~\ref{history:temporary} with \(r=q\) applies
to every measurable choice among the trials, also conditionally on the
current raw data of earlier separated cubes. Under
Lemma~\ref{local:schedule}, for any \(u\) prescribed cubes at
mutual distances at least \(100K(T)\), the probability that
all have an alarm within this layer is at most
\begin{equation}\label{history:matrix-tail}
                         \exp(-c u T^{-1/120}) .
\end{equation}
The estimates are needed only on the histories on which the
batches are performed. We may intersect the alarm event with
survival up to the alarms, provided every raw answer to a batch
entered from a valid history admits the stated trials. All
one-step expectations use the full law of that batch.
\end{lemma}

\begin{proof}
For either sign let \(A=\pm s(S_b)_{CC}\) and
\(\mathcal F=|C|^{-1}\Tr e^A\), \(s=T^{-1/20}\).
An upper bound on the new value is
\[
  \mathcal F^{\mathrm{loc}}=e^{s\epsilon'}|C|^{-1}
           \max_{\chi}\Tr\exp\big(A\pm s(E_b^\chi)_{CC}\big),
\]
by \eqref{ordinary:max}. Select a maximizer with
deterministic tie breaking. We claim that for some \(c''>0\),
\begin{equation}\label{history:trace}
   \E'\mathcal F^{\mathrm{loc}}
   \le (1+\ct_q p_* T^{3/40}+\exp(-c''/\sqrt T))\,\mathcal F .
\end{equation}
For the maximizing trial let
\(\mathsf Z=\pm s(E_b^\chi)_{CC}\), so that
\[
  \|\mathsf Z\|\le\ct_q T^{1/4-1/64-1/20}\le1,\qquad
  \mathsf Z^2\preceq s^2((E_b^\chi)^2)_{CC}.
\]
Apply Lemma~\ref{seed:traceineq} to \(A,\mathsf Z\). Since \(e^A\succeq0\)
is fixed by the old history, \eqref{history:noise} bounds the
relative increase of the expected normalized trace, before
the factor \(e^{s\epsilon'}\), by
\begin{align*}
 \|\E' \mathsf Z\|+\tfrac12 e\,\|\E'\mathsf Z^2\|
 &\le\ct_q p_* (sT^{1/8}+s^2T^{1/4})+\ct(s+s^2)\epsilon'\\
 &\le\ct_q p_*(T^{3/40}+T^{3/20})+\ct(s+s^2)\epsilon'.
\end{align*}
Decreasing \(c''\) absorbs the last term and the factor
\(e^{s\epsilon'}\), proving \eqref{history:trace}.

For a fixed list of signs let \(\mathcal F_{i,b}\) be the
trace for cube \(i\) just before batch \(b\), stopped at its
alarm. Let \(a_{i,b}\) denote the factor multiplying \(\mathcal F\)
in \eqref{history:trace}, or one for a stopped trace. With
\(\mathcal H_b\) the history before the batch, the nonnegative
local upper bounds give
\[
 \E\left[\prod_{i=1}^u\mathcal F_{i,b+1}\,\middle|\,\mathcal H_b\right]
 \le\left(\prod_{i=1}^u a_{i,b}\right)\prod_{i=1}^u\mathcal F_{i,b}.
\]
Indeed, integrate the local upper bounds in reverse order. At
each integration the earlier raw data can be included in the
conditioning in \eqref{history:trace}. Thus the product divided
by \(\prod_{v<b}\prod_i a_{i,v}\) is a supermartingale, even
for predictable random budgets. The cumulative logarithmic cost
per cube is at most
\[
 \ct_q T^{3/40-1/1000}
       +T^{-\ct d^3}\exp(-c''/\sqrt T)=o_d(1)
\]
by \eqref{local:cost}. At an alarm the trace for at least one
sign is \(\ge |C|^{-1}\exp(T^{-1/120}/2)\).
Markov's inequality for the stopped product, starting at one,
and a union over the signs give an upper bound
\[
 2^u |C|^u\exp\{u o_d(1)-u T^{-1/120}/2\}
       \le \exp(-c u T^{-1/120}),
\]
where \(\log |C|\le\ct d^3\log(2/T)=o_d(T^{-1/120})\).
If paths are excluded, the indicator of continued validity
can be bounded by one in each conditional upper bound, which
uses nonnegative factors only.
\end{proof}

\subsection{From local records to an operator bound}

\begin{proposition}\label{history:transport}
Under Assumption~\ref{history:positive},
\eqref{history:survive} and \eqref{history:record}, for every prefix
and every set \(D\), simultaneously,
\begin{equation}\label{history:prefix}
   \|\mathsf A_b\Pi_D\|\le \|\mathsf A_T\Pi_D\|+\ct_q T^{1/24}.
\end{equation}
In particular the endpoint satisfies
\(\|P_{\mathrm{end}}\Pi_D\|\le\|P_{\mathrm{beg}}\Pi_D\|+\ct_q T^{1/24}\).
\end{proposition}

\begin{proof}
For \(i,y\in J_b\) sum \eqref{history:survive} on this pair to get
\(0\le (\mathsf A_b)_{iy}\le (\mathsf A_T+S_b)_{iy}\). Both sites were present
throughout that prefix. In each cube \(C\) both sides of this
comparison on \(C\cap J_b\) are entrywise nonnegative. The norm
of an entrywise nonnegative matrix is monotone under entrywise
increase, by replacing test vectors by their absolute values.
Consequently
\[
 \|\Pi_C \mathsf A_b\Pi_D\Pi_C\|
 \le \|\Pi_{C\cap J_b}(\mathsf A_T+S_b)\Pi_{D\cap C\cap J_b}\|
 \le\|\mathsf A_T\Pi_D\|+T^{1/24}.
\]
Only the norm of the signed record on the cube has been used.

Let \(B=\mathsf A_b\Pi_D\) and
\(\bar B=L_2^{-d}\sum_C\Pi_C B\Pi_C\). Since each site lies
in \(L_2^d\) translates, for any two vectors \(f,g\),
\[
 |\langle f,\bar B g\rangle|
 \le \sup_C\|\Pi_C B\Pi_C\|
 \frac{(\sum_C\|\Pi_C f\|^2)^{1/2}(\sum_C\|\Pi_C g\|^2)^{1/2}}{L_2^d}
 =\sup_C\|\Pi_C B\Pi_C\|\|f\|\|g\| .
\]
For \(d_\infty(i,y)\le R_\Gamma(T)\), counting the translates
in each coordinate gives
\[
 \bar B_{iy}\ge(1-R_\Gamma(T)/L_2)^d B_{iy}
       \ge(1-dR_\Gamma(T)/L_2)B_{iy}\ge(1-T/2)B_{iy},
\]
since \(dR_\Gamma(T)/L_2\le 2d T^{3d^2}\). For the remaining
pairs the row and column bounds of Lemma~\ref{history:weights}
give an operator norm \(O_q(T^2)\). By nonnegativity,
\[
 \|B\|\le(1+T)\|\bar B\|+\ct_q T^2
  \le(1+T)\big(\|\mathsf A_T\Pi_D\|+T^{1/24}\big)+\ct_q T^2 .
\]
Since \(\|\mathsf A_T\|\le1\), this proves \eqref{history:prefix}.
At the endpoint use \eqref{history:one}.
\end{proof}

\subsection{The initial mass of a set of obstacles}

Recall the exceptional sites \(H_{\mathrm{exc}}\) of
Section~\ref{sec:cut} outside the two sparse classes.
We include \(B_{5R+2}(H_{\mathrm{exc}})\) in \(\mathcal W\), with
the same convention for every position where an edge or local
propagation hypothesis is lost. The geometric enlargements in
Proposition~\ref{history:cut} affect only the estimates. They do
not call for any observation or change of diagonal.

\begin{assumption}[Protection input]\label{history:protect}
At \(s=\theta_j\), before the ordinary sweep, the newly introduced
positions requiring obstacles are covered by groups of size at most
\(\ct s^{-1.185}\). Different groups are at mutual maximum coordinate
distance at least \(c s^{-20d^2}\), with the weaker \(c s^{-20}\)
allowed at the first protection. The groups include every site
installed in the operation, including the auxiliary installations.
A site frozen with its former damping needs no new obstacle if
\eqref{cut:damping} still holds there.
For the exact kernels before and after the operation assume
\begin{equation}\label{history:reset}
  \|P^+ -\Pi_{J^+}P^-\Pi_{J^+}\|\le \ct s^{.0775},
       \qquad J^+\subseteq J^- .
\end{equation}
At a scheduled scale with no physical operation the groups are empty
and the change can be zero. Only the incoming and outgoing exact states
are used here. If an additional intermediate exact state needs the
cut estimate, the same bound from \(P^-\) to that state and the same
cover for the positions introduced so far suffice.
\end{assumption}

For instance groups supported within distance \(s^{-11d^2}\) of
different cores at mutual distance \(c_0 s^{-20d^2}\) satisfy this
separation, since the two enlargements cost at most \(2s^{-11d^2}\).
At the first time the analogous assertion uses enlargements
\(o(s^{-20})\). There is no restriction on the internal diameter of
a group. Count all the groups at this time together, even if several
substeps are used in preparing them.

\begin{lemma}\label{history:birth}
Under Assumptions~\ref{history:positive} and
\ref{history:protect}, at \(s=\theta_j\) let \(\mathcal W_j^0\)
be the union of the new groups enlarged by \(5R+2\) lattice steps.
Take \(L^-=\lceil s^{-3}\rceil\) at \(j=1\) and \(L^-=R(s)\)
later. Then
\begin{align}
  \sup_x|\mathcal W_j^0\cap Q_{4L^-+4\ell_j}(x)|
                 &\le s^{-1.186},\label{history:newcount}\\
  \|P^-\Pi_{\mathcal E_j(\mathcal W_j^0)}\|
                 &\le \ct s^{.125}.\label{history:newmass}
\end{align}
\end{lemma}

\begin{proof}
After enlargement by \(5R+2\) the diameter of a ball in
\eqref{history:newcount} is \(O(s^{-3})\) at \(j=1\) and
\(O(s^{-10d^2})\) later, so it meets at most one group.
Thus the left side of \eqref{history:newcount} is at most
\[
 \ct_R d^{5R+2}s^{-1.185}
 \le\ct_R s^{-1.185-(5R+2)/A_1}\le s^{-1.186}
\]
by \(s\le d^{-A_1}\) and \((5R+2)/A_1<.0005\).
For \(D=\mathcal E_j(\mathcal W_j^0)\), \eqref{history:size} now
gives \(|D\cap Q_{L^-}(x)|\le s^{-1.25}\) for every \(x\).
Cut \(P^-\) off at \(L^-\), writing \(P_0\) for the result. The
removed part has norm at most \(s^2\) by its row and column sums.
By the first bound of \eqref{history:row},
\[
 \|\Pi_D P_0 f\|^2
 \le \ct s^{3/2}\sum_{i\in D}\sum_{y\in Q_{L^-}(i)}|f_y|^2
 \le \ct s^{3/2-1.25}\|f\|^2 .
\]
Taking the square root and using symmetry proves
\eqref{history:newmass}. In particular no long-range count of the
first groups is used after their installation.
\end{proof}

\subsection{Ordinary hits and the growing neighborhoods}

At \(T=T_n\) a hit at an active center \(\alpha\) proposes the group
\(S_\alpha\) of \eqref{ordinary:group}, with
\begin{equation}\label{history:star}
  S_\alpha\subseteq \{\alpha\}\cup H_0(\alpha)\cup B_{40}(\alpha)\cup Q_{r_T}(\alpha),
    \qquad r_T=\left\lfloor\frac{T^{-\beta/d}-1}{2}\right\rfloor .
\end{equation}
There is at most one such proposal for each \(\alpha,n\).
It requires the time mark \((\alpha,n)\). A query at a pending site
advances its information only. A hit in such a query can require pure
freezing of additional sites. Those sites are charged to protection
if and when installed by protection. A mark learned early in a
protection trial is covered by the same rule for that trial. No such
known mark is counted as a fresh ordinary hit.

By Lemma~\ref{marks:graph}, a list of distinct specified marks
has joint probability at most the product of its weights
\(\mathfrak w_n\). This holds for the original graph and also
for the unresolved labels conditional on the history at the
beginning of an ordinary layer. We shall need both versions.

Apply the following decisions together with any other physical
admission tests. For a batch of proposals use a fixed order, checking
the enlarged union including the proposals already approved in the
batch. On refusal of a hit the temporary update still takes place.
The group exits to the pending set without the proposed permanent
installation. Only approved installations consume the budgets below.
This convention allows other tests to refuse proposals as well.

\paragraph{The second sparse class up to time \(\theta_2\).}
For \(T>\theta_2\) one has \(r_T=0\), since
\[
  (\beta/d)\log(1/\theta_2)\le 2 A_1 d^{-97}\log d=o(1).
\]
Charge ordinary installations to the dynamic thin class during this
interval. Keep its count in each \(B_{R_D}\) at most \(c_0d^{470}\),
where \(0<c_0<1\) is fixed. We take \(c_0=1/10\) as in
Section~\ref{sec:early}. Reject a
proposal violating this bound. This suffices for the count \(d^{r_{\mathrm{cut}}/100}\)
on \(B_{2r_{\mathrm{cut}}}\), since \(R_D>2r_{\mathrm{cut}}\) and
\(r_{\mathrm{cut}}/100=1000\).
At \(T\le\theta_2\) stop adding to this class. The historical
envelopes below will cover the entire new group from an ordinary hit,
including its hot neighbors, even when \(r_T=0\).

\begin{lemma}[Cumulative early count]\label{history:short}
Suppose the second sparse class formed at initialization already meets the cap.
Assume its members are covered by successful initialization queries, each
covering at most \(d^{401}\) recipients. For any \(u\) disjoint
prescribed \(B_{R_D}\) balls assume the predictable sum of success
probabilities for queries registered to touch their union is at most
\begin{equation}\label{history:startup-rate}
    \ct u d^{R_D+1}(d^{401}T_0+d^{802}T_0^2).
\end{equation}
Registration must precede each answer and include every possible
recipient of that query. Then the probability that all the balls
would exceed the cap counting all proposed recipients, from initialization
through every ordinary layer with \(T>\theta_2\), is at most
\(\exp(-u d^{65})\). In particular the same bound applies when in
each ball this cap causes a refusal at some time in that interval.
\end{lemma}

\begin{proof}
Let \(Z_0\) count successful registered queries at initialization.
For a success indicator of conditional probability \(v\), the
conditional exponential moment at one is \(1+(e-1)v\).
Consequently
\[
 \log \E e^{Z_0}
   \le\ct(e-1)u d^{R_D+1}(d^{401}T_0+d^{802}T_0^2)
\]
by multiplying the compensated factors, with zero indicators
after a stop. The registration and \eqref{history:startup-rate}
are precisely the ones used in the proof of
Proposition~\ref{screen:counts}, with \(|B_{R_D}|\le d^{R_D+1}\).

At the end of initialization \(H_0\) is fixed. For \(T>\theta_2\)
the right side of \eqref{history:star} is thus fixed as well.
Take all unresolved marks in this time range at centers whose sets
meet the union. The number of possible centers per recipient is at
most \(d^{401}\) by \eqref{marks:table}. Denote the sum of their
occupation indicators by \(Z_1\), and the conditional expectation
given initialization by \(\E_0\). Expanding the product and
applying \eqref{marks:deletion} gives
\[
 \E_0 e^{Z_1}\le\prod_{(\alpha,n)}
   \big(1+(e-1)\mathfrak w_n\big)
 \le\exp\big(\ct_q u d^{R_D+1}d^{401} T_0\big),
 \qquad
 \sum_{n<m}\mathfrak w_n\le\ct_q T_0 .
\]
The product is over the specified unresolved marks. Intervening
decisions can only remove potential ordinary hits from this count.

Each ordinary hit under consideration covers at most \(d^{401}\)
sites. Since the balls are disjoint, exceeding all caps requires
\(Z_0+Z_1\ge c_0 u d^{69}\). A success meeting several balls
is counted once in this lower bound. Since \(R_D<10^{12}\) and
\(A=10^{14}\), the combined log moment is at most
\(\ct_q u d^{-A/2}\) for large \(d\). Therefore
\[
 \PP(Z_0+Z_1\ge c_0 u d^{69})\le
 \exp\big(-c_0 u d^{69}+\ct_q u d^{-A/2}\big)\le e^{-u d^{65}} . \qedhere
\]
\end{proof}

\paragraph{The later geometric decision.}
Fix \(j\ge2\) and the entire interval
\(\theta_{j+1}<T\le\theta_j\). Write \(s=\theta_{j-1}\),
\(\ell=\ell_{j-1}\). Throughout this interval charge approved groups
to \(\mathcal W_{j-1}\), initially equal to \(\mathcal W_{j-1}^0\).
This is the only interval of ordinary additions to that level.
Write
\[
  E_\alpha^{\mathrm{geo}}=B_{5R+2}(S_\alpha),
  \qquad D_\alpha=\bigcup\{C:C\text{ is an aligned }\ell\text{-box},\
                   d_\infty(C,C(\alpha))\le1\}.
\]
Here \(C(\alpha)\) is the aligned box containing \(\alpha\), so the union
includes the box itself and all its neighbors, including diagonal ones. Then
\begin{align}
 |E_\alpha^{\mathrm{geo}}|&\le s^{-.001},&
 E_\alpha^{\mathrm{geo}}&\subset Q_{\ell/2}(\alpha),\label{history:volume}\\
 |D_\alpha|,\ \sup_y\#\{\alpha:y\in D_\alpha\}&\le(3\ell)^d,&
 (22\ell)^d&\le\theta_j^{-.01}\le T^{-.01}.\label{history:valency}
\end{align}
Indeed \(0\le\log(1/\theta_{i+1})-d^4\log(1/\theta_i)<\log(1/q)\).
One and two applications, respectively, give
\[
 \log(1/T)\le\log(1/\theta_{j+1})
 \le\min\{2d^4\log(1/\theta_j),\,2d^8\log(1/s)\}.
\]
Consequently
\((2r_T+1)^d\le T^{-\beta}\le s^{-2d^{-92}}\).
The enlarged cardinality is at most
\(\ct_R d^{5R+2}(d^{401}+s^{-2d^{-92}})\le s^{-.001}\)
by the choice of \(A_1\). For the radius, both
\(T_0^{-3}+5R+42\) and \(s^{-2d^{-93}}\) are \(o(\ell)\)
uniformly at the allowed scales. Finally
\((22\ell)^d\le s^{-3d}\le\theta_j^{-.01}\) for large \(d\).
In particular one uses the number of registered hot neighbors for
the volume bound, even if their covering ball is very large.

On approval add \(E_\alpha^{\mathrm{geo}}\) to \(\mathcal W_{j-1}\).
Proposition~\ref{history:cut} and \eqref{history:volume} show that
the new part of \(\mathcal X_{\mathrm{hist}}\) is contained in \(D_\alpha\).
Only the fiber parents meeting the additions can give new cylinders.
Other levels can change their paths without changing their envelopes.
The whole of \(D_\alpha\) is used for the following norm estimate only.

\paragraph{Capacity over the interval.}
In every aligned \(\ell\)-box \(C\) keep the count of approved centers
in \(C^{+10\ell}\) at most
\(h=\lfloor s^{-1.18}\rfloor\), rejecting a proposal which would
violate this. For any \(x\), each new obstacle in \(Q_{4\ell}(x)\)
arises from a center counted for the box containing \(x\).
Thus, by \eqref{history:newcount} and \eqref{history:volume},
\begin{equation}\label{history:latecount}
  |\mathcal W_{j-1}\cap Q_{4\ell}(x)|
            \le s^{-1.186}+h s^{-.001}\le s^{-1.19}.
\end{equation}
For \(u\) prescribed boxes with disjoint enlargements \(C^{+10\ell}\),
the probability that each causes a refusal at some time in this
interval is bounded by
\begin{equation}\label{history:capacity-tail}
   (e \ct_q \theta_j^{.99}/h)^{u h}
             \le\theta_j^{.4 u h}\le T^{100 d^{24}u}
     \qquad (\theta_{j+1}<T\le\theta_j).
\end{equation}
In fact each such box must have at least \(h\) distinct original
time marks in its enlarged region in this interval. The sum of all
eligible weights in that region is at most
\(\ct_q(22\ell)^d\theta_j\le \ct_q\theta_j^{.99}\).
Choose \(h\) marks in each box, use the joint inclusion bound on
the original law, and divide the ordered sum by \((h!)^u\).
Since \(h!\ge(h/e)^h\), this gives the first bound in
\eqref{history:capacity-tail}. For the last one use
\[
 .4h\log(1/\theta_j)\ge .2 h d^{-4}\log(1/T)
       \ge100d^{24}\log(1/T),
\]
where \(h/d^{28}\to\infty\) uniformly for \(s\le\theta_1\).

\paragraph{Row mass within one ordinary layer.}
Use \(\mathsf A_T\) from \eqref{history:virtual}, fixed after any protection
at \(T\) and before the first ordinary answer at this layer.
Define nonnegative charges
\[
    z_{x\alpha}=\sum_{y\in D_\alpha}(\mathsf A_T)_{xy}.
\]
Equations \eqref{history:rows} and \eqref{history:valency} give
\begin{equation}\label{history:charge}
    z_{x\alpha}\le \ct_q T^{.745},\qquad
    \sup_x\sum_\alpha z_{x\alpha}\le \ct_q T^{-.01}.
\end{equation}
Indeed, by Cauchy--Schwarz and then by reversing the sums,
\begin{align*}
 z_{x\alpha}&\le |D_\alpha|^{1/2}\|\mathsf A_T e_x\|
          \le\ct_q T^{-.005+3/4},\\
 \sum_\alpha z_{x\alpha}&\le\sum_y (\mathsf A_T)_{xy}\#\{\alpha:y\in D_\alpha\}
             \le\ct_q T^{-.01}.
\end{align*}
For every row \(x\) keep the sum of these charges
from approved centers in \(Q_{2R_\Gamma(T)}(x)\) at most \(T^{.1}\).
Reset only these row counters at the start of each layer. Reject any
proposal which would exceed a limit. Let \(\mathfrak D_T^{\mathrm{box}}\) be the union of
\(D_\alpha\) for all approved centers in this layer or any prefix of it.
Centers outside \(Q_{2R_\Gamma(T)}(x)\) have \(D_\alpha\cap Q_{R_\Gamma(T)}(x)=\varnothing\)
since \(2\ell<R_\Gamma(T)\). By \eqref{history:tail} and the multiplicity
in \eqref{history:valency}, their total charge is at most
\(\ct_q T^{2-.01}\). Thus the maximum row sum of \(\mathsf A_T\Pi_{\mathfrak D_T^{\mathrm{box}}}\)
is at most \(2T^{.1}\), and its column sums are at most \(\ct_q\).
The row and column sum bound for the operator norm gives
\begin{equation}\label{history:late-mass}
                     \|\mathsf A_T\Pi_{\mathfrak D_T^{\mathrm{box}}}\|\le \ct_q T^{.05}.
\end{equation}

For \(u\) prescribed rows at mutual distances \(>4R_\Gamma(T)\), the
conditional probability at the start of the layer that each of
them causes a refusal is at most
\begin{equation}\label{history:row-tail}
                         \exp(-c_q u T^{-.4}) .
\end{equation}
Indeed put \(b_\alpha=\sum_x \ind_{\{\alpha\in Q_{2R_\Gamma(T)}(x)\}}z_{x\alpha}\)
over these rows. At most one summand is nonzero. Let \(I_\alpha\)
indicate presence of the mark \((\alpha,n)\) among the layer's unresolved
marks, with zero for unavailable marks. Using the joint inclusion
bound in the residual graph gives, for \(\zeta\ge0\),
\[
  \E_{\mathrm{beg}}\exp\left(\zeta\sum_\alpha b_\alpha I_\alpha\right)
        \le \prod_\alpha\left(1+\mathfrak w_n(e^{\zeta b_\alpha}-1)\right).
\]
This follows by expanding the product before expectation, with all
coefficients nonnegative. Choose \(\zeta=T^{-1/2}\).
By \eqref{history:charge}, \(\max_\alpha\zeta b_\alpha\le\ct_q T^{.245}\).
Using \(e^v-1\le 2v\) on \(0\le v\le1\) and
\(\sum_\alpha b_\alpha\le\ct_q u T^{-.01}\) bounds the log moment by
\[
  \sum_\alpha\mathfrak w_n(e^{\zeta b_\alpha}-1)
  \le 2\zeta\mathfrak w_n\sum_\alpha b_\alpha\le 2\ct_q\zeta uT^{.99}.
\]
Each refusing row has a sum over all its original hits exceeding
\(T^{.1}\), since these include the rejected hit and all the
previously accepted ones. Thus the logarithm of the joint refusal probability is at most
\[
 -\zeta u T^{.1}+2\ct_q\zeta uT^{.99}
     \le-\tfrac12uT^{-.4}
\]
by Markov's inequality. This gives
\eqref{history:row-tail}. In particular no independence of the
approval decisions, or knowledge of the future approved set at the
start of the layer, is required.

\subsection{Historical bounds and locations of the alarms}

\begin{theorem}[History input for the active cut]\label{history:certificate}
Use Assumptions~\ref{history:positive} and \ref{history:protect}.
Keep the two thin classes within their own limits. Require that all
positions needing historical obstacles be covered by the protection
groups and the approved ordinary proposals from \(\theta_2\) onward.
In particular, sites frozen with unchanged physical diagonal must
either qualify as uninstalled sites in the cut argument or be included
in the stated exceptional sets. Impose the capacity and row decisions
above. From the first protection onward assume the ordinary batches
use \eqref{history:temporary-input} with \eqref{history:trial1} and
the signed test \eqref{history:test}, with pure freezing on alarms.

Then at every exact state under consideration one has a set
\(\mathcal W\supset B_{5R+2}(H_{\mathrm{exc}})\) satisfying
\eqref{history:count}, and \(\mathcal X_{\mathrm{hist}}\supset\mathcal W\)
as in Proposition~\ref{history:cut}, such that
\begin{equation}\label{history:mass}
      \|\Pi_{\mathcal X_{\mathrm{hist}}}P\|\le \ct_q\theta_1^{.04}
                                  \le \ct_q T_0^{.04}.
\end{equation}
The bound \eqref{history:boundary} holds simultaneously for every
current graph satisfying the directed graph hypothesis, with this
same \(\mathcal X_{\mathrm{hist}}\). In particular Assumption~\ref{cut:history}
holds for the graph of Section~\ref{sec:cut}. Before the first protection the historical
sets are empty and no signed history test is required.
\end{theorem}

\begin{proof}
Start each reached level with \(\mathcal W_j^0\) from
Lemma~\ref{history:birth}. Add the approved \(E_\alpha^{\mathrm{geo}}\) to
that level only in its assigned interval. Equations
\eqref{history:newcount} and \eqref{history:latecount} give
\eqref{history:count} at every prefix. The cut and the locality of
each new geometric contribution follow from
Proposition~\ref{history:cut}. Recomputing the graph certificates
does not require adding any further positions.

For transport, write \(D^-\) and \(D^+\) for the sets
\(\mathcal X_{\mathrm{hist}}\) immediately before and after
a protection at \(s=\theta_j\).
The new part of \(D^+\) is contained in
\(\mathcal E_j(\mathcal W_j^0)\). By \eqref{history:reset} and
\eqref{history:newmass},
\begin{align*}
 \|P^+\Pi_{D^+}\|
 &\le \|P^-\Pi_{D^+}\|+\ct s^{.0775}\\
 &\le \|P^-\Pi_{D^-}\|+\ct s^{.125}+\ct s^{.0775}.
\end{align*}
In the first line the active projection commutes with \(\Pi_{D^+}\).
The same bound holds for the additional exact states specified in
Assumption~\ref{history:protect}, always comparing with the same
incoming state.

In an ordinary layer let \(D_{\mathrm{old}}\) be the union at the start
and \(D_b\) the union at a prefix. The inclusion
\(D_b\subseteq D_{\mathrm{old}}\cup \mathfrak D_T^{\mathrm{box}}\) uses only the new parent boxes.
Use \(\mathfrak D_T^{\mathrm{box}}=\varnothing\) if
\(T>\theta_2\). By Proposition~\ref{history:transport},
\eqref{history:one} and \eqref{history:late-mass},
\begin{align}
  \|\mathsf A_b\Pi_{D_b}\|
    &\le \|\mathsf A_T\Pi_{D_{\mathrm{old}}}\|+\|\mathsf A_T\Pi_{\mathfrak D_T^{\mathrm{box}}}\|+\ct_q T^{1/24}
          \notag\\
    &\le \|P_{\mathrm{beg}}\Pi_{D_{\mathrm{old}}}\|
                         +\ct_q (T^{.05}+T^{1/24}).\label{history:across}
\end{align}
All these bounds are simultaneous in the projected sets on the given
path. A set chosen after observing the layer can be used in the
deterministic inequality. At the end of the layer \(\mathsf A_b=P_{\mathrm{end}}\).
Hence the successive endpoint norms, starting at zero, have total
increase bounded by
\[
   \ct_q\sum_{n:\,T_n\le\theta_1}
       (T_n^{.0775}+T_n^{.05}+T_n^{1/24})
                  \le \ct'_q\theta_1^{1/24}.
\]
For an intermediate state use the entrywise lower bound
\(\mathsf A_b\ge qP_b\) in \eqref{history:rows} just once after
\eqref{history:across}. Since \(1/24>.04\), this proves \eqref{history:mass} by symmetry.
Only the intermediate estimate incurs a factor \(q^{-1}\).
\end{proof}

\begin{corollary}[Joint charge for prescribed locations]
\label{history:joint}
Assume the observation law above, Assumption~\ref{history:positive}
at the start of each layer with a row decision, the hypotheses of
Lemma~\ref{history:short} including \eqref{history:startup-rate},
and those of Lemma~\ref{history:alarms} whenever the signed
history test is in use. In a prescribed sweep with starting
value \(T\) mark
the sites frozen by any of the following decisions in this section.
\begin{enumerate}[label=(\roman*)]
 \item Refusal by the dynamic thin cap for \(T>\theta_2\).
 \item Refusal by a parent capacity or a row charge for \(T\le\theta_2\).
 \item Freezing in a cube at a signed history alarm for \(T\le\theta_1\).
\end{enumerate}
For any \(u\) prescribed sites at pairwise maximum coordinate
distances \(>T^{-100d^2}\), the probability that every site has
a marked site within \(T^{-50d^2}\) is at most
\begin{equation}\label{history:joint-bound}
                            T^{d^{24}u}.
\end{equation}
This is an unconditional estimate at one scale. Histories on which
the sweep is never reached contribute no event. In this stopped
interpretation all one-step inputs are required only up to the stopping
rules enforcing them.
\end{corollary}

\begin{proof}
Use four types of witnesses, separating the two decisions in (ii).
In (i) a refusing \(B_{R_D}\) is within \(R_D+2T_0^{-3}+80\)
of any affected site, by \eqref{history:star}. In (ii) any affected
site is within \(R(T)\) of its center. The refusing parent
box is within \(11\ell\) of that center and the refusing row is
within \(2R_\Gamma(T)\). For (iii) the whole affected cube has side \(L_2\).
Thus one may enumerate a lattice location, using a fixed corner for
each box or cube, within \(2T^{-50d^2}\) of each prescribed site.
The number of choices per site is at most \(T^{-\ct d^3}\).
For a fixed witness list the witnesses of each type have all the
separations used above, including separation of the enlarged parent
boxes and distance \(\ge 100 K(T)\) between signed-test cubes.

If type (i) has \(v\) prescribed witnesses, its probability is at
most \(e^{-v d^{65}}\) by Lemma~\ref{history:short}. Since
\(d^{24}\log(1/\theta_2)\le2A_1d^{28}\log d\), this is at most
\(T^{100 d^{24} v}\) in its range. The same latter bound holds
for each of the other types separately by
\eqref{history:capacity-tail}, \eqref{history:row-tail} and
\eqref{history:matrix-tail}, since
\(d^{24}\log(1/T)=o_d(T^{-1/120})\) for \(T\le d^{-10^{14}}\).
Use only the most numerous type in each list, with \(v\ge u/4\).
The union over the lists then costs at most
\[
  (4T^{-\ct d^3})^u T^{25d^{24}u}\le T^{d^{24}u}. \qedhere
\]
\end{proof}

The same witness calculation for a sweep recorded at arrival \(qT\)
permits the radii \((qT)^{-50d^2}\) and \((qT)^{-100d^2}\), and
the bound \((qT)^{d^{24}u}\). Indeed the enumeration now costs at
most \((4(qT)^{-\ct d^3})^u\), and
\(\log(1/(qT))\le 2\log(1/T)\). Before the first protection,
only (i) can occur among these decisions. Its entire early history
can instead be charged at \(\theta_1\), using the cumulative estimate
of Lemma~\ref{history:short} with no union over observation times.
The same enumeration at scale \(\theta_1\) then proves
\eqref{history:joint-bound} at that scale. This joint bound concerns the geometric decisions and the signed
test described in this section.

\section{Comparison over several layers and three-step returns}
\label{sec:windows}

The estimate of \(\mathcal T_i\) in \eqref{update:return}
is needed at the state \emph{before} an observation. To exploit
diffusion over several layers, we compare the kernel there with
one at an earlier deterministic time, evaluating both at the
variance at the end of the target layer. This comparison leaves
all numerical reports unchanged. The bounds hold up to the last
state satisfying their hypotheses, uniformly in the terminal
index, the period and the contrast.

\subsection{The comparison interval and its initial data}

Use the grid in \eqref{marks:grid}. The comparisons also hold
for any fixed \(1/2<q<1\) under the same inputs. Let \(t\)
denote the initial variance of a generic layer, \(T\) that of the target
layer, and \(\tau=qT\). Throughout a layer \(t_i\in\{t,qt\}\)
on \(J\). The active sets decrease, with \(t_i=t\) at the start
and \(t_i=qt\) on all survivors at the end. At exact states the
kernels are those of \eqref{algebra:kernels}, with \(Pv\le v\)
for \(v_i=\sqrt{M_i}\asymp1\). More generally, the estimates
here use only \(Pv\le v\) with \(v_i\asymp1\), which gives
\(\sum_j P_{ij}\le v_i/\min_j v_j\) and
\(\|\mathcal P\|\le\|P\|\le1\). Let \(W^0\) be
the restriction of \(W\) to \(J_{\mathrm{in}}\) in
Theorem~\ref{bridge:final}, and denote the corresponding kernels
by \(P_{\mathrm{init}}\) and \(\mathcal P_{\mathrm{init}}\).

\paragraph{Scale hierarchy guide.}
The comparison window runs from the start of the layer of
variance \(S\) to the end of the target layer, where
\begin{equation}\label{windows:clock}
 S=
 \begin{cases}
  \min\{T_i:T_i\ge\tau^{49/50}\}, & T_0\ge\tau^{49/50},\\
  T_0, &T_0<\tau^{49/50}.
 \end{cases}
\end{equation}
Call these the late and early cases, respectively.
Since \(\tau^{49/50}/T=q\tau^{-1/50}>1\), in the late case
the minimum is attained strictly before the target layer.
Start the comparison at
the exact state with all \(t_i=S\), after any protection at
that boundary. Write \(P_{\mathrm{beg}}\) for its kernel on
\(J_{\mathrm{beg}}\). The comparison includes every subsequent
protection within the window. For \(S=T_0\) it starts at
\(P_{\mathrm{init}}\) or a principal compression thereof.

Let
\[
               r=\tau/S,\qquad w_i=\tau/t_i .
\]
We have throughout
\begin{equation}\label{windows:range}
 \begin{gathered}
 \tau\le t\le S\le q^{-1}\tau^{49/50}\le q^{-1}\tau^{31/32},\\
 q\tau^{1/16}\le q\tau^{1/50}\le r\le \tau/t\le w_i
                  \le\min\{1,\tau/(qt)\}.
 \end{gathered}
\end{equation}
Indeed \(S<\tau^{49/50}\) in the early case. In the late case
\(\tau^{49/50}\le S\le q^{-1}\tau^{49/50}\) by minimality
of \(S\), so \(r\le\tau^{1/50}\). The bound \(w_i\le1\) uses
\(t_i\ge\tau\). At a boundary where the physical clock does
not change one may use that clock as \(t\). On the target layer
\(q\le w_i\le1\). For an active site selected for an ordinary
query, \(t_i=t\ge\tau/q\), hence \(w_i\le q\). This last
inequality ensures compatibility with the change of clock
even in the last batch. We use the weaker bounds with exponents
\(31/32\) and \(1/16\) in estimates that need no finer tuning.

At the beginning of a window and immediately before a protection
assume the normalized Nash inequality
\begin{equation}\label{windows:nash}
 \|f\|_2^2\le \ct_R t^4\|f\|_1^2+
       \ct_R t^{-1/2000}\langle f,(I-P)f\rangle,\qquad f\in\C^J .
\end{equation}
Under the hypotheses of Theorem~\ref{cut:nash}, this is
\eqref{cut:nashbound} for the zero extension of \(M_J^{-1/2}f\),
by \eqref{cut:conjugate} and \(M_i\asymp1\). Further principal
compression preserves the inequality by extension by zero. At
the initial state \eqref{bridge:finalbounds} gives
\begin{equation}\label{windows:start}
 \sup_j\|P_{\mathrm{init}}e_j\|_2
   = T_0\sup_j\left(\sum_i |W^0_{ij}|^4\right)^{1/2}
   \le\ct T_0 d^{-.999/2}\le\ct T_0^{5/6}.
\end{equation}

\begin{lemma}\label{windows:filter}
Assume \eqref{windows:nash} at the beginning of a window
starting at \(t\). Let \(P_0\) denote the kernel there or
a principal compression. For the spectral projection
\(\Pi_{\mathrm{low}}=\ind_{[0,t^{1/1000}]}(I-P_0)\),
\begin{equation}\label{windows:small}
            \sup_i(\Pi_{\mathrm{low}})_{ii}\le \ct_R t^4 .
\end{equation}
\end{lemma}

\begin{proof}
The proof of Corollary~\ref{cut:heat} uses only \eqref{windows:nash}
and the weight \(v\). At \(z=t^{1/1000}\) its projection bound reads
\[
 \sup_i(\Pi_{\mathrm{low}})_{ii}\le
    \ct_R(t^4+\exp(-c_R t^{1/2000-1/1000}))
    \le\ct_R' t^4 ,
\]
as \(t\le T_0\) with \(R\) fixed before \(d\).
\end{proof}

\subsection{One batch on the old active set}

Take the old set, the selection matrix \(Q\), the error \(\mathcal X\)
and the extension \(\widetilde P=\Gamma_Q(P)+\mathcal X\) in
\eqref{history:temporary-input}. The conditional information
can include the raw data in earlier separated lists. Here
\(p_*\) bounds the selection probabilities before the installation
decisions. The restriction \(w_i\le q\) at selected sites gives \(w\le Q\),
so \(w'=wQ^{-1}\le I\) on the whole old set, including sites
that exit.

\begin{lemma}\label{windows:increments}
Assume the selection probability bound \(p_*\) and the conditional
bounds \eqref{history:trial1}--\eqref{history:trial2} at \(t\),
as supplied by Proposition~\ref{ordinary:matrix}. The old-set
increment
\begin{equation}\label{windows:increment}
       E_b=\Gamma_{w'}(\widetilde P)-\Gamma_w(P)
\end{equation}
is well defined. With \(\epsilon_\tau'=\exp(-c'\tau^{-2/5})\),
it satisfies
\begin{align}
 \|E_b\|&\le \ct r^{-1}t^{1/4}L_g\le \ct\tau^{.16},
                                               \label{windows:jump}\\
 \|\E' E_b\|&\le \ct p_*\tau^{15/256}+\epsilon_\tau',
                                               \label{windows:mean}\\
 \|\E' E_b^2\|&\le \ct p_*\tau^{30/256}+\epsilon_\tau'.
                                               \label{windows:second}
\end{align}
These bounds apply also to measurable choices among local trials
satisfying the same hypotheses. For the retained matrix
\(P^+=(\widetilde P)_{J'J'}\), \(J'\subseteq J\), one has
\begin{equation}\label{windows:after}
   \Gamma_{w'|_{J'}}(P^+)
                 \preceq[\Gamma_w(P)+E_b]_{J'J'} .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{windows:range} and \(L_g\le t^{-1/64}\),
\begin{equation}\label{windows:powers}
 \begin{aligned}
 r^{-1}t^{1/4}L_g&\le \ct\tau^{(31/32)(15/64)-1/16}
                        =\ct\tau^{337/2048}=o_d(1),\\
 r^{-1}t^{1/8}&\le \ct\tau^{(31/32)/8-1/16}
                          =\ct\tau^{15/256},\\
 r^{-2}t^{1/4}&\le \ct\tau^{(31/32)/4-2/16}
                          =\ct\tau^{30/256}.
 \end{aligned}
\end{equation}
Consequently \(\|\mathcal X\|\le r/2\), and
\(\|I-w'\|\,\|\widetilde P\|\le (1-r)(1+r/2)\le1-r/2\).
Apply \eqref{history:general} in Lemma~\ref{history:temporary}
at \(t\) and insert \eqref{windows:powers}. Since
\(337/2048>.16\) and \(30/256>15/256\), this gives
\eqref{windows:jump}--\eqref{windows:second}. The tail terms satisfy
\[
 \ct r^{-2}e^{-c/(2\sqrt t)}
 \le \ct_q \tau^{-1/8}\exp(-c\sqrt q\,\tau^{-31/64}/2)
 \le \epsilon_\tau'
\]
for large \(d\), since \(31/64>2/5\).
The order assertion \eqref{windows:after} follows from
\eqref{windows:compress}.
\end{proof}

\subsection{Changes at layer boundaries}

Assume there is at most one protection at each boundary and that
the exact kernels on the two sides of such an operation satisfy
\begin{equation}\label{windows:boundary}
 \|P^+-(P^-)_{J^+J^+}\|+
 \|\Re\mathcal P^+-(\Re\mathcal P^-)_{J^+J^+}\|
 \le \ct_0 t^{.0775}.
\end{equation}
Here \(t\) is the clock at the boundary, \(J^+\) is the retained
set, and the bound includes all groups installed in the operation.
The clocks of retained sites stay unchanged. For each open window
let \(w^+\) be the restriction to \(J^+\). With a fixed
\(\ct_{\mathrm{pr}}\) depending on \(\ct_0,q\), we have
\begin{align}
 \|\Gamma_{w^+}(P^+)-
       \Gamma_{w^+}((P^-)_{J^+J^+})\|
             &\le \ct_{\mathrm{pr}}\tau^{.055}, \label{windows:protection}\\
 \|\Re\mathcal P^+-(\Re\mathcal P^-)_{J^+J^+}\|
             &\le \ct_{\mathrm{pr}} t^{.0775}. \label{windows:phasecost}
\end{align}
Indeed, with \(D=I-w^+\) and \(P_*=(P^-)_{J^+J^+}\),
the inverse difference formula gives
\[
 \Gamma_{w^+}(P^+)-\Gamma_{w^+}(P_*)
  =\sqrt{w^+}(I-P^+D)^{-1}(P^+-P_*)(I-DP_*)^{-1}\sqrt{w^+}.
\]
The outer operators have norm at most \(\sqrt{2/r}\) by
Lemma~\ref{windows:order}. Thus the norm on the left is at most
\[
  2\ct_0 r^{-1}t^{.0775}
   \le \ct_{0,q}\tau^{-1/50+(49/50).0775}
   =\ct_{0,q}\tau^{.05595},
\]
which proves \eqref{windows:protection}. The phase estimate is
already part of \eqref{windows:boundary}.

Start the deterministic allowance \(\delta_{\mathrm{pr}}\)
at zero and add \(\ct_{\mathrm{pr}}\tau^{.055}\) at each
scheduled protection crossed, even if it makes no change.
There are at most \(1+\log(S/\tau)/\log(1/q)\) boundaries. Thus
\begin{equation}\label{windows:budget}
           0\le \delta_{\mathrm{pr}}\le \ct_{q,{\mathrm{pr}}}\tau^{.055}\log(2/\tau)
                    =o(\tau^{.047}).
\end{equation}
This bound is independent of the number of groups at any
one boundary. On the current set define
\begin{equation}\label{windows:test}
 A_0=\Gamma_r(P_{\mathrm{beg}}),\qquad
               H_b=\Gamma_w(P)-(A_0)_{JJ}-\delta_{\mathrm{pr}} I_J .
\end{equation}
At the start all \(w_i=r\), so \(H_{\mathrm{beg}}=0\). Across a
protection, \eqref{windows:protection} and
\eqref{windows:compress} give
\[
                      H^+\preceq (H^-)_{J^+J^+}.
\]
Pure compressions have this property even with no increase
of \(\delta_{\mathrm{pr}}\). For the ordinary increment
\eqref{windows:increment}, \eqref{windows:after} gives
\begin{equation}\label{windows:comparison}
                      H_{b+1}\preceq[H_b+E_b]_{J'J'} .
\end{equation}
A change of layer with no physical update changes neither
\(w_i\) nor \(H_b\). Each window retains its own original
matrix \(A_0\), even if some indices of \(J_{\mathrm{beg}}\) have
since been removed.

\paragraph{Cost of an exponential test.}
Take \(s=\tau^{-.049}\). For a cube \(C\) fixed by the prior
information, let \(E_{b,C}\) denote the principal block of an
admissible trial on \(J\cap C\). With zero extension on \(C\),
\((E_{b,C})^2\preceq[E_b^2]_{CC}\).
Using \eqref{windows:jump} for the maximum and
\eqref{windows:mean}, \eqref{windows:second} for the moments
in Lemma~\ref{windows:increments} gives
\begin{align}
 s\|E_{b,C}\|&\le \ct\tau^{.111},\nonumber\\
 s\|\E' E_{b,C}\|+s^2\|\E'(E_{b,C})^2\|
 &\le \ct p_*\big(\tau^{15/256-.049}
                +\tau^{30/256-.098}\big)+e^{-c''\tau^{-2/5}}.
 \label{windows:tracecost}
\end{align}
The two powers in the second line are \(.00959375\) and
\(.0191875\). Lemma~\ref{local:schedule} gives
\[
 \sum_{\mathrm{window}}p_*\le \ct_q d^4\log^2(2/\tau),
 \qquad
 \log(2+\#\text{ batches in the window})
                    \le \ct_q d^3\log(2/\tau).
\]
By \eqref{local:cost}, the sum of the second line of
\eqref{windows:tracecost} over the window is at most
\[
 \ct\tau^{.00959375-.001}
   +\exp(\ct_q d^3\log(2/\tau)-c''\tau^{-2/5})=o_d(1)
\]
uniformly for \(\tau\le T_0\). In particular, the product of
one plus a fixed multiple of each such cost is bounded.
In the normalized trace \(|C|^{-1}\Tr\exp(s(H_b)_{J\cap C,J\cap C})\),
an eigenvalue above \(\tau^{.047}/2\) in
that block contributes at least
\[
             |C|^{-1}\exp(\tfrac12\tau^{-1/500}).
\]
On a cube of side \(L(\tau)\) we have
\(\log |C|\le \ct' d^3\log(2/\tau)=o_d(\tau^{-1/500})\).
The allowance in \eqref{windows:test} has already been
subtracted in these estimates. Its increase causes no
growth of the trace, by order and interlacing of eigenvalues
under compression.

We separate the matrix hypothesis for the return estimate
from the local tests. Passing from trial estimates to these tests
requires an approximation on each prescribed cube. At the start of the target layer and
after each of its batches, following any required freezes,
the relevant condition is
\begin{equation}\label{windows:global}
              H_b\preceq \tau^{.047}I_J.
\end{equation}
This is an inequality on the entire remaining active set. If another operation of
pure compression is inserted, \eqref{windows:global} still
holds. The same is true across a protection when its cost is
included in \(\delta_{\mathrm{pr}}\).

\paragraph{The phase at the start of a layer.}
For the phase test, \eqref{bridge:finalbounds} gives
\(\Re\mathcal P_{\mathrm{init}}\preceq\ct d^{-.034}I\preceq I/2\).
On an ordinary layer
of clock \(t\), assume the following implication from the
local phase tests. If its starting upper bound is
\(\vartheta_{\mathrm{in}} I\), \(1/2\le \vartheta_{\mathrm{in}}\le2/3\), then at every
checked prefix after freezing,
\begin{equation}\label{windows:phasecheck}
         \Re\mathcal P\preceq (\vartheta_{\mathrm{in}}+t^{1/24})I .
\end{equation}
For the first layer set \(\vartheta_0=1/2\). On going to the next
layer use the deterministic recurrence
\[
 \vartheta_{n+1}=\vartheta_n+T_n^{1/24}
       +\ind_{\{\text{protection at }T_{n+1}\}}
                          \ct_{\mathrm{pr}} T_{n+1}^{.0775}.
\]
A scheduled protection can be counted even when it makes no
change. By \eqref{windows:phasecost} and interlacing the new
initial upper bound holds with \(\vartheta_{\mathrm{in}}=\vartheta_{n+1}\).
The increase over all layers is at most
\[
       \frac{T_0^{1/24}}{1-q^{1/24}}
             +\ct_{\mathrm{pr}}\frac{T_0^{.0775}}{1-q^{.0775}}=o_d(1).
\]
Thus all the required \(\vartheta_{\mathrm{in}}\) are in the stipulated
interval, and
\begin{equation}\label{windows:phase}
                      \Re(I-\mathcal P)\succeq I/3
\end{equation}
at every checked state, including both sides of a protection.
This allows the fixed gap \(g=1/3\) in the next batch. The
temporary solution within a batch uses its own gap estimate.
The argument does not require an upper bound of \(2/3\) on
an untested temporary phase.

\subsection{Three-step returns}

\begin{theorem}\label{windows:triangle}
Assume \eqref{windows:nash} at the window start,
\eqref{windows:start} in the early case and
\eqref{windows:budget}--\eqref{windows:test}. Consider the
state before a batch of the target layer, or the checked state
at its end. Suppose this state satisfies \eqref{windows:global}
and
\begin{equation}\label{windows:fourth}
             \Phi_i=T^{1/2}\sum_{j\in J}|W_{ij}|^4\le \ct_\Phi
                         \qquad(i\in J)
\end{equation}
for a fixed constant \(\ct_\Phi\). Uniformly for all such states
and for every \(i\in J\),
\begin{equation}\label{windows:returns}
  \mathcal T_i(J,J)
     :=T^{3/2}\sum_{\alpha,j\in J}
               |W_{i\alpha}|^2|W_{\alpha j}|^2|W_{ji}|^2
                         \le \ct_R T^{1/64}.
\end{equation}
The same upper bound holds on any smaller sets of summation,
including sets chosen using the state.
\end{theorem}

\begin{proof}
For the current row put \(z_j=T|W_{ij}|^2\) and
\(u=w^{-1/2}z\). Extend \(u\) by zero to \(J_{\mathrm{beg}}\).
By \(t_i,t_j\in[qT,T]\) we have \(0\le qz_j\le P_{ij}\).
Hence \(Pv\le v\) and \(v_j\asymp1\) give
\begin{align}
 \|z\|_1&\le(q\min_j v_j)^{-1}v_i\le\ct,&
 \|z\|_2^2&=T^{3/2}\Phi_i,\nonumber\\
 \|u\|_1&\le \ct,&
 \|u\|_2^2&\le \ct\tau^{3/2} .
 \label{windows:row}
\end{align}
For the second line we used \eqref{windows:fourth} and
\(w_j\ge q\) on the target layer, with \(\tau=qT\).
Expanding the quadratic form gives
\begin{align*}
 z^{\trp}Pz
 &=T^2\sum_{\alpha,j\in J}\sqrt{t_\alpha t_j}
              |W_{i\alpha}|^2|W_{\alpha j}|^2|W_{ji}|^2
 \ge q T^{3/2}\mathcal T_i(J,J) .
\end{align*}
On this layer \eqref{windows:compress}, \eqref{windows:test}
and \eqref{windows:global} imply
\begin{equation}\label{windows:rowcomparison}
 z^{\trp}Pz\le u^{\trp}\Gamma_w(P)u
       \le u^{\trp}A_0 u+
                          (\delta_{\mathrm{pr}}+\tau^{.047})\|u\|_2^2 .
\end{equation}
The form involving \(\Gamma_w(P)\) is on \(J\), and that
involving \(A_0\) uses the zero extension. By \eqref{windows:budget}
and \eqref{windows:row} the last term on the right is at most
\(\ct\tau^{3/2+.047}\).

In the early case we use \(S=T_0<\tau^{49/50}\le\tau^{31/32}\). For
\(-1\le x\le1\) the multiplier \(rx/(1-(1-r)x)\) has
absolute value at most \(|x|\). Hence
\begin{align*}
  u^{\trp}A_0 u
   &\le\|u\|_2\|P_{\mathrm{beg}}u\|_2
    \le\|u\|_2\|u\|_1\sup_j\|P_{\mathrm{beg}}e_j\|_2\\
   &\le \ct\tau^{3/4} T_0^{5/6}
    \le \ct\tau^{3/4+(31/32)(5/6)}
    \le \ct\tau^{3/2+1/50}
\end{align*}
by \eqref{windows:start}, \eqref{windows:row} and
\(3/4+(31/32)(5/6)-3/2=11/192>1/50\).

In the late case apply Lemma~\ref{windows:filter} at
\(t=S\) with \(P_0=P_{\mathrm{beg}}\).
By \eqref{windows:small},
\[
 |(\Pi_{\mathrm{low}})_{ij}|
   \le\|\Pi_{\mathrm{low}}e_i\|\|\Pi_{\mathrm{low}}e_j\|
   \le\ct_R S^4 .
\]
On its range \(A_0\) is a contraction. On the complementary
spectral subspace, \(1-x\ge S^{1/1000}\) and
\[
 1-(1-r)x=r+(1-r)(1-x)\ge \tfrac12 S^{1/1000},
 \qquad
 \frac{r x}{1-(1-r)x}\le2r S^{-1/1000}
\]
since \(r\le\tau^{1/50}\le1/2\). Consequently
\begin{align*}
    u^{\trp}A_0u
    &\le \ct_R S^4\|u\|_1^2+2r S^{-1/1000}\|u\|_2^2\\
    &\le \ct_R\left(\tau^{4(49/50)}
            +\tau^{3/2+1/50-49/50000}\right)
     \le \ct_R\tau^{3/2+.019}.
\end{align*}
Here we used both bounds on \(S\), since
\(S^4\le q^{-4}\tau^{4(49/50)}\) and
\(r S^{-1/1000}\le\tau^{1/50-49/50000}
=\tau^{.01902}\). Both calculations apply to every \(u\)
satisfying \eqref{windows:row}, including a row chosen at the
later random state. By \eqref{windows:rowcomparison},
\[
  \mathcal T_i(J,J)
     \le \ct_R T^{-3/2}(\tau^{3/2+.019}+\tau^{3/2+.047})
     \le \ct_R' T^{1/64},
\]
since \(\tau=qT\) and \(.047>.019>1/64\).
The same bound holds on subsets by nonnegativity.
\end{proof}

At the start of the target layer and at each checked prefix we
use \eqref{windows:global} for the next ordinary batch. At such a state \eqref{windows:fourth} is
the existing bound before the batch. Theorem~\ref{windows:triangle}
therefore supplies the three-step estimate used to control
that batch. Any site leaving through a row test on the new
state need not supply \eqref{windows:fourth} there. Simultaneously
open windows use the same physical updates and the same
decreasing active sets. All their endpoints are deterministic,
and none uses a future report.

\section{Local tests and stopping rules}\label{sec:stop}

We test all translates of a cube, allowing different cubes to
signal at different times. The relevant probability concerns a
prescribed list of separated regions. At each batch the entire
past, including all previous decisions in all regions, is fixed.
Locality is required only for the new observations used to bound
the change of each test.

\subsection{The input to a local comparison}\label{sec:local}

Use the schedule and lists of Section~\ref{sec:update} at a
layer \(t=T_n\) and the windows of \eqref{windows:clock}, one
per target layer. The bounds relating \(t\) to the endpoint
\(\tau\) are those of \eqref{windows:range}. In particular
\(r=\tau/S\ge q\tau^{1/16}\). The notation \(\varepsilon_t\)
denotes a bound \(\ct\exp(-c/\sqrt t)\), with constants allowed
to change between estimates. The following test bounds are uniform
in the admitted periods and apply for fixed \(1/2<q<1\)
under the same numerical assumptions.

Write \(P,\mathcal P\) for the kernels on the old active set
\(J\), \(H=\Re\mathcal P\) and \(\widetilde P,\widetilde{\mathcal P}\)
for the extensions in \eqref{ordinary:X}. For the selected
active centers \(\mathcal A\), including both answers, we have
\(Q=I-(1-q)\Pi_{\mathcal A}\). On a pair lost to a hit the
extension retains the temporary change. In particular \(\widetilde P\)
has nonnegative entries. An information query can affect the
active kernels only through a pure freeze. Such freezes restrict
each extension to a principal block. The superscripts \(+\) and
\(\phi\) will distinguish the errors for \(P\) and
\(\Re\mathcal P\), respectively.

\begin{assumption}[Ordinary numerical estimates]\label{local:input}
At the exact states in use, \(P\) is a symmetric contraction
with nonnegative entries and zero diagonal. Before a batch assume
\begin{equation}\label{local:space}
 \sup_i\|P e_i\|_2\le \ct t^{1/2},\qquad
 \sup_i\sum_{\dist_\infty(i,j)>R(t)}P_{ij}\le\varepsilon_t .
\end{equation}
Use \(1\le L_g\le t^{-1/64}\). For each eligible active site \(\alpha\)
there are real symmetric trial errors
\(\mathcal X_\alpha^\nu(I_\alpha,\chi_\alpha)\), \(\nu\in\{+,\phi\}\), computed from the old
state and the indicated data. The finite choice \(\chi_\alpha\) on a hit
includes approval and refusal. On a miss there is just the temporary
step. The matrices are supported on \(Q_{D(t)}(\alpha)\) on both indices.
For each superscript, suppressed here, assume
\begin{align}
  \sup_{\alpha,I_\alpha,\chi_\alpha}\|\mathcal X_\alpha\|&\le \ct t^{1/4} L_g,\notag\\
  \left\|\sum_\alpha c_\alpha\E_\alpha \mathcal X_\alpha\right\|
      &\le \ct t^{1/8}+\varepsilon_t,\qquad 0\le c_\alpha\le1,\notag\\
  \sum_\alpha \E_\alpha\|\mathcal X_\alpha f\|^2
      &\le (\ct t^{1/4}+\varepsilon_t)\|f\|^2.                       \label{local:one}
\end{align}
Here each \(\E_\alpha\) uses any single-site law allowed by
\eqref{local:raw-law}, and the inequalities hold for every assignment
of one choice per candidate and possible answer. In each realized
batch one can use the actual choices so that
\begin{equation}\label{local:fit}
 \begin{aligned}
 \left\|\widetilde P-\Gamma_Q(P)-\sum_{\alpha\in\mathcal A}\mathcal X_\alpha^+\right\|
     &\le\varepsilon_t,\\
 \left\|\Re\widetilde{\mathcal P}-\Re\Gamma_Q(\mathcal P)
                         -\sum_{\alpha\in\mathcal A}\mathcal X_\alpha^\phi\right\|
     &\le\varepsilon_t .
 \end{aligned}
\end{equation}
The spatial tail bound of \eqref{local:space} is also required
at the new exact state and at a window start. The column norm
bound is used only before a batch.
\end{assumption}

To verify \eqref{local:space} before an observation,
\eqref{ordinary:basic} gives
\[
     \|Pe_i\|^2\le t^2\|W\|_{\max}^2\|We_i\|^2\le\ct t .
\]
The tail follows from \eqref{admit:tails} and \eqref{admit:active}
at the common large cutoff. Contraction follows from
\eqref{algebra:masses}. For \eqref{local:one}--\eqref{local:fit}
take the errors in \eqref{ordinary:trialX}, since
\(t^{1/4}L_g^2\le t^{1/4-2/64}\le t^{1/8}\).
Proposition~\ref{ordinary:matrix} uses
\eqref{local:raw-law} for each one-site trial. Its restriction to
a cube uses \eqref{ordinary:zpatch} for a realized batch but
\eqref{ordinary:ztail} for the sum over all candidates. The latter
is essential for uniformity in the period. We use
Assumption~\ref{local:input} throughout the matrix tests below.

\begin{lemma}[Conditional matrix bounds]\label{local:batch}
Under Assumption~\ref{local:input}, let \(Z^\nu\) be the sum of
\(\mathcal X_\alpha^\nu\) over the selected active candidates in a
list of cells. For arbitrary measurable decisions made after
seeing the data of this list we have
\begin{align}
 \|Z^\nu\|&\le \ct t^{1/4}L_g,\qquad
 \|\E' Z^\nu\|\le \ct p_* t^{1/8}+\varepsilon_t,\notag\\
 \|\E'[(Z^\nu)^2]\|&\le \ct p_*t^{1/4}+\varepsilon_t.
                                                \label{local:batch-bounds}
\end{align}
The conclusion also holds for the whole batch with its decisions,
in agreement with \eqref{ordinary:batch}.
\end{lemma}

\begin{proof}
At most one candidate is selected in each cell. The selected
supports are disjoint by Lemma~\ref{local:schedule}. Hence the
norm is bounded by the maximum norm of the summands and the
squared output norms add. In particular
\[
 \E'\|Z^\nu f\|^2
 =\sum_\alpha \PP'(\alpha\text{ selected})\,
         \E'_\alpha\|\mathcal X_\alpha^\nu(I_\alpha,\chi_\alpha)f\|^2 ,
\]
where terms of zero selection probability are omitted. Given
selection, the answer law satisfies \eqref{local:raw-law}.
Given selection and the answer, use the marginal probabilities
of the decisions. Both this sum and the analogous linear sum
for \(\E' Z^\nu\) are averages over deterministic assignments
under the product of those marginals, as in
\eqref{history:install}. Thus \eqref{local:one} gives the two
moment bounds with
\(c_\alpha=\PP'(\alpha\text{ selected})/p_*\) for \(p_*>0\).
For \(p_*=0\) the sum vanishes. In particular a decision maximizing
a local upper bound incurs no factor for the number of choices.
\end{proof}

\subsection{Truncation of local trials}

For \(F=P\) or \(\mathcal P\), let \(F^R\) be its truncation
to distance \(R(t)\). It is a contraction by \(|F^R|\le P\)
entrywise, with \(\|F-F^R\|\le\varepsilon_t\) by symmetry and
\eqref{local:space}. The diagonal is zero and the selected
centers are at distances greater than \(R(t)\), so the block
on \(\mathcal A\times\mathcal A\) vanishes. It follows that
\begin{align}
 \Gamma_Q(F^R)&= F^R+\sum_{\alpha\in\mathcal A}B_\alpha(F^R),\notag\\
 B_\alpha(F^R)&=(\sqrt q-1)(e_\alpha \mathbf p_\alpha^{\trp}+\mathbf p_\alpha e_\alpha^{\trp})
                     +(1-q)\mathbf p_\alpha \mathbf p_\alpha^{\trp},\qquad \mathbf p_\alpha=F^R e_\alpha .
                                                                    \label{local:split}
\end{align}
Indeed \(((I-Q)F^R)^2=0\). In the two surviving terms
\[
 \Gamma_Q(F^R)=\sqrt Q F^R\sqrt Q+
       (1-q)\sqrt Q F^R\Pi_{\mathcal A} F^R\sqrt Q
\]
use \(\sqrt Q=I+(\sqrt q-1)\Pi_{\mathcal A}\) and
\(\Pi_{\mathcal A}F^R\Pi_{\mathcal A}=0\).
Replacing \(\Gamma_Q(F)\) by \(\Gamma_Q(F^R)\) costs at most
\(\ct_q\varepsilon_t\) by the inverse difference formula and
\(Q\ge qI\). In a fixed list of cells let \(\mathsf b\) be the
real part of the sum of the \(B_\alpha\) in \eqref{local:split}
for \(F=\mathcal P\). Its summands have disjoint supports, and
\begin{equation}\label{local:b-moment}
                \|\mathsf b\|\le \ct t^{1/2},\qquad
                       \|\E' \mathsf b^2\|\le \ct p_* .
\end{equation}
Indeed \(\|\mathbf p_\alpha\|\le\ct t^{1/2}\) by
\eqref{local:space}, which gives the norm bound by disjointness.
For \(f\in\C^J\),
\[
 \sum_\alpha\|B_\alpha(F^R)f\|^2
 \le\ct\sum_\alpha\big(|f_\alpha|^2+
                   |\mathbf p_\alpha^{\trp}f|^2\big)
 \le\ct\big(\|f\|^2+\|F^R f\|^2\big)\le2\ct\|f\|^2 .
\]
Complex symmetry gives the same estimate with \(B_\alpha\)
conjugated, hence also with its Hermitian part. As the squared
output norms add over selected centers, weighting by their
selection probabilities gives \(\E'\|\mathsf b f\|^2\le\ct p_*\|f\|^2\).

For a real kernel use a test scale \(u\) and a virtual endpoint
\(\zeta\). Take \((u,\zeta)=(t,qt)\) in the signed test and
\((u,\zeta)=(\tau,\tau)\) in the long window. Put
\[
 w_i=\zeta/t_i,\qquad w'=w Q^{-1},\qquad
      E_b=\Gamma_{w'}(\widetilde P)-\Gamma_w(P).
\]
Here \(t_i\in\{t,qt\}\) is the clock just before the batch.
In each case take the cell list of scale \(u\).

\begin{lemma}[Local trial blocks]\label{local:matching}
For each test cube \(B\), compute \(Q_{\mathrm{loc}}\) using just the
selected active slots in its cell list. With \(Z^+\) from
Lemma~\ref{local:batch} in this list, use the trial
\begin{equation}\label{local:positive-trial}
 E_b^\chi=\Gamma_{w Q_{\mathrm{loc}}^{-1}}
        \big(\Gamma_{Q_{\mathrm{loc}}}(P)+Z^+\big)-\Gamma_w(P).
\end{equation}
For at least one of the local choices the \(B\) block of \(E_b^\chi\)
agrees with that of \(E_b\) within \(\exp(-c u^{-2/5})\) in operator
norm, with the stronger bound \(\varepsilon_t\) in the signed test.
For a phase test of scale \(t\), put \(C=B^{+4L(t)}\). On
the \(C\) block we can approximate \(\Re\widetilde{\mathcal P}\)
within \(\ct_q\varepsilon_t\) by
\[
                   \Re\mathcal P^R+\mathsf b+ Z^\phi
\]
using just the list of \(B\) and one of the local choices.
\end{lemma}

\begin{proof}
Use the actual choices on the list for the comparison. For
the phase test, centers outside the list are at distance greater
than \(6L(t)\) from \(C\). Their blocks in \eqref{local:split}
and \eqref{local:fit} thus miss \(C\), proving the phase claim.

For the positive claim truncate the inner deterministic transform
as in \eqref{local:split}, in both the full and the local computation.
The two matrices \(M\) to which the outer transform is then applied
have propagation at most \(2D(t)\). Each has norm at most
\(1+\ct_q t^{1/4}L_g\).
For the inner transform use contraction from
Lemma~\ref{algebra:composition} and for the selected errors use
Lemma~\ref{local:batch}. The same norm bound holds for the
untruncated matrices, including the actual extension.

Let \(w''\) denote the updated weight in either transform,
with \(r=\tau/S\) in a long window and \(r=q\) in the signed test.
By \eqref{windows:powers} and \(L_g\le t^{-1/64}\),
\[
 \|(I-w'')M\|
 \le(1-r)(1+\ct_q t^{1/4}L_g)\le1-r/2 .
\]
Replacing the actual or trial input by its finite range version
costs at most \(\ct r^{-2}\varepsilon_t\) by the inverse difference
formula. Truncate the outer series after \(\lceil u^{-1}\rceil\)
factors of \(M\). The norm of the remainder is bounded by
\[
 \ct\sum_{j\ge\lceil u^{-1}\rceil}(1-r/2)^j
       \le\ct' r^{-1}e^{-r/(2u)} .
\]
All paths starting in \(B\) in the retained terms stay within
distance
\[
 2D(t)\lceil u^{-1}\rceil\le 8u^{-12d^2-1}
     \le 8u^{2d^2-1}L(u)=o_d(L(u))
\]
of that cube. The finite range inputs and diagonal weights
agree there by \eqref{local:split}, the support of the trial
errors and the \(10L(u)\) enlargement in the cell list.
Thus the truncated products on \(B\) agree exactly.
The combined error in a window is bounded by
\[
 \ct r^{-2}\varepsilon_t+\ct r^{-1}\exp(-r/(2u))
 \le\exp(-c u^{-2/5}),
\]
since \(t\le q^{-1}u^{31/32}\) and \(r\ge q u^{1/16}\).
For \(u=t,\ r=q\) we obtain \(\varepsilon_t\).
The argument is uniform in the number of cells meeting the enlarged
cube since the truncation error is estimated in operator norm for
the entire sum.
\end{proof}

\subsection{Deterministic consequences of the tests}

At a test time we inspect all translates of the designated cube. A
block on the present active set means the intersection with that
set. An empty block cannot signal. The signed test of
\eqref{history:test} instead keeps all the old summands on the fixed
ambient lattice. The tests at a batch use the state with the hit
groups removed, after the common reset and before pure freezing for
alarms. Freeze all still active members of every signaling cube.
Additional pure freezes may be taken at the same time. A pure
freeze leaves all physical values fixed, so it compresses both
current kernels to principal submatrices. In particular the proofs
allow the union of the sets to be frozen to depend on all the tests.

\begin{lemma}[Averaging translates]\label{local:translate}
Let \(L\mid N\) and let \(M\) be Hermitian on a subset of the
torus. Suppose every compression to a cube of side \(L\) satisfies
the upper bound \(hI\). Suppose also that
\(\|M-M_0\|\le\epsilon\) for a Hermitian \(M_0\) of propagation
at most \(l<L/2\), meaning that its entries vanish past distance
\(l\). Then
\[
      M\preceq
       \left(h+2\epsilon+4d(l+1)L^{-1}\|M_0\|\right)I .
\]
\end{lemma}

\begin{proof}
Tile the torus by cubes of side \(L\), and let \(\mathcal D\)
retain just the diagonal blocks. Since this map is contractive,
\(\mathcal D M\preceq hI\) and
\(\|(I-\mathcal D)(M-M_0)\|\le2\epsilon\).
The difference \(M_0-\mathcal D M_0\) has both indices
in the strips of width \(l+1\) along the tile boundaries, and norm
at most \(2\|M_0\|\). Under a uniform translation of the tiling a
site is in these strips with probability at most \(2d(l+1)/L\).
For the projection \(D_{\mathrm{strip}}\) onto those strips this gives
\begin{align*}
 \langle f,Mf\rangle
  &\le (h+2\epsilon)\|f\|^2+
      2\|M_0\|\,\E_{\mathrm{shift}}\|D_{\mathrm{strip}} f\|^2\\
  &\le \big(h+2\epsilon+4d(l+1)L^{-1}\|M_0\|\big)\|f\|^2 . \qedhere
\end{align*}
\end{proof}

\begin{proposition}[Layer phase test]\label{local:phase-global}
Let \(1/2\le \vartheta_{\mathrm{in}}\le2/3\) be known at the beginning of a
layer with \(H\preceq \vartheta_{\mathrm{in}}I\) there. Test at each batch end
for a translate \(B\) of side \(L(t)\) with
\begin{equation}\label{local:phase-trigger}
            \lambda_{\max}(H_B)> \vartheta_{\mathrm{in}}+t^{1/24}/2 .
\end{equation}
After the freezes at each test one has
\[
                     H\preceq (\vartheta_{\mathrm{in}}+t^{1/24})I .
\]
The initial bound is taken after any protection at the start.
\end{proposition}

\begin{proof}
All surviving cube blocks satisfy the test bound by compression.
Since \(L(t)\mid K(t)\mid N\), we may apply
Lemma~\ref{local:translate} to \(H\). Use the truncation to
\(R(t)\), of norm at most one by domination by \(P\).
By \eqref{local:space}, the total error is bounded by
\[
  2\varepsilon_t+4d(R(t)+1)/L(t)
   \le2\varepsilon_t+12d t^{4d^2}=o_d(t^{1/24}).
\]
This proves the implication \eqref{windows:phasecheck}.
\end{proof}

Write \(H_{\mathrm{win}}=H_b\) for the comparison matrix in
\eqref{windows:test}, with allowance \(\delta_{\mathrm{pr}}\).
Initially \(H_{\mathrm{win}}=0\). It suffices that each intervening
protection, with \(J'\subseteq J\), have an allowance increase
\(\Delta\delta_{\mathrm{pr}}\ge0\) satisfying
\begin{equation}\label{local:charge}
 \Gamma_{w|_{J'}}(P^+)
     \preceq [\Gamma_w(P)]_{J'J'}+\Delta\delta_{\mathrm{pr}} I .
\end{equation}
Such an increase may depend on the protection outcome. In the
construction \eqref{local:charge} follows with
\(\Delta\delta_{\mathrm{pr}}=\ct_{\mathrm{pr}}\tau^{.055}\)
from \eqref{windows:protection} and \eqref{windows:compress}.
For a pure freeze there is no increase. The comparison starts
after the protection at its first boundary, if any.

\begin{proposition}[Window test]\label{local:window-global}
At the start of the target layer with final clock \(\tau\), and
after each of its ordinary batches, test every translate \(B\) of
side \(L(\tau)\) for
\begin{equation}\label{local:window-trigger}
           \lambda_{\max}((H_{\mathrm{win}})_B)>\tau^{.047}/2 .
\end{equation}
After freezing at these tests,
\begin{equation}\label{local:window-conclusion}
       \Gamma_w(P)\preceq (A_0)_{JJ}+(\delta_{\mathrm{pr}}+\tau^{.047})I .
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{windows:compress}, the surviving principal blocks
satisfy the local upper bounds even with \(\Gamma_w\) recomputed
on the smaller set. Apply Lemma~\ref{local:translate} to
\(M=\Gamma_w(P)-(A_0)_{JJ}\) with
\(h=\delta_{\mathrm{pr}}+\tau^{.047}/2\) and \(L=L(\tau)\mid N\).
For the current and initial kernels truncate each input at its
own radius in \eqref{local:space}, at most \(R(\tau)\).
Keep at most \(\lceil\tau^{-1}\rceil\) factors in each series.
Since both comparison weights are at least \(rI\), the calculation
in Lemma~\ref{local:matching} yields an error at most
\(\exp(-c\tau^{-2/5})\) and propagation at most
\(l=R(\tau)\lceil\tau^{-1}\rceil\). The truncated difference has
norm at most three by contraction of the original transforms.
As
\[
 2e^{-c\tau^{-2/5}}+12d(l+1)/L(\tau)
       \le 2e^{-c\tau^{-2/5}}+\ct d\tau^{4d^2-1}
       =o_d(\tau^{.047}),
\]
we obtain \eqref{local:window-conclusion}, equivalently
\eqref{windows:global}.
\end{proof}

In layers using the signed record, the third test is exactly
\eqref{history:test} with threshold \(t^{1/24}/2\) on the norm of
each stored block of side \(L(t)\). The full error \(\mathcal X\) in
\eqref{history:temporary-input} satisfies \eqref{history:trial1}
and \eqref{history:trial2} by \eqref{local:fit} and
Lemma~\ref{local:batch}, using \((X+Y)^2\preceq2X^2+2Y^2\).
Thus \eqref{history:jump} applies, and the signed record satisfies
\eqref{history:record} deterministically. In particular it remains
bounded on the cube after an alarm, since future summands vanish
there. One never compresses earlier stored summands in this test.

\subsection{The phase test on an enlarged cube}

Lemma~\ref{algebra:composition} shows that \(\Gamma_Q\) preserves a
scalar upper bound on the Hermitian part. This does not imply a
matrix inequality between the two Hermitian parts. We use a
larger cube with a penalty away from the tested region. For a test
cube \(B\) of side \(L=L(t)\), put
\begin{equation}\label{local:phase-trace}
 \begin{aligned}
 C&=B^{+4L},\qquad \Psi=\tfrac1{16}\Pi_{C\setminus B},\qquad
 s=t^{-1/20},\\
 F_B&=|C|^{-1}\Tr\exp\big(s(H_C-\Psi-\vartheta_{\mathrm{in}}I)\big).
 \end{aligned}
\end{equation}
In \eqref{local:phase-trace} the trace is on the current active
part of \(C\) and \(|C|\) is its full geometric volume. Initially
\(F_B\le1\). A pure compression decreases the trace by interlacing.
At a trigger \eqref{local:phase-trigger}, extend a witnessing
unit vector by zero across \(C\setminus B\). Since the penalty
vanishes on \(B\) and \(s t^{1/24}=t^{-1/120}\), this gives
\begin{equation}\label{local:phase-payoff}
               F_B\ge |C|^{-1}\exp(t^{-1/120}/2).
\end{equation}

\begin{lemma}[Effect of the deterministic transform]\label{local:det}
Before a batch assume \(H\preceq(\vartheta_{\mathrm{in}}+t^{1/24})I\).
Put \(V=(\mathcal P^R)_C\), \(A=\Re V-\Psi\), and let \(\mathsf b\) be
the restriction to \(C\) of the real part of the sum in
\eqref{local:split} for the cell list of \(B\). Then for every
selection of the slots,
\begin{equation}\label{local:det-trace}
 \frac{e^{-s \vartheta_{\mathrm{in}}}}{|C|}
    \big(\Tr e^{s(A+\mathsf b)}-\Tr e^{sA}\big)\le \ct_1 e^{-c s}.
\end{equation}
\end{lemma}

\begin{proof}
Split the sum as \(\mathsf b=\mathsf b_{\mathrm{in}}+
\mathsf b_{\mathrm{out}}\), according to whether the selected
center is in \(C\). Let \(Q_0\) be the selection diagonal on
the active part of \(C\). By \eqref{local:split},
\(A+\mathsf b_{\mathrm{in}}=\Re\Gamma_{Q_0}(V)-\Psi\).
Write \(\Theta=I-Q_0\) and
\(y=(I-\Theta V)^{-1}\sqrt{Q_0}u\), an invertible change of
vectors since \(\|\Theta V\|\le1-q\). Using
\(\sqrt{Q_0}u=y-\Theta Vy\) gives
\begin{align*}
 u^*(\Re\Gamma_{Q_0}(V))u
   &=\Re\langle y-\Theta Vy,Vy\rangle
     = y^*(\Re V)y-\|\sqrt\Theta Vy\|^2,\\
 \|y\|^2&\le\|u\|^2+\|\sqrt\Theta Vy\|^2,\\
 \|\sqrt\Psi y\|^2&\le
       \|\sqrt\Psi u\|^2+\|\sqrt{\Theta\Psi}Vy\|^2 .
\end{align*}
The last two inequalities follow from the row contraction
\((\sqrt{Q_0},\sqrt\Theta)\), acting coordinatewise. On a subspace
where \(y^*A y\le h\|y\|^2\), with
\(0\le h\le \vartheta_{\mathrm{in}}+t^{1/24}+\varepsilon_t\),
we obtain
\begin{align*}
 u^*(A+\mathsf b_{\mathrm{in}})u
 &\le h\|y\|^2+\|\sqrt\Psi y\|^2-\|\sqrt\Psi u\|^2
                     -\|\sqrt\Theta Vy\|^2\\
 &\le h\|u\|^2+(h+1/16-1)\|\sqrt\Theta Vy\|^2\le h\|u\|^2 ,
\end{align*}
since \(\vartheta_{\mathrm{in}}\le2/3\).
The eigenvalues of \(A\) are at most
\(\vartheta_{\mathrm{in}}+t^{1/24}+\varepsilon_t\) by
\eqref{local:space} and \(\Psi\succeq0\). In increasing order let them be
\(\lambda_1,\ldots,\lambda_l\). For each \(j\) take the space
spanned by the first \(j\) eigenvectors and pull it back by the
invertible map \(u\mapsto y\). With \(h=\max(0,\lambda_j)\)
the preceding bound on this \(j\)-dimensional space gives
\(\lambda_j(A+\mathsf b_{\mathrm{in}})\le\max(0,\lambda_j)\) by min--max.
Thus
\[
                  \Tr e^{s(A+\mathsf b_{\mathrm{in}})}\le\Tr e^{sA}+|C|.
\]

For a center outside \(C\) only the last term of
\(B_\alpha(\mathcal P^R)\) in \eqref{local:split} can survive
on \(C\times C\). Thus \(\mathsf b_{\mathrm{out}}\) has both
indices in \(D_{\mathrm{edge}}=\{i\in C:\dist_\infty(i,C^c)\le R(t)\}\).
For \(0\le v\le1\) define
\[
        A_v=A+\mathsf b_{\mathrm{in}}+v \mathsf b_{\mathrm{out}},\qquad
        \widehat A_v=A_v-\tfrac1{16}\Pi_B .
\]
All these matrices have norm bounded by a constant and propagation
at most \(2R(t)\). In \(\widehat A_v\) the penalty is uniform, so
the old bound and \eqref{local:b-moment} give
\[
 \lambda_{\max}(\widehat A_v)
 \le \vartheta_{\mathrm{in}}+t^{1/24}+\varepsilon_t+\ct\sqrt t-1/16
 \le \vartheta_{\mathrm{in}}-1/32 .
\]
For \(i\in D_{\mathrm{edge}}\), the diagonal entries at \(i\) of the
\(j\)th powers of \(A_v\) and \(\widehat A_v\) coincide for
\(j<j_0=\lceil t^{-1/2}\rceil\). Indeed, a path from that
strip with \(j_0\) steps of range \(2R(t)\) cannot reach \(B\),
since
\[
 \frac{2R(t)j_0+R(t)}{L}\le10t^{4d^2-1/2}<4 .
\]
For either exponential the remaining series has norm at most
\[
 \sum_{j\ge j_0}\frac{(\ct_2s)^j}{j!}
   \le\sum_{j\ge j_0}(e\ct_2 s/j_0)^j
   \le 2(e\ct_2 t^{1/2-1/20})^{j_0}\le\varepsilon_t.
\]
Consequently
\[
 \left|\frac{\dd}{\dd v}\Tr e^{s A_v}\right|
 \le s\|\mathsf b_{\mathrm{out}}\|\Tr(\Pi_{D_{\mathrm{edge}}} e^{s A_v})
 \le s\|\mathsf b_{\mathrm{out}}\||C|
         \left(e^{s(\vartheta_{\mathrm{in}}-1/32)}+2\varepsilon_t\right).
\]
Here the derivative follows by cyclicity of trace and the first
inequality by positivity of the exponential. Integrating and using
\(\vartheta_{\mathrm{in}}\ge1/2\), we obtain the upper bound
\[
  e^{-s/2}+s\|\mathsf b_{\mathrm{out}}\|
       \big(e^{-s/32}+2\varepsilon_t e^{-s/2}\big)\le\ct_1 e^{-cs}
\]
for the left side of \eqref{local:det-trace}.
\end{proof}

\begin{lemma}[Trace remainder]\label{local:hessian}
For finite Hermitian matrices let \(F(A)=\Tr e^A\) and
\(G_Y(A)=\Tr(Y^2 e^A)\). For \(\|D\|+\|X\|\le1\),
\begin{align}
 F(A+D+X)-F(A+D)
 &\le\Tr(Xe^A)+\ct\sqrt{G_X(A)(G_D(A)+G_X(A))}\notag\\
 &\hspace{11mm}+\ct\|X\|(G_D(A)+G_X(A)).
                                                        \label{local:mixed}
\end{align}
In particular with \(D=0\) the remainder is at most \(\ct G_X(A)\).
\end{lemma}

\begin{proof}
By the derivative calculation in Lemma~\ref{seed:traceineq},
\(F'(A)[X]=\Tr(Xe^A)\) and the Hessian is positive semidefinite
with \(F''(A)[Y,Y]\le G_Y(A)\). Hence
\begin{align*}
 |F''(A)[Y,Z]|&\le\sqrt{G_Y(A)G_Z(A)},\\
 \left|\frac{\dd}{\dd v}G_Y(A+vZ)\right|
  &\le\|Y\|\sqrt{G_Y(A+vZ)G_Z(A+vZ)} .
\end{align*}
Here the second line applies the first to \(Y^2,Z\) and uses
\(Y^4\preceq\|Y\|^2Y^2\).
For \(0\le v\le1\) and \(\|Z\|\le1\), the choice \(Y=Z\)
gives \(G_Z(A+vZ)\le e^v G_Z(A)\). If \(X\ne0\) then
\(G_X(A+vZ)>0\). Dividing the derivative bound for \(Y=X\)
by twice its square root and integrating yields
\[
 \sqrt{G_X(A+vZ)}
 \le\sqrt{G_X(A)}+
       \tfrac12\|X\|\int_0^v e^{w/2}\sqrt{G_Z(A)}\,\dd w
 \le\sqrt{G_X(A)}+\ct\|X\|\sqrt{G_Z(A)} .
\]
This also holds for \(X=0\). Take
\(Z=D+uX,\ 0\le u\le1\), and integrate the Hessian in \(v\).
Since \(G_Z(A)\le2(G_D(A)+G_X(A))\),
\begin{align*}
 |F'(A+Z)[X]-F'(A)[X]|
 &\le\int_0^1\sqrt{G_X(A+vZ)G_Z(A+vZ)}\,\dd v\\
 &\le\ct\sqrt{G_X(A)G_Z(A)}+\ct\|X\|G_Z(A).
\end{align*}
Integration in \(u\) proves \eqref{local:mixed}.
\end{proof}

\begin{proposition}[Phase trace bound]\label{local:phase-step}
Given the past before a batch as in Lemma~\ref{local:det}, there
is an upper bound \(F_B^{\mathrm{loc}}\) for the new phase trace, using
just the cell list of \(B\) in this batch, such that
\begin{equation}\label{local:phase-factor}
       \E'(1+F_B^{\mathrm{loc}})\le
          (1+\ct p_* t^{1/40}+\ct e^{-cs})(1+F_B).
\end{equation}
\end{proposition}

\begin{proof}
An empty active block gives identically zero trace, so suppose
it is nonempty. Use \(A,\mathsf b\) from Lemma~\ref{local:det},
and write \(x^\chi=(Z^\phi)_C\) for the selected trials. By
Lemma~\ref{local:matching} and interlacing we may take
\[
  F_B^{\mathrm{loc}}=
    \frac{e^{\ct_1 s\varepsilon_t-s \vartheta_{\mathrm{in}}}}{|C|}
        \max_{\chi}\Tr\exp(s(A+\mathsf b+x^\chi)).
\]
Choose a maximizer by a fixed rule in case of ties. Its matrix \(x\)
satisfies \eqref{local:batch-bounds} since the square of a
compression is bounded above by the compression of the square.
The same observation applies to \(\mathsf b\) in \eqref{local:b-moment}.
We can apply Lemma~\ref{local:hessian} with arguments
\(sA,s\mathsf b,sx\), since
\[
 s(\|\mathsf b\|+\|x\|)
 \le\ct t^{-1/20}(t^{1/2}+t^{1/4-1/64})\le1 .
\]
As \(A\) is fixed before the batch, the linear term satisfies
\[
 \E'\Tr(sx e^{sA})\le s\|\E'x\|\Tr e^{sA}
  \le (\ct p_*s t^{1/8}+s\varepsilon_t)\Tr e^{sA}.
\]
For the two remainder terms use
\begin{align*}
 \E'G_{sx}(sA)&\le s^2(\ct p_* t^{1/4}+\varepsilon_t)\Tr e^{sA},\\
 \E'G_{s \mathsf b}(sA)&\le \ct s^2p_*\Tr e^{sA}.
\end{align*}
Cauchy--Schwarz for the square root in \eqref{local:mixed}
and the pointwise norm bound on \(x\) thus bound the sum of
the expected remainders, divided by \(\Tr e^{sA}\), by
\begin{align*}
 &\ct s^2\sqrt{(p_*t^{1/4}+\varepsilon_t)(p_*+\varepsilon_t)}
    +\ct s^3 t^{1/4}L_g(p_*+\varepsilon_t)\\
 &\qquad\le\ct' p_*\big(s^2 t^{1/8}+s^3 t^{1/4}L_g\big)+\ct' e^{-c/\sqrt t}.
\end{align*}
With \(s=t^{-1/20}\) and \(L_g\le t^{-1/64}\), the powers
of \(t\) in the three costs are at least
\[
   1/8-1/20=3/40,\quad
   1/8-2/20=1/40,\quad
   1/4-3/20-1/64>1/40 .
\]
For \(\Tr e^{s(A+\mathsf b)}\) use \eqref{local:det-trace}.
By \eqref{local:space} and eigenvalue comparison,
\(e^{-s\vartheta_{\mathrm{in}}}\Tr e^{sA}/|C|
 \le e^{s\varepsilon_t}F_B\). Consequently
\[
 \E'F_B^{\mathrm{loc}}\le
 e^{(\ct_1+1)s\varepsilon_t}
   \big[(1+\ct p_*t^{1/40}+\ct e^{-c/\sqrt t}) F_B+\ct e^{-cs}\big],
\]
which proves \eqref{local:phase-factor}.
\end{proof}

\subsection{The window trace and simultaneous alarms}

Use the comparison from the beginning of the window, including
those layers where its cubes are not yet tested. For a prescribed
translate \(B\) of side \(L(\tau)\), take
\[
       s=\tau^{-.049},\qquad
       F_B=|B|^{-1}\Tr\exp\big(s(H_{\mathrm{win}})_B\big).
\]
This notation is local to the window calculation. Initially
\(H_{\mathrm{win}}=0\) and \(F_B\le1\). The trace does not increase
at a pure compression or a charged protection, by
\eqref{local:charge} and interlacing. At \eqref{local:window-trigger},
\begin{equation}\label{local:window-payoff}
           F_B\ge |B|^{-1}\exp(\tau^{-1/500}/2).
\end{equation}

\begin{proposition}[Window trace bound]\label{local:window-step}
At a batch of any layer in the window there is an upper bound for
the updated window trace using just the cell list of \(B\) in that
batch, with
\begin{equation}\label{local:window-factor}
     \E'(1+F_B^{\mathrm{loc}})\le
       (1+\ct p_*\tau^{.009}+\ct e^{-c\tau^{-2/5}})(1+F_B).
\end{equation}
\end{proposition}

\begin{proof}
Let \(A=s(H_{\mathrm{win}})_B\) on the current active part. Use the
local trial \(E_b^\chi\) in \eqref{local:positive-trial}. Since
\eqref{windows:comparison} bounds the new matrix in order by a
compression, Lemma~\ref{local:matching} and eigenvalue comparison
allow the upper bound
\[
 F_B^{\mathrm{loc}}=
   |B|^{-1} e^{s\epsilon}\max_{\chi}
         \Tr\exp\left(A+s(E_b^\chi)_B\right),
 \qquad \epsilon=\exp(-c\tau^{-2/5}).
\]
Take a maximizing choice as in Proposition~\ref{local:phase-step}.
For it Lemma~\ref{local:batch} gives the hypotheses of
Lemma~\ref{windows:increments}. In particular
\(X=s(E_b^\chi)_B\) satisfies \(\|X\|\le \ct\tau^{.111}\) and
\[
       \|\E'X\|+\|\E' X^2\|
          \le \ct p_*(\tau^{15/256-.049}+\tau^{30/256-.098})
                         +\ct e^{-c'\tau^{-2/5}}
\]
by \eqref{windows:tracecost}. Both powers exceed \(.009\).
Lemma~\ref{local:hessian} with \(D=0\) gives
\[
 \E' F_B^{\mathrm{loc}}
   \le e^{s\epsilon}\big(1+\|\E' X\|+\ct\|\E'X^2\|\big)F_B.
\]
The factor \(e^{s\epsilon}\) is at most
\(1+\ct e^{-c'\tau^{-2/5}}\), proving \eqref{local:window-factor}.
\end{proof}

For the signed test take the two signs and the traces of
\eqref{history:trace} separately. For each prescribed cube the
same cell list and \eqref{local:positive-trial} with \(u=t\)
meet the approximation requirement there by
Lemma~\ref{local:matching}. Lemma~\ref{local:batch} gives the
moment assumptions of Lemma~\ref{history:temporary}, including for
the maximizing choice in either direction. Conditioning on
earlier lists includes the raw slot choices and answers there
and excludes approval decisions. Thus \eqref{history:trace}
holds for this implementation.

\begin{theorem}[Joint alarms]\label{local:alarms}
Fix one of the three tests and take \(k\) prescribed translates
of the corresponding cube, at pairwise distance at least
\(100K(u)\). For the phase and signed tests \(u=t\) is the
layer clock. For the window test \(u=\tau\) is the final clock
of the target layer. Assume the starting bounds of the
respective tests, \eqref{local:charge} at intervening protections
in a window, and Assumption~\ref{local:input} for all steps used.
At the beginning of the layer for the first two tests
and at the beginning of the window for the last, the conditional
probability that all prescribed cubes signal is at most
\begin{equation}\label{local:joint}
 \begin{cases}
        \exp(-ck t^{-1/120}) &\text{for phase or signed tests},\\
        \exp(-ck \tau^{-1/500}) &\text{for the window test}.
 \end{cases}
\end{equation}
This holds up to stopping at loss of the hypotheses. It includes
the final tested batch if that batch has the stated trial and
comparison bounds using its pre-batch inputs. It allows different
alarm times and arbitrary additional pure freezes.
\end{theorem}

\begin{proof}
In the signed case prescribe a sign for each cube first. For each
cube use the factor \(1+F_B\) for the respective trace and keep
its value at the first alarm of that cube, taken before pure
freezing. For the signed test take the first alarm in either
direction and consider the event that the prescribed sign attains
the alarm level there. For the window the first test is at the
start of the target layer. Holding a factor at that test requires
no increment. The phase bound before each batch follows by
Proposition~\ref{local:phase-global} at the preceding check.

Given the past before a batch, bound the product of updated
factors by the product of the held factors and the nonnegative
local bounds \(1+F_B^{\mathrm{loc}}\) for the others.
The cell lists are disjoint. Integrate in reverse order of
revelation, using \eqref{local:phase-factor} from
Proposition~\ref{local:phase-step}, \eqref{local:window-factor}
from Proposition~\ref{local:window-step} or
\eqref{history:trace}, as appropriate. At each integration
the remaining local factors use only earlier lists. As in
Lemma~\ref{history:alarms}, the product divided by the accumulated
predictable multipliers is a supermartingale. Whole-batch
decisions enter only in the pointwise comparisons. No
conditioning on a test or installation outcome is needed.

If a stopping rule ends the observations, factors for completed
alarms can be kept constant. For paths stopped before all the
prescribed alarms one can set the whole product equal to zero.
This also covers paths on which a required comparison fails in
the middle of an operation, with no alarm credited to that
operation. In such a step the upper bounds on paths still counted
must come from trials defined for all possible raw answers at
that old state. This convention avoids any restriction of the
law of the answers to those passing a later decision.

For \(u=t\) the powers paid with \(p_*\) are at least \(1/40\).
For \(u=\tau\) they are at least \(.009\).
By \eqref{local:cost} and the bound \(u^{-\ct d^3}\) on the
number of batches, the logarithm of the accumulated multiplier
for one cube is at most
\[
 \ct u^{.009-.001}+u^{-\ct d^3}\exp(-c u^{-1/20})=o_d(1).
\]
Starting with factors at most two gives an expected final product
at most \(\ct^k\). By \eqref{local:phase-payoff},
\eqref{local:window-payoff} and the signed threshold, each alarm
contributes at least
\[
 \exp\!\big(\tfrac12u^{-\alpha_*}-\ct d^3\log(2/u)\big),
 \qquad
 \alpha_*=\begin{cases}1/120&\text{phase or signed},\\
                         1/500&\text{window}.
          \end{cases}
\]
The volume cost and an extra \(\log 2\) for each signed test
are \(o_d(u^{-1/500})\). Hence Markov's inequality gives
\eqref{local:joint}, since
\[
 (2\ct)^k\exp\!\left(-\tfrac12 k u^{-\alpha_*}
                   +\ct k d^3\log(2/u)\right)\le e^{-c k u^{-\alpha_*}} .
\]
In particular the signed estimates used in
Corollary~\ref{history:joint} apply here.
\end{proof}

\begin{corollary}\label{local:sites}
Consider a layer starting at \(t\), and \(k\) prescribed sites at
mutual distances greater than \(t^{-40d^2}\).
Condition no later than the start of the window ending at \(qt\).
The probability that the union of the three kinds of signaling
cubes in this layer meets every \(Q_{t^{-32d^2}}\) about the
specified sites is at most \(t^{4d^{25}k}\).
\end{corollary}

\begin{proof}
The number of choices of a point in such a cube and a translate
of a test cube containing that point is at most
\(3(3t^{-32d^2})^d(3K(qt))^d\).
The chosen test cubes have mutual distances at least \(100K(qt)\)
because \(K(qt)\le t^{-15d^2}\). In each list at least \(k/3\)
have the same type. Use \eqref{local:joint} on those cubes and
the tower property if their test starts later. Including the
enumeration, the log probability is at most
\[
   \ct k d^3\log(2/t)- c k t^{-1/500}
                 \le-4d^{25}k\log(1/t). \qedhere
\]
\end{proof}

\subsection{Scalar records}

The scalar tests use signed real and imaginary parts of entries.
Each record has its own stopping time. We allow an explicit error
in replacing its increment by a local trial.

\begin{lemma}[Joint Bennett bound]\label{local:bennett}
Fix \(k\) roots and at each root one real record starting at zero
with alarm level \(h_i>0\). These records are sums of the actual
increments. At each batch let the lists of cells for the roots be
disjoint, fixed by the past, with raw data exposed as above.
For each still running record \(i\), suppose its actual increment
is at most
\[
             e_{ib}+\max_{\chi} X_{ib}^\chi
\]
in batch \(b\), where the finite list of trial values uses only
the old state and the current raw data of its own cells. Assume
for every measurable selection \(X\) from that list that
\begin{equation}\label{local:scalar}
           |X|\le B_i,\qquad
           \E'X\le a_{ib},\qquad \E'X^2\le \mathsf v_{ib}.
\end{equation}
The positive \(B_i\) are fixed initially. The nonnegative
\(e_{ib},a_{ib},\mathsf v_{ib}\) are known before the batch and satisfy
pathwise
\[
      \sum_b e_{ib}\le e_i,\qquad
      \sum_b a_{ib}\le a_i,\qquad
      \sum_b \mathsf v_{ib}\le \mathsf v_i
\]
with limits fixed initially. Use zero increments and charges after
stopping a record, retaining its last value. Define
\(\psi(x)=e^x-1-x\). For any fixed \(\zeta_i>0\), the probability
that all \(k\) records reach their levels, conditional on the
history at the start, is at most
\begin{equation}\label{local:bennett-tail}
 \exp\left(\sum_{i=1}^k
    \left[-\zeta_i(h_i-e_i-a_i)
          +\frac{\psi(\zeta_i B_i)}{B_i^2}\mathsf v_i\right]\right).
\end{equation}

In particular consider layers \(S^2<t\le S\le T_0\), also allowing
a single layer \(t=S\). Suppose the roots have mutual distances
greater than \(S^{-40d^2}\) and their trials require only the
current cells meeting the respective balls of radius \(S^{-32d^2}\).
Allow at most \(M\le S^{-\ct d^3}\) real records per root, counting
different signs separately. If for every such record
\begin{equation}\label{local:bennett-parameters}
      B_i\ge S^{1/800},\qquad h_i/B_i\ge d^{26},\qquad
      a_i,\mathsf v_i\le S^{.01},\qquad e_i\le h_i/2 ,
\end{equation}
then the conditional probability that at least one record per
root reaches its level is at most \(S^{4d^{25}k}\). The sets of
possible records or their containing lists must be specified at
the beginning.
\end{lemma}

\begin{proof}
Stop each record upon first reaching its level, if it is still
running. Write \(M_{ib}\) for its accumulated value through batch
\(b\). For \(|x|\le B_i\) the exponential series gives
\[
       e^{\zeta_i x}\le 1+\zeta_i x+
                       B_i^{-2}\psi(\zeta_i B_i)x^2.
\]
For a maximizing trial \(X\) in \eqref{local:scalar} this gives
\begin{align*}
 \E'\exp(\zeta_i(e_{ib}+X))
 &\le e^{\zeta_i e_{ib}}\big(1+\zeta_i a_{ib}
                    +B_i^{-2}\psi(\zeta_i B_i)\mathsf v_{ib}\big)
 \le e^{c_{ib}},\\
 c_{ib}&=\zeta_i(e_{ib}+a_{ib})
                      +B_i^{-2}\psi(\zeta_i B_i)\mathsf v_{ib}.
\end{align*}
Consequently
\[
 \prod_{i=1}^k\exp\left(\zeta_i M_{ib}-\sum_{v\le b}c_{iv}\right)
\]
has conditional mean at most its previous value. Indeed, use the
nonnegative local upper bounds first and integrate the lists in
reverse order exactly as in Theorem~\ref{local:alarms}. The
product starts at one. Its lower bound on the event that all the
levels are reached proves \eqref{local:bennett-tail}. The same
stopping convention as in that theorem applies on loss of a
hypothesis.

For \(S^2<t\le S\), \(K(t)\le\ct d S^{-28d^2}\le S^{-29d^2}\).
Hence \(2(S^{-32d^2}+K(t))<S^{-40d^2}\), so the cell lists
are disjoint. Choose \(\zeta_i=\log(1/S)/(400B_i)\). The two
positive costs
\(\zeta_i a_i\) and \(B_i^{-2}\psi(\zeta_i B_i)\mathsf v_i\) are
bounded respectively by
\[
     \frac{\log(1/S)}{400}S^{.01-1/800},
                 \qquad S^{.01-2/800-1/400} .
\]
Both are \(o_d(1)\) since \(.01-2/800-1/400=.005\).
By \eqref{local:bennett-parameters},
\(-\zeta_i(h_i-e_i)\le-d^{26}\log(1/S)/800\).
Taking the union over the \(M^k\) possible choices gives
\[
 M^k\exp\big\{-k d^{26}\log(1/S)/800+k o_d(1)\big\}
 \le S^{k(d^{26}/800-\ct d^3-o_d(1))}\le S^{4d^{25}k}. \qedhere
\]
\end{proof}

In the particular case of at most one selected candidate within
the local ball, as for \(Q_{10L(t)}\) about a fixed root, suppose
the trial is zero if there is no such candidate, and let
\(x_z^\chi\) denote the trial at a selected \(z\), computed from
its answer and the decision \(\chi\).
Assume \(|x_z^\chi|\le B_i\) and, for each family of allowable
single-site answer laws and each choice as a function of the
answer, that
\[
 \sup_{0\le c_z\le1}\sum_z c_z\E_z x_z^\chi\le A_b,\qquad
                \sum_z\E_z |x_z^\chi|^2\le V_b .
\]
The marginal calculation of Lemma~\ref{local:batch} gives
\(a_{ib}=p_*A_b,\ \mathsf v_{ib}=p_*V_b\), using the law of each type
of candidate. For instance,
if \(A_b,V_b\le\ct t^{1/64}\), then by \eqref{local:cost} with
lower endpoint \(S^2\),
\[
 \sum_b(a_{ib}+\mathsf v_{ib})
 \le\ct_q d^4\log^2(2/S)S^{1/64}\le S^{.01}.
\]
Here \(1/64-.01>4/A\) and \(d\le S^{-1/A}\). Per-batch errors
\(\ct e^{-c/\sqrt t}\) sum to at most
\(\ct S^{-\ct' d^3}e^{-c/\sqrt S}\le e^{-c''/\sqrt S}\), smaller
than \(h_i/2\) under \eqref{local:bennett-parameters}.

Whenever a decision based on the present answers can change the
increment credited in the terminating batch, its possible effects
must already be included in the trials. In particular, omitting a
term because of a nomination revealed in that batch requires the
single-site moment estimates for the resulting truncated record.
Keeping the increment and stopping subsequent updates only uses
the predictable running indicator.

\subsection{Stopping the scalar records}

The cavities and off-diagonal entries must remain close to
their initial values through arbitrarily many layers. For the
fourth power of a row the strict decrease of the variance at
a layer boundary will suffice to maintain a uniform bound.

\paragraph{Scale hierarchy guide.}
Keep the constants in \eqref{marks:grid} and \eqref{marks:geometry}
and the weight \(\varpi_{ij}\) with exponent \(s_0\) from
Section~\ref{screen:heat}. In the rest of this section \(u\)
denotes the entry threshold. Use
\begin{equation}\label{stop:parameters}
 \begin{gathered}
   u=d^{-48},\qquad m_0=d^{-.3},\qquad S_l=T_0^{2^l},\\
   \delta_l^{\mathrm{grp}}=d^{-49}/(l+1)^2,\qquad \delta_{\mathrm{row}}=(1-\sqrt q)/100 .
 \end{gathered}
\end{equation}
Group \(l\ge0\) consists of the layers with
\(S_{l+1}=S_l^2<T\le S_l\), restricted to the finite run. The
first three records below use the summable thresholds
\(\delta_l^{\mathrm{grp}}\), whereas the row record restarts
with threshold \(\delta_{\mathrm{row}}\) at each layer.
Choose the allowed cavity region once, as a compact neighborhood
of the reference values in the open lower half-plane.

Use the endpoint multiplier \(\upsilon_i\) in \eqref{update:end}
for the temporary correction. For a batch this uses the solution
at the joint reports, with \(p'_i=b/(\kappa_i+b(1-\mu'_i))\)
computed from the old cavity. The change of report at a single
center \(\alpha\) creates no multiplier on its incident off-diagonal
entries, by \eqref{update:rank}. The approximation by separate
observations uses Theorem~\ref{update:batch}. For the second
correction on retained endpoints use \(\upsilon_i^+\) from
\eqref{ordinary:joint}, equal to one in the absence of installation.

At the beginning of a group set \(g_i=1\) at every active site.
Multiply it by \(\upsilon_i\) at the temporary reset and, on
retained endpoints only, by \(\upsilon_i^+\) at the second reset.
Define \(\log g_i\) by summing the branches of the logarithms
vanishing at one. A second product \(\gamma_i\) follows the
same rule and restarts at one at the beginning of each layer.
A scheduled protection precedes the opening of new records.
At a protection inside a group keep \(g_i\) unchanged on surviving
endpoints.

In ordinary batches of a group keep the sums of the increments of
\begin{equation}\label{stop:quantities}
       \kappa_i,\qquad \log g_i,\qquad
                  \mathscr V_{ij}=\varpi_{ij}\frac{W_{ij}}{g_i g_j}
                       \quad (i\ne j).
\end{equation}
These sums exclude changes at protection. For a pair use a copy
at each endpoint, with the other endpoint as the column index.
For complex quantities use four real records, obtained by taking
both signs of the real and imaginary parts. Each real record starts
at zero and has alarm level \(\delta_l^{\mathrm{grp}}\). At the start of a layer set
up a further real record, with level \(\delta_{\mathrm{row}}\),
for the signed increments of
\begin{equation}\label{stop:record4}
              F_i=T^{1/2}\sum_{j\in J}
                    \left|\frac{W_{ij}}{\gamma_i\gamma_j}\right|^4 .
\end{equation}
Let \(F_i^\circ\) denote the temporary value, using every old
column and the new temporary products. The recorded increment at
a surviving row is \(F_i^\circ-F_i+U_{4,i}\) from
\eqref{ordinary:row4}. Indeed, on retaining \(J'\subseteq J_0\),
\[
 F_i^{\mathrm{new}}
 =\sqrt T\sum_{j\in J'}
     \left|\frac{W^{\mathrm{tmp}}_{ij}+\widetilde Y_{ij}}
                      {\gamma_i^\circ\gamma_j^\circ}\right|^4
 \le F_i^\circ+U_{4,i}.
\]
Here \eqref{ordinary:divide} uses the layer products and the
extension by zero of the additional change. Thus the record
bounds the actual increase from the initial value in the layer,
including after any later pure freezes.

An endpoint is nominated if it belongs to the affected active
set of an actual ordinary or information hit. In
\eqref{stop:quantities} put the entire current increment equal
to zero when any of its endpoints is nominated. In
\eqref{stop:record4} do this only if the row site is nominated.
In particular the temporary change on a nominated column is
included at every nonnominated row. A nominated site leaves
the active set regardless of the decision on the installation.
For a record with nonnominated endpoints count the complete
increment even if one of the endpoints leaves in response to
an alarm in this batch. Test all records, and freeze every
remaining active root signaling by these rules. A pair alarm
therefore freezes both endpoints still active. These freezes
do not change a numerical diagonal. From the next batch on
a record with a removed endpoint has zero increments.

\paragraph{The increments at a single batch.}
Before an ordinary batch we impose, for \(i,j\in J\),
\begin{equation}\label{stop:input}
\begin{gathered}
 |\log g_i|\le1/4,\qquad |\log\gamma_i|\le1/2,\qquad
             \Phi_i=T^{1/2}\sum_{j\in J}|W_{ij}|^4\le 1,\\
 \varpi_{ij}|W_{ij}|\le m_0,\qquad
  \varpi_{ij}|W_{ij}|\le 2u\quad(i\ne j,\ j\notin H_0(i)),\\
              \mathcal T_i(J,J)\le \ct_R T^{1/64}.
\end{gathered}
\end{equation}
We assume also coherence, the compact cavity bounds, the phase
gap and the geometric estimates used in Sections~\ref{sec:update}
and~\ref{sec:ordinary}. In particular the last line of
\eqref{stop:input} refers to \eqref{windows:returns} at the checked
old state. To check the endpoint products in the trials, apply
\eqref{update:profile} and \eqref{update:end} at that same state.
For either answer at any center, even at a nominated endpoint,
\[
 |\log \upsilon_i|\le\ct |x_i^{[\alpha]}|
   \le\ct'|\Delta|\big(|W_{i\alpha}|^2+L_g T^{1/2}\big)
   \le\ct''(m_0^2+T^{1/4})=o_d(1).
\]
By Theorem~\ref{update:batch} the estimate persists for the
joint temporary reset, with an exponentially small error.
On surviving endpoints \(\log\upsilon_i^+=O(\rho)\)
by \eqref{ordinary:small} and \eqref{ordinary:joint}.
Thus (even in a batch causing an alarm) every product used
in the increments and its reciprocal is bounded by three.

\begin{lemma}\label{stop:trials}
Under \eqref{stop:input} and the hypotheses just stated,
each real increment at a prescribed root \(i\) is bounded above
by a local trial maximum with error \(\ct\exp(-c/\sqrt T)\) as in
Lemma~\ref{local:bennett}. Use the cells meeting \(Q_{10L(T)}(i)\).
Let \(p_*\) be the selection bound of Lemma~\ref{local:schedule}.
For every measurable choice \(X\) among the trials we have
\begin{align}
  |\E' X|+\E' X^2
       &\le\ct_R p_*T^{1/64}+\ct\exp(-c/\sqrt T),\label{stop:mom}\\
  |X|&\le\begin{cases}
   \ct_R u^2 T^{\beta s_0/d}&\text{for \eqref{stop:quantities}},\\
   \ct_R u&\text{for \eqref{stop:record4}} .
  \end{cases}\label{stop:jumps}
\end{align}
Here \(\E'\) is conditional on the old history and may include
the raw data of earlier disjoint cell lists as specified in
Section~\ref{sec:update}. One can take zero trial for a pair with
\(\dist_\infty(i,j)>4D(T)\).
\end{lemma}

\begin{proof}
If \(\dist_\infty(i,j)>4D(T)\), the weight bound preceding
\eqref{ordinary:row4} and \eqref{ordinary:physical} give
\[
 \varpi_{ij}\big(|W_{ij}|+|W^{\mathrm{tmp}}_{ij}|\big)
       \le \ct T^{-1/(500A)}e^{-T^{-2}} .
\]
No \(D(T)\)-ball contains both indices, so by
Lemma~\ref{ordinary:patch} the additional increment on a surviving
pair is at most \(\ct\exp(-c/\sqrt T)\). A nomination makes the
increment zero. This proves the far-pair assertion.

Otherwise there is at most one selected center in \(Q_{10L(T)}(i)\),
including both kinds of queries. This center, if present, is the
only one needed for the scalar trial. The joint temporary reset
agrees there with its separate update in the sense of the batch
estimate of Theorem~\ref{update:batch}, and the same holds for the
additional change by Lemma~\ref{ordinary:patch}. More explicitly
one can restrict the row calculation to \(\dist_\infty(i,j)\le
4D(T)\). For all pairs in this calculation both the endpoints
and their products in the temporary increment use the same
single-site update. A selected center farther than \(10L(T)\)
has exponentially small effect on the entire restricted
calculation. For the fourth power, the omitted tail has
exponentially small sum by the weighted row estimates. On the
restricted ball the fourth power is Lipschitz on bounded sets,
as are the reciprocals of the products in use. The comparison
error per record, including the spatial weight, is bounded by
\[
  \ct (10D(T))^d T^{-1/(500A)}\exp(-c/\sqrt T)
       \le\ct\exp(-c'/\sqrt T),
\]
since \(d^3\log(2/T)=o_d(T^{-1/2})\). Thus we may use the
temporary trial with the prescribed omissions, adding the local
nonnegative upper bound from Proposition~\ref{ordinary:scalar}
for the second correction. All nominations affecting these
records are known in the list. If there is no relevant center,
take the trial to be zero and include the matching error in
\(e_{ib}\).

For instance, in a trial at \(\alpha\) the temporary pair
increment before omission is
\[
      \frac{\varpi_{ij}}{g_i g_j}
             (-\Delta W_{i\alpha}W_{\alpha j}+R^\alpha_{ij})
\]
by \eqref{update:xi}. The fourth-power record uses the same
corrected entries with \(\gamma_i,\gamma_j\) and without the
weight \(\varpi_{ij}\).
By \eqref{ordinary:group}, the hypotheses \eqref{update:cold}
of Proposition~\ref{update:scalars} follow from
\eqref{stop:input}. Its bound \eqref{update:scalarbudget} is
uniform in the allowed single-site laws. Let \(X_{\mathrm{tmp}}\) be the prescribed
temporary part with its omissions. With \(\mathsf x_\alpha\)
as in \eqref{update:scalarbudget} and the sum over candidates
of positive selection probability,
\[
 |\E'X_{\mathrm{tmp}}|+\E' X_{\mathrm{tmp}}^2
 \le p_*\sum_\alpha\big(|\E'_\alpha \mathsf x_\alpha|
                   +\E'_\alpha|\mathsf x_\alpha|^2\big)
 \le \ct_R p_*T^{1/64}.
\]
Only one relevant center can be selected, and a pending center
makes no temporary change. The omission cost computed at the
end of Section~\ref{sec:ordinary} is at most
\(\ct p_*T^{1/2}m_1\le\ct p_*T^{1/2-.00024}\) in the mean and
cannot increase the second moment. For the added upper bound \(X_{\mathrm{add}}\) use
\eqref{ordinary:scalar-cost}, with
\[
 H_*\le T^{1-.00024-3/64}\le T^{.95},\qquad
 \rho\le T^{1-.00024-1/64}\le T^{.98}
\]
by \eqref{ordinary:budget}. Thus
\[
 \E'(|X_{\mathrm{add}}|+X_{\mathrm{add}}^2)\le\ct p_*T^{-1/2}H_*+\ct e^{-c/\sqrt T}
             \le\ct p_*T^{.45}+\ct e^{-c/\sqrt T}.
\]
These inequalities give \eqref{stop:mom} by
\((X_{\mathrm{tmp}}+X_{\mathrm{add}})^2\le2X_{\mathrm{tmp}}^2+2X_{\mathrm{add}}^2\).

To check the jump size, a hit at \(\alpha\) not nominating the
recorded endpoint \(i\) satisfies
\[
    \varpi_{i\alpha}|W_{i\alpha}|\le 2u,\qquad
    1+\dist_\infty(i,\alpha)\ge \tfrac12 T^{-\beta/d}.
\]
If both endpoints remain, the triangle inequality gives
\begin{equation}\label{stop:cold}
 \varpi_{ij}|W_{i\alpha}W_{\alpha j}|
 \le 2^{s_0}\max(\varpi_{i\alpha},\varpi_{j\alpha})|W_{i\alpha}W_{\alpha j}|
 \le \ct u^2 T^{\beta s_0/d}.
\end{equation}
At a single endpoint the corresponding estimate is
\(|W_{i\alpha}|^2\le \ct u^2 T^{2\beta s_0/d}\). The nonhit branch
has \(|\Delta|\le \ct T\). Together with \eqref{stop:cold}
these are the bounds used in \eqref{update:scalarjump}.
For the fourth power, only \(|W_{i\alpha}|\le 2u\) is needed
on a hit, regardless of nominations among the columns.
The absolute added jumps of \eqref{ordinary:scalar-cost} are
\(O(T^{.98-1/(500A)})\) and \(O(T^{.48})\), respectively,
and are bounded by the right sides of \eqref{stop:jumps}
since \(.98-1/(500A)>96/A+\beta s_0/d\) and \(.48>48/A\).
\end{proof}

\begin{proposition}\label{stop:joint}
For \(k\) prescribed roots at mutual maximum coordinate distances
greater than \(S^{-40d^2}\) the probability that all signal by
\eqref{stop:quantities} in a specified group \(S=S_l\) is at most
\(S^{4d^{25}k}\). The same bound holds for
\eqref{stop:record4} in a specified layer \(S=T\). These estimates
are conditional on the history at the start of the group or
layer, respectively. They hold up to the first loss of an input
to Lemma~\ref{stop:trials}, including the batch ending in that
loss if its initial state has the inputs.
\end{proposition}
\begin{proof}
For each column at distance greater than \(S^{-26d^2}\) the sum
of the absolute increments within the group is less than
\(\delta_l^{\mathrm{grp}}/2\). Indeed
\(4D(T)<S^{-26d^2}\) throughout the group. The far-pair
estimate gives a total at most \(\ct\exp(-c'/\sqrt S)\), even
after summing over \(T^{-\ct d^3}\) batches in each layer and
all layers in the group. No count of far columns is needed.
The number of other columns at a specified root, including
the choices of record and real direction, is at most \(S^{-\ct d^3}\).
We may prescribe this entire list before any observation.
For a single layer the fourth power has just one record per
root. The required cells in both cases meet the balls of radius
\(S^{-32d^2}\) by Lemma~\ref{stop:trials}.

The total conditional charges \(a_i,\mathsf v_i\) of
Lemma~\ref{local:bennett} are bounded by
\[
       \ct_R\sum_{S^2<T\le S}T^{1/64-1/1000}
            +\ct\exp(-c'/\sqrt S)\le S^{.01}
\]
by summing the geometric series in \eqref{local:cost}. The total
matching error is at most \(\ct\exp(-c'/\sqrt S)\). We take
\[
 B_l=\ct_R u^2 S_l^{\beta s_0/d},\qquad B^{\mathrm{row}}=\ct_R u
\]
for the respective jump bounds, taking \(\ct_R\ge1\) large
enough for \eqref{stop:jumps}. From \eqref{stop:parameters},
since \(S\le T_0=d^{-A}\),
\[
 B_l\ge S_l^{96/A+\beta s_0/d}\ge S_l^{1/800},
 \qquad B^{\mathrm{row}}\ge S^{48/A}\ge S^{1/800}.
\]
Also \(\delta_{\mathrm{row}}/B^{\mathrm{row}}\ge d^{26}\),
and
\begin{equation}\label{stop:ratio}
   \frac{\delta_l^{\mathrm{grp}}}{B_l}
   =\frac{d^{47}}{\ct_R(l+1)^2}
      \exp\left(\frac{2^l\log d}{2000d^{101}(d^{35}+1)}\right)
                        \ge d^{26}.
\end{equation}
For \(l\le200\log_2 d\) the prefactor alone suffices. At the first
integer \(l>200\log_2 d\) the exponent is at least
\(d^{64}\log d/4000>100\log d\). As \(l\) increases the exponential
factor squares at every step, whereas
\((l+2)^2/(l+1)^2\le4\). This proves \eqref{stop:ratio}
uniformly in the group index.
The total comparison error is \(o(\delta_l^{\mathrm{grp}})\) because
\(S_l^{-1/2}=d^{A2^l/2}\) grows faster than
\(\log(1/\delta_l^{\mathrm{grp}})=49\log d+2\log(l+1)\).
All assumptions in \eqref{local:bennett-parameters}
are verified. Apply that lemma with the record of each root
stopped at its own alarm or retirement. Protection steps during
a group contribute zero to its records. Their new information
belongs to the past of the next batch. No independence across
protection times is used.
\end{proof}

\subsection{Induction on surviving sites}

The scalar estimates needed across a protection at variance
\(T\) are the following bounds on retained sites, with constants
independent of the number of groups,
\begin{equation}\label{stop:protection}
 \begin{aligned}
  \sup_i|\kappa_i^+-\kappa_i^-|+
  \sup_{i,j}\varpi_{ij}|W^+_{ij}-W^-_{ij}|&\le\ct_R T^{.15},\\
  \sup_i\Big(\sqrt T\sum_j |W^+_{ij}-W^-_{ij}|^4\Big)^{1/4}
          &\le\ct_R T^{.00125}.
 \end{aligned}
\end{equation}

\begin{proposition}\label{stop:close}
Assume \eqref{bridge:finalbounds} and \eqref{bridge:hot} at
initialization. At protection times assume the total changes
on the surviving sites satisfy \eqref{stop:protection}. For ordinary
batches use the rules of this section. Then at every checked
state, up to the first loss of the other inputs, we have
\begin{align}
 \sup_{i\in J}|\kappa_i-\kappa_i^0|
       +\sup_{i,j\in J}\varpi_{ij}|W_{ij}-W^0_{ij}|
                                 &\le \ct_R d^{-49},\label{stop:closepairs}\\
 \max_{i\in J}\Phi_i &\le 1,\qquad
 \max_{i\in J}\Phi_i\le 1/2\quad
               \text{at the start of a layer}. \label{stop:closerows}
\end{align}
Suprema of these nonnegative quantities on empty sets mean zero.
Here the superscript \(0\) refers to the exact initial state and
\(T\) in \(\Phi_i\) is the layer's initial clock. At arrival use
the clock just reached.
\end{proposition}

\begin{proof}
Consider first the surviving records in a group. At every checked
prefix each of their ordinary sums in \eqref{stop:quantities} has
modulus at most \(2\delta_l^{\mathrm{grp}}\), by the stopping rule. In particular
\(|\log g_i|\le 2\delta_l^{\mathrm{grp}}\), and the difference from the beginning of
any layer in the group gives \(|\log\gamma_i|\le 4\delta_l^{\mathrm{grp}}\).
These estimates supply the product bounds in
\eqref{stop:input} at the next batch. The computation preceding
Lemma~\ref{stop:trials} then controls the intermediate products.

At each protection of clock \(T\) the change on retained pairs in
\(\mathscr V\) and the change in \(\kappa\) are at most \(\ct_R T^{.15}\)
by \eqref{stop:protection}, because the products are held fixed.
This also bounds the effect on the raw pairs at a protection
just before starting a new group. Summing over any subset of
the layers in a group costs at most \(\ct_{q,R} S_l^{.15}\).
For a surviving pair the increment of its weighted \(W\) over
any prefix of a group is bounded by
\begin{align*}
 \varpi_{ij}|W_{ij}-W^{\mathrm{beg}}_{ij}|
 &\le |g_i g_j|\,|\mathscr V_{ij}-\mathscr V_{ij}^{\mathrm{beg}}|
            + |g_i g_j-1|\,\varpi_{ij}|W_{ij}^{\mathrm{beg}}|\\
 &\le \ct_R(\delta_l^{\mathrm{grp}}+S_l^{.15})
       +\ct \delta_l^{\mathrm{grp}}\varpi_{ij}|W_{ij}^{\mathrm{beg}}|.
\end{align*}
Here the superscript denotes the beginning of the group.
Since \(S_{l+1}=S_l^2\),
\[
  \sum_l \delta_l^{\mathrm{grp}}\le2d^{-49},\qquad
  \prod_l(1+\ct \delta_l^{\mathrm{grp}})\le e^{2\ct d^{-49}},\qquad
  \sum_l S_l^{.15}\le2 T_0^{.15}.
\]
Let \(\mathsf m_{\mathrm{in}}=\sup_{i,j\in J_{\mathrm{in}}}\varpi_{ij}|W^0_{ij}|\).
By \eqref{bridge:hot}, \(\mathsf m_{\mathrm{in}}=O(d^{-.33})=o(m_0)\).
Iterating the pair inequality and adding the entrance protection
changes gives, on every surviving pair,
\[
 \varpi_{ij}|W_{ij}-W^0_{ij}|
 \le \mathsf m_{\mathrm{in}}(e^{2\ct d^{-49}}-1)
     +\ct_{q,R}e^{2\ct d^{-49}}\sum_l
                      (\delta_l^{\mathrm{grp}}+S_l^{.15})
 \le \ct_R' d^{-49}.
\]
The same sum without the endpoint factors bounds the cavity
change, giving \eqref{stop:closepairs}. In particular the bound
off \(H_0\) is at most \(u+\ct_R d^{-49}<2u\), and all weighted
entries are smaller than \(m_0\) for large \(d\). The cavities
remain in a compact neighborhood of the reference values with
a fixed positive margin. Also \( |t_i-t_i^0|\le T_0\) and
\[
 |\mu_i-\mu_i^0|=\frac{|t_i-t_i^0|}{\sqrt{1-t_i}+\sqrt{1-t_i^0}}
          \le\ct T_0
\]
on surviving sites, since an occupied answer would have removed
the site. This proves \eqref{cut:stable} on the active set.

For a layer starting with \(\Phi_i\le 1/2\), the record of
\eqref{stop:record4} and the nonnegativity of the deleted terms
give on every surviving row
\[
 \Phi_i\le \big(\max_{j\in J}|\gamma_i\gamma_j|^4\big)F_i
       \le \exp(32\delta_l^{\mathrm{grp}})(1/2+\delta_{\mathrm{row}})<1 .
\]
Only products at surviving columns have been put back in this
estimate. On passing to the next clock, \(\Phi_i\) acquires a
factor \(\sqrt q\). If protection is performed there, Minkowski's
inequality and \eqref{stop:protection} bound its new value by
\[
  \left[
    \big(\sqrt q\exp(32\delta_l^{\mathrm{grp}})(1/2+\delta_{\mathrm{row}})\big)^{1/4}
                                  + \ct_R(qT)^{.00125}
  \right]^4 < 1/2 .
\]
Indeed
\[
  \tfrac12-\sqrt q(1/2+\delta_{\mathrm{row}})
       =(1-\sqrt q)(1/2-\sqrt q/100)>0,
\]
whereas the errors from \(e^{32\delta_l^{\mathrm{grp}}}\) and \((qT)^{.00125}\)
tend to zero uniformly in \(l,T\). The initial bound follows
from \eqref{bridge:finalbounds}. This proves
\eqref{stop:closerows}. The estimate supplies the scalar part of
\eqref{stop:input} before applying
Theorem~\ref{windows:triangle} at the same checked state.
\end{proof}

\paragraph{Location and time of alarms.}
The scalar rules freeze only the signaling roots. The three
matrix rules above freeze all still active
members of a signaling cube. The assessed matrices and scalar
increments at a batch are computed before any of these pure
freezes. Apply their union, without changing the remaining
diagonals. Restriction preserves the scalar bounds. The local
matrix bounds pass to further restrictions by the compression
inequalities in Sections~\ref{sec:history} and~\ref{sec:windows}.

At test index \(n\) of initial clock \(T=T_n\) record as a
numerical center each site covered by one of the matrix signals
in that layer, as well as each root signaling in the scalar
tests in the layer. On a finite torus simultaneous outcomes
are recorded as a set, without multiplicities. For prescribed
sites of mutual distance greater than \(\mathscr S_n\) in
\eqref{pending:scales},
\begin{equation}\label{stop:charges}
 \PP(\text{all }k\text{ sites are numerical centers at }n)
                              \le T^{d^{24} k}.
\end{equation}
Indeed Corollary~\ref{local:sites} gives \(T^{4d^{25}k}\) for coverage
by the matrix signals, and Proposition~\ref{stop:joint} gives the
same rate for row signals. For grouped signals use \(S^2<T\le S\),
so \(S^{4d^{25}k}\le T^{2d^{25}k}\) and the required separation
holds. Remove the initial conditioning in each estimate by
the tower property. Taking the most frequent type in each
assignment and summing over assignments gives
\[
    3^k T^{2d^{25}k/3}\le T^{d^{24}k},
\]
which proves \eqref{stop:charges} without conditioning on
proximity to a threshold.
Such charges cover in particular the numerical input required by
Proposition~\ref{early:snapshot}. Additional geometric tests and
the trials for protection are accounted for separately.

\section{Replacement of a frozen component}\label{sec:ridge}

We consider the problem of changing the diagonal on a set \(F\)
of frozen sites at a protection time. Even when \(F\) is small,
some active rows may have a large coupling to \(F\). We first
install selected active sites, measuring the coupling after each
change relative to the \emph{entire} exterior of \(F\). In
particular a row leaving the active set continues to contribute to
the normalization with its own positive terminal dissipation.
A decreasing regularization parameter permits us to make the
remaining active rows small even in directions of very weak
coupling. All observations are actual observations. The numerical
changes are made on a copy of the state until the proposed support
has passed the admission test.

\subsection{Coordinates and hypotheses}

Fix a history at variance \(T=T_n\), \(n<m\), with
\eqref{marks:grid}, \(M=d^{35}\) and the prescribed compact
energy and cavity domains. All probabilities for this trial are
conditional on that history. The estimates hold for any fixed
\(1/2<q<1\). Constants in this section can depend on \(q\),
the two domains and the bounds in the hypotheses. They are
uniform in the history, the torus, \(m,n\), \(a\ge1\) and all
sufficiently large \(d\).

The diagonal \(y\) has \(h=-\Im y\ge0\), and
\(G=(K-E+y)^{-1}\) exists.  We identify diagonal arrays with their
diagonal operators.  The frozen core \(F\subset B_{\fr}\) satisfies, with
\(\nu_0=.001\),
\begin{equation}\label{ridge:core}
 1\le |F|\le T^{-\nu_0},\qquad
 h_i\ge cT,\qquad |y_i|^2\le \ct h_i/T\quad(i\in F).
\end{equation}
Write \(\Jc=\Lambda\setminus F\), and let \(J\subset\Jc\)
be the current set of active candidates.  All other sites of
\(\Jc\) are passive.  A queried candidate stays in \(\Jc\)
and becomes passive.  The core is unchanged until the final replacement.
During the trial each unqueried candidate retains its original numerical
values.  For \(i\) in the original candidate set \(J_0\), these are
\begin{equation}\label{ridge:report}
\begin{gathered}
 \mu_i=\sigma_i \mathfrak v_{j_i},\quad j_i\in\{n,n+1\},\quad
 t_i=1-\mu_i^2,\quad k_i=\kappa_i+b(1-\mu_i),\\
 A_i=\kappa_i(\kappa_i+2b)/k_i^2,\qquad
 y_i=y(\kappa_i,\mu_i)=\frac{b(1+\mu_i)\kappa_i}{k_i} .
\end{gathered}
\end{equation}
Here \(\kappa_i\in\mathcal K\). At a queried
candidate the permanent value is \(y(\kappa_i,X_i \mathfrak v_m)\). On \(F\) use the same formula
with the prescribed terminal cavities in \(\mathcal K\).

The trial uses the true signs \eqref{marks:true} and the
residual graph law of Lemma~\ref{marks:graph} with the degree
bound in \eqref{marks:table}. No remaining label anywhere, including on
\(F\), has time below \(n\). At each \(i\in J_0\) there is no
known mark and the full list \(j_i,\ldots,m-1\) is available.
For \(j_i=m\) the list is empty and \(X_i=\sigma_i\).
All nominations due to known occupied labels have already been
made. The graph between distinct sites consists of the geographic
exclusions \eqref{marks:geometry} and the previously tested
negative pairs in \(H_0\).

We use two real fractional linear transformations to bound the
effect of changing either sign uniformly as \(a\) increases. In
general, with real coefficients of determinant one, write
\[
 r_i=\frac{a_i' y_i+b_i'}{c_i' y_i+d_i'},\qquad
 a_i'd_i'-b_i'c_i'=1,\qquad s_i=c_i'y_i+d_i',\qquad H_i=h_i/|s_i|^2.
\]
Then \(H_i=-\Im r_i\). At a candidate we take
\begin{equation}\label{ridge:charts}
 (r_i,s_i)=
 \begin{cases}
 (y_i/(1-y_i/(2b)),\,1-y_i/(2b)), &\mu_i<0,\\
 (1/(2b)-1/y_i,\,y_i), &\mu_i>0 .
 \end{cases}
\end{equation}
Use the identity chart on the core and initially passive sites.
A candidate keeps its chart during its own update, even on reversal.
A passive chart can subsequently be changed to the identity. Define
\begin{equation}\label{ridge:ports}
  \mathsf R_{ij}=s_i s_j G_{ij}-\ind_{i=j}c_i's_i,\qquad
  S=I+2\ii\sqrt H\,\mathsf R\sqrt H,\qquad
  \mathfrak g_i^0=\frac{s_i^2}{\kappa_i+y_i}-c_i's_i .
\end{equation}
Here \(H\) denotes the diagonal of transformed imaginary parts
and \(\mathfrak g_i^0\) is evaluated only at the original candidates. We use
\(S\) as a scattering matrix on \(\Lambda\). Indeed, the Ward
identity gives \(\Im G=G^*hG\), whence
\(S_y=I+2\ii\sqrt hG\sqrt h\) is symmetric and unitary. Since
\(\bar s_i-2\ii c_i'h_i=s_i\), we have
\begin{equation}\label{ridge:unitary}
 S=D_s S_yD_s,\qquad D_s=\diag(s_i/|s_i|),\qquad
 \Im\mathsf R=\mathsf R^*H\mathsf R .
\end{equation}
The last identity follows by expanding \(S^*S=I\) if \(H>0\).
For vanishing passive heights it follows by adding small positive
heights and using continuity on the open set of invertible matrices.

For the low and high charts, respectively, \eqref{algebra:coords} gives
\begin{align}
 \mathfrak g_i^0&=
 \begin{cases}
 s_i(1+\kappa_i/(2b))/(\kappa_i+y_i),&\mu_i<0,\\
 -y_i\kappa_i/(\kappa_i+y_i),&\mu_i>0 ,
 \end{cases} \label{ridge:g}\\
 H_i&\asymp T,\qquad |r_i|\le \ct T,\qquad
              |s_i|^2\asymp b|A_i|. \label{ridge:scale}
\end{align}
Indeed \(|k_i|\asymp1+b(1-\mu_i)\),
\(h_i=b^2t_i(-\Im\kappa_i)/|k_i|^2\), and
\(\kappa_i+y_i=\kappa_i(\kappa_i+2b)/k_i\).
On a low report \(y_i=O(T)\) and \(s_i=1+O(T)\).
On a high report \(|y_i|\asymp b/(1+bT)\) and
\[
 \frac1{2b}-\frac1{y_i}
    =-\frac{(1-\mu_i)(\kappa_i+2b)}{2b(1+\mu_i)\kappa_i}.
\]
The low expression in \eqref{ridge:g} equals
\((1+O(T))(1/\kappa_i+1/(2b))\), and the high expression equals
\(-b(1+\mu_i)\kappa_i/(\kappa_i+2b)\).
The imaginary parts of the leading low expression and the exact
high expression are respectively
\[
 \frac{-\Im\kappa_i}{|\kappa_i|^2},\qquad
 \frac{2b^2(1+\mu_i)(-\Im\kappa_i)}{|\kappa_i+2b|^2}.
\]
Both are bounded below by a fixed positive constant on their
respective domains, uniformly in \(b\ge1\). Thus the two values
in \eqref{ridge:g} belong to a fixed compact subset of the open
upper half-plane.
On a pair of candidates whose coordinates have been held fixed,
\[
  \Delta B_{ij}=\frac{b\sqrt{A_i}\sqrt{A_j}}{s_i s_j}\,
                     \Delta\mathsf R_{ij}.
\]
The multiplier and its reciprocal are bounded by \eqref{ridge:scale},
also on the diagonal.

\paragraph{Scale hierarchy guide.}
The exponents and thresholds in the following display are local
to the trial. Set
\begin{equation}\label{ridge:powers}
\begin{gathered}
 \delta=.5,\qquad e=.18,\qquad e_h=.185,\qquad
 b_*=.175,\qquad \theta=.18,\qquad r_*=.155,\\
 \eta=.135,\qquad f=.005,\qquad \varepsilon=.0005,\qquad
 \gamma=.14,\qquad \gamma'=.139,\\
 \ell=T^{1+e},\qquad H_*=T^{1+\delta},\qquad L=T^\theta,\qquad
 \tau_{\min}=T^{100M},\\
 N_*=\lfloor T^{-1-e_h}\rfloor,\qquad
 K_c=\lceil d^{26}\rceil,\qquad K_*=K_c+1\le T^{-.00011}.
\end{gathered}
\end{equation}
Thus \(\tau_{\min}\ll H_*\ll\ell\ll T\ll L\).
The fourth powers of a row, multiplied by \(T^2\), are of order at
most \(H_*\). The threshold \(L\) for individual squared entries
limits the number of additional queries and \(\ell\) bounds the
squared lengths of suitably normalized rows at replacement. The
allowance \(N_*\) exceeds \(1/\ell\) by a factor of order
\(T^{-.005}\).

A superscript \(0\) on the matrices means trial entry. Assume for
each \(i\in J_0\) that
\begin{equation}\label{ridge:entry}
\begin{aligned}
 |\mathsf R^0_{ii}-\mathfrak g_i^0|&\le \ct T^\eta,
 & T^2\sum_{j\in J_0}|\mathsf R^0_{ij}|^4&\le \ct H_*,\\
 \max_{j\in J_0\setminus\{i\}}|\mathsf R^0_{ij}|&\le \ct d^{-.3},
 & \max_{j\in J_0\setminus(\{i\}\cup H_0(i))}|\mathsf R^0_{ij}|
       &\le \ct d^{-48}.
\end{aligned}
\end{equation}
An empty maximum of nonnegative quantities means zero.
In the coherent case the first difference vanishes by
\eqref{algebra:cavity}. The allowance permits an error at entry when earlier groups have
been installed in the current round without a reset.
Here and throughout this section distances between sites are
periodic maximum coordinate distances. Use one of the following
two choices of radii, the second for the shorter initial tail,
\begin{equation}\label{ridge:radii}
 (R_0,R_1)=
 (\lceil T^{-10d^2}\rceil,T^{-11d^2})
 \quad\text{or}\quad
 (\lceil T^{-3}\rceil,T^{-5}).
\end{equation}
We require the edges of \(H_0\) to have length at most \(R_0\),
as follows in particular from \eqref{marks:table}. For distances
exceeding \(R_0\) assume
\begin{equation}\label{ridge:tail}
 |\mathsf R^0_{ij}|\le e^{-1/T}\quad(i,j\in J_0),\qquad
 |S^0_{ic}|\le e^{-1/T}\quad(i\in J_0,\ c\in F).
\end{equation}
For example, the physical tail
\[
 |G_{ij}|\le T^{-3M}
  \exp\{-T^{-2}\lfloor d_\infty(i,j)/R_0\rfloor\}
 \quad(d_\infty(i,j)\ge R_0)
\]
suffices, as does an absolute row tail at \(R_0\) of \(e^{-4/T}\).
By \eqref{ridge:core}, \(h_i^2\le |y_i|^2\le \ct h_i/T\) on \(F\),
and \(|s_i|\le \ct/T\) on candidates, so all the losses passing to
\eqref{ridge:tail} are polynomial. The condition concerns only
the initial inverse.

\begin{theorem}[A trial for one component]\label{ridge:theorem}
Under \eqref{ridge:core}--\eqref{ridge:report} and the graph,
entry and tail hypotheses above, with the choices \eqref{ridge:powers},
there is a trial by full-site observations with conditional probability of numerical failure at
most \(T^{2d^{24}}\). This includes stopping on a newly observed
mark of time \(l\) with \(T_l<T^{d^{40}}\). A successful trial
prepares \(F\) and fewer than \(N_*\) candidates for permanent
installation. Every queried candidate lies within \(R_1\) of \(F\).
The same holds for outstanding nominations on failure, except for
the full neighborhood of the exceptional last mark.

Numerical success does not include approval by the admission test.
If the proposed set is approved, let \(G_0,G_1\) be the inverses
on the copy just before and after changing the core. Suppose
\begin{equation}\label{ridge:finalnorm}
              \|G_0\|+\|G_1\|\le T^{-14M}.
\end{equation}
Write \(J'\) for the surviving candidates.  With their coordinates
unchanged let \(\Delta\mathsf R\) be the change from trial entry to
the installed state, restricted to \(J'\times J'\).  Then
\begin{equation}\label{ridge:output}
 \begin{aligned}
 \|\Delta\mathsf R\|_{\max}&\le \ct T^{b_*},\\
 \sup_i T\sum_j|\Delta\mathsf R_{ij}|^2&\le \ct T^{r_*},\\
 T\sum_{i,j}|\Delta\mathsf R_{ij}|^2&\le \ct T^{-1-e_h-f}.
 \end{aligned}
\end{equation}
These estimates also hold for the change of \(B\), including its diagonal.  They
are estimates before resetting the surviving cavities.
\end{theorem}

\subsection{The observations and stopping rules}

A reversal is the discovery of an occupied label. When it occurs
at \(z\) with time \(l\), delete all conflicts with \((z,l)\)
according to Lemma~\ref{marks:graph}. In particular, if
\(n_{\min}=\min\{s:i\in\mathcal N_s(z)\}\) with \(\min\varnothing=\infty\),
the geographic deletion at \(i\) removes all remaining \(s\ge n_{\min}\)
when \(n_{\min}\le l\), and none otherwise. At each additional neighbor
all labels are deleted. A full empty answer deletes only the options
at the queried site. Thus we use the affected set
\(F_l(z)=\mathcal N_l(z)\cup H_0(z)\) of \eqref{marks:recipients}.
For \(T_l\ge T^{d^{40}}\), the variable radius in
\eqref{marks:geometry} is at most \(T^{-1/d^{61}}\). The union
of the sets \(F_l(z)\) over such times has cardinality and
reverse incidence bounded by \(\ct(d^{400}+T^{-1/d^{60}})\), by
nesting and symmetry. Stop at the first occupied answer with
\(T_l<T^{d^{40}}\). For that answer alone, restrict
the geographic nominations in the numerical estimates to the
indicated union. Use the full neighborhood in the actual graph
and in freezing.

To measure coupling to the core, at any \(\tau>0\) define
\begin{equation}\label{ridge:white}
 \begin{gathered}
 \mathcal C=S_{\Jc F},\qquad
 \Gamma=\mathcal C^*\mathcal C,\qquad \mathsf L_\tau=\Gamma+\tau I,
 \qquad \mathsf X=\mathcal C \mathsf L_\tau^{-1/2},\\
 x_i=\mathsf X_{i,:},\qquad \pi_i=\|x_i\|^2,\qquad
 \mathfrak A=\Tr\mathsf X^*\mathsf X,\qquad
 \mathfrak P=\sum_{i\in J}\pi_i^2.
 \end{gathered}
\end{equation}
In particular \(0\preceq\Gamma\preceq I\) by \eqref{ridge:unitary}.
The Gram matrix \(\Gamma\) and the trace
\(\mathfrak A=\Tr\Gamma(\Gamma+\tau I)^{-1}\le |F|\) use all
exterior rows. We call \(\pi_i\) the leverage of row \(i\)
at regularization \(\tau\). We control the maximum and the sum
of squares \(\mathfrak P\) on the current candidates. Initially
\(\tau=\ell^{-1}\), so \(\pi_i\le\|\mathcal C_{i,:}\|^2/\tau\le\ell\).

\paragraph{Order of queries.}
Read the undecided part of \(F\), leaving its numerical values
unchanged. An exceptional answer stops the trial at once.
Otherwise the union of the sets \(F_l(z)\cap J\) from newly
observed core marks contains at most
\(\ct|F|(d^{400}+T^{-1/d^{60}})\) candidates. Process this list
as one initial block with \(\tau=\ell^{-1}\). Reversals in
the core have no quota.

At the end of a block, if the maximum over \(J\) is below \(2\ell\),
decrease \(\tau\) continuously until that maximum reaches \(2\ell\)
or \(\tau_{\min}\) is reached.  The row leverages are continuous and
nondecreasing as \(\tau\) decreases.  If at \(\tau_{\min}\) the
maximum is at most \(2\ell\), the trial has reached its target.
Otherwise select a current maximizer at leverage at least \(2\ell\)
as the main candidate of the next block.  Use a fixed ordering to
break ties.  Each block keeps \(\tau\) fixed.  These choices are
measurable since the hitting levels of continuous monotone functions
can be computed by rational comparisons.

Let \(J_k\) and \(\mathsf R^{[k]}\) denote the candidates and
the matrix in \eqref{ridge:ports} at the start of block \(k\).
The initial block is indexed by \(0\). In a subsequent block
first read the main candidate. Read each queried site in full,
using the empty answer without a random draw if all its labels
have already been deleted. Remove each queried candidate \(z\)
from \(J\) and set its numerical value on the copy to
\(y(\kappa_z,X_z \mathfrak v_m)\). On a reversal add
\(F_l(z)\cap J\) to the list and also every remaining
candidate \(i\) for which
\begin{equation}\label{ridge:shield}
                  |\mathsf R^{[k]}_{iz}|^2>L .
\end{equation}
Process each site once. Give the additional neighbors \(H_0(z)\)
forced empty by the latest reversal priority over every further
possible reversal. Otherwise use fixed order. Candidates other
than the main candidate are called extra, including the whole
initial block and any forced empty observations. Since all
candidates whose lists of times have been shortened by a reversal
are processed in that block, the main candidate always has its
full list. Nominations by \eqref{ridge:shield} introduce no new
edges into the graph of labels.

\paragraph{The stopped process.}
On the original \(J_0\times J_0\), start a matrix \(D_{\mathrm{rec}}\) at
zero.  Record each actual increment of \(\mathsf R_{ij}\) until either
endpoint is queried or is first nominated.  Skip the increment of
that very answer, including when the nomination is determined by the
answer.  Keep the accumulated value unchanged afterwards.  The row
and matrix records use these same entries.  In particular they retain
old increments of pairs which have stopped.  The records of survivors
are the full numerical changes.

Stop with numerical failure at the first violation of
\begin{equation}\label{ridge:stop}
 \begin{gathered}
 \|D_{\mathrm{rec}}\|_{\max}\le T^{b_*},\qquad
 \max_i T\sum_j |(D_{\mathrm{rec}})_{ij}|^2\le T^{r_*},\\
 T\|D_{\mathrm{rec}}\|_{\HS}^2\le N_*T^{-f},\qquad
                \max_{i\in J}\pi_i\le4\ell .
 \end{gathered}
\end{equation}
We also stop on reaching \(\lfloor N_*/2\rfloor\) main queries,
\(\lceil T^{-e_h-\varepsilon}\rceil\) main reversals or \(K_*\)
candidate reversals in one block. The stopping answer counts in
each applicable test. Even for an exceptional time the calculations
use the actual sign and the capped numerical nominations. The
number of queries is finite since each removes a candidate or
reads an undecided core site.

Only on reaching the target at \(\tau_{\min}\) do we propose the
whole installation for admission. On numerical failure or veto,
restore the numerical state at entry, retaining all information.
The core, all queried candidates and all outstanding nominations
become or remain frozen. Include the full neighborhood of the
exceptional last mark at sites still requiring action. A frozen
site continues its information clock if undecided and is never
queried again if fully read. Freezing alone removes no label.
On success and approval all queried candidates and the core are
installed permanently. All later decisions use the updated history,
including every observation on a discarded copy.

\subsection{One change of sign and the conditional mean}

For a query at \(z\), let \(g=\mathsf R_{zz}\) just before the
change, with \(D=r_z^{\mathrm{new}}-r_z\) evaluated in the original
chart. Define
\begin{equation}\label{ridge:alpha}
 \alpha=\frac{D}{1+gD},\qquad
 k=\frac{\sqrt{H_z^{\mathrm{new}}/H_z}}{1+gD}.
\end{equation}
In terms of \(d_z=y_z^{\mathrm{new}}-y_z\),
\(D=d_z/(s_z s_z^{\mathrm{new}})\) and
\(1+gD=(s_z/s_z^{\mathrm{new}})(1+G_{zz}d_z)\).
The rank-one inverse identity therefore gives
\begin{equation}\label{ridge:step}
 \mathsf R'_{ij}=\mathsf R_{ij}-\alpha\mathsf R_{iz}\mathsf R_{zj}
       \quad(i,j\ne z),\qquad
 S'_{zF}=kS_{zF}.
\end{equation}
Indeed the off-site change has coefficient
\(d_z/(s_z^2(1+G_{zz}d_z))\), and on the changing row the old
off-diagonal entries of \(\mathsf R\) are multiplied by
\(s_z^{\mathrm{new}}/(s_z(1+G_{zz}d_z))\). A subsequent return to the
identity chart multiplies \(S'_{zF}\) by a phase.

The coordinates in \eqref{ridge:charts} are negative reciprocals.
In the chart of the true sign the new value \(r_{\mathrm{tr}}\)
satisfies \(|r_{\mathrm{tr}}|=O(T_m)\), \(-\Im r_{\mathrm{tr}}\asymp T_m\)
by \eqref{ridge:scale} with \(T_m\) in place of \(T\). On agreement
\(D=O(T)\). On reversal
\[
   D=-r_{\mathrm{tr}}^{-1}-r_z,\qquad D^{-1}=O(T_m),\qquad
   H_z^{\mathrm{new}}=\frac{-\Im r_{\mathrm{tr}}}{|r_{\mathrm{tr}}|^2}.
\]
Consequently when \(g\) stays in a fixed compact subset of the
open upper half-plane the denominator in \eqref{ridge:alpha} is
bounded below by \(c\) on agreement and by \(c/|r_{\mathrm{tr}}|\) on
reversal. In particular
\[
  |\alpha|\le \ct,\qquad |\alpha_{\mathrm{agree}}|\le \ct T,\qquad
  |k|\le \ct\sqrt{T_m/T}\le \ct .
\]

Write \(\E_-\) for conditional expectation just before a candidate
answer, conditioning on the actual history. By \eqref{marks:deletion}
and \eqref{marks:weights} the conditional probability of a reversal
is at most \(z_n\le \ct T\) even for a shortened list of options.
For a main query at \(z\), Lemma~\ref{marks:prob} applied with
\(a_z=0\) bounds the error from the ideal probability
\(z_{j_z}/(1+z_{j_z})\) by
\[
         \ct T(d^{400}T+T^{1-\beta})\le \ct T^{15/8}.
\]
At \(g=\mathfrak g_z^0\) we have
\(1+gD=(s_z/s_z^{\mathrm{new}})
  (\kappa_z+y_z^{\mathrm{new}})/(\kappa_z+y_z)\).
As \(\kappa_z+y_z=k_z A_z\), the coefficient is
\[
 \alpha^0=\frac{b A_z}{s_z^2}
 \frac{k_z(y_z^{\mathrm{new}}-y_z)}{b(\kappa_z+y_z^{\mathrm{new}})}
          =\frac{b A_z}{s_z^2}(X_z \mathfrak v_m-\mu_z).
\]
To obtain the last equality subtract the two fractions for \(y\)
in \eqref{ridge:report}, using
\(\kappa_z+y_z^{\mathrm{new}}=R_z/(\kappa_z+b(1-X_z \mathfrak v_m))\).
Under the ideal law the mean of \(X_z \mathfrak v_m\) is
\(\sigma_z \mathfrak v_m(1-z_{j_z})/(1+z_{j_z})=\mu_z\).
At the beginning of a main query \(|g-\mathfrak g_z^0|\le \ct(T^\eta+T^{b_*})\)
by \eqref{ridge:entry} and \eqref{ridge:stop}. On the segment
between these values \(\partial_g\alpha=-\alpha^2\) with
\(\E_-|\alpha|^2\le \ct T\), so the main conditional mean has size
at most \(\ct(T^{15/8}+T^{1+\eta}+T^{1+b_*})\). Consequently, as long as the pre-query diagonal at \(z\) lies
in the specified compact set,
\begin{equation}\label{ridge:moment}
 \begin{aligned}
 |\E_-\alpha|&\le \ct T u_z,
 &\E_-|\alpha|^j&\le \ct_j T\quad (j\ge2),\\
 u_z&=T^\eta\quad\text{for a main query},
 &u_z&=1\quad\text{for an extra query}.
 \end{aligned}
\end{equation}
A forced empty installation is allowed in the second case.
These estimates use no conditioning on admission.

\subsection{Uniform estimates within a block}

At the beginning of every block all remaining candidates have
their full numerical records. From \eqref{ridge:stop},
\[
 T^2\sum_{j\in J_k}|\mathsf R^{[k]}_{ij}-\mathsf R^0_{ij}|^4
 \le T\|D_{\mathrm{rec}}\|_{\max}^2
             \left(T\sum_j|(D_{\mathrm{rec}})_{ij}|^2\right)
 \le T^{1+2b_*+r_*}=T^{1.505}.
\]
Since \(1.505>1+\delta\) and \(T^{b_*}\le d^{-A b_*}=o(d^{-48})\),
the starting bounds \eqref{ridge:entry} on fourth powers and
off-diagonal maxima persist with fixed enlarged constants. Write
\(R_4^4=\ct H_*/T^2\) for a bound on the unscaled row fourth sum at
a block start.  Write \(m_0=\ct d^{-.3}\) for the off-diagonal bound
and \(u=\ct d^{-48}\) off the graph \(H_0\).  The estimates are relative
to the original entry matrix at each block, so the constants do not
multiply from block to block.

Since \(2b_*>\theta\), every edge of \eqref{ridge:shield} initially
satisfied \(|\mathsf R^0_{iz}|^2>L/4\).  There is consequently a fixed
envelope of possible numerical nominations, with forward and reverse
degrees bounded by
\begin{equation}\label{ridge:degree}
 D_{\mathrm{sh}}=\ct\left(T^{-2}H_* L^{-2}
                        +d^{400}+T^{-1/d^{60}}\right)
             \le \ct T^{-1+\gamma}.
\end{equation}
Indeed \(T^{-2}H_* L^{-2}=T^{-.86}\). Use the symmetric set of
entry edges with \(|\mathsf R^0_{iz}|^2>L/4\), enlarged by
\(H_0\) and the capped geographic neighborhoods. Its edges have
length at most \(R_0\) by \eqref{ridge:tail}. Extra queries in a
main block occur only after a main reversal. The size of the
initial list is at most \(\ct T^{-.001}(d^{400}+T^{-1/d^{60}})\),
so any block contains at most \(\ct K_*D_{\mathrm{sh}}\) extra queries,
including a possible stopping answer. The total throughout the
trial is bounded by
\begin{equation}\label{ridge:extras}
 \ct(1+T^{-e_h-\varepsilon})K_* D_{\mathrm{sh}}
         \le \ct N_* T^{\gamma'} .
\end{equation}
We used \(\gamma-\varepsilon-.00011>\gamma'\).
Together with the main quota this bounds the total number by
strictly less than \(N_*\).

For a fixed block consider a prefix \(U\) of its queried
candidates, possibly ending on the stopping answer. Define
\[
 a_z^{\circ}=\frac{D_z}{1+D_z\mathsf R^{[k]}_{zz}},\qquad
 D_{\circ}=\diag(a_z^\circ:z\in U),\qquad
 O=\off\mathsf R^{[k]}_{UU}.
\]
Here \(D_z\) is the chart change prescribed by the actual answer,
and the diagonal in this display is evaluated at block entry.
By \eqref{ridge:entry} and \eqref{ridge:stop} the latter diagonal
is within \(\ct(T^\eta+T^{b_*})\) of the reference values.
Thus the estimates following \eqref{ridge:step} apply to \(a_z^\circ\)
with this fixed diagonal, giving \(\ct T\) on agreement and \(\ct\)
on reversal. We first check the simultaneous Woodbury coefficient
\[
                   A_{\circ}=D_{\circ}(I+O D_{\circ})^{-1}.
\]
With \(D=\diag(D_z:z\in U)\), this coefficient equals
\(D(I+\mathsf R^{[k]}_{UU}D)^{-1}\) whenever the indicated inverse
exists. Denoting the old diagonal of chart factors on \(U\)
by \(s\), the new one by \(s'\) and the physical diagonal change
by \(d_y\), we have
\[
 I+\mathsf R^{[k]}_{UU}D
       =s(I+G^{[k]}_{UU}d_y)(s')^{-1},\qquad
 D=d_y(ss')^{-1}.
\]
This reduces the physical inverse identity to the asserted formula.
Factoring \(I+\mathsf R^{[k]}_{UU}D\) as
\((I+O D_\circ)(I+(\diag\mathsf R^{[k]}_{UU})D)\)
gives the representation of \(A_\circ\) even for zero changes.

Use weights \(\mathfrak b_z=1\) for reversals and \(\mathfrak b_z=K_*\) for
agreements.  Two reversals cannot be adjacent in \(H_0\).  For a reversal
row, the other reversal columns therefore cost at most \(\ct K_*u\).
An agreement row can have many later reversals in \(H_0(z)\), but its denominator
\(\mathfrak b_z\) bounds their cost by \(\ct m_0\).  The agreement columns
are bounded by H\"older's inequality.  It follows that
\begin{equation}\label{ridge:woodsmall}
 \max_z\mathfrak b_z^{-1}
     \sum_{w\in U}|O_{zw}a_w^\circ|\mathfrak b_w
 \le \ct\left(K_*u+m_0+K_*T|U|^{3/4}R_4\right)=o(1).
\end{equation}
Here \(K_*u\le\ct d^{26-48}\), while
\(|U|\le \ct K_*T^{-.86}\) and \(R_4\le \ct T^{-.125}\) give
\[
 K_*T|U|^{3/4}R_4\le\ct K_*^{7/4}T^{1-(3/4).86-.125}
            =\ct K_*^{7/4}T^{.23}=o_d(1).
\]
By \eqref{ridge:woodsmall} the entrywise absolute matrix
\(|O||D_{\circ}|\) has spectral radius \(o(1)\). The inverse
\( (I+O D_\circ)^{-1}\) therefore exists. The two factorizations
above show that \(I+G^{[k]}_{UU}d_y\) is invertible, proving
existence of the physical inverse for the entire prefix.
The nonzero eigenvalues of \(|O||D_{\circ}|\) agree with those of
the real symmetric matrix
\(\sqrt{|D_{\circ}|}|O|\sqrt{|D_{\circ}|}\), whose operator norm
is therefore \(o(1)\).  Inserting unit complex phases in the
geometric series preserves its norm bound by entrywise domination.
Consequently
\begin{equation}\label{ridge:woodbound}
 \begin{gathered}
 A_{\circ}=\sqrt{|D_{\circ}|}\,U_{\circ}\sqrt{|D_{\circ}|},
 \qquad \|U_{\circ}\|\le2,\\
 \|\mathsf R^{[k]}_{iU}A_{\circ}\|_1
           \le 2\sum_{z\in U}|\mathsf R^{[k]}_{iz}a_z^\circ|
                                                      \mathfrak b_z .
 \end{gathered}
\end{equation}
For the second inequality we used the vector \(\ell^1\) norm and
\(\sum_{j\ge0}(|O||D_{\circ}|)^j\ind\le 2\mathfrak b\),
again by \eqref{ridge:woodsmall}.

Any still present candidate \(i\) has at most one neighbor in
\(H_0(i)\) among the reversals in \(U\), since all such
neighbors forced empty are processed before another possible
reversal. Thus the second bound in \eqref{ridge:woodbound} is
\(O(m_0+K_*u+K_*^{7/4}T^{.23})=o(1)\) for such \(i\). On the
remaining rows and columns,
\begin{equation}\label{ridge:wood}
 \mathsf R^{\mathrm{cur}}_{ij}-\mathsf R^{[k]}_{ij}
   =-\mathsf R^{[k]}_{iU}A_{\circ}\mathsf R^{[k]}_{Uj}.
\end{equation}
The entry change is \(o(1)\), and the change in the row fourth
norm is at most \(o(1)R_4\) by the triangle inequality.
This proves the compact upper half-plane bound for the diagonal
before every query, including the first stopping query, and gives
uniform bounds for the fourth sums. In particular the nonzero
denominators give invertibility at each update, and
\eqref{ridge:step} and \eqref{ridge:moment} hold up to and
including the first stopping answer.

For use with stopped records let
\[
 V_i(U)=\sum_{z\in U}|a_z^\circ||\mathsf R^{[k]}_{iz}|^2 .
\]
The Woodbury formula also gives the sharper bounds
\begin{equation}\label{ridge:Vrow}
\begin{aligned}
 |\mathsf R^{\mathrm{cur}}_{ij}-\mathsf R^{[k]}_{ij}|
       &\le2\sqrt{V_i(U)V_j(U)},\\
 \sum_{i\in J_k} V_i(U)^2 &\le \ct K_*^2 R_4^4,\\
 V_i(U)&\le \ct K_* L
    \quad\text{if \(i\) is present and has not been nominated}.
\end{aligned}
\end{equation}
The first bound holds on still present pairs by the factorization in \eqref{ridge:woodbound}.
For the second, \(\sum_z|a_z^\circ|\le \ct(K_*+T|U|)\le \ct K_*\)
and the triangle inequality in \(\ell^2(J_k)\) gives
\[
 \left(\sum_{i\in J_k}V_i(U)^2\right)^{1/2}
 \le\sum_{z\in U}|a_z^\circ|
    \left(\sum_{i\in J_k}|\mathsf R^{[k]}_{iz}|^4\right)^{1/2}
 \le \ct K_*R_4^2 .
\]
For the last inequality, each reversal costs at most \(\ct L\) by
\eqref{ridge:shield}.  Agreements cost at most
\(\ct T\sqrt{|U|}R_4^2\le \ct\sqrt{K_*}T^{.32}\).
For a nominated candidate still present the priority rule for
\(H_0\) allows at most one reversal with the larger bound \(m_0\), so
\[
  V_i(U)\le \ct(m_0^2+K_*u^2+\sqrt{K_*}T^{.32})\le \ct .
\]
In particular, if a reversal at \(z\) leaves the record at \(i\) running, then just before
that answer
\begin{equation}\label{ridge:kept}
                 |\mathsf R_{iz}|\le \ct\sqrt{K_*L}.
\end{equation}
Indeed the block entry edge has squared magnitude at most \(L\)
and the first line of \eqref{ridge:Vrow} applies to the earlier
prefix.

\subsection{The contribution of the passive rows}

We compute the effect of one query on \eqref{ridge:white} at
fixed \(\tau\). Within this calculation write
\[
 \begin{gathered}
 s=\pi_z,\qquad p=H_z/T\asymp1,\qquad
 \psi_i^{(z)}=\sqrt{T H_i/H_z}\,\mathsf R_{iz}\quad(i\ne z),
 \qquad \zeta=-\alpha/\sqrt T,\\
 V_z^{\mathrm{core}}=\sum_{c\in F}|\psi_c^{(z)}|^2
       =\frac{\|\mathcal C_{z,:}\|^2}{4T p^2},\qquad
 L_z=(\E_-|\zeta|^2)V_z^{\mathrm{core}}.
 \end{gathered}
\]
Abbreviate \(\psi_i=\psi_i^{(z)}\). By \eqref{ridge:unitary}
and the compactness just proved,
\[
 \sum_{i\ne z}|\psi_i|^2=\frac{\Im g-H_z|g|^2}{p}\le \ct .
\]
Thus \(V_z^{\mathrm{core}},L_z\le \ct\) by \eqref{ridge:moment}.
Let \(o=\Jc\setminus\{z\}\).  The new exterior coupling in the
old normalization, \(\mathsf Y=\mathcal C'\mathsf L_\tau^{-1/2}\), has rows
\[
 w_i=x_i+\zeta \psi_i x_z\quad(i\in o),\qquad w_z=k x_z
\]
by \eqref{ridge:step}.  Define
\[
 \mathsf D=\mathsf Y^*\mathsf Y-\mathsf X^*\mathsf X
      =\mathsf L_\tau^{-1/2}(\Gamma'-\Gamma)\mathsf L_\tau^{-1/2}.
\]
Since \(\Gamma'+\tau I=\mathsf L_\tau^{1/2}(I+\mathsf D)
\mathsf L_\tau^{1/2}\), the updated leverage is
\(w_i(I+\mathsf D)^{-1}w_i^*\). The newly passive row \(z\) remains
in the Gram matrix, with contribution \(|k|^2x_z^*x_z\) in the
old normalization. For the rest of this section \(\|\cdot\|_1\)
on matrices denotes the trace norm.

\begin{lemma}\label{ridge:optical}
For each actual pre-query history,
\begin{align}
 \|\mathsf X_o^* \psi_o\| &\le \ct\sqrt{s/T}, \label{ridge:cross}\\
 \E_- \mathsf D&=-L_z x_z^*x_z+\mathcal E_z,\qquad
                   \|\mathcal E_z\|_1\le \ct s u_z, \label{ridge:Dmean}\\
 \E_-\Tr \mathsf D^2 &\le \ct s^2/T,\qquad \|\mathsf D\|\le \ct s/T.
                                                        \label{ridge:Dtwo}
\end{align}
For agreement the last deterministic bound improves to \(\ct s\).
The first two assertions also hold without normalization, with
\(\mathcal C\) in place of \(\mathsf X\),
\(s=\|\mathcal C_{z,:}\|^2\), and \(\mathsf D=\Gamma'-\Gamma\).
\end{lemma}

\begin{proof}
Put \(B_F=S_{FF}\).  Unitarity and symmetry imply
\[
 \Gamma=I-B_F^* B_F,\quad \bar\Gamma=I-B_F B_F^*,\quad
       \mathsf L_\tau^{-1/2}B_F^*=B_F^*\overline{\mathsf L}_\tau^{-1/2}.
\]
The last identity holds first for polynomials in the two Gram
matrices and then for the inverse square root by spectral calculus.
Orthogonality of columns gives
\(\mathcal C^* S_{\Jc z}=-B_F^* S_{Fz}\).
Multiply by \(\mathsf L_\tau^{-1/2}\) on the left.  Since
\(S_{Fz}=\mathcal C_{z,:}^{\trp}\), the norm on the right is
at most \(\sqrt s\).  The term at row \(z\) on the left is also at
most \(\sqrt s\).  The remaining vector is
\(2\ii\sqrt T p\,\mathsf X_o^* \psi_o\).  This proves
\eqref{ridge:cross}.

To compute the coefficient of \(x_z^*x_z\) we use
\[
 \Im\alpha
  =\frac{H_z-H_z^{\mathrm{new}}-(\Im g)|D|^2}{|1+gD|^2},\qquad
 (1+gD)^{-1}=1-g\alpha
\]
to obtain
\[
 |k|^2=|1-g\alpha|^2-
                \frac{\Im\alpha+(\Im g)|\alpha|^2}{H_z}.
\]
Also \(\|\psi_o\|^2+V_z^{\mathrm{core}}=(\Im g-H_z|g|^2)/p\).
Combining the terms in \(|\alpha|^2\) gives
\[
 \frac{|\alpha|^2}{T}(\|\psi_o\|^2+V_z^{\mathrm{core}})
          + |g\alpha|^2-\frac{(\Im g)|\alpha|^2}{H_z}=0.
\]
Thus, writing \(\alpha_{\mathrm{av}}=\E_-\alpha\),
\begin{equation}\label{ridge:balance}
 (\E_-|\zeta|^2)\|\psi_o\|^2+\E_-|k|^2-1
          =-2\Re(g\alpha_{\mathrm{av}})-\frac{\Im\alpha_{\mathrm{av}}}{H_z}-L_z .
\end{equation}
The term \(\E_-|k|^2\) is the contribution of the newly passive
row with terminal dissipation. Expanding the Gram difference,
\[
 \mathsf D=\zeta\mathsf X_o^*\psi_o x_z+\bar \zeta x_z^*\psi_o^*\mathsf X_o
           +(|\zeta|^2\|\psi_o\|^2+|k|^2-1)x_z^*x_z.
\]
For the first two terms the sum of trace norms is at most
\(\ct|\zeta|s/\sqrt T\), and in their means one replaces \(\zeta\) by
\(\E_-\zeta=O(\sqrt T u_z)\).  The last term has trace norm at most
\(\ct s(1+|\zeta|^2)\), and its mean is given by \eqref{ridge:balance}.
This gives \eqref{ridge:Dmean}. For the square and the deterministic
bound use \eqref{ridge:moment} in the form
\[
  \E_-|\zeta|^2\le \ct,\quad \E_-|\zeta|^4\le \ct/T,\quad
  |\zeta|\le \ct/\sqrt T,\quad |\zeta_{\mathrm{agree}}|\le \ct\sqrt T.
\]
Indeed \(\Tr\mathsf D^2\le\|\mathsf D\|_1^2
 \le \ct s^2(|\zeta|^2/T+1+|\zeta|^4)\). For the unnormalized
coupling the same column calculation uses only \(\|B_F\|\le1\).
\end{proof}

\subsection{The number of main queries}

Applying the unnormalized estimate in Lemma~\ref{ridge:optical}
with \(\|\mathcal C_{z,:}\|^2=4Tp^2 V_z^{\mathrm{core}}\) and
\(L_z\le \ct V_z^{\mathrm{core}}\), we have
\begin{equation}\label{ridge:raw}
 \E_-\Delta\Tr\Gamma
      \le -4T p^2 V_z^{\mathrm{core}} L_z+\ct T u_z
      \le -cT L_z^2+\ct T u_z .
\end{equation}
This needs no lower bound on the reversal probability. The trace
lies in \([0,|F|]\) and is independent of \(\tau\) for fixed data.
Starting at any reached stopping time, sum \eqref{ridge:raw} up to
the actual end of the trial. As the horizon is bounded, conditioning
successively and using \eqref{ridge:extras} gives
\[
 \E_-\sum_{\mathrm{future}}L_z^2
       \le \ct\left(|F|/T+N_*T^\eta+N_*T^{\gamma'}\right)
       =:D_0\le \ct T^{-1.05}.
\]
Here the exponents in the three terms are \(-1.001,-1.05,-1.046\).
Restart whenever the sum since the previous restart reaches
\(2D_0\). Each overshoot is bounded by a constant, so the
conditional Markov inequality at the successive restarts bounds
the probability of exceeding \(j(2D_0+\ct)\) by \(2^{-j}\).
With \(j=\lceil T^{-.01}\rceil\), Cauchy--Schwarz gives
\begin{equation}\label{ridge:escape}
  \ell\sum_z L_z
      \le \ct\ell\sqrt{N_* T^{-.01}D_0}
      \le \ct T^{.0575}
\end{equation}
outside an event of probability at most \(\exp(-cT^{-.01})\).
The exponent is \(1.18-(1.185+.01+1.05)/2\).

\paragraph{A potential with two signs.}
Use the following combination of the active fourth powers and
the full trace,
\begin{equation}\label{ridge:potential}
 \mathfrak M=
 \begin{cases}
  \mathfrak P+10\ell\mathfrak A,&\tau>1,\\
  \mathfrak P-10\ell\mathfrak A,&0<\tau\le1 .
 \end{cases}
\end{equation}
We estimate a query at fixed \(\tau\).  In the sums below \(i\)
ranges over \(J\setminus\{z\}\) just before the query.  Define
\[
 J_z^{\mathrm{wt}}=\sum_i\pi_i|\psi_i|^2
   \le \ct\sqrt{|F|\ell H_*}\le \ct\ell T^{.1595}.
\]
The first inequality follows from
\(\sum_{i\in J}\pi_i^2\le4\ell|F|\) and
\(\sum_i|\psi_i|^4\le \ct H_*\) by the fourth sum on current rows.
Indeed \(|\psi_i|^4\le \ct T^2|\mathsf R_{iz}|^4\) on candidates
and \((1.5-1.18-.001)/2=.1595\). Write
\(J_w=J_z^{\mathrm{wt}}\). In the old normalization
\[
 d_i^0=\|w_i\|^2-\pi_i
       =2\Re(\zeta\psi_i x_z x_i^*)+|\zeta|^2 |\psi_i|^2s .
\]
The bounds \(\sum_i|x_z x_i^*|^2\le s\),
\(\sum_i\pi_i^2|\psi_i|^2\le4\ell J_w\) give the first of
the following inequalities. For the second use
\(|x_z x_i^*|^2\le s\pi_i\) and \(\E_-|\zeta|^4\le \ct/T\),
\begin{equation}\label{ridge:bare}
\begin{aligned}
 \left|\sum_i\pi_i\E_- d_i^0\right|
        &\le \ct\sqrt T u_z\sqrt{s\ell J_w}+\ct sJ_w,\\
 \E_-\sum_i|d_i^0|^2 &\le \ct sJ_w+\ct s^2 H_*/T .
\end{aligned}
\end{equation}

For the effect of renormalization let
\[
 B_X=\sum_i\pi_i x_i^*x_i,\qquad
 B_Y=\sum_i\pi_i w_i^*w_i,\qquad
 D'=(I+\mathsf D)^{-1}-I .
\]
Since \(s\le4\ell\), \(\|\mathsf D\|\le \ct\ell/T=o(1)\).
Moreover,
\[
 \mathsf X^*\mathsf X=\Gamma(\Gamma+\tau I)^{-1}\preceq
          (1+\tau)^{-1}I,\qquad
 \mathsf Y^*\mathsf Y=\mathsf X^*\mathsf X+\mathsf D\preceq2I .
\]
It follows that \(\|B_X\|\le 4\ell/(1+\tau)\) and \(\|B_Y\|\le8\ell\).
Expansion into two cross terms and a square gives the trace norm
bound
\[
 \|B_Y-B_X\|_1\le \ct|\zeta|\sqrt{s\ell J_w}+\ct|\zeta|^2sJ_w ,
\]
since \(\|\sum_i\pi_i x_i^*\psi_i\|\le 2\sqrt{\ell J_w}\).
We claim
\begin{equation}\label{ridge:normcorr}
\begin{aligned}
 \E_-\Tr B_YD'
 &\le \frac{4\ell s L_z}{1+\tau}
  +\ct\left(\ell s u_z+\frac{\ell s^2}{T}
       +s\sqrt{\frac{s\ell J_w}{T}}+\frac{s^2 J_w}{T}\right),\\
 \E_-\sum_i|w_i D'w_i^*|^2&\le \ct\ell s^2/T .
\end{aligned}
\end{equation}
Indeed
\[
 D'=-\mathsf D+\mathsf D^2(I+\mathsf D)^{-1},\qquad
 0\preceq \mathsf D^2(I+\mathsf D)^{-1}\preceq2\mathsf D^2.
\]
Pairing \(-\E_-\mathsf D\) with \(B_X\) in
\eqref{ridge:Dmean} gives \(4\ell s L_z/(1+\tau)+O(\ell su_z)\)
as an upper bound. The inverse remainder costs
\(2\|B_Y\|\E_-\Tr\mathsf D^2\le \ct\ell s^2/T\), while
\[
 \E_-|\Tr (B_Y-B_X)\mathsf D|
 \le \big(\E_-\|B_Y-B_X\|_1^2\cdot\E_-\Tr\mathsf D^2\big)^{1/2}
 \le \ct\left(s\sqrt{s\ell J_w/T}+s^2 J_w/T\right).
\]
For the second line, \(\max_i\|w_i\|^2\le \ct\ell\) because
\(|\psi_i|\le \ct\sqrt T\) on candidates. Therefore
\[
 \sum_i|w_i D'w_i^*|^2
   \le \ct\ell\Tr(D'\mathsf Y^*\mathsf Y D')
   \le \ct\ell\Tr\mathsf D^2 ,
\]
which proves \eqref{ridge:normcorr} by \eqref{ridge:Dtwo}.

For a main query, \(2\ell\le s\le4\ell\) and \(u_z=T^\eta\).
Every term on the right of \eqref{ridge:bare} is \(o(\ell^2)\).
After division by \(\ell^2\) they are bounded, in order, by
\(\ct T^{\eta-e/2}, \ct T^{.1595}, \ct T^{.1595}, \ct T^\delta\).
The four error terms in the first line of
\eqref{ridge:normcorr}, after the same division, are bounded by
\(\ct(T^\eta+T^e+T^{e/2}+T^e)\).
Removing row \(z\) from \(\mathfrak P\) subtracts \(s^2\).
Using \(\pi_i'=\pi_i+d_i^0+w_iD'w_i^*\) gives
\begin{align*}
 \E_-\Delta\mathfrak P
 &=-s^2+2\sum_i\pi_i\E_-(d_i^0+w_iD'w_i^*)
       +\sum_i\E_-(d_i^0+w_iD'w_i^*)^2\\
 &\le -s^2+\frac{8\ell s L_z}{1+\tau}+o(\ell^2).
\end{align*}
The updated trace is
\(\Tr((\mathsf X^*\mathsf X+\mathsf D)(I+\mathsf D)^{-1})\).
Subtracting its previous value gives
\[
 \Delta\mathfrak A
   =\Tr\big[(I-\mathsf X^*\mathsf X)(I+\mathsf D)^{-1}\mathsf D\big].
\]
Consequently \eqref{ridge:Dmean} and \eqref{ridge:Dtwo} yield
\begin{equation}\label{ridge:Achange}
 \E_-\Delta\mathfrak A
       =-L_z x_z(I-\mathsf X^*\mathsf X)x_z^*
                         +O(su_z+s^2/T).
\end{equation}
For \(\tau>1\), the coefficient of \(\ell s L_z\) in the upper
bound on \(\E_-\Delta\mathfrak M\) is at most
\((8-10\tau)/(1+\tau)<0\).  For \(\tau\le1\),
\(\|\mathcal C_{z,:}\|^2\le(1+\tau)s\) implies \(L_z\le \ct T^e\).
Then \eqref{ridge:Achange} allows either sign in the query estimate.
For an extra query use \(s\le4\ell,\ J_w\le \ct\ell,\ u_z=1\) in
\eqref{ridge:bare}--\eqref{ridge:Achange}.  The largest relative
loss is \(T^{-e/2}\) from the linear term of \eqref{ridge:bare}.
We have proved
\begin{equation}\label{ridge:drift}
 \E_-\Delta\mathfrak M\le
 \begin{cases}
  -s^2+o(\ell^2),&\text{main},\\
  \ct\ell^2T^{-e/2},&\text{extra}.
 \end{cases}
\end{equation}
Only a reversal at the main site can trigger extra queries in a
main block. At the beginning of that block the conditional expected
number of extras is thus at most \(\ct T K_*D_{\mathrm{sh}}\).
By \eqref{ridge:drift} and iterated conditioning their total
expected cost relative to \(\ell^2\) is bounded by
\[
           \ct T K_*D_{\mathrm{sh}}T^{-e/2}
                 \le \ct T^{.14-.00011-.09}=o(1).
\]
Thus the conditional expected decrease over such a block,
including a possible stopping answer, is at least \(2\ell^2\).

During each decrease of \(\tau\) all leverages are nondecreasing and
\(\max_J\pi_i\le2\ell\).  Along this motion,
\[
 \dd\mathfrak P=2\sum_{i\in J}\pi_i\,\dd\pi_i
      \le4\ell\sum_{i\in\Jc}\dd\pi_i=4\ell\,\dd\mathfrak A .
\]
By \eqref{ridge:potential} the jump at one is
\(-20\ell\mathfrak A\) and below one
\(\dd\mathfrak M\le-6\ell\,\dd\mathfrak A\le0\).
Above one its positive variation is bounded by \(14\ell\) times
the increase of \(\mathfrak A\), and on any such segment
\[
  -\partial_\tau\mathfrak A
      =\sum_{\xi\in\spec\Gamma}\frac{\xi}{(\xi+\tau)^2}
      \le |F|/\tau^2 .
\]
Here the sum counts multiplicities. All decreasing intervals in
\(\tau\) have disjoint interiors, even though
\(\Gamma\) changes between them.  Their total positive variation
is at most \(14\ell|F|\).  At a block start
\(|\mathfrak M|\le14\ell|F|\), and even at a failed block end
\(\mathfrak M\ge-10\ell|F|\).  Consequently, if \(\mathscr H\) is the history at any
main block start and \(N_{\mathrm{rem}}\) includes the current
main query and all future ones, telescoping up to termination gives
\[
   2\ell^2\E(N_{\mathrm{rem}}\mid\mathscr H)
         \le(14+14+10)\ell|F|.
\]
Inside a block, finish
that block first and use the bound at the next block boundary, adding
at most one main query.  This also handles the initial extra block.
Applying conditional Markov inequality repeatedly in segments of
\(\lceil 2\ct|F|/\ell\rceil\) main queries gives
\begin{equation}\label{ridge:mainquota}
 \PP\{\text{main query quota reached}\}
      \le \ct\exp(-cN_*\ell/|F|)
      \le \ct\exp(-cT^{-.004}).
\end{equation}
All these estimates concern the actually stopped trial.

\subsection{Stopped matrix elements, rows and Hilbert--Schmidt norms}

Fix \(i\in J_0\). In a sum indexed by \(z\) for this row,
include the queries at other sites up to and including the first
nomination of \(i\), stopping before a query at \(i\) itself.
Write \(\mathsf R^{(z-)}\) for the matrix just before query \(z\).
Every site occurs at most once. In one block, with \(U(z)\)
its prefix before \(z\) and \(U_{\mathrm{end}}\) its whole list of queried
candidates, \eqref{ridge:Vrow} gives
\begin{align*}
 T^2\sum_z|\mathsf R^{(z-)}_{iz}-\mathsf R^{[k]}_{iz}|^4
 &\le 16T^2\sum_z V_i(U(z))^2V_z(U(z))^2\\
 &\le \ct T^2 K_*^2L^2\sum_{z\in J_k} V_z(U_{\mathrm{end}})^2
 \le \ct K_*^4 L^2 H_* .
\end{align*}
The bound on \(V_i(U(z))\) uses the absence of an earlier nomination
of \(i\).
We have also used \(V_z(U(z))\le V_z(U_{\mathrm{end}})\), since the
nonnegative summands use only block-entry data and the answers. A main block without a
reversal contributes zero to the difference. At each block start
the pair has its full earlier record, so by \eqref{ridge:stop}
and \eqref{ridge:entry}
\begin{align}
 T^2\sum_z|\mathsf R^{(z-)}_{iz}|^4
   &\le \ct\left[H_*+N_*T^{2+4b_*}
            +(1+T^{-e_h-\varepsilon})K_*^4L^2H_*\right]
     \le \ct H_* . \label{ridge:adaptive}
\end{align}
Relative to \(H_*\) the two losses have exponents at least
\(2+.7-1.185-1.5=.015\) and \(.36-.1855-4(.00011)>.174\).
Since \(H_i/H_z\asymp1\), summing \(|\psi_i^{(z)}|^2\) over any
\(b_0\) of these queries costs at most \(\ct\sqrt{b_0 H_*}\). Hence
\eqref{ridge:extras} gives
\begin{equation}\label{ridge:rowsum}
 \begin{aligned}
  B_i^{\mathrm{all}}
       &=\sum_z |\psi_i^{(z)}|^2\le \ct T^{\zeta_0},
      &\zeta_0&=(\delta-e_h)/2=.1575,\\
  B_i^{\mathrm{ex}}
       &=\sum_{z\ {\mathrm{extra}}} |\psi_i^{(z)}|^2
                \le \ct T^{\zeta_0+\gamma'/2}.
 \end{aligned}
\end{equation}
Here \(\psi_i^{(z)}\) is calculated immediately before the corresponding
query.  These are bounds up to the actual stopping time on every
path, including the last pre-query state.

For a query at \(z\), omit the row and column of \(z\) and all
already stopped endpoints. These omissions are predictable. On
the remaining entries use
\(-\alpha\mathsf R_{iz}\mathsf R_{zj}\) from \eqref{ridge:step}
before omitting newly nominated rows and columns on a reversal.
The last omission can only decrease the squared norm, but its
conditional mean has to be estimated. We bound the sum of norms of
the conditional means before this omission, then bound the cost of
the omission without conditioning on which entries it removes.

\paragraph{A single pair.}
The jump kept on reversal is bounded by \(\ct K_*L\) by
\eqref{ridge:kept}, and the agreement jump is \(O(T)\).
By \eqref{ridge:moment} and \eqref{ridge:adaptive}, the sum of
conditional second moments is at most
\[
 \ct T\sum_z|\mathsf R^{(z-)}_{iz}\mathsf R^{(z-)}_{zj}|^2
          \le \ct H_*/T=\ct T^\delta .
\]
By \eqref{ridge:moment} and \eqref{ridge:rowsum}, before the
last omission the sum of the absolute conditional means is at most
\[
 \ct\sum_z u_z|\psi_i^{(z)}\psi_j^{(z)}|
  \le \ct\left(T^\eta\sqrt{B_i^{\mathrm{all}}B_j^{\mathrm{all}}}
                   +\sqrt{B_i^{\mathrm{ex}}B_j^{\mathrm{ex}}}\right)
  \le\ct(T^{\eta+\zeta_0}+T^{\zeta_0+\gamma'/2}).
\]
The first nomination of either endpoint can be caused by at most
\(2D_{\mathrm{sh}}\) distinct query sites, known through the initial
envelope. On each of these sites the omitted increment has
conditional mean of absolute value at most
\(\ct T|\mathsf R_{iz}\mathsf R_{zj}|\), since an omission requires
a reversal. By Cauchy--Schwarz the sum is bounded by
\[
       \ct T\sqrt{2D_{\mathrm{sh}}}\,\sqrt{H_*}/T
         \le \ct T^{\delta-\theta}.
\]
The step causing a nomination was included in
\eqref{ridge:adaptive} for this reason.

\paragraph{A single row.}
Use the vector of increments of \(\sqrt T(D_{\mathrm{rec}})_{i,:}\).
For the currently present candidates the identity
\(\Im\mathsf R=\mathsf R^*H\mathsf R\) gives
\(\sqrt T\|\mathsf R_{z,J}\|_2\le \ct\).
The jump on a kept reversal is at most \(\ct\sqrt{K_*L}\),
and the agreement jump is \(O(T)\). Thus for this row increment
\(\Delta_i\), with omissions,
\[
 \sum_z\E_-\|\Delta_i\|^2
   \le\ct\sum_z T|\mathsf R_{iz}^{(z-)}|^2
   \le\ct B_i^{\mathrm{all}} .
\]
By \eqref{ridge:moment} the sum of the norms of the conditional
means before omitting new nominations is bounded by
\begin{align*}
 \ct\sqrt T\sum_z u_z |\psi_i^{(z)}|
   &\le \ct\sqrt T
     \left(T^\eta\sqrt{N_* B_i^{\mathrm{all}}}
              +\sqrt{N_*T^{\gamma'} B_i^{\mathrm{ex}}}\right)\\
   &\le \ct\left(T^{\eta+(\zeta_0-e_h)/2}
                   +T^{(\zeta_0-e_h)/2+3\gamma'/4}\right).
\end{align*}
If the row itself is newly nominated, the missing means sum to at
most \(\ct T\sqrt{D_{\mathrm{sh}}B_i^{\mathrm{all}}/T}\le \ct T^{(\gamma+\zeta_0)/2}\).
For nominated columns, every possible nomination set \(D_z^{\mathrm{nom}}\)
in the numerical record has size at most \(D_{\mathrm{sh}}\).  The
current fourth sum gives
\[
 \sqrt T\|\mathsf R_{z,D_z^{\mathrm{nom}}}\|_2
       \le \ct(D_{\mathrm{sh}}H_*)^{1/4}\le \ct T^{(\delta-\theta)/2}.
\]
The sum of missing means for this part is bounded by
\[
 \ct\sqrt T\sqrt{N_*B_i^{\mathrm{all}}}\,T^{(\delta-\theta)/2}
      \le \ct T^{(\delta-\theta-e_h+\zeta_0)/2}.
\]
The four exponents are \(.12125,.0905,.14875,.14625\).
The smallest is strictly larger than \(r_*/2=.0775\).

\paragraph{The full matrix.}
Use the Hilbert space of matrices with Hilbert--Schmidt norm, tracking
\(\sqrt T D_{\mathrm{rec}}\).  The jump is bounded by \(\ct/\sqrt T\),
and the sum of conditional second moments by \(\ct N_*\), since the
untruncated Hilbert--Schmidt jump is at most \(\ct|\alpha|/\sqrt T\).
By \eqref{ridge:moment} and \eqref{ridge:extras}, the untruncated
means sum to at most
\(\ct\sqrt T N_*(T^\eta+T^{\gamma'})\).
The omitted rows and columns cost at most
\(\ct N_*T^{1/2+(\delta-\theta)/2}\) in the sum of means, using the
same nominated-column inequality on either factor.  After division
by \(\sqrt{N_*}T^{-f/2}\) the three mean exponents are
\(.045,.049,.07\), respectively.
Indeed the common factor after division is
\(\sqrt{TN_*}T^{f/2}\le T^{(f-e_h)/2}=T^{-.09}\).

\paragraph{A maximal estimate.}
If a real Hilbert space martingale starting at zero has differences
of norm at most \(J_{\max}\) and cumulative conditional second moment
at most \(v\), then at any bounded stopping horizon
\begin{equation}\label{ridge:mart}
 \PP\{\max_k\|M_k\|\ge h\}
       \le 2\exp\{-c\min(h^2/v,h/J_{\max})\}.
\end{equation}
For the proof take \(F(x)=\cosh(\xi\|x\|)\) with \(\xi>0\).
The radial and tangential eigenvalues of its Hessian are
\(\xi^2 F(x)\) and \(\xi\sinh(\xi\|x\|)/\|x\|\),
respectively. Both are at most \(\xi^2 F(x)\), including
at zero by continuity. When \(\xi J_{\max}\le1\), Taylor's
formula along a step, with \(F(x+t u)\le\exp(1)F(x)\), gives
\[
  \E_-F(M_k)\le F(M_{k-1})
                 \exp(\ct\xi^2\E_-\|\Delta M_k\|^2).
\]
Divide by the product of these predictable factors and stop at the
first crossing or the horizon.  Using
\(\cosh(\xi h)\ge e^{\xi h}/2\) and optimizing over
\(\xi\le1/J_{\max}\) proves \eqref{ridge:mart}.
One can use the underlying real Hilbert space for complex entries.

Center the stopped record increments.  This at most doubles the jump
and does not increase the conditional second moment.  The preceding
mean estimates absorb less than half of the respective thresholds
for large \(d\).  Omitting fixed factors, the three scales in
\eqref{ridge:mart} are as follows.
\[
 \begin{array}{c|ccc}
   &h&v&J_{\max}\\ \hline
 \text{entry}&T^{.175}&T^{.5}&K_* T^{.18}\\
 \text{row}&T^{.0775}&T^{.1575}&\sqrt{K_*}\,T^{.09}\\
 \text{matrix}&\sqrt{N_*}\,T^{-.0025}&N_*&T^{-.5}
 \end{array}
\]
For the entry, \(h^2/v=T^{-.15}\) and \(h/J_{\max}\ge T^{-.00489}\).
For the row the corresponding bounds are \(T^{-.0025}\) and
\(T^{-.012445}\). For the matrix they are \(T^{-.005}\) and a
constant times \(T^{-.095}\). Thus each fixed test fails with
probability at most \(\ct\exp(-cT^{-.002})\).

\subsection{The row leverages at the actual regularization}

Fix a candidate \(i\). Record changes in \(\pi_i\) caused by
queries at the respective values of \(\tau\), omitting changes due
to decreases in \(\tau\). Stop before a query of \(i\) or on its
first nomination, omitting that answer's increment as for the
matrix records. At a query \(z\ne i\), denote the leverage change
before this last omission by \(d_i\). In the notation of
Lemma~\ref{ridge:optical},
\begin{equation}\label{ridge:levmart}
\begin{aligned}
 \E_- d_i^2
   &\le \ct\ell^2\left(|\psi_i|^2+\ell^2/T\right),\\
 |\E_- d_i|
   &\le \ct\ell\left(
       |\psi_i|^2+\sqrt T u_z|\psi_i|+\ell(u_z+L_z)
       +\ell |\psi_i|/\sqrt T+\ell |\psi_i|^2/T+\ell^2/T\right).
\end{aligned}
\end{equation}
For \(d_i^0\), the expansion preceding \eqref{ridge:bare} gives
\begin{align*}
 |\E_-d_i^0|
 &\le \ct\ell(\sqrt T u_z|\psi_i|+|\psi_i|^2),\\
 \E_-|d_i^0|^2
 &\le \ct\ell^2(|\psi_i|^2+|\psi_i|^4/T)
   \le \ct\ell^2|\psi_i|^2 .
\end{align*}
Here \(|x_z x_i^*|\le4\ell\) and \(|\psi_i|^2\le \ct T\) on active
rows. For the remaining part \(w_iD'w_i^*\), the second moment is
bounded by \(\ct\ell^2\E_-\Tr\mathsf D^2\). The estimate for its
mean with \(x_i\) in place of \(w_i\) is
\[
 |\E_- x_i D'x_i^*|
 \le 4\ell(\|\E_-\mathsf D\|+2\E_-\Tr\mathsf D^2)
 \le \ct\ell\big(\ell(u_z+L_z)+\ell^2/T\big).
\]
The two errors from replacing the row are bounded by
\[
 \ct\ell\left(
 |\psi_i|\E_-(|\zeta|\|\mathsf D\|)+|\psi_i|^2\E_-(|\zeta|^2\|\mathsf D\|)\right)
 \le \ct\ell\left(\ell |\psi_i|/\sqrt T+\ell |\psi_i|^2/T\right)
\]
by Cauchy--Schwarz and \eqref{ridge:Dtwo}.  This proves
\eqref{ridge:levmart}.

A missing nomination jump is bounded by \(\ct\ell\), so the total
additional bias is at most \(\ct\ell T D_{\mathrm{sh}}\).  Kept reversal
jumps use \eqref{ridge:kept}.  All kept jumps, including agreement,
are at most
\(\ct\ell(\sqrt{K_*L}+\ell/T)\).
The cumulative conditional second moment is at most
\(\ct\ell^2 T^{\zeta_0}\), since \(N_*\ell^2/T\le T^{.175}\).
For the drift, the row computation bounds
\(\sqrt T\sum_z u_z|\psi_i^{(z)}|\) by
\(\ct(T^{.12125}+T^{.0905})\), and
\[
 \ell\sum_z u_z\le \ct T^{e-e_h}(T^\eta+T^{\gamma'}),\qquad
 \frac{\ell}{\sqrt T}\sum_z |\psi_i^{(z)}|
       \le \ct\ell\sqrt{N_*B_i^{\mathrm{all}}/T}
       \le \ct T^{.16625}.
\]
The remaining terms after division by \(\ell\) are bounded by
multiples of \(T^{\zeta_0}, T^\gamma,\ell\sum_z L_z,
T^{e+\zeta_0}\) and \(T^{.175}\). Thus the absolute conditional
means sum to \(o(\ell)\) on \eqref{ridge:escape}. First apply
\eqref{ridge:mart} with threshold \(\ell/8\) to the centered record
on \emph{all} paths. The jump and second moment estimates give a
failure probability at most \(\ct\exp(-cT^{-.002})\) for each fixed
\(i\). Only then add the probability of failure of
\eqref{ridge:escape}.

After each decrease of \(\tau\) the maximum on \(J\) is at most
\(2\ell\), as it is initially. Until the next decrease take the
difference of two prefixes of the centered record and add the
drift. Each remaining unnominated candidate then has leverage at
most \(2\ell+2\ell/8+o(\ell)<3\ell\). This applies at every block
start. For a nominated row awaiting installation a separate estimate
is necessary.
Use \eqref{ridge:wood} on the coupling to \(F\), normalized by the
Gram matrix at block entry.  The change of a remaining row is a
linear combination of the normalized block-entry rows indexed by
\(U\).  Its coefficients have the same absolute values as in
\(\mathsf R^{[k]}_{iU}A_{\circ}\), times
\(\sqrt{H_i/H_z}\) on the term at \(z\).  These factors are bounded
on block-entry candidates.  Equation \eqref{ridge:woodbound} thus
gives a row norm at most \((1+o(1))\sqrt{3\ell}\) in this normalization.
For the transition to the actual normalization, at each query
the new regularized Gram matrix satisfies
\[
 (1-\|\mathsf D\|)\mathsf L_\tau
 \preceq \Gamma'+\tau I
 =\mathsf L_\tau^{1/2}(I+\mathsf D)\mathsf L_\tau^{1/2}
 \preceq (1+\|\mathsf D\|)\mathsf L_\tau .
\]
By the agreement estimate in Lemma~\ref{ridge:optical}, within
one block
\[
 \sum_z\|\mathsf D_z\|
   \le \ct K_*(\ell/T+D_{\mathrm{sh}}\ell)
   \le \ct K_*(T^{.18}+T^{.32})=o(1).
\]
Multiplying the comparison factors and inverting changes the
squared norms by at most \(1+o(1)\). Hence all remaining leverages
are below \(4\ell\). The comparison includes the first possible
violating answer because only its pre-query bound entered the
one-step estimate.

\subsection{Locality of the queries and probability of failure}

It remains to count the relevant tests. Over the stopped trial the
bounds for agreement and reversal give
\begin{equation}\label{ridge:alphasum}
 \sum_z|\alpha_z|
 \le \ct\left(N_*T+K_*(1+T^{-e_h-\varepsilon})\right)
 \le \ct T^{-.19}.
\end{equation}
Fix a prefix of the realized list \(z_1,\ldots,z_k\) of candidate
queries and a candidate \(i\) at distance greater than \(R_0\)
from \(F\) and all these sites. For \(r\le k\) let \(a_r\) denote
the maximum of \(|\mathsf R_{iz_j}|\) for \(r\le j\le k\) just
before query \(z_r\). By \eqref{ridge:tail}, \(a_1\le e^{-1/T}\).
Equation \eqref{ridge:step} and the uniform bound on entries
between candidates give
\[
 a_{r+1}\le(1+\ct|\alpha_{z_r}|)a_r,\qquad
 a_r\le \exp(-1/T+\ct T^{-.19}).
\]
The recurrence for \(r<k\) and the product bound from
\eqref{ridge:alphasum} hold on each realized list without a union bound
over lists. The change in the coupling row at \(i\) on query \(z\)
is \(-\alpha_z\sqrt{H_i/H_z}\,\mathsf R_{iz}\mathcal C_{z,:}\).
By \eqref{ridge:unitary} and \eqref{ridge:scale}, the last row has
norm at most one and \(H_i/H_z\le \ct\). Hence
\begin{align*}
 \|\mathcal C_{i,:}\|
 &\le \sqrt{|F|}e^{-1/T}+\ct T^{-.19}\exp(-1/T+\ct T^{-.19})
     \le e^{-1/(2T)},\\
 \pi_i&\le\tau_{\min}^{-1}e^{-1/T}=T^{-100M}e^{-1/T}\ll\ell .
\end{align*}
Thus a main query needs a previous query or the core within \(R_0\).
Extra nominations satisfy the same assertion by \eqref{ridge:degree}.
Following these predecessors gives at most \(N_*+1\) steps
to the core from any queried site or numerical nomination. By
\eqref{ridge:radii},
\[
 \frac{(N_*+1)R_0}{R_1}\le
 \begin{cases}
 4T^{d^2-1.185} &\text{in a general round},\\
 4T^{2-1.185}   &\text{with the shorter initial tail},
 \end{cases}
\]
which is less than one.  Only a genuine exceptional mark can have
additional nominations outside this range on failure.

For \(d_\infty(i,F)>R_1+2R_0\) the recurrence applies on all
prefixes. The sum of absolute changes in a single entry, as well
as the sum of norms of changes in the row multiplied by \(\sqrt T\),
is bounded by \(\ct T^{-.19}\exp(-1/T+\ct T^{-.19})\le e^{-1/(3T)}\),
using \(\sqrt T\|\mathsf R_{z,J}\|_2\le \ct\). Omissions preserve
this bound and symmetry handles a distant column. Thus the pair,
row and leverage tests which can fail are confined to
\(Q_{R_1+2R_0}(F)\), where \(Q_r(F)=\bigcup_{i\in F}Q_r(i)\).
Their total number is at most
\[
 \ct|F|^2(2R_1+4R_0+1)^{2d}\le\exp(\ct d^3\log(2/T)),
\]
by \eqref{ridge:core} and \eqref{ridge:radii}. For the full matrix
there is just one Hilbert space estimate, irrespective of the volume.

Let \(Y\) count main reversals. Iterated conditioning at the main
queries, padding the list by zeros, gives
\begin{align*}
  \E e^Y&\le (1+\ct T)^{N_*}\le\exp(\ct N_* T),\\
  \PP(Y\ge T^{-e_h-\varepsilon})
    &\le\exp(\ct T^{-e_h}-T^{-e_h-\varepsilon})
     \le\exp(-c T^{-e_h-\varepsilon}).
\end{align*}
For a block, after a main reversal, at most \(\ct K_*D_{\mathrm{sh}}\)
extra queries can be made before stopping.  Each has conditional
reversal probability at most \(\ct T\).  For \(K_c\) reversals among
these extras, enumerate their ordered indices and condition on
the history before each index.  Padding with zeros if necessary,
the bound is
\[
 \binom{\lceil \ct K_*D_{\mathrm{sh}}\rceil}{K_c}(\ct T)^{K_c}
       \le (\ct T^\gamma)^{K_c}.
\]
Here we used \(\binom{b_0}{K_c}\le (\exp(1)b_0/K_c)^{K_c}\)
and \(K_*/K_c\le2\). The same bound holds for the initial extra block.
There are at
most \(N_*+1\) blocks.  For a newly read mark with
\(T_l<T^{d^{40}}\), summing its available weights bounds the
conditional probability by \(\ct T^{d^{40}}\).  This applies also to
a previously undecided core site.  There are fewer than \(2N_*\)
actual observations including the core. Together with
\eqref{ridge:escape}, \eqref{ridge:mainquota} and the bounds for
the records, this gives a conditional failure probability at most
\[
 \ct\exp\{\ct d^3\log(2/T)-cT^{-.002}\}
   +(N_*+1)(\ct T^\gamma)^{K_c}+\ct N_* T^{d^{40}}
   \le T^{2d^{24}} .
\]
Here \(T^{-.002}/\log(2/T)\) dominates \(d^{24}\) uniformly for
\(T\le d^{-10^{14}}\), and \(K_c\ge d^{26}\). All probabilities
are conditional on trial entry, with no restriction to histories
leading to approval.

\subsection{The final change on the core}

\begin{proof}[Completion of the proof of Theorem~\ref{ridge:theorem}]
Suppose the target has been reached and admission permits the
installation. Use the inverses \(G_0,G_1\) of \eqref{ridge:finalnorm}.
By \eqref{ridge:core},
\begin{equation}\label{ridge:oldcolumn}
 \|G_0^{-1}\ind_F h_F^{-1/2}\|\le
   (\sqrt{2d}+|E|)\max_F h_i^{-1/2}
             +\max_F |y_i|h_i^{-1/2}
       \le \ct\sqrt{d/T}.
\end{equation}
Here \(\ind_F\) denotes the coordinate inclusion as needed in a
rectangular product. In fact \(\|G_1\|\le T^{-5M}\) alone implies
\eqref{ridge:finalnorm}. Indeed \(G_0\) exists by the successive
updates. Alternatively any null vector before the change would
vanish on \(F\) by its strict damping there, hence would remain a
null vector after the change. By the Ward identity and the equation
for \(G_1\),
\[
 \|\sqrt{h_F}\ind_F^*G_0\|^2\le\|G_0\|,\qquad
 G_1\ind_F y_F^{\mathrm{new}}=(I-G_1(K-E))\ind_F.
\]
In particular \(\|G_1\ind_F y_F^{\mathrm{new}}\|\le
 1+(\sqrt{2d}+|E|)T^{-5M}\), while \(\|y_F\|\le\ct/T\)
by \eqref{ridge:core}. The resolvent identity gives, with
\(x=\sqrt{\|G_0\|}\),
\begin{align*}
 G_0&=G_1+G_1\ind_F(y_F^{\mathrm{new}}-y_F)h_F^{-1/2}
                   \sqrt{h_F}\ind_F^*G_0,\\
 x^2&\le T^{-5M}+\ct T^{-5M}(\sqrt d+1/T)T^{-1/2}x .
\end{align*}
Using \(2uv\le u^2+v^2\) on the linear term yields
\(x^2\le 2T^{-5M}+\ct T^{-10M-3}\le T^{-12M}\).

Keep the same exterior charts and the identity chart on \(F\).
Write \(S_0,S_1\) for the two scattering matrices at the change,
\(\mathcal C=(S_0)_{\Jc F}\) for the last coupling and
\(\Delta S=(S_1-S_0)_{\Jc\Jc}\). Then
\begin{equation}\label{ridge:corefactor}
 \begin{aligned}
 \Delta S&=\mathcal C A_F\mathcal C^{\trp},\qquad
                             \|\Delta S\|\le2,\\
 A_F&=(2\ii)^{-1} h_F^{-1/2}
       [G_0^{-1}(G_1-G_0)G_0^{-1}]_{FF}h_F^{-1/2},
             \qquad \|A_F\|\le T^{-16M}.
 \end{aligned}
\end{equation}
In fact \(D=G_1^{-1}-G_0^{-1}\) is supported on \(F\) and
\(G_0^{-1}(G_1-G_0)G_0^{-1}=-D+DG_1D\).
Inserting this identity in the exterior block of
\eqref{ridge:ports} gives the factorization with one chart phase
on each side. Unitarity bounds \(\|\Delta S\|\), and symmetry,
\eqref{ridge:oldcolumn} and \eqref{ridge:finalnorm} give
\[
 \|A_F\|\le\tfrac12\|G_0^{-1}\ind_Fh_F^{-1/2}\|^2
               (\|G_0\|+\|G_1\|)\le \ct (d/T)T^{-14M}\le T^{-16M}.
\]
No bound on the new high potential enters this estimate.

At \(\tau=\tau_{\min}\) the positive contraction
\[
             \Pi=\mathcal C(\Gamma+\tau I)^{-1}\mathcal C^*
\]
has diagonal \(\Pi_{ii}=\pi_i\le2\ell\) on the surviving candidates.
Since
\(\tau x/(x^2+\tau)\le\sqrt\tau/2\) for \(x\ge0\), the singular
value decomposition and \eqref{ridge:corefactor} give
\begin{align*}
 \|(I-\Pi)\mathcal C\|&\le\sqrt{\tau_{\min}}/2,\\
 \|\Delta S-\Pi\Delta S\bar\Pi\|
 &\le \|(I-\Pi)\Delta S\|+\|\Pi\Delta S(I-\bar\Pi)\|
 \le\sqrt{\tau_{\min}}\|A_F\|\le T^{34M}.
\end{align*}
The right factor is conjugated because of the transpose in
\eqref{ridge:corefactor}. On surviving candidates
\(\|\Pi e_i\|^2\le\Pi_{ii}\le2\ell\). Hence
\[
 |\Delta S_{ij}|\le4\ell+T^{34M},\qquad
 \|(\Delta S)_{i,:}\|_2\le 2\sqrt{2\ell}+T^{34M}.
\]
For the full matrix the factorization instead gives
\(\|\Delta S\|_{\HS}^2\le\rank(\Delta S)\|\Delta S\|^2\le4|F|\).
This avoids any volume factor on the regularization error.
Denote by \(\Delta_F\mathsf R\) the change on surviving pairs due
to the core alone. Division by \(2\ii\sqrt{H_iH_j}\) in
\eqref{ridge:ports}, using \eqref{ridge:scale}, gives
\begin{align*}
 \|\Delta_F\mathsf R\|_{\max}
   +\sup_i T\sum_j|(\Delta_F\mathsf R)_{ij}|^2
       &\le \ct\ell/T=\ct T^e,\\
 T\|\Delta_F\mathsf R\|_{\HS}^2&\le \ct|F|/T .
\end{align*}
The preceding trial changes on these same rows and columns equal
the stopped records, because all nominated sites have left on
success.  Equation \eqref{ridge:stop} and the inequalities
\(e>b_*,\ e>r_*,\ \nu_0<e_h+f\) now give
\eqref{ridge:output}.  In particular the entire change satisfies
\(T^2\sum_j|\Delta\mathsf R_{ij}|^4\le
 \ct T^{1+2b_*+r_*}=o(H_*)\).
\end{proof}

\section{Simultaneous replacement and the pending set}\label{sec:pending}

At a protection time a large number of components may be treated
on one torus. We keep two different parts of the state during the
round. Every observation uses the current conditional law, while
every numerical trial starts from the same diagonal on arrival.
This permits us to install all approved groups together and solve
the remaining cavity equations once. In particular the spatial
separation required in the first round is determined by the tail
of the old inverse.

\subsection{One protection round}\label{sec:join}

\paragraph{Scale hierarchy guide.}
We describe a round at \(T=T_n\), \(n<m\). In the construction
we use \eqref{pending:times} with \(m\ge2s_1\) and
\(n\le\lfloor m/2\rfloor\). Let
\(J^-\) be the active set on arrival, \(G_\star\) the old inverse
and \(\mathcal B_n^-\) the set then pending. For \(d_\infty\)
use the following connection distance \(D_0\) and radii, with
ceilings understood,
\begin{equation}\label{join:lengths}
\begin{array}{c|ccccc}
 &D_0&R_0&R_1&R_2&R_3\\ \hline
 \text{first protection}&T^{-20}&T^{-3}&T^{-5}&T^{-7}&T^{-9}\\
 \text{later protection}&T^{-20d^2}&T^{-10d^2}&T^{-11d^2}
                                    &T^{-12d^2}&T^{-13d^2}
\end{array}
\end{equation}
We may multiply \(D_0\) by any fixed \(c_0\ge1\).
In either row \(R_0\ll R_1\ll R_2\ll R_3\ll D_0\).
Here \(R_0\) is the range used for the old inverse and \(R_1\)
bounds the reach of a trial. Assume \(H_0\) has maximum degree at most
\(d^{400}\) and edge lengths at most \(R_0\).
Join sites in \(\mathcal B_n^-\) at distances at most \(D_0\). List the components
\(F_k\) of size at most \(N_{n}^{\mathrm{cap}}=\lfloor T^{-.001}\rfloor\) in order
of their least sites under a fixed ordering. The estimates hold
for any order fixed upon arrival. Larger components
remain pending. Keep the list fixed through the round. In
particular, the neighborhoods of radius \(R_2\) of distinct
components remain disjoint after enlargement by \(R_3\).

Assume coherence on \(J^-\), the conditional law and candidate
data of Section~\ref{sec:ridge}, and \eqref{ridge:core} on each
listed component. At arrival \(t_i=T\) on \(J^-\), though the
following estimates allow either clock in \eqref{ridge:report}.
The height bounds on \(F_k\) hold in particular at a site frozen
with an older variance at least \(cT\) and a compact cavity,
by \eqref{algebra:compact}. Use the superscript \(-\) for the
matrices in \eqref{algebra:B} and \eqref{algebra:kernels} at
arrival. For a fixed \(g>0\) assume
\begin{equation}\label{join:input}
\begin{gathered}
 \|W^-\|_{\max}\le \ct d^{-.3},\qquad
  |W^-_{ij}|\le \ct d^{-48}\quad(j\notin H_0(i)),\\
 \sup_i T^2\sum_j |W^-_{ij}|^4\le \ct T^{3/2},\qquad
                \Re\mathcal P^-\preceq(1-g)I .
\end{gathered}
\end{equation}
The physical input at arrival is
\begin{equation}\label{join:oldtail}
 \|G_\star\|\le T^{-M},\qquad
 \sup_i\sum_{d_\infty(i,j)>R_0}|(G_\star)_{ij}|\le e^{-4/T}.
\end{equation}
For example, Theorem~\ref{admit:physical}(i) and (iii) give
\eqref{join:oldtail} in the first and later cases, respectively,
under the corresponding admission conditions. In shells of width
\(R_0\) the respective exponential rates are at least \(cT^{-7/4}\)
and \(T^{2d^{3/2}-d^2}\ge T^{-2}\). With either rate \(a_T\)
the absolute tail is bounded, even with an extra factor one plus
the distance, by
\[
 T^{-3M}\sum_{j\ge1}\big(\ct(j+1)R_0\big)^{d+1}e^{-j a_T}
                    \le e^{-4/T}
\]
since \(M\log(2/T)=o(T^{-1})\). For the union of all approved
changes, with the other numerical values unchanged, we require
only the inverse norm bound \(T^{-M}\), before correcting the
surviving cavities. All constants below can depend on \(g,c_0\)
and the fixed entry and compactness bounds of the trial.

A superscript \(+\) on the state will mean the exact state after
protection. A subscript \(0\) on an old matrix means principal
compression to the survivors \(J^+\subseteq J^-\). Use the distance
weight \(\varpi_{ij}=(1+d_\infty(i,j))^{s_0}\) with
\(s_0=1/(2000A(M+1))\) as in Section~\ref{screen:heat}.

\begin{theorem}[One protection round]\label{join:theorem}
Under these hypotheses the components on the list can be treated
in succession with the conditional failure bound of
Theorem~\ref{ridge:theorem} at each trial. Each approved group
consists of a core and at most \(T^{-1.185}\) additional sites
within \(R_1\) of that core. Different groups are separated by at
least \(D_0/2\). After simultaneous installation there is a small
exact correction on the survivors, and
\begin{equation}\label{join:main}
\begin{aligned}
 \max_i|\kappa_i^+-\kappa_i^-|&\le \ct T^{.175-1/64},\\
 \max_{i,j}\varpi_{ij}|W^+_{ij}-(W^-_0)_{ij}|&\le \ct T^{.15},\\
 \sup_i\left(T^{1/2}\sum_j
         |W^+_{ij}-(W^-_0)_{ij}|^4\right)^{1/4}&\le \ct T^{.00125},\\
 \|P^+-P^-_0\|+\|\mathcal P^+-\mathcal P^-_0\|&\le \ct T^{.0775}.
\end{aligned}
\end{equation}
The constants are independent of the number of groups.
For any window with terminal variance \(\tau\) and weights \(w\)
satisfying
\begin{equation}\label{join:range}
  \tau\le T\le q^{-1}\tau^{49/50},\qquad
  q\tau^{1/50}\le w_i\le1
\end{equation}
we also have, for \(w_0\) restricted to \(J^+\),
\begin{equation}\label{join:gamma}
 \|\Gamma_{w_0}(P^+)-\Gamma_{w_0}(P^-_0)\|\le \ct\tau^{.055},
 \qquad
 \Gamma_{w_0}(P^-_0)\preceq [\Gamma_w(P^-)]_0 .
\end{equation}
The estimates apply to the whole round, including any number of
failed proposals which only shrink the active set.
\end{theorem}

\paragraph{Successive observations.}
For each \(F_k\) make a copy of the arrival diagonal. Take as
candidates the sites of \(J^-\) still eligible after the preceding
trials. Previously removed
candidates are passive with their old values. The reference
diagonals of the candidates are still exact by \eqref{algebra:cavity}.
For distinct candidates, \eqref{ridge:scale} gives
\[
              |s_i s_j (G_\star)_{ij}|\le \ct |W^-_{ij}|.
\]
The diagonal of \(\mathsf R^0\) is bounded by \eqref{ridge:g}.
Since \(T^2= o(T^{3/2})\), \eqref{join:input} supplies all of
\eqref{ridge:entry}. Also \(|s_i|\le \ct/T\) on candidates and
\(h_i\le \ct/T\) on the cores. Thus \eqref{join:oldtail} implies
\eqref{ridge:tail}. Passing to a smaller candidate set only
restricts the estimates.

Every actual observation uses the latest residual graph, including
all observations on failed trials.  The rules of
Section~\ref{sec:ridge} keep every previously affected active site
out of the next candidate set.  A later core site can have fewer
options or be fully known, which is allowed for the core.
A reversal at an exceptional time causes failure and all its actual
recipients are treated under the information rule, including distant
ones.  If this reaches another pending core its old diagonal stays
unchanged.  It is still eligible at its place in the original list.
Newly frozen sites are never themselves processed as a new core
during this round.

A trial reaching its numerical target proposes a group \(O_k\)
made up of the core and the candidates installed on its copy.
Test the union of the old permanent set, all earlier approved
groups and \(O_k\). Only known signs on this union enter the
test. If approved, retain the prescribed new values for common
installation. On a veto keep the proposal pending, and on numerical
failure keep also the outstanding nominations. Every decision is
made from known information. Full observations remain in force
by Lemma~\ref{marks:graph}. The size bound follows from
Theorem~\ref{ridge:theorem} and the separation from
\(D_0-2R_1\ge D_0/2\). Testing the accumulated union avoids any
requirement that admissibility be preserved under unions.

Call the least site of each component its anchor. For \(k\)
prescribed distinct anchors, the probability that all occur on the
list and all their trials fail numerically is at most
\begin{equation}\label{join:joint}
                       T^{2d^{24}k}.
\end{equation}
Condition on the history at arrival, then apply the single-trial
estimate in the actual order by successive conditioning. Geometric
vetoes are counted separately. An exceptional last mark uses its
own scale as in Lemma~\ref{marks:late}. Apart from the additional
recipients of such a mark, all newly frozen sites including the
queue are within \(R_1\) of their core, hence within
\(D_0 T^{-.001}+R_1\le T^{-22d^2}\) of its anchor.

\subsection{Separating the changes on the approved sets}

The numerical effect of a single installation is estimated only
after the accumulated union has been approved. We show how an
inverse estimate for that union gives one for each of its groups.
If no group was approved, all comparisons reduce to compression.
Otherwise, with \(k\) now indexing just the approved groups, put
\(\mathcal O=\bigcup_k O_k\) and let \(J_{\mathcal O}\) be the
coordinate inclusion. For the prescribed diagonal change \(D\)
on \(\mathcal O\) write
\[
 \widehat G=(G_\star^{-1}+J_{\mathcal O}D J_{\mathcal O}^*)^{-1}.
\]
Let
\[
 E_{\mathcal O}=J_{\mathcal O}^*G_\star J_{\mathcal O},\quad
 E_{\mathrm{diag}}=\bigoplus_k (G_\star)_{O_k O_k},\qquad
 F_{\mathrm{off}}=E_{\mathcal O}-E_{\mathrm{diag}}.
\]
Each row of \(F_{\mathrm{off}}\) is supported at distances
at least \(D_0/2>R_0\) from its index. By symmetry and
\eqref{join:oldtail},
\[
  \|F_{\mathrm{off}}\|\le
  \max_{i\in\mathcal O}\sum_{j\in\mathcal O}|(F_{\mathrm{off}})_{ij}|
        \le e^{-4/T}.
\]
The coefficient of the change of the inverse is given by
\begin{equation}\label{join:sandwich}
\begin{aligned}
 \mathsf A&=-(I+D E_{\mathcal O})^{-1}D
    =J_{\mathcal O}^*G_\star^{-1}(\widehat G-G_\star)
                       G_\star^{-1}J_{\mathcal O},\\
 \widehat G-G_\star&=G_\star J_{\mathcal O}\mathsf A J_{\mathcal O}^*G_\star .
\end{aligned}
\end{equation}
Indeed \(I+D E_{\mathcal O}\) is invertible by the identity for
\(I+AB\) and \(I+BA\), since \(\widehat G^{-1}G_\star\) is.
Multiplication by \(\widehat G^{-1}\) proves the second line and
multiplication by \(G_\star^{-1}\) on both sides gives the first.
No inverse of \(D\) occurs. The old sites in \(\mathcal O\) are
cores or candidates, so \(|y_i|^2\le \ct h_i/T\le \ct|y_i|/T\).
Consequently
\begin{align*}
 \|G_\star^{-1}J_{\mathcal O}\|&\le \ct(\sqrt d+1/T),\\
 \|\mathsf A\|&\le \|G_\star^{-1}J_{\mathcal O}\|^2
            (\|\widehat G\|+\|G_\star\|)\le T^{-2M},
\end{align*}
where symmetry gives the same norm on the other side. This is
uniform even for arbitrarily large entries of \(D\).

The identity
\[
  I+D E_{\mathrm{diag}}=(I+D E_{\mathcal O})(I+\mathsf A F_{\mathrm{off}})
\]
and \(\|\mathsf A F_{\mathrm{off}}\|\le T^{-2M}e^{-4/T}=o(1)\)
give the direct sum of the separate coefficients,
\begin{equation}\label{join:diagonal}
 \begin{aligned}
 \mathsf A_0&=-(I+D E_{\mathrm{diag}})^{-1}D
             =(I+\mathsf A F_{\mathrm{off}})^{-1}\mathsf A,\\
 \|\mathsf A_0\|&\le2T^{-2M},\qquad
 \|\mathsf A-\mathsf A_0\|\le 2T^{-4M} e^{-4/T}\le e^{-3/T}.
 \end{aligned}
\end{equation}
In particular every diagonal block of \(I+D E_{\mathrm{diag}}\)
is invertible. Reversing the \(I+AB\) argument for that block
shows that the inverse for a single installation on the arrival
diagonal exists. Its norm is bounded by
\(\|G_\star\|+\|G_\star\|^2\|\mathsf A_0\|\le T^{-5M}\).
The argument following \eqref{ridge:oldcolumn} now gives
\eqref{ridge:finalnorm} on the corresponding copy. Thus we may
apply \eqref{ridge:output} to that copy.

For \(Q_k=Q_{R_2}(F_k)\), let \(Y=G_\star J_{\mathcal O}\) and
let \(Y_0\) retain the columns in \(O_k\) only on rows in \(Q_k\),
for every \(k\). All omitted entries have distance greater than
\(R_2-R_1>R_0\), so \eqref{join:oldtail} bounds both the absolute
row sums and the absolute column sums of \(Y-Y_0\) by \(e^{-4/T}\).
This uses a single tail for each row or column regardless of the
number of groups. In particular \(\|Y-Y_0\|\le e^{-4/T}\).
By \eqref{join:sandwich} and
\eqref{join:diagonal},
\begin{equation}\label{join:sum}
 \begin{aligned}
  \|\widehat G-G_\star-Y_0\mathsf A_0Y_0^{\trp}\|
  &\le\|Y\|^2\|\mathsf A-\mathsf A_0\|\\
  &\quad+(\|Y\|+\|Y_0\|)\|\mathsf A_0\|\|Y-Y_0\|
     \le e^{-2/T}.
 \end{aligned}
\end{equation}
The main term is the direct sum of the single installation
differences restricted on both sides to \(Q_k\). Only the old
spatial tail has been used. This justifies the first row of
\eqref{join:lengths} even if the installed inverse has a much
longer tail.

Use the old cavity coordinates at the surviving endpoints. Thus
\[
 \widehat B=b\sqrt A\,\widehat G_{J^+J^+}\sqrt A,\quad
 \widehat W=\off\widehat B,\quad
 \Delta W=\widehat W-W^-_0,\quad
 \mathfrak e_i=p_i-\widehat B_{ii}.
\]
By \eqref{algebra:compact}, \(\sqrt{b|A_i|}\le \ct/T\). Applying
the two endpoint factors to the remainder of \eqref{join:sum}
leaves norm at most \(e^{-3/(2T)}\). Removing its diagonal costs
at most a factor two in norm. The survivors of each individual
replacement contain \(J^+\), so \eqref{ridge:output} on the
respective direct summands gives
\begin{equation}\label{join:rows}
 \begin{gathered}
 \|\Delta W\|_{\max}+\|\mathfrak e\|_\infty\le \ct T^{.175},\qquad
 m_i:=T\sum_j|\Delta W_{ij}|^2\le \ct T^{.155},\\
 m_i\le m_i^{\mathrm{near}}+e^{-1/T},\qquad
 \supp(m^{\mathrm{near}})\subseteq\bigcup_k Q_k,\qquad
                 \sum_{i\in Q_k}m_i^{\mathrm{near}}\le \ct T^{-1.19}.
 \end{gathered}
\end{equation}
For \(i\in Q_k\) take \(m_i^{\mathrm{near}}\) equal to twice \(T\)
times the squared row norm in its direct summand, with the endpoint
factors included and the diagonal removed. Set it to zero elsewhere,
including on deleted rows. The bound on its sum follows from
\(1+e_h+f=1.19\), while the diagonal error uses the old coherence.
In particular one has a single budget on \(Q_k\) regardless of
the number of sites in the core.

The scaled fourth power of the change satisfies
\[
 T^{1/2}\sum_j|\Delta W_{ij}|^4
    \le T^{-1/2}\|\Delta W\|_{\max}^2 m_i\le \ct T^{.005},
\]
since \(2(.175)+.155-.5=.005\). Coherence gives
\(P^-v\le v\) with \(v_i=\sqrt{M_i}\asymp1\) by
\eqref{algebra:masses}, using the full degrees before restriction. In particular
\(\sqrt T\|(W^-_0)_{i,:}\|_2\le \ct\) and, by \eqref{join:rows},
the same holds for \(\widehat W\). Form \(\widehat P\) and
\(\widehat{\mathcal P}\) using \(\widehat W\) in
\eqref{algebra:kernels}. Each row of the two absolute differences
has sum at most
\[
 \ct T\sum_j|\Delta W_{ij}|(|(W^-_0)_{ij}|+|\widehat W_{ij}|)
               \le \ct\sqrt{m_i},
\]
so that
\begin{equation}\label{join:squares}
 \sup_i\sum_j
 \left(|(\widehat P-P^-_0)_{ij}|
      +|(\widehat{\mathcal P}-\mathcal P^-_0)_{ij}|\right)
       \le \ct T^{.0775}.
\end{equation}
In particular both operator norms have this bound by symmetry.

\subsection{The common correction on surviving sites}

\begin{proof}[Completion of the proof of Theorem~\ref{join:theorem}]
Define the two kernels
\[
 (\Pi_0)_{ij}=t_j(W^-_0)_{ij}^2,\qquad
       \widehat\Pi_{ij}=t_j\widehat W_{ij}^2 .
\]
For a large enough constant in \(L_g\), we have
\begin{equation}\label{join:inverse}
 \|(I-\Pi_0)^{-1}\|_{\infty\to\infty}\le L_g,\qquad
 \|(I-\widehat\Pi)^{-1}\|_{\infty\to\infty}\le 2L_g,\qquad
       L_g=\ct_g d^3\log(2/T)\le T^{-1/64}.
\end{equation}
The similarity by \(\sqrt t\) turns \(\Pi_0\) into
\(\mathcal P^-_0\), with bounded distortion on the maximum norm.
We give the unweighted version of Lemma~\ref{update:inverse}
for the tail \eqref{join:oldtail}. Let \(Q=(I+\mathcal P^-_0)/2\)
and restrict \(v\) to \(v_0\) on \(J^+\). By \eqref{algebra:masses}
we have \(|Q|v_0\le v_0\) and \(\|\mathcal P^-_0\|\le1\).
The phase gap in \eqref{join:input} gives
\[
 \|Q u\|^2\le
 \tfrac14\left(\|u\|^2+2(1-g)\|u\|^2+\|u\|^2\right)
                 =(1-g/2)\|u\|^2 .
\]
Cut \(Q\) at distance \(R_0\).  The lost absolute row and column
sums are at most \(e^{-2/T}\) by \eqref{join:oldtail}, the endpoint
bounds and \eqref{join:input}.  The truncated \(Q_{\mathrm{loc}}\) has
norm at most \(1-c_g\) for \(c_g>0\) and all its powers still
satisfy the weighted row bound.  The absolute row sum of the
\(j\)-th power is also at most
\[
              (1+2j R_0)^{d/2}(1-c_g)^j .
\]
This uses the support of each row and its Euclidean norm.  For
\(j\ge \ct_g d^3\log(2/T)\) the bound is at most \(e^{-c_g j/2}\)
after increasing \(\ct_g\), since
\(\log(1+2jR_0)\le \ct d^2\log(2/T)+\log(1+j)\).
Write \(A_{\mathrm{loc}}=(I-Q_{\mathrm{loc}})^{-1}\). Summing the
weighted bound up to this cutoff and the exponential bound beyond
it gives \(\|A_{\mathrm{loc}}\|_{\infty\to\infty}\le
\ct_g d^3\log(2/T)\). Restoring the tail in
\[
 (I-\mathcal P^-_0)^{-1}
  =\tfrac12\big[I-A_{\mathrm{loc}}(Q-Q_{\mathrm{loc}})\big]^{-1}
          A_{\mathrm{loc}}
\]
costs a relative \(O(L_g e^{-2/T})\) in this norm.
After the similarity and an enlargement of \(\ct_g\) we obtain the
first estimate of \eqref{join:inverse}. Since
\(\|\widehat\Pi-\Pi_0\|_{\infty\to\infty}\le \ct T^{.0775}\)
by \eqref{join:squares} and \(.0775-1/64>0\), the second follows
by a Neumann series.

We change \(p\) to \(p'=p+A x\), keeping every \(\mu_i\) fixed.
In the notation of Lemma~\ref{algebra:reset}, let
\(\widehat{\mathcal R}=\diag p-\widehat B\) and \(F_x=D_x U^{-1}\).
The defect matrix \(\widehat{\mathcal R}\) is bounded in maximum norm by \eqref{join:input}
and \eqref{join:rows}. Thus Lemma~\ref{algebra:analytic} applies.
In particular \eqref{algebra:rreset} reads
\begin{equation}\label{join:defect}
 \mathcal R'(x)=x U^{-1}
   +F_x\big[\widehat{\mathcal R}
     -\widehat{\mathcal R} X_x(I+\widehat{\mathcal R} X_x)^{-1}
        \widehat{\mathcal R}\big]F_x .
\end{equation}
The full inverse exists on a fixed ball and
\(\kappa'_i-\kappa_i=-(R_i/b)x_i/(1+(A_i/p_i)x_i)\).
The derivative of the diagonal in \eqref{join:defect} at zero
is
\[
 I-\widehat\Pi+\diag(2\mu_i\mathfrak e_i-t_i\mathfrak e_i^2)
\]
by \eqref{algebra:jacobian}. The uniform second derivative bound of
Lemma~\ref{algebra:analytic} therefore gives
\begin{equation}\label{join:fixed}
 \begin{aligned}
 \diag\mathcal R'(x)&=\mathfrak e+(I-\widehat\Pi)x+\mathcal E(x),
                       \qquad \mathcal E(0)=0,\\
 \|\mathcal E'(x)\|_{\infty\to\infty}
          &\le \ct(\|\mathfrak e\|_\infty+\|x\|_\infty).
 \end{aligned}
\end{equation}
For \(\ct_0\) large and then \(d\) large, the map
\(-(I-\widehat\Pi)^{-1}(\mathfrak e+\mathcal E(x))\)
sends zero within half the radius of the ball
\(\|x\|_\infty\le \ct_0 L_g T^{.175}\), by \eqref{join:rows}
and \eqref{join:inverse}. Its Lipschitz constant there is at most
\[
 \ct L_g(T^{.175}+ \ct_0 L_g T^{.175})\le \ct' T^{.175-2/64}=o(1).
\]
The fixed point is the unique solution in this ball, measurable
by iteration from zero. By \eqref{join:fixed} it restores exact
coherence. The change of cavity and each logarithm of a factor of
\(F_x\) on the branch at one are \(O(L_g T^{.175})\).

For the off-diagonal part use \eqref{algebra:pert} with
\(\widehat{\mathcal R}\) and the row Cauchy--Schwarz estimate
leading to \eqref{join:squares}. They yield
\begin{equation}\label{join:reset}
 \begin{aligned}
 \|W^+-\widehat W\|_{\max}
   +\sqrt T\sup_i\|(W^+-\widehat W)_{i,:}\|_2&\le \ct L_g T^{.175},\\
 \|P^+-\widehat P\|+\|\mathcal P^+-\widehat{\mathcal P}\|
                         &\le \ct L_g T^{.175}.
 \end{aligned}
\end{equation}
For the fourth powers, if \(U_1=W^+-\widehat W\), then
\[
 \left(\sqrt T\sum_j|(U_1)_{ij}|^4\right)^{1/4}
 \le T^{-1/8}\|U_1\|_{\max}^{1/2}
            \big(\sqrt T\|(U_1)_{i,:}\|_2\big)^{1/2}
 \le \ct T^{.175-1/8-1/64}.
\]
The last exponent is \(.034375>.00125\). The triangle inequality
with the estimate for \(\Delta W\) proves the third line of
\eqref{join:main}. The last line follows from \eqref{join:squares}
and \eqref{join:reset}. The admitted set is unchanged. By
\eqref{algebra:pert} the new physical inverse has norm at most
\(2T^{-M}\) even before reapplying the admission estimates.
In the setting of Theorem~\ref{admit:physical}, the compact
cavity bounds with unchanged \(t_i\) preserve \eqref{admit:y}.
Thus the spatial tail in \eqref{join:oldtail} also holds after
correction with \(R_0\) replaced by
\(R_n'=\lceil T^{-10d^2}\rceil\), including at the first
protection by \eqref{admit:tails}.

For \(s=d_\infty(i,j)\le T^{-3(M+2)}\),
\(\varpi_{ij}\le \ct T^{-1/1000}\). Thus \eqref{join:rows} and
\eqref{join:reset} give the second line of \eqref{join:main}
since \(.175-1/64-.001>.15\). For greater distances conjugate
\(K\) by \(\exp(T^{M+2}d_\infty(i,\cdot))\) or its reciprocal.
The change is at most \(\ct\sqrt d\,T^{M+2}\) in norm by the
absolute row and column sums. This leaves the diagonal unchanged
and \(2T^{-M}\cdot \ct\sqrt d\,T^{M+2}=o(1)\). Hence both actual
inverses have pointwise bound
\(4T^{-M}\exp(-T^{M+2}s)\).
For \(s>T^{-3(M+2)}\), we have
\(s_0\log(1+s)\le T^{M+2}s/2\), since the ratio of
\(\log(1+s)\) to \(s\) is decreasing. Including the two endpoint
factors on each inverse, the weighted difference is at most
\[
  \ct T^{-M-2} e^{-T^{M+2}s/2}
    \le \ct T^{-M-2} e^{-T^{-2(M+2)}/2}\le e^{-1/T}.
\]
This proves \eqref{join:main}. We may therefore keep bounded cumulative
multipliers with bounded inverses unchanged during protection and
charge the weighted pair change directly. Appending the factors
\(F_x\) instead would cost at most \(\ct L_g T^{.175}\) times the
old weighted maximum, which is of the same admissible order when
that maximum is bounded.

Finally, \eqref{join:main} implies \eqref{windows:boundary}. At
the weights in \eqref{join:range} the computation proving
\eqref{windows:protection} bounds the norm in \eqref{join:gamma} by
\[
       \ct_q\tau^{-1/50}T^{.0775}
        \le \ct'_q\tau^{.98\cdot.0775-.02}
        = \ct'_q\tau^{.05595}.
\]
Both exact kernels are contractions by \eqref{algebra:masses}.
The second assertion of \eqref{join:gamma} follows from
\eqref{windows:compress}, including weights equal to one.
\end{proof}

\subsection{Accounting for the pending sites}

A site may remain pending while its information clock advances.
Moreover a single test can prevent more than one installation.
We work on the original probability space at a fixed energy, using
only joint bounds at a common test index.

\paragraph{Scale hierarchy guide.}
For this counting argument it suffices to take fixed
\(1/2<q<1\) and \(A_1>A\), provided the first arrival estimates
below hold. Use \eqref{pending:times} with \(m\ge2s_1\) and
\eqref{pending:scales}, in particular
\(\mathscr H_t\ll\mathscr W_t\ll\mathscr S_t\) at a given test
index \(t\). Let \(s=\max\{s_h:s_h\le\lfloor m/2\rfloor\}\) be
the last protection. The ordinary layers continue up to arrival
at \(T_m\). For counting new pending sites, attribute the layer
ending at \(T_i\) to index \(i\). At each performed protection
\(j\) write \(D_{0,j}\) for the distance \(D_0\) of
\eqref{join:lengths} at that time. The possible test index for
an event discovered at \(i\) can be greater or less than \(i\).

We call the assignment of a pending site to an exceptional event a
\emph{birth}. Thus an existing pending site may be assigned a
new origin. Use the list on arrival at each protection. An approved
trial removes its whole core. For a failed trial, including a veto,
assign births at that protection to the entire remaining core and
every newly pending site. Any skipped small component must be
covered in full by births. Large components may stay pending.
After the first arrival at \(s_1\) the only additions allowed
without a birth are by inheritance, in the following sense.

\begin{assumption}\label{pending:input}
For \(0\le t\le m\) let \(Y_t\) be the set of centers of all events
charged to index \(t\), including repeated discoveries, with unreached
events counted as empty. We require \eqref{pending:joint} with
\(p=d^{22}\). Each birth at \(i\) from the first protection onward
lies in \(Q_{\mathscr H_t}(z)\) for some \(z\in Y_t\) with
\begin{equation}\label{pending:comparison}
                           u_t\ge u_i/4.
\end{equation}
At the first arrival we require \eqref{pending:firstmean} and
\eqref{pending:light}. The centers used in \eqref{pending:light}
need not satisfy \eqref{pending:comparison}.

Between successive protections \(r<j\), trace each site of
\(\mathcal B_j^-\) back to \(\mathcal B_r^+\), stopping at the
first new birth encountered in reverse order. The displacement to
the birth site or to the old ancestor is at most \(\mathscr W_j/10\).
Each old ancestor has at most \(T_j^{-.0006}\) distinct descendants
whose paths have not stopped at a new birth. Require the same
displacement bound with \(i\) in place of \(j\) for intervening
arrivals \(i>r\) and throughout the final interval.
\end{assumption}

These requirements apply to the process including all local stops.
In particular, \eqref{pending:joint} must hold for the union over
all adaptive discoveries at the given index and center. We never
condition on passage of all tests.

The inheritance bounds hold for the information rule of
Section~\ref{sec:marks}, whether pending slots are interspersed
with active slots or taken at the end. A site frozen during a layer keeps its
slot if unanswered and never repeats an answered slot. At a hit
\((z,i)\) of a pending site all still unresolved neighbors in
\(F_i(z)\) are forced empty, since every remaining time is at
least \(i\). Thus the newly frozen children have no further children.
Lemma~\ref{pending:offspring} gives the bounds through arrival \(j\)
\[
  1+2d^{400}+T_j^{-\beta}\le T_j^{-.00024}\le T_j^{-.0006},
  \qquad T_0^{-3}+40+T_j^{-\beta/d}<\mathscr W_j/10 .
\]
A later birth interrupts the path. A mark learned in advance at a
full observation has its actual deletions made at discovery, even
when numerical changes are canceled. In fact, if \(l>i\) is
revealed at \(T_i\), earlier marks can survive in
\(F_l(z)\setminus F_i(z)\), as explained in
Section~\ref{sec:marks}. The trial must read or freeze all affected
active sites. At initialization one can defer the physical removal
until the end of the calculation while updating the law at once.
Further appearances of this mark in the pending list do not start
a new family.

Here are the accounting details for applying the event bounds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item An event at \(t\ge i\) in the layer from \(T_i\) to
\(T_{i+1}\) meets \eqref{pending:comparison}, since
\(u_{i+1}=u_i+\log(1/q)\le2u_i\). For a group of layers
\(S^2<T_i\le S\le T_0\), rounding \(S\) up to a grid height \(T_t\)
gives
\[
 u_t\ge \log(1/S)-\log(1/q)
     \ge u_i/2-\log(1/q)\ge u_{i+1}/4 .
\]
This convention requires the probability and support bounds for
the whole group. For disjoint groups with those bounds, one can
instead use each group's last arrival \(j\). The admissible radii
increase and \(T_t^{pk}\le T_j^{pk/4}\). For \(t\le s_1\),
\(u_t/u_{s_1}\ge A/(2A_1)\), so changing an early index to \(s_1\)
costs at most \(2A_1/A\) in the exponent. We may retain the original
indices in \eqref{pending:light}.
\item A veto at index \(j\) witnessed at a test index \(t\ge j\)
within \(T_t^{-15d^2}\) of a proposed site covers the full trial,
since \(T_t^{-15d^2}+N_{j}^{\mathrm{cap}} D_{0,j}+2T_j^{-11d^2}<\mathscr H_t\).
In particular a witness in Proposition~\ref{admit:rule}
has \(t=j\) and distance at most \(2R_j'\le T_j^{-15d^2}\).
The event in Theorem~\ref{admit:events} is common to all permitted
proposals. Numerical failures of trials use \eqref{join:joint}
with their anchors. Even the weaker conditional failure bound
\(T_j^{d^{23}}\) at each trial would give \(T_j^{d^{23}k}\) for
\(k\) prescribed distinct anchors. Assign zero to missing or
skipped slots and condition successively at the last remaining
slot in the order fixed on arrival. There is no factor for the
order of the anchors or the shapes of components. For events with multiple
possible causes the estimate after \eqref{pending:joint} applies
to all types together at each \(t\).
\item If \((z,l)\) is first read at \(i\) with \(T_l<T_i^{d^{40}}\),
stop the trial on that answer and freeze the affected remaining
candidates, with the actual graph restrictions. At \(t=t(l)\)
of Lemma~\ref{marks:late} the additional recipients and the whole
trial lie within
\begin{equation}\label{pending:distant}
 T_0^{-3}+40+T_t^{-2/d^{61}}+2T_i^{-11d^2}+N_{i}^{\mathrm{cap}}D_{0,i}
                                      <\mathscr H_t
\end{equation}
of \(z\). This bound would even cover skipping each remaining
small core whose trial neighborhood meets \(F_l(z)\), provided the
test is made just once on the original list without propagating
through skipped cores. At initialization only the first three
terms are needed. The original mark probability bound
\(T_t^{d^{38}k}\) of Lemma~\ref{marks:late} covers all discoveries,
without imposing the later negative pair tests on the original law.
\end{enumerate}

\subsection{Reduction to one test index}

\begin{theorem}\label{pending:root}
Use Assumption~\ref{pending:input} and the preceding rules for the list of components.
During protection all pending sites newly created by a trial are
charged as births.  Between protections the only uncharged additions
are the inherited sites of the assumption.  For all sufficiently
large \(d\) and each fixed site \(x\) one has
\begin{align}
 \PP(x\in\mathcal B_j^+)&\le T_j^{d^{17}}
               &&\text{at every performed protection }j,
                \label{pending:after}\\
 \PP(x\in\mathcal B_j^-)&\le T_j^{d^{12}}
               &&(s_1<j\le m).                    \label{pending:before}
\end{align}
In particular,
\begin{equation}\label{pending:terminal}
 \frac{\E|\mathcal B_m^-|}{T_m V_{\vol}}
          \le T_m^{d^{12}-1}\longrightarrow0
              \qquad (m\longrightarrow\infty)
\end{equation}
for each such \(d\), uniformly in the permitted periodic volumes.
\end{theorem}

\begin{proof}
Write \(j=s_h\) for a performed protection index.  When \(h>1\)
write \(r=s_{h-1}\).  Rounding the logarithmic clocks gives
\begin{equation}\label{pending:ratio}
       g_{\mathrm{pr}} u_r\le u_j<g_{\mathrm{pr}} u_r+\log(1/q)\le 2g_{\mathrm{pr}} u_r,\qquad
       3\mathscr W_r\le\mathscr W_j .
\end{equation}
Let \(b_j^{\mathrm{tree}}=\lfloor T_j^{-\chi_{\mathrm{cap}}/8}\rfloor\). For fixed
\((j,x,t)\) we define finite trees all of whose leaves require
events from \(Y_t\). A tree is present if all its leaf events occur.
There are two possibilities.
\begin{enumerate}[leftmargin=*]
\item At \(j=s_1\), or when \(u_t\ge u_r/4\), the tree consists
of a single leaf \(z\in Q_{3\mathscr W_j+\mathscr H_t}(x)\).
Its event is \(z\in Y_t\).
\item When \(h>1\) and \(u_t<u_r/4\), the tree has \(b_j^{\mathrm{tree}}\)
ordered children, with centers \(y\in Q_{\mathscr W_j}(x)\)
at mutual distances greater than \(2\mathscr S_r\).
At each child use a tree for \((r,y,t)\).
\end{enumerate}

All leaves lie in \(Q_{3\mathscr W_j+\mathscr H_t}(x)\).
This follows inductively from \eqref{pending:ratio}.
Moreover, distinct leaves are at distances greater than
\(\mathscr S_t\).  Indeed a branching step has \(t<r\) and
the leaves under a child are within
\(3\mathscr W_r+\mathscr H_t<\mathscr S_r/3\) of its center.
This separates leaves of different children.  Leaves below
the same child are separated by induction.

\paragraph{Existence of a tree.}
We claim that \(x\in\mathcal B_j^+\) implies existence of a
present tree for \((j,x,t)\) for some \(0\le t\le m\).
A birth covering \(x\) at this protection gives a single leaf
by \eqref{pending:comparison}.  Otherwise \(x\) belongs to a
component on arrival of size greater than \(N_{j}^{\mathrm{cap}}\), since an
unsuccessful small core is charged anew.
Take the first \(N_{j}^{\mathrm{cap}}+1\) distinct sites in a breadth-first
exploration of this component from \(x\).  All are within
\(N_{j}^{\mathrm{cap}} D_{0,j}\le\mathscr W_j/10\).  At \(j=s_1\) they are within
\(\theta_1^{-30}\), so \eqref{pending:light} proves the claim
at the first protection.

For \(h>1\), trace the selected sites back to \(\mathcal B_r^+\).
If a path stops at any birth since that snapshot, say at
index \(i\) in \(r<i\le j\), then \(u_t\ge u_i/4\ge u_r/4\)
for its test index.  Its event center is within
\(\mathscr W_j+\mathscr H_t\) of \(x\).  This is a single leaf.
Otherwise there are at least
\[
             (N_{j}^{\mathrm{cap}}+1)T_j^{0.0006}\ge T_j^{-0.0004}
\]
different ancestors in \(\mathcal B_r^+\cap Q_{\mathscr W_j}(x)\).
One ball of radius \(2\mathscr S_r\) contains at most
\[
     (5\mathscr S_r)^d\le T_r^{-101d^3}
                  \le T_j^{-101d^3/g_{\mathrm{pr}}}\le T_j^{-0.0001}
\]
sites for sufficiently large \(d\).  These volume upper bounds
also hold when the ball wraps around the torus.  Greedy selection
therefore leaves at least \(T_j^{-0.0003}\) ancestors separated
by more than \(2\mathscr S_r\).

For each selected ancestor choose a present tree by induction.
If one of their test indices satisfies \(u_t\ge u_r/4\), take
any one leaf of that tree. Its center is within
\(\mathscr W_j+3\mathscr W_r+\mathscr H_t\) of \(x\), which
suffices in the first case of the definition. This includes the
possibility that a test discovered well before \(r\) has a much
later support scale. In all other cases the indices come from a
list of length at most
\[
        r+1\le j+1\le 1+u_j/\log(1/q)
                                \le T_j^{-0.00005}.
\]
Therefore the largest class with a common index contains at least
\(T_j^{-.0003+.00005}\ge b_j^{\mathrm{tree}}\) members. Retain \(b_j^{\mathrm{tree}}\) in a fixed
order, together with their trees. This proves the claim.

\paragraph{Counting at fixed test index.}
Give each leaf weight \(T_t^p\) and each tree the product of
its leaf weights.  By the separation just proved and
\eqref{pending:joint}, the probability that a fixed tree is
present is at most its weight.  This applies to the entire tree
at once, including all its branches.  Let \(Z_j(t)\) be the
supremum over \(x\) of the sum of weights of all trees for
\((j,x,t)\).  The upper bound on the number of choices for a
leaf center is
\[
          \big(1+6\mathscr W_j+2\mathscr H_t\big)^d
                         \le T_{\max(j,t)}^{-64d^3}.
\]
For the branching case, dropping the child separation constraint
only in the enumeration of weights gives
\begin{equation}\label{pending:enumerate}
 Z_j(t)\le
 \begin{cases}
  T_{\max(j,t)}^{-64d^3}T_t^p,
        & h=1\ \text{or}\ u_t\ge u_r/4,\\[2mm]
  \big(T_j^{-64d^3} Z_r(t)\big)^{b_j^{\mathrm{tree}}},
        & h>1,\ u_t<u_r/4 .
 \end{cases}
\end{equation}
We use \eqref{pending:enumerate} to prove inductively that
\begin{equation}\label{pending:weights}
 Z_j(t)\le
 \begin{cases}
   T_j^{2d^{17}}, &t\le j,\\
   T_t^{p/2}, &t>j .
 \end{cases}
\end{equation}
For \(t>j\) there is a single leaf and \(p-64d^3\ge p/2\).
For \(t\le j\) the single-leaf case uses
\(u_t/u_j\ge A/(2A_1)\) at \(j=s_1\) and
\(u_t/u_j\ge1/(8g_{\mathrm{pr}})\) at later protections, by
\eqref{pending:ratio}. The loss from counting centers is permitted
because
\[
      p\min\{A/(2A_1),1/(8g_{\mathrm{pr}})\}-64d^3>2d^{17}.
\]
In the branching case \(t<r\), so by induction and
\eqref{pending:ratio},
\[
 Z_j(t)\le (T_j^{-64d^3}T_r^{2d^{17}})^{b_j^{\mathrm{tree}}}
    \le T_j^{b_j^{\mathrm{tree}}(d^{17}/g_{\mathrm{pr}}-64d^3)}
    \le T_j^{2d^{17}},
\]
since \(g_{\mathrm{pr}}=d^4\) and
\(b_j^{\mathrm{tree}}\ge \tfrac12 d^{A\chi_{\mathrm{cap}}/8}\).
This proves \eqref{pending:weights}.  Summing over the possible
test indices yields
\[
 \PP(x\in\mathcal B_j^+)
 \le (j+1)T_j^{2d^{17}}+
                 \sum_{t>j} T_t^{p/2}
 \le T_j^{d^{17}} .
\]
Indeed \(j+1\le T_j^{-.00005}\) and the geometric tail
is at most \(T_j^{p/2}q^{p/2}/(1-q^{p/2})\) for every \(m\).
This proves \eqref{pending:after}.

\paragraph{Between protections and after the cutoff.}
For \(s_1<j\le m\) take \(r\) to be the most recent performed
protection strictly before \(j\).  Then
\begin{equation}\label{pending:five}
                        u_r\ge u_j/(5g_{\mathrm{pr}}).
\end{equation}
Up to the cutoff this follows from \eqref{pending:ratio}.
For the last interval, the next planned protection after \(s\)
lies beyond \(\lfloor m/2\rfloor\). Since \(u_0\ge\log(1/q)\),
\[
 u_m/2\le u_{\lfloor m/2\rfloor}<2g_{\mathrm{pr}} u_s .
\]
Thus \eqref{pending:five} holds also on the last interval.

An arrival site \(x\in\mathcal B_j^-\) has either an ancestor in
\(\mathcal B_r^+\cap Q_{\mathscr W_j}(x)\) or a birth since \(r\)
with a center in \(Q_{\mathscr W_j+\mathscr H_t}(x)\) and
\(u_t\ge u_r/4\).  By a union bound using
\eqref{pending:after}, the single-center case of
\eqref{pending:joint}, and \eqref{pending:five},
\begin{align*}
 \PP(x\in\mathcal B_j^-)
 &\le T_j^{-64d^3}\big(T_r^{d^{17}}+(j+1)T_r^{p/4}\big)
                        +\sum_{t>j}T_t^{p-64d^3}\\
 &\le T_j^{-64d^3}\big(T_j^{d^{17}/(5g_{\mathrm{pr}})}
                   +(j+1)T_j^{p/(20g_{\mathrm{pr}})}\big)+\ct_q T_j^{p/2}\\
 &\le T_j^{d^{12}} .
\end{align*}
In the first line only indices \(t\le j\) with \(u_t\ge u_r/4\)
contribute to the term involving \(T_r^{p/4}\), since their
individual event probabilities are bounded by
\(T_t^p\le T_r^{p/4}\). In the last line we used \(p=d^{22}\)
and
\[
  \min\{d^{17}/(5g_{\mathrm{pr}}),\,p/(20g_{\mathrm{pr}})-.00005\}
         -64d^3=d^{13}/5-64d^3>2d^{12}.
\] This proves \eqref{pending:before}.
Summing over all \(x\) at \(j=m\) gives \eqref{pending:terminal},
uniformly in all volumes satisfying the hypotheses.
\end{proof}

\subsection{Losses of active sites}

The small size of the final remainder leaves open the number of
earlier trials. We count these together with all exits from \(J\).
Maintain the partition \(J\sqcup U\sqcup B_{\fr}\) of
Section~\ref{sec:marks}, with no returns to \(J\) and no removals
from \(U\). Write \(U_{\mathrm{in}}\) for the permanent set after
initialization and \(J_m\) for the terminal active set. Use the
following rules.
\begin{itemize}[leftmargin=*]
\item Between initialization and the first protection all pending sites
stay pending.  Outside initialization and protection each exit from
\(J\) is either a freeze or a permanent installation triggered
by an ordinary hit.  Each exit attributed to an ordinary or
information-only hit at \(a\) in sweep \(i\) lies in \(F_i(a)\).
All other freezes from the first protection onward are covered by
births.
\item Each attempted small core at \(j\) uses at most
\(\ct_{\mathrm{tr}}T_j^{-1.185}\) local positions, counting old core sites
and all actual queries and installations outside the core.  This applies also
to an aborted attempt.  Extra positions frozen without a query
by a stop, a remaining queue or a distant mark may instead use
the birth coverage.  In particular a core of size at most \(N_{j}^{\mathrm{cap}}\)
and at most \(\lfloor T_j^{-1.185}\rfloor\) outside queries
satisfy the bound with \(\ct_{\mathrm{tr}}=2\) for these positions.
\end{itemize}

\begin{proposition}\label{pending:survival}
Under the hypotheses of Theorem~\ref{pending:root} and the
preceding size and exit rules, let \(N_j^{\mathrm{tr}}\) be the number
of attempted cores at protection \(j\).  The weighted number of
attempts satisfies
\begin{equation}\label{pending:trials}
  \frac{1}{V_{\vol}}\E\sum_{j=s_h\le s}
                T_j^{-1.185}N_j^{\mathrm{tr}}
  \le \theta_1^{-1.185}\epsilon_1+
                        \ct_q\theta_1^{d^{12}-1.185}.
\end{equation}
The fraction lost from the active set satisfies
\begin{equation}\label{pending:cost}
\begin{aligned}
  1-\frac{\E|J_m|}{V_{\vol}}
   &\le \frac{\E|U_{\mathrm{in}}|}{V_{\vol}}
       + \ct_q(d^{400}T_0+T_0^{1-\beta})
       +\epsilon_1\\
   &\quad + \ct_{\mathrm{tr}}
           \big(\theta_1^{-1.185}\epsilon_1+
                         \ct_q\theta_1^{d^{12}-1.185}\big)
       + \ct_q T_0^{p-51d^3}.
\end{aligned}
\end{equation}
The loss beyond the initial permanent fraction is \(o_d(1)\)
uniformly in \(m\) and the permitted volumes.
\end{proposition}

\begin{proof}
The cores on the list are nonempty, disjoint and tried at most
once. Therefore \(N_j^{\mathrm{tr}}\le|\mathcal B_j^-|\) on every
sample. By \eqref{pending:firstmean} and \eqref{pending:before},
\[
 \frac{\E\sum_{j=s_h\le s}T_j^{-1.185}N_j^{\mathrm{tr}}}{V_{\vol}}
 \le\theta_1^{-1.185}\epsilon_1+\sum_{j>s_1}T_j^{d^{12}-1.185}
 \le\theta_1^{-1.185}\epsilon_1+\ct_q\theta_1^{d^{12}-1.185}.
\]
This counts repeated attempts on the same pending site at
different protections.

For ordinary and information-only hits, \eqref{marks:loss}
or deletion of the original mark gives the following expected
count with multiplicities,
\[
 V_{\vol}\sum_{i=0}^{m-1}\mathfrak w_i(2d^{400}+T_i^{-\beta})
     \le \ct_q V_{\vol}(d^{400}T_0+T_0^{1-\beta}).
\]
Indeed at a specified site and time \(i\) at most one slot can hit
and the hit entails presence of that label. The degree estimate
is valid for every realized graph. An empty slot at a frozen site
costs no further active site. This counts the children of older
frozen sites at their time of creation.

For sites covered by births we use the union
\(\bigcup_t\bigcup_{z\in Y_t}Q_{\mathscr H_t}(z)\).
By \eqref{pending:joint} for one center, its expected size is at most
\[
 V_{\vol}\sum_{t=0}^m(1+2\mathscr H_t)^d T_t^p
              \le \ct_q V_{\vol} T_0^{p-51d^3}.
\]
This counts the same future center only once, however often
its event is used.  Earlier pending losses are included in
\(\mathcal B_{s_1}^-\) since there is no earlier protection.
Positions already installed at this arrival are covered by
\(U_{\mathrm{in}}\) and ordinary hits. Finally charge local positions
used by protection trials by \eqref{pending:trials}. These terms
cover every exit from \(J\) and give \eqref{pending:cost}.
Since \(A_1\) is fixed before \(d\),
\[
 \theta_1^{-1.185}\epsilon_1
 \le \ct q^{-1.185}d^{1.185 A_1}\exp(-c d^{11/10})=o_d(1),
\]
which proves the uniform assertion.
\end{proof}

\section{Proof of the main results}\label{sec:assembly}

We construct the finite systems of Proposition~\ref{terminal:criterion}
at each permitted energy. All decisions use the observations
available at their times. We first verify the deterministic
conditions on every history, including histories on which many
sites have been frozen. Probability estimates for the number of
such sites can then be applied on the original probability space.

\subsection{Parameters, periods and energies}
\label{assembly:parameters}

Choose \(e_*\) small and \(0<e_1<e_*\) as in \eqref{seed:window},
so \(I=[-e_*,-e_1]\). Take \(a_*\ge1\) large enough for the
reference solution in \eqref{seed:cpa}, the uniform estimates
of Sections~\ref{sec:seed} and~\ref{sec:gram} and the source
estimates of Section~\ref{sec:bridge}. For \(b\ge a\ge a_*\) use
a fixed compact neighborhood of the reference cavities in the
open lower half-plane, with successively larger compact
neighborhoods for checked states and intermediate changes.

\paragraph{Scale hierarchy guide.}
The following choices precede the dimension threshold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Use \(A=10^{14}\) and \(q=3/4\) in \eqref{marks:grid}.
At the two heights of \eqref{tests:levels} choose \(\ct_0\) for
the combined tests of Theorem~\ref{tests:static} and
Proposition~\ref{screen:smoothprop}. The latter includes the
iteration of Proposition~\ref{tests:picard} and permits \(\ct_0\)
independent of the desired precision. Set
\(N_0=200(A+121)\) and \(\ct_2=2\ct_0+N_0+10\).
\item Take \(R\) a multiple of \(200\) with
\(R/200>\ct_2+N_0+65\) and \(R\ge100\cdot10^5\).
Fix the radii of \eqref{screen:radii}, \(L_*\) of
\eqref{bridge:countparams} and \(A_1>10^7 L_*\). Now choose
\(P>2R_A+2N_0+100\), increasing the precision of individual
tests before taking their union where needed. Fix the iteration
counts and moment orders. They are independent of the period
and of the number of layers.
\item Use \(g=1/3\) in \eqref{update:assume}. A gap of \(1/6\)
suffices for \eqref{ordinary:basic}. Choose \(\ct_g\) in
\(L_g=\ct_g d^3\log(2/T)\) to work at both gaps and at \(1/12\).
For large \(d\), \(1\le L_g\le T^{-1/4000}\le T^{-1/64}\)
uniformly for \(T\le T_0\), since
\[
 \sup_{0<T\le T_0} T^{1/4000} L_g
    =\ct_g d^{3-A/4000}\log(2d^A)=o_d(1).
\]
In the boundary estimates
\eqref{windows:protection} and \eqref{windows:phasecost} take
\(\ct_{\mathrm{pr}}\) large enough for \eqref{join:main} and
\eqref{join:gamma} with input bounds
\(\Phi_i\le1,\ \|W\|_{\max}\le d^{-.3}\) and \(2d^{-48}\)
off \(H_0\). The constants in the Nash inequality and the return
bound may depend on the fixed radii and cavity domains.
\end{enumerate}
Fix any sufficiently large \(d\), with \(\beta=d^{-100}\),
\(M=d^{35}\) and the indices of \eqref{pending:times}. Take
any finite \(a\ge a_*\). All choices requiring large dimension
are uniform in this range.

By Theorem~\ref{admit:events} remove from \(I\) the deterministic
exceptional set for \(d,a\), and write \(I'\) for the remaining
Borel set. By \eqref{admit:energy}, \eqref{admit:scales} and
\eqref{pending:times},
\begin{equation}\label{assembly:length}
\begin{aligned}
 |I\setminus I'|&\le\varepsilon_d
    := 2L_0^{-2B_{\mathrm{geo}}d}
          +\frac{\theta_1^{2d^{32}}}{1-q^{2d^{32}}}\\
 &\le 2d^{-8A_1B_{\mathrm{geo}}d}
          +\frac{d^{-2A_1d^{32}}}{1-q^{2d^{32}}}=o_d(1).
\end{aligned}
\end{equation}
Indeed \(L_0\ge\theta_1^{-4}\) and \(\theta_1\le d^{-A_1}\).
The upper bound \(\varepsilon_d\) is independent of \(a\), so a
single choice of \(d_0\) ensures \(\varepsilon_d\le |I|/2\) for
all \(d\ge d_0\). The exclusions use the true potential and all
test scales. Hence \(I'\) is common to the choices of \(m,N\)
below. Fix \(E\in I'\).

For every \(m\ge 2s_1\) we have \(T_m\le\rho_*\). Keep
\(b=a/\mathfrak v_m\) unchanged during this construction. Take periods
\(N\) divisible by all \(K(T_i)\) of \eqref{local:lengths},
\(0\le i\le m\), and by the largest history side \(\ell_j\)
reached through \(m\). Impose \(N\ge T_m^{-200d^2}\) and
any fixed lower bounds for the balls and the transfer from smaller
tori in Sections~\ref{sec:seed}--\ref{sec:early}. These finitely
many conditions permit arbitrarily large periods. In particular
\(N>1000K(T_m)\) and \(N/\max_j\ell_j>2T_m^{-4}\), since every
side reached is at most \(2T_m^{-2}\). Use the same partition of
axes in Sections~\ref{cut:initial}, \ref{sec:cut} and~\ref{sec:history}.

\subsection{The initial coherent state}

Sample the preliminary signs \(\sigma\), the independent set of
labels \(\mathfrak D\) and the independent auxiliary choices of
Lemma~\ref{local:schedule} as in Section~\ref{sec:marks}. The
target signs in \eqref{marks:true} have the fair product law
conditionally on each full choice of \(\mathfrak D\). In particular
we may use the unconditional estimates on \(X\) of
Sections~\ref{sec:seed} and~\ref{sec:gram}. The procedure knows
\(\sigma\) initially. Its information about \(\mathfrak D\)
comes solely from the stated queries and their consequences.
By Lemma~\ref{marks:graph} every attained history has the
independent-set law on the remaining graph with the original
weights, even if the numerical changes on a trial have been
discarded. At fixed \(E,m,N\) all discrete data take finitely
many values. Conditional expectations on attainable histories are
finite sums. The specified limits of iterations and first hitting
levels use only those histories.

At the two heights in \eqref{bridge:heights}, we have the estimates
of Theorem~\ref{tests:static}, namely \eqref{tests:root}--\eqref{tests:mixed}, \eqref{tests:sparse}
and \eqref{tests:phase}. In the covering estimates
\eqref{tests:cost}--\eqref{tests:mgf} the two sensitivities in
\eqref{tests:both} are taken on the original sign cube.
Proposition~\ref{tests:picard}, Lemma~\ref{tests:fourth} and
Proposition~\ref{screen:smoothprop} include the approximate
cavities in this system of tests. The intersection defines
\(L_{\mathrm{good}}\) as a function of the full sign field \(X\).
Its realization is not revealed. For an unread site \(i\) the
quantity used by the procedure is the conditional probability
of \(i\notin L_{\mathrm{good}}\) given the screening history.

Make the preliminary reads in \(B_*\) of Section~\ref{cut:initial}
and follow the order of Section~\ref{screen:heat}, processing forced
neighbors at each full read. This gives \eqref{marks:init} and the
missing-weight bound at every screening history. The negative
pair graph satisfies \eqref{marks:table} by the degree rule and
the spatial bound following \eqref{screen:hot}. Keep \(H_0\) for
the whole run. At termination \eqref{screen:risk} holds on every
unread site, vacuously if there are none, so
Proposition~\ref{screen:pre} applies.

Use the sites \(V\subseteq U_0\) passing both tests of
Section~\ref{sec:early}. At threshold \(1/8\) the tests on \(U_0\) supply the
hypotheses of Section~\ref{bridge:install}. Restriction to \(V\)
retains the count bounds and the visible mask bound at threshold
\(1/10\). The first two comparisons give
\eqref{bridge:correctiondata}. Apply Lemma~\ref{screen:exact} to
solve the equations and make the third comparison at that solution.
Use Theorem~\ref{bridge:final} and
Proposition~\ref{bridge:neighborprop}, then make the further
removals defining \(J^0\) in Section~\ref{sec:early}. Thus \(J^0\) is coherent, with \(t_i=T_0\),
\(\mu_i=\sigma_i \mathfrak v_0\) and an intact list of times at
every site. The sites of \(U_{\mathrm{in}}=V\) are permanently
installed at \(T_m\) and the remaining sites are pending. A site frozen with
the auxiliary report \(\mu^{\rho_*}\) on the original unread
set has variance in \([T_0,2T_0]\) by \eqref{bridge:reports}.
The returned sites \(B_0\) have variance \(T_0\). Thus all
pending sites have compact cavities and variance at least \(T_0\).

In particular \eqref{bridge:finalbounds} gives
\[
 \Re\mathcal P\preceq \ct d^{-.034}I\preceq I/2,\qquad
 \Phi_i\le \ct\sqrt{T_0}\,d^{-.999}\le1/2,\qquad
 \|P_{\mathrm{init}}e_i\|^2\le \ct T_0^2 d^{-.999}.
\]
Together with \eqref{bridge:hot}, these are the initial scalar
and phase estimates and \eqref{windows:start}.

\subsection{Order of operations within a layer}

At each arrival \(n<m\) use the following order. At \(m\) retain
the state on arrival. In the description \(T=T_n\).

\paragraph{Protection.}
If \(n=s_j\le\lfloor m/2\rfloor\), process every small component
of \(\mathcal B_n^-\) once as in Section~\ref{sec:join}, with
\(c_0=1\) in \eqref{join:lengths}. Each copy uses the arrival
diagonal and each query uses the latest residual graph. A pending
site whose list has been shortened can still be queried in its
core. A stopped trial keeps the old diagonal, removes all affected
active sites including outstanding nominees, and leaves its core
pending. It does not alter the list of cores to be tried.

Submit each prepared installation to Proposition~\ref{admit:rule}
with the entire set of earlier approvals included. At the first
round use the coarse test only. A refusal has the same numerical
effect as a stopped trial. On approval
include all proposed sites in the permanent set, to be installed
together. Use the actual full answers, with the damping specified
in Section~\ref{sec:ridge}. Once all trials have concluded, make
the joint replacement and exact reset of Theorem~\ref{join:theorem}.
The clock of each survivor is still \(T_n\). The first round
ends by setting \(U_*,\mathcal X_\circ\) of Proposition~\ref{admit:rule}.
At every performed round record the newly installed groups for
the history of Section~\ref{sec:history}. At a scheduled time
beyond the last performed round, use the empty list for this
purpose. The schedule, the partition of times and the history
tests continue to the terminal index.

\paragraph{Start of ordinary observations.}
Before the first ordinary query of the layer, use the window
starts fixed by \eqref{windows:clock}. Increase the allowance
\(\delta_{\mathrm{pr}}\) in each earlier open window by
\(\ct_{\mathrm{pr}}\tau^{.055}\) at a scheduled protection, including
one with an empty installation, where \(\tau\) is the terminal
variance of that window. Open the windows
starting now on the exact state after any protection, each with
zero comparison difference. Apply \eqref{local:window-trigger}
to the window whose target layer is the present one and make
the required freezes. For a window just opened we may use the
resulting principal compression by \eqref{windows:compress}.
Take \(\mathsf A_T\) from \eqref{history:virtual} on the retained set
and \(\vartheta_{\mathrm{in}}=\vartheta_n\) from the recurrence after
\eqref{windows:phasecheck}. Start a fresh signed sum at zero
if \(T\le\theta_1\), and restart the scalar records as prescribed
for layers and groups in Section~\ref{sec:stop}. No surviving
numerical value changes in these operations.

\paragraph{A batch of slots.}
Use Lemma~\ref{local:schedule} with \(T=T_n\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item From the old state determine all selected sites with a
query due. Obtain the raw time-\(n\) answers, including the
information slots of undecided pending sites. A slot at a
fully read site requires no answer. A known deletion is a
negative answer. Record the forced consequences of the
actual hits. The neighborhoods of selected sites are disjoint.
No decision on approval is made before these raw data.
\item On the old active set make \eqref{ordinary:jump} at every
selected active site and solve the joint temporary equations.
A hit at an active site nominates the entire group
\eqref{ordinary:group} in the old active set. A hit at an
information slot nominates its affected active sites for pure
freezing. In each case the active members other than the hit
site have their preliminary signs, since all earlier slots
there gave negative answers and the hit excludes all remaining
marks. The temporary updated sign at an active
hit is also its true sign. In particular every numerical
installation proposal uses only signs known at this time.
\item In a fixed order test each ordinary installation on the
union of the current permanent set, the approvals already
made in this batch and the new group. Require all applicable
tests in the following list.
\begin{itemize}
\item For \(T>\theta_1\) use the enlarged counts and the
visible masks of Section~\ref{sec:early}. For \(T\le\theta_1\)
use Proposition~\ref{admit:rule}, now including the path test.
\item For \(T>\theta_2\) retain the dynamic count cap
\(d^{470}/10\) on \(B_{R_D}\). Thus in particular for
\(\theta_2<T\le\theta_1\) both this cap and the physical
admission tests are required. Keep the previously installed
part of the dynamic class at and after \(\theta_2\).
\item For \(\theta_{j+1}<T\le\theta_j,\ j\ge2\), use instead
the capacity and row decisions of Section~\ref{sec:history}.
Use parent level \(j-1\), retaining its capacity counters for
the entire prescribed interval. Start its ordinary additions
at the beginning of that interval. Reset the row counters at
each new layer using \(\mathsf A_T\) from the start of ordinary
observations. Only approved groups use capacity or row mass, and
the charge includes all additional neighbors in the group.
\end{itemize}
If more than one test would fail, take the first failing one
in a fixed order and keep a witness. Refusal retains the
temporary diagonal on the group, with all the information
from the hit and its consequences. The whole group exits.
\item Install the approved groups at \(T_m\) as in
\eqref{ordinary:permanent}. Hold the refused and information
groups at their temporary values. Remove all nominated sites
from activity and solve the common second reset on \(J_0\)
of Section~\ref{sec:ordinary}. Use the temporary kernel on the
old pairs omitted in this second calculation when defining
the extended increments of the matrix tests.
\item Update the signed history sum on the old coordinates,
keeping earlier increments even at removed indices. Count the
scalar increments with the nomination conventions of
Section~\ref{sec:stop}. On the retained physical state test
the phase, the current target window, the signed sum when
in use, and the scalar records. Take the union of all pure
freezes. They keep the numerical diagonals just computed.
A scalar record whose endpoint has left receives no further
increments.
\end{enumerate}
After all batches every surviving active site has answered once,
negatively, and has \(t_i=qT\). A site frozen before its slot
keeps that information slot, and no used slot is repeated. The
argument of Section~\ref{sec:marks} therefore preserves the intact
suffix on active sites and advances every undecided site to the
next clock. A newly pending site keeps a diagonal of variance at
least \(qT\). This verifies the statements about information and
variances inductively through the final arrival.

\subsection{Induction at the checked states}

Call a state checked at an arrival, at the end of a protection
or after the prescribed freezes of an ordinary batch. We require
coherence and the information and variance conditions above, the
admission conditions on \(U\), the scalar bounds
\eqref{stop:closepairs}--\eqref{stop:closerows}, and the phase
gap \eqref{windows:phase}. At the start of the target layer and
after its batches, we also require \eqref{windows:global} after
the corresponding test. The signed record \eqref{history:record}
is imposed only from the first protection. The induction is over
individual operations with the available initial portions of
these records.

\paragraph{The physical inverse.}
On \(U\) every installation has the true sign, variance \(T_m\)
and a compact cavity. The calculation after \eqref{admit:y}
gives its first line. Elsewhere \(t_i\ge qT\) and
\eqref{algebra:compact} gives
\begin{equation}\label{assembly:damping}
                 h_i\ge cT(1+|y_i|^2)\qquad(i\notin U).
\end{equation}
This holds also on a pending site whose numerical sign is now
known to be incorrect. The estimate \eqref{early:thin} persists
under ordinary admissions before \(s_1\). At and after this time
the sets used in the tests have the cover of Section~\ref{admit:cover}.
Indeed the permanent set \(U^\circ\) on arrival at \(s_1\)
satisfies \eqref{early:thin} and the two enlarged count bounds.
Only the installed part of the preliminary list is included there.

For each ordinary slot the center, its fixed geographic neighbors
and its additional neighbors have forward and reverse multiplicity
at most \(d^{401}\) and are specified before the answer. The hit
probability is at most \(\mathfrak w_n\le \ct T\), even when the
other selected slots are revealed successively before decisions.
The variable geographic part of \eqref{ordinary:group} occurs only
at a marked center. Its radius satisfies
\(R_n^{\mathrm{mark}}\le T^{-1/d^{101}}\le T^{-1/(80d^2)}\).
The cover permits inclusion of rejected proposals. In protection,
the size bound \(2T^{-1.185}\) and separation \(D_0/2\) for
proposed groups are known from the stopping and locality bounds
in Theorem~\ref{ridge:theorem} before the decision. Thus every
augmented list satisfies \eqref{admit:groups}. These bounds need
no inverse estimate for an unapproved union.

Thus the rule in Proposition~\ref{admit:rule} applies at all
tested increases of \(U\), at the transition to the path
condition just after the first protection, and when advancing
a layer with no increase. The physical inverse and its tails
are as in Theorem~\ref{admit:physical}. For an ordinary layer
we take the large radii of \eqref{ordinary:scales} at all times.
By \eqref{admit:tails} and \eqref{admit:active} the weighted
absolute tails outside \(R_T\) in \eqref{ordinary:physical}
then apply. The initial shorter tail at radius
\(\lceil\theta_1^{-3}\rceil\) just before the first protection
uses part (i) of Theorem~\ref{admit:physical}. The shorter
claim is needed only there. An artificial ordinary trial
on an unapproved set uses the inverse construction of
Section~\ref{sec:ordinary} from the temporary inverse, without
invoking admission of that set.

\paragraph{The geometric estimate on a checked prefix.}
Suppose the scalar bounds and the required signed records have
been established through this prefix. Use the static class of
Section~\ref{sec:early} enlarged by \(B_*^{\mathrm{sp}}\) for the cut
alone. Use the dynamic class with the ordinary additions up to
\(T>\theta_2\), keeping it unchanged thereafter. For
\(H_{\mathrm{exc}}\) take all installations by protection and all
ordinary installations at \(T\le\theta_2\). These three classes
cover \(U\). They satisfy \eqref{cut:counts} for the first two
classes and \eqref{cut:damping} with \(D_{\mathrm{damp}}=1\), because
\[
 d^{K_A}/10+\ct_R d^{8602}\le d^{R/100},\qquad
 d^{470}/10\le d^{r_{\mathrm{cut}}/100},\qquad
 20R<R_A,\quad 2r_{\mathrm{cut}}<R_D,
\]
and \eqref{assembly:damping} holds elsewhere.

Take \(\eta_i=\xi_i=\ind_{\{\sigma_i=-1\}}\) and
\(\zeta_i=\eta_i\ind_{\{i\notin U\ \mathrm{or}\ X_i=-1\}}\).
For \(x\in J\cap Y\) we have \(N(x)\cap V=\varnothing\),
since \(B_1(V)\subseteq Z\). By \(J\subseteq J^0\) and the
neighbor exclusions of Section~\ref{sec:early},
\eqref{bridge:neighbor} holds on all \(N(x)\), as needed for
\eqref{cut:gram}. A lost neighbor in \(\zeta\) has an occupied
label. At most one such neighbor occurs by the \(B_{40}\)
exclusion. An installed or active low sign has bounded \(y_i\)
by \eqref{algebra:compact}. For an inactive uninstalled site use
\eqref{assembly:damping}. This proves \eqref{cut:rows}. The block
property of the directed graph follows from the initial tests
and \eqref{cut:exclude} as in Section~\ref{sec:cut}.

For the history, coherence gives \eqref{cut:degrees}, whence
\(Pv\le v\) with \(v_i=\sqrt{M_i}\) by
\eqref{algebra:masses}. At a checked state, \(\Phi_i\le1\) gives
\begin{equation}\label{assembly:row}
  \|P e_i\|^2=\sum_j t_i t_j |W_{ij}|^4
            \le T^2\sum_j|W_{ij}|^4\le T^{3/2}.
\end{equation}
Together with the physical tails this verifies
Assumption~\ref{history:positive}. A pure compression before
the ordinary sweep also preserves the incoming historical bound.
Indeed, for coordinate projections \(Q_0,\Pi_D\),
\(\|Q_0 P Q_0\Pi_D\|\le\|P\Pi_D\|\) by commutation of the
projections. At a scheduled boundary
without protection there are no new groups. At each completed
protection use \eqref{admit:groups} and \eqref{join:main} for
Assumption~\ref{history:protect}. The decisions on ordinary
additions at the prescribed parent level and the signed records
on completed batches now permit the use of
Theorem~\ref{history:certificate}. This supplies
\eqref{cut:histnorm} and \eqref{cut:histcut} simultaneously for
the current graph. Before \(s_1\) the history is empty. Finally
\eqref{stop:closepairs} gives \eqref{cut:stable} since a surviving
active site has kept the initial sign and the changes in report
and variance are \(O(T_0)\). Theorem~\ref{cut:nash} applied to
\(M_J^{-1/2}f\) extended by zero and \eqref{cut:conjugate} give
\begin{equation}\label{assembly:nash}
 \|f\|_2^2\le \ct_R T^4\|f\|_1^2+
           \ct_R T^{-1/2000}\langle f,(I-P)f\rangle .
\end{equation}
This verifies \eqref{windows:nash} in particular immediately
before a protection and at each window opening. The estimate
passes to any principal compression by zero extension.

\paragraph{Crossing a boundary.}
The full verification starts at \(J^0\), with the initial scalar
estimates above, the empty history and \eqref{early:thin}.
Suppose the arrival state has the asserted bounds. For a protection
we have \(t_i=T\) on \(J^-\), gap at least \(1/3\) and
\(T^2\sum_j|W_{ij}|^4\le T^{3/2}\). Equations \eqref{bridge:hot}
and \eqref{stop:closepairs} give
\[
 \|W\|_{\max}\le d^{-.3},\qquad
 |W_{ij}|\le 2d^{-48}\quad(j\notin H_0(i)).
\]
These are the remaining bounds of \eqref{join:input}. For the
core, \eqref{assembly:damping} gives \eqref{ridge:core}. The short
tail of Theorem~\ref{admit:physical}(i) at the first protection
and the long tail of part (iii) thereafter give \eqref{join:oldtail}.
Every edge of \(H_0\) has length at most \(T_0^{-3}\).
The candidates still available for a later trial have intact
lists, since every previous query removed all affected active
sites from eligibility.

Theorem~\ref{ridge:theorem} first supplies proposals and the
conditional bound on numerical failure. After the tests of
Proposition~\ref{admit:rule} on the accumulated union,
Theorem~\ref{admit:physical}(ii) or (iii) supplies the norm
\(T^{-M}\) before correction. Thus the argument
\eqref{join:sandwich}--\eqref{join:diagonal} applies to the
approved groups. As shown there, this gives \eqref{ridge:finalnorm}
for each separate installation without using that bound in
deciding on approval. Theorem~\ref{join:theorem} gives a common
solution with \eqref{join:main}. The corrected cavities lie in the
larger compact domain, with unchanged admitted support. Applying
the physical estimates again gives the spatial bounds at that
solution.

On each open window, \eqref{windows:range} gives
\eqref{join:range}. Hence \eqref{join:gamma} gives
\eqref{windows:protection} with one allowance for the entire
operation. Equation \eqref{join:main} gives \eqref{windows:phasecost},
\eqref{history:reset} and \eqref{stop:protection}, using
\(.175-1/64=.159375>.15\). For \(n\ge1\), let \(l\) be the group of the layer just
completed. The layer-end bound in the proof of
Proposition~\ref{stop:close}, the change of clock and
\eqref{stop:protection} give, on every surviving row,
\[
 \Phi_i^{1/4}
 \le\big[\sqrt q\exp(32\delta_l^{\mathrm{grp}})
                      (1/2+\delta_{\mathrm{row}})\big]^{1/4}
                    +\ct_R T^{.00125}<(1/2)^{1/4}.
\]
Here \(\sqrt q(1/2+\delta_{\mathrm{row}})<1/2\) by
\eqref{stop:parameters}. The recurrence after
\eqref{windows:phasecheck} and interlacing give
\(\Re\mathcal P\preceq \vartheta_n I\). The same assertions hold without
protection. Thus the geometric argument on the checked prefix
applies at this boundary.

\paragraph{Through an ordinary batch.}
At the opening of each window, \eqref{assembly:nash} and
Lemma~\ref{windows:filter} give \eqref{windows:small} for its
initial matrix. This bound is on
that initial matrix for the full comparison, even when a protection
intervenes. In the early case we also have
\(\sup_i\|P_{\mathrm{init}} e_i\|\le \ct T_0\). The allowance of
\eqref{windows:budget} accounts for every intervening protection,
since their number is at most \(\ct_q\log(2/\tau)\).
At the start of the target layer and after each of its batches,
Proposition~\ref{local:window-global} gives \eqref{windows:global}
using coherence and the spatial tails. The initial state of an
ordinary batch thus satisfies \eqref{windows:fourth} with
\(\ct_\Phi=1\) and the hypotheses of Theorem~\ref{windows:triangle}.
In particular
\[
 T^{3/2}\sum_{k,j\in J}|W_{ik}|^2|W_{kj}|^2|W_{ji}|^2
             \le \ct_R T^{1/64}
\]
by \eqref{windows:returns}. The gain in the late case is
\(1/50-49/50000=.01902>1/64\). We have obtained
\eqref{update:return} before observing the new slots.

For this old state \eqref{stop:closepairs}, \eqref{stop:closerows}
and the phase bound give \eqref{update:assume}. On retained sites
of the current group \(l\), Proposition~\ref{stop:close} gives
\(|\log g_i|\le 2\delta_l^{\mathrm{grp}}\) and
\(|\log\gamma_i|\le4\delta_l^{\mathrm{grp}}\). This completes
\eqref{stop:input}. For each selected active site \(\alpha\) the
conditional probability in \eqref{local:raw-law} satisfies
\[
 \left|\pi'_\alpha-
 \frac{1-\mathfrak v_n/\mathfrak v_{n+1}}2\right|
 =\frac{|\E'_\alpha\Delta_\alpha|}{2\mathfrak v_{n+1}}
 \le\ct T^{15/8}\le\ct T^{3/2}.
\]
This verifies \eqref{update:clock} even upon specifying the raw
answers on earlier separated lists in the same batch.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Theorem~\ref{update:batch} yields exact temporary coherence
on the old \(J\), with gap at least \(1/6\), for the selected
batch, for any subcollection and for each single possible answer.
The permanent support is unchanged. Hence the spatial and
comparison statements of Lemma~\ref{ordinary:input} hold,
including \eqref{ordinary:basic} and \eqref{ordinary:physical}.
The sums in \eqref{ordinary:suminput} use
\eqref{update:groupbounds} with one hit branch per center and
weight \(T\). The signed averages use both branches with their
actual probabilities.
\item The second solution in
\eqref{ordinary:fixed}--\eqref{ordinary:small} exists for every
choice of approvals. All surviving cavities remain in the
enlarged compact set. For the trial on a list of cells, use
\eqref{ordinary:trialX} for both \(P\) and \(\Re\mathcal P\).
The term involving \(Z^z\) occurs only on an approved hit.
Lemma~\ref{ordinary:patch} and
Proposition~\ref{ordinary:matrix} give \eqref{local:one} and
\eqref{local:fit} with disjoint supports for different selected
centers. The extension \(\widetilde P\) on the old active set
has nonnegative entries. For \eqref{local:space} use
\eqref{assembly:row} at the old state. At the new state only
the spatial tail is needed, and this follows from admission
and compactness alone.
\item These are the hypotheses of Assumption~\ref{local:input}.
Equation \eqref{ordinary:batch} gives
\eqref{history:trial1}--\eqref{history:trial2} for arbitrary
choices based on the raw data in a local list. Use the increment
\eqref{history:increment} on the old set with
\eqref{history:temporary-input}. At \(r=q\), Lemma~\ref{history:temporary}
bounds its norm by \(\ct T^{1/4}L_g=o(T^{1/24})\). Thus
\eqref{history:record} propagates through the batch that first
gives an alarm. Earlier increments stay on their original
coordinates and later increments vanish on each cleared cube.
For the longer comparisons Lemma~\ref{windows:increments} applies
with the appropriate \(r\) of \eqref{windows:range}.
\item Use Proposition~\ref{update:scalars} at the old state,
together with \eqref{ordinary:scalar-cost}. Lemma~\ref{stop:trials}
then applies with the increments of \eqref{update:records}.
In particular the fourth-power record counts temporary changes
at a departing column whenever its row is retained. After the
prescribed removals Proposition~\ref{stop:close} preserves
the scalar bounds. Proposition~\ref{local:phase-global} gives
\eqref{windows:phasecheck} and hence \eqref{windows:phase}
by the phase recurrence. Proposition~\ref{local:window-global}
gives \eqref{windows:global} for the next use. Further
compressions preserve these three conclusions.
\end{enumerate}
The new state therefore has \eqref{assembly:row} after its
scalar tests. At this point the geometric argument on the checked
prefix gives \eqref{assembly:nash} there, completing the induction. The estimate of three-step
returns needed for those records was at the old state and used
the cut at the beginning of its window. If \(J\) becomes empty,
the tests restricted to its coordinates have empty input. Old
signed records receive zero increments, and the physical bounds
still apply.

\subsection{Probabilities and coverage of the exits}

We verify Assumption~\ref{pending:input}. The events used for counting may
involve data unavailable at the time of the corresponding decision.
The decision itself uses only the history at that time. For a layer starting
at \(T_n\) we count a freeze at the initial window test as part
of that layer, hence at arrival \(n+1\) in the convention on
births. Use the following events in \(Y_t\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Use the events of Proposition~\ref{early:snapshot}, retaining
the original indices of numerical alarms before \(s_1\).
Equation \eqref{stop:charges} supplies the numerical hypothesis of
that proposition. Use \eqref{early:heavy} and \eqref{early:manyF}
at \(s_1\), and the distant deletions at their own indices.
The two events at \(s_1\) have bounds \(\exp(-k d^{50})\) and
\(\exp(-k d^{70})\) since \(\mathscr S_{s_1}>\theta_1^{-70}\).
Thus before taking unions each type has exponent at least
\(d^{23}\) in \eqref{pending:joint}. We have both
\eqref{pending:firstmean} and \eqref{pending:light} before any
trial of the first protection.
\item At \(t=n\ge s_1\) include the numerical centers of
\eqref{stop:charges} and the sites frozen by decisions of
Corollary~\ref{history:joint}. For the latter,
\eqref{history:startup-rate} is the predictable bound for the
registered queries of Proposition~\ref{screen:counts}. The
residual law and the trial estimates have just been verified,
including the increments on each first alarm. Thus these two
types satisfy \eqref{pending:joint} separately with exponent
\(d^{24}\). For a refusal near a capacity threshold the count
starts at initialization or at the beginning of the entire
interval for the parent. The row mass calculation starts at the
beginning of the whole layer.
\item Include at \(t=n\ge s_1\) the actual witness sites \(x\)
for physical admission failures in Proposition~\ref{admit:rule}.
Each such witness implies \(Z_n(x)\) in Theorem~\ref{admit:events}.
We have \eqref{admit:joint} with exponent \(d^{25}\), covering
all attempted support tests at index \(n\) at once. An ordinary
proposal has radius at most \(R_n'\) about its source. A
protection proposal has diameter at most
\(D_0 T_n^{-.001}+2R_1\). The witness is within \(2R_n'\)
of the proposal, or \(b_n+1\) at the first protection.
Consequently all pending positions of this refusal lie
within \(T_n^{-22d^2}\) of the witness. This uses the
location of the witness itself as a center.
\item At test index \(t=n\) of a performed protection, include
the anchors of the numerically stopped trials. By
\eqref{join:joint} their joint bound at distinct specified centers
is \(T_n^{2d^{24}k}\). Each remaining core and all local
nominations including a queue left unprocessed lie within
\(T_n^{-22d^2}\) of the anchor.
\item For each newly read mark \((i,l)\) at \(n\) with
\(T_l<T_n^{d^{40}}\), include \(i\) at \(t=t(l)\) of
\eqref{marks:lateindex}. Equation \eqref{pending:distant}
covers the additional distant sites. Lemma~\ref{marks:late}
gives exponent \(d^{38}\) for the joint bound at this index,
including all possible disclosure times. The numerical failure
bound covers only the local part of the trial.
\end{enumerate}

For fixed \(t\), keep the individual event types before the union
in Proposition~\ref{early:snapshot}. Their number, including
the later events, is bounded by a constant \(b_0\). Assigning
a type to each prescribed center and keeping a most frequent
type gives, for \(k\) centers separated by more than \(\mathscr S_t\),
\[
  \PP(z_1,\ldots,z_k\in Y_t)
       \le b_0^k T_t^{d^{23}k/b_0}\le T_t^{d^{22}k}
\]
by the calculation after \eqref{pending:joint}. All the indicated sites are
within the corresponding supports of radius \(\mathscr H_t\).
Every new charge after the first arrival at \(s_1\) has
\(t\ge n\) and \(u_{n+1}\le2u_n\), proving
\eqref{pending:comparison}.

An approved protection clears its entire original core. A refused
or stopped small core and all newly pending sites of its trial
are charged afresh. No small core on the original list is skipped.
The unprocessed large components are allowed in
Theorem~\ref{pending:root}. Between protections the only additions
outside the birth sets come from hits at the information slots of
pending sites. By Lemma~\ref{pending:offspring} each such hit
produces only fully read children, who in turn have no children. Thus the inheritance
bounds of Assumption~\ref{pending:input} apply up to any later
arrival, with tracing terminated at every new birth.

\subsection{Passage to the infinite lattice}
\label{assembly:limit}

\begin{proof}[Proof of Theorem~\ref{overview:main} and Corollary~\ref{overview:support}]
For the construction at fixed \(E\in I'\),
Theorem~\ref{pending:root} gives
\begin{equation}\label{assembly:pending}
         \frac{\E|\mathcal B_m^-|}{T_m V_{\vol}}\le T_m^{d^{12}-1}.
\end{equation}
Each attempted core at \(n\) contains at most \(T_n^{-.001}\)
sites and generates at most \(\lfloor T_n^{-1.185}\rfloor\)
further queries. Any unqueried nominees have been accounted for
by the birth events. The exits between protections are precisely
those counted under the rules of Proposition~\ref{pending:survival},
with \(\ct_{\mathrm{tr}}=2\). By \eqref{early:initialmean},
\(\E|U_{\mathrm{in}}|\le\E|U_0|=o_d(1)V_{\vol}\). The other terms
in \eqref{pending:cost} are bounded by
\[
 \ct_q\left(d^{400}T_0+T_0^{1-\beta}
          +(1+\theta_1^{-1.185})e^{-c_R d^{11/10}}
          +\theta_1^{d^{12}-1.185}
          +T_0^{d^{22}-51d^3}\right)=o_d(1).
\]
Indeed \(\theta_1^{-1.185}\le q^{-1.185}d^{1.185 A_1}\) with
\(A_1\) fixed, so the convergence is uniform in \(m,N,E,a\)
in the ranges specified above. Increasing the dimension threshold once more yields
\begin{equation}\label{assembly:survive}
                       \frac{\E|J_m|}{V_{\vol}}\ge\frac12 .
\end{equation}

At arrival \(m\) every active site has exhausted its list of
labels without a hit. It is coherent at \(t_i=T_m\) with
\(X_i=\sigma_i\). Every permanent value is at the true sign and
this same variance, with its own cavity at installation. The
remaining frozen sites have compact cavities and variances at
least \(T_m\), even when their numerical signs are incorrect.
For the given finite \(a\), Lemma~\ref{terminal:values} therefore
gives
\[
  h_i\ge c_a T_m\quad(i\in\Lambda),\qquad
  |y_i-D_i|\le \ct_a T_m\quad(i\notin\mathcal B_m^-),\qquad
  \Im G_{ii}\ge c_a\quad(i\in J_m).
\]
These are exactly the hypotheses of Lemma~\ref{terminal:projection}
with \(t=T_m\), \(B_{\fr}=\mathcal B_m^-\) and \(J=J_m\). The
law of \(D\) is the product law at every fixed energy by
\eqref{marks:true}. Taking \(N\) to infinity along the permitted
periods for each \(m\), then \(m\) to infinity, we obtain from
\eqref{assembly:pending} and \eqref{assembly:survive}
\[
 \liminf_{m\to\infty}\liminf_{N\to\infty}\frac{\E|J_m|}{V_{\vol}}
    \ge\tfrac12,\qquad
 \lim_{m\to\infty}\limsup_{N\to\infty}
           \frac{\E|\mathcal B_m^-|}{T_m V_{\vol}}=0 .
\]
Thus the loss in \eqref{terminal:fraction}, divided by the
volume and averaged, is at most
\(\ct_1 T_m^{d^{12}-1}=o_m(1)\), where \(\ct_1=4/c_a^2\).
The hypotheses \eqref{terminal:live} and \eqref{terminal:pending}
hold at each \(E\in I'\) with \(c_2=1/2\).
Proposition~\ref{terminal:criterion} gives \(P_{\ac}(H;I)\ne0\) and \(|I'\setminus S_{\ac}(H)|=0\)
almost surely on the infinite lattice.

Under the affine change of energy in \eqref{overview:norm}, spectral
projections on \(I\) become those on \(2d+\sqrt{2d}\,I\) and the
absolutely continuous densities are divided by \(\sqrt{2d}\).
Therefore, for each fixed finite
\(\lambda=2\sqrt{2d}\,a\ge2\sqrt{2d}\,a_*\),
\[
 \PP\big(P_{\ac}(H_{\lambda,\omega};2d+\sqrt{2d}\,I)\ne0\big)=1,
 \qquad
 |(2d+\sqrt{2d}\,I')\setminus S_{\ac}(H_{\lambda,\omega})|=0
                  \quad\text{almost surely}.
\]
By \eqref{assembly:length}, on this probability-one event,
\begin{align*}
 \big|S_{\ac}(H_{\lambda,\omega})\cap(2d+\sqrt{2d}\,I)\big|
 &\ge |2d+\sqrt{2d}\,I'|
     =\sqrt{2d}\,\big(|I|-|I\setminus I'|\big)\\
 &\ge \sqrt{2d}\,(|I|-\varepsilon_d)
     \ge \tfrac12\sqrt{2d}\,|I| .
\end{align*}
In particular, \eqref{overview:length} is uniform in the disorder
at each fixed \(d\). The constants in the terminal resolvent
comparison may deteriorate as \(a\) increases. Only their positivity
for each finite \(a\) enters the carrier argument, and the exceptional
set of samples may depend on \(d,\lambda\).
\end{proof}

\clearpage
\appendix
\section{Quantum site percolation at density one half}\label{app:qsite}

\begin{proof}[Proof of Corollary~\ref{qsite:result}]
We fix \(d\) as in Section~\ref{assembly:parameters}. For each
\(a_n=a_*+n\), \(n\ge1\), let \(I'_n\) be the set of energies retained
in \eqref{assembly:length}. Since every tail union has measure at least
\(|I|-\varepsilon_d\), continuity from above gives
\[
 I_\infty=\bigcap_{k\ge1}\bigcup_{n\ge k} I'_n,\qquad
 |I_\infty|=\lim_{k\to\infty}\Big|\bigcup_{n\ge k}I'_n\Big|
       \ge |I|-\varepsilon_d .
\]
Fix \(E\in I_\infty\). For each \(m\ge2s_1\) let \(t=T_m\).
Infinitely many \(n\) satisfy \(E\in I'_n\), so we may choose one
with \(a=a_n\ge t^{-1}\).
The grid \eqref{marks:grid} and \(s_1\) in \eqref{pending:times}
are independent of \(a\). For this fixed finite \(a\), Section~\ref{sec:assembly}
provides the terminal state on arbitrarily large admissible tori.

\paragraph{Terminal estimates.}
On the torus, \eqref{marks:true} gives the product law of density
\(1/2\) for \(\mathcal O=\{i:X_i=-1\}\). Let \(J^-=J_m\cap\mathcal O\),
\(B=\mathcal B_m^-\) and \(r=|B|\). By \eqref{early:initialmean},
\eqref{pending:cost} and the uniform estimates preceding
\eqref{assembly:survive}, \(\E|J_m|/V_{\vol}\ge1-\delta_d\)
for some \(\delta_d=o_d(1)\) independent of \(a,E,m,N\).
Since \(\E|\mathcal O|=V_{\vol}/2\) and
\(|J^-|\ge|\mathcal O|-|J_m^c|\), we have
\begin{equation}\label{qsite:count}
 \frac{\E|J^-|}{V_{\vol}}\ge\frac12-\delta_d,\qquad
 \frac{\E r}{tV_{\vol}}\le t^{d^{12}-1},
\end{equation}
where the second estimate is \eqref{assembly:pending}.

In the notation of \eqref{overview:norm}, \(L\) is the compression
of \(K\) to the open sites, also on the torus.
Let \(Y=\diag y\), \(h=-\Im Y\) and \(G=(K+Y-E)^{-1}\) at arrival
\(m\). By Section~\ref{assembly:limit} and \eqref{terminal:height},
\(h\ge ct\Id\) everywhere. Off \(B\) the reports are
\(\mu_i=X_i v\), with \(v=\sqrt{1-t}\) and \(b=a/v\).
As \(1-v=t/(1+v)\) and \(b^{-1}\le t\), \eqref{algebra:coords}
and \eqref{algebra:compact} give
\[
 \begin{aligned}
 i\in\mathcal O\setminus B&:\quad
 h_i\le |y_i|=\frac{b(1-v)|\kappa_i|}{|\kappa_i+b(1+v)|}
       \le\ct t,\\
 i\in\mathcal O^c\setminus B&:\quad
 h_i\gtrsim \frac{t}{(1-v+b^{-1})^2}\ge\frac{1}{4t}.
 \end{aligned}
\]
For \(i\in J^-\), coherence and \eqref{algebra:mixture} imply
\(\Im G_{ii}\ge(1+v)\Im(1/\kappa_i)/2\ge c\).
Here and below \(c,\ct\) are uniform by the fixed compact cavity
domain of Section~\ref{assembly:parameters}.

\paragraph{Comparison on the open sites.}
For \(A_h=\sqrt h\,G\), the proof of Lemma~\ref{terminal:projection}
gives \(A_h^*A_h=\Im G\), \(\|A_h\sqrt h\|\le1\) and
\(\|A_h\|\le(ct)^{-1/2}\). The orthogonal projection \(\Pi\) onto the span
of \(e_j,A_he_j\), \(j\in B\), has rank at most \(2r\), whence
\[
 \#\{i:\|\Pi A_he_i\|^2>c/2\}
 \le\frac2c\|\Pi A_h\|_{\HS}^2
 \le\frac2c\rank(\Pi)\|A_h\|^2\le\frac{4r}{c^2t}.
\]
For each remaining \(i\in J^-\), let \(u=R_te_i\), where
\(R_t=P_{\mathrm o}(L-E-\ii t)^{-1}P_{\mathrm o}\) denotes the
resolvent on the open sites extended by zero. Since
\(P_{\mathrm o}u=u\) and \((L-E-\ii t)u=e_i\),
\[
 G^{-1}u=e_i+P_{\mathrm o}(Y+\ii t)u+(\Id-P_{\mathrm o})Ku.
\]
With \(Q=\ind_{B^c}\), both \((\Id-\Pi)\sqrt h(\Id-Q)\) and
\((\Id-\Pi)A_h(\Id-Q)\) vanish. Applying \((\Id-\Pi)A_h\) to
the identity and using \(\|A_h\sqrt h\|\le1\) yields
\begin{align*}
 \sqrt{c/2}&\le\|(\Id-\Pi)A_he_i\|\\
 &\le\|\sqrt h\,Qu\|+\|h^{-1/2}QP_{\mathrm o}(Y+\ii t)u\|
            +\|h^{-1/2}Q(\Id-P_{\mathrm o})Ku\|\\
 &\le\ct\sqrt t\,(\|u\|+\|Ku\|)
 \le\ct\sqrt t\,(1+\sqrt{2d})\|u\|.
\end{align*}
Indeed, on \(\mathcal O\setminus B\) both \(\sqrt{h_j}\) and
\(|y_j+\ii t|/\sqrt{h_j}\) are \(O(\sqrt t)\), while on
\(\mathcal O^c\setminus B\) we have \(h_j^{-1/2}\lesssim\sqrt t\).
Since \((1+\sqrt{2d})^2\le3(1+d)\), for \(\gamma=c/(12\pi\ct^2)\)
we obtain
\[
 \Im(R_t)_{ii}=t\|u\|^2\ge\frac{c}{2\ct^2(1+\sqrt{2d})^2}
 \ge\eta_d,\qquad \eta_d=\frac{2\pi\gamma}{1+d}.
\]

\paragraph{The local spectral measures.}
For \(\chi_d(s)=\min\{1,s/\eta_d\}\), \(s\ge0\), translation
invariance of the open sites and \eqref{qsite:count} give
\[
 \E\chi_d(\Im(R_t)_{00})
 =\frac1{V_{\vol}}\E\sum_i\chi_d(\Im(R_t)_{ii})
 \ge\frac12-\delta_d-\frac4{c^2}t^{d^{12}-1}.
\]
The law of \(R_t\) does not depend on the choice of \(a_n\).
At fixed \(m\), writing \(p_t(s)=t/(s^2+t^2)\), we have
\(\Im R_t=P_{\mathrm o}p_t(P_{\mathrm o}KP_{\mathrm o}-E)P_{\mathrm o}\).
As in the proof of Proposition~\ref{terminal:criterion}, approximating
\(p_t(\cdot-E)\)
uniformly within \(\epsilon\) on \([-\sqrt{2d},\sqrt{2d}]\) by a
polynomial of degree \(k\) changes the clipped entry by at most
\(\epsilon/\eta_d\). The polynomial entries at zero have identical
laws on the lattice and on tori with \(N>2k+2\). Taking \(N\to\infty\)
and then \(\epsilon\downarrow0\) proves the bound on the lattice
for every \(E\in I_\infty\). No joint choice of the auxiliary
variables in \(E\) is needed.

By Lebesgue differentiation we may take
\(f_i(E)=\limsup_{k\to\infty}(k/2)\nu_i^{\mathrm o}((E-1/k,E+1/k))\).
These functions are translation covariant and jointly measurable
by approximation of the interval indicators by continuous functions.
Since \(\Im(R_t)_{00}=(p_t*\nu_0^{\mathrm o})(E)\), applying
\eqref{terminal:clip} to the finite measure \(\nu_0^{\mathrm o}/\eta_d\)
gives \(\chi_d(\Im(R_t)_{00})\to\chi_d(\pi f_0)\) in \(L^1(I)\)
for each sample as \(m\to\infty\). For every Borel \(D\subset I_\infty\),
Fubini's theorem
and bounded convergence thus yield
\[
 \int_D\E\chi_d(\pi f_0(E))\,\dd E
 =\lim_{m\to\infty}\int_D\E\chi_d((p_{T_m}*\nu_0^{\mathrm o})(E))\,\dd E
 \ge(1/2-\delta_d)|D|.
\]
Since \(D\) is arbitrary, \(\E\chi_d(\pi f_0(E))\ge1/2-\delta_d\)
almost everywhere on \(I_\infty\). As \(f_0=0\) on closed sites, conditioning on \(0\in\mathcal O\)
doubles this mean. For \(f_0(E)<\gamma/(1+d)\) we have
\(\chi_d(\pi f_0(E))<1/2\), so Markov's inequality gives
\[
 \PP\left(f_0(E)<\frac{\gamma}{1+d}\,\middle|\,0\in\mathcal O\right)
 \le 2\E[1-\chi_d(\pi f_0(E))\mid 0\in\mathcal O]\le4\delta_d .
\]
Increasing \(d_0\) ensures that \(\xi_d=4\delta_d<1\).
For almost every \(E\in I_\infty\)
the invariant event \(\{\sup_i f_i(E)>0\}\) has positive probability,
hence probability one by ergodicity. Fubini's theorem and
\eqref{overview:carrier} give \(|I_\infty\setminus S_{\ac}(L)|=0\)
almost surely.

Finite clusters contribute only pure point spectrum, so an infinite
cluster exists. The product law is stationary and assigns each
configuration on a finite set \(F\) conditional probability
\(2^{-|F|}\) given the exterior. The uniqueness theorem of Burton and
Keane \cite[Theorem~2]{qsite:BK89} therefore applies. The absolutely
continuous carrier is unchanged modulo null sets on restricting to
\(\mathcal C_\infty\). Multiplication by \((-1)^{\sum_j x_j}\)
conjugates \(L_\infty\) to \(-L_\infty\), giving the reflected set.
\end{proof}

\begin{remark}\label{qsite:escape}
The finitely supported eigenfunctions of \(L_\infty\) occur at a
dense set of energies \cite{qsite:CCFST86,qsite:V05}. For every
\(\psi\in\operatorname{ran}P_{\ac}(L_\infty)\) and finite
\(F\subset\mathcal C_\infty\) the Riemann--Lebesgue lemma gives
\[
 \|\ind_F e^{-\ii sL_\infty}\psi\|^2
 =\sum_{x\in F}\left|\int e^{-\ii sE}
   \,\dd\langle e_x,\ind_{(-\infty,E]}(L_\infty)\psi\rangle\right|^2
 \longrightarrow0\qquad(|s|\to\infty).
\]
Indeed each complex measure in the sum is absolutely continuous
by Cauchy--Schwarz for spectral projections. This gives no rate of escape.
\end{remark}

\section*{Declarations}

\noindent\textit{Competing interests.} To be confirmed by the authors.

\smallskip
\noindent\textit{Data availability.} The argument is theoretical and
does not rely on an external data set.

\end{document}